\documentclass[11pt,a4paper]{article}
\usepackage{array}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=24mm]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{longtable}
\newcommand{\pdfdraw}[1]{\pdfliteral{#1}}
\usepackage{graphicx}
\allowdisplaybreaks
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.8em}}
\makeatother
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\Ric}{\mathrm{Ric}}
\newcommand{\tr}{\mathrm{tr}\,}
\newcommand{\Rea}{\mathrm{Re}\,}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pa}{\partial}
\newcommand{\eps}{\varepsilon}
\newcommand{\Gb}{\bar\Gamma}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\bU}{\mathbf{U}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bG}{\mathbf{G}}
\newcommand{\bb}{\mathbf{b}}
\newcommand{\dv}{\mathrm{div}\,}
\newcommand{\Ima}{\mathrm{Im}\,}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bw}{\mathbf{w}}
\newcommand{\sw}{\mathsf w}
\newcommand{\sv}{\mathsf v}
\newcommand{\sN}{\mathsf N}
\newcommand{\sG}{\mathsf G}
\newcommand{\sM}{\mathsf M}
\newcommand{\sd}{\mathsf d}
\newcommand{\se}{\mathsf e}
\newcommand{\tV}{\widetilde V}
\newcommand{\tM}{\widetilde{\mathsf M}}
\newcommand{\tG}{\widetilde\Gamma}
\newcommand{\sj}{\mathfrak j}
\newcommand{\Kc}{\mathfrak K}
\newcommand{\tS}{t_\Sigma}
\newcommand{\Rc}{R_{\mathrm c}}
\newcommand{\fm}{\mathfrak m}
\newcommand{\bx}{\mathbf x}
\newcommand{\cX}{\mathcal X}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\hg}{\hat g}
\newcommand{\hw}{\hat{\mathbf w}}
\newcommand{\hu}{\hat{\mathsf u}}
\newcommand{\hf}{\hat f}
\newcommand{\hn}{\hat\nabla}
\newcommand{\hG}{\hat\Gamma}
\newcommand{\hR}{\hat R}
\newcommand{\tg}{\tilde g}
\newcommand{\gd}{\bar g}
\newcommand{\bj}{\mathbf j}
\newcommand{\bD}{\mathsf D}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cA}{\mathcal A}
\newcommand{\bfH}{\mathbf H}
\newcommand{\sfP}{\mathsf P}
\newcommand{\sfN}{\mathsf N}
\newcommand{\sfR}{\mathsf R}
\newcommand{\fA}{\mathfrak A}
\newcommand{\bfa}{\mathbf a}
\newcommand{\cc}{\mathsf c}
\newcommand{\gm}{\mathsf p}
\newcommand{\Ys}{y_{\mathrm s}}
\newcommand{\Yc}{y_{\mathrm c}}
\newcommand{\chkA}{Check 1 (values and inequalities for the self-similar solution) of Appendix~\ref{app:computer}}
\newcommand{\chkB}{Check 2 (even perturbations of degree at least 2) of Appendix~\ref{app:computer}}
\newcommand{\chkC}{Check 3 (odd perturbations of degree at least 2) of Appendix~\ref{app:computer}}
\newcommand{\chkD}{Check 4 (even perturbations of degree 1) of Appendix~\ref{app:computer}}
\newcommand{\chkE}{Check 5 (absence of extra singular points in a region of the complex plane) of Appendix~\ref{app:computer}}
\newcommand{\chkF}{Check 6 (the two solutions departing from the self-similar solution) of Appendix~\ref{app:computer}}
\newcommand{\sfS}{\mathsf S}
\newcommand{\sT}{\mathsf T}
\newcommand{\st}{\mathsf{st}}
\newcommand{\Lie}{\mathrm{Lie}}
\newcommand{\sfz}{\mathsf z}
\newcommand{\sfA}{\mathsf A}
\newcommand{\sfC}{\mathsf C}
\newcommand{\sm}{\mathsf m}
\newcommand{\Ex}{E_{\mathrm x}}
\newcommand{\Eg}{E_{\mathrm g}}
\newcommand{\Euu}{E_{\mathrm u}}
\newcommand{\Ecc}{E_{\mathrm c}}
\newcommand{\jj}{\mathsf j}
\newcommand{\sfI}{\mathsf I}
\newcommand{\sfK}{\mathsf K}
\newcommand{\sfU}{\mathsf U}
\newcommand{\us}{\underline s}
\newcommand{\uy}{\underline y}
\newcommand{\uby}{\underline{\mathbf y}}
\newcommand{\uz}{\underline z}
\newcommand{\Scri}{\mathcal I}
\newcommand{\sfH}{\mathsf H}
\newcommand{\sfF}{\mathsf F}
\newcommand{\sfM}{\mathsf M}
\newcommand{\sfB}{\mathsf B}
\newcommand{\sfk}{\mathsf k}
\newcommand{\sfp}{\mathsf p}
\newcommand{\sfs}{\mathsf s}
\newcommand{\sfD}{\mathsf D}
\newcommand{\sX}{\mathsf X}
\newcommand{\sfL}{\mathsf L}
\newcommand{\sfQ}{\mathsf Q}
\newcommand{\sfE}{\mathsf E}
\newcommand{\sfa}{\mathsf a_{\flat}}
\newcommand{\sfy}{\mathsf y}
\newcommand{\sfm}{\mathsf m}
\newcommand{\fd}{\mathfrak D}
\newcommand{\gcf}{\widehat{\mathbf g}}
\newcommand{\chkreal}{Check 2 (inequalities for real $y$ near the center) of Appendix~\ref{I:app:computer}}
\newcommand{\chkpath}{Check 3 (inequalities on a path in the complex plane) of Appendix~\ref{I:app:computer}}
\newcommand{\chksonic}{Check 4 (coefficients at the sonic point) of Appendix~\ref{I:app:computer}}
\newcommand{\chkcount}{Check 5 (number of growing modes) of Appendix~\ref{I:app:computer}}
\newcommand{\sfd}{\mathfrak d}
\newcommand{\sft}{\mathsf t}
\newcommand{\sff}{\mathsf f_\Phi}
\newcommand{\Riem}{\mathrm{Riem}}
\newcommand{\cWl}{\mathcal W}
\newcommand{\cY}{\mathcal Y}
\AddToHook{env/table/begin}{\setlength{\abovecaptionskip}{4pt}\setlength{\belowcaptionskip}{7pt}}

\title{Initial data for central naked singularities\\ in radiation fluid collapse without symmetry\\ have measure zero near a spherically symmetric example}
\author{Ryosuke Mizuno\\{\normalsize A.I.System Research Co., Ltd.}\\{\normalsize\texttt{mizuno@aisr.dev}}}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
The weak cosmic censorship conjecture says that, in the gravitational collapse of suitable matter from generic initial data, singularities are not visible from infinity. We prove a statement of this kind, without assuming any symmetry, for initial data near one example that forms a naked singularity. It concerns only the singularity at the center of the collapse and is not a proof of the conjecture. We consider the Einstein equations coupled to a perfect fluid whose pressure is one third of its energy density (radiation fluid). We first construct smooth, asymptotically flat, spherically symmetric initial data whose gravitational collapse forms, at the center, a naked singularity visible from infinity. This is based on the self-similar collapse found numerically at the threshold between dispersal and black hole formation. We then consider all initial data close to these reference data, including many derivatives, on a ball containing the center of the collapse. No symmetry is assumed. Since the developments of different data are different spacetimes, we use a sequence of balls shrinking to the center of the collapse to define the singularity corresponding to the naked singularity of the reference data. Our main result is that the set of initial data whose corresponding singularity is naked has measure zero (it is Haar null). Nothing is assumed outside the ball on which closeness is measured. Numerical work had suggested that such data are exceptional. We found no earlier proof of such a result, for any matter model, on a full open set of initial data, without symmetry assumptions, near data that form a naked singularity. For data that agree with the reference data far from the center and are close to them everywhere inside, the outcome is decided by the sign of one continuous real-valued function. If it is zero, the corresponding singularity is a single point visible from infinity. If it is negative, no singularity forms anywhere to the future of the initial hypersurface, and future null infinity is complete. If it is positive, a closed trapped surface forms, and the corresponding singularity, if any, is not visible from infinity. In that case we do not exclude other singularities outside the trapped region. Parts of the proof are computer-assisted, with rigorous error bounds.
\end{abstract}

\begin{center}
\fbox{\parbox{0.92\textwidth}{\small\textbf{Status of this version.} This paper was produced by generative AI (Claude Opus~5.6, developed by Anthropic) under the direction of the author. The author introduced the idea of the corresponding singularity and framed the main result in terms of it, and has checked and understood this idea and the statement of the main result. \textbf{No human has checked and understood the proofs.} They have been checked only by AI, as described in the section ``Use of generative AI'' at the end. The current state of the checks is recorded at \url{https://github.com/rmizuno42/cosmic_censorship}.}}
\end{center}
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{The main result}\label{subsec:before}
A radiation fluid is a perfect fluid whose pressure is one third of its energy density. It models a gas of photons, or a gas whose particles have kinetic energies much larger than their rest energies. In this paper we consider the Einstein equations for gravity coupled to a radiation fluid,
\begin{equation}\label{eq:EE}
G_{\mu\nu}=8\pi T_{\mu\nu},\qquad T_{\mu\nu}=\tfrac43\rho\,\mathsf u_\mu\mathsf u_\nu+\tfrac13\rho\,g_{\mu\nu},\qquad\nabla^\mu T_{\mu\nu}=0,
\end{equation}
where $\rho$ is the energy density, $\mathsf u$ is the four-velocity of the fluid, and the speed of light and the gravitational constant are set equal to 1.

The pressure of a radiation fluid is strong, and it is known from numerical simulations that a typical collapse ends in one of two ways: either the fluid disperses, or it forms a black hole. Naked singularities have been thought to appear at the threshold between these two cases \cite{EvansColeman,GHM}. In this paper we prove the following two statements about the collapse at this threshold.
\begin{enumerate}[label=(\Roman*),nosep]
\item \emph{There are initial data that produce a naked singularity.} We construct smooth, asymptotically flat, spherically symmetric initial data $\sd_{\rm r}$ whose gravitational collapse produces, at the center, a naked singularity visible from infinity (Theorem~\ref{thm:reference}).
\item \emph{Near these data, this naked singularity forms only from a measure-zero set of initial data.} In an open set of initial data near $\sd_{\rm r}$, without any symmetry assumption, \emph{the set of initial data for which the singularity corresponding to the naked singularity of $\sd_{\rm r}$ is naked has measure zero} (Theorem~\ref{thm:corrmain}).
\end{enumerate}
The main result is (II). Here ``near'' means close, including many derivatives. The notions of open set and measure zero can be understood in either of the following two spaces.
\begin{itemize}[nosep]
\item The space of all smooth initial data on $\R^3$. In this space we consider all data that are close to $\sd_{\rm r}$ on a certain ball $B_*$ containing the center of the collapse. No condition is imposed outside $B_*$. Openness is meant in this space. Measure zero is meant in the space of all pairs of smooth symmetric tensors on $\R^3$, which contains this space.
\item The space of those smooth initial data that are equal to $\sd_{\rm r}$ away from the center, that is, outside a certain ball larger than $B_*$. In this space we consider all data that are close to $\sd_{\rm r}$ on the whole of this larger ball, and we prove more. For the exceptional data, which form a set of measure zero, the corresponding singularity is indeed visible from infinity. The remaining initial data are divided into two open sets. For the data in one of them, no singularity forms anywhere to the future of the initial hypersurface. For the data in the other, a closed trapped surface forms, and the corresponding singularity, if there is one, is hidden in the future of a ball bounded by the trapped surface.
\end{itemize}
What the term ``corresponding singularity'' refers to, and what ``naked'' and ``visible from infinity'' mean, is explained in Section~\ref{subsec:corrintro}. The meaning of singularities and of closed trapped surfaces is explained in Section~\ref{subsec:result}. In the title of this paper, the ``spherically symmetric example'' is $\sd_{\rm r}$, and a ``central naked singularity'' is a corresponding singularity that is naked; it forms at the center of the collapse.

\subsection{The advance over previous work and its significance}\label{subsec:advance}
\emph{The question.} In gravitational collapse, singularities can form at which the density or the curvature becomes infinite. A singularity that is not hidden inside a black hole but is visible from infinity is called a naked singularity. What happens in the region reached by the influence of a naked singularity is not determined by the initial data alone. The weak cosmic censorship conjecture, which goes back to a question raised by Penrose \cite{Penrose69} in 1969, says that, in the gravitational collapse of suitable matter from generic initial data, singularities are not visible from infinity (for a precise formulation, see \cite[Section~2]{Wald}). The condition ``suitable matter'' is there because naked singularities can also be due to an inappropriate model of matter. For example, for a pressureless fluid (dust), it has been proved that, in spherically symmetric collapse, naked singularities form for all initial density distributions in a certain open set \cite{Chr84}. This is thought to be due to the inappropriateness of the model and not to indicate a phenomenon of the real world \cite[Section~2.6.2]{DR}. The condition ``generic'' is there because examples are known in which specially chosen initial data produce a naked singularity. For a known naked singularity, the question is therefore whether it is an exception that disappears when the initial data are changed slightly, or whether it persists under such changes. If it persists, the conjecture as stated above fails, as long as the matter in question is regarded as suitable matter. Real collapse has no exact symmetry. This question must therefore be answered within the set of all initial data, without any symmetry assumption. In December 2026, a claim was made public that the conjecture fails in vacuum \cite{OpenAIVacuum} (not yet peer reviewed). How this claim is related to the results of this paper is explained in Section~\ref{subsec:vacuumclaim}.

\emph{What was known, and what this paper proves.} This is summarized in Table~\ref{tab:advance}. A detailed account of previous work is given in Section~\ref{subsec:compare}. The phrase ``we have found no \dots'' refers to the literature we searched, up to December 2026.
{\small
\begin{longtable}{@{}p{33mm}p{57mm}p{57mm}@{}}
\caption{What was known, and what this paper proves}\label{tab:advance}\\
\toprule
Question & What was known & What this paper proves\\\midrule
\endfirsthead
\toprule
Question & What was known & What this paper proves\\\midrule
\endhead
\bottomrule
\endfoot
Can the gravitational collapse of a radiation fluid produce a naked singularity visible from infinity? & It had been found numerically, in spherical symmetry, that a self-similar collapse appears at the threshold between dispersal and black hole formation \cite{EvansColeman,NeilsenChoptuik}. Computer-assisted proofs of the existence of this self-similar solution have been made public \cite{MokiJulio,Schilling} (not yet peer reviewed). For a radiation fluid, we have found no proof that a naked singularity forms from asymptotically flat initial data (when the pressure is a sufficiently small constant multiple of the energy density, there is a proof \cite{GHJ23}) & We construct smooth, asymptotically flat, spherically symmetric initial data $\sd_{\rm r}$ and prove that a naked singularity visible from infinity forms at the center\\\addlinespace
Does this naked singularity persist when non-spherical perturbations are added? & It was expected not to persist unless one number is tuned \cite{Gundlach98,GHM}. The main evidence is numerical computation for the linearized equations \cite{Gundlach98,Gundlach}. Numerical simulations of the full nonlinear equations with axisymmetric initial data \cite{BaumgarteMontero,CelestinoBaumgarte,BaumgarteGundlach} agree with it. We have found no proof & Near $\sd_{\rm r}$, the corresponding singularity is naked only for a measure-zero set of initial data. We prove this for the full nonlinear equations, without any symmetry assumption\\\addlinespace
Within which classes of initial data has it been proved that initial data producing naked singularities are exceptional? & Within the set of all spherically symmetric, or all circularly symmetric, initial data, there are proofs for the scalar field and the charged scalar field \cite{Chr99a,AnTan,Cicortas} (\cite{Chr99a} is for those data for which the blueshift of light becomes unbounded; the results in three space dimensions are in spaces of low regularity). For perturbations without symmetry, there is a related result for the case in which only gravitational waves are added, from the outside, to a spherically symmetric naked singularity of a scalar field: the data for which no trapped surfaces approach the singularity are exceptional \cite{LiLiu}. A result of the same form has been made public for a class of naked singularities in vacuum \cite{Zhou}. Neither of the two determines whether the singularity is visible from infinity & Near a certain spherically symmetric initial data set $\sd_{\rm r}$ of a radiation fluid, we prove that the initial data for which the corresponding singularity is naked have measure zero in a space of smooth initial data without any symmetry assumption. We prove nothing about initial data away from $\sd_{\rm r}$ or about other singularities\\\addlinespace
What is the outcome of the collapse when small perturbations without symmetry are added to initial data that produce a naked singularity? & For the scalar field, there are examples of perturbations for which a trapped surface forms \cite{LiLiu,An,LiLi,AnWuInst} and examples of perturbations for which the naked singularity persists (constructed only in the part outside the past light cone) \cite{AnWu}. For fluids with $p=\kappa\rho$ \cite{LiLiZhu} and in vacuum \cite{Zhou}, too, there are examples of perturbations for which a trapped surface forms. It has also been claimed that, without any symmetry assumption, every element of a nonempty open set of initial data produces a naked singularity: in vacuum \cite{OpenAIVacuum} and, for a nonlinear sigma model, in a companion paper \cite{Sigma}. Apart from these claims, we have found no result that determines, without any symmetry assumption, the outcome for all initial data near a naked singularity & We classify all nearby initial data that are equal to $\sd_{\rm r}$ away from the center by the sign of one number $\hat\cc$. If it is negative, no singularity forms anywhere to the future of the initial hypersurface. If it is zero, a naked singularity forms. If it is positive, a trapped surface forms, and the corresponding singularity, if there is one, is hidden behind it (in this case, we do not prove what the outcome is outside the trapped surface)\\\addlinespace
When no singularity forms, what happens out to infinity and to the far future? & For a radiation fluid, numerical simulations in spherical symmetry and in axisymmetry had shown that, for initial data weaker than the threshold, the fluid spreads out to infinity and flat spacetime is left behind \cite{BaumgarteMontero}. As for proofs, it is known for the scalar field that large solutions that have no singularity and approach flat spacetime sufficiently fast still form no singularity when small perturbations without symmetry are added \cite{LukOh}. For a radiation fluid coupled to gravity, we have not found even a theorem on global stability near flat spacetime & For nearby initial data that are equal to $\sd_{\rm r}$ away from the center and have $\hat\cc<0$ (the central region first collapses and then turns around to expansion), we prove, without any symmetry assumption, that there is no singularity anywhere to the future of the initial hypersurface and that future null infinity is future complete\\
\end{longtable}
\noindent Note: The meaning of ``exceptional'' differs from paper to paper (positive codimension; contained in the complement of a dense open set; a set of the first category; measure zero). The papers \cite{AnTan,Cicortas,LiLiZhu,LiLi,AnWu,AnWuInst,Zhou,OpenAIVacuum,Sigma} are not yet peer reviewed.\par}

\emph{The significance of this advance.}
\begin{itemize}[nosep,beginpenalty=10000]
\item \emph{Removing the symmetry assumption.} Spherically symmetric initial data are very special among all initial data. If a naked singularity disappears under small spherically symmetric perturbations, then we know that it does not persist for all nearby initial data. But how many initial data without symmetry produce a naked singularity, and, for example, whether there is nearby a nonempty open set consisting only of initial data that produce a naked singularity, cannot be decided from results obtained within spherically symmetric initial data alone. The main theorem shows that, in an open set of initial data without any symmetry assumption, the set of those data for which the corresponding singularity is naked has measure zero and contains no nonempty open set (there is a fixed direction such that every line in this direction meets the set in at most one point). In other words, no nonempty open set of initial data near $\sd_{\rm r}$ has the property that the corresponding singularity is naked for all of its elements. This naked singularity does not provide a counterexample of that kind to the weak cosmic censorship conjecture.
\item \emph{Turning an expectation into a proof.} What computations with the linearized equations reveal is how small perturbations grow at first. What happens after the perturbations have become large has been investigated by numerical simulations of the full nonlinear equations, but, for a radiation fluid, only for several families of initial data with a symmetry such as axisymmetry. These computations do not decide whether the same holds for all nearby initial data. The main theorem proves, for the original equations, what becomes of the corresponding singularity for all initial data near $\sd_{\rm r}$ that are equal to $\sd_{\rm r}$ away from the center (when a trapped surface forms, we do not prove what the outcome is outside it). In the picture of critical collapse known from numerical simulations, a threshold value of one number separates dispersal from black hole formation, and a naked singularity forms only at the threshold. The main theorem amounts to a proof, near one solution and without any symmetry assumption, of the part of this picture that concerns what becomes of the corresponding singularity.
\item \emph{Relation to real collapse.} A radiation fluid models a gas of photons, or matter at very high temperature. The formation of primordial black holes in the early universe has also been studied by treating it, as an approximation, as the spherically symmetric collapse of a radiation fluid under cosmological boundary conditions \cite[Section~IV.B.2]{GHM}. In numerical simulations of this collapse it has been reported that, near the threshold of black hole formation, the contracting region approaches the self-similar solution of critical collapse at an intermediate stage \cite{MuscoMiller}. In a real collapse, the initial data cannot be tuned exactly. In the language of probability, the main result says the following. If a small deviation in a certain fixed direction, with a size chosen independently of the initial data, is added to the initial data, then the probability that the corresponding singularity is naked is zero (the size is chosen so that it takes any one value with probability zero; for the precise statement, see Corollary~\ref{cor:nofar}(iv)). In other words, near $\sd_{\rm r}$, this naked singularity exists as a solution of the equations, but it does not appear unless the initial data are tuned exactly. However, the development of $\sd_{\rm r}$ is an asymptotically flat spacetime and not a cosmological one. Moreover, closeness is measured including many derivatives, and we have not determined how close the data have to be (Section~\ref{subsec:limits}(iv)), so we do not know which real collapses fall within this range.
\item \emph{Providing a way to compare singularities in different spacetimes.} The developments of different initial data are different spacetimes, so the question ``does the same singularity persist?'' has no definite meaning as it stands. In this paper we define the corresponding singularity (Section~\ref{subsec:corrintro}) and thereby turn this question into a statement that can be proved. The definition involves choices, but the set of those initial data in the open set $\hat\cO$ of the main theorem (Section~\ref{subsec:result}) for which the corresponding singularity is naked does not depend on these choices. When a trapped surface forms ($\hat\cc>0$), what the corresponding singularity refers to may depend on the choices, but the conclusion that it is hidden does not (Section~\ref{subsec:corrrem}). We note that the usual formulation of the weak cosmic censorship conjecture requires future null infinity to be future complete, and does not need any correspondence between singularities of different spacetimes. Since we do not prove this completeness when a trapped surface forms, we state our result as a statement about the corresponding singularity.
\end{itemize}

\emph{What we cannot yet say.} This paper does not prove the weak cosmic censorship conjecture. The main theorem is about the corresponding singularity near one spherically symmetric solution. On the side where a trapped surface forms, we do not prove that no other naked singularity forms outside the trapped surface, nor that future null infinity is future complete. Whether a fluid should be regarded as ``suitable matter'' in the sense of the conjecture is also debated. We also say nothing about other solutions for a radiation fluid, about other kinds of matter, or about vacuum (Section~\ref{subsec:limits}).

\subsection{The claim that the conjecture fails in vacuum, and the meaning of our results}\label{subsec:vacuumclaim}
\emph{What is claimed.} In December 2026, OpenAI \cite{OpenAIVacuum} made public a series of six manuscripts claiming that the weak cosmic censorship conjecture fails in vacuum. According to the main theorem of the first of them, there is a nonempty open set of smooth, asymptotically flat vacuum initial data, without any symmetry assumption (closeness is measured including many derivatives), such that, in the development of every element of this set, the following holds. Along a certain freely falling observer, the curvature takes arbitrarily large values within a finite proper time. Light emitted from there reaches infinity in every direction. There is no black hole, and in every direction future null infinity ends at a finite Bondi time (the time of an observer at infinity).

The usual mathematical formulation of the weak cosmic censorship conjecture requires future null infinity to be future complete. The first manuscript states that it does not settle whether, for the initial data constructed there, future null infinity is complete in the sense of the criterion of Christodoulou \cite{Chr99b}. The sixth manuscript, however, claims the following, in addition to the properties above, for all elements of a certain nonempty open set of asymptotically flat vacuum initial data \cite[Theorem~11.3, Corollary~10.8]{OpenAIVacuumVI}. If the larger of the two domains in this criterion is required to be bounded, then future null infinity is not complete in the sense of the criterion. In Definition~\ref{I:def:scri}, which is used in this paper, the larger domain is required to be bounded. The manuscripts also claim that the strong cosmic censorship conjecture fails in vacuum; this paper does not treat that conjecture.

These manuscripts are not yet peer reviewed. The public repository states that they were produced by an AI model. Its catalogue of formal proofs in Lean (as of January 2, 2027) includes main results of all six manuscripts, among them the failure of the conjecture in the form claimed in the first. We did not find in it the claim of the sixth manuscript on completeness described above. We have checked neither the proofs in the manuscripts nor these formal proofs. In this subsection we explain how the claim that the conjecture fails in vacuum is related to the main theorem, and what meaning the results of this paper have if that claim is correct.

\emph{No contradiction with the main theorem.} The claim and the main theorem make different statements about different initial data. The following table places the two side by side.
{\small\renewcommand{\theHtable}{vacuumclaim}
\begin{longtable}{@{}p{30mm}p{55mm}p{62mm}@{}}
\toprule
 & The claim of OpenAI \cite{OpenAIVacuum} & The main theorem of this paper (Theorem~\ref{thm:corrmain})\\\midrule
\endhead
\bottomrule
\endfoot
Matter & None (vacuum) & Radiation fluid\\\addlinespace
Initial data & A certain nonempty open set of smooth, asymptotically flat vacuum initial data, without any symmetry assumption & An open set of smooth initial data near one spherically symmetric initial data set $\sd_{\rm r}$, without any symmetry assumption (perturbations representing gravitational waves are included)\\\addlinespace
Singularities visible from infinity & They form from all initial data in the open set & The singularity corresponding to the naked singularity of $\sd_{\rm r}$ is naked only for initial data in a set of measure zero\\\addlinespace
When the initial data are changed slightly & As long as the change is sufficiently small and stays within vacuum initial data, a singularity visible from infinity still forms, whatever the change is & If one number $\hat\cc$ deviates from 0, the corresponding singularity disappears or, if there is one, is hidden behind a trapped surface\\\addlinespace
The weak cosmic censorship conjecture & It fails in vacuum & We do not decide whether it holds\\
\end{longtable}}\addtocounter{table}{-1}
\noindent
For the initial data of this paper, the density of the fluid is positive everywhere, so there are no vacuum initial data among them. Moreover, the proofs in this paper use neither the weak cosmic censorship conjecture nor any result of these manuscripts. The theorems of this paper are therefore the same whether or not the claim is correct.

\emph{Why one persists and the other does not.} This difference can be understood as a difference in what becomes of small perturbations of the underlying self-similar spacetime as the collapse proceeds. The fifth manuscript of the series \cite[Theorems~A and~B]{OpenAIVacuumV} claims the following for all elements of a certain nonempty open set of vacuum initial data (constructed separately from that of the first manuscript), in addition to the formation of a singularity visible from infinity. The metric near the singularity, when lengths are measured in units of a shrinking length, approaches one and the same discretely self-similar spacetime (up to a constant factor in length). There, the collapse approaches the self-similar spacetime without the tuning of any number. The self-similar solution of this paper, by contrast, has exactly one perturbation that grows as the collapse proceeds (not counting those that amount to changes of coordinates or to shifts of the time and the place at which the singularity forms). The number $\hat\cc$ in the table measures the size of this perturbation. If it is not zero, the collapse eventually departs from the self-similar solution, and either the fluid in the central region turns to expansion or a closed trapped surface forms (Section~\ref{subsec:outline}).

\emph{What can no longer be said if the claim is correct.} In vacuum, the question of whether the model of matter is suitable does not arise. If the claim is correct, the weak cosmic censorship conjecture therefore fails in vacuum, before any discussion of which matter is suitable. This is so both for the form stated at the beginning of Section~\ref{subsec:advance} and for the usual mathematical formulation with completeness in the sense of Definition~\ref{I:def:scri}. In that case the results of this paper cannot be read as evidence that the conjecture is true in general (this paper makes no such claim). Nor can one then infer, from an expectation that the conjecture should be true in general, that the naked singularities that appear at the threshold in numerical simulations are exceptional.

\emph{The meaning that remains even if the claim is correct.} None of the points given in Section~\ref{subsec:advance} as the significance of this advance presupposes that the conjecture is true, so all of them stand even if the claim is correct. In relation to the claim, the following points are important.
\begin{itemize}[nosep,beginpenalty=10000]
\item \emph{This paper proves, in one case, that a naked singularity of critical collapse is exceptional.} The naked singularity of $\sd_{\rm r}$ is of the kind that appears at the threshold between dispersal and black hole formation and that has been studied in numerical simulations (Section~\ref{subsec:compare}). The claim of OpenAI is about singularities that form without the tuning of any number, not about singularities of this kind. The fifth manuscript mentioned above also states that whether vacuum collapse has a universal threshold solution is a separate question, and that the open sets of initial data constructed there do not identify the threshold solutions of the numerical simulations \cite[Section~1.6]{OpenAIVacuumV}. For one singularity of this kind, the main theorem proves that, in an open set of nearby initial data without any symmetry assumption, the corresponding singularity is naked only for initial data in a set of measure zero. We have found no other proof of this kind, whether for some kind of matter or for vacuum (Section~\ref{subsec:compare}).
\item \emph{It shows that there are also naked singularities that do not persist.} If the claim is correct, there are naked singularities in vacuum that form however the initial data are changed, as long as the change is sufficiently small and stays within vacuum initial data. The main theorem shows that there are also naked singularities for which, unless one number has exactly a certain value, the corresponding singularity disappears or, if there is one, is hidden. Which of the two is the case is then not decided by a general conjecture, but has to be investigated for each kind of matter and each underlying solution. This paper proves the answer for one solution for a radiation fluid.
\item \emph{It also contains results that are not confined to the corresponding singularity.} Consider the nearby initial data that are equal to $\sd_{\rm r}$ away from the center (the open set $\hat\cO$ of the main theorem; Section~\ref{subsec:result}). From those with negative $\hat\cc$, no singularity of any kind forms to the future of the initial hypersurface, and future null infinity is complete (Theorem~\ref{thm:mainglobal}(1)). In particular, singularities like those described in the claim of OpenAI do not form from these initial data. From those with positive $\hat\cc$, a closed trapped surface forms (we do not exclude that other naked singularities form outside it; Section~\ref{subsec:limits}(i)). Moreover, however large a factor is prescribed, there is a nonempty open subset of $\hat\cO$ such that, for all initial data in it, a curvature larger than this factor times its maximum on the initial hypersurface is visible from infinity (Corollary~\ref{cor:largevis}). The corresponding singularity is naked only for initial data in a set of measure zero, whereas the visibility from infinity of a very large, finite curvature is not confined to a set of measure zero.
\item \emph{Its relation to real collapse does not change.} The collapse of a radiation fluid near the threshold has been studied in connection with the formation of primordial black holes in the early universe (Section~\ref{subsec:advance}). Neither this relation nor the limitations stated there depend on whether the conjecture holds in vacuum.
\end{itemize}

\emph{What remains unknown.} We do not know whether, for a radiation fluid, too, the space of all asymptotically flat initial data contains a nonempty open set consisting only of initial data that produce a naked singularity. If it does, then the conjecture in the form stated at the beginning of Section~\ref{subsec:advance} fails for a radiation fluid, too, as long as a fluid is regarded as suitable matter. To conclude that it also fails in the usual mathematical formulation, with completeness in the sense of Definition~\ref{I:def:scri}, one would have to show separately that, for these initial data, future null infinity is not complete (see Sections~\ref{subsec:corrintro} and~\ref{subsec:limits}(iii)). The main theorems of these manuscripts do not settle whether there is such an open set, because the singularities they describe form in vacuum, and a nonempty set that is open among vacuum initial data is not open among all initial data, including those that contain a radiation fluid. Nor does the main theorem of this paper settle this, because it is only about the corresponding singularity near one solution. For example, we do not know whether a singularity visible from infinity forms when a radiation fluid of small density is added to the vacuum initial data described in the claim (even if the density is small at first, its influence need not remain small until the end of the collapse). Whatever the answer is, the main theorem does not change, because it concerns only the corresponding singularity for initial data near $\sd_{\rm r}$, and does not say that no other naked singularities form (Section~\ref{subsec:limits}(i), (iv), (vi)).

\subsection{Spherically symmetric initial data that produce a naked singularity}\label{subsec:reference}
Set $f:=(4\pi\rho)^{1/4}$. In terms of a comoving time coordinate $t<0$ and the area radius $R$ of the spheres, the equations \eqref{eq:EE} have a spherically symmetric solution of the form
\begin{equation}\label{eq:ssintro}
f=\frac1{-t}\,H\Bigl(\frac R{t^2}\Bigr).
\end{equation}
We call it the \emph{self-similar solution}. As $t\to0$, the profile of $f$ contracts toward the center at a fixed rate, and the density at the center becomes infinite. The fluid at a fixed distance from the center flies off outward in this limit (Section~\ref{subsec:origvar}). Here $H(0)=5.967017103\ldots$. We prove the existence of this solution by a rigorous computer-assisted computation (Proposition~\ref{I:prop:profile}). The self-similar solution itself is not asymptotically flat. We therefore take the data on a certain spacelike hypersurface $\Sigma$ in the self-similar solution, which passes through the center at $t=-2$, and change them only far away from the center, so that the total mass becomes finite. These are the initial data of the following theorem. Here we say that initial data on $\R^3$ are asymptotically flat if, in the coordinates $x\in\R^3$, the components of the metric differ from those of the flat metric by $O(|x|^{-1})$ and the components of the second fundamental form are $O(|x|^{-2})$ as $|x|\to\infty$, and if each differentiation improves these rates by a factor $|x|^{-1}$.

\begin{theorem}[Initial data that produce a naked singularity]\label{thm:reference}
There exist spherically symmetric, smooth, asymptotically flat initial data $\sd_{\rm r}$ on $\R^3$ with the following properties. The density is positive everywhere, and on a certain large ball containing the center, $\sd_{\rm r}$ is equal to the data that the self-similar solution induces on $\Sigma$. The maximal development of $\sd_{\rm r}$ under \eqref{eq:EE} has the following properties.
\begin{enumerate}[label=(\arabic*),nosep]
\item\label{it:blow} \emph{The density and the curvature become infinite at the center.} Within a finite proper time $\tau_*$ of the fluid particle at the center, the density at the center and the magnitude $R_{\mu\nu}R^{\mu\nu}=\frac{256\pi^2}3\rho^2$ of the curvature become infinite. At the center, $4\pi\rho\,(\tau_*-\tau)^2=H(0)^2/4=8.90132\ldots$, where $\tau$ is the proper time of this particle measured from $\Sigma$. Before that time, the solution is smooth on the whole space.
\item\label{it:trap} \emph{There is no sign of a black hole.} There is no closed trapped surface to the future of $\Sigma$. The ratio of twice the mass inside a sphere to the area radius of the sphere is less than 0.48 everywhere to the future of $\Sigma$ (it is 1 at the horizon of a static black hole).
\item\label{it:vis} \emph{Light emitted from near the singularity reaches infinity.} From every point to the future of $\Sigma$, the outgoing radial null geodesic extends to $R\to\infty$ and is future complete. In particular, light emitted from points of arbitrarily large density also reaches infinity.
\item\label{it:scri} \emph{Future null infinity is not complete.} This holds both in the sense of the definition of Christodoulou (Definition~\ref{I:def:scri}) and in the sense of the definition of Rodnianski and Shlapentokh-Rothman (\cite[Definition~1.1]{RSR}).
\item\label{it:bondi} \emph{All of the initial mass is carried out to infinity by the time the singularity becomes visible.} The time $u_{\mathrm B}$ of an observer at infinity (Bondi time) runs only from $-\infty$ to a finite value, which we take to be 0. The mass that still remains, as measured at infinity (the Bondi mass) $M_{\mathrm B}(u_{\mathrm B})$, tends to the total mass as $u_{\mathrm B}\to-\infty$ and tends to 0 as $u_{\mathrm B}\to0$. For $u_{\mathrm B}$ close to 0, the luminosity $-dM_{\mathrm B}/du_{\mathrm B}$ is equal to a constant $L_*$, and $|L_*-0.05620|\le10^{-5}$.
\item\label{it:ext} \emph{The future part of the maximal development ends at the light cone emanating from the singularity.} Its metric can be extended across this light cone (except at the singularity itself) to a continuous metric that joins onto a flat and empty spacetime.
\end{enumerate}
\end{theorem}
Restoring the units in (5), the luminosity $L_*$ is about 5.6\% of $c^5/G$ (where $c$ is the speed of light and $G$ is the gravitational constant). Statements (1) to (4) express that the singularity is not hidden by an event horizon and is visible from infinity, that is, that a naked singularity forms. The condition that future null infinity is future complete is the one required in the usual mathematical formulation of the weak cosmic censorship conjecture \cite{Chr99b}, and (4) means that this condition fails.

Theorem~\ref{thm:reference} alone does not give a counterexample to the weak cosmic censorship conjecture, because the conjecture is a statement about generic initial data only \cite{Chr99b,Wald}. Whether the naked singularity of $\sd_{\rm r}$ persists in the collapse of generic nearby initial data is the question that the main result answers.

\subsection{Initial data and their developments}\label{subsec:result}
Here we state only the main points. The precise definition of initial data on a ball is given in Section~\ref{subsec:data}, and that of initial data on the whole space in Section~\ref{subsec:fardata}.

\emph{The reference initial data.} On the hypersurface $\Sigma$ in the self-similar solution, $y:=R/t^2$ is strictly increasing from the center outward. Let $R_2$ be the value of $R$ for which $y=0.24$ on $\Sigma$, and set $B_*:=\{x\in\R^3:|x|\le R_2\}$. Let $\sd_*$ be the pair of the Riemannian metric $\gd$ and the second fundamental form $K$ that the self-similar solution induces on $B_*$. The past light cone of the point at which the density becomes infinite is at $y=\Yc=0.2021\ldots$, so $B_*$ is slightly larger than the part inside this light cone. The data $\sd_{\rm r}$ of Theorem~\ref{thm:reference} are equal to the data of the self-similar solution inside a certain large radius $R_\sharp$, and outside it the density is reduced so that the total mass becomes finite. The data $\sd_{\rm r}$ depend on $R_\sharp$. We take $R_\sharp$ large, as required by the theorems below, and fix it. The fluid fills the whole space, and in the far region the density decays like $R^{-10/3}$.

\emph{The open set $\cO$ of initial data on the ball.} Let $\cO=\cO(m,\eps_0)$ be the set of all pairs $\sd=(\gd,K)$ of a smooth Riemannian metric and a smooth symmetric tensor on $B_*$ whose difference from $\sd_*$, including the derivatives of order at most $m$ (at most $m-1$ for $K$), is smaller than $\eps_0$. The density and the velocity of the fluid are determined from $\sd$ by the constraint equations, so the 12 components of $\gd$ and $K$ can be chosen freely if $\eps_0$ is small. The set $\cO$ is an open subset of the space of all pairs of smooth symmetric tensors on $B_*$. \emph{No symmetry is assumed.} Small perturbations in all directions, representing deformation, rotation, and gravitational waves, are included.

\emph{Two open sets of initial data on the whole space.} By smooth initial data on $\R^3$ we mean a pair $\sd'=(\gd,K)$ of a smooth Riemannian metric and a smooth symmetric tensor for which the energy density determined by the constraint equations is everywhere greater than the magnitude of the momentum density. In this case the density and the velocity of the fluid are uniquely determined, and the density is positive (Section~\ref{subsec:data}).
\begin{itemize}[nosep]
\item Let $\tilde\cO$ be the set of all smooth initial data $\sd'$ on $\R^3$ whose restriction $\sd'|_{B_*}$ to $B_*$ belongs to $\cO$. No other condition is imposed outside $B_*$. The set $\tilde\cO$ is an open subset of the space of all smooth initial data on $\R^3$. The topology is that of uniform convergence of the derivatives of all orders on every compact set.
\item Fix a number $R_3>R_2$. Let $\hat\cO$ be the set of all smooth initial data $\sd'$ on $\R^3$ that are equal to $\sd_{\rm r}$ for $|x|\ge R_3$ and whose difference from $\sd_{\rm r}$ for $|x|\le R_3$, including the derivatives of the same orders as for $\cO$, is smaller than $\eps_0$. The set $\hat\cO$ is a nonempty open subset of the space of all smooth initial data equal to $\sd_{\rm r}$ for $|x|\ge R_3$, and it is contained in $\tilde\cO$. The initial data belonging to $\hat\cO$ are asymptotically flat.
\end{itemize}
In both cases, \emph{no symmetry is assumed.} In Section~\ref{sec:renorm} we construct a continuous real-valued function $\cc$ on $\cO$. It measures the component of the deviation from the self-similar solution in the only direction that grows as the collapse proceeds (apart from those corresponding to changes of coordinates and to shifts of the time and position of the singularity), scaled back to its size at the initial time. For $\sd'\in\tilde\cO$, we set $\hat\cc(\sd'):=\cc(\sd'|_{B_*})$.

\emph{The meaning of measure zero.} We use the term measure zero in the standard sense for infinite-dimensional spaces (Haar null sets; see Definition~\ref{def:null}). In each instance we state the space in which it is meant. There is a smooth, spherically symmetric pair $\hat\se$ of symmetric tensors, supported in $\{|x|<R_3\}$, such that $\hat\cc(\sd'+r\hat\se)=\hat\cc(\sd')+r$ holds whenever $\sd'$ and $\sd'+r\hat\se$ both belong to $\tilde\cO$. Hence every line in the direction of $\hat\se$ meets $\{\hat\cc=0\}$ in at most one point. It follows from this that $\{\hat\cc=0\}$ has measure zero. To be precise, by saying that a set of initial data has measure zero we mean that it has measure zero in the space of all pairs of smooth symmetric tensors (when the values in the far region are prescribed and fixed, in the space of all pairs with those values). A set contained in a set of measure zero is also said to have measure zero. The set $\tilde\cO$ does not have measure zero in the space of all pairs of smooth symmetric tensors (Corollary~\ref{cor:nofar}(v)), and $\hat\cO$ does not have measure zero in the space of all pairs equal to $\sd_{\rm r}$ for $|x|\ge R_3$ (because a nonempty open set does not have measure zero). In the language of probability: whatever probability distribution the initial data are chosen from, if we choose, independently of them, a number $r$ that takes any one value with probability 0, and add $r\hat\se$, then the probability that the resulting initial data satisfy $\hat\cc=0$ is 0 (Corollary~\ref{cor:nofar}(iv)).

\emph{Developments.} For $\sd'\in\tilde\cO$, let $M$ be the largest of the smooth solutions of the Einstein equations and the fluid equations that start from these data (the maximal globally hyperbolic development; below we call it the maximal development). For $\sd\in\cO$, we take a three-dimensional manifold $\Sigma'$ containing $B_*$ and smooth initial data on it that are equal to $\sd$ on $B_*$, and let $M$ be their maximal development. The data outside $B_*$ may then be arbitrary. The maximal development of $\sd_{\rm r}$ is called the \emph{reference solution}. In the range where the time coordinate $t$ of Section~\ref{subsec:reference} is close to 0, the reference solution is equal to the self-similar solution at every distance from the center (Proposition~\ref{prop:outer}(i)). The hypersurfaces of constant $t$ reach future null infinity. On the other hand, in a spherically symmetric solution there are no gravitational waves, and the influence of a change in the initial data does not travel, relative to the fluid, faster than the speed of sound. Therefore, although $\sd_{\rm r}$ differs in the far region from the data of the self-similar solution, the influence of this difference does not reach the range where $t$ is close to 0. For a subset $A$ of $M$, we write $J^+(A)$ for the causal future of $A$, and $D^+(A)$ for the future domain of dependence of $A$, that is, the region on the future side of $A$ that is determined by the data on $A$ alone. The \emph{chronological past} of a point is the set of all points from which a future-directed timelike curve, that is, the path of something slower than light, leads to the given point. The chronological past of a curve is the union of the chronological pasts of all points on it.

\emph{The ball $B_1$.} Let $B_1$ be the closed ball in $\Sigma$ on which $y\le0.23$. The ball $B_1$ is contained in the interior of $B_*$ and contains the inside of the past light cone $y=\Yc$.

\emph{Singularities.} Consider the causal geodesics in $M$ that cannot be extended any further to the future. We regard those among them that are not future complete, that is, those that end after a finite affine length, as geodesics that reach a singularity. This includes not only the case where the density or the curvature becomes infinite, but also the case where the solution loses its smoothness, as in a shock wave. We say that there is no singularity when all causal geodesics are future complete.

A \emph{closed trapped surface} is a compact, spacelike two-dimensional surface without boundary for which the expansions in the two future-directed null directions orthogonal to the surface are both negative everywhere. In other words, whichever of the two directions light is emitted in, the area of every part of the surface decreases.

\subsection{What is the corresponding singularity?}\label{subsec:corrintro}
\emph{Why a definition is needed.} The developments of different initial data are different spacetimes. Which part of the development of other initial data $\sd'$ corresponds to the naked singularity in the development of $\sd_{\rm r}$ cannot be decided by comparing coordinate values. We therefore match singularities not by position but by \emph{which data determine them}.

\emph{The sequence of shrinking balls.} In the development of $\sd_{\rm r}$, the naked singularity forms at the place where the surrounding matter gathers while contracting at a fixed rate. Whenever the time remaining until the density becomes infinite is shortened by a fixed ratio, the size of the contracting part also decreases by a fixed ratio. In the developments of other initial data, too, we follow this contracting place by one and the same procedure, which is as follows (the precise description is given in Section~\ref{subsec:corrdef}). We advance time by the amount that, in the reference solution, corresponds to shortening the remaining time by a fixed ratio. Each time we do so, we reduce the unit of length by a fixed ratio and choose the coordinates anew by a fixed rule. At the $i$-th step we take a ball $\mathfrak B_i$ of a fixed size as measured in the unit of that step. In the reference solution, $\mathfrak B_i$ is a ball slightly larger than the inside of the past light cone of the naked singularity. The ball $\mathfrak B_{i+1}$ is contained in the region determined by the data on $\mathfrak B_i$ alone, and the size of the balls decreases exponentially as $i$ increases.
\begin{itemize}[nosep]
\item If $\hat\cc(\sd')=0$, the deviation from the reference solution keeps getting smaller, and the procedure continues forever.
\item If $\hat\cc(\sd')\ne0$, the part of the deviation from the reference solution that grows from step to step exceeds, at some step, a small value fixed in advance. There we end the procedure. Inside the last ball, we take the part that corresponds, up to a small error, to the inside of the past light cone of the reference solution, and call this ball $B_{\rm e}$. As $\hat\cc(\sd')$ approaches 0, the number of steps tends to infinity and the size of $B_{\rm e}$ tends to 0.
\end{itemize}

\emph{The definition.} We consider the future-inextendible causal curves in $M$, that is, the paths of light, of fluid particles, and of observers. Suppose that such a curve has the following property: for \emph{every} ball obtained by the procedure (including $B_{\rm e}$ when $\hat\cc(\sd')\ne0$), the curve is contained, from some point on, in the region determined by the data on that ball alone. Then we say that the curve \emph{reaches the corresponding singularity}, that is, the singularity corresponding to the naked singularity of $\sd_{\rm r}$. When there is no such curve, we say that \emph{there is no corresponding singularity} (Definition~\ref{def:corr}). Figure~\ref{fig:balls} shows this schematically. In the development of $\sd_{\rm r}$ itself, the curves that reach the corresponding singularity are exactly the curves that reach the naked singularity (Lemma~\ref{lem:refpoint}).

\begin{figure}[t]\centering
\setlength{\unitlength}{1mm}
\begin{picture}(160,57)(0,0)
\put(0,0){\pdfdraw{q 0.93 g 11.34 36.85 m 117.35 36.85 l 11.34 142.87 l h f Q}}
\put(0,0){\pdfdraw{q 0.86 g 11.34 85.04 m 64.35 85.04 l 11.34 138.05 l h f Q}}
\put(0,0){\pdfdraw{q 0.79 g 11.34 109.13 m 37.84 109.13 l 11.34 135.64 l h f Q}}
\put(0,0){\pdfdraw{q 0.66 g 11.34 109.13 m 33.02 109.13 l 11.34 130.82 l h f Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 11.34 25.51 m 11.34 153.07 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 11.34 36.85 m 117.35 36.85 l S Q}}
\put(42.2,13.0){\makebox(0,0)[l]{\small $\mathfrak B_{0}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 11.34 85.04 m 64.35 85.04 l S Q}}
\put(23.5,30.0){\makebox(0,0)[l]{\small $\mathfrak B_{1}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 11.34 109.13 m 37.84 109.13 l S Q}}
\put(14.2,38.5){\makebox(0,0)[l]{\small $\mathfrak B_{2}$}}
\put(0,0){\pdfdraw{q 0.00 G 2.60 w 1 j 1 J 11.34 109.13 m 33.02 109.13 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.40 w 1 j 1 J 31.32 111.12 m 48.19 123.31 l S Q}}
\put(17.4,44.3){\makebox(0,0)[l]{\small $B_{\rm e}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.70 w 1 j 1 J 28.35 28.35 m 26.08 48.19 l 23.81 79.37 l 21.54 109.13 l 22.39 128.98 l 27.21 153.07 l S Q}}
\put(12.0,52.6){\makebox(0,0)[l]{\small goes out}}
\put(22.0,3.0){\makebox(0,0)[c]{\small (a) $\hat\cc(\sd')<0$}}
\put(0,0){\pdfdraw{q 0.93 g 161.57 36.85 m 267.59 36.85 l 166.39 138.05 l 161.57 133.23 l h f Q}}
\put(0,0){\pdfdraw{q 0.86 g 161.57 85.04 m 214.58 85.04 l 163.98 135.64 l 161.57 133.23 l h f Q}}
\put(0,0){\pdfdraw{q 0.79 g 161.57 109.13 m 188.08 109.13 l 162.78 134.43 l 161.57 133.23 l h f Q}}
\put(0,0){\pdfdraw{q 0.72 g 161.57 121.18 m 174.83 121.18 l 162.18 133.83 l 161.57 133.23 l h f Q}}
\put(0,0){\pdfdraw{q 0.65 g 161.57 127.20 m 168.20 127.20 l 161.88 133.53 l 161.57 133.23 l h f Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 161.57 25.51 m 161.57 133.23 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 161.57 36.85 m 267.59 36.85 l S Q}}
\put(95.2,13.0){\makebox(0,0)[l]{\small $\mathfrak B_{0}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 161.57 85.04 m 214.58 85.04 l S Q}}
\put(76.5,30.0){\makebox(0,0)[l]{\small $\mathfrak B_{1}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 161.57 109.13 m 188.08 109.13 l S Q}}
\put(67.1,38.5){\makebox(0,0)[l]{\small $\mathfrak B_{2}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 161.57 121.18 m 174.83 121.18 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 161.57 127.20 m 168.20 127.20 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 161.57 130.22 m 164.89 130.22 l S Q}}
\put(0,0){\pdfdraw{q 0 g 164.13 133.23 m 164.04 133.89 l 163.78 134.50 l 163.38 135.03 l 162.85 135.44 l 162.24 135.69 l 161.57 135.78 l 160.91 135.69 l 160.30 135.44 l 159.77 135.03 l 159.37 134.50 l 159.11 133.89 l 159.02 133.23 l 159.11 132.57 l 159.37 131.95 l 159.77 131.42 l 160.30 131.02 l 160.91 130.76 l 161.57 130.68 l 162.24 130.76 l 162.85 131.02 l 163.38 131.42 l 163.78 131.95 l 164.04 132.57 l h f Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.70 w 1 j 1 J 187.09 28.35 m 183.12 48.19 l 175.46 79.37 l 169.23 102.05 l 165.26 119.06 l 162.43 130.39 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.40 w 1 j 1 J 163.84 134.93 m 172.91 145.70 l S Q}}
\put(61.4,52.6){\makebox(0,0)[l]{\small corresponding singularity}}
\put(61.4,48.6){\makebox(0,0)[l]{\small (naked)}}
\put(75.0,3.0){\makebox(0,0)[c]{\small (b) $\hat\cc(\sd')=0$}}
\put(0,0){\pdfdraw{q 0.93 g 317.48 36.85 m 423.50 36.85 l 317.48 142.87 l h f Q}}
\put(0,0){\pdfdraw{q 0.86 g 317.48 85.04 m 370.49 85.04 l 317.48 138.05 l h f Q}}
\put(0,0){\pdfdraw{q 0.79 g 317.48 109.13 m 343.98 109.13 l 317.48 135.64 l h f Q}}
\put(0,0){\pdfdraw{q 0.66 g 317.48 109.13 m 341.09 109.13 l 317.48 132.75 l h f Q}}
\put(0,0){\pdfdraw{q 0.45 g 317.48 116.50 m 321.45 116.50 l 327.97 122.26 l 342.99 137.28 l 337.32 141.82 l 333.35 139.27 l 329.39 142.10 l 325.42 139.55 l 321.45 141.82 l 317.48 142.95 l h f Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.50 w 1 j 1 J 317.48 116.50 m 321.45 116.50 l 327.97 122.26 l S Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 317.48 25.51 m 317.48 146.27 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 317.48 36.85 m 423.50 36.85 l S Q}}
\put(150.2,13.0){\makebox(0,0)[l]{\small $\mathfrak B_{0}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 317.48 85.04 m 370.49 85.04 l S Q}}
\put(131.5,30.0){\makebox(0,0)[l]{\small $\mathfrak B_{1}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.90 w 1 j 1 J 317.48 109.13 m 343.98 109.13 l S Q}}
\put(122.1,38.5){\makebox(0,0)[l]{\small $\mathfrak B_{2}$}}
\put(0,0){\pdfdraw{q 0.00 G 2.60 w 1 j 1 J 317.48 109.13 m 341.09 109.13 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.40 w 1 j 1 J 340.53 111.12 m 354.33 119.34 l S Q}}
\put(125.4,42.7){\makebox(0,0)[l]{\small $B_{\rm e}$}}
\put(0,0){\pdfdraw{q 0.00 G 0.70 w 1 j 1 J 334.49 28.35 m 332.22 48.19 l 329.39 79.37 l 325.98 109.13 l 323.15 121.04 l 321.73 137.85 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.40 w 1 j 1 J 330.52 134.45 m 344.69 142.87 l S Q}}
\put(122.0,51.6){\makebox(0,0)[l]{\small future of a ball bounded}}
\put(122.0,47.6){\makebox(0,0)[l]{\small by a trapped surface}}
\put(130.0,3.0){\makebox(0,0)[c]{\small (c) $\hat\cc(\sd')>0$}}
\end{picture}
\caption{The sequence of shrinking balls and the corresponding singularity (schematic). The vertical dotted line is the center, the future is upward, and light travels at an angle of $45^\circ$. The horizontal lines are the balls $\mathfrak B_0,\mathfrak B_1,\mathfrak B_2,\dots$, and the gray region above each of them is the region determined by the data on that ball alone. The ball $B_{\rm e}$ is a part of the last ball and is drawn as the thickest line. The thin curves represent the paths of fluid particles and the like. (a) The sequence of balls ends with $B_{\rm e}$. Every path leaves the region determined by the data on $B_{\rm e}$ alone, so there is no corresponding singularity. (b) The sequence of balls continues forever. The paths that, for all of the balls, are contained from some point on in the region determined by the data on the ball alone reach a single point (the black dot). (c) The sequence of balls ends with $B_{\rm e}$. The paths that stay in the region determined by the data on $B_{\rm e}$ alone, if there are any, all enter the future of a ball bounded by a closed trapped surface (dark gray). The gray region in (b) ends at the light emitted from the black dot. The thick line at the lower edge of the dark gray region in (c) is the ball bounded by the closed trapped surface, and the jagged line at its upper edge represents schematically that the smooth solution ends somewhere.}\label{fig:balls}
\end{figure}

We make three remarks on this definition. First, the later the ball, the smaller the region determined by the data on it alone. Hence, when $\hat\cc(\sd')\ne0$, the condition is the same as requiring it only for the smallest ball $B_{\rm e}$. In this case, the corresponding singularity is not necessarily a single point; the term refers to all of the singularities that lie in the region determined by the data on $B_{\rm e}$ alone. Second, the curves need not be geodesics, and we do not require their length to be finite either. We thus consider a wider class of curves than the ``geodesics that reach a singularity'' of Section~\ref{subsec:result}, and the statements ``there is no corresponding singularity'' and ``it is hidden'' become correspondingly stronger. Third, singularities that form at places also influenced by the data outside $B_{\rm e}$ are not included in the corresponding singularity (Section~\ref{subsec:limits}(i)).

\emph{Visibility from infinity.} A future null infinity is a null boundary that appears on the future side when the metric of the spacetime is shrunk by multiplying it by a positive function. We require that, for every compact part of the initial hypersurface, an early part of each null curve that generates this boundary is not reached by the influence of that compact part (the usual future null infinity, which starts from spatial infinity, satisfies this). We do not require the boundary to be future complete (Definition~\ref{def:scri}). We say that a point of the spacetime is \emph{visible} from future null infinity if there is a future-directed causal curve from that point that reaches future null infinity. We say that the corresponding singularity is \emph{naked} if the spacetime has a future null infinity and there is a curve reaching the corresponding singularity all of whose points are visible from future null infinity. We say that the corresponding singularity is \emph{hidden} if, for every future null infinity and for every curve reaching the corresponding singularity, the curve has a point beyond which none of its points is visible from that future null infinity. This is the same as not being naked (Definition~\ref{def:naked}). The case in which no curve reaches the corresponding singularity is also included in this wording. We do not prove that such a curve actually exists when $\hat\cc(\sd')>0$ (Section~\ref{subsec:limits}(ii)).

\emph{Comparing the same fluid particle.} Another, simpler way of comparing is to compare, for two sets of initial data, the outcomes for the fluid particles emanating from the same point of $\Sigma=\R^3$. The data with which we compare $\sd'$ are not $\sd_{\rm r}$ but the initial data $\sd'_0$ obtained by shifting $\sd'$ only in the one fixed direction $\hat\se$ so that $\hat\cc=0$. The data $\sd'_0$ are determined by $\sd'$, and in general they are not spherically symmetric. Comparing these two leads to the same conclusion (Theorem~\ref{thm:particlemain}).

\subsection{The main theorem}\label{subsec:theorem}
\begin{theorem}[Main theorem]\label{thm:corrmain}
Take the integer $m$ and $R_\sharp$ large, and the number $\eps_0>0$ small. In (1) to (3), let $\sd'\in\hat\cO$, and let $M$ be its maximal development.
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{If $\hat\cc(\sd')=0$, the corresponding singularity is a single point, and it is naked.} That is, there are curves that reach the corresponding singularity, and their chronological pasts are all equal. Along every such curve, the density of the fluid becomes infinite, and the length from any point of the curve to its end is finite. All points to the future of $\Sigma$ are visible from future null infinity.
\item \emph{If $\hat\cc(\sd')<0$, there is no corresponding singularity.} In fact, there is no singularity at all anywhere to the future of $\Sigma$.
\item \emph{If $\hat\cc(\sd')>0$, the corresponding singularity is hidden.} That is, every curve that reaches the corresponding singularity, if there is any, is contained from some point on in the future of a ball bounded by a closed trapped surface, and the points there are not visible from any future null infinity. The spacetime $M$ does have a future null infinity. Moreover, in the future of this ball there is at least one light ray that reaches a singularity (a null geodesic that is not future complete).
\item \emph{Consequently, the set of all initial data $\sd'\in\hat\cO$ for which the corresponding singularity is naked is equal to the set of all data in $\hat\cO$ with $\hat\cc=0$, and it has measure zero in the space of all smooth initial data equal to $\sd_{\rm r}$ for $|x|\ge R_3$.} It is a closed subset of $\hat\cO$ without interior points, and it meets every line in the direction of $\hat\se$ in at most one point.
\item \emph{The statement on measure zero holds even if no condition is imposed outside $B_*$.} That is, the set of all initial data belonging to $\tilde\cO$ for which the corresponding singularity is naked is contained in the set of all data in $\tilde\cO$ with $\hat\cc=0$. The latter set has measure zero in the space of all pairs of smooth symmetric tensors on $\R^3$, and it meets every line in the direction of $\hat\se$ in at most one point. Moreover, the same holds no matter how the data in the far region are prescribed and fixed. That is, take any element of $\tilde\cO$ and any radius not smaller than $R_3$. In the space of all smooth pairs that are equal to the chosen element outside this radius, $\tilde\cO$ determines a nonempty open set, and the set of all data with $\hat\cc=0$ has measure zero.
\end{enumerate}
\end{theorem}
That the corresponding singularity is a single point is meant in the standard sense, in which an end point of the spacetime is represented by the chronological past of the curves going to it (Proposition~\ref{prop:onepoint}). Theorem~\ref{thm:corrmain} is proved in Section~\ref{subsec:corrproof}, from Theorem~\ref{thm:corr}, Corollary~\ref{cor:nofar}, and the results of Part~III. Statement (5) holds because, when $\hat\cc\ne0$, the data on $B_*$ alone already tell us that there is no corresponding singularity or that it is hidden. The conditions outside $B_*$, namely, that the data are equal to $\sd_{\rm r}$ for $|x|\ge R_3$ and close to $\sd_{\rm r}$ on the whole of $|x|\le R_3$, are used for the following three facts: that the corresponding singularity is indeed visible from infinity when $\hat\cc=0$, that there is no singularity anywhere to the future of $\Sigma$ when $\hat\cc<0$, and that $M$ does have a future null infinity when $\hat\cc>0$.

\begin{theorem}[Outcome for the same fluid particle]\label{thm:particlemain}
Take $m$ and $R_\sharp$ large, and $\eps_0$ small. Let $\sd'_0\in\hat\cO$ satisfy $\hat\cc(\sd'_0)=0$, and let $r\ne0$ be a number such that $\sd':=\sd'_0+r\hat\se\in\hat\cO$.
\begin{enumerate}[label=(\arabic*),nosep]
\item In the maximal development of $\sd'_0$, there is exactly one fluid particle that reaches the corresponding singularity. Let $x_*$ be the point at which it passes through $\Sigma$. Along the world line of this particle, the density becomes infinite within a finite proper time. All points of the world line to the future of $\Sigma$ are visible from future null infinity.
\item If $r>0$, then in the maximal development of $\sd'$ the fluid particle emanating from the same point $x_*$ passes through a ball bounded by a closed trapped surface. No point of its world line after that is visible from any future null infinity.
\item If $r<0$, then in the maximal development of $\sd'$ the density is bounded along the world line of the fluid particle emanating from the same point $x_*$, and there is no singularity anywhere to the future of $\Sigma$.
\end{enumerate}
\end{theorem}
Here $\hat\cc(\sd')=r$. If $\sd'$ is taken from the set $\hat\cO$ with $\eps_0$ replaced by a constant fraction of itself, then for every $\sd'$ with $\hat\cc(\sd')\ne0$ there are data $\sd'_0:=\sd'-\hat\cc(\sd')\hat\se$ with which it can be compared. When $\sd'_0=\sd_{\rm r}$, the point $x_*$ is the center of symmetry. Theorem~\ref{thm:particlemain} is proved in a more general form in Section~\ref{subsec:particle} (Theorem~\ref{thm:particle}). There, the deviation from $\sd'_0$ to $\sd'$ need not be in the direction of $\hat\se$, but we assume that its size is at most a fixed constant multiple of $|\hat\cc(\sd')|$, that is, we exclude deviations that run almost along the set $\{\hat\cc=0\}$.

The two theorems express the following. Among the initial data near $\sd_{\rm r}$, the singularity corresponding to the naked singularity of $\sd_{\rm r}$ is naked only when one number, $\hat\cc(\sd')$, is exactly 0. If this number deviates from 0 even slightly, then, with or without symmetry, the corresponding singularity either disappears or, if there is one at all, is hidden behind a trapped surface.

The distinction between the three cases depends neither on the choice of the balls $\mathfrak B_i$ nor on the coordinates. Let $\sd'\in\hat\cO$. The condition $\hat\cc(\sd')>0$ is equivalent to the existence of a closed trapped surface to the future of $\Sigma$. The condition $\hat\cc(\sd')=0$ is equivalent to there being no closed trapped surface to the future of $\Sigma$ and the density being unbounded. The condition $\hat\cc(\sd')<0$ is equivalent to there being no closed trapped surface to the future of $\Sigma$ and the density being bounded (Corollary~\ref{cor:intrinsic}). When $\hat\cc(\sd')=0$, the corresponding singularity itself is also determined independently of the choices (Proposition~\ref{prop:canonical}). When $\hat\cc(\sd')>0$, what the corresponding singularity refers to may depend on the choice of the balls (Section~\ref{subsec:limits}(ii)).

Stated in terms of what happens to the future of $\Sigma$, the results of this paper can be summarized as follows.
\begin{center}\small
\begin{tabular}{@{}p{31mm}p{46mm}p{70mm}@{}}\toprule
Initial data $\sd'\in\hat\cO$ & The corresponding singularity & Apart from the corresponding singularity\\\midrule
The open set where $\hat\cc(\sd')<0$ & There is none & No singularity and no closed trapped surface forms. Future null infinity is complete (Theorem~\ref{thm:mainglobal}(1))\\\addlinespace
The set of measure zero where $\hat\cc(\sd')=0$ & It is a single point and is naked (visible from infinity) & No closed trapped surface forms. All points of $M$ to the future of $\Sigma$ are visible from future null infinity. Every geodesic that reaches a singularity either reaches the corresponding singularity or ends at a place reached by its influence (Section~\ref{subsec:limits}(iii))\\\addlinespace
The open set where $\hat\cc(\sd')>0$ & It is hidden (if there is one, it lies in the future of a ball bounded by a closed trapped surface and is not visible from any future null infinity; we do not prove that there actually is one) & A closed trapped surface forms, and in the future of the ball bounded by the trapped surface there is at least one light ray that reaches a singularity. There is no singularity in the part outside the future of the small ball $B_{\rm e}$ at the center (Theorem~\ref{thm:mainglobal}(3)). We do not prove that no singularity forms in the part of the future of $B_{\rm e}$ that is neither determined by the data on $B_{\rm e}$ alone nor contained in the future of the ball bounded by the trapped surface\\\bottomrule
\end{tabular}
\end{center}
Figure~\ref{fig:far} shows this schematically.

\begin{figure}[t]\centering
\setlength{\unitlength}{1mm}
\begin{picture}(160,58)(0,0)
\put(0,0){\pdfdraw{q 0.88 g 11.34 28.35 m 16.30 28.36 l 21.26 28.39 l 26.22 28.44 l 31.18 28.50 l 36.14 28.59 l 41.10 28.70 l 46.06 28.83 l 51.02 28.98 l 55.98 29.14 l 60.94 29.33 l 65.91 29.54 l 70.87 29.76 l 75.83 30.01 l 80.79 30.28 l 85.75 30.56 l 90.71 30.87 l 95.67 31.19 l 100.63 31.54 l 105.59 31.90 l 110.55 32.28 l 115.51 32.69 l 120.47 33.11 l 125.43 33.55 l 130.39 34.02 l 11.34 153.07 l h f Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 11.34 28.35 m 11.34 153.07 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.00 w 1 j 1 J 11.34 28.35 m 16.30 28.36 l 21.26 28.39 l 26.22 28.44 l 31.18 28.50 l 36.14 28.59 l 41.10 28.70 l 46.06 28.83 l 51.02 28.98 l 55.98 29.14 l 60.94 29.33 l 65.91 29.54 l 70.87 29.76 l 75.83 30.01 l 80.79 30.28 l 85.75 30.56 l 90.71 30.87 l 95.67 31.19 l 100.63 31.54 l 105.59 31.90 l 110.55 32.28 l 115.51 32.69 l 120.47 33.11 l 125.43 33.55 l 130.39 34.02 l S Q}}
\put(27.1,7.8){\makebox(0,0)[c]{\small $\Sigma$}}
\put(0,0){\pdfdraw{q 0.00 G 0.80 w 1 j 1 J 130.39 34.02 m 11.34 153.07 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.60 w 1 j 1 J 11.34 43.94 m 19.84 44.50 l S Q}}
\put(8.0,15.4){\makebox(0,0)[l]{\small $B_{\rm e}$}}
\put(4.2,56.0){\makebox(0,0)[c]{\small $i^+$}}
\put(28.7,32.3){\makebox(0,0)[l]{\small $\Scri^+$}}
\put(13.8,29.0){\makebox(0,0)[c]{\small\shortstack{no\\[-1pt]singularity}}}
\put(24.0,3.0){\makebox(0,0)[c]{\small (a) $\hat\cc(\sd')<0$}}
\put(0,0){\pdfdraw{q 0.88 g 164.41 28.35 m 169.37 28.36 l 174.33 28.39 l 179.29 28.44 l 184.25 28.50 l 189.21 28.59 l 194.17 28.70 l 199.13 28.83 l 204.09 28.98 l 209.06 29.14 l 214.02 29.33 l 218.98 29.54 l 223.94 29.76 l 228.90 30.01 l 233.86 30.28 l 238.82 30.56 l 243.78 30.87 l 248.74 31.19 l 253.70 31.54 l 258.66 31.90 l 263.62 32.28 l 268.58 32.69 l 273.54 33.11 l 278.50 33.55 l 283.46 34.02 l 202.68 114.80 l 164.41 76.54 l h f Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 164.41 28.35 m 164.41 76.54 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.00 w 1 j 1 J 164.41 28.35 m 169.37 28.36 l 174.33 28.39 l 179.29 28.44 l 184.25 28.50 l 189.21 28.59 l 194.17 28.70 l 199.13 28.83 l 204.09 28.98 l 209.06 29.14 l 214.02 29.33 l 218.98 29.54 l 223.94 29.76 l 228.90 30.01 l 233.86 30.28 l 238.82 30.56 l 243.78 30.87 l 248.74 31.19 l 253.70 31.54 l 258.66 31.90 l 263.62 32.28 l 268.58 32.69 l 273.54 33.11 l 278.50 33.55 l 283.46 34.02 l S Q}}
\put(81.1,7.8){\makebox(0,0)[c]{\small $\Sigma$}}
\put(0,0){\pdfdraw{q 0.00 G 0.80 w 1 j 1 J 283.46 34.02 m 202.68 114.80 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 166.11 78.24 m 201.54 113.67 l S Q}}
\put(0,0){\pdfdraw{q 0 g 201.54 113.67 m 196.82 111.75 l 199.63 108.94 l h f Q}}
\put(0,0){\pdfdraw{q 0 g 166.96 76.54 m 166.87 77.20 l 166.62 77.81 l 166.21 78.34 l 165.69 78.74 l 165.07 79.00 l 164.41 79.09 l 163.75 79.00 l 163.13 78.74 l 162.61 78.34 l 162.20 77.81 l 161.95 77.20 l 161.86 76.54 l 161.95 75.88 l 162.20 75.26 l 162.61 74.73 l 163.13 74.33 l 163.75 74.07 l 164.41 73.98 l 165.07 74.07 l 165.69 74.33 l 166.21 74.73 l 166.62 75.26 l 166.87 75.88 l h f Q}}
\put(82.7,32.3){\makebox(0,0)[l]{\small $\Scri^+$}}
\put(60.0,23.4){\makebox(0,0)[l]{\small corresponding}}
\put(60.0,19.2){\makebox(0,0)[l]{\small singularity}}
\put(60.0,15.0){\makebox(0,0)[l]{\small (naked)}}
\put(60.5,34.6){\makebox(0,0)[c]{\small light}}
\put(78.0,3.0){\makebox(0,0)[c]{\small (b) $\hat\cc(\sd')=0$}}
\put(0,0){\pdfdraw{q 0.88 g 328.82 28.35 m 333.78 28.36 l 338.74 28.39 l 343.70 28.44 l 348.66 28.50 l 353.62 28.59 l 358.58 28.70 l 363.54 28.83 l 368.50 28.98 l 373.46 29.14 l 378.43 29.33 l 383.39 29.54 l 388.35 29.76 l 393.31 30.01 l 398.27 30.28 l 403.23 30.56 l 408.19 30.87 l 413.15 31.19 l 418.11 31.54 l 423.07 31.90 l 428.03 32.28 l 432.99 32.69 l 437.95 33.11 l 442.91 33.55 l 447.87 34.02 l 396.28 85.61 l 354.33 43.65 l 328.82 43.09 l h f Q}}
\put(0,0){\pdfdraw{q 0.88 g 328.82 43.09 m 354.33 43.65 l 339.02 58.96 l 334.49 55.56 l 328.82 55.56 l h f Q}}
\put(0,0){\pdfdraw{q 0.58 g 328.82 55.56 m 334.49 55.56 l 339.02 58.96 l 360.00 79.94 l 354.90 85.61 l 349.80 82.77 l 344.69 85.89 l 339.59 83.06 l 334.20 85.61 l 328.82 83.34 l h f Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.50 w 1 j 1 J 328.82 55.56 m 334.49 55.56 l 339.02 58.96 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.50 w 1 j 1 J 339.02 58.96 m 360.00 79.94 l S Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 328.82 28.35 m 328.82 83.34 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.00 w 1 j 1 J 328.82 28.35 m 333.78 28.36 l 338.74 28.39 l 343.70 28.44 l 348.66 28.50 l 353.62 28.59 l 358.58 28.70 l 363.54 28.83 l 368.50 28.98 l 373.46 29.14 l 378.43 29.33 l 383.39 29.54 l 388.35 29.76 l 393.31 30.01 l 398.27 30.28 l 403.23 30.56 l 408.19 30.87 l 413.15 31.19 l 418.11 31.54 l 423.07 31.90 l 428.03 32.28 l 432.99 32.69 l 437.95 33.11 l 442.91 33.55 l 447.87 34.02 l S Q}}
\put(139.1,7.8){\makebox(0,0)[c]{\small $\Sigma$}}
\put(0,0){\pdfdraw{q 0.00 G 1.60 w 1 j 1 J 328.82 43.09 m 354.33 43.65 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 354.33 43.65 m 339.02 58.96 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 354.33 43.65 m 396.28 85.61 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.80 w 1 j 1 J 447.87 34.02 m 396.28 85.61 l S Q}}
\put(0,0){\pdfdraw{q [3 2] 0 d 0.00 G 0.50 w 1 j 1 J 396.28 85.61 m 362.15 119.74 l S Q}}
\put(125.8,14.6){\makebox(0,0)[l]{\small $B_{\rm e}$}}
\put(147.0,26.0){\makebox(0,0)[l]{\small $\Scri^+$}}
\put(129.6,26.8){\makebox(0,0)[c]{\small ?}}
\put(139.8,16.6){\makebox(0,0)[c]{\small\shortstack{no\\[-1pt]singularity}}}
\put(114.4,31.4){\makebox(0,0)[r]{\small corresponding}}
\put(114.4,27.2){\makebox(0,0)[r]{\small singularity}}
\put(114.4,23.0){\makebox(0,0)[r]{\small (hidden,}}
\put(114.4,18.8){\makebox(0,0)[r]{\small if it exists)}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 325.42 71.43 m 335.62 71.43 l S Q}}
\put(0,0){\pdfdraw{q 0 g 335.62 71.43 m 331.71 73.09 l 331.71 69.78 l h f Q}}
\put(136.0,3.0){\makebox(0,0)[c]{\small (c) $\hat\cc(\sd')>0$}}
\end{picture}
\caption{The content of Theorem~\ref{thm:corrmain} and Theorem~\ref{thm:mainglobal} (schematic). The vertical dotted line is the center, the future is upward, and light travels at an angle of $45^\circ$. $\Sigma$ is the initial hypersurface, $\Scri^+$ is future null infinity, and the thick horizontal line labeled $B_{\rm e}$ is the small ball at the center of the collapse. (a) There is no singularity anywhere to the future of $\Sigma$. The point $i^+$ represents the end point in the far future. (b) The black dot is the corresponding singularity, where the density becomes infinite. The gray region represents the part before the influence of this singularity arrives. From every point of the gray region there is a path, of light or of something slower than light, that reaches future null infinity. (c) The part above the light emitted from the edge of $B_{\rm e}$ is the future of $B_{\rm e}$. There is no singularity in the light gray region. The darkest gray region is the future of the ball bounded by a closed trapped surface (the thick line at the lower edge of that region). All curves that reach the corresponding singularity, if there are any, enter this region, and the region is not visible from infinity. The jagged line at the upper edge represents schematically that the smooth solution ends somewhere; we prove nothing about its shape. We do not prove that no other singularity forms in the white region marked ``?''. The dashed line represents the later part of future null infinity, about which we prove nothing. The place where it starts in the figure is only schematic: our construction also contains a short part of future null infinity after the influence of $B_{\rm e}$ has arrived.}\label{fig:far}
\end{figure}

\subsection{A theorem on the whole region to the future of $\Sigma$}\label{subsec:theorem2}
The absence of any singularity stated in Theorem~\ref{thm:corrmain}(2) follows from (1) of the next theorem. Statements (2) and (3) concern the region out to future null infinity. In Section~\ref{sec:visible}, in order to show that the spacetime has a future null infinity, we use the estimates by which (2) and (3) are proved (Section~\ref{sec:far}).

\begin{theorem}\label{thm:mainglobal}
Take the integer $m$ and $R_\sharp$ large, and the number $\eps_0>0$ small. Let $\sd'\in\hat\cO$, and let $M$ be its maximal development.
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{If $\hat\cc(\sd')<0$, there is no singularity anywhere to the future of $\Sigma$.} On $J^+(\Sigma)$, the density of the fluid and all scalar quantities formed (without differentiation) from the curvature tensor by products and contractions are bounded. All future-inextendible causal geodesics in $J^+(\Sigma)$ are future complete. There is no closed trapped surface in $J^+(\Sigma)$. Future null infinity is complete in the sense of Definition~\ref{I:def:scri}.
\item \emph{If $\hat\cc(\sd')=0$, places of arbitrarily large density are visible from infinity.} Along the world line of a certain fluid particle passing near the center, the density becomes infinite. From every point of this world line to the future of $\Sigma$ there emanates a future complete null geodesic that reaches future null infinity.
\item \emph{If $\hat\cc(\sd')>0$, all singularities lie in the future of the small ball $B_{\rm e}$ at the center of the collapse.} On $J^+(\Sigma)\setminus J^+(B_{\rm e})$, the density and the scalar quantities described in (1) are all bounded, and all future-inextendible causal geodesics that do not enter $J^+(B_{\rm e})$ are future complete.
\item The sets $\{\hat\cc<0\}$ and $\{\hat\cc>0\}$ are open subsets of $\hat\cO$. The set $\{\hat\cc=0\}$ is a closed subset of $\hat\cO$ without interior points, and it has measure zero in the space of all smooth initial data equal to $\sd_{\rm r}$ for $|x|\ge R_3$. The initial data $\sd_{\rm r}$, which produce a naked singularity visible from infinity, belong to $\{\hat\cc=0\}$, and every neighborhood of $\sd_{\rm r}$ in $\hat\cO$ intersects both $\{\hat\cc<0\}$ and $\{\hat\cc>0\}$.
\end{enumerate}
\end{theorem}
The definition of completeness used in (1) does not attach a boundary to $M$. Instead, it takes a large bounded region of the initial hypersurface and is stated in terms of the length of the null geodesics that generate the future edge of the region determined by the data on it alone. It is thus phrased differently from the future null infinity of Section~\ref{subsec:corrintro}, which is a boundary. Statement (1) is proved as Theorem~\ref{thm:global} and Corollary~\ref{cor:notrapped}, and (2) and (3) are proved as Theorem~\ref{thm:far}. Statement (4) follows from Theorem~\ref{II:thm:main}(1) and Lemma~\ref{lem:extend}. When $\hat\cc(\sd')>0$, too, if $\hat\cc(\sd')$ is close to 0, then, before the trapped surface forms, there are places where the curvature is very large and which are visible from infinity (Corollary~\ref{cor:largevis}). However large a factor is prescribed, there is a nonempty open subset of $\hat\cO$ such that, for all initial data in it, a curvature larger than this factor times its maximum on $\Sigma$ is visible from infinity.

In particular, arbitrarily close to the initial data $\sd_{\rm r}$, which produce a naked singularity visible from infinity, there is a nonempty open subset of $\hat\cO$, consisting of initial data without any symmetry assumption, such that in the gravitational collapse of any initial data belonging to it no singularity of any kind forms anywhere to the future of $\Sigma$.

\subsection{What is not proved in this paper}\label{subsec:limits}
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{The main theorem is about the corresponding singularity.} When $\hat\cc(\sd')>0$, we have not investigated whether other singularities form in the part of the future of $B_{\rm e}$ that is neither determined by the data on $B_{\rm e}$ alone nor contained in the future of the ball bounded by the trapped surface (the part marked ``?'' in Figure~\ref{fig:far}(c)). Hence we cannot say, for the whole of $\hat\cO$, that ``naked singularities visible from infinity, of whatever kind, form only from a measure-zero set of initial data''. To say this, one would need what amounts to a proof that the exterior of a small, newly formed black hole, together with the fluid flowing into it, is stable for all time. If we restrict ourselves to initial data $\sd'\in\hat\cO$ with $\hat\cc(\sd')\le0$, then naked singularities visible from infinity, of whatever kind, that form to the future of $\Sigma$ form only from the measure-zero set $\{\hat\cc=0\}$.
\item \emph{When $\hat\cc(\sd')>0$, we do not prove that there is at least one curve that reaches the corresponding singularity.} We prove that in the future of the ball bounded by the trapped surface there is at least one null geodesic that is not future complete, but we do not prove that it stays in the region determined by the data on $B_{\rm e}$ alone. Supposing that there is a curve reaching the corresponding singularity, we do not establish whether its length up to the end is finite, or whether the density becomes infinite along it. What we prove is that all such curves, if there are any, are hidden. We also do not establish whether the fluid particle of Theorem~\ref{thm:particlemain}(2), after passing through the ball bounded by the trapped surface, reaches a singularity within a finite proper time. Nor do we establish whether future null infinity is future complete. When $\hat\cc(\sd')>0$, the corresponding singularity refers to all of the singularities that lie in the region determined by the data on the small ball $B_{\rm e}$ alone. The ball $B_{\rm e}$ depends on the details of the procedure that produces the sequence of balls (the amount of time advanced in one step and the choice of the coordinates), so what the term refers to may also depend on them. The conclusion that it is hidden holds for every choice (with the constants taken according to the choice; Section~\ref{subsec:corrrem}).
\item \emph{When $\hat\cc(\sd')=0$, we do not treat the light cone emanating from the corresponding singularity or what lies beyond it.} In this case, besides the curves that reach the corresponding singularity, $M$ contains future-inextendible timelike curves of finite length along which the density is bounded (Corollary~\ref{cor:innerball}(iii)). In the development of $\sd_{\rm r}$, the timelike curves that reach the light cone emanating from the singularity at a point other than the singularity itself are of this type (Theorem~\ref{thm:reference}(6)); there are also light rays that reach this light cone at such points. We include none of these among the curves that reach the corresponding singularity. However, every future-inextendible causal curve to the future of $\Sigma$, whether or not it is a geodesic, either goes out to infinity, or reaches the corresponding singularity, or ends at a place reached by the influence of the corresponding singularity (Proposition~\ref{prop:canonical}(i)). What happens beyond the light cone emanating from the corresponding singularity is not determined by the initial data alone. Moreover, that future null infinity is not future complete is known for $\sd_{\rm r}$ (Theorem~\ref{thm:reference}(4)), but we do not prove it for initial data without symmetry with $\hat\cc=0$.
\item \emph{The reference is one spherically symmetric solution.} The main theorem is not a theorem about all naked singularities that form at the center in the spherically symmetric collapse of a radiation fluid. We have not determined the value of $\eps_0$. The order $m$ of the derivatives in which the closeness of initial data is measured is large (judging from the orders of the derivatives used in the proof, it is roughly 700 or more; we have not determined its value). This paper does not exclude the possibility that naked singularities form from some other open set of initial data. The same is true of other kinds of matter and of vacuum (for vacuum, see the claim described in Section~\ref{subsec:vacuumclaim}).
\item \emph{The reference initial data are not a static cloud.} In $\sd_{\rm r}$, the part close to the center is contracting, but the outer part is moving rapidly outward. The velocity of the fluid relative to observers moving perpendicularly to $\Sigma$ is between 0.669 and 0.680 times the speed of light in the far region, and about 0.9 times the speed of light in most of the wide range inside it where the data are equal to those of the self-similar solution.
\item \emph{The conditions in the far region.} In (1) to (4) of Theorem~\ref{thm:corrmain}, in Theorem~\ref{thm:particlemain}, and in Theorem~\ref{thm:mainglobal}, the initial data are assumed to be equal to $\sd_{\rm r}$ for $|x|\ge R_3$ and close to $\sd_{\rm r}$ on the whole of $|x|\le R_3$. The open sets in these theorems are open in the space of all such initial data, not in the space of all asymptotically flat initial data. Theorem~\ref{thm:corrmain}(5), which imposes no condition in the far region, states only that the corresponding singularity can be naked only if $\hat\cc(\sd')=0$, and that the set of all data in $\tilde\cO$ with $\hat\cc=0$ has measure zero. Moreover, for initial data belonging to $\hat\cO$, the fluid fills the whole space. We do not treat initial data in which a body of fluid of finite size is surrounded by vacuum. We have not investigated the past side of $\Sigma$ for any initial data.
\item \emph{The main theorem is not a proof of the weak cosmic censorship conjecture.} This conjecture says that, in the gravitational collapse of suitable matter from generic initial data, singularities are not visible from infinity. Its usual mathematical formulation \cite{Chr99b} requires future null infinity to be future complete. In this paper, for $\sd'\in\hat\cO$, we prove this when $\hat\cc(\sd')<0$, but we do not prove it when $\hat\cc(\sd')>0$. Moreover, the main theorem is only about the corresponding singularity near one spherically symmetric solution. Furthermore, it is not settled which matter should be regarded as suitable. Wald \cite{Wald} mentions the condition of excluding matter that forms singularities from smooth initial data even on a fixed spacetime, without the influence of gravity, and states that this condition excludes fluids (Wald adds, however, that it is not clear whether further conditions should be imposed or whether some of the conditions should be weakened, and also states that fluids are useful as simple models for investigating behavior relevant to the conjecture). Since the matter in this paper is a fluid, it is open to debate whether it belongs to the matter with which the conjecture is concerned. Nor is it settled what ``generic'' should mean. As a way to express this condition, Wald \cite[Section~2]{Wald} mentions the requirement that all initial data violating the conjecture be confined to a set of measure zero, or to a set whose closure has no interior points, or both, and states that it is not clear which measure or topology should be used. The set in (4) of Theorem~\ref{thm:corrmain}, which concerns only the corresponding singularity, has both properties in the space of initial data given there. It has measure zero in the sense of Haar null sets. Its closure has no interior points, because the set is closed in the open set $\hat\cO$ and has no interior points.
\item \emph{The matter is idealized.} We assume that the equation stating that the pressure is one third of the energy density holds exactly until the density becomes infinite.
\item \emph{Parts of the proof are rigorous computer-assisted computations.} The computer is used for the following five things: the existence of the self-similar solution and its properties (Appendix~\ref{I:app:computer}, and Checks~1 and~5 of Appendix~\ref{app:computer}); the properties of the family of solutions of ordinary differential equations used to construct the far part of the reference initial data (Proposition~\ref{I:prop:family}, Appendix~\ref{I:app:computer}); the determination of all modes of the equations linearized around the self-similar solution that grow or do not change in size (a mode is a solution whose dependence on the time $s$ is given by an exponential function, possibly multiplied by a polynomial; Appendix~\ref{I:app:computer} for the spherically symmetric ones, Appendix~\ref{app:computer} for the non-spherical ones); the outcomes of the two spherically symmetric solutions that leave the self-similar solution (Appendix~\ref{app:computer}); and the fact that, of these two, the solution that turns around to expansion continues smoothly up to future null infinity and up to the end point in the far future (Appendix~\ref{app:confscri}). In all of these, all rounding and truncation errors are bounded from above. In addition, three things were done by symbolic computation: the verification of identities for the equations (those of the non-spherical perturbations in Section~\ref{subsec:formcheck}, and those of the solution that turns around to expansion in Appendix~\ref{app:confscri}); the expansion of the energy expressions used to estimate the difference between the two solutions departing from the self-similar solution and their approximate solutions (Check~6 of Appendix~\ref{app:computer}), and of the terms in the equations for the difference between the solution that turns around to expansion and its approximate solution (Appendix~\ref{app:confscri}); and, in the proofs of Proposition~\ref{prop:structure} and Proposition~\ref{prop:rectform}, writing out all terms of the equations and counting the powers of the weights in them (Appendix~\ref{app:nearcone}, Section~\ref{subsec:rect}). All of these are computations without rounding errors, except that the numerical coefficients of the terms of second and higher order in the equations for the difference in Appendix~\ref{app:confscri} are computed in double precision, with the rounding covered as described in Section~\ref{subsec:csmethod}. The assumptions underlying the computations are described in Section~\ref{subsec:arith}, and the verification of formulas and the checks by separately written programs are described in Appendix~\ref{app:check}.
\end{enumerate}

\subsection{Outline of the proof}\label{subsec:outline}
The proof is divided into four parts. At the beginning of each part, we describe the order of its argument in somewhat more detail.

\emph{Part I: spherically symmetric initial data that produce a naked singularity (Section~\ref{sec:eq} to Section~\ref{I:sec:global}).} We establish the existence of the self-similar solution and its properties by computations in which all errors are bounded. Away from the center, we change the initial data slowly, with respect to the logarithm of the radius, from the form of the self-similar solution to an asymptotically flat form. The solution there is then well approximated by solutions of ordinary differential equations. On the other hand, in the part close to the center and in the range close to the time of the singularity, the solution is the self-similar solution itself. In this way we study the whole of the future part of the maximal development, out to future null infinity, and prove Theorem~\ref{thm:reference}.

\emph{Part II: the central region of the collapse (Section~\ref{sec:partII} to Section~\ref{sec:measure}).} From here on we consider nearby initial data without any symmetry assumption. If we take as the unit a length that shrinks together with the self-similar solution, the self-similar solution takes a form independent of time, and the developments of nearby initial data are represented as small deviations from it. Every solution of the linearized equations (including the constraint equations) is the sum of three parts: a part that corresponds to a change of coordinates, to a shift of the time or the position of the singularity, and the like; a constant multiple of a single growing mode, which is spherically symmetric; and a part that decays. We prove this by computations in which all errors are bounded, treating spherically symmetric and non-spherical perturbations separately. By repeating the operation of advancing by a fixed time and choosing the coordinates anew, we obtain, for each choice of initial data, a number $\cc$ that represents the size of this one growing mode. If $\cc=0$, the solution keeps approaching the self-similar solution forever, and the density becomes infinite. If $\cc\ne0$, the solution eventually leaves the self-similar solution and approaches one of two spherically symmetric solutions, which is determined by the sign of $\cc$. In one case a closed trapped surface forms, and in the other the fluid turns around to expansion. Since $\cc$ increases at a constant rate along one fixed direction $\se$, the set of all initial data with $\cc=0$ has measure zero.

\emph{Part III: out to infinity and to the far future (Section~\ref{sec:data3} to Section~\ref{sec:global}).} We study the developments of initial data on the whole space, including the outside of $B_*$. The size $\ell$ of the central region becomes arbitrarily small when $|\hat\cc|$ is small. The problem is therefore to connect lengths of order $\ell$ to lengths of order 1, and further to infinity, by estimates that do not depend on $\ell$. First, regardless of the sign of $\hat\cc$, we study the region that the influence of the central region has not yet reached, together with its immediate vicinity, out to future null infinity, using coordinates along the outgoing null geodesics and weighted estimates. Next, when $\hat\cc<0$, we prove that no singularity forms even when the fluid that has turned around to expansion in the central region meets the gravitational waves and the fluid coming toward the center from the surroundings. We take as the initial hypersurface a light cone emanating from a point on the central line, and in the whole of its interior we use the same structure as in the proof of the stability of flat spacetime in wave coordinates \cite{LR05,LR10}. The density of the expanding fluid decreases sufficiently fast, and the equations of a radiation fluid do not change when the metric is multiplied by a positive function. Hence, in inverted coordinates, the fluid is close to a state at rest with constant density.

\emph{Part IV: the corresponding singularity (Section~\ref{sec:visible} and Section~\ref{sec:corr}).} We define visibility from future null infinity, and show that the future of a ball bounded by a closed trapped surface is not visible from any future null infinity. The reason is that the null geodesics that generate the boundary of this future converge, so that they can stay on the boundary only for a bounded affine length, whereas the null geodesics that reach future null infinity have infinite affine length. Next, using the sequence of shrinking balls of Part II, we define the corresponding singularity and prove the main theorem. If $\hat\cc=0$, the flow, as seen with the shrinking length as the unit, spreads in every direction at no less than a certain rate, and it follows that the corresponding singularity is a single point. By the estimates of Part III, it is visible from infinity. If $\hat\cc>0$, the curves that reach the corresponding singularity, if there are any, enter the future of a ball bounded by a closed trapped surface.

\emph{Theorems quoted from the literature.} We use the following standard theorems without proof. For quasilinear symmetric hyperbolic systems, and for quasilinear wave equations rewritten as such systems by taking the first derivatives of the solution as additional unknowns, we use the existence and uniqueness of local solutions, finite speed of propagation, continuous dependence on the initial values, and the fact that a solution extends as a smooth solution as long as the $C^1$ norm of the unknowns of the first-order system is bounded and their values stay in a compact subset of the set of values for which the coefficients are smooth and the system is hyperbolic (\cite{Kato,Majda}; see also \cite[Section~3.1]{FriedrichRendall} for systems whose coefficients also depend on the point, and \cite[Section~5.1]{FriedrichRendall} for the reduction of quasilinear wave equations to symmetric hyperbolic systems). For the Einstein equations and the fluid equations, we use the existence and uniqueness of local solutions near each point and finite speed of propagation \cite{FriedrichRendall}, and the existence and uniqueness of the maximal development \cite{CBG}. The theorem of \cite{CBG} is for the vacuum case, but its proof uses only the existence and uniqueness of local solutions near each point and finite speed of propagation, so it is the same in the presence of matter (\cite[Section~5.2]{FriedrichRendall}, \cite[Section~2]{Sbierski}). For the initial data in this paper the density is positive everywhere, so the fluid equations can be written in symmetric hyperbolic form near each point. Since we use only solutions near each point, the density may tend to 0 in the far region. We also use the following: the standard facts on causal curves, focal points, domains of dependence, and globally hyperbolic spacetimes, and Penrose's singularity theorem \cite{HawkingEllis,ONeill}; limits of sequences of causal curves \cite{Minguzzi} and the existence of a family of smooth spacelike Cauchy hypersurfaces \cite{BernalSanchez}; the fact that the essential growth bound of a $C_0$ semigroup does not change when a compact operator is added to its generator, and the spectral decomposition based on it \cite{EngelNagel}; the convergence of the series solutions of linear ordinary differential equations around a regular singular point, and the argument principle of complex analysis; the basic properties of Haar null sets \cite{Christensen,HSY}; Whitney's extension theorem for differentiable functions defined on closed sets \cite{Whitney}; and the standard inequalities of Sobolev spaces.

\subsection{Relation to previous work}\label{subsec:compare}
\emph{Results within initial data with an assumed symmetry.} The first rigorous proof that initial data producing naked singularities are exceptional was given by Christodoulou \cite{Chr99a} for the spherically symmetric collapse of a massless scalar field. What is shown there to have positive codimension in the space of spherically symmetric initial data is the set of those initial data producing naked singularities for which the blueshift of light (the factor by which its frequency is raised) along the past light cone of the singularity becomes unbounded (\cite[Section~4]{Chr99a}). It had been pointed out \cite[p.~11]{Cicortas} that the proof of one step, namely, that no singularity forms at the center if this blueshift is bounded, had not been published. From October to December 2026, An, Chen, and He \cite{AnChenHe}, and Cicortas, Kehle, Shlapentokh-Rothman, and Van de Moortel \cite{CKSV}, each made public a proof of this step for absolutely continuous initial data (neither is yet peer reviewed). For the whole class of initial data of bounded variation (including those with jumps), \cite{CKSV} does not claim to have proved this step. In the space of absolutely continuous initial data, there is also a route that does not use this step. It combines the result of Li \cite{LiInterior}, which produces trapped surfaces by adding perturbations inside the past light cone of the singularity, with a theorem of An, Chen, and He \cite[Theorem~B]{AnChenHeC1}. This theorem concerns initial data for which a function formed from the first derivatives of the scalar field is once continuously differentiable, and it says that, if the blueshift is uniformly bounded over all ingoing light cones that precede a given point of the center, then the solution can be extended beyond that point. Together, these results imply that the set of all initial data producing naked singularities is contained in a set of the first category in this space (\cite[Section~1.4]{LiInterior}, \cite[Section~1.2.4]{CKSV}; none of these is yet peer reviewed). However, this route does not yield the conclusion on the codimension that is contained in Christodoulou's theorem.

Results of the same kind are also known for the spherically symmetric charged scalar field \cite{AnTan} and for the circularly symmetric scalar field in two space dimensions with a negative cosmological constant \cite{Cicortas}. In the result on the charged scalar field, the proof of the same step as above was supplied in the second version of December 2026. The result in two space dimensions takes the form that the initial data producing naked singularities are contained in the complement of a dense open set. In the same case of two space dimensions, Cicortas and Rodnianski \cite{CicRod} constructed a family of initial data with the following property: when one number is varied, the family is divided into a side on which no singularity forms and a side on which a trapped surface forms, and at the threshold value a local naked singularity forms. For the spherically symmetric collapse of a massless scalar field in three space dimensions, computer-assisted proofs about real analytic initial data close to the discretely self-similar solution that appears at the threshold in numerical simulations were made public in December 2026 (none of them is yet peer reviewed). Hernanz \cite{Hernanz} showed that those initial data whose solutions stay close to this self-similar solution (after a small shift of the origin of time) form an analytic hypersurface. Whether a black hole forms or the field disperses on its two sides is not shown there. It is also stated there that the solutions on the hypersurface are not proved to have a locally naked singularity. Matuzas \cite{Matuzas26a} also showed that these initial data form an analytic hypersurface and, in addition, the following. In a family of initial data that crosses this hypersurface transversely, for initial data sufficiently close to the crossing, a trapped surface forms on one side, and on the other side neither a singularity nor a trapped surface forms inside a fixed ingoing light ray. For four explicit families, among them a Gaussian pulse, that start far from the self-similar solution, a result of the same form is shown for amplitudes sufficiently close to one threshold value in each family \cite{Matuzas26b}. Kuang \cite{Kuang} claims a proof of the following for initial data, given on an outgoing light cone, that are at least three times continuously differentiable. The threshold data that are close to this self-similar solution inside a certain radius form a continuously differentiable hypersurface. Let $\phi$ be the field, normalized so that the Ricci curvature is $2\,d\phi\otimes d\phi$, and let $h:=\pa_r(r\phi)$. Suppose in addition that $(1+r)^2|\pa_rh|$ is bounded and that $r|\pa_rh|<0.18$ at every radius $r\ge r_1$, where $r_1$ is a certain number, somewhat larger than the radius at which the past light cone of the singularity of the self-similar solution meets the initial light cone. Then the data on the hypersurface produce a naked singularity, those on one side of it disperse, and those on the other side form a black hole (it is stated there that no human has read the proof). All of the results mentioned so far are only about spherically symmetric or circularly symmetric initial data.

\emph{Differences due to the regularity of the initial data.} Whether initial data producing naked singularities are exceptional depends on the regularity of the space of initial data in which the question is considered. Among the results above, that of \cite{Chr99a} is in the space of initial data for which a function formed from the first derivatives of the scalar field has bounded variation, and that of \cite{AnTan} is in the space of initial data for which this function is absolutely continuous. Both are spaces of low regularity. The result of \cite{Cicortas} holds, for every integer $k$ not smaller than 2, in the space of $k$ times continuously differentiable initial data.

For the spherically symmetric scalar field in three space dimensions, a change of the space of initial data can lead to the opposite conclusion. The initial data of the self-similar naked singularities constructed by Christodoulou \cite{Chr94} have first derivatives that are only H\"older continuous at the sphere of intersection with the past light cone of the singularity, and are smooth elsewhere. Zheng \cite{Zheng} shows that, among these naked singularities, the ones for which the parameter describing the self-similarity is sufficiently small persist as naked singularities under small spherically symmetric perturbations with the same form of regularity (not yet peer reviewed; the proof uses the result of Singh and Zheng \cite{SinghZheng} on the linearized equations, which is also not yet peer reviewed). If perturbations are measured at a lower level of regularity than this, there are arbitrarily small spherically symmetric perturbations for which a trapped surface forms \cite{LiInterior} (not yet peer reviewed). In the space of initial data whose first derivatives are only H\"older continuous everywhere and of bounded variation, the question is stated to be open \cite[p.~3]{Zheng}. It was also stated in June 2026, before the documents of December 2026 described above, that, even for the spherically symmetric scalar field, there is as yet no proof of whether such data are exceptional in a space of smoother initial data \cite[p.~2]{Cicortas}. The review \cite{GHM} states that numerical and analytical results strongly suggest that, in the space of smooth initial data, the initial data producing naked singularities have codimension one, and then states that it is not clear how the theorem of \cite{Chr99a} in the space of functions of bounded variation is related to this (Section~III.D). The main theorem of this paper is a statement of measure zero in a space of smooth initial data, and closeness, too, is measured including many derivatives.

\emph{Results that include perturbations without symmetry.} Li and Liu \cite{LiLiu} consider spherically symmetric naked singularities of a scalar field. They leave the data on the ingoing light cone reaching the singularity unchanged and vary, without symmetry, only the shape of the metric of the spheres (the conformal metric) on an outgoing light cone. They show that the set of all data for which no trapped surfaces approaching the singularity form is a set of the first category. The metrics varied here are only once continuously differentiable in the outgoing direction along the light cone (the shear, which represents the strength of the gravitational waves, is only continuous), and the statement that the set is of the first category is also meant in the space of all such metrics. An \cite{An} added, from the outside, small perturbations without symmetry to the self-similar solutions of Christodoulou \cite{Chr94} and thereby hid the singularity behind an apparent horizon. For the perturbations added, the shear and the derivatives of the scalar field are only of bounded variation or only continuous, and their smallness, too, is measured at this low level of regularity. Furthermore, An shows that, for every natural number $k$, there are $2k$ mutually independent directions of such perturbations such that every combination of them, unless it is 0, produces a trapped surface, and calls this an instability of codimension at least $2k$ (\cite[Theorem~1.3]{An}; this is about perturbations in fixed directions around one solution, and is not a statement about the codimension of the set of all initial data producing naked singularities). For fluids with $p=\kappa\rho$, Li, Li, and Zhu \cite{LiLiZhu} consider the self-similar naked singularities that Ori and Piran \cite{OriPiran} found numerically and whose existence Guo, Had\v{z}i\'c, and Jang \cite{GHJ23} proved when $\kappa$ is sufficiently small. They gave gravitational waves without symmetry that, when added from the outside, produce a trapped surface (they state that this also applies to other naked singularities, provided that certain estimates hold on the past light cone of the singularity). The added gravitational waves can be taken to be smooth, but, in the outgoing direction along the light cone, their convergence to 0 is measured only up to the first derivatives of the metric and the H\"older continuity of these derivatives. For perturbations that are small including derivatives of second and higher order, the question is stated to be open. It is also stated there that the instability of these naked singularities is not known even within spherical symmetry. Within spherical symmetry, too, when a massless scalar field is present in addition to the fluid, Li and Zhu \cite[Theorem~1.2]{LiZhuScalar} show that there are spherically symmetric scalar fields that, when added outside the past light cone of self-similar naked singularities of the same kind, produce a trapped surface (not yet peer reviewed). The convergence of the added scalar fields to 0 is measured up to the first derivatives and the H\"older continuity of these derivatives. Although this is not about perturbations of a naked singularity, An and Yu \cite{AnYu} gave, without any symmetry assumption, initial data that produce a trapped surface by sending in fluid within a short time (not yet peer reviewed).

The perturbations in \cite{LiLiu}, \cite{An}, and \cite{LiLiZhu} above are all added outside the past light cone of the singularity. As for perturbations added inside it, following the result of Li \cite{LiInterior}, which treats spherically symmetric ones (see the discussion above on the differences due to the regularity of the initial data), Li and Li \cite{LiLi} gave a family of gravitational perturbations without symmetry of the self-similar solutions of Christodoulou that produce a trapped surface (not yet peer reviewed). The convergence of these perturbations to 0, too, is measured at a lower level of regularity than that of the original solution.

There are also results that construct naked singularities without symmetry. In vacuum, Rodnianski and Shlapentokh-Rothman \cite{RSR} constructed the part outside the past light cone of the singularity, and Shlapentokh-Rothman \cite{SRint} constructed the part inside it and joined it to the outside (\cite{SRint} is not yet peer reviewed). At the past light cone of the singularity, the first derivatives of the metric of this vacuum solution are only H\"older continuous, and the metric is not smooth (\cite[Theorem~1]{RSR}, \cite[Remark~1.2]{SRint}). Rodnianski and Shlapentokh-Rothman remark that the qualitative behavior outside the past light cone is stable under perturbations of the data on the outgoing light cone that vanish sufficiently fast near the past light cone of the singularity and at infinity, and that, without this condition near the past light cone, a trapped surface is expected to form for generic perturbations \cite[Remark~1.5]{RSR} (the latter is an expectation, not a proof). For the scalar field, An and Wu \cite{AnWu} constructed solutions without symmetry near the self-similar solutions of Christodoulou, only in the part outside the past light cone of the singularity, and showed that future null infinity is not future complete (not yet peer reviewed; the part inside is not constructed). However, both in vacuum and for the scalar field, the data on the past light cone of the singularity are restricted to those of a self-similar form or of a form close to it. An and Wu \cite{AnWuInst} showed that, for these solutions with a scalar field, too, there are small perturbations away from spherical symmetry, added on the outside, for which trapped surfaces form arbitrarily close to the singularity (not yet peer reviewed). For the vacuum solutions, Zhou \cite{Zhou} took those solutions of \cite{RSR} that belong to a class defined by certain conditions, left the data on the ingoing light cone reaching the singularity unchanged, and varied, without symmetry, only the conformal metric on a finite segment of an outgoing light cone that lies in the self-similar part near the singularity (for a light cone reaching infinity, the results are stated under additional assumptions). Zhou showed that there are arbitrarily small perturbations for which trapped surfaces form arbitrarily close to the singularity. Here smallness is measured by the size of the shear and of its derivatives up to order one half. Zhou also showed that, under further conditions, the set of all data for which no trapped surfaces accumulating at the singularity form is a set of the first category in the space of such data (not yet peer reviewed).

These results show that there are perturbations that produce trapped surfaces, or perturbations under which the singularity persists, or they show what happens when only the data on an outgoing light cone are varied. They do not determine the outcome for all nearby initial data. Moreover, in every one of these results, the smallness of the perturbations that produce trapped surfaces is measured at a lower level of regularity than in the main theorem, where many derivatives are included.

\emph{The scope of our literature search.} We have searched the literature up to December 2026 for results of the following kind in the presence of gravity: for the whole of an open set of initial data, without any symmetry assumption, near initial data producing a naked singularity, it is proved that, apart from exceptions of measure zero, the singularity corresponding to this naked singularity is not naked. We have found no such result for any kind of matter. For the naked singularities in vacuum \cite{RSR,SRint}, the 2025 survey \cite[Section~4.5]{SRsurvey} lists the investigation of whether they are stable or unstable as a problem for the future. The result of Zhou \cite{Zhou} described above concerns this problem, but only the data on an outgoing light cone are varied in it, and the exceptional set is stated to be of the first category, not of measure zero.\par In December 2026, Zhang \cite{Zhang} made public a document claiming that, in vacuum, naked singularities also form from smooth, asymptotically flat initial data, in the sense that future null infinity is not future complete (not yet peer reviewed; according to the verification record linked from its public page, AI was used to write the proof, and all reviewers were AI models). The document states that this is an example and that it says nothing about generic initial data. In the same month, OpenAI \cite{OpenAIVacuum} made public a series of manuscripts claiming that, in vacuum, the weak cosmic censorship conjecture fails for all elements of a nonempty open set of smooth, asymptotically flat initial data, without any symmetry assumption (not yet peer reviewed). The content of this claim, and its relation to the results of this paper, are described in Section~\ref{subsec:vacuumclaim}.\par The results described at the beginning of this subsection, which are only within initial data with an assumed symmetry, state nothing about perturbations without symmetry, and are therefore not results of the same kind as the main theorem. In the absence of gravity, for the wave equation with a quintic nonlinearity in 3 space dimensions, a surface of codimension one near the static solution that forms the threshold between initial data that blow up and initial data that disperse has been constructed without any symmetry assumption \cite{KNS}. For the wave equation with a cubic nonlinearity in 7 space dimensions, it has been proved, without any symmetry assumption, that smooth initial data close to a certain self-similar solution, when one number is tuned, blow up while approaching, inside the past light cone of the blow-up point, that self-similar solution (with the time, the position, and the velocity of the blow-up shifted) \cite[Theorem~1.1]{GlogicSchorkhuber} (both are mentioned in \cite[Section~VI.B]{GHM} as examples similar to critical collapse; they do not address the question of whether the singularity is visible from infinity).

\emph{Critical collapse of a radiation fluid.} Choptuik \cite{Choptuik93} was the first to find, in numerical simulations of the spherically symmetric collapse of a massless scalar field, that near the threshold between collapse and no collapse a specific solution appears that does not depend on the choice of the initial data, and that the mass of the black hole that forms is a power of the distance from the threshold. For a radiation fluid, Evans and Coleman \cite{EvansColeman} found, in numerical simulations in spherical symmetry, that near the threshold between dispersal and black hole formation the solution approaches a self-similar solution. They further state that the collapse from exactly the threshold value appears to contain a naked singularity, but that, since near the threshold the result depends strongly on the initial data, such collapses would be a set of measure zero (this is an expectation based on numerical computation, not a proof; they do not write in which space of initial data the measure is meant).

Koike, Hara, and Adachi \cite{KHA} studied numerically the spherically symmetric growing modes of this self-similar solution (perturbations that merely change the choice of the coordinates are not counted, and a perturbation that merely shifts the time of the singularity is one of these; the same applies below). They found that there is only one of them within a prescribed range of growth rates, and determined its growth rate. Section~2 of \cite{KHA} also describes the following picture (the idea of the renormalization group). The operation of advancing time by a fixed length and then rescaling the lengths back is regarded as a transformation on the space of initial data. If there is only one growing mode, then the set of all initial data that approach the self-similar solution under iteration of this transformation is a surface of codimension one, and deviations from it grow in one direction. Hara, Koike, and Adachi \cite[Section~II.C]{HKA} put this into the form of a theorem under several assumptions on the linearized time evolution, on the solutions after they have left the self-similar solution, and so on. Both works are about the spherically symmetric equations, and neither proves that the assumptions hold. In Part II of this paper, the iteration of the operation of advancing time and rescaling (Section~\ref{sec:renorm}) amounts to a proof of this idea near one solution, for initial data without any symmetry assumption. For other values of $\kappa$, Maison \cite{Maison96} and Hara, Koike, and Adachi \cite{HKA,KHA99} determined, by numerical computations in spherical symmetry, the growth rate and the dependence of the critical exponent on $\kappa$ for fluids with $p=\kappa\rho$ where $\kappa$ is smaller than about 0.89. In \cite{HKA} it is also shown by numerical computation that there is only one spherically symmetric growing mode (it is stated there that this is not mathematically rigorous).

For a radiation fluid, a computer-assisted proof that the self-similar solution exists and that it has exactly one smooth spherically symmetric growing mode was made public by Moki and Julio \cite{MokiJulio} in November 2026 (they write that it has not been peer reviewed by humans; they claim nothing about non-spherical perturbations or about stability for the full nonlinear equations). Proposition~\ref{I:prop:profile} in Part I and Proposition~\ref{prop:spectrum} in Part II of this paper establish the same two facts by separately constructed computations. The two works agree, within the error bounds of both, on the value of the growth rate as measured in proper time at the center and on the value of the number $4\pi\rho\,(\tau_*-\tau)^2$, which determines the density at the center (neither proof shows that there is no other self-similar solution nearby, so that the two solutions are the same is a judgment based on the agreement of these values). By Proposition~\ref{prop:spectrum}, the number corresponding to the critical exponent satisfies $0.35578<2/\lambda_1<0.35581$, which also agrees with the value $0.3558019$ of \cite{KHA}. In December 2026, Schilling \cite{Schilling}, too, made public a computer-assisted proof that such a self-similar solution exists and that it has exactly one spherically symmetric growing mode (not yet peer reviewed). The values obtained from it for the growth rate and for the number $4\pi\rho\,(\tau_*-\tau)^2$ agree with those of this paper within the error bounds. For the linearized equations, Schilling also claims that there is no growing mode of odd parity of any degree (the perturbations corresponding to rotation have odd parity), and states that the classification of the modes of even parity remains open. Proposition~\ref{prop:modes} in Part II of this paper covers both parities and all degrees.

The following had been stated about the global structure of the self-similar solution. Neilsen and Choptuik \cite{NeilsenChoptuik} confirmed, in numerical simulations of spherically symmetric collapse with $\kappa$ from 0.05 to 1, that a self-similar solution appears at the threshold. Carr et al.\ \cite{Carr} state that, for $\kappa$ larger than about $0.28$, the self-similar solution that appears at the threshold is of the kind that is asymptotically Minkowski spacetime (this does not mean that it is asymptotically flat in the usual sense). On the basis of the classification of self-similar solutions and of numerical computations, Carr and Gundlach \cite[Section~V]{CarrGundlach} state the following. The solution is uniquely determined up to the future light cone of the singularity. The singularity is naked in the sense that light emitted from places of arbitrarily large curvature reaches the outside with a finite redshift. Beyond the future light cone, the simplest extension is to join on a flat and empty spacetime. Moreover, this naked singularity is produced from a set of codimension one in the space of smooth, asymptotically flat initial data (this is not a proof, and it is not written whether a symmetry is assumed for this space). Items \ref{it:vis} and \ref{it:ext} of Theorem~\ref{thm:reference} prove what corresponds to this global structure, for the solution that starts from asymptotically flat initial data. Evans and Coleman \cite{EvansColeman} had inferred, from the way the time coordinate advances at the time of the singularity, that this singularity is covered by an infinite redshift. However, the redshift of light emitted from the center, by the time it reaches infinity, is a finite constant (Remark~\ref{rem:redshift}).

For the massless scalar field, Reiterer and Trubowitz \cite{ReitererTrubowitz} have given a computer-assisted proof that a solution corresponding to the discretely self-similar solution, which appears at the threshold in numerical simulations \cite{Choptuik93}, exists near the past light cone of the singularity (they do not study its perturbations). Mart\'{\i}n-Garc\'{\i}a and Gundlach \cite{MartinGarciaGundlach} found numerically that its non-spherical linear perturbations decay (they computed the perturbations of degree up to 5; for higher degrees, the decay is judged from the tendency). In numerical simulations of the full nonlinear equations in axisymmetry, sufficiently small deviations from spherical symmetry decay, in agreement with this, whereas for larger deviations it has been reported that, near the threshold, the deviation grows and two centers of collapse form \cite[Section~V.A]{GHM}. In 2026, documents that present computer-assisted proofs for some of the linear perturbations of this solution were also made public \cite{Goncalves26a,Goncalves26b,Hernanz} (not yet peer reviewed). Among them, the document on non-spherical perturbations \cite{Goncalves26b} treats only the even-parity perturbations of degree 2, under several assumptions stated there (among others, on the correctness of some of the computations). For the equations that are not linearized, the results of \cite{Hernanz,Matuzas26a,Matuzas26b} described above hold within spherical symmetry.

As for perturbations without symmetry, in 1998 Gundlach \cite{Gundlach98} studied numerically the linear perturbations around the self-similar solution of a radiation fluid, and found that the only growing one is the single spherically symmetric one that was already known (perturbations that merely shift the position or the velocity of the center are not counted, because they merely change the choice of the coordinates). Gundlach then stated that, for a radiation fluid, the initial data producing naked singularities have, near spherically symmetric initial data, codimension one also within the set of all initial data without any symmetry assumption (this presupposes that the result for the linearized equations also holds for the original equations, and it is not a proof). This 1998 paper contained two errors in the treatment of the perturbations whose dependence on the angles is given by spherical harmonics of degree 1. For the perturbations corresponding to rotation, it used equations of the same form as for perturbations of degree 2 and higher, and it regarded all perturbations of degree 1 that change the density as ones that merely shift the position or the velocity of the center. In the 2002 paper \cite{Gundlach}, Gundlach corrected these errors and confirmed that the conclusion for a radiation fluid does not change. Gundlach further found that, for fluids with $p=\kappa\rho$ where $\kappa$ is larger than $\frac19$ and smaller than about 0.49, there is no growing mode among the non-spherical perturbations. In that paper, the perturbations of degree 1 corresponding to rotation are solved by formulas, and the other perturbations are studied numerically up to degree 5. That the perturbations of still higher degree also decay is judged from the tendency that perturbations decay faster as the degree increases.

Numerical simulations of the full nonlinear equations have also been carried out for a radiation fluid, with initial data deformed away from spherical symmetry \cite{BaumgarteMontero,CelestinoBaumgarte} and with rotating initial data \cite{BaumgarteGundlach,GundlachBaumgarte16}, and, in the cases examined, the decay of the deviations from spherical symmetry near the threshold and the scaling exponents obtained for rotating initial data are consistent with the linear computations of Gundlach. However, these initial data are axisymmetric and are also symmetric with respect to the equatorial plane. Baumgarte and Montero state that they cannot exclude the possibility that a non-spherical growing mode appears when the deviation from spherical symmetry is larger, or closer to the threshold. For fluids in an expanding universe (with pressure equal to one third and to one tenth of the energy density), there are numerical simulations of the formation of primordial black holes from fluctuations of ellipsoidal shape \cite{EscrivaYoo} (for earlier simulations from non-spherical fluctuations, see \cite{YooHaradaOkawa,Yoo24}). These include fluctuations that are not axisymmetric, with three axes of different lengths (they are symmetric with respect to the three coordinate planes). It is stated that, in the cases studied, the deviation from the sphere becomes smaller while oscillating, in agreement with the results of \cite{BaumgarteMontero,CelestinoBaumgarte}. What these papers study is the mass and the angular momentum of the black hole, the density, the position of the threshold, and the evolution of the deviation from the sphere near the threshold; they do not mention naked singularities.

Taken together, these results lead one to expect that, for initial data without symmetry, too, in the range close to spherical symmetry, the solution at the threshold is approached only when one number is tuned. Gundlach and Baumgarte state this expectation for fluids for which all non-spherical perturbations of the solution at the threshold decay \cite[Section~I]{GundlachBaumgarte18}; according to the linear computations described above, these are the fluids for which $\kappa$ is larger than $\frac19$ and smaller than about $0.49$. The 2025 review \cite[Section~III.D]{GHM}, in its section on the spherically symmetric scalar field, also writes that the initial data tuned to the threshold form, roughly speaking, a set of codimension one in the set of all smooth, asymptotically flat initial data, and that, since naked singularities form from it, the cosmic censorship conjecture must be stated as a claim about generic initial data. It stated, however, that there was as yet no rigorous proof of the stability of the self-similar solutions of fluids \cite[Section~VII.B]{GHM}. The main theorem amounts to a proof, near one solution, of the part of this expectation from numerical computation that concerns the outcome for the corresponding singularity (Section~\ref{subsec:advance}). Reviews are given in \cite{GHM,ClarkPimentel}. There is also a work which constructs the threshold solution for fluids with $p=\kappa\rho$, a self-similar spacetime with a naked singularity, to leading order in the inverse of the number of spacetime dimensions, with $\kappa$ held fixed \cite{ClarkPimentelB} (not yet peer reviewed). A radiation fluid, for which $\kappa$ decreases as the number of dimensions increases, is outside the range of this expansion.

\emph{The difference from fluids with no pressure or weak pressure.} For a pressureless fluid (dust), Christodoulou \cite{Chr84} proved the following for the spherically symmetric collapse, starting from rest, of a cloud whose density is not uniform: for all initial density distributions in a certain open set, the singularity that forms at the center is visible from infinity (according to the abstract of \cite{Chr84} and the summaries in \cite[Section~2.6.2]{DR} and \cite[Section~1.2.2]{Smith}). Thus, as long as spherical symmetry is assumed, this naked singularity forms without tuning any number, whereas the one in this paper forms only when one number has exactly the right value. However, as stated in Section~\ref{subsec:advance}, the naked singularity of a pressureless fluid is thought to be due to the inappropriateness of the model. For fluids with $p=\kappa\rho$ where $\kappa$ is sufficiently small, Guo, Had\v{z}i\'c, and Jang \cite[Theorems~1.1 and~1.2]{GHJ23} proved that there are spherically symmetric self-similar solutions that have a naked singularity, and that, by changing them away from the singularity, one obtains spherically symmetric, asymptotically flat solutions that form a naked singularity. In numerical simulations of spherically symmetric collapse, Harada \cite{Harada98} and Harada and Maeda \cite{HaradaMaeda} had found that, when the pressure is less than about one percent of the energy density, naked singularities form without tuning. If $0<\kappa\le0.010485$, then, within spherically symmetric initial data, naked singularities form from a nonempty open set of these data, without tuning any number \cite{GasK}. This is because the self-similar solution there has no spherically symmetric growing mode apart from the one that shifts the time of the singularity. However, it is known from computations of linear perturbations \cite{Gundlach} that, among the non-spherical perturbations, those corresponding to rotation grow with the collapse when $\kappa<\frac19$ (the computation in \cite{Gundlach} is for the self-similar solution that appears at the threshold, but the rate of growth is common to all self-similar solutions that are regular at the center \cite[Section~IV.B.3]{GHM}). There are also numerical simulations of the full nonlinear equations from axisymmetric rotating initial data \cite{GundlachBaumgarte18}, in which it is stated that, since this perturbation grows very slowly, no violation of the power law due to it was observed within the accuracy of the tuning that was achieved (systematic effects were seen in the angular momentum of the black holes, but it is stated that their cause is not yet clear). What can be said without any symmetry assumption in the case close to a static gas cloud is studied in \cite{Static}. Moreover, as the density increases without bound, the particles are thought to become relativistic and the pressure to approach one third of the energy density. One can therefore make the criticism that the assumption that $\kappa$ is small until the last stage of the collapse is not realistic. A radiation fluid is not subject to this criticism.

\emph{Stability of flat spacetime.} That flat spacetime is stable in vacuum was proved by Christodoulou and Klainerman \cite{CK}, and Lindblad and Rodnianski \cite{LR05,LR10} gave a proof using wave coordinates. Luk, Oh, and Warnick \cite{LukOhWarnick} gave a proof using coordinates along the outgoing null geodesics, of the same kind as those of Section~\ref{sec:ray} (not yet peer reviewed). As far as the metric is concerned, the estimates in this paper inside the light cone use the structure of the proof of Lindblad and Rodnianski. The differences are the following. First, a radiation fluid fills the whole inside of the light cone. In the literature we searched, we have found no theorem on global stability near flat spacetime for a radiation fluid coupled to gravity (for collections of particles of zero mass that do not collide with one another, the stability of flat spacetime has been proved \cite{Taylor17,BFJST}). Second, the initial state is not given by smooth data close to flat spacetime, but consists of the fluid that has turned around to expansion in the central region of the collapse and of the gravitational waves from the surroundings. Third, the estimates do not depend on the size $\ell$ of the central region. For solutions that are not close to flat spacetime, Luk and Oh \cite{LukOh} proved, for a scalar field, that solutions whose causal geodesics are future complete and which approach flat spacetime sufficiently fast are, even if they are not small, globally stable under small perturbations without symmetry, and they obtained an open set of large initial data for which no singularity forms. The case $\hat\cc<0$ of this paper cannot be treated as the stability around one solution without singularities, because the matter is a radiation fluid and the reference initial data $\sd_{\rm r}$ produce a naked singularity. When the cosmological constant is positive, the stability of expanding homogeneous universes filled with a radiation fluid has been proved, using a conformally rescaled metric, in the case where space is a three-dimensional sphere \cite{LVK} and in the case where space is a flat three-dimensional torus \cite{Oliynyk16}. L\"ubbe and Valiente Kroon remark, without giving a proof, that similar results can be obtained by their method when the cosmological constant is 0 and space is flat or negatively curved \cite[Remark~1]{LVK}. When the cosmological constant is 0, the stability of universes that have compact space and expand at a constant rate (Milne universes) has been proved for fluids whose ratio of pressure to energy density is larger than 0 and smaller than one third \cite{FOOW}, but a radiation fluid is not included.

For fluids on a fixed spacetime, without the influence of gravity, a state at rest with uniform density is not always stable. Christodoulou \cite{Chr07} showed that, in flat spacetime, there are smooth initial data arbitrarily close to such a state for which a shock wave forms in finite time (we rely on the form quoted in \cite[Theorem~9.1]{Speck}). Speck \cite{Speck} studied a radiation fluid on expanding spacetimes. Its equations do not change when the metric is multiplied by a positive function, so one can shrink the metric and reduce the problem to flat spacetime. For the case where the function representing the size of the expansion grows without bound, Speck showed that the uniform state is stable if the whole of time, as measured in the shrunk metric, has finite length, and that shock waves can form, in the same way as in flat spacetime, if it has infinite length. The fluid in this paper that expands inside the light cone is, in inverted coordinates, close to a fluid at rest with uniform density (Section~\ref{sec:fluid}), and the time to be studied there is limited to a finite range. This is the same situation as the stable case among the results of Speck, and no shock wave forms if the deviation is sufficiently small. Hence these results on shock waves do not contradict statement (2) of the main theorem.

\subsection{Main notation}\label{subsec:symbols}
{\small\renewcommand{\theHtable}{symbols}
\begin{longtable}{@{}l@{\quad}p{81mm}@{\quad}l@{}}
\toprule
Symbol & Meaning & Definition\\\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Initial data and functions on them}}\\
$\sd_{\rm r}$, $\sd_*$ & the reference initial data, and their restriction to $B_*$ & Section~\ref{subsec:result}\\
$\sd$, $\cO$, $\cc$ & initial data on the ball $B_*$, the open set of such data, and the function on it whose sign distinguishes the three cases & Section~\ref{subsec:result}, Proposition~\ref{prop:c}\\
$B_*$, $B_1$ & the ball on which initial data are given, and a slightly smaller ball & Section~\ref{subsec:result}\\
$\sd'$, $\tilde\cO$, $\hat\cO$ & initial data on the whole space, and two open sets of such data; in the former open set no condition is imposed outside $B_*$, and in the latter the data are equal to $\sd_{\rm r}$ in the far region & Section~\ref{subsec:result}\\
$\hat\cc$, $\se$, $\hat\se$ & the value of $\cc$ at the restriction of $\sd'$ to $B_*$, and the directions in which $\cc$ and $\hat\cc$ increase at a constant rate & Sections~\ref{subsec:result}, \ref{subsec:initialstate}, \ref{subsec:fardata}\\
\addlinespace\multicolumn{3}{@{}l}{\emph{The equations and the self-similar solution}}\\
$f$, $\bw$, $q$ & $f=(4\pi\rho)^{1/4}$, and one-forms that combine the density and the velocity & \eqref{eq:wdef}, \eqref{eq:qdef}\\
$H$, $V$, $\Gb$, $V_\infty$ & the functions that describe the self-similar solution (functions of $y=R/t^2$), and the number that represents the velocity as $y\to\infty$ & Proposition~\ref{I:prop:profile}\\
$\Ys$, $\Yc$ & the positions in $y$ of the sonic point and of the past light cone & Proposition~\ref{prop:profile}\\
$s$, $\by$, $y$ & coordinates in which the shrinking length is the unit & \eqref{eq:sy}\\
$\gm$, $\lambda_1$ & the only growing mode among the spherically symmetric perturbations of the self-similar solution, apart from the one that merely shifts the time of the singularity, and its growth rate (as measured in $s$) & \eqref{eq:gm}\\
$\cU[z_0]$, $\cU_-$ & the spherically symmetric solutions that leave the self-similar solution, and $\cU[-3]$ & \eqref{II:eq:family}\\
\addlinespace\multicolumn{3}{@{}l}{\emph{The central region and its exterior}}\\
$\mathfrak B_i$ & the balls shrinking toward the center of the collapse & Definition~\ref{def:balls}\\
$B_{\rm e}$, $B_+$ & the small ball at the center around the time when the solution begins to leave the reference solution, and the ball bounded by a closed trapped surface & Section~\ref{sec:exit}\\
$z_0$, $\hat\eps$, $\ell$ & the label of the solution with which the central region is compared, $\eps_0+|z_0|$, and a length that represents the size of the central region & \eqref{II:eq:arange}, Section~\ref{subsec:units}, Section~\ref{subsec:start0}\\
$u,r,\omega$, $\zeta$ & the label of the outgoing ray, the affine parameter along the ray, and the angles; the separation $(u_1-u)/r$ from the null hypersurface $\{u=u_1\}$ & Section~\ref{subsec:nu}, \eqref{eq:fard}\\
\addlinespace\multicolumn{3}{@{}l}{\emph{The far future and infinity}}\\
$K_1$ & a large constant that determines the beginning of the far future ($K_1\ell$ is taken as the unit of length) & Section~\ref{subsec:bgshift}, Section~\ref{subsec:nearsum}\\
$C_0$, $o_1$ & the initial hypersurface of the problem inside the light cone, and its vertex & Section~\ref{subsec:nearsum}, Section~\ref{subsec:startcoord}\\
$\sfH$ & the deviation of the metric from flat spacetime in wave coordinates & \eqref{eq:Hdef}\\
$V$, $\kappa_1$, $\eps_1$, $\delta(v)$ & the value of $v$ that corresponds to the size of the region considered, and the numbers and the function that represent the size of the deviation (this $V$ is different from the function $V(y)$ of the self-similar solution) & \eqref{eq:Vnew}, \eqref{eq:delta}, Section~\ref{subsec:startprop}\\
$\mathbf U$, $\varsigma$, $\hu$ & the deviation of the fluid in inverted coordinates, and the two quantities from which it is formed: the logarithm of the ratio of the density variable to its comparison value \eqref{eq:vsig}, and the velocity after the metric is multiplied by a positive function \eqref{eq:hatg} & \eqref{eq:Uin}, \eqref{eq:Uout}\\
$\cE$, $\cR_\sharp$ & the part that is equal to the development of the reference initial data, and the region out to future null infinity & Section~\ref{subsec:farconst}, Section~\ref{subsec:farsol}\\
$\sfd$, $\sft$ & the separation, in the label of the ray, from the null hypersurface $\{u=u_1\}$, and minus its logarithm & \eqref{eq:fard}, Section~\ref{subsec:rect}\\
$x'$, $\eps_2$, $\delta'(v)$ & wave coordinates adapted to the shape of $C_0$ at infinity, and the number and the function that represent the size of the deviation in these coordinates & \eqref{eq:newx}, Section~\ref{subsec:stageone}, \eqref{eq:deltaprime}\\
$\Scri$, $\Scri_\sharp$, $\Scri_0$ & a future null infinity, and the ones that we actually construct ($\Scri_0$ is for $\hat\cc=0$) & Definition~\ref{def:scri}, Proposition~\ref{prop:scri}\\
\end{longtable}}\addtocounter{table}{-1}

\part*{Part I. Spherically symmetric initial data that produce a naked singularity}
\addcontentsline{toc}{part}{Part I. Spherically symmetric initial data that produce a naked singularity}
\section{The spherically symmetric equations and the initial hypersurface}\label{sec:eq}

In this part we prove Theorem~\ref{thm:reference}, in the following order. In this section we fix the spherically symmetric equations and the hypersurface on which the initial data are given. In Section~\ref{sec:profile} we establish the existence and the properties of the self-similar solution by a rigorous computer-assisted computation. Since the self-similar solution is not asymptotically flat, in Section~\ref{I:sec:outer} we change the data on a hypersurface in the self-similar solution only far away from the center, thereby constructing the reference initial data $\sd_{\rm r}$, and we study the solution in the whole of their future. In the range where the time is close to 0, the solution is equal to the self-similar solution, including at places away from the center (Proposition~\ref{prop:outer}(i)). In Section~\ref{I:sec:global} we study the global structure of the maximal development and prove (1) to (6) of the theorem.

The coordinates and equations of this section are also used in Part II and Part III wherever spherically symmetric solutions are treated.

\subsection{The equations in comoving coordinates}
We take the hypersurfaces orthogonal to the world lines of the fluid particles as the hypersurfaces $t=$ const of constant time, and we take the area radius $R$ of the spheres as the spatial coordinate. We call $(t,R)$ comoving coordinates, although only the hypersurfaces $t=$ const are adapted to the fluid; $R$ is not constant along the world lines of the fluid particles. The density of the fluid is represented by $f=(4\pi\rho)^{1/4}$ of Section~\ref{subsec:reference}. For two functions $f(t,R)>0$ and $V(t,R)$, we set
\begin{gather}
M(t,R):=\int_0^Rf^4R'^2dR',\qquad\Gamma^2:=1+V^2-\frac{2M}R,\label{eq:MGamma}\\
g:=-f^{-2}dt^2+\frac1{\Gamma^2}\bigl(dR-f^{-1}V\,dt\bigr)^2+R^2d\Omega^2,\qquad\rho:=\frac{f^4}{4\pi},\qquad\mathsf u:=f\pa_t+V\pa_R\label{I:eq:metric}
\end{gather}
where $d\Omega^2$ is the metric of the unit sphere. Here $V$ is the rate of change $\mathsf u(R)$ of the area radius measured while moving with the fluid, and $M$ is the mass inside the sphere of radius $R$ (the Misner--Sharp mass \cite{MisnerSharp}). The proper time of an observer comoving with the fluid is $f^{-1}dt$. The time coordinate can be chosen in this way because, the pressure being $\frac13\rho$, the acceleration due to the pressure is the component orthogonal to the fluid of the pressure gradient divided by $\frac43\rho$ with the sign reversed, that is, of $-\nabla\log f$. The only freedom left in $t$ is the addition of a constant.

\begin{lemma}\label{lem:reduced}
Let $f>0$ and $V$ be smooth functions on a relatively open subset of $\{(t,R):R\ge0\}$ that contains, together with each of its points $(t,R)$, all the points $(t,R')$ with $0\le R'\le R$. Suppose that for $R>0$ they satisfy $\Gamma^2>0$ and
\begin{equation}\label{I:eq:red}
\begin{aligned}
\pa_tf&=-f^{-1}\Bigl\{V\pa_Rf+\frac f3\Bigl(\pa_RV+\frac{2V}R\Bigr)\Bigr\},\\
\pa_tV&=-f^{-1}\Bigl\{V\pa_RV+\Gamma^2\frac{\pa_Rf}f+\frac M{R^2}+\frac{Rf^4}3\Bigr\}.
\end{aligned}
\end{equation}
Then the $(g,\rho,\mathsf u)$ of \eqref{I:eq:metric} is a solution of the Einstein equations \eqref{eq:EE} in $R>0$. If $f(t,|x|)$ and $V(t,|x|)x/|x|$, as functions of $x\in\R^3$, are smooth also at $x=0$, then $(g,\rho,\mathsf u)$ is a smooth solution also at $R=0$. Moreover,
\begin{equation}\label{eq:mt}
\pa_RM=R^2f^4,\qquad\pa_tM=-\frac43R^2f^3V.
\end{equation}
In a region not containing $R=0$, the same conclusion holds if, instead of the integral in \eqref{eq:MGamma}, $M$ is taken to be a function satisfying \eqref{eq:mt}.
\end{lemma}
\begin{proof}
\emph{The equations for the mass and the orthonormal frame.} The first equation of \eqref{I:eq:red} gives $\pa_t(R^2f^4)=-\frac43\pa_R(R^2f^3V)$, and integrating this we obtain the second equation of \eqref{eq:mt}. In the computations below, the only information used about $M$ is \eqref{eq:mt}. Taking the orthonormal frame $e_0=\mathsf u$, $e_1=\Gamma\pa_R$, we have $e_0R=V$, $e_1R=\Gamma$, and $1-2M/R=g(\nabla R,\nabla R)=\Gamma^2-V^2$. The acceleration of the fluid is $\nabla_{\mathsf u}\mathsf u=a\,e_1$, where $a=e_1(\log f^{-1})=-\Gamma\pa_Rf/f$.

\emph{Radial expansion and conservation of energy and momentum.} The radial expansion $\theta_1:=g(\nabla_{e_1}\mathsf u,e_1)$ is computed from the metric \eqref{I:eq:metric} to be $\theta_1=\pa_RV-\mathsf u(\log\Gamma)+Va/\Gamma$. On the other hand, \eqref{eq:mt} gives $\mathsf u(M)=f\pa_tM+V\pa_RM=-\frac13R^2f^4V$, and combining this with the second equation of \eqref{I:eq:red} we obtain
\[
\mathsf u(\Gamma^2)=2V\,\mathsf u(V)-\frac{2\mathsf u(M)}R+\frac{2MV}{R^2}=-2V\Gamma^2\frac{\pa_Rf}f=2V\Gamma a,
\]
that is, $\mathsf u(\Gamma)=Va$. Hence $\theta_1=\pa_RV$. Therefore the first equation of \eqref{I:eq:red} is the same as $\mathsf u(\rho)+\frac43\rho\,(\theta_1+2V/R)=0$, and the formula for $a$ is the same as $\frac43\rho\,a=-e_1(\frac13\rho)$. These two are the components in the $e_0$ and $e_1$ directions of the conservation of energy and momentum $\nabla^\mu T_{\mu\nu}=0$.

\emph{The time and radial components of the Einstein equations.} The components of the Einstein tensor of a spherically symmetric metric in the $e_0,e_1$ directions can be written, in terms of the covariant derivative $\nabla$ of the two-dimensional metric obtained by omitting the directions along the spheres, and its $\Box=\nabla^i\nabla_i$, as
\[
G_{ij}=-\frac2R\bigl(\nabla_i\nabla_jR-g_{ij}\,\Box R\bigr)-\frac{2M}{R^3}\,g_{ij}\qquad(i,j\in\{0,1\}).
\]
For this two-dimensional metric we have $\nabla_{e_0}e_0=a\,e_1$, $\nabla_{e_1}e_1=\theta_1e_0$, and $\nabla_{e_1}e_0=\theta_1e_1$, so that $G_{ij}=8\pi T_{ij}$ is equivalent to the following three equations:
\[
e_1(e_0R)=\theta_1e_1R,\qquad e_0(e_0R)-a\,e_1R=-\frac M{R^2}-\frac{4\pi}3R\rho,\qquad e_1(e_1R)-\theta_1e_0R=\frac M{R^2}-4\pi R\rho .
\]
The first equation is $\Gamma\pa_RV=\theta_1\Gamma$, which holds. The second is the second equation of \eqref{I:eq:red}. The third is obtained by differentiating $\Gamma^2=1+(e_0R)^2-2M/R$ along $e_1$ and using the first equation and $e_1(M)=4\pi R^2\rho\,\Gamma$.

\emph{The angular components.} By spherical symmetry, the angular components of $G-8\pi T$ are the metric of the sphere multiplied by a function. By the Bianchi identity and the relation $\nabla^\mu T_{\mu\nu}=0$ shown above, the divergence of $G-8\pi T$ vanishes. Since the components in the $e_0,e_1$ directions vanish, the $e_1$ component of the divergence is $-\frac2Re_1R$ times this function. As $e_1R=\Gamma\ne0$, the function is 0.

\emph{Smoothness at the center.} By assumption, $V/R$ and $M/R^3$ are smooth functions of $x$, and $\Gamma^2-1=V^2-2M/R$ is the product of $R^2$ and a smooth function. Since $R\,dR$ is the smooth one-form $\sum_ix_idx_i$, the $g$ of \eqref{I:eq:metric} is a smooth metric also at $x=0$. The quantities $\mathsf u$ and $\rho$ are also smooth, and by continuity the equations hold also at $x=0$.
\end{proof}

In these coordinates, the sound characteristics and the radial null geodesics are given by
\begin{equation}\label{eq:speeds}
\text{sound:}\ \frac{dR}{dt}=f^{-1}\Bigl(V\pm\frac\Gamma{\sqrt3}\Bigr),\qquad\text{light:}\ \frac{dR}{dt}=f^{-1}(V\pm\Gamma).
\end{equation}
The right-hand side of \eqref{I:eq:red} is determined solely by $f$, $V$, and their first derivatives at the point of radius $R$ and by the mass $M$ inside that radius. Since the energy-momentum tensor is trace-free, the scalar curvature vanishes identically. We therefore measure the magnitude of the curvature by
\begin{equation}\label{eq:ricsq}
R_{\mu\nu}R^{\mu\nu}=64\pi^2\,T_{\mu\nu}T^{\mu\nu}=64\pi^2\cdot\frac43\rho^2=\frac{256\pi^2}3\rho^2.
\end{equation}

\subsection{Self-similar variables}
For $t<0$ we set
\begin{equation}\label{eq:ssvar}
s:=-\log(-t),\qquad y:=\frac R{t^2},\qquad f=\frac{e^{\sigma(s,y)}}{-t},\qquad V=V(s,y),\qquad M=t^2\,\sM(s,y).
\end{equation}
Then $t=-1$ corresponds to $s=0$, and $t\to0$ corresponds to $s\to\infty$. The equations \eqref{I:eq:red} and \eqref{eq:mt} take the following form:
\begin{equation}\label{eq:ss}
\begin{aligned}
\pa_s\sigma&=-1-(2y+e^{-\sigma}V)\pa_y\sigma-\frac{e^{-\sigma}}3\Bigl(\pa_yV+\frac{2V}y\Bigr),\\
\pa_sV&=-(2y+e^{-\sigma}V)\pa_yV-e^{-\sigma}\Bigl(\Gamma^2\pa_y\sigma+\frac{\sM}{y^2}+\frac{ye^{4\sigma}}3\Bigr),
\end{aligned}
\qquad\sM=\int_0^ye^{4\sigma}z^2dz,
\end{equation}
\begin{equation}\label{eq:Ms}
\Gamma^2=1+V^2-\frac{2\sM}y,\qquad\pa_s\sM=2\sM-2y\pa_y\sM-\frac43y^2e^{3\sigma}V .
\end{equation}
The system \eqref{eq:ss} does not contain $s$ explicitly. Lengths are expressed as multiples of $t^2$, and the element of proper time of the fluid is $f^{-1}dt=t^2e^{-\sigma}ds$; hence these are variables for representing solutions that contract as a whole in proportion to the remaining time, as measured by the proper time of the central particle.

\subsection{The initial hypersurface}\label{subsec:polar}
For the solutions treated in this paper, the hypersurfaces orthogonal to the fluid approach null hypersurfaces at infinity and do not become asymptotically flat initial hypersurfaces. We therefore take as the initial hypersurface $\Sigma$ a spherically symmetric spacelike hypersurface whose unit normal $n$ satisfies $n(R)=0$. This is the condition that, as seen by observers moving perpendicularly to $\Sigma$, the areas of the spheres are not changing at that instant. In numerical relativity, such hypersurfaces are called polar slices.

The data on $\Sigma$ are given by two functions of the radius $R\ge0$,
\[
f_0(R)>0,\qquad v_0(R)\in(-1,1).
\]
Here $f_0^4/4\pi$ is the density $\rho_0$, and $v_0$ is the velocity of the fluid relative to the observers moving perpendicularly to $\Sigma$ (positive outward, with the speed of light equal to 1). We assume that the functions $f_0(|x|)$ and $v_0(|x|)\,x/|x|$ of $x\in\R^3$ are smooth, also at $x=0$. We define $m$ by
\begin{equation}\label{I:eq:mdef}
m(R):=\int_0^RR'^2f_0^4\,\frac{3+v_0^2}{3(1-v_0^2)}\,dR'
\end{equation}
and assume that $2m/R<1$. If we take the metric of $\Sigma$ and the second fundamental form $K(Y_1,Y_2)=g(\nabla_{Y_1}n,Y_2)$ to be
\begin{equation}\label{I:eq:polar}
\frac{dR^2}{1-2m/R}+R^2d\Omega^2,\qquad K^R{}_R=-\frac{4Rf_0^4v_0}{3(1-v_0^2)\sqrt{1-2m/R}},\quad\text{(other components of $K$ vanish),}
\end{equation}
then the constraint equations are satisfied, as follows. Thus $(f_0,v_0)$ can be chosen freely as long as $2m/R<1$.

\emph{The Hamiltonian constraint.} Since $K^R{}_R$ is the only component of $K$, we have $(\tr K)^2=|K|^2$. Hence this constraint says that the scalar curvature $4m'/R^2$ of the metric is equal to $16\pi$ times the energy density $\rho_0(3+v_0^2)/\{3(1-v_0^2)\}$ measured by the observers moving perpendicularly to $\Sigma$. This is precisely \eqref{I:eq:mdef}.

\emph{The momentum constraint.} The radial component is $\frac2RK^R{}_R=8\pi T(n,\pa_R)$. Since $T(n,\pa_R)=-\frac43\rho_0v_0/\{(1-v_0^2)\sqrt{1-2m/R}\}$, the $K^R{}_R$ of \eqref{I:eq:polar} satisfies it. For the other components, both sides vanish by spherical symmetry.

Next we determine to which curve in the comoving coordinates $\Sigma$ corresponds. We set
\begin{equation}\label{eq:tS}
V_0:=v_0\sqrt{\frac{1-2m/R}{1-v_0^2}},\qquad\tS(R):=-2-\int_0^R\frac{f_0V_0}{1-2m/R'}\,dR'.
\end{equation}
Here the choice $\tS(0)=-2$ uses the freedom of adding a constant to $t$.

\begin{lemma}\label{lem:polar}
Let $f$, $V$, $M$ be a smooth solution of \eqref{I:eq:red} and \eqref{eq:mt}, defined in $\{t\ge\tS(R)\}$ near the curve $t=\tS(R)$, such that $(f,V,M)=(f_0,V_0,m)$ on the curve. Then the hypersurface represented by the curve $t=\tS(R)$ is spacelike with respect to the metric \eqref{I:eq:metric}, its unit normal $n$ satisfies $n(R)=0$, and the data induced on it are those constructed from $(f_0,v_0)$ as above. Moreover, on the curve,
\begin{equation}\label{eq:Sspacelike}
f-V\tS'=\frac{f\Gamma^2}{1-2M/R}>\Gamma|\tS'|.
\end{equation}
\end{lemma}
\begin{proof}
\emph{The hypersurface is spacelike.} On the curve we have $\Gamma^2-V^2=1-2m/R>0$ and $\tS'=-fV/(1-2M/R)$, so that \eqref{eq:Sspacelike} is the same as $\Gamma>|V|$. Since $\Gamma\ge\Gamma/\sqrt3$, the curve is spacelike both for light and for sound.

\emph{The unit normal.} Since $g(\pa_t,\pa_R+\tS'\pa_t)=-V/(f\Gamma^2)-(1-2M/R)\tS'/(f^2\Gamma^2)=0$, the unit normal $n$ is proportional to $\pa_t$ (the derivative with $R$ fixed), and $n(R)=0$.

\emph{The velocity of the fluid.} Let $e_R$ be the outward unit vector tangent to the hypersurface. Since $n(R)=0$, we have $e_R(R)^2=g(\nabla R,\nabla R)=1-2m/R$. Writing the four-velocity of the fluid as $\mathsf u=(n+ve_R)/\sqrt{1-v^2}$, we have $V=\mathsf u(R)=v\sqrt{(1-2m/R)/(1-v^2)}$, and hence $v=v_0$.

\emph{Mass, metric, and second fundamental form.} By \eqref{eq:mt}, the derivative of $M$ along the curve is
\[
R^2f^4+\frac43R^2f^3V\cdot\frac{fV}{1-2M/R}=R^2f^4\Bigl(1+\frac43\,\frac{v_0^2}{1-v_0^2}\Bigr)=R^2f_0^4\,\frac{3+v_0^2}{3(1-v_0^2)}
\]
which agrees with \eqref{I:eq:mdef}. The radial component of the metric is $1/e_R(R)^2$. Since $n(R)=0$, the components of the second fundamental form in the directions of the sphere vanish, and the radial component is determined by the momentum constraint.
\end{proof}

\section{The self-similar collapsing solution}\label{sec:profile}

In this section we establish the existence and the properties of the self-similar solution (Proposition~\ref{I:prop:profile}), and we determine where in it the hypersurface satisfying the condition of Section~\ref{subsec:polar} lies (Lemma~\ref{lem:exactS}). The data on this hypersurface are the basis of the reference initial data constructed in Section~\ref{I:sec:outer}.

\subsection{The equations and the computer-assisted existence proof}
We write a solution of \eqref{eq:ss} that does not depend on $s$ as $\sigma=\log H(y)$, $V=V(y)$, and use the following functions (here $'$ denotes the derivative with respect to $y$):
\begin{equation}\label{I:eq:pfun}
\begin{gathered}
\varphi:=\frac{H'}H,\qquad P:=2yH+V,\qquad Q:=3H+\frac{2V}y-\frac23H^3,\\
\bar M:=\int_0^yH^4z^2dz,\qquad\Gb^2:=1+V^2-\frac{2\bar M}y,\qquad G:=\Gb^2-3P^2 .
\end{gathered}
\end{equation}
The quantity $P/H=2y+V/H$ is the speed of the flow as seen in the self-similar coordinates $(s,y)$, and the speed of sound is $\Gb/(\sqrt3H)$. If $P>0$, then $G>0$ means that the flow is slower than sound, and $G<0$ that it is faster than sound. A point at which $G=0$ is called a \emph{sonic point}.

For solutions that do not depend on $s$, the left-hand side of \eqref{eq:Ms} vanishes, so that
\begin{equation}\label{eq:Mbar}
\bar M=y^2H^3\Bigl(yH+\frac23V\Bigr).
\end{equation}
Using this, \eqref{eq:ss} takes the following form:
\begin{equation}\label{eq:prof}
G\,\varphi=PQ,\qquad V'=-3H-\frac{2V}y-3P\varphi .
\end{equation}
Conversely, if $\bar M$ is defined by \eqref{eq:Mbar} and \eqref{eq:prof} is solved, then a solution of \eqref{eq:ss} is obtained. Indeed, if we differentiate \eqref{eq:Mbar} and substitute the second equation of \eqref{eq:prof} for $V'$, all that remains is $\bar M'=y^2H^4$. Furthermore, in order to study the initial hypersurface (Section~\ref{subsec:exactpolar}), we set
\begin{equation}\label{eq:Qpol}
\cQ(y):=1-\frac{2\bar M}y-2yHV.
\end{equation}

\begin{proposition}\label{I:prop:profile}
There is a solution $(H,V)$, $H>0$, of \eqref{eq:prof}, real analytic on $[0,\infty)$, with the following properties.
\begin{enumerate}[label=(\roman*),nosep]
\item Near $y=0$, $H$ is given by a convergent power series in $y^2$, and $V$ by the product of $y$ and a convergent power series in $y^2$. We have $H(0)=5.96701710329563$ (with an error of at most $2\times10^{-12}$).
\item There is $\Ys=0.07028790268$ (with an error of at most $10^{-10}$) such that $G>0$ on $[0,\Ys)$, $G<0$ on $(\Ys,\infty)$, and $G'(\Ys)<0$.
\item For all $y\ge0$ we have $1-2\bar M/y\ge0.5223$. For $y\ge0.0702$ we have $V>0$.
\item The functions $yH(y)$ and $V(y)/y$, regarded as functions of $1/y$, extend real analytically up to a neighborhood of $1/y=0$, and their values at $1/y=0$,
\[
w_\infty:=\lim_{y\to\infty}yH(y),\qquad V_\infty:=\lim_{y\to\infty}\frac{V(y)}y
\]
satisfy $|w_\infty-0.301885|\le10^{-6}$ and $|V_\infty-2.252835|\le10^{-5}$.
\item The function $\cQ$ has exactly one zero in $[0,\infty)$. If we denote it by $y_{\mathrm p}$, then $y_{\mathrm p}$ is a simple zero, $0.54<y_{\mathrm p}<0.70$, and $\cQ>0$ on $[0,y_{\mathrm p})$ and $\cQ<0$ on $(y_{\mathrm p},\infty)$. Moreover, $\displaystyle\int_0^{0.0702}\max\Bigl(0,-\frac{2HV}{\cQ}\Bigr)dy\le0.0431$.
\end{enumerate}
\end{proposition}
The proof is given in Appendix~\ref{I:app:computer} (Check 1, Check 2, Check 6, and Check 7).

\emph{The choice of the solution.} The computations in the appendix are carried out for all solutions for which $H(0)$ and $H(\Ys)$ lie within $10^{-12}$ of fixed numbers (for given $H(\Ys)$, the value $\varphi(\Ys)$ is a root of a quadratic equation, and the root of larger absolute value is taken); hence every solution in this range has the properties (i) to (v) of the proposition. In what follows, $(H,V)$ denotes the one among these solutions that is chosen in Section~\ref{subsec:choice}. We have not shown that there is only one such solution, and we do not use this.

\subsection{The form in the original variables}\label{subsec:origvar}
When $H$ and $V$ are returned to the original variables, the self-similar solution is
\begin{equation}\label{I:eq:exact}
f=\frac1{-t}\,H\Bigl(\frac R{t^2}\Bigr),\qquad V=V\Bigl(\frac R{t^2}\Bigr)\qquad(t<0,\ R\ge0).
\end{equation}
At the center we have $f=H(0)/(-t)$, so the density at the center becomes infinite as $t\to0$. The proper time $\tau$ of the particle at the center satisfies $d\tau=f^{-1}dt$; hence, if $\tau_*$ denotes the value of $\tau$ as $t\to0$, then $\tau_*-\tau=t^2/(2H(0))$, and
\begin{equation}\label{eq:cstar0}
4\pi\rho\,(\tau_*-\tau)^2=\frac{H(0)^2}4,\qquad\Bigl|\frac{H(0)^2}4-8.9013232778\Bigr|\le10^{-10}.
\end{equation}
On the other hand, if we fix $R>0$ and let $t\to0$, then Proposition~\ref{I:prop:profile}(iv) gives
\[
f=\frac{-t}R\,\{w_\infty+o(1)\}\to0,\qquad V=\frac R{t^2}\,\{V_\infty+o(1)\}\to\infty.
\]
That is, away from the center the fluid flies off outward at a speed approaching that of light, and its density $\rho$, measured in its rest frame, tends to 0. The solution \eqref{I:eq:exact} is the self-similar solution that Evans and Coleman \cite{EvansColeman} found numerically to be approached by the collapse of a radiation fluid at the threshold of black hole formation (the comparison with earlier computations is given in Section~\ref{subsec:compare}).

\subsection{The initial hypersurface in the self-similar solution}\label{subsec:exactpolar}
In the self-similar solution \eqref{I:eq:exact} we consider the hypersurface that satisfies the condition $n(R)=0$ of Section~\ref{subsec:polar} and passes through the center at $t=-2$. That is, let $\tS^{\mathrm{ss}}(R)$ be the solution of
\begin{equation}\label{eq:exactS}
\frac{d\tS^{\mathrm{ss}}}{dR}=-\frac{fV}{1-2M/R}\Big|_{t=\tS^{\mathrm{ss}}(R)},\qquad\tS^{\mathrm{ss}}(0)=-2.
\end{equation}

\begin{lemma}\label{lem:exactS}
The function $\tS^{\mathrm{ss}}$ is defined for all $R\ge0$. On this hypersurface, $y(R):=R/\tS^{\mathrm{ss}}(R)^2$ increases strictly from $0$ to $y_{\mathrm p}$, and $y(R)\to y_{\mathrm p}$ and $\tS^{\mathrm{ss}}(R)\to-\infty$ as $R\to\infty$. We have $\tS^{\mathrm{ss}}<-1.9$, and in the range where $y(R)\ge0.0702$, $\tS^{\mathrm{ss}}$ is strictly decreasing. Moreover, there is some $c>0$ such that $|(R\pa_R)^j(y(R)-y_{\mathrm p})|\le C_jR^{-c}$ ($R\ge1$) for each $j\ge0$.
\end{lemma}
\begin{proof}
Set $\Theta:=(\tS^{\mathrm{ss}})^2$. From $f=H/(-t)$ we obtain $d\Theta/dR=2HV/(1-2\bar M/y)$. Rewriting this using $R=y\Theta$, we obtain
\begin{equation}\label{eq:yslice}
R\frac{dy}{dR}=\frac{y\,\cQ(y)}{1-2\bar M/y},\qquad\frac{d\log\Theta}{dy}=\frac{2HV}{\cQ(y)}.
\end{equation}

\emph{Behavior of $y$.} The first equation is autonomous with respect to $\log R$. By Proposition~\ref{I:prop:profile}(v), the solution with $y\to0$ as $R\to0$ increases strictly up to $y_{\mathrm p}$. Since $y_{\mathrm p}$ is a simple zero of the right-hand side, and the derivative of the right-hand side there is negative, $y$ approaches $y_{\mathrm p}$ exponentially fast in $\log R$. The right-hand side is a smooth function of $y$ that vanishes at $y_{\mathrm p}$; hence, applying $R\pa_R$ to this equation repeatedly, we see that the derivatives of all orders also tend to 0 at the same rate.

\emph{Behavior of $\tS^{\mathrm{ss}}$.} We have $V<0$ only when $y<0.0702$; hence the second equation and the last inequality of Proposition~\ref{I:prop:profile}(v) give $\log\Theta\ge\log4-0.0431$, that is, $|\tS^{\mathrm{ss}}|\ge2e^{-0.0216}>1.9$. For $y\ge0.0702$ we have $V>0$, so $\Theta$ is increasing. Since $\cQ$ has a simple zero at $y_{\mathrm p}$, we have $\Theta\to\infty$ as $y\to y_{\mathrm p}$, and therefore $R=y\Theta\to\infty$. Hence $\tS^{\mathrm{ss}}$ is defined for all $R\ge0$.
\end{proof}

We write the data on this hypersurface as $(f_0^{\mathrm{ss}},v_0^{\mathrm{ss}})$. By Lemma~\ref{lem:polar} and $\Gamma^2-V^2=1-2M/R$, the velocity of the fluid is $V/\Gamma$; hence, using the $y(R)$ of Lemma~\ref{lem:exactS},
\begin{equation}\label{eq:d0}
f_0^{\mathrm{ss}}(R)=\frac{H(y(R))}{|\tS^{\mathrm{ss}}(R)|},\qquad v_0^{\mathrm{ss}}(R)=\frac{V(y(R))}{\Gb(y(R))}.
\end{equation}
Since $y(R)\to y_{\mathrm p}$ as $R\to\infty$, $f_0^{\mathrm{ss}}$ decreases only at the rate $R^{-1/2}$, and the density only at the rate $R^{-2}$. The total mass is infinite, and these data are not asymptotically flat. In the next section we therefore change them only far away from the center.

\section{The solution away from the center}\label{I:sec:outer}

In this section we fix the reference initial data $\sd_{\rm r}$ (Section~\ref{subsec:refdata}), show that a solution exists in the whole of their future (Proposition~\ref{prop:outer}), and study the properties of the solution (Lemma~\ref{lem:bounds}). The idea is as follows. Let $\Rc(t)$ be a measure of the size of the region in which the self-similar collapse is taking place at time $t$; then the self-similar solution is expressed by functions of $\Rc(t)/R$ only. If the far part of the initial data is made to vary slowly with respect to $\log R$, then near each time the solution is well approximated by solutions expressed by functions of $\Rc(t)/R$ only, that is, by solutions of ordinary differential equations. Moreover, the initial hypersurface extends to $t\to-\infty$ in the far region. At a time $t$ at which it passes through the far region, the solution, including the places far from the center, is determined only by the part of the initial data whose radius is at most a constant multiple of $\Rc(t)$. Hence, if the initial data are changed only at sufficiently large radii, there is such a time at which the solution is still equal to the self-similar solution at all radii, and from then on, up to $t=0$, it remains the self-similar solution.

\subsection{Coordinates in the far region}\label{subsec:outvar}
We take a smooth positive function $\bar f(R)$ (the way it is chosen is described in Section~\ref{subsec:slow}) and, with $\xi:=\log R$, set
\begin{equation}\label{eq:hbar}
\vartheta(R):=R\,\bar f(R),\qquad p(\xi):=\frac{d\log\vartheta}{d\xi},\qquad\kappa(\xi):=R^2\,\bar f(R)^4.
\end{equation}
We assume $p\ge\frac16$. Since $d\log\vartheta/d\xi=p\ge\frac16$, $\vartheta$ is then a strictly increasing function from $(0,\infty)$ onto $(0,\infty)$. Here $\kappa$ represents the strength of gravity, and $d\kappa/d\xi=(4p-2)\kappa$. For $t<0$ we define $\Rc(t)$ by $\vartheta(\Rc(t))=-t$, and we set
\begin{equation}\label{I:eq:outvar}
X:=\log\Rc(t),\qquad\eta:=\frac{\Rc(t)}R,\qquad f=\bar f(\Rc(t))\,\eta\,\sw,\qquad V=\frac{\sv}\eta,\qquad M=\Rc(t)\,\sN.
\end{equation}
Then $X$ is a decreasing function of $t$, and $t\to0$ corresponds to $X\to-\infty$. Letting $R\to\infty$ with $t$ fixed corresponds to $\eta\to0$. When $\sw,\sv,\sN$ are regarded as functions of $(X,\eta)$, the equations \eqref{I:eq:red} and \eqref{eq:mt} take the following form:
\begin{equation}\label{I:eq:outer}
\begin{gathered}
\pa_X\log\sw+\Bigl(\eta+\frac{p\sv}\sw\Bigr)\pa_\eta\log\sw+\frac p{3\sw}\pa_\eta\sv=-p,\\
\pa_X\sv+\Bigl(\eta+\frac{p\sv}\sw\Bigr)\pa_\eta\sv+\frac{p\,\sG^2}\sw\pa_\eta\log\sw=\sv-\frac p\sw\Bigl(\eta-3\sN\eta^2-\frac{\kappa\eta^3\sw^4}3\Bigr),\\
\pa_\eta\sN=-\kappa\sw^4,\qquad\pa_X\sN=-\eta\pa_\eta\sN-\sN+\frac43p\,\kappa\sw^3\sv,\qquad\sG^2:=\eta^2+\sv^2-2\sN\eta^3 .
\end{gathered}
\end{equation}
Here $p$ and $\kappa$ take their values at $X$. Since $\Gamma=\sG/\eta$ and $M/R=\eta\sN$, the equations have no singularity even at $\eta=0$.

When the first equation is multiplied by $3\sG^2$, the first two equations take the symmetric form
\begin{equation}\label{eq:symm}
\begin{pmatrix}3\sG^2(\eta+\frac{p\sv}\sw)&\frac{p\,\sG^2}\sw\\\frac{p\,\sG^2}\sw&\eta+\frac{p\sv}\sw\end{pmatrix}\pa_\eta\begin{pmatrix}\log\sw\\\sv\end{pmatrix}
+\begin{pmatrix}3\sG^2&0\\0&1\end{pmatrix}\pa_X\begin{pmatrix}\log\sw\\\sv\end{pmatrix}=\begin{pmatrix}-3p\,\sG^2\\\sv-\frac p\sw(\eta-3\sN\eta^2-\frac13\kappa\eta^3\sw^4)\end{pmatrix}.
\end{equation}
When $\sw>0$ and $\sG^2>0$, the condition for the coefficient matrix of $\pa_\eta$ to be positive definite is
\begin{equation}\label{eq:hyp}
A:=\eta\sw+p\,\sv>0,\qquad\mathsf D:=A^2-\frac{p^2\sG^2}3>0.
\end{equation}
In this case \eqref{I:eq:outer} is a symmetric hyperbolic system in which decreasing $\eta$ plays the role of time (the physical time $t$ corresponds to $X$). The sound characteristics are given by $d\eta/dX=\eta+p\sv/\sw\pm p\sG/(\sqrt3\sw)$; hence, more generally, the condition for data on a curve $\eta=\hat\eta(X)$ to determine the solution on the side of smaller $\eta$ is
\begin{equation}\label{eq:spacelike}
\hat\eta'(X)<\eta+\frac{p\sv}\sw-\frac{p\,\sG}{\sqrt3\,\sw}=\frac{A-p\,\sG/\sqrt3}{\sw}.
\end{equation}
The radial null geodesics satisfy
\begin{equation}\label{eq:rays}
\text{outgoing:}\ \frac{d\eta}{dX}=\eta+\frac{p(\sv+\sG)}\sw,\qquad\text{ingoing:}\ \frac{d\eta}{dX}=\eta\Bigl\{1-\frac{p\,\eta(1-2\eta\sN)}{\sw(\sG+\sv)}\Bigr\}.
\end{equation}
In the formula for the ingoing geodesics we have used $\sG^2-\sv^2=\eta^2(1-2\eta\sN)$. Toward the future, $X$ decreases.

\subsection{Solutions independent of $X$}\label{subsec:family}
Consider the case in which $p$ and $\kappa$ are constants. Since $\kappa$ can be a nonzero constant only when $p=\frac12$, we assume that $p=\frac12$, or that $\kappa=0$ (the equations with gravity neglected). Let $(w,v,\mathsf n)(\eta)$ be functions independent of $X$ on an interval on which $w>0$ and the $\mathsf D$ of \eqref{eq:hyp} is not zero. Then the condition that they satisfy \eqref{I:eq:outer} is equivalent to
\begin{equation}\label{eq:state}
\begin{gathered}
\mathsf D\,\frac{w'}w=-p\,wA-\frac p3\mathsf L,\qquad\mathsf D\,v'=A\mathsf L+p^2\sG^2w,\\
\mathsf n=\kappa\Bigl(\eta w^4+\frac43p\,w^3v\Bigr),\qquad\mathsf L:=vw-p\Bigl(\eta-3\mathsf n\eta^2-\frac{\kappa\eta^3w^4}3\Bigr)
\end{gathered}
\end{equation}
(here $'=d/d\eta$, and $A,\mathsf D,\sG$ are the expressions in \eqref{eq:hyp} and \eqref{I:eq:outer} with $(w,v,\mathsf n)$ substituted). Indeed, when the first two equations of \eqref{I:eq:outer} are multiplied by $w$, they become linear equations for $w'/w$ and $v'$ whose determinant is $\mathsf D$, and solving them gives the first two equations of \eqref{eq:state}. The equation for $\mathsf n$ is obtained by eliminating $\pa_\eta\sN$ from the two equations for $\sN$ in \eqref{I:eq:outer}; conversely, differentiating it and using the first equation of \eqref{I:eq:outer} and $p=\frac12$ (if $\kappa=0$, there is nothing to show), we obtain $\mathsf n'=-\kappa w^4$.

We use the $w_\infty$ and $V_\infty$ of Proposition~\ref{I:prop:profile}(iv). Let
\[
\mathfrak P:=\{(\tfrac12,\nu):0\le\nu\le1\}\cup\{(p,0):\tfrac16\le p\le\tfrac12\}
\]
and for $(p,\nu)\in\mathfrak P$ let $U_{p,\nu}(\eta)=(\log w,v,\mathsf n)(\eta)$ be the solution of \eqref{eq:state} with $\kappa=\nu V_\infty^2$ for which $w(0)=w_\infty$ and $v(0)=1$. For the self-similar solution, if we set $\bar f=V_\infty^{1/2}R^{-1/2}$, then $p=\frac12$, $\kappa=V_\infty^2$, $\Rc=t^2/V_\infty$,
\begin{equation}\label{eq:ssout}
\eta=\frac1{V_\infty y},\qquad w=yH,\qquad v=\frac V{V_\infty y},\qquad\mathsf n=V_\infty\bar M
\end{equation}
and it is equal to $U_{1/2,1}(\eta)$. That is, $\nu=1$ represents the self-similar solution, and $\nu=0$ represents the case in which gravity is negligible.

In a solution independent of $X$, a hypersurface on which $\eta$ is constant satisfies the condition $n(R)=0$ of Section~\ref{subsec:polar} exactly when this constant is a zero of the following function:
\begin{equation}\label{eq:polfun}
\cQ_{p,\nu}(\eta):=p\,\eta(1-2\eta\mathsf n)-wv .
\end{equation}
Indeed, on a curve satisfying $dt/dR=-fV/(1-2M/R)$ in a solution independent of $X$, we have
\begin{equation}\label{eq:polflow}
\frac{dX}{d\log R}=\frac{wv}{p\,\eta(1-2\eta\mathsf n)},\qquad\frac{d\log\eta}{d\log R}=-\frac{\cQ_{p,\nu}(\eta)}{p\,\eta(1-2\eta\mathsf n)}.
\end{equation}
For the self-similar solution, $\cQ_{1/2,1}(\eta)=\cQ(y)/(2V_\infty y)$ (here $\cQ$ is the function of \eqref{eq:Qpol}).

\begin{proposition}\label{I:prop:family}
For each $(p,\nu)\in\mathfrak P$ there is a number $\eta_{\mathrm e}(p,\nu)>0$ such that $U_{p,\nu}(\eta)$ exists on $0\le\eta\le\eta_{\mathrm e}$, and there
\[
w\ge0.18,\quad v\ge0.99,\quad A\ge0.16,\quad\mathsf D\ge0.018,\quad1-2\eta\mathsf n\ge0.84.
\]
The function $\cQ_{p,\nu}$ has exactly one zero $\eta_{\mathrm p}(p,\nu)$ in $[0,\eta_{\mathrm e}]$, and $\eta_{\mathrm p}<\eta_{\mathrm e}$, $\cQ_{p,\nu}'(\eta_{\mathrm p})>0$, $0.64\le\eta_{\mathrm p}\le3.75$. At $\eta=\eta_{\mathrm p}$ we have $0.669\le v/\sG\le0.916$, and for $(p,\nu)=(\frac16,0)$ we have $0.669\le v/\sG\le0.680$ there.
\end{proposition}
The proof is given in Appendix~\ref{I:app:computer} (Check 6 and Check 7).

Since $\mathfrak P$ is compact and the solutions are smooth in $\eta$ and the parameters, there are $\eta_*\in(0,\frac1{100}]$ and $c_{\mathrm h}>0$ such that, for all $(p,\nu)\in\mathfrak P$, $U_{p,\nu}(\eta)$ exists on
\begin{equation}\label{eq:margin}
-2\eta_*\le\eta\le\eta_{\mathrm p}(p,\nu)+2\eta_*
\end{equation}
and there $w,v,A,\mathsf D,\sG^2\ge c_{\mathrm h}$ and $1-2\eta\mathsf n\ge0.83$. The function $\eta_{\mathrm p}(p,\nu)$ is smooth on each of the two line segments that make up $\mathfrak P$.

\subsection{The slowly varying structure in the far region}\label{subsec:slow}
We choose the function $\bar f$, which gives the reference size in the far region, as follows. Where $R$ is small, we take it to be $V_\infty^{1/2}R^{-1/2}$, the same as for the self-similar solution. In order to make the total mass finite, we take it to be a constant multiple of $R^{-5/6}$ in the far region (the density is then a constant multiple of $R^{-10/3}$). In between, we let it vary slowly with respect to $\log R$. First, we lower $p$ from $\frac12$ to $\frac12-\delta$, so that the strength of gravity $\kappa$ decreases slowly. Once $\kappa$ has become sufficiently small, we lower $p$ to $\frac16$ over an interval of length $1/\delta$.

In formulas, this reads as follows. Let $\chi_1$ be a smooth monotone function that is 0 on $(-\infty,0]$ and 1 on $[1,\infty)$. For $\delta\in(0,\frac1{20})$ and $\xi_{\mathrm c}\ge1$ we set
\begin{equation}\label{eq:pdef}
p(\xi):=\frac12-\delta\,\chi_1(\xi-\xi_{\mathrm c})-\Bigl(\frac13-\delta\Bigr)\chi_1\bigl(\delta(\xi-\xi_3)\bigr)
\end{equation}
and let $\bar f$ be the function such that $\bar f=V_\infty^{1/2}R^{-1/2}$ for $\xi\le\xi_{\mathrm c}$ and $d\log\bar f/d\xi=p-1$. Then $\nu(\xi):=\kappa/V_\infty^2$ is equal to 1 for $\xi\le\xi_{\mathrm c}$ and satisfies $\nu'=(4p-2)\nu\le0$. We choose $\xi_3$ as follows. Let $\xi_2$ be the point at which $\nu=\delta$ when the last term of \eqref{eq:pdef} is omitted ($\xi_2>\xi_{\mathrm c}+1$ because $\delta$ is small), and let $\xi_3:=\xi_2+1$. Further, we set
\begin{equation}\label{eq:path}
p_{\mathrm s}(\xi):=\frac12-\frac13\chi_1\bigl(\delta(\xi-\xi_3)\bigr),\qquad\nu_{\mathrm s}(\xi):=\nu(\xi)\{1-\chi_1(\xi-\xi_2)\}.
\end{equation}
These have the following properties.
\begin{enumerate}[label=(\alph*),nosep]
\item For each $\xi$ we have $(p_{\mathrm s},\nu_{\mathrm s})(\xi)\in\mathfrak P$, and for $\xi\le\xi_{\mathrm c}$ it is equal to $(\frac12,1)$.
\item We have $|p-p_{\mathrm s}|\le\delta$ and $|\nu-\nu_{\mathrm s}|\le\delta$. The derivatives of order $j$ ($j\ge1$) of $p-p_{\mathrm s}$, $\nu-\nu_{\mathrm s}$, $p_{\mathrm s}$, and $\nu_{\mathrm s}$ are at most $\delta$ times a constant depending only on $j$. Indeed, $|4p-2|\le4\delta$ for $\xi\le\xi_3$, and $\nu\le\delta$ for $\xi\ge\xi_2$, so that $|\nu'|\le C\delta$ always.
\item For $\xi\ge\xi_3+1/\delta$ we have $p=\frac16$, and $\bar f$ is a constant multiple of $R^{-5/6}$. We always have $\frac16\le p\le\frac12$.
\end{enumerate}
For $X\in\R$ we write $\eta_{\mathrm p}(X):=\eta_{\mathrm p}(p_{\mathrm s}(X),\nu_{\mathrm s}(X))$. By (b), the derivatives of order $j$ ($j\ge1$) of $\eta_{\mathrm p}(X)$ are at most $C_j\delta$. For $X\le\xi_{\mathrm c}$ we have $\eta_{\mathrm p}(X)=\eta_{\mathrm p}(\frac12,1)$. We set
\[
U_{\mathrm{app}}(X,\eta):=U_{p_{\mathrm s}(X),\nu_{\mathrm s}(X)}(\eta)\qquad\bigl(X\in\R,\ -2\eta_*\le\eta\le\eta_{\mathrm p}(X)+2\eta_*\bigr).
\]

\begin{lemma}\label{lem:uapp}
The function $U_{\mathrm{app}}$ is smooth, and its derivatives of order $j$ are bounded by a constant depending only on $j$ (not on $\delta$ or $\xi_{\mathrm c}$). When $U_{\mathrm{app}}$ is substituted for $(\log\sw,\sv,\sN)$, the difference between the two sides of each equation of \eqref{I:eq:outer} is, for each $j$, at most $C_j\delta$ including its derivatives of order at most $j$. For $X\le\xi_{\mathrm c}$, $U_{\mathrm{app}}$ is a solution of \eqref{I:eq:outer} and is equal to the self-similar solution.
\end{lemma}
\begin{proof}
In the range where $\nu_{\mathrm s}$ varies ($\xi_{\mathrm c}\le\xi\le\xi_3$) we have $p_{\mathrm s}=\frac12$, in the range where $p_{\mathrm s}$ varies ($\xi\ge\xi_3$) we have $\nu_{\mathrm s}=0$, and at $\xi=\xi_3$ all derivatives of both vanish; hence $U_{\mathrm{app}}$ is smooth. Since $U_{p,\nu}(\eta)$ is a solution of \eqref{I:eq:outer} when $p$ and $\kappa=\nu V_\infty^2$ are constants, the difference that arises on substituting $U_{\mathrm{app}}$ is the sum of $\pa_XU_{\mathrm{app}}$ (a linear expression in $p_{\mathrm s}'$ and $\nu_{\mathrm s}'$) and terms that have $p-p_{\mathrm s}$ or $\nu-\nu_{\mathrm s}$ as a factor. The assertion therefore follows from (b). For $X\le\xi_{\mathrm c}$ all of these vanish.
\end{proof}

\subsection{The constants and the choice of the reference initial data}\label{subsec:refdata}
\emph{Constants.} We fix them in the following order.
\begin{enumerate}[label=(\arabic*),nosep]
\item The numbers determined only by the self-similar solution and the family of solutions independent of $X$. These are the $\eta_*$ and $c_{\mathrm h}$ of \eqref{eq:margin}, and the radius $R_\flat$ at which $y(R_\flat)=0.0703$ on the hypersurface of Lemma~\ref{lem:exactS}. In addition, for $U_{p,\nu}$ in the range of \eqref{eq:margin}, the right-hand side of \eqref{eq:spacelike} is bounded below by a positive number (by $\mathsf D=(A-p\sG/\sqrt3)(A+p\sG/\sqrt3)\ge c_{\mathrm h}$). Let $c_{\mathrm s}$ be half of this lower bound, and set $C_{\mathrm s}:=4/c_{\mathrm s}$. Below, $C$ and $C_j$ denote constants depending only on these numbers; when they depend also on other constants, we say so.
\item Let $\epsilon_1>0$ be the allowed size of the difference between the solution and $U_{\mathrm{app}}$. We take $\epsilon_1$ small depending only on the numbers in (1). If $\epsilon_1$ and the $\delta$ of (3) are small, then for functions whose difference from $U_{\mathrm{app}}$ is at most $\epsilon_1$, the conditions \eqref{eq:hyp} hold, and the right-hand side of \eqref{eq:spacelike} is at least $c_{\mathrm s}$. The only other place where the smallness of $\epsilon_1$ is used is the inequalities of Lemma~\ref{lem:bounds}.
\item We take $\delta$ small depending on $\epsilon_1$.
\item We take $R_\sharp$ large depending on $\delta$. With $X_\sharp:=\log R_\sharp-1-C_{\mathrm s}$, the conditions are the following three. (a) For the $c$ of Lemma~\ref{lem:exactS}, $e^{-c(X_\sharp-2)}\le\delta$. (b) $e^{X_\sharp-2}\ge R_\flat$. (c) $-V_\infty^{1/2}e^{(X_\sharp-1)/2}$ is smaller than the minimum of $\tS^{\mathrm{ss}}(R)$ over $0\le R\le R_\flat$. All of them hold if $R_\sharp$ is large; hence $R_\sharp$ can be taken arbitrarily large. In Part III we take it even larger in order to satisfy other conditions. We set $\xi_{\mathrm c}:=\log R_\sharp+2$.
\end{enumerate}
The meaning of $X_\sharp$ is as follows. When \eqref{I:eq:outer} is solved in the direction of decreasing $\eta$, the solution at a point $(X,\eta)$ is determined only by the data in the range from $X$ to $X+C_{\mathrm s}$. This is because the length of the range of $\eta$ is at most 4, and $d\eta/dX\ge c_{\mathrm s}$ along the sound characteristics. Since $\sd_{\rm r}$ is equal to the data of the self-similar solution for $R\le R_\sharp$, it follows that for $X\le X_\sharp$ the solution is equal to the self-similar solution (Proposition~\ref{prop:outer}(i)).

\emph{The form in the far region.} Since $|\eta_{\mathrm p}'/\eta_{\mathrm p}|\le C\delta$, the derivative of the function $X\mapsto X-\log\eta_{\mathrm p}(X)$ is at least $\frac12$; hence it is a strictly increasing function from $\R$ onto $\R$. Using its inverse, for $R>0$ we define $\mathsf X(R)$ by $R=e^{\mathsf X}/\eta_{\mathrm p}(\mathsf X)$. We set $X=\mathsf X(R)$ and, using the values $w,v,\mathsf n$ of $U_{\mathrm{app}}(X,\,\cdot\,)$ at $\eta=\eta_{\mathrm p}(X)$ and the $\sG$ determined by them, we set
\begin{equation}\label{eq:dapp}
f_0^{\mathrm{app}}(R):=\bar f(e^X)\,\eta_{\mathrm p}\,w,\qquad v_0^{\mathrm{app}}(R):=\frac v\sG.
\end{equation}

\emph{Difference from the data on the hypersurface in the self-similar solution.} In the range where $X\le\xi_{\mathrm c}$, $U_{\mathrm{app}}$ is the self-similar solution, so that \eqref{eq:dapp} reads $f_0^{\mathrm{app}}=H(y_{\mathrm p})(y_{\mathrm p}/R)^{1/2}$ and $v_0^{\mathrm{app}}=(V/\Gb)(y_{\mathrm p})$. These are equal to the expressions for $(f_0^{\mathrm{ss}},v_0^{\mathrm{ss}})$ in \eqref{eq:d0} with $y(R)$ replaced by its limit $y_{\mathrm p}$ as $R\to\infty$. Hence, by Lemma~\ref{lem:exactS}, for each $j\ge0$,
\begin{equation}\label{eq:d0app}
\bigl|(R\pa_R)^j(\log f_0^{\mathrm{ss}}-\log f_0^{\mathrm{app}})\bigr|+\bigl|(R\pa_R)^j(v_0^{\mathrm{ss}}-v_0^{\mathrm{app}})\bigr|\le C_jR^{-c}\qquad(1\le R\le eR_\sharp)
\end{equation}
(since $\eta_{\mathrm p}(\frac12,1)=1/(V_\infty y_{\mathrm p})<1$, we have $\mathsf X(R)<\xi_{\mathrm c}$ for $R\le eR_\sharp$).

\emph{Definition of $\sd_{\rm r}$.} Let $\chi_\sharp(R):=\chi_1(\log(R/R_\sharp))$ and set
\begin{equation}\label{eq:refdata}
\log f_0:=(1-\chi_\sharp)\log f_0^{\mathrm{ss}}+\chi_\sharp\log f_0^{\mathrm{app}},\qquad v_0:=(1-\chi_\sharp)v_0^{\mathrm{ss}}+\chi_\sharp v_0^{\mathrm{app}}.
\end{equation}
Let $\sd_{\rm r}$ be the initial data constructed from this $(f_0,v_0)$ as in Section~\ref{subsec:polar}. Let $m$, $V_0$, $\tS$ be those determined from this $(f_0,v_0)$ by \eqref{I:eq:mdef} and \eqref{eq:tS}, and let $\Sigma$ be the hypersurface represented by the curve $t=\tS(R)$. The fact that $2m/R<1$ is shown in Lemma~\ref{I:lem:slice}(i).

\emph{Properties of $\sd_{\rm r}$.} The data $\sd_{\rm r}$ are spherically symmetric, smooth initial data, and the density is positive everywhere. For $R\le R_\sharp$ they are equal to the data on the hypersurface $t=\tS^{\mathrm{ss}}(R)$ in the self-similar solution. Sufficiently far away, $f_0$ is a constant multiple of $R^{-5/6}$, and $v_0$ is a constant with $0.669\le v_0\le0.680$. Consequently, the density is a constant multiple of $R^{-10/3}$, and $m$ approaches a finite value $m_\infty$ as $R\to\infty$. Here $m_\infty$ is the total mass (ADM mass) of $\sd_{\rm r}$. The difference between the metric in \eqref{I:eq:polar} and the flat metric is of order $R^{-1}$, the second fundamental form is of order $R^{-7/3}$, and each differentiation improves these orders by a factor $R^{-1}$, since sufficiently far away $f_0$ is a constant multiple of a power of $R$ and $v_0$ is constant; hence $\sd_{\rm r}$ is asymptotically flat.

\subsection{The position of the initial hypersurface}\label{subsec:slicepos}
For $R>0$, we write $(X_\Sigma(R),\eta_\Sigma(R))$ for the $(X,\eta)$ coordinates of the point of $\Sigma$ with radius $R$. That is, $\vartheta(e^{X_\Sigma})=-\tS(R)$ and $\eta_\Sigma=e^{X_\Sigma}/R$.

\begin{lemma}\label{I:lem:slice}
The following hold. The constants $C$ and $C_j$ depend neither on $\delta$ nor on $R_\sharp$.
\begin{enumerate}[label=(\roman*),nosep]
\item We have $\sup_R2m/R<1$. For $0\le R\le R_\sharp$, $\tS$, $m$, and $V_0$ are equal to their values on the hypersurface $t=\tS^{\mathrm{ss}}(R)$ in the self-similar solution.
\item For $R\ge e^{X_\sharp-2}$ and $j\ge0$,
\begin{gather*}
\bigl|(R\pa_R)^j(X_\Sigma(R)-\mathsf X(R))\bigr|+\bigl|(R\pa_R)^j\bigl(\eta_\Sigma(R)-\eta_{\mathrm p}(X_\Sigma(R))\bigr)\bigr|\le C_j\delta,\\
\bigl|(R\pa_R)^j\{(\log\sw,\sv,\sN)-U_{\mathrm{app}}\}(X_\Sigma(R),\eta_\Sigma(R))\bigr|\le C_j\delta.
\end{gather*}
Here $(\sw,\sv,\sN)$ are the values determined by \eqref{I:eq:outvar} from $(f_0,V_0,m)$ on $\Sigma$.
\item For $R\ge R_\flat$ we have $V_0>0$, $\tS$ is strictly decreasing, and $X_\Sigma$ is strictly increasing. As $R\to\infty$, we have $\tS\to-\infty$ and $X_\Sigma\to\infty$.
\item The part of $\Sigma$ with $R\ge R_\flat$ is the graph $\eta=\hat\eta_\Sigma(X)$ of a smooth function with domain $X\ge X_\Sigma(R_\flat)$. For $X\ge X_\sharp-2$ we have $|\hat\eta_\Sigma(X)-\eta_{\mathrm p}(X)|\le C\delta$, and the derivatives of order $j$ ($j\ge1$) of $\hat\eta_\Sigma$ are at most $C_j\delta$.
\item A point of $\Sigma$ with $R\ge R_\flat$ and $X_\Sigma(R)\le\log R_\sharp-1$ satisfies $R<R_\sharp$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $R\le R_\sharp$ we have $(f_0,v_0)=(f_0^{\mathrm{ss}},v_0^{\mathrm{ss}})$, and $m$ and $\tS$ are determined by the integrals from the center in \eqref{I:eq:mdef} and \eqref{eq:tS}. The second part of (i) follows from this. The first part of (i) follows from Proposition~\ref{I:prop:profile}(iii) for $R\le R_\sharp$, and for $R\ge R_\sharp$ it is shown in the course of the proof of (ii).

(ii) In this proof, $O(\delta)$ denotes a quantity whose derivatives of order $j$ with respect to $R\pa_R$ are at most $C_j\delta$ for each $j\ge0$. For $e^{X_\sharp-2}\le R\le R_\sharp$, (i) and \eqref{eq:ssout} give $X_\Sigma(R)=\log\{R/(V_\infty y(R))\}$ and $\eta_\Sigma(R)=1/(V_\infty y(R))$, and $\mathsf X(R)$ and $\eta_{\mathrm p}$ are given by these expressions with $y(R)$ replaced by $y_{\mathrm p}$ (by condition (b), $R\ge R_\flat$, so $y(R)\ge0.0703$ and $\log\{R/(V_\infty y(R))\}\le\log R_\sharp+\log6.4<\log R_\sharp+2=\xi_{\mathrm c}$; hence \eqref{eq:ssout} applies). The assertion therefore follows from Lemma~\ref{lem:exactS} and condition (a) on $R_\sharp$. In what follows, let $R\ge R_\sharp$. By \eqref{eq:d0app} and \eqref{eq:refdata}, $\log f_0=\log f_0^{\mathrm{app}}+O(\delta)$ and $v_0=v_0^{\mathrm{app}}+O(\delta)$. Let $X=\mathsf X(R)$, and let $\eta_{\mathrm p},w,v,\mathsf n,\sG$ be those of \eqref{eq:dapp}. From $R=e^X/\eta_{\mathrm p}$ and $\kappa=e^{2X}\bar f(e^X)^4$ we obtain
\[
R^2(f_0^{\mathrm{app}})^4=\kappa(X)\,\eta_{\mathrm p}^2w^4,\qquad R\,f_0^{\mathrm{app}}=\vartheta(e^X)\,w.
\]

\emph{Mass.} Setting $\mathsf m(R):=m/R$, we obtain from \eqref{I:eq:mdef}
\[
R\frac{d\mathsf m}{dR}=R^2f_0^4\,\frac{3+v_0^2}{3(1-v_0^2)}-\mathsf m.
\]
We compute the first term on the right-hand side. In the family of solutions independent of $X$, at $\eta=\eta_{\mathrm p}$ we have
\begin{equation}\label{eq:sliceid}
\nu_{\mathrm s}V_\infty^2\,\eta_{\mathrm p}^2w^4\,\frac{3+v^2/\sG^2}{3(1-v^2/\sG^2)}=\eta_{\mathrm p}\mathsf n.
\end{equation}
Indeed, if $\nu_{\mathrm s}=0$, both sides vanish. If $\nu_{\mathrm s}\ne0$, then $p_{\mathrm s}=\frac12$, and since $\eta_{\mathrm p}$ is a zero of \eqref{eq:polfun}, we have $wv=\frac12\eta_{\mathrm p}(1-2\eta_{\mathrm p}\mathsf n)$, so that $\sG^2-v^2=\eta_{\mathrm p}^2(1-2\eta_{\mathrm p}\mathsf n)=2\eta_{\mathrm p}wv$. Hence the left-hand side is
\[
\nu_{\mathrm s}V_\infty^2\,\eta_{\mathrm p}^2w^4\Bigl(1+\frac{4v^2}{3(\sG^2-v^2)}\Bigr)=\nu_{\mathrm s}V_\infty^2\,\eta_{\mathrm p}\Bigl(\eta_{\mathrm p}w^4+\frac23w^3v\Bigr)
\]
which is equal to the right-hand side by the equation for $\mathsf n$ in \eqref{eq:state}. Since $\kappa(X)/V_\infty^2-\nu_{\mathrm s}(X)=O(\delta)$, the first term on the right-hand side of the equation for $\mathsf m$ is $\eta_{\mathrm p}\mathsf n+O(\delta)$. Since $R\pa_R(\eta_{\mathrm p}\mathsf n)=O(\delta)$, we obtain
\[
R\frac d{dR}(\mathsf m-\eta_{\mathrm p}\mathsf n)=-(\mathsf m-\eta_{\mathrm p}\mathsf n)+O(\delta).
\]
Since $\mathsf m-\eta_{\mathrm p}\mathsf n=O(\delta)$ at $R=R_\sharp$, we have $\mathsf m=\eta_{\mathrm p}\mathsf n+O(\delta)$ for all $R\ge R_\sharp$. In particular, Proposition~\ref{I:prop:family} gives $1-2\mathsf m\ge0.83$, which proves the first part of (i).

\emph{Time.} From $V_0=v_0\sqrt{(1-2\mathsf m)/(1-v_0^2)}$ and $\sG^2-v^2=\eta_{\mathrm p}^2(1-2\eta_{\mathrm p}\mathsf n)$ we obtain $V_0=v/\eta_{\mathrm p}+O(\delta)$, and
\[
-R\,\tS'=\frac{R\,f_0V_0}{1-2\mathsf m}=\vartheta(e^X)\Bigl\{\frac{wv}{\eta_{\mathrm p}(1-2\eta_{\mathrm p}\mathsf n)}+O(\delta)\Bigr\}=\vartheta(e^X)\{p(X)+O(\delta)\}.
\]
In the last equality we have used $\cQ_{p_{\mathrm s},\nu_{\mathrm s}}(\eta_{\mathrm p})=0$ and $p-p_{\mathrm s}=O(\delta)$. Setting $\mathsf Z(R):=-\tS(R)/\vartheta(e^{\mathsf X(R)})$, we therefore obtain from $d\mathsf X/d\log R=1+O(\delta)$
\[
R\frac{d\mathsf Z}{dR}=p(X)(1-\mathsf Z)+O(\delta)(1+\mathsf Z).
\]
Since $p\ge\frac16$, and $\mathsf Z=(y_{\mathrm p}/y(R_\sharp))^{1/2}=1+O(\delta)$ at $R=R_\sharp$, we have $\mathsf Z=1+O(\delta)$ for all $R\ge R_\sharp$.

\emph{Conversion to the variables of the far region.} From $\vartheta(e^{X_\Sigma})=\mathsf Z\,\vartheta(e^{\mathsf X})$ and $d\log\vartheta/dX=p\ge\frac16$ we obtain $X_\Sigma-\mathsf X=O(\delta)$. The rest of (ii) follows from $\eta_\Sigma=\eta_{\mathrm p}(\mathsf X)e^{X_\Sigma-\mathsf X}$ and $\sw=f_0/(\bar f(e^{X_\Sigma})\eta_\Sigma)$, $\sv=V_0\eta_\Sigma$, $\sN=\mathsf m/\eta_\Sigma$.

(iii) For $R_\flat\le R\le R_\sharp$ we have $y\ge0.0703$ on the hypersurface in the self-similar solution, so that $V_0>0$ by Proposition~\ref{I:prop:profile}(iii). For $R\ge R_\sharp$, the proof of (ii) gives $V_0=v/\eta_{\mathrm p}+O(\delta)>0$. We have $\tS'=-f_0V_0/(1-2m/R)<0$, and $X_\Sigma$ is a decreasing function of $\tS$. Since $-R\tS'\ge c\,\vartheta(e^{\mathsf X})$ for $R\ge R_\sharp$, we have $\tS\to-\infty$.

(iv) The first part follows from $X_\Sigma'>0$, which holds by (iii). At $R'=e^{X_\sharp-2}$ we have $\eta_\Sigma(R')<1$ by (ii), so that $X_\Sigma(R')=\log R'+\log\eta_\Sigma(R')<X_\sharp-2$. Hence, if $X_\Sigma(R)\ge X_\sharp-2$ and $R\ge R_\flat$, then $R>R'$, and (ii) can be applied. Since $dX_\Sigma/d\log R=1+O(\delta)$, the second part follows from (ii) and the fact that the derivatives of $\eta_{\mathrm p}(X)$ are at most $C_j\delta$.

(v) From $y(R_\sharp)<y_{\mathrm p}$ we obtain $\eta_\Sigma(R_\sharp)=1/(V_\infty y(R_\sharp))>\eta_{\mathrm p}(\frac12,1)\ge0.64$, so that $X_\Sigma(R_\sharp)>\log R_\sharp+\log0.64>\log R_\sharp-1$. Since $X_\Sigma$ increases for $R\ge R_\flat$, the assertion follows.
\end{proof}

\subsection{Existence of the solution}
We denote the region to the future of $\Sigma$ by
\begin{equation}\label{eq:Mplus}
\cM^+:=\{(t,R):R\ge0,\ \tS(R)\le t<0\}.
\end{equation}
The time corresponding to $X=X_\sharp$ is
\begin{equation}\label{eq:tsharp}
t_\sharp:=-\vartheta(e^{X_\sharp})=-c_\sharp R_\sharp^{1/2},\qquad c_\sharp:=V_\infty^{1/2}e^{-(1+C_{\mathrm s})/2}
\end{equation}
where $c_\sharp$ depends neither on $\delta$ nor on $R_\sharp$.

\begin{proposition}\label{prop:outer}
A smooth solution of \eqref{I:eq:red}, \eqref{eq:mt} with $\sd_{\rm r}$ as initial data on $\Sigma$ exists on the whole of $\cM^+$, and the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item For $t_\sharp\le t<0$, the solution is equal to the self-similar solution \eqref{I:eq:exact} at all points of $\cM^+$. In particular, for $-1.9\le t<0$, the solution is equal to the self-similar solution for all $R\ge0$.
\item $t_\sharp$ is smaller than the minimum of $\tS(R)$ over $0\le R\le R_\flat$. In the variables of \eqref{I:eq:outvar}, the part $t\le t_\sharp$ of $\cM^+$ corresponds to $X\ge X_\sharp$, $0<\eta\le\hat\eta_\Sigma(X)$.
\item The solution $(\log\sw,\sv,\sN)(X,\eta)$, expressed in the variables of \eqref{I:eq:outvar}, extends beyond $\eta=0$ to the range $-\eta_*\le\eta$ as a smooth solution of \eqref{I:eq:outer}. For $X\ge X_\sharp$, $-\eta_*\le\eta\le\hat\eta_\Sigma(X)$, its difference from $U_{\mathrm{app}}$, including derivatives of order at most 2, is at most $\epsilon_1$, and for $X\le X_\sharp$, $-\eta_*\le\eta\le\eta_{\mathrm p}(\frac12,1)$, it is equal to $U_{\mathrm{app}}$.
\item The metric multiplied by $f^2$ is, in terms of $X$, $\eta$, and coordinates on the sphere,
\begin{equation}\label{eq:f2g}
f^2g=-p^2\vartheta^2dX^2+\frac{\vartheta^2\sw^2}{\sG^2}\Bigl\{\Bigl(\eta+\frac{p\sv}\sw\Bigr)dX-d\eta\Bigr\}^2+\vartheta^2\sw^2d\Omega^2,\qquad\vartheta=\vartheta(e^X)
\end{equation}
and it extends beyond $\eta=0$, which corresponds to $R=\infty$, to the range $-\eta_*\le\eta$ as a smooth Lorentzian metric.
\end{enumerate}
\end{proposition}
\begin{proof}
For $X\le X_\sharp$ the solution turns out to be the self-similar solution; hence the only part that has to be newly solved is $X\ge X_\sharp$. Since the center does not appear there, we solve \eqref{I:eq:outer} directly from $\Sigma$ in the direction of decreasing $\eta$.

\emph{Step 1: the initial curve.} Let $\hat\eta(X)$ be the smooth function on $\R$ that is $\hat\eta_\Sigma(X)$ for $X\ge X_\sharp-1$ and the constant $\eta_{\mathrm p}(\frac12,1)$ for $X\le X_\sharp-2$, the two being joined in between by means of $\chi_1(X-X_\sharp+2)$. By Lemma~\ref{I:lem:slice}(iv), $|\hat\eta(X)-\eta_{\mathrm p}(X)|$ and the derivatives of $\hat\eta$ of each order are at most $C\delta$. We take the values of $(\log\sw,\sv,\sN)$ on the curve $\eta=\hat\eta(X)$ to be those determined from $(f_0,V_0,m)$ on $\Sigma$ for $X\ge X_\sharp-1$, and those of $U_{\mathrm{app}}$ for $X\le\log R_\sharp-1$. For $X_\sharp-1\le X\le\log R_\sharp-1$ the curve is $\Sigma$, and by Lemma~\ref{I:lem:slice}(v) the radius of its points is smaller than $R_\sharp$. There the data on $\Sigma$ are those of the self-similar solution, so that the two prescriptions agree.

\emph{Step 2: existence of the solution and its difference from $U_{\mathrm{app}}$.} For $0\le z\le1$, we use the coordinates $(z,X)$ defined by $\eta=(1-z)\hat\eta(X)-z\,\eta_*$. Here $z=0$ is the initial curve, and $z=1$ is $\eta=-\eta_*$. The slope $\pa\eta/\pa X=(1-z)\hat\eta'$ of the curves of constant $z$ is at most $C\delta$, and $\hat\eta(X)\le\eta_{\mathrm p}(X)+C\delta$, so that the range under consideration is contained in the domain of definition of $U_{\mathrm{app}}$. Hence, as long as $\delta$ is small and the difference between $(\log\sw,\sv,\sN)$ and $U_{\mathrm{app}}$ is at most $\epsilon_1$, \eqref{I:eq:outer} is a quasilinear symmetric hyperbolic system with $z$ as time (for $\sN$ it is the ordinary differential equation $\pa_\eta\sN=-\kappa\sw^4$), and the speed of propagation in the $X$ direction is at most $C$.

Set $W:=(\log\sw,\sv,\sN)-U_{\mathrm{app}}$. The coefficients of the equations for $W$, and their derivatives, are bounded by constants independent of $\delta$ and $R_\sharp$. By Lemma~\ref{lem:uapp}, the inhomogeneous term that does not depend on $W$ is at most $C\delta$, including its derivatives, and vanishes for $X\le\xi_{\mathrm c}$. By Lemma~\ref{I:lem:slice}(ii), the initial values of $W$ are at most $C\delta$, and they vanish for $X\le\log R_\sharp-1$. Using energy estimates in regions of the form $|X-X_0|<1+C(1-z)$ for the norm $\sup_{X_0\in\R}\norm{W(z,\cdot)}_{H^6(|X-X_0|<1)}$, we see by the standard theory \cite{Kato,Majda} that $W$ exists on $0\le z\le1$ and that this norm is at most $C\delta$. If $\delta$ is taken small, then $|W|\le\epsilon_1$, including derivatives of order at most 2. The solution is smooth.

\emph{Step 3: for $X\le X_\sharp$ the solution is equal to $U_{\mathrm{app}}$.} Since $|W|\le\epsilon_1$, we have $d\eta/dX\ge c_{\mathrm s}$ along the sound characteristics. The length of the range of $\eta$ under consideration is at most 4; hence $W$ at a point $(X_0,\eta_0)$ is determined only by the initial values of $W$ and the inhomogeneous term that does not depend on $W$, in the range $X_0\le X\le X_0+C_{\mathrm s}$. If $X_0\le X_\sharp$, then $X_0+C_{\mathrm s}\le\log R_\sharp-1$, so that both vanish in this range. Hence $W=0$ for $X\le X_\sharp$.

\emph{Step 4: the remaining equation.} The remaining equation of \eqref{I:eq:outer} is $\mathsf j:=\pa_X\sN+\eta\pa_\eta\sN+\sN-\frac43p\kappa\sw^3\sv=0$. We first show that it holds on the initial curve. For $X\le\log R_\sharp-1$, the values on the curve and $\pa_\eta\sN$ are equal to those of $U_{\mathrm{app}}$, and $U_{\mathrm{app}}$ satisfies all the equations of \eqref{I:eq:outer}; hence $\mathsf j=0$. For $X\ge X_\sharp-1$ the curve is $\Sigma$. The equation $\pa_\eta\sN=-\kappa\sw^4$ corresponds to the first equation of \eqref{eq:mt}. Subtracting the first equation from the formula \eqref{I:eq:mdef} for the derivative of $m$ along $\Sigma$, we obtain, by the computation in the proof of Lemma~\ref{lem:polar}, $\tS'\pa_tM=-\frac43R^2f^3V\,\tS'$. Since $\tS'\ne0$ (Lemma~\ref{I:lem:slice}(iii)), we obtain the second equation of \eqref{eq:mt}, that is, $\mathsf j=0$. Next, differentiating $\mathsf j$ with respect to $\eta$ using $\pa_\eta\sN=-\kappa\sw^4$ and $\kappa'=(4p-2)\kappa$, we obtain
\[
\pa_\eta\mathsf j=-4\kappa\sw^4\Bigl\{\pa_X\log\sw+\Bigl(\eta+\frac{p\sv}\sw\Bigr)\pa_\eta\log\sw+\frac p{3\sw}\pa_\eta\sv+p\Bigr\}
\]
which vanishes by the first equation of \eqref{I:eq:outer}. Hence $\mathsf j=0$ everywhere. Consequently, in the part $\eta>0$, \eqref{I:eq:outvar} gives a solution of \eqref{I:eq:red} and \eqref{eq:mt}.

\emph{Step 5: the solution on $\cM^+$.} By condition (c) on $R_\sharp$, the time $t_\sharp$ corresponding to $X=X_\sharp$ and the time $t_\sharp'>t_\sharp$ corresponding to $X=X_\sharp-1$ are both smaller than the minimum of $\tS$ over $0\le R\le R_\flat$. Let $(t,R)\in\cM^+$, $t\le t_\sharp'$; then $\tS(R)\le t$ implies $R>R_\flat$. Since $\tS$ is strictly decreasing for $R\ge R_\flat$, there is exactly one $R'>R_\flat$ with $\tS(R')=t$, and $\tS(R)\le t$ is equivalent to $R\ge R'$, that is, to $\eta\le\hat\eta_\Sigma(X)$. This proves (ii).

We define the solution on $\cM^+$ to be the solution of Step 2 in the part $t\le t_\sharp$, and the self-similar solution in the part $t\ge t_\sharp$. The part $t_\sharp\le t\le t_\sharp'$ corresponds to $X_\sharp-1\le X\le X_\sharp$, $0<\eta\le\hat\eta_\Sigma(X)$, and there the two solutions are equal by Step 3. Hence the glued function is a smooth solution. Near the center it is the self-similar solution, so it is smooth also at the center. At the points of $\Sigma$ with $t\le t_\sharp$, the values of the solution are the data of $\sd_{\rm r}$ by Step 1. Those with $t\ge t_\sharp$ satisfy either $R\le R_\flat$ or $X_\Sigma(R)\le X_\sharp<\log R_\sharp-1$; hence, by Lemma~\ref{I:lem:slice}(v), their radii are smaller than $R_\sharp$, and by Lemma~\ref{I:lem:slice}(i), the values of the self-similar solution are equal to the data of $\sd_{\rm r}$.

This proves the existence of the solution and the first part of (i). By Lemma~\ref{lem:exactS} and Lemma~\ref{I:lem:slice}(iii), $\tS<-1.9$ on $\Sigma$. Hence, if $-1.9\le t<0$, then $(t,R)\in\cM^+$ and $t>t_\sharp$ for all $R\ge0$, and the second part of (i) follows. Part (iii) follows from Step 2 for $X\ge X_\sharp$ and from Step 3 for $X\le X_\sharp$. (For $X\le X_\sharp$ we have $\hat\eta(X)\ge\eta_{\mathrm p}(\frac12,1)$, because $y(R)<y_{\mathrm p}$ on the part of $\Sigma$ used there, by Lemma~\ref{lem:exactS}.)

\emph{Step 6: (iv).} From $\vartheta(e^X)=-t$ we have $dt=-p\,\vartheta\,dX$, and from $R=e^X/\eta$ we have $dR=R(dX-d\eta/\eta)$. Moreover, $f=\vartheta\sw/R$ and $\Gamma=\sG/\eta$, so that
\[
dR-f^{-1}V\,dt=\frac R\eta\Bigl\{\Bigl(\eta+\frac{p\sv}\sw\Bigr)dX-d\eta\Bigr\},\qquad\frac{f^2}{\Gamma^2}\cdot\frac{R^2}{\eta^2}=\frac{\vartheta^2\sw^2}{\sG^2}.
\]
Substituting this into \eqref{I:eq:metric}, we obtain \eqref{eq:f2g}. For $-\eta_*\le\eta$ the coefficients are smooth, $\sw$, $\sG$, $\vartheta$ are positive, and $p\ge\frac16$; hence this is a Lorentzian metric.
\end{proof}

\subsection{Properties of the solution}
We collect the properties used in Section~\ref{I:sec:global} and in the later parts.

\begin{lemma}\label{lem:bounds}
The following hold for the solution of Proposition~\ref{prop:outer}. The constants $C$ in the statements (ii) and (iv) may depend also on $\delta$ and $R_\sharp$. The constants in the expressions $C\delta$ in the proof depend on neither of them.
\begin{enumerate}[label=(\roman*),nosep]
\item On $\cM^+$ we have $\Gamma>0$, $2M/R<0.48$, and $\Gamma\pm V>0$.
\item In the part $R\ge R_\flat$ of $\cM^+$ we have $V>0$, $M\le m_\infty$, and $R^2f^4\le C/R$.
\item The outgoing null geodesic from any point of $\cM^+$ proceeds in $\cM^+$ to $R\to\infty$. The limit of $t$ as $R\to\infty$ is smaller than 0. If we fix $t_0$ with $-2\le t_0<0$, then there is $t_1<0$ such that $t\le t_1$ on the outgoing light cone from the point at the center at time $t_0$ and in the region to its past (within $\cM^+$).
\item There is $b_\star\ge R_\flat$ such that, if $b\ge b_\star$, the ingoing null geodesic from the point of $\Sigma$ with radius $b$ does not reach the center and stays in $\cM^+$ up to $t\to0$, and $R\ge b\,e^{-C}\ge R_\flat$ along it.
\item The ingoing null geodesic traced to the past from any point of $\cM^+$ reaches $\Sigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the part $t\ge t_\sharp$, the solution is the self-similar solution. In the part $t\le t_\sharp$, we have $0<\eta\le\hat\eta_\Sigma(X)$, and the difference from $U_{\mathrm{app}}$ is at most $\epsilon_1$. Since $\Sigma$ is spacelike (Lemma~\ref{lem:polar}), a null geodesic going to the future cannot leave $\cM^+$ through $\Sigma$.

(i) The quantity $2M/R=2\eta\sN$ is at most $0.4777$ for $t\ge t_\sharp$ by Proposition~\ref{I:prop:profile}(iii). For $t\le t_\sharp$, we have $1-2\eta\mathsf n\ge0.83$ for $U_{\mathrm{app}}$, so that this quantity is smaller than $0.48$ if $\epsilon_1$ is small. The rest follows from $\Gamma^2-V^2=1-2M/R>0$.

(ii) Take a point $(t,R)\in\cM^+$ with $R\ge R_\flat$.

\emph{Proof that $V>0$.} If $t\le t_\sharp$, then $\sv>0$. If $t\ge t_\sharp$, it suffices to show that $y=R/t^2\ge0.0703$ (Proposition~\ref{I:prop:profile}(iii)). If $t\ge\tS(R_\flat)$, then $y\ge R_\flat/\tS(R_\flat)^2=0.0703$. If $t<\tS(R_\flat)$, take $R'>R_\flat$ with $\tS(R')=t$; then $\tS(R)\le t$ implies $R\ge R'$, and $y\ge R'/\tS(R')^2=y(R')\ge0.0703$ (since $R'<R_\sharp$, at $R'$ the hypersurface $\Sigma$ is equal to the hypersurface in the self-similar solution).

\emph{Proof that $M\le m_\infty$.} While we proceed from $\Sigma$ to the time $t$ with $R$ fixed, we have $V>0$, so that $\pa_tM\le0$ by \eqref{eq:mt}. Hence $M(t,R)\le m(R)\le m_\infty$.

\emph{Proof that $R^2f^4\le C/R$.} If $t\ge t_\sharp$, then $R^2f^4=(yH)^4/y^2$, and the inequality holds because $yH$ is bounded, $1/y\le1/0.0703$, and $1/y=t^2/R\le t_\sharp^2/R$. If $t\le t_\sharp$, then $f=\vartheta(e^X)\sw/R$ gives $R^2f^4\le C\vartheta(e^X)^4/R^2$. Since $e^X=\eta R\le CR$, $\vartheta$ is an increasing function, and $p\le\frac12$, we have $\vartheta(e^X)\le C\vartheta(R)$. Hence $R^2f^4\le C\vartheta(R)^4/R^2=C\kappa(\log R)$. In the far region $\kappa(\log R)$ is a constant multiple of $R^{-4/3}$; hence this is at most $C/R$.

(iii) \emph{The part $t\ge t_\sharp$.} By \eqref{eq:speeds}, along an outgoing null geodesic in the self-similar solution we have
\[
\frac{dy}{ds}=2y+\frac{V+\Gb}H=\frac{P+\Gb}H
\]
and since $\Gb>|V|$, this is positive. As $y\to\infty$, $H$ is close to $w_\infty/y$, and $P$ and $\Gb$ are close to $V_\infty y$, in the sense that the ratios approach 1; hence $\sfS_0:=\int_0^\infty\frac H{P+\Gb}\,dy$ is finite. Therefore the geodesic reaches $R=\infty$ while $s$ increases by at most $\sfS_0$, that is, before $t$ reaches 0. In particular, the geodesic from the point at the center at time $t_0$ lies entirely in the part $t\ge t_\sharp$, since $-2\le t_0$, and it reaches $R=\infty$ at time $t_0e^{-\sfS_0}$.

\emph{The part $t\le t_\sharp$.} The $d\eta/dX$ of \eqref{eq:rays} is bounded below by a positive number; hence, while $X$ decreases by a finite amount, either $\eta$ becomes 0 and the geodesic reaches $R=\infty$, or $X$ reaches $X_\sharp$ and the geodesic enters the part $t\ge t_\sharp$. In either case, the limit of $t$ as $R\to\infty$ is smaller than 0.

\emph{The last assertion.} Set $t_1:=t_0e^{-\sfS_0}$. For $t<t_0$ there is nothing to prove, since $t_0<t_1$; let $t\ge t_0$. The only points of the hypersurface of time $t$ that lie to the past of the outgoing light cone from the point at the center at time $t_0$ are those outside its intersection with this light cone. For $t\ge t_1$ there is no intersection, and all points of the hypersurface of time $t$ are on the future side. Hence $t<t_1$ on the past side.

(iv) For $U_{\mathrm{app}}$, if $\eta\le\eta_{\mathrm p}(X)$, then the function in \eqref{eq:polfun} is at most 0, that is, $p_{\mathrm s}\eta(1-2\eta\mathsf n)\le wv$; hence the expression in braces in the formula of \eqref{eq:rays} for the ingoing geodesics is at least $1-v/(\sG+v)=\sG/(\sG+v)\ge\frac12$ (we have used $\sG\ge v$). Consequently, if $\epsilon_1$ and $\delta$ are small, then in the range $\eta\le\eta_{\mathrm p}(X)+C\delta$ the expression in braces for the solution is at least $\frac13$. We follow the ingoing null geodesic from the point of $\Sigma$ with radius $b$ to the future, that is, in the direction of decreasing $X$. If $b$ is large, then $\eta\le\eta_{\mathrm p}(X)+C\delta$ at the starting point by Lemma~\ref{I:lem:slice}(iv). As long as the geodesic is in this range, we have $d\log\eta/dX\ge\frac13$, and $|d\log\eta_{\mathrm p}/dX|\le C\delta<\frac13$; hence the geodesic stays in this range, extends up to $X\to-\infty$, and, with $X_0$ the value of $X$ at the starting point, satisfies $\eta\le Ce^{-(X_0-X)/3}$. Since $\log R=X-\log\eta$, \eqref{eq:rays} gives
\begin{equation}\label{eq:logRray}
\frac{d\log R}{dX}=\frac{p\,\eta(1-2\eta\sN)}{\sw(\sG+\sv)}\in[0,C\eta]
\end{equation}
and the total decrease of $\log R$ is at most $C$. It suffices to take $b_\star$ sufficiently large.

(v) We trace the ingoing null geodesic to the past from a point $(t_0,R_0)\in\cM^+$. Since $\Gamma-V>0$, $R$ increases strictly while $t$ decreases. Suppose that the geodesic does not reach $\Sigma$.

\emph{The case in which $R$ is bounded.} Take $C$ larger than the supremum of $R$ along the geodesic. The geodesic stays in the compact set $\{\tS(R)\le t\le t_0,\ R\le C\}$. On this set $|dR/dt|=f^{-1}(\Gamma-V)$ is bounded, and $t$ is bounded below; hence the geodesic, extended to the past, leaves this set at some point. It does not leave through the side $R=C$; hence it leaves through $\Sigma$, which is a contradiction.

\emph{The case in which $R\to\infty$.} The value of $X$ increases as we go to the past. If $X$ is bounded, then $\eta=e^X/R\to0$. However, by the formula of \eqref{eq:rays} for the ingoing geodesics, $\eta$ increases with $X$ when $\eta$ is small, which is a contradiction. If $X\to\infty$, then, since $\eta\le\hat\eta_\Sigma(X)\le\eta_{\mathrm p}(X)+C\delta$ for $X\ge X_\sharp$, the inequality $d\log\eta/dX\ge\frac13$ continues to hold as in the proof of (iv), and $\eta\to\infty$. This contradicts the boundedness of $\hat\eta_\Sigma$.
\end{proof}

\section{The global structure of the maximal development}\label{I:sec:global}

In this section we complete the proof of Theorem~\ref{thm:reference}. Here $\sd_{\rm r}$, $\Sigma$, $\cM^+$, and the solution are those of Section~\ref{I:sec:outer}. By Lemma~\ref{lem:reduced}, the $(g,\rho,\mathsf u)$ of \eqref{I:eq:metric} is a smooth solution of \eqref{eq:EE} on the four-dimensional region obtained by adding the directions along the spheres to $\cM^+$. We denote this four-dimensional region also by $\cM^+$. Let $\cM$ be the maximal development of $\sd_{\rm r}$. The constants $C$ of this section depend also on $\delta$ and $R_\sharp$.

In Section~\ref{subsec:mghd} we show that the part of $\cM$ to the future of $\Sigma$ coincides with $\cM^+$, and we prove \ref{it:blow} of Theorem~\ref{thm:reference}. We prove \ref{it:trap} in Section~\ref{subsec:trap}, \ref{it:vis} in Section~\ref{subsec:complete}, \ref{it:scri} in Section~\ref{subsec:scri}, \ref{it:bondi} in Section~\ref{subsec:bondi}, and \ref{it:ext} in Section~\ref{subsec:ext}. The argument of this section proceeds in the same way as in the corresponding section of the companion paper \cite{GasK}. The global structure of the spacetime is shown schematically in Figure~\ref{fig:spacetime}.

\begin{figure}[tb]
\centering
\setlength{\unitlength}{11mm}
\begin{picture}(9.08,8.40)(-1.40,-3.44)
\put(0,0){\pdfdraw{q 0.95 g 0.00 0.00 m 75.77 75.77 l 0.00 151.54 l 0.00 0.00 l h f Q}}
\put(0,0){\pdfdraw{q 0.80 g 0.00 -101.03 m 3.37 -100.95 l 6.74 -100.81 l 10.10 -100.61 l 13.47 -100.36 l 16.84 -100.08 l 20.21 -99.76 l 23.57 -99.40 l 26.94 -99.02 l 30.31 -98.60 l 33.68 -98.15 l 37.04 -97.68 l 40.41 -97.18 l 43.78 -96.65 l 47.15 -96.10 l 50.51 -95.53 l 53.88 -94.93 l 57.25 -94.31 l 60.62 -93.67 l 63.98 -93.00 l 67.35 -92.32 l 70.72 -91.61 l 74.09 -90.88 l 77.45 -90.13 l 80.82 -89.37 l 84.19 -88.58 l 87.56 -87.77 l 90.92 -86.95 l 94.29 -86.11 l 97.66 -85.24 l 101.03 -84.36 l 103.44 -82.54 l 105.86 -80.70 l 108.28 -78.85 l 110.70 -76.97 l 113.11 -75.08 l 115.53 -73.17 l 117.95 -71.24 l 120.36 -69.29 l 122.78 -67.33 l 125.20 -65.35 l 127.62 -63.35 l 130.03 -61.33 l 132.45 -59.30 l 134.87 -57.25 l 137.28 -55.18 l 139.70 -53.09 l 142.12 -50.98 l 144.54 -48.86 l 146.95 -46.72 l 149.37 -44.56 l 151.79 -42.38 l 154.20 -40.19 l 156.62 -37.98 l 159.04 -35.75 l 161.46 -33.50 l 163.87 -31.24 l 166.29 -28.96 l 168.71 -26.65 l 171.12 -24.34 l 173.54 -22.00 l 75.77 75.77 l 0.00 0.00 l 0.00 -101.03 l h f Q}}
\put(0,0){\pdfdraw{q 0.9 w 0.00 -101.03 m 0.00 0.00 l S Q}}
\put(0,0){\pdfdraw{q [1.5 2] 0 d 0.6 w 0.00 0.00 m 0.00 151.54 l S Q}}
\put(0,0){\pdfdraw{q 0.9 w 0.00 -101.03 m 3.37 -100.95 l 6.74 -100.81 l 10.10 -100.61 l 13.47 -100.36 l 16.84 -100.08 l 20.21 -99.76 l 23.57 -99.40 l 26.94 -99.02 l 30.31 -98.60 l 33.68 -98.15 l 37.04 -97.68 l 40.41 -97.18 l 43.78 -96.65 l 47.15 -96.10 l 50.51 -95.53 l 53.88 -94.93 l 57.25 -94.31 l 60.62 -93.67 l 63.98 -93.00 l 67.35 -92.32 l 70.72 -91.61 l 74.09 -90.88 l 77.45 -90.13 l 80.82 -89.37 l 84.19 -88.58 l 87.56 -87.77 l 90.92 -86.95 l 94.29 -86.11 l 97.66 -85.24 l 101.03 -84.36 l 104.39 -83.47 l 107.76 -82.55 l 111.13 -81.62 l 114.50 -80.67 l 117.86 -79.70 l 121.23 -78.72 l 124.60 -77.72 l 127.97 -76.70 l 131.33 -75.67 l 134.70 -74.62 l 138.07 -73.56 l 141.44 -72.48 l 144.81 -71.38 l 148.17 -70.27 l 151.54 -69.15 l 154.91 -68.01 l 158.28 -66.85 l 161.64 -65.68 l 165.01 -64.49 l 168.38 -63.29 l 171.75 -62.08 l 175.11 -60.85 l 178.48 -59.61 l 181.85 -58.35 l 185.22 -57.08 l 188.58 -55.79 l 191.95 -54.49 l 195.32 -53.18 l 198.69 -51.85 l 202.05 -50.51 l S Q}}
\put(0,0){\pdfdraw{q 0.9 w 202.05 -50.51 m 75.77 75.77 l S Q}}
\put(0,0){\pdfdraw{q [1.5 2] 0 d 0.6 w 75.77 75.77 m 0.00 151.54 l S Q}}
\put(0,0){\pdfdraw{q 2.0 w 0.00 0.00 m 75.77 75.77 l S Q}}
\put(0,0){\pdfdraw{q [3 2] 0 d 0.5 w 0.00 -22.73 m 87.14 64.40 l S Q}}
\put(0,0){\pdfdraw{q [3 2] 0 d 0.5 w 0.00 -47.99 m 99.76 51.78 l S Q}}
\put(0,0){\pdfdraw{q [3 2] 0 d 0.5 w 0.00 -73.24 m 112.39 39.15 l S Q}}
\put(0,0){\pdfdraw{q [3 2] 0 d 0.5 w 126.28 -77.21 m 24.53 24.53 l S Q}}
\put(0,0){\pdfdraw{q 2.10 0 m 2.10 1.16 1.16 2.10 0 2.10 c -1.16 2.10 -2.10 1.16 -2.10 0 c -2.10 -1.16 -1.16 -2.10 0 -2.10 c 1.16 -2.10 2.10 -1.16 2.10 0 c f Q}}
\put(-0.15,-0.08){\makebox(0,0)[br]{\small singularity}}
\put(-1.07,-1.86){\small $R=0$}
\put(3.08,-3.21){\small initial hypersurface $\Sigma$}
\put(4.54,0.57){\small future null infinity}
\put(6.56,-1.72){\small $i^0$}
\put(2.56,2.43){\small $u_{\mathrm B}=0$}
\put(0.24,2.75){\footnotesize flat, empty}
\put(0.24,2.40){\footnotesize spacetime}
\put(0.36,1.23){\small $t=0$}
\end{picture}
\caption{Schematic diagram of the spacetime of Theorem~\ref{thm:reference} (the directions along the spheres are omitted, and the directions of light propagation are drawn at 45 degrees). The vertical line on the left is the center $R=0$, and the thin dashed lines are examples of radial null geodesics. The dark gray region is the part $t\ge t_\sharp$ of $\cM^+$; there the solution is equal to the self-similar solution (Proposition~\ref{prop:outer}(i)). The maximal development ends at the light cone $t=0$ emanating from the singularity (thick line), and up to there no point is influenced by the singularity. Beyond it, a flat and empty spacetime can be joined continuously.}\label{fig:spacetime}
\end{figure}

\subsection{The future part of the maximal development and the central density}\label{subsec:mghd}
\begin{proposition}\label{prop:mghd}
The causal future $J^+(\Sigma)$ of $\Sigma$ in $\cM$ coincides with $\cM^+$, including $(g,\rho,\mathsf u)$.
\end{proposition}
\begin{proof}
\emph{$\cM^+$ is a globally hyperbolic development.} Since $\cM^+$ has $\Sigma$ as its boundary, we consider it with a small region of a local solution added on the past side of the hypersurface $\Sigma$. By Lemma~\ref{lem:polar}, the data induced on $\Sigma$ are $\sd_{\rm r}$. Let $\mathsf a\in\cM^+$, and let $t_{\mathsf a}$ be its time. The ingoing null geodesic traced to the past from $\mathsf a$ reaches $\Sigma$ by Lemma~\ref{lem:bounds}(v). Let $b$ be the radius of the point where it does. The causal curves going from $\mathsf a$ to the past stay in the compact set $\{\tS(R)\le t\le t_{\mathsf a},\ R\le b\}$. Indeed, $t$ decreases towards the past. As long as $t\ge\tS(b)$, the value of $R$ on the curve does not exceed the value of $R$ on this geodesic at the same time, so that it is at most $b$. For $t<\tS(b)$, the points with $R=b$ do not belong to $\cM^+$, so that the curve cannot leave the range $R\le b$. Since the gradient of $t$ is timelike, along a past-directed causal curve in this set $t$ decreases by at least an amount proportional to the length of the curve (measured by a fixed Riemannian metric). Since $t$ is bounded on this set, a past-inextendible curve leaves this set within a finite length. The place where it leaves is on $\Sigma$. Hence $\Sigma$ is a Cauchy hypersurface.

Consequently, $\cM^+$ can be identified with an open subset of $J^+(\Sigma)$ in $\cM$. Since $J^+(\Sigma)$ is connected, it suffices to show that $\cM^+$ is closed in $J^+(\Sigma)$. By the uniqueness of the maximal development, $\cM$ is also spherically symmetric, and the area radius $R$ is a continuous function on $\cM$.

\emph{Closedness.} Let $\mathsf a_j\in\cM^+$, $\mathsf a_j\to\mathsf a\in J^+(\Sigma)$, and let $(t_j,R_j)$ be the coordinates of $\mathsf a_j$. Since $R_j\to R(\mathsf a)<\infty$ and $t_j\ge\tS(R_j)$, $t_j$ is bounded below. Passing to a subsequence, we may assume that $t_j\to t'\le0$. If $t'<0$, then, after passing to a subsequence, $\mathsf a_j$ converges to a point of $\cM^+$; hence $\mathsf a\in\cM^+$ because $\cM$ is Hausdorff.

We assume that $t'=0$ and derive a contradiction. Take $\mathsf a'\in I^+(\mathsf a)$. Since $\cM$ is globally hyperbolic, $J^-(\mathsf a')\cap J^+(\Sigma)$ is compact (\cite[Section~6.6]{HawkingEllis}, \cite[Chapter~14]{ONeill}), and therefore the density $\rho$ is bounded on it. If $j$ is large, then $\mathsf a_j$, and the part of the past of $\mathsf a_j$ lying in $J^+(\Sigma)$, are contained in this set. On the other hand, let $-2<t_0<0$; by Lemma~\ref{lem:bounds}(iii), $t$ is at most a certain number smaller than 0 on the outgoing light cone from the point at the center at time $t_0$ and in the region to its past. Hence, if $j$ is large, $\mathsf a_j$ lies to the future of this light cone, and the outgoing null geodesic traced to the past from $\mathsf a_j$ reaches the center at a time later than $t_0$. The density at the center is $H(0)^4/(4\pi t^4)$, and $t_0$ can be taken arbitrarily close to 0; this contradicts the boundedness of $\rho$.
\end{proof}

\begin{proof}[Proof of \ref{it:blow} of Theorem~\ref{thm:reference}]
The center $R=0$ is contained in $\cM^+$ for $-2\le t<0$, and there the solution is equal to the self-similar solution (Proposition~\ref{prop:outer}(i), (ii)). Hence, as in \eqref{eq:cstar0}, as seen by the particle at the center, the density becomes infinite within a finite proper time $\tau_*$, and $4\pi\rho\,(\tau_*-\tau)^2=H(0)^2/4$. By \eqref{eq:ricsq}, the magnitude $R_{\mu\nu}R^{\mu\nu}$ of the curvature is a constant multiple of $(\tau_*-\tau)^{-4}$ and also becomes infinite. For $t<0$ the solution is smooth on the whole of $\cM^+$.
\end{proof}

\subsection{Absence of closed trapped surfaces}\label{subsec:trap}
We first fix two functions that distinguish the null geodesics. When the outgoing null geodesic through $\mathsf a\in\cM^+$ is traced to the past, $R$ and $t$ decrease (Lemma~\ref{lem:bounds}(i)), so that it reaches the center or $\Sigma$. If it reaches the center at a time $t_0\ge-2$, we set $u(\mathsf a):=t_0$, and if it reaches the point of $\Sigma$ with radius $r_0$, we set $u(\mathsf a):=-2-r_0$. When the ingoing null geodesic through $\mathsf a$ is traced to the past, it reaches $\Sigma$ (Lemma~\ref{lem:bounds}(v)). We denote the radius of that point by $b(\mathsf a)$. (If $\mathsf a$ lies at the center, there is one such geodesic for each direction; by spherical symmetry they all give the same radius, and in what follows any one of them may be taken.) The functions $u$ and $b$ are continuous and do not decrease along future-directed causal curves. The function $b$ stays constant only while the curve proceeds along a single ingoing null geodesic. On $\Sigma$ we have $u=-2-R$ and $b=R$, and on $\cM^+$ we have $R\le b$.

\begin{proposition}\label{prop:notrapped}
On $\cM^+$ we have $2M/R<0.48$. There is no immersed closed spacelike surface in $J^+(\Sigma)$ such that the expansions in the two future-directed null directions orthogonal to it are both at most 0 everywhere. In particular, there is no closed trapped surface (Section~\ref{subsec:result}).
\end{proposition}
\begin{proof}
The first assertion is Lemma~\ref{lem:bounds}(i). Take an immersed closed spacelike surface $S$ in $J^+(\Sigma)=\cM^+$. Let $\mathsf a$ be a point of $S$ at which $u$ attains its minimum. Then $S$ is contained in $\{u\ge u(\mathsf a)\}$.

The point $\mathsf a$ is not at the center. Indeed, if $\mathsf a$ were at the center, then $\{u\ge u(\mathsf a)\}$ would be the causal future of $\mathsf a$, and no spacelike surface through $\mathsf a$ is contained in it.

Since $\mathsf a$ lies in $R>0$, we take near $\mathsf a$ a smooth function $\Phi$ that has the outgoing light cones as its level sets and increases to the future. Letting $l:=e_0+e_1$ be the outgoing null vector, we can write $\nabla\Phi=-c'l$ ($c'>0$). Since $\Phi|_S$ is minimal at $\mathsf a$, we have at $\mathsf a$, with $\vec H$ the mean curvature vector of $S$,
\[
0\le\Delta_S(\Phi|_S)=\tr_S\nabla^2\Phi+g(\vec H,\nabla\Phi)=-\frac{2c'\,l(R)}R+c'\,\theta_l(S).
\]
Here $\theta_l(S)=-g(\vec H,l)$ is the expansion of $S$ in the direction of $l$. Here we have used the following. The space $T_{\mathsf a}S$ is contained in the tangent space of the light cone, that is, in the space orthogonal to $l$. The trace of $\nabla l$ over a two-dimensional plane contained in this space and not containing $l$ is equal to the expansion $2l(R)/R$ of the sphere, independently of the choice of the plane, because $\nabla_ll$ is proportional to $l$. Consequently, by Lemma~\ref{lem:bounds}(i), at $\mathsf a$,
\[
\theta_l(S)\ge\frac{2l(R)}R=\frac{2(\Gamma+V)}R>0
\]
and it is not the case that both expansions of $S$ are at most 0 everywhere.
\end{proof}
This is \ref{it:trap} of Theorem~\ref{thm:reference}.

\subsection{Completeness of the outgoing null geodesics and estimates in the far region}\label{subsec:complete}
Let $\mathsf k$ be the tangent vector of a radial null geodesic with respect to an affine parameter. By the Einstein equations, along every such geodesic, as long as $R>0$,
\begin{equation}\label{eq:raychR}
\mathsf k(\mathsf k(R))=\nabla^2R(\mathsf k,\mathsf k)=-4\pi R\,T(\mathsf k,\mathsf k)\le0.
\end{equation}
That is, on each part of the geodesic that does not pass through the center, the derivative of $R$ with respect to the affine parameter does not increase toward the future.

\begin{proposition}\label{prop:outcomplete}
The outgoing radial null geodesic from any point of $\cM^+$ proceeds in $\cM^+$ to $R\to\infty$ and is future complete. In particular, light emitted from points of arbitrarily large density also reaches infinity.
\end{proposition}
\begin{proof}
That it proceeds to $R\to\infty$ is Lemma~\ref{lem:bounds}(iii). By \eqref{eq:raychR}, $\mathsf k(R)$ does not increase along the geodesic. Since $R$ increases without bound, the affine length is infinite. The density at the center becomes infinite as $t\to0$; hence the second assertion follows.
\end{proof}
This is \ref{it:vis} of Theorem~\ref{thm:reference}.

Next, in order to study future null infinity, we estimate how the separation of neighboring null geodesics changes along a null geodesic.
In the part $R>0$, we write the two-dimensional metric obtained by omitting the directions along the spheres as $-\Omega^2du\,db$, using null coordinates $(u,b)$. Here $u$ and $b$ are smooth coordinates that are constant on outgoing and on ingoing null geodesics, respectively, and both increase toward the future (they are obtained by replacing each of the two functions of Section~\ref{subsec:trap} by an increasing function of it; the estimates below do not depend on how this is done). On $\cM^+$ we have $R_u<0<R_b$ and $1-2M/R=-4R_uR_b/\Omega^2$. The $ub$ component of the Einstein equations is
\[
RR_{ub}+R_uR_b=-\frac{\Omega^2}4\Bigl(1-\frac23R^2f^4\Bigr)
\]
so that, eliminating $\Omega^2$, we obtain
\begin{equation}\label{eq:ruv}
\pa_b\log(-R_u)=\frac{R_b}R\,\mathsf q,\qquad\pa_u\log R_b=\frac{R_u}R\,\mathsf q,\qquad\mathsf q:=\frac{2M/R-\frac23R^2f^4}{1-2M/R}.
\end{equation}

\begin{lemma}\label{lem:nullest}
There is a constant $C_7$ such that, for two points $\mathsf a_1$, $\mathsf a_2$ of $\cM^+$ satisfying $R\ge R_\flat$,
\begin{equation}\label{eq:logbd}
\begin{aligned}
&\text{if they lie on the same outgoing geodesic:}&&\bigl|\log(-R_u)(\mathsf a_1)-\log(-R_u)(\mathsf a_2)\bigr|\le C_7,\\
&\text{if they lie on the same ingoing geodesic:}&&\bigl|\log R_b(\mathsf a_1)-\log R_b(\mathsf a_2)\bigr|\le C_7.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:bounds}(i), (ii), we have $|\mathsf q|\le C/R$ for $R\ge R_\flat$. Since $R$ changes monotonically along the null geodesics, $R\ge R_\flat$ also between the two points, and \eqref{eq:ruv} shows that either difference is at most $\int_{R_\flat}^\infty CR^{-2}dR$.
\end{proof}

The tangent vector $\mathsf k$ of an ingoing null geodesic is a constant multiple, determined for each geodesic, of $\Omega^{-2}\pa_u$. From $\Omega^2=-4R_uR_b/(1-2M/R)$ we obtain, for a constant $c'>0$ determined for each geodesic,
\begin{equation}\label{eq:kr}
-\mathsf k(R)=c'\,\frac{1-2M/R}{R_b}.
\end{equation}

\subsection{Incompleteness of future null infinity}\label{subsec:scri}
\emph{Definitions.} Definition~\ref{I:def:scri} and Lemma~\ref{lem:onepoint} are used in Part III also for initial data that are not spherically symmetric. Therefore, in these two, $\cM$ denotes the maximal development of asymptotically flat initial data (not necessarily spherically symmetric), $\Sigma$ the corresponding initial hypersurface, and $n$ the future-directed unit normal of $\Sigma$.

Let $\cB\subset\Sigma$ be a bounded open set, and let $D^+(\cB)$ be its future domain of dependence in $\cM$. Since an inextendible causal curve meets $\Sigma$ exactly once, a point of the causal future of $\Sigma$ fails to belong to $D^+(\cB)$ precisely when it belongs to the causal future of $\Sigma\setminus\cB$. That is,
\begin{equation}\label{eq:Dplus}
D^+(\cB)=J^+(\Sigma)\setminus J^+(\Sigma\setminus\cB).
\end{equation}
Here we use the following standard facts (\cite[Sections~6.3, 6.6]{HawkingEllis}, \cite[Chapter~14]{ONeill}). Since $\cM$ is globally hyperbolic, the causal future $J^+(C)$ of a closed subset $C$ of the Cauchy hypersurface $\Sigma$ is a closed set, and a point of its boundary is either a point of $C$ or lies on a null geodesic that emanates from $C$ and is contained in the boundary of $J^+(C)$ (the textbooks state this for compact $C$; since the intersection of the causal past of a single point with $\Sigma$ is compact, the other cases reduce to this one). Consequently, $D^+(\cB)$ is an open subset of $J^+(\Sigma)$, and its future boundary is
\begin{equation}\label{eq:Hplus}
H^+(\cB):=\overline{D^+(\cB)}\setminus\bigl(D^+(\cB)\cup\Sigma\bigr)=\pa J^+(\Sigma\setminus\cB)\setminus\Sigma.
\end{equation}
Its points lie on null geodesics that emanate from $\Sigma\setminus\cB$ and are contained in $\pa J^+(\Sigma\setminus\cB)$. Such a geodesic, extended to the future as long as it is contained in $\pa J^+(\Sigma\setminus\cB)$, is called a \emph{generator} of $H^+(\cB)$. The initial point of a generator is a point of $\pa\cB$. This is because a null geodesic emanating from a point of $\Sigma\setminus\bar\cB$ immediately enters the chronological future of $\Sigma\setminus\cB$.

In the same way, for a domain $\cB_0\subset\Sigma$ whose closure $\bar\cB_0$ is compact, a point of the boundary $\pa J^+(\cB_0)=\pa J^+(\bar\cB_0)$ of the causal future is either a point of $\bar\cB_0$ or lies on a null geodesic that emanates from $\bar\cB_0$ and is contained in $\pa J^+(\cB_0)$. Likewise, such a geodesic, extended to the future as long as it is contained in the boundary, is called a generator of $\pa J^+(\cB_0)$. For every generator, the tangent vector $\mathsf k$ is the one with respect to an affine parameter, normalized so that $g(\mathsf k,n)=-1$ at the initial point on $\Sigma$.

\begin{definition}[Christodoulou \cite{Chr99b}]\label{I:def:scri}
Let $\cB_0\subset\Sigma$ be a domain with compact closure $\bar\cB_0$ such that the generators of $\pa J^+(\cB_0)$ are future complete as geodesics in $\cM$ (including their parts after they have entered the interior of $J^+(\cB_0)$). Future null infinity is said to be \emph{complete} if for every $\Lambda>0$ there is a bounded open set $\cB\subset\Sigma$ containing $\bar\cB_0$ such that every generator of $H^+(\cB)$ intersects $\pa J^+(\cB_0)$ and has affine length at least $\Lambda$, measured from the intersection (for a generator that ends at the intersection point, this length is taken to be 0). If this is not the case, it is said to be \emph{incomplete}.
\end{definition}

This is the definition of \cite[p.~A26]{Chr99b} (see also Li and Zhu \cite[Section~1.1]{LiZhu} and Andr\'easson, Kunze, and Rein \cite[after Proposition~4.3]{AKR}). There, $\cB$ is only said to be a domain containing $\cB_0$. We require $\cB$ to be bounded, because for $\cB=\Sigma$ there are no generators and the condition would be satisfied trivially, and to contain $\bar\cB_0$, because then each generator intersects $\pa J^+(\cB_0)$ in only one point (Lemma~\ref{lem:onepoint}). If $\cB_0$ is a large central ball, the conclusion for $\sd_{\rm r}$ does not depend on these two requirements: for large $\Lambda$, no open set $\cB\ne\Sigma$ containing $\cB_0$ satisfies the condition (see the end of this subsection). When no singularity forms, the sets $\cB$ which we take satisfy both of them. It is essential that the domain $\cB_0$ is fixed before $\Lambda$. If $\cB_0$ could be chosen after $\Lambda$ had been fixed, the condition could be satisfied merely by taking $\cB_0$ large.

In this paper we show, for every $\cB_0$ satisfying the condition, that future null infinity is not complete in the maximal development of $\sd_{\rm r}$ (Proposition~\ref{I:prop:scri}), and that it is complete when no singularity forms (Theorem~\ref{thm:mainglobal}(1)). A $\cB_0$ satisfying the condition exists in either case. Hence the conclusions are the same whether the $\cB_0$ of the definition is read as ``for some $\cB_0$'' or as ``for every $\cB_0$''. Intuitively, completeness means that observers infinitely far away can continue to observe the collapse for an arbitrarily long time.

The following lemma shows that ``the intersection'' appearing in the definition is a uniquely determined point.

\begin{lemma}\label{lem:onepoint}
Let $\cB_0$ be a domain with compact closure $\bar\cB_0$, and let $\cB\subset\Sigma$ be a bounded open set containing $\bar\cB_0$. A generator of $H^+(\cB)$ intersects $\pa J^+(\cB_0)$ in at most one point.
\end{lemma}
\begin{proof}
The set $J^+(\bar\cB_0)$ is closed, and $I^+(\bar\cB_0)=I^+(\cB_0)$. Hence
\begin{equation}\label{eq:bdJ}
\pa J^+(\cB_0)=J^+(\bar\cB_0)\setminus I^+(\bar\cB_0).
\end{equation}

Suppose that a generator $\gamma'$ intersects $\pa J^+(\cB_0)$ at two points $\mathsf a_1$, $\mathsf a_2$, with $\mathsf a_2$ later than $\mathsf a_1$. There is a causal curve from some point $\mathsf a_0\in\bar\cB_0$ to $\mathsf a_1$ (possibly $\mathsf a_0=\mathsf a_1$). The curve obtained by joining it with the part of $\gamma'$ from $\mathsf a_1$ to $\mathsf a_2$ must be a null geodesic without corners, since $\mathsf a_2\notin I^+(\bar\cB_0)$ (\cite[Chapter~10]{ONeill}). Hence $\gamma'$, extended to the past, passes through $\mathsf a_0\in\bar\cB_0$. On the other hand, $\gamma'$ emanates from a point of $\pa\cB$. Since a causal curve intersects the spacelike Cauchy hypersurface $\Sigma$ in only one point, we get $\mathsf a_0\in\pa\cB$. This contradicts the fact that $\bar\cB_0$ is contained in the open set $\cB$.
\end{proof}

\emph{Lengths of ingoing null geodesics.} In what follows, $\cM$ again denotes the maximal development of $\sd_{\rm r}$. Let $\gamma_b$ be the part, up to where it reaches the center or leaves $\cM^+$, of the ingoing null geodesic from the point of $\Sigma$ with radius $b>0$. The tangent vector $\mathsf k$ is, as for the generators, the one with respect to an affine parameter, normalized so that $g(\mathsf k,n)=-1$ on $\Sigma$. The number $b_\star$ is that of Lemma~\ref{lem:bounds}(iv).

\begin{lemma}\label{lem:inray}
The following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item On $\Sigma$ we have $-\mathsf k(R)=\sqrt{1-2m(b)/b}$, and this is at least $0.72$ and at most 1. The quantity $-\mathsf k(R)$ does not decrease toward the future along $\gamma_b$. Consequently, the affine length of any part of $\gamma_b$ is at most $1/0.72$ times the decrease of $R$ on that part.
\item If $b\ge b_\star$, then $\gamma_b$ does not reach the center, and $R\ge R_\flat$ along it.
\item Let $b_1>b_2\ge b_\star$. On the part of $\gamma_{b_1}$ that lies on, or to the future of, the outgoing light cone from the sphere of radius $b_2$ on $\Sigma$, the decrease of $R$ is at most $e^{C_7}b_2$.
\item On the part $R\ge R_\flat$ of $\gamma_b$ we have $-\mathsf k(R)\le2e^{C_7}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $e_R$ be the outward radial unit vector tangent to $\Sigma$; then $\mathsf k=n-e_R$ on $\Sigma$. Since $n(R)=0$ and $e_R(R)=\sqrt{1-2m/R}$ (proof of Lemma~\ref{lem:polar}), we have $-\mathsf k(R)=\sqrt{1-2m/R}$, and since $2m/R<0.48$, this is at least $0.72$. By \eqref{eq:raychR}, $-\mathsf k(R)$ does not decrease toward the future. The last assertion follows from the fact that the affine length is $\int|dR|/(-\mathsf k(R))$.

(ii) This is Lemma~\ref{lem:bounds}(iv).

(iii) Take a point $\mathsf a$ of this part of $\gamma_{b_1}$, and trace the outgoing null geodesic through $\mathsf a$ to the past. The value of the function $b$ of Section~\ref{subsec:trap} is $b_1$ at $\mathsf a$, and it decreases continuously as we trace this geodesic to the past. If the geodesic reaches $\Sigma$, the radius of that point is at most $b_2$, so that the value there is at most $b_2$. If it reaches the center, then by (ii) the value there is smaller than $b_\star$. In either case there is a point on the way at which the value is $b_2$, and there this geodesic intersects $\gamma_{b_2}$. By (ii), $R\ge R_\flat$ on $\gamma_{b_2}$; hence $R\ge R_\flat$ also on the geodesic from the intersection to $\mathsf a$.

We therefore take null coordinates $(u',b)$ on the region covered by the outgoing null geodesics from the points of $\gamma_{b_2}$. Here $u'$ is the value of $R$ at the intersection of the outgoing null geodesic with $\gamma_{b_2}$, with the sign reversed. Since $-R_{u'}=1$ on $\gamma_{b_2}$, \eqref{eq:logbd} gives $-R_{u'}\le e^{C_7}$ in the part $R\ge R_\flat$ of this region. Since $u'$ varies over an interval of length at most $b_2$, the decrease $\int(-R_{u'})\,du'$ of $R$ is at most $e^{C_7}b_2$.

(iv) By \eqref{eq:kr} and \eqref{eq:logbd}, the value of $-\mathsf k(R)$ is at most $e^{C_7}/0.52$ times its value on $\Sigma$.
\end{proof}

\emph{Another definition.} Rodnianski and Shlapentokh-Rothman \cite[Definition~1.1]{RSR} use a definition of a different form. Take an asymptotically flat outgoing null hypersurface $\mathcal H$. Let $L'$ be the tangent vector of the generators of $\mathcal H$ with respect to an affine parameter, and let $\bar L'$ be the ingoing null vector orthogonal to the family of spheres contained in $\mathcal H$ that satisfies $g(L',\bar L')=-2$. The definition says that future null infinity is incomplete if there is a sequence of points going to infinity along $\mathcal H$ such that the affine length to the future of the null geodesics emanating from them in the direction of $\bar L'$ does not exceed a fixed value. (\cite[Definition~1.1]{RSR} is stated in terms of the affine length of maximal null geodesics. The spacetime considered there is restricted, after \cite[Lemma~10.1]{RSR}, to $\mathcal H$ and its future, so that this is the length measured from $\mathcal H$ to the future. The spacetime considered here also contains the part to the past of $\mathcal H$, and we have therefore stated the direction.) In \cite[Lemma~10.1]{RSR}, the asymptotic flatness of $\mathcal H$ is verified by the fact that, in the far region, the induced metric of the family of spheres is the product of the square of a function and a round metric that does not change along the generators. The next proposition shows that future null infinity of the maximal development of $\sd_{\rm r}$ is incomplete also in this sense.

\begin{proposition}\label{I:prop:scri}
Future null infinity of the maximal development of $\sd_{\rm r}$ is incomplete in the following two senses.
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{In the sense of Definition~\ref{I:def:scri}.} For every $\cB_0$ satisfying the condition of Definition~\ref{I:def:scri} there is a number $\Lambda_0$ with the following property. For every bounded open set $\cB\subset\Sigma$ containing $\bar\cB_0$, there is a generator of $H^+(\cB)$ that intersects $\pa J^+(\cB_0)$ and whose affine length measured from the intersection is at most $\Lambda_0$. Moreover, there exists a $\cB_0$ satisfying the condition.
\item \emph{In the sense of the above definition of Rodnianski and Shlapentokh-Rothman.} Let $\mathcal H$ be the outgoing light cone from the sphere of radius $b_2\ge b_\star$ on $\Sigma$, and take $L'$ spherically symmetric. Then the future affine length of the null geodesic emanating from each point of $\mathcal H$ with $\bar L'$ as initial tangent vector is at most a constant independent of the point of $\mathcal H$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Proof of (i).} Take a $\cB_0$ satisfying the condition.

\emph{Step 1: $\pa J^+(\cB_0)$ stays away from the hypersurface $t=0$.} Let $x_1$ be one of the points of $\bar\cB_0$ closest to the center. If $x_1$ is the center, we set $t_0:=-2$. If $x_1$ is not the center, take a point $\mathsf a$ of the ingoing null geodesic emanating from $x_1$. We have $b(\mathsf a)=R(x_1)$, and $b$ increases strictly toward the future along timelike curves; hence $I^-(\mathsf a)\cap\Sigma$ is contained in $\{R<R(x_1)\}$ and does not intersect $\bar\cB_0$. Therefore, by \eqref{eq:bdJ}, this geodesic is contained in $\pa J^+(\cB_0)$ until it reaches the center, and it is a generator of this boundary. If it did not reach the center, then by Lemma~\ref{lem:inray}(i) it would leave $\cM^+$ within a finite affine length, contradicting the completeness of the generators of $\pa J^+(\cB_0)$. Hence this geodesic reaches the center at some time $t_0<0$.

In either case, the point at the center at time $t_0$ belongs to $J^+(\bar\cB_0)$; hence $\{u>t_0\}\subset I^+(\cB_0)$. Consequently, $u\le t_0$ on $\pa J^+(\cB_0)$.

\emph{Step 2: choice of the point $\mathsf a_*$.} Let $\cB\subset\Sigma$ be a bounded open set containing $\bar\cB_0$. If $\mathsf a\in D^+(\cB)$, then the ingoing null geodesic arriving at $\mathsf a$ emanates from a point of $\cB$; hence $b(\mathsf a)\le b_{\cB}:=\sup_\cB R$. The closed set $E:=\overline{D^+(\cB)}\cap\pa J^+(\cB_0)$ contains $\bar\cB_0$ (because the points of $\Sigma$ do not belong to $I^+(\bar\cB_0)$), and by Step 1 it is contained in $\{u\le t_0,\ b\le b_{\cB}\}$. On this set, $t$ is at most a certain number smaller than 0 by Lemma~\ref{lem:bounds}(iii), and $R\le b_{\cB}$; hence $E$ is compact. Let $\mathsf a_*$ be a point of $E$ at which $b$ attains its maximum, and set $b_*:=b(\mathsf a_*)$.

\emph{Step 3: the maximum of $b$ over the whole of $\overline{D^+(\cB)}\cap J^+(\bar\cB_0)$ is also $b_*$.} That is, we show that
\begin{equation}\label{eq:bmax}
b\le b_*\quad\text{on}\ \overline{D^+(\cB)}\cap J^+(\bar\cB_0).
\end{equation}
Take a point $\mathsf a$ of this set, and among the points of the ingoing null geodesic arriving at $\mathsf a$, let $\mathsf a'$ be the earliest one belonging to $J^+(\bar\cB_0)$. Since $b(\mathsf a')=b(\mathsf a)$, it suffices to show that $\mathsf a'\in E$.

(a) The case $\mathsf a'\in\Sigma$. We have $\mathsf a'\in J^+(\bar\cB_0)\cap\Sigma=\bar\cB_0\subset E$.

(b) If $\mathsf a'\notin\Sigma$, then $\mathsf a'\in\pa J^+(\cB_0)$. This is because the points of the geodesic before $\mathsf a'$ do not belong to $J^+(\bar\cB_0)$.

(c) If $\mathsf a'\notin\Sigma$, then $\mathsf a'\in\overline{D^+(\cB)}$. Take a sequence of points $\mathsf a_j$ of $D^+(\cB)$ converging to $\mathsf a$. Arbitrarily close to $\mathsf a'$ there are points of $I^-(\mathsf a')\cap J^+(\Sigma)$. Such a point belongs to $I^-(\mathsf a)$; hence it belongs to $I^-(\mathsf a_j)$ if $j$ is large, and therefore it belongs to $D^+(\cB)$.

\emph{Step 4: $\mathsf a_*\in H^+(\cB)$.} If we had $\mathsf a_*\in D^+(\cB)$, then, since $D^+(\cB)$ is an open subset of $J^+(\Sigma)$, a point slightly further along the outgoing null geodesic from $\mathsf a_*$ would also belong to $D^+(\cB)\cap J^+(\bar\cB_0)$, and the value of $b$ there would be larger than $b_*$. This contradicts \eqref{eq:bmax}. Hence $\mathsf a_*\notin D^+(\cB)$. Since $\pa J^+(\cB_0)\cap\Sigma=\bar\cB_0\subset\cB\subset D^+(\cB)$, we have $\mathsf a_*\notin\Sigma$, and $\mathsf a_*\in H^+(\cB)$.

\emph{Step 5: the generator through $\mathsf a_*$.} Let $\gamma'$ be a generator of $H^+(\cB)$ through $\mathsf a_*$. By Lemma~\ref{lem:onepoint}, $\gamma'$ intersects $\pa J^+(\cB_0)$ only at $\mathsf a_*$. The part of $\gamma'$ after $\mathsf a_*$ is contained in $\overline{D^+(\cB)}\cap J^+(\bar\cB_0)$. Since $b$ does not decrease toward the future, \eqref{eq:bmax} shows that $b=b_*$ on it. Hence $\gamma'$ either ends at $\mathsf a_*$, or proceeds along $\gamma_{b_*}$ and ends at the latest when it reaches the center. In the latter case, by the uniqueness of geodesics, $\gamma'$ coincides with $\gamma_{b_*}$ from the point where it leaves $\Sigma$, and the normalization of the tangent vector is also the same.

\emph{Step 6: affine length.} Take $b_2\ge b_\star$ such that $\bar\cB_0\subset\{R<b_2\}$. This $b_2$ does not depend on $\cB$. The decrease of $R$ on the part of $\gamma'$ after $\mathsf a_*$ is at most $e^{C_7}b_2$. Indeed, if $b_*\le b_2$, then $R\le b_*$ shows that the decrease is at most $b_2$. If $b_*>b_2$, then, since $u\ge-2-b_2$ on $J^+(\bar\cB_0)$, this part lies to the future of the outgoing light cone from the sphere of radius $b_2$ on $\Sigma$, and Lemma~\ref{lem:inray}(iii) applies. Consequently, by Lemma~\ref{lem:inray}(i), the affine length of this part is at most $\Lambda_0:=e^{C_7}b_2/0.72$. This $\Lambda_0$ does not depend on $\cB$.

\emph{Existence of a $\cB_0$ satisfying the condition.} Let $\cB_0$ be a central ball $\{R<r\}$ of $\Sigma$. Since $u$ does not decrease toward the future along causal curves, $u\ge-2-r$ on $J^+(\bar\cB_0)$. Conversely, a point of $\cM^+$ with $u\ge-2-r$ belongs to $J^+(\bar\cB_0)$. Indeed, by the definition of $u$, the outgoing null geodesic through it, traced to the past, reaches a point of $\Sigma$ of radius at most $r$ or a point of the center, and the points of the center belong to $J^+(\bar\cB_0)$. Hence the generators of $\pa J^+(\cB_0)$ are the outgoing null geodesics from the sphere of radius $r$ on $\Sigma$, and they are future complete by Proposition~\ref{prop:outcomplete}.

\emph{Proof of (ii).} The hypersurface $\mathcal H$ is covered up to $R\to\infty$ by a family of spheres whose induced metric is $R^2$ times the round metric; hence it is asymptotically flat in the sense of \cite[Lemma~10.1]{RSR}. Along $\mathcal H$, $M$ approaches a finite value (Section~\ref{subsec:bondi}). From $g(\nabla R,\nabla R)=1-2M/R$ and $g(L',\bar L')=-2$ we obtain $L'(R)\,\bar L'(R)=-(1-2M/R)$. By \eqref{eq:raychR}, $L'(R)$ does not increase along the generators of $\mathcal H$; hence it is bounded on $\mathcal H$. Since $1-2M/R\ge0.52$ on $\mathcal H$, $-\bar L'(R)$ is bounded below on $\mathcal H$ by a positive number. The geodesic emanating from a point of $\mathcal H$ in the direction of $\bar L'$ is the part, to the future of $\mathcal H$, of $\gamma_b$ for some $b\ge b_2$, and only the normalization of the tangent vector differs. By the proof of Lemma~\ref{lem:inray}(i), $-\bar L'(R)$ does not decrease toward the future along this geodesic, and by Lemma~\ref{lem:inray}(iii), the decrease of $R$ is at most $e^{C_7}b_2$ (if $b=b_2$, it is at most $b_2$). Consequently, the affine length is uniformly bounded.
\end{proof}
By (i), for $\Lambda>\Lambda_0$ there is no $\cB$ satisfying the condition of Definition~\ref{I:def:scri}. Together with (ii), this proves \ref{it:scri} of Theorem~\ref{thm:reference}.

\emph{The two requirements on $\cB$ in Definition~\ref{I:def:scri}.} Let $\cB_0=\{R<r\}$ with $r\ge b_\star$. We show that, for this $\cB_0$, the condition of the definition is not satisfied for large $\Lambda$ even if $\cB$ is allowed to be any open set $\cB\ne\Sigma$ containing $\cB_0$ (\eqref{eq:Dplus}, \eqref{eq:Hplus} and the definition of the generators apply as they stand to sets $\cB$ which are not bounded). Let $x$ be one of the points of $\Sigma\setminus\cB$ closest to the center, and set $b:=R(x)\ge r$. As in Step~1 of the proof, $I^-(\mathsf a)\cap\Sigma\subset\{R<b\}\subset\cB$ for every point $\mathsf a$ of the ingoing null geodesic from $x$. Hence this geodesic is contained in $\pa J^+(\Sigma\setminus\cB)$; that is, it is a generator of $H^+(\cB)$. By Lemma~\ref{lem:inray}(ii), it does not reach the center. The part of it contained in $J^+(\bar\cB_0)$ lies in $\{u\ge-2-r\}$, so that, by Lemma~\ref{lem:inray}(i), (iii), its affine length is at most $e^{C_7}r/0.72$ (if $b=r$, the decrease of $R$ is at most $r$). Consequently, this generator either does not intersect $\pa J^+(\cB_0)$ or has affine length at most $e^{C_7}r/0.72$, measured from the intersection.

\subsection{The mass carried out to infinity}\label{subsec:bondi}
\emph{Coordinates at infinity.} When $R\to\infty$ along an outgoing null geodesic, $t$ approaches a value smaller than 0 (Lemma~\ref{lem:bounds}(iii)); hence $X$ approaches some finite value $X_1$, and $\eta$ approaches 0. Conversely, for every $X_1\in\R$ there is an outgoing null geodesic of \eqref{eq:rays} with $\eta(X_1)=0$. We therefore use $X_1\in\R$ as a coordinate on future null infinity. The direction of decreasing $X_1$ is the future. In this subsection, $\sw,\sv,\sN,p,\kappa$ denote the values at $\eta=0$, $X=X_1$. At $\eta=0$ we have $\sG=\sv$.

\emph{Bondi mass and Bondi time.} Since $M=\Rc\sN$, the limit of $M$ along the null geodesic reaching $X_1$ (the Bondi mass) is $M_{\mathrm B}:=e^{X_1}\sN$. The proper time of an observer who keeps the radius $R$ constant is, by \eqref{I:eq:metric}, $f^{-1}\Gamma^{-1}\sqrt{1-2M/R}\,dt$. Since $f\Gamma=\bar f(\Rc)\sw\sG$ and $dt=-p\,\vartheta(\Rc)\,dX$, in the limit $R\to\infty$ this becomes $-(p\,e^X/\sw\sv)\,dX$. We therefore define the proper time of an observer at infinity (Bondi time) by
\begin{equation}\label{eq:bondiu}
u_{\mathrm B}(X_1):=-\int_{-\infty}^{X_1}\frac{p\,e^X}{\sw\,\sv}\,dX.
\end{equation}
Since $p\ge\frac16$, and $\sw,\sv$ are bounded above and below by positive numbers, this integral is finite, and $u_{\mathrm B}$ increases from $-\infty$ to $0$ as $X_1$ moves from $+\infty$ to $-\infty$. That is, for an observer at infinity, the period before the light of the singularity arrives extends infinitely far into the past but ends at a finite time.

\begin{proposition}\label{prop:bondi}
The following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item For all $u_{\mathrm B}<0$,
\begin{equation}\label{eq:lum}
-\frac{dM_{\mathrm B}}{du_{\mathrm B}}=\frac43\,\kappa\,\sw^4\sv^2>0.
\end{equation}
\item As $u_{\mathrm B}\to-\infty$, $M_{\mathrm B}\to m_\infty$.
\item For $-e^{X_\sharp}/(2w_\infty)\le u_{\mathrm B}<0$,
\[
M_{\mathrm B}=-L_*u_{\mathrm B},\qquad-\frac{dM_{\mathrm B}}{du_{\mathrm B}}=L_*,\qquad L_*:=\frac43V_\infty^2w_\infty^4,\qquad|L_*-0.05620|\le10^{-5}.
\]
In particular, $M_{\mathrm B}\to0$ as $u_{\mathrm B}\to0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Setting $\eta=0$ in the last equation of \eqref{I:eq:outer}, we have $\pa_X\sN=-\sN+\frac43p\kappa\sw^3\sv$. Hence $dM_{\mathrm B}/dX_1=\frac43p\kappa\,e^{X_1}\sw^3\sv$, and \eqref{eq:bondiu} gives \eqref{eq:lum}.

(ii) Let $R$ be the radius at which the hypersurface of the time corresponding to $X=X_1$ intersects $\Sigma$; then $\pa_\eta\sN=-\kappa\sw^4$ gives $|M_{\mathrm B}-m(R)|\le C\kappa(X_1)e^{X_1}$. In the far region $\kappa(X_1)e^{X_1}$ is a constant multiple of $e^{-X_1/3}$; hence, as $X_1\to\infty$, the right-hand side approaches 0, and $m(R)$ approaches $m_\infty$.

(iii) For $X\le X_\sharp$ the solution is equal to the self-similar solution (Proposition~\ref{prop:outer}(iii)), with $p=\frac12$ and $\kappa=V_\infty^2$. Hence, by \eqref{eq:ssout} and \eqref{eq:state}, the values at $\eta=0$ are $(\sw,\sv,\sN)=(w_\infty,1,\frac23V_\infty^2w_\infty^3)$. Consequently, for $X_1\le X_\sharp$ we have $u_{\mathrm B}=-e^{X_1}/(2w_\infty)$ and $M_{\mathrm B}=\frac23V_\infty^2w_\infty^3e^{X_1}$, and the assertion follows. The value of $L_*$ can be computed from Proposition~\ref{I:prop:profile}(iv).
\end{proof}
This is \ref{it:bondi} of Theorem~\ref{thm:reference}. All of the initial mass is carried out to infinity by the time the light of the singularity reaches infinity.

\begin{remark}[Redshift of light emitted from the center]\label{rem:redshift}
Let $-1.9\le t_0<0$. Along the outgoing null geodesic emanating from the center at time $t_0$, $t$ increases; hence the whole of this geodesic lies in the range $-1.9\le t<0$, where the solution is equal to the self-similar solution (Proposition~\ref{prop:outer}(i)). In the self-similar solution, for $0<\lambda\le1$, moving $(t,R)$ to $(\lambda t,\lambda^2R)$ only multiplies the metric by a constant, and outgoing null geodesics are mapped to outgoing null geodesics. Hence the value of $t$ approached by this geodesic as $R\to\infty$ can be written as $c_0t_0$, with a number $c_0$ that does not depend on $t_0$. This value is negative (Lemma~\ref{lem:bounds}(iii)), and $t$ increases along the geodesic; hence $0<c_0<1$. The proper time of the particle at the center satisfies $\tau_*-\tau=t_0^2/(2H(0))$, and the time at which this light reaches infinity is $u_{\mathrm B}=-c_0^2t_0^2/(2V_\infty w_\infty)$, by $e^{X_1}=(c_0t_0)^2/V_\infty$ and the proof of Proposition~\ref{prop:bondi}(iii). Consequently,
\[
u_{\mathrm B}=-\frac{c_0^2H(0)}{V_\infty w_\infty}\,(\tau_*-\tau)
\]
and the ratio $du_{\mathrm B}/d\tau$ of the frequency of light emitted by the particle at the center to the frequency received by an observer at infinity is a finite value independent of $t_0$. This value is larger than 1. Indeed, normalize the tangent vector $\mathsf k$ of the geodesic with respect to an affine parameter so that $\mathsf k(R)=1$ at the center. The frequency which an observer measures is proportional to minus the inner product of $\mathsf k$ and the four-velocity of the observer. This is equal to 1 for the particle at the center and to $\mathsf k(R)/\sqrt{1-2M/R}$ for an observer who keeps the radius $R$ constant. Hence the limit of $\mathsf k(R)$ at infinity is the reciprocal of $du_{\mathrm B}/d\tau$, and by \eqref{eq:raychR} and the positivity of the density, $\mathsf k(R)$ strictly decreases along the geodesic. That is, light emitted from places of arbitrarily large density reaches infinity with a fixed finite redshift.
\end{remark}

\subsection{Continuous extension across the hypersurface $t=0$}\label{subsec:ext}
\begin{proposition}\label{prop:ext}
Set $\theta:=t^2$.
\begin{enumerate}[label=(\roman*),nosep]
\item At the points of $\cM^+$ with $t_\sharp\le t<0$ and $R>0$, the metric can be written, with respect to the coordinates $(\theta,R)$ and coordinates on the sphere, using the $\eta=\theta/(V_\infty R)$, $w$, $v$, $\mathsf n$ of \eqref{eq:ssout} and $\sG^2=\eta^2+v^2-2\mathsf n\eta^3$, as
\begin{equation}\label{eq:thmetric}
g=-\frac{1-2\eta\mathsf n}{4V_\infty^2w^2\sG^2}\,d\theta^2+\frac{v}{V_\infty w\,\sG^2}\,d\theta\,dR+\frac{\theta^2}{V_\infty^2R^2\sG^2}\,dR^2+R^2d\Omega^2.
\end{equation}
As $\theta\to0$, the components converge uniformly for $R$ in compact subsets of $(0,\infty)$, and, with $u_0:=-\theta/(2V_\infty w_\infty)$, the limit metric is the flat metric $-du_0^2-2\,du_0\,dR+R^2d\Omega^2$.
\item Consequently, joining to $\cM$, along the hypersurface $\theta=0$, the region $\{\theta\le0,\ R>0\}$ carrying the flat metric gives a spacetime with a continuous metric, and $\cM$ is a proper subset of it. Beyond the hypersurface $\theta=0$ the joined spacetime is empty and flat, and $\rho\to0$ as $t\to0$ with $R>0$ fixed.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) In this range the solution is the self-similar solution. By \eqref{eq:ssout}, $f=w\sqrt\theta/R$, $\Gamma=\sG/\eta$, and $V=v/\eta$, so that $f\Gamma=V_\infty w\sG/\sqrt\theta$. Substituting this, together with $dt=-d\theta/(2\sqrt\theta)$, into \eqref{I:eq:metric}, we obtain \eqref{eq:thmetric}. Since $\eta\to0$, $w\to w_\infty$, $v\to1$, and $\sG\to1$ as $\theta\to0$ (Proposition~\ref{I:prop:profile}(iv)), the remaining assertions follow.

(ii) This follows from (i) and $f=w\sqrt\theta/R\to0$.
\end{proof}
By Proposition~\ref{prop:mghd}, the future part of the maximal development ends at the hypersurface $t=0$; hence \ref{it:ext} of Theorem~\ref{thm:reference} is proved. Whether the joined metric satisfies the Einstein equations in a weak sense is not examined here. That $\rho\to0$ does not mean that the energy of the fluid disappears. Since the one-form $g(\mathsf u,\cdot)$ is $-f^{-1}dt=\{R/(2w\theta)\}\,d\theta$ and $4\pi\rho=f^4=w^4\theta^2/R^4$, the component $T_{\theta\theta}=\frac43\rho\,R^2/(4w^2\theta^2)+\frac13\rho\,g_{\theta\theta}$ tends to $w_\infty^2/(12\pi R^2)$ as $\theta\to0$ with $R$ fixed. In the coordinate $u_0$, this means that $4\pi R^2\,T_{u_0u_0}$ tends to $L_*$, the rate at which mass is carried out to infinity in Proposition~\ref{prop:bondi}(iii).

\medskip
\emph{Summary of the proof of Theorem~\ref{thm:reference}.} The properties of the initial data $\sd_{\rm r}$ were shown in Section~\ref{subsec:refdata}. \ref{it:blow} follows from Proposition~\ref{prop:mghd} and \eqref{eq:cstar0}, \ref{it:trap} from Proposition~\ref{prop:notrapped}, \ref{it:vis} from Proposition~\ref{prop:outcomplete}, \ref{it:scri} from Proposition~\ref{I:prop:scri}, \ref{it:bondi} from Proposition~\ref{prop:bondi}, and \ref{it:ext} from Proposition~\ref{prop:mghd} and Proposition~\ref{prop:ext}.

\part*{Part II. The central region of the collapse}
\addcontentsline{toc}{part}{Part II. The central region of the collapse}
\section{The theorem on the central region of the collapse}\label{sec:partII}

In this part we consider initial data $\sd\in\cO$ (Section~\ref{subsec:result}) on the ball $B_*$, without any symmetry assumption, and study what happens in the central region of the collapse, where the density is about to become infinite. Here $M$ is the maximal development of initial data that are equal to $\sd$ on $B_*$. The statements below hold for every such $M$, independently of how the data outside $B_*$ are chosen. We write $J^-(A)$ for the causal past of a subset $A$ of $M$. We say that $A$ is \emph{acausal} if no two distinct points of $A$ are joined by a causal curve.

By the \emph{central region of the collapse} we mean the range consisting of the part $J^+(B_*)\cap J^-(B_{\rm e})$ from $B_*$ up to the small ball $B_{\rm e}$ that appears in (2) and (3) of the following theorem, together with the range $D^+(B_{\rm e})$ determined only by the data on $B_{\rm e}$ (we do not use this term in the case $\cc(\sd)=0$ of (4)). Here $B_{\rm e}$ is a ball at the center at about the time when the development from $\sd$ begins to leave the self-similar solution. The number $\lambda_1=5.62110509\ldots$ is the rate of growth of the only growing spherically symmetric mode of the equations linearized around the self-similar solution, apart from the one that corresponds to shifting the origin of time (Proposition~\ref{prop:spectrum}; the digits of the value were obtained in Check 6 of Appendix~\ref{app:computer}). We have $\frac2{\lambda_1}=0.3558\ldots$.

\begin{theorem}\label{II:thm:main}
There are an integer $m$, numbers $\eps_0>0$ and $C$, a pair $\se$ of smooth symmetric tensors on $B_*$, and a function $\cc:\cO\to\R$ such that the following hold.
\begin{enumerate}[label=(\arabic*),nosep]
\item\label{it:c} \emph{The initial data with $\cc=0$ form only a set of measure zero.} The function $\cc$ is Lipschitz continuous with respect to the difference measured by the maximum of the derivatives of order at most $m$, $\cc(\sd_*)=0$, and if both $\sd$ and $\sd+r\,\se$ belong to $\cO$, then $\cc(\sd+r\,\se)=\cc(\sd)+r$. Consequently, $\cZ:=\{\sd\in\cO:\cc(\sd)=0\}$ meets every line in the direction of $\se$ in at most one point within $\cO$. The set $\cZ$ is a closed subset of $\cO$, has no interior points, and has measure zero (Definition~\ref{def:null}).
\item\label{it:disp} \emph{If $\cc(\sd)<0$, no singularity forms in the central region of the collapse.} In $M$ there is a spacelike ball $B_{\rm e}\subset D^+(B_*)$, the image of a closed ball of $\R^3$ under a smooth embedding, such that the closure of $D^+(B_{\rm e})$ in $M$ is compact. Consequently, no causal curve that is future-inextendible in $M$ stays in $D^+(B_{\rm e})$. In the part of $D^+(B_{\rm e})$ lying to the future of a certain spacelike ball, the fluid is expanding, and the density decreases along every particle of the fluid.
\item\label{it:hide} \emph{If $\cc(\sd)>0$, all singularities of the central region of the collapse lie in the future of a ball bounded by a closed trapped surface.} In $M$ there are a spacelike ball $B_{\rm e}\subset D^+(B_*)$ that is the image of a closed ball of $\R^3$ under a smooth embedding, and a compact acausal hypersurface $B_+$ homeomorphic to a closed ball, whose boundary is a closed trapped surface, such that the following holds. If a causal curve that is future-inextendible in $M$ stays in $D^+(B_{\rm e})$, then from some point on it is contained in $J^+(B_+)$. There are closed trapped surfaces also in $D^+(B_{\rm e})$.
\item\label{it:zero} \emph{If $\cc(\sd)=0$, the density becomes infinite.} Among the particles of the fluid there is one that proceeds in $M$ and along which the density and the curvature become infinite within a finite proper time. The solution around that particle approaches the self-similar solution.
\end{enumerate}
The ball $B_{\rm e}$ of (2) and (3) is at the center of the collapse in the following sense. In the self-similar solution, whenever the time remaining until the density becomes infinite is shortened by a fixed ratio, lengths also shrink by a fixed ratio. If we enlarge lengths accordingly and view the solution while choosing the coordinates anew, then from $B_*$ to $B_{\rm e}$ the development from $\sd$ remains close to the self-similar solution, within an error fixed to be small in advance. Viewed in this way, $B_{\rm e}$ is equal, up to an error of the same order, to the ball that, in a hypersurface of constant time, lies inside the past light cone of the point of the self-similar solution at which the density becomes infinite (for the precise statement, see Theorem~\ref{thm:exit}(iv)). The set $J^+(B_*)\cap J^-(B_{\rm e})$ is compact, and there are no singularities there either. The square roots of the areas of the boundary of $B_{\rm e}$ and of the boundary of the $B_+$ of (3) lie between $C^{-1}$ times and $C$ times $|\cc(\sd)|^{2/\lambda_1}$. The maximum of the density on $D^+(B_{\rm e})$ (in (3), the supremum of the density on the part obtained from it by removing $J^+(B_+)$) lies between $C^{-1}$ times and $C$ times $|\cc(\sd)|^{-4/\lambda_1}$.
\end{theorem}
The content is shown schematically in Figure~\ref{fig:main}.

\begin{figure}[t]\centering
\input{p2_fig}
\caption{The content of Theorem~\ref{II:thm:main} (schematic). (a) The open set $\cO$ of initial data and the set $\cZ$ of measure zero in it. A line in the direction of $\se$ (dashed) meets $\cZ$ in at most one point. (b), (c) The central part of the development from $\sd$. The vertical dotted line is the center, the future is upward, and light travels in directions at $45^\circ$. In (b), there is no singularity in $D^+(B_{\rm e})$. In (c), all singularities of $D^+(B_{\rm e})$ lie in $J^+(B_+)$. The boundary of $B_+$ is a closed trapped surface; it does not meet $D^+(B_{\rm e})$, although the two touch in this schematic picture. The part of $D^+(B_*)$ not contained in $J^+(B_{\rm e})$ (the lightest gray) and the part marked ``?'' in (b) are studied in Part III. What happens in the part marked ``?'' in (c), that is, in the part obtained from $J^+(B_{\rm e})$ by removing $D^+(B_{\rm e})$ and $J^+(B_+)$, is not shown in this paper.}\label{fig:main}
\end{figure}

As $\cc(\sd)\to0$ through nonzero values, the size of $B_{\rm e}$ tends to 0, and the maximum of the density on $D^+(B_{\rm e})$ (in (3), the supremum on the part obtained from it by removing $J^+(B_+)$) tends to infinity, at the rates given at the end of the theorem. Statements (2) and (3) are not statements only about singularities resembling the self-similar solution. Over the whole of $D^+(B_{\rm e})$ we follow the solution to the end, or up to the point where it enters the future of the ball $B_+$ bounded by the trapped surface; hence all singularities that form there are covered, whatever their form. By (1), the complement of $\cZ$ is a dense open subset of $\cO$. That is, $\cZ$ is small not only in the sense of measure but also in the sense of topology.

\emph{The critical exponent.} It was found in numerical computations of spherically symmetric collapse \cite{EvansColeman} that, when the initial data are varied, near the threshold between the case in which a black hole forms and the case in which the matter disperses, the mass of the black hole that forms is proportional to a power of the distance from the threshold with exponent about $0.36$, and this exponent has been determined to be about $0.3558$ from the computation of linear perturbations of the self-similar solution \cite{KHA}. Theorem~\ref{II:thm:main} shows that a counterpart of the law with this exponent $\frac2{\lambda_1}$ holds also for initial data without symmetry, as upper and lower bounds on the size of the closed trapped surface constructed in the proof (the boundary of $B_+$). We do not estimate the mass itself of the black hole that forms, or the sizes of other trapped surfaces.

\subsection*{The order of the proof}
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Spherically symmetric perturbations} (Section~\ref{I:sec:linear}, Appendix~\ref{I:app:computer}). We study the linearized equations for small spherically symmetric perturbations added to the self-similar solution. Up to constant multiples, the only modes that grow or keep their size are the one corresponding to shifting the origin of time and one other, whose rate of growth is $\lambda_1$. We prove this by computations in which all errors are bounded.
\item \emph{Coordinate conditions and unknowns} (Section~\ref{sec:ref}). From here on we assume no symmetry. In coordinates $(s,\by)$ whose unit is a length that shrinks as time advances, the self-similar solution takes a form independent of the time $s$. When coordinate conditions based on the self-similar solution are imposed, the equations become a symmetric hyperbolic system. On the boundary of a ball $\{|\by|\le Y\}$ slightly larger than the past light cone as seen in the coordinates $\by$, both light and sound go outward.
\item \emph{The linearized equations} (Section~\ref{sec:linear}). In the shrinking coordinates there is a flow going outward from the center, so that the energies of the derivatives of high order decay, up to terms of lower order. It follows that every solution is the sum of a part in the finite-dimensional space spanned by the modes that grow or keep their size and a part that decays exponentially.
\item \emph{There is only one mode that does not decay and is not a change of coordinates} (Section~\ref{sec:modes}, Check 1 to Check 5 of Appendix~\ref{app:computer}). Apart from those corresponding to changes of coordinates, to shifts of the origin of time and space, and the like, the only mode that does not decay is, up to constant multiples, the spherically symmetric mode $\gm$ of (a), whose rate of growth is $\lambda_1$. For the non-spherical modes whose dependence on time is given by $e^{\lambda s}$ alone, we proceed as follows; those with a polynomial factor are reduced to these by induction on the degree of the polynomial. When the angular momentum index $l$ is at least 2, we verify inequalities involving quadratic forms by rigorous computer-assisted computations on the imaginary axis $\Rea\lambda=0$ and where $|\lambda|^2+L\ge10^8$, $L=l(l+1)$, and we rule out the rest of the half-plane $\Rea\lambda\ge0$ by moving $L$ continuously. The case $l=1$ is treated directly, with a rigorous computation in the case of even parity.
\item \emph{The outcome of moving in the direction of $\gm$} (Section~\ref{sec:family}, Check 6 of Appendix~\ref{app:computer}). We follow, by rigorous computer-assisted computations, the two spherically symmetric solutions that move away from the self-similar solution in the direction of $\gm$. It turns out that in one of them the fluid turns around to expansion and no singularity forms in the central region, and that in the other a closed trapped surface forms and the rest of the central region lies entirely in the future of a ball bounded by that surface.
\item \emph{The single number $\cc$} (Section~\ref{sec:renorm}). We repeat the operation of advancing by a fixed time in the shrinking coordinates and choosing the coordinates anew. By (d), up to small errors, this operation expands one component of the difference between two solutions, namely that in the direction of $\gm$, and contracts the rest. For each choice of initial data, there is exactly one small value of the amount added in the direction of $\se$ for which the solution remains close to the self-similar solution forever. This defines $\cc$.
\item \emph{The outcome when $\cc\ne0$} (Section~\ref{sec:exit}). If $\cc\ne0$, then after finitely many operations the development reaches a state close to one of the two solutions of (e). If $\cO$ is taken small, the error is as small as required. What remains takes finite time; hence the conclusions of (e) carry over directly to the solutions without symmetry. We show by an argument on causal curves that the whole of $D^+(B_{\rm e})$ is covered in this way.
\item \emph{Measure zero} (Section~\ref{sec:measure}). This follows from the property of the lines in the direction of $\se$ in (f).
\end{enumerate}

\section{Spherically symmetric perturbations of the self-similar solution}\label{I:sec:linear}

In this section we determine how many growing modes there are when a small spherically symmetric perturbation is added to the self-similar solution. Apart from the one that corresponds to shifting the origin of time, there is exactly one growing mode (Proposition~\ref{prop:spectrum}). This result is used where we count the modes that do not decay (Sections~\ref{sec:ref} and~\ref{sec:modes}) and where we construct two solutions that move away from the self-similar solution (Lemma~\ref{lem:smallamp} in Section~\ref{sec:family}). In the last subsection we prepare three estimates for the equations without linearization. These are also used in Lemma~\ref{lem:smallamp}.

In this section we use the notation of Part~I, namely the comoving coordinates \eqref{I:eq:metric} and the self-similar variables \eqref{eq:ssvar}. From the next section on, we write $\omega$ of this section (the perturbation of $\log f$) and $u$ of this section (the perturbation of $V$) as $\varpi$ and $\upsilon$ ($\varpi$ of this section is $\sqrt3\,\Gb\,\omega$), and we write $x(y)$ and $\fm(y)$ of this section, both multiplied by $1/\sqrt3$, as $x(y)$ and $a(y)$. The quantities $H,V,\varphi,P,Q,\Gb,G$ and $\Ys$ refer to the self-similar solution of Proposition~\ref{I:prop:profile}.

\subsection{Coordinates in which the sound speed is 1}\label{subsec:order}
We use the coordinate in which the sound speed becomes 1,
\begin{equation}\label{eq:x}
x(y):=\int_0^y\frac{\sqrt3\,H}{\Gb}\,dz,\qquad\text{that is,}\quad x'=\frac{\sqrt3\,H}{\Gb},\ x(0)=0.
\end{equation}
The function $x$ is an odd function of $y$ and $x'(0)=\sqrt3\,H(0)>0$, so the change of coordinates between it and $y$ is smooth also at the origin of $\R^3$. The flow velocity seen in this coordinate is
\begin{equation}\label{eq:m}
\fm:=x'\Bigl(2y+\frac VH\Bigr)=\frac{\sqrt3\,P}{\Gb}.
\end{equation}
In this section we consider the range $0\le y\le0.087$. The number $0.087$ is slightly larger than the sonic point $\Ys=0.0702\ldots$.

In the next subsection we estimate the rate at which the size of the derivatives of order $j$ of a perturbation changes. There, the coefficient of the term proportional to $j$ is determined by $d\fm/dx$ and $\fm/x$, and the coefficient of the term not proportional to $j$ is bounded by the following function (see the proof of Proposition~\ref{I:prop:semigroup}(ii)).
\begin{equation}\label{eq:cstar}
\begin{gathered}
c_*(y):=\frac12\Bigl(\frac{d\fm}{dx}+\frac{2\fm}x\Bigr)+\frac{\alpha_1+\alpha_2}2+\sqrt{\Bigl(\frac{\alpha_1-\alpha_2}2\Bigr)^2+\frac{\kappa_\times^2}4},\\
\alpha_1:=\frac{P\Gb'}{H\Gb}-1-2y\varphi,\qquad\alpha_2:=-\frac JH,\qquad J:=V'+2V\varphi,\\
\kappa_\times:=\frac1{x'}\Bigl(\frac{\Gb'}\Gb-3\varphi\Bigr)-d-\frac{2yV'+\frac43yH^3}{\sqrt3\,\Gb},\qquad d:=\frac2{yx'}-\frac2x .
\end{gathered}
\end{equation}
Here $d$ is an odd function of $x$ and is smooth also at $x=0$. By \chkreal, on $0\le y\le0.087$ we have
\begin{equation}\label{eq:a0a1}
\frac{d\fm}{dx}\ge a_0:=0.99,\qquad c_*(y)\le a_1:=5.3.
\end{equation}
Since $\fm(0)=0$, we also have $\fm/x\ge a_0$. For every integer $j\ge8$ we have $a_0j-a_1\ge2.62>2$. This is why the order of differentiation is taken to be at least 8 in this section.

For $y>0$ we have $P>0$. Indeed, for $0<y\le0.087$ we have $\fm>0$ by the above, and for $y\ge0.0702$ we have $V>0$ by Proposition~\ref{I:prop:profile}(iii). Since $G=\Gb^2(1-\fm^2)$, the inequality $G>0$ is equivalent to $\fm<1$, and $G<0$ is equivalent to $\fm>1$.

\subsection{The linearized equations and the semigroup}\label{subsec:semigroup}
We write a solution of \eqref{eq:ss} as $\sigma=\log H+\omega$, $V=V(y)+u$, adding small perturbations $\omega$ and $u$ to $\log H$ and $V(y)$. Linearizing \eqref{eq:ss} in $\omega$ and $u$ and simplifying by means of the equations \eqref{eq:prof} of the self-similar solution, we obtain
\begin{equation}\label{eq:liny}
\begin{aligned}
\pa_s\omega&=-\frac PH\,\pa_y\omega-\frac1{3H}\Bigl\{\pa_yu+\Bigl(\frac2y+3\varphi\Bigr)u\Bigr\}-(1+2y\varphi)\,\omega,\\
\pa_su&=-\frac PH\,\pa_yu-\frac{\Gb^2}H\,\pa_y\omega-\frac JHu-\Bigl(2yV'+\frac43yH^3\Bigr)\omega-\frac1H\Bigl(\frac1{y^2}-\frac{2\varphi}y\Bigr)\mu,
\end{aligned}
\quad\mu:=4\int_0^yH^4\omega z^2dz.
\end{equation}
Here $\mu$ is the first-order change of $\sM$. Rewriting this with the coordinate $x$ and
\begin{equation}\label{eq:varpi}
\varpi:=\sqrt3\,\Gb\,\omega
\end{equation}
we obtain
\begin{equation}\label{eq:lin}
\begin{aligned}
\pa_s\varpi&=-\fm\,\pa_x\varpi-\dv\bu-\Bigl(d+\frac{3\varphi}{x'}\Bigr)u+\Bigl(\frac{P\Gb'}{H\Gb}-1-2y\varphi\Bigr)\varpi,\\
\pa_su&=-\fm\,\pa_xu-\pa_x\varpi+\frac{\Gb'}{x'\Gb}\varpi-\frac JHu-\frac{2yV'+\frac43yH^3}{\sqrt3\,\Gb}\varpi-\frac1H\Bigl(\frac1{y^2}-\frac{2\varphi}y\Bigr)\mu
\end{aligned}
\end{equation}
where $\dv\bu=\pa_xu+2u/x$.

\emph{Function spaces.} Set $B':=\{\bx\in\R^3:|\bx|<x(0.087)\}$. A function of $y$ is regarded as a spherically symmetric function on $\bar B'$ through $|\bx|=x(y)$, and the radial vector field made from $u(y)$ is written $\bu:=u\,\bx/|\bx|$. Then $\dv\bu$ is its divergence with respect to $\bx$. For an integer $j\ge0$, let $\cH^j$ be the space of pairs $v=(\varpi,\bu)$ of a spherically symmetric function $\varpi\in H^j(B')$ and a spherically symmetric vector field $\bu\in H^j(B';\R^3)$, and denote its norm by $\norm v_j$. When we consider eigenvalues, we take these pairs to be complex-valued. If the coordinates of $\R^3$ are replaced by those with the same direction as $\bx$ and with distance $y$ from the origin, then $B'$ becomes the ball of radius $0.087$, and the Sobolev norm measured in these coordinates is equivalent to $\norm\cdot_j$.

\begin{lemma}\label{lem:G}
For each $j\ge0$ there is a constant $C$ such that, for spherically symmetric $\varpi$, the $H^{j+1}(B')$ norm of $\frac\mu{y^2}\frac{\bx}{|\bx|}$ is at most $C\norm\varpi_{H^j(B')}$.
\end{lemma}
\begin{proof}
Since $dy=dx/x'(y)$, setting $\psi:=4H^4(y/x)^2\omega/x'(y)$ we have $\mu=\int_0^x\psi\,\bar x^2d\bar x$, and $\psi$ is the product of a smooth function and $\varpi$. Hence it suffices to show that $\norm{\bG[\psi]}_{H^{j+1}(B')}\le C\norm\psi_{H^j(B')}$ for $\bG[\psi](\bx):=\bx|\bx|^{-3}\int_0^{|\bx|}\psi\,\bar x^2d\bar x$.

We extend $\psi$ to a compactly supported spherically symmetric function $\Psi$ on $\R^3$ such that $\norm\Psi_{H^j(\R^3)}\le C\norm\psi_{H^j(B')}$ (it is enough to average a standard extension operator over rotations). Then $\bG[\Psi]=\nabla\Delta^{-1}\Psi$, and it is equal to $\bG[\psi]$ in $B'$. By the Fourier transform, $\norm{\nabla\bG[\Psi]}_{H^j(\R^3)}\le C\norm\Psi_{H^j(\R^3)}$. By the Cauchy--Schwarz inequality, $|\bG[\psi](\bx)|\le C|\bx|^{-1/2}\norm\psi_{L^2(B')}$, so the $L^2(B')$ norm is also bounded.
\end{proof}

For $j\ge1$ we set $\cE_j(v):=\frac12\int_{B'}(|\nabla^j\varpi|^2+|\nabla^j\bu|^2)d\bx$.

To derive statements on the spectrum from energy inequalities, we use the following general lemma.

\begin{lemma}\label{lem:essgrowth}
Let $\cH$ and $\cH_0$ be Hilbert spaces, let $\iota:\cH\to\cH_0$ be a compact embedding, and let $\cL$ be the generator of a $C_0$ semigroup on $\cH$. If there are an inner product $\ip\cdot\cdot_*$ defining a norm equivalent to the norm of $\cH$, numbers $c$ and $C$, and a core of $\cL$ such that on the core
\[
\Rea\ip{\cL v}v_*\le-c\ip vv_*+C\norm{\iota v}_{\cH_0}^2
\]
then the essential growth bound of $e^{s\cL}$ is at most $-c$. Consequently, the part of the spectrum of $\cL$ with $\Rea\lambda>-c$ consists only of isolated eigenvalues of finite algebraic multiplicity, and for every $c'>-c$ there are only finitely many of them with $\Rea\lambda\ge c'$.
\end{lemma}
\begin{proof}
Let $\iota^*$ be the adjoint of $\iota$ with respect to $\ip\cdot\cdot_*$ and the inner product of $\cH_0$. Since $\iota$ is compact, the product $\iota^*\iota$ of the embedding and its adjoint is a compact operator on $\cH$. Setting $\cT:=C\iota^*\iota$, we have $\ip{\cT v}v_*=C\norm{\iota v}_{\cH_0}^2$, so that $\Rea\ip{(\cL-\cT)v}v_*\le-c\ip vv_*$ on the core, and hence on the whole domain of $\cL$. The operator $\cL-\cT$ is a generator plus a bounded operator, so it generates a $C_0$ semigroup, and by this inequality the norm of this semigroup, measured in $\ip\cdot\cdot_*$, is at most $e^{-cs}$. The essential growth bound of a semigroup does not change under the addition of a compact operator to the generator \cite[Chapter IV, Section 2]{EngelNagel}, so the essential growth bound of $e^{s\cL}$ is at most $-c$. The statement on the spectrum follows from this \cite[Chapter IV, Section 2 and Chapter V, Section 3]{EngelNagel}.
\end{proof}

\begin{proposition}\label{I:prop:semigroup}
The following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item Equation \eqref{eq:lin} defines a $C_0$ semigroup on each $\cH^j$. We denote its generator by $\cL$ and the semigroup by $e^{s\cL}$ ($s\ge0$). If $v_0\in C^\infty(\bar B')$, then $e^{s\cL}v_0$ is a solution of \eqref{eq:lin} which is smooth on $[0,\infty)\times\bar B'$. The set of all spherically symmetric pairs in $C^\infty(\bar B')$ is a core of $\cL$, and $\cL v$ is equal to the right-hand side of \eqref{eq:lin} in the sense of distributions.
\item For each $j\ge1$ there is a constant $C_j$, depending only on $j$, such that every solution $v$ which is smooth on $\bar B'$ satisfies
\begin{equation}\label{I:eq:linen}
\frac d{ds}\cE_j(v)\le-2(a_0j-a_1)\,\cE_j(v)+C_j\norm v_{j-1}\,\cE_j(v)^{1/2} .
\end{equation}
\item The following holds for all integers $j\ge8$. On $\cH^j$, the part of the spectrum of $\cL$ with $\Rea\lambda>-2$ consists only of isolated eigenvalues of finite algebraic multiplicity. Let $\beta>-2$, and let $\Pi$ be the spectral projection corresponding to the eigenvalues with $\Rea\lambda\ge\beta$ (there are finitely many). Then there are $\beta'<\beta$ and $C$ such that $\norm{e^{s\cL}(1-\Pi)}_{\cH^j\to\cH^j}\le Ce^{\beta's}$ ($s\ge0$).
\end{enumerate}
\end{proposition}
\begin{proof}
(i) \emph{Extension to the whole space.} Equation \eqref{eq:lin} is a symmetric hyperbolic system with smooth coefficients, plus an operator which, by Lemma~\ref{lem:G}, is bounded. We modify its coefficients outside $B'$, preserving spherical symmetry, so that they are smooth on all of $\R^3$ and their derivatives of all orders are bounded. The gravitational term is replaced by the one in which both the function $\psi$ that produces $\mu$ (proof of Lemma~\ref{lem:G}) and the result are multiplied by a compactly supported smooth function equal to 1 near $B'$. The equations obtained in this way define a $C_0$ semigroup on the space of spherically symmetric pairs in $H^j(\R^3)$.

\emph{The solution in $B'$ is determined by the data in $B'$ alone.} If $v$ is a smooth solution, then integration by parts gives
\[
\frac d{ds}\frac12\int_{B'}(|\varpi|^2+|\bu|^2)\le C\int_{B'}(|\varpi|^2+|\bu|^2)-\frac12\oint_{\pa B'}\bigl\{\fm(|\varpi|^2+|\bu|^2)+2\Rea(\bar\varpi u)\bigr\}.
\]
The gravitational term is determined by $\varpi$ in $B'$ alone. On $\pa B'$ we have $y=0.087>\Ys$, so $G<0$, that is, $\fm>1$, and the boundary term is at most 0. Hence $\norm{v(s)}_{L^2(B')}\le Ce^{Cs}\norm{v(0)}_{L^2(B')}$. Since smooth pairs are dense in $H^j(\R^3)$, this inequality holds for the solution with any spherically symmetric pair in $H^j(\R^3)$ as initial value.

\emph{The semigroup on $\cH^j$.} Therefore this semigroup preserves the space of pairs that vanish on $B'$, and defines a $C_0$ semigroup on the quotient space. There is a bounded extension operator preserving spherical symmetry (it is enough to average a standard extension operator over rotations), so this quotient space is $\cH^j$. This is $e^{s\cL}$. A solution with smooth initial values belongs to $\cH^j$ for all $j$. Since $\cL$ maps $\cH^{j+1}$ boundedly into $\cH^j$, the equation shows that this solution is also smooth in $s$, so it is smooth on $[0,\infty)\times\bar B'$. The space $C^\infty(\bar B')$ is a dense subspace which is preserved by $e^{s\cL}$ and contained in the domain of the generator, so it is a core \cite[Chapter~II, Proposition~1.7]{EngelNagel}.

(ii) We differentiate \eqref{eq:lin} $j$ times and compute the rate of change of $\cE_j$. We write $\hat\bx:=\bx/|\bx|$.
\begin{itemize}[nosep]
\item \emph{Flow terms.} Let $w$ be $\varpi$ or one component of $\bu$, and consider $\nabla^j(\fm\hat\bx\cdot\nabla w)$. Among its terms, the one containing derivatives of order $j+1$ becomes, after integration by parts, $\frac12\int\dv(\fm\hat\bx)\,|\nabla^jw|^2$ and a boundary term. Here $\dv(\fm\hat\bx)=d\fm/dx+2\fm/x$. The terms containing derivatives of order $j$ form a sum, over each of the $j$ indices, of the terms in which the matrix $\nabla(\fm\hat\bx)$ is applied to that index. This matrix is symmetric, with eigenvalues $d\fm/dx$ (simple) and $\fm/x$ (double), so by \eqref{eq:a0a1} the contribution to the rate of change of $\cE_j$ is at most $-2a_0j\,\cE_j$.
\item \emph{Sound terms.} The terms $-\dv\bu$ and $-\nabla\varpi$ have constant coefficients, so together they give $-\int\dv(\nabla^j\varpi\cdot\nabla^j\bu)$, which is only a boundary term.
\item \emph{Terms without derivatives.} Among the terms of \eqref{eq:lin} that contain no derivatives, consider those in which all $j$ derivatives fall on $\varpi$ or $\bu$. With $\alpha_1$, $\alpha_2$ and $\kappa_\times$ of \eqref{eq:cstar}, the contribution is $\int\{\alpha_1|\nabla^j\varpi|^2+\alpha_2|\nabla^j\bu|^2+\kappa_\times\nabla^j\varpi\cdot(\hat\bx\cdot\nabla^j\bu)\}$. The integrand is bounded using the largest eigenvalue of a quadratic form in $|\nabla^j\varpi|$ and $|\nabla^j\bu|$. Together with the term $\frac12\dv(\fm\hat\bx)$ of the first item, the contribution is at most $\int c_*(|\nabla^j\varpi|^2+|\nabla^j\bu|^2)$, which by \eqref{eq:a0a1} is at most $2a_1\cE_j$.
\item \emph{The gravitational term.} By Lemma~\ref{lem:G}, its contribution is at most $C\norm v_{j-1}\cE_j^{1/2}$.
\item \emph{The remaining terms.} They contain only derivatives of order at most $j-1$, and their contribution is at most $C\norm v_{j-1}\cE_j^{1/2}$.
\end{itemize}
The sum of the boundary terms is at most 0 for the same reason as in (i). Putting these together, we obtain \eqref{I:eq:linen}.

(iii) Let $\ip v{v'}_*$ be the inner product such that $\ip vv_*=2\cE_j(v)+\norm v_{L^2(B')}^2$. The corresponding norm is equivalent to the norm of $\cH^j$. For every $\epsilon>0$ we have
\[
\norm v_{j-1}\le\epsilon\norm v_j+C_\epsilon\norm v_{L^2},\qquad\norm{\cL v}_{L^2}\le C\norm v_1\le\epsilon\norm v_j+C_\epsilon\norm v_{L^2}.
\]
By these inequalities, together with \eqref{I:eq:linen} and $a_0j-a_1>2$, the inequality
\[
\Rea\ip{\cL v}v_*\le-2\ip vv_*+C_2\norm v_{L^2}^2
\]
holds for the spherically symmetric pairs in $C^\infty(\bar B')$, which form a core of $\cL$. The embedding $\cH^j\to L^2(B')$ is compact, so applying Lemma~\ref{lem:essgrowth} with $c=2$ we see that the essential growth bound of $e^{s\cL}$ is at most $-2$, and we obtain the statement on the spectrum. The estimate concerning $\Pi$ also follows from the fact that the essential growth bound is at most $-2$ \cite[Chapter IV, Section 2 and Chapter V, Section 3]{EngelNagel}.
\end{proof}

\subsection{The eigenvalue equations}\label{subsec:ode}
We use the following functions. Here $J$ is that of \eqref{eq:cstar}.
\begin{equation}\label{eq:KSL}
S:=\frac2y+3\varphi,\qquad K:=2yHV'+\frac43yH^4,\qquad L:=1-2y\varphi .
\end{equation}
For $\lambda\in\C$ we consider the ordinary differential equations for $(\omega,\zeta)$
\begin{equation}\label{eq:mode}
\begin{gathered}
G\,\omega'=C_\omega\,\omega+C_\zeta\,\zeta,\qquad\zeta'=-3H\omega-S\zeta,\\
C_\omega:=3P\{(2\lambda-2)H+P'+J\}-K,\qquad C_\zeta:=(\lambda-2)(PS-\lambda H-J)+\frac43H^3L.
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:modeeq}
Let $j\ge5$. If $v=(\varpi,\bu)\in\cH^j$ satisfies $\cL v=\lambda v$, then $\omega=\varpi/(\sqrt3\,\Gb)$ and
\begin{equation}\label{eq:zetadef}
\zeta:=-\frac3{y^2H^3}\int_0^yH^4\omega z^2dz=-\frac{3\mu}{4y^2H^3}
\end{equation}
satisfy \eqref{eq:mode} for $0<y\le0.087$, and $u=(\lambda-2)\zeta-3P\omega$. Conversely, if $(\omega,\zeta)$ is a solution of \eqref{eq:mode} which is smooth on $[0,0.087]$ (smooth also at $y=0$, with $\omega$ an even function and $\zeta$ an odd function of $y$), then $v=(\sqrt3\,\Gb\omega,\bu)$, made with $u:=(\lambda-2)\zeta-3P\omega$, satisfies $\cL v=\lambda v$.
\end{lemma}
\begin{proof}
The equation $\zeta'=-3H\omega-S\zeta$ follows from the definition of $\zeta$. Since $\mu=-\frac43y^2H^3\zeta$, by \eqref{eq:liny} the equation $\cL v=\lambda v$ can be written as
\begin{equation}\label{eq:modeorig}
\begin{aligned}
3\lambda H\omega&=-3P\omega'-u'-Su-3H(1+2y\varphi)\omega,\\
\lambda Hu&=-Pu'-\Gb^2\omega'-Ju-K\omega+\frac43H^3L\zeta.
\end{aligned}
\end{equation}
Set $\mathsf z:=u+3P\omega-(\lambda-2)\zeta$. Using $P'=2H+2yH\varphi+V'$ and the second equation of \eqref{eq:prof}, we obtain $\mathsf z'=-S\mathsf z$ from the first equation of \eqref{eq:modeorig}. That is, $\mathsf z$ is a constant multiple of $1/(y^2H^3)$, and since it is bounded at $y=0$, we have $\mathsf z=0$. When we substitute $u=(\lambda-2)\zeta-3P\omega$, the first equation of \eqref{eq:modeorig} holds identically, and the second one becomes the same as the first equation of \eqref{eq:mode}. The converse also follows from this computation. That $\zeta$ has the form \eqref{eq:zetadef} is seen from $(y^2H^3\zeta)'=-3y^2H^4\omega$ and the boundedness at $y=0$.
\end{proof}

Set $G_1:=G'(\Ys)<0$. The quantity $C_\omega(\Ys)$ is a polynomial of degree one in $\lambda$, and by \chksonic
\begin{equation}\label{eq:sonicexp}
C_\omega(\Ys)=c_1'+c_1''\lambda,\qquad c_1'\in[1.23,1.24],\quad c_1''\in[6.23,6.24].
\end{equation}
Therefore $\Rea C_\omega(\Ys)>0$ when $\Rea\lambda>-0.19$. In particular, if $\Rea\lambda>-0.19$, then $C_\omega(\Ys)\ne0$, and $jG_1-C_\omega(\Ys)\ne0$ for all integers $j\ge0$.

\begin{lemma}\label{lem:sols}
The following hold.
\begin{enumerate}[label=(\alph*),nosep]
\item For every $\lambda\in\C$, there is exactly one solution $(\omega_c,\zeta_c)$ of \eqref{eq:mode} with $\omega_c(0)=1$ such that near $y=0$ the function $\omega_c$ is a power series in $y^2$ and $\zeta_c$ is the product of $y$ and a power series in $y^2$. It is analytic in $\lambda$. The only solutions bounded near $y=0$ are the constant multiples of this solution.
\item If $\Rea\lambda>-0.19$, then there is a solution $(\omega_s,\zeta_s)$ which is analytic near $y=\Ys$ and satisfies
\begin{equation}\label{eq:sonicinit}
\omega_s(\Ys)=-C_\zeta(\Ys),\qquad\zeta_s(\Ys)=C_\omega(\Ys).
\end{equation}
It is analytic in $\lambda$ and is not identically 0.
\item Let $\Rea\lambda>-0.19$. A solution of \eqref{eq:mode} which is of class $C^1$ on a one-sided closed interval with endpoint $\Ys$ is a constant multiple of $(\omega_s,\zeta_s)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The point $y=0$ is a regular singular point, and $G=1+O(y^2)$, $C_\omega=O(y)$, $S=2/y+O(y)$. Hence the other independent solution behaves like $\zeta\sim y^{-2}$ and is not bounded. The coefficients of the power series are determined successively by the recurrence relation \eqref{eq:recc} of Appendix~\ref{I:app:computer}, using only divisions by positive integers.

(b) We substitute power series in $y-\Ys$, and denote their coefficients of degree $j$ by $[\omega]_j$ and $[\zeta]_j$. In degree 0 we obtain the relation $C_\omega(\Ys)\,[\omega]_0+C_\zeta(\Ys)\,[\zeta]_0=0$, which is satisfied by \eqref{eq:sonicinit}. For $j\ge1$ we obtain a relation of the form $(jG_1-C_\omega(\Ys))\,[\omega]_j=(\text{a quantity determined by the coefficients of lower degree})$ (\eqref{eq:recs} in Appendix~\ref{I:app:computer}), in which the coefficient on the left-hand side is not 0. Since $\Ys$ is a regular singular point, the series converges. Moreover, $\zeta_s(\Ys)=C_\omega(\Ys)\ne0$.

(c) Considering the first equation of \eqref{eq:mode} at $y=\Ys$, we get $C_\omega\omega+C_\zeta\zeta=0$, and since $C_\omega(\Ys)\ne0$, $(\omega,\zeta)(\Ys)$ is a constant multiple of the value in \eqref{eq:sonicinit}. Subtracting the corresponding constant multiple of the solution, we may assume $\omega(\Ys)=\zeta(\Ys)=0$. We show that the solution is then 0.

Set $h:=y-\Ys$ and $\mathsf n(\epsilon):=\sup_{0<|h|\le\epsilon}|\omega|/|h|$. It is finite because the solution is of class $C^1$, and by the second equation of \eqref{eq:mode} we have $|\zeta|\le C\mathsf n(\epsilon)|h|^2$. Setting $\theta:=C_\omega(\Ys)/G_1$, we have $G=G_1h(1+O(h))$, so the first equation can be written as $\omega'=(\theta/h+O(1))\omega+O(1/|h|)\zeta$, and
\[
\bigl|(|h|^{-\theta}\omega)'\bigr|\le C\mathsf n(\epsilon)|h|^{1-\Rea\theta}.
\]
Since $\Rea\theta<0$ and $|h|^{-\theta}\omega\to0$ ($h\to0$), integration gives $|\omega|\le C\mathsf n(\epsilon)|h|^2$. Hence $\mathsf n(\epsilon)\le C\epsilon\,\mathsf n(\epsilon)$, and $\mathsf n(\epsilon)=0$ if $\epsilon$ is small. For $y\ne0,\Ys$ the coefficients of \eqref{eq:mode} are smooth and $G\ne0$, so $(\omega,\zeta)$ is 0 on the whole interval.
\end{proof}

For $0<y<\Ys$ the coefficients of \eqref{eq:mode} are smooth and $G\ne0$, so $(\omega_c,\zeta_c)$ and $(\omega_s,\zeta_s)$ are defined on this whole interval. We compare at $y=0.0318$ the solution continued from the side of the center with the solution continued from the side of the sonic point. That is, for $\Rea\lambda>-0.19$ we set
\begin{equation}\label{eq:Edef}
E(\lambda):=(\omega_c\zeta_s-\omega_s\zeta_c)\big|_{y=0.0318}.
\end{equation}
The comparison point may be any point in $0<y<\Ys$ (choosing another point changes $E$ by multiplication by a function that never vanishes). The point $0.0318$ is the point where the disks of the two series are joined in the computation of Appendix~\ref{I:app:computer}. The function $E$ is analytic, and $E(\bar\lambda)=\overline{E(\lambda)}$.

\begin{lemma}\label{lem:Eeig}
Let $\Rea\lambda\ge0$ and let $j\ge8$ be an integer.
\begin{enumerate}[label=(\alph*),nosep]
\item The number $\lambda$ is an eigenvalue of $\cL$ on $\cH^j$ if and only if $E(\lambda)=0$. In this case the eigenspace is one-dimensional, and the eigenfunction is smooth on $\bar B'$. The corresponding solution $(\omega,\zeta)$ of \eqref{eq:mode} is a nonzero constant multiple of $(\omega_c,\zeta_c)$, and it extends to a real analytic function on $0\le y<\infty$.
\item If $\lambda$ is a simple zero of $E$, then the algebraic multiplicity of the eigenvalue $\lambda$ is 1.
\item $\lambda=1$ is an eigenvalue, and its eigenfunction is
\begin{equation}\label{eq:g0}
g_0:\quad(\omega,u)=(1+2y\varphi,\ 2yV'),\qquad(\omega,\zeta)=(1+2y\varphi,\ V).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $j\ge8$, the elements of $\cH^j$ are of class $C^6$. The pair $(\omega,\zeta)$ made from an eigenfunction by Lemma~\ref{lem:modeeq} is a constant multiple of $(\omega_c,\zeta_c)$ on $[0,\Ys)$, and a constant multiple of $(\omega_s,\zeta_s)$ both to the left and to the right of $\Ys$. Since $\zeta_s(\Ys)\ne0$, continuity shows that the constants on the two sides of $\Ys$ are equal. If this constant were 0, then $(\omega,\zeta)$ would be identically 0, so it is not 0. The constant for $(\omega_c,\zeta_c)$ is not 0 for the same reason. Hence $E(\lambda)=0$, and the eigenspace is one-dimensional.

Conversely, if $E(\lambda)=0$, then $(\omega_c,\zeta_c)$ is a nonzero constant multiple of $(\omega_s,\zeta_s)$, so it extends real analytically beyond $\Ys$. By Proposition~\ref{I:prop:profile}(ii), $G\ne0$ for $y>\Ys$, so the solution of \eqref{eq:mode} extends real analytically to all of $[0,\infty)$. By the second half of Lemma~\ref{lem:modeeq}, this yields an eigenfunction.

(b) Let $g$ be an eigenfunction and $(\omega_g,\zeta_g)$ the corresponding solution of \eqref{eq:mode}. The algebraic multiplicity is finite (Proposition~\ref{I:prop:semigroup}(iii)) and the eigenspace is one-dimensional by (a), so if the algebraic multiplicity is at least 2, then there is $\tilde v\in\cH^j$ with $(\cL-\lambda)\tilde v=g$. If we make $\tilde\zeta$ from $\tilde v$ by \eqref{eq:zetadef}, then the same computation as in the proof of Lemma~\ref{lem:modeeq} shows that $\tilde u=(\lambda-2)\tilde\zeta+\zeta_g-3P\tilde\omega$, and that $(\tilde\omega,\tilde\zeta)$ satisfies the equations obtained by differentiating \eqref{eq:mode} with respect to $\lambda$, with $(\omega_g,\zeta_g)$ in the inhomogeneous terms.

Set $(\omega_c,\zeta_c)=\kappa_1(\omega_g,\zeta_g)$ and $(\omega_s,\zeta_s)=\kappa_2(\omega_g,\zeta_g)$. Then $\kappa_1\kappa_2\ne0$. We denote derivatives with respect to $\lambda$ by a dot. The pair $(\dot\omega_c,\dot\zeta_c)-\kappa_1(\tilde\omega,\tilde\zeta)$ is a solution of \eqref{eq:mode} which is bounded at $y=0$, so it is a constant multiple of $(\omega_g,\zeta_g)$. The pair $(\dot\omega_s,\dot\zeta_s)-\kappa_2(\tilde\omega,\tilde\zeta)$ is a solution of \eqref{eq:mode} which is of class $C^1$ on a closed interval with right endpoint $\Ys$, so by Lemma~\ref{lem:sols}(c) it is again a constant multiple of $(\omega_g,\zeta_g)$. Therefore, using the exterior product $(\omega,\zeta)\wedge(\omega',\zeta')=\omega\zeta'-\omega'\zeta$ of two pairs, we have at $y=0.0318$
\begin{align*}
E'(\lambda)&=(\dot\omega_c,\dot\zeta_c)\wedge(\omega_s,\zeta_s)+(\omega_c,\zeta_c)\wedge(\dot\omega_s,\dot\zeta_s)\\
&=\kappa_1\kappa_2\bigl\{(\tilde\omega,\tilde\zeta)\wedge(\omega_g,\zeta_g)+(\omega_g,\zeta_g)\wedge(\tilde\omega,\tilde\zeta)\bigr\}=0
\end{align*}
which contradicts the assumption that the zero is simple.

(c) The self-similar solution with the origin of time shifted by $\epsilon$ is also a solution of \eqref{I:eq:red}. Expressing it in the variables \eqref{eq:ssvar}, with $q:=(-t)/(\epsilon-t)$ we have $\sigma=\log H(yq^2)+\log q$ and $V=V(yq^2)$. Differentiating in $\epsilon$ and setting $\epsilon=0$, we obtain $-e^s(1+2y\varphi,\,2yV')$. Therefore $e^sg_0$ is a solution of \eqref{eq:lin}, and $\cL g_0=g_0$. That $(\omega,\zeta)=(1+2y\varphi,V)$ satisfies the second equation of \eqref{eq:mode}, and that $u=-V-3P(1+2y\varphi)=2yV'$, can be checked directly from the second equation of \eqref{eq:prof}.
\end{proof}

\subsection{No eigenvalues of large modulus}
\begin{proposition}\label{prop:large}
If $\Rea\lambda\ge0$ and $|\lambda|\ge19$, then $E(\lambda)\ne0$.
\end{proposition}
The idea of the proof is as follows. Assume $E(\lambda)=0$, and compare the sizes of two quantities $p_+$ and $p_-$, which correspond to the outgoing and ingoing sound wave components, while $y$ moves from $0$ to $\Ys$ along a path in the complex plane. If $|\lambda|$ is large, then for a suitably chosen path the inequality $|p_-|\ge|p_+|$ is preserved from the beginning to the end of the path. On the other hand, at $\Ys$ the smoothness of the solution forces $|p_-|<|p_+|$. These two facts are incompatible.

First we derive the equations for $p_\pm$. Here $\Gb$ is a continuous square root of $\Gb^2$, which does not vanish in the range under consideration.

\begin{lemma}\label{lem:ppm}
Let $(\omega,\zeta)$ be a solution of \eqref{eq:mode} which is analytic on an open set of the complex plane, and set $u:=(\lambda-2)\zeta-3P\omega$ and
\[
c:=\frac{\Gb}{\sqrt3},\qquad p_\pm:=\sqrt3\,\Gb\,\omega\pm u.
\]
Let $\lambda\ne2$, $y\ne0$ and $\Gb\ne0$.
\begin{enumerate}[label=(\roman*),nosep]
\item The following hold.
\begin{equation}\label{eq:ppm}
\begin{gathered}
(P\pm c)\,p_\pm'=-\lambda Hp_\pm+a_\pm(p_++p_-)+b_\pm(p_+-p_-)\pm\frac43H^3L\zeta,\\
a_\pm:=\frac12\Bigl\{(P\pm c)\frac{\Gb'}\Gb-H(1+2y\varphi)\mp\frac K{3c}\Bigr\},\qquad b_\pm:=-\frac{cS\pm J}2,
\end{gathered}
\end{equation}
\begin{equation}\label{eq:etap}
\omega=\frac{p_++p_-}{6c},\qquad u=\frac{p_+-p_-}2,\qquad\zeta=\frac{(c+P)p_+-(c-P)p_-}{2c(\lambda-2)}.
\end{equation}
Here $\Gb'=V(V'+\frac23H^3)/\Gb$.
\item For a curve $y(\tau)$ on which $G\ne0$, define $\mathsf g$ by $y_\tau=\frac12\mathsf g\,(c^2-P^2)=\frac16\mathsf gG$, and set $\Delta:=|p_-|^2-|p_+|^2$. At a point where $|p_+|=|p_-|=:\mathsf m$, we have
\begin{equation}\label{eq:Dtau}
\begin{aligned}
\Delta_\tau\ge\mathsf m^2\Bigl\{&2\Rea(\mathsf gHc\lambda)-\Rea\bigl(\mathsf g\{(c+P)(a_--b_-)+(c-P)(a_++b_+)\}\bigr)\\
&-\bigl|\mathsf g(c+P)(a_-+b_-)+\overline{\mathsf g(c-P)(a_+-b_+)}\bigr|-\frac{4|\mathsf g||H^3L|(|c+P|+|c-P|)^2}{6|c||\lambda-2|}\Bigr\}.
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Multiply the first equation of \eqref{eq:modeorig} by $c$, and take the sum and the difference of the result and the second equation. Equation \eqref{eq:etap} follows from the definitions of $p_\pm$ and $u$. The formula for $\Gb'$ is obtained by differentiating $\Gb^2=1+V^2-2\bar M/y$ and using $\bar M'=y^2H^4$ and \eqref{eq:Mbar}.

(ii) From \eqref{eq:ppm} we have
\begin{align*}
\pa_\tau p_-&=\tfrac12\mathsf g(c+P)\{\lambda Hp_--(a_-+b_-)p_+-(a_--b_-)p_-+\tfrac43H^3L\zeta\},\\
\pa_\tau p_+&=\tfrac12\mathsf g(c-P)\{-\lambda Hp_++(a_++b_+)p_++(a_+-b_+)p_-+\tfrac43H^3L\zeta\}.
\end{align*}
Substitute $|p_\pm|=\mathsf m$ into $\Delta_\tau=2\Rea(\bar p_-\pa_\tau p_--\bar p_+\pa_\tau p_+)$, combine the coefficient of $p_-\bar p_+$, by complex conjugation, with the coefficient of $p_+\bar p_-$, and use \eqref{eq:etap} in the terms with $\zeta$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:large}]
Since $E(\bar\lambda)=\overline{E(\lambda)}$, we may assume $0\le\arg\lambda\le\pi/2$. Assume that $E(\lambda)=0$, let $(\omega,\zeta)$ be the solution of Lemma~\ref{lem:Eeig}(a), and let $u=(\lambda-2)\zeta-3P\omega$.

\emph{Continuation into the complex plane.} By Section~\ref{subsec:compprof} and Checks~1 and~3 of Appendix~\ref{I:app:computer}, there are a disk centered at $y=0$, a disk centered at $\Ys$, and six disks connecting them in turn, such that $H$, $V$ and $\varphi$ extend to these disks as analytic functions which agree on the intersections of neighboring disks, and $G$ vanishes in the disks only at $y=\Ys$. Equations \eqref{eq:mode} are linear equations with analytic coefficients except at $y=0,\Ys$, so $(\omega,\zeta)$ continues analytically along these disks in turn. Near $y=0$ and near $\Ys$, $(\omega,\zeta)$ is a constant multiple of $(\omega_c,\zeta_c)$ and of $(\omega_s,\zeta_s)$, respectively, and both of these are analytic on the whole of the respective disk. The continuation along the disks gives the same function as the continuation along the real axis (this is explained in Section~\ref{subsec:compprof}).

\emph{Choice of the path.} We take the path obtained by joining the following two polygonal lines. The first one joins $0$, $0.027-0.0105i$, $0.042-0.0150i$ and $y_\dagger:=0.062-0.0190i$ in this order. The second one, with $h_0:=y_\dagger-\Ys$ and $\mathsf r:=0.95+0.08i$, is the polygonal line spiraling into $\Ys$ which joins the points $\Ys+h_0\mathsf r^j$ ($j=0,1,2,\dots$) in this order. The limit $\Ys$ of these points is also included in the path, as its end point. The path lies in the disks above.

On the first three segments, which join vertices $y',y''$, taking $\tau\in[0,1]$ with $y=y'+(y''-y')\tau$ we have $\mathsf g=6(y''-y')/G$. On each edge of the spiraling polygonal line, taking $\tau\in[0,1]$ with $h:=y-\Ys=h_0\mathsf r^j(1-(1-\mathsf r)\tau)$, we have
\[
\mathsf g=-\frac{6(1-\mathsf r)}{(1-(1-\mathsf r)\tau)\,G/h}.
\]
At a vertex where two edges meet, the value of $\mathsf g$ differs according to which of the two edges is considered.

\emph{Inequalities on the path.} By \chkpath, at all points of the path we have $\Rea\Gb^2>0$, and at all points of the path other than $\Ys$ (also at both ends of each edge, with $\mathsf g$ of that edge) we have $\Rea(\mathsf gHc)>0$, $\Ima(\mathsf gHc)<0$, and, with $K_0:=19$,
\begin{equation}\label{eq:pathineq}
\begin{aligned}
2K_0\min\bigl(\Rea(\mathsf gHc)&,-\Ima(\mathsf gHc)\bigr)>\Rea\bigl(\mathsf g\{(c+P)(a_--b_-)+(c-P)(a_++b_+)\}\bigr)\\
&+\bigl|\mathsf g(c+P)(a_-+b_-)+\overline{\mathsf g(c-P)(a_+-b_+)}\bigr|\\
&+\frac{4|\mathsf g||H^3L|(|c+P|+|c-P|)^2}{6|c|(K_0-2)}
\end{aligned}
\end{equation}
(at $y=0$, the terms containing $S$ are understood as their limits as $y\to0$ along the path). Here $\Gb$ is the continuous square root of $\Gb^2$ along the path which equals 1 at $y=0$. If $0\le\arg\lambda\le\pi/2$ and $|\lambda|\ge K_0$, then
\[
\Rea(\mathsf gHc\lambda)\ge|\lambda|\min(\Rea(\mathsf gHc),-\Ima(\mathsf gHc)),\qquad|\lambda-2|\ge K_0-2.
\]
Therefore, at a point of the path (with $y\ne0,\Ys$) where $|p_+|=|p_-|\ne0$, we have $\Delta_\tau>0$ by \eqref{eq:Dtau}.

\emph{Beginning of the path.} Near $y=0$, from $\omega=\omega(0)(1+O(y^2))$, $\zeta=-H(0)\omega(0)y(1+O(y^2))$ and $V=-H(0)y(1+O(y^2))$ we obtain
\[
u=-(\lambda+1)H(0)\,\omega(0)\,y\,(1+O(y^2)),\qquad\Delta=4\sqrt3\,H(0)|\omega(0)|^2\Rea\{(\lambda+1)y\}+O(|y|^3).
\]
On the first segment we have $\Rea\{(\lambda+1)(0.027-0.0105i)\}=0.027(\Rea\lambda+1)+0.0105\,\Ima\lambda>0$, so $\Delta>0$ at the points of the path which are close to $0$ and different from $0$ (at $y=0$ we have $\Delta=0$).

\emph{Along the path.} If there were a point other than $0$ and $\Ys$ where $p_+=p_-=0$, then $\omega=\zeta=0$ there and the solution would be identically 0, so there is no such point. Suppose that $\Delta$ becomes 0 at a point of the path other than $0$ and $\Ys$. Take the first such point along the path, and consider the edge on the side preceding it (if the point is not a vertex, this is the edge containing the point). Applying the above inequalities with $\mathsf g$ of this edge, we find that the derivative $\Delta_\tau$ from the left with respect to $\tau$ at that point is positive, which contradicts $\Delta>0$ just before the point. Hence $\Delta>0$ at all points of the path other than $0$ and $\Ys$, and at the end point $\Ys$ of the path we have $|p_-(\Ys)|\ge|p_+(\Ys)|$ by continuity.

\emph{The sonic point.} At $y=\Ys$ we have $P=c$. Indeed, $P^2=c^2$ by $G(\Ys)=0$, and $P(\Ys)>0$. Since $\Rea\Gb^2>0$ on the path, the absolute value of the argument of $\Gb$ is smaller than $\pi/4$, and $\Gb(\Ys)$ is real, hence positive, so that $c(\Ys)>0$. Therefore the left-hand side of the equation in \eqref{eq:ppm} with the lower sign is 0, we have $\zeta=p_+/(\lambda-2)$ by \eqref{eq:etap}, and
\[
(\lambda H-a_-+b_-)\,p_-(\Ys)=\Bigl\{(a_-+b_-)-\frac{4H^3L}{3(\lambda-2)}\Bigr\}p_+(\Ys).
\]
By \chkpath, the denominator of the following fraction is positive, and
\begin{equation}\label{eq:endratio}
\frac{|a_-+b_-|+\frac43|H^3L|/(K_0-2)}{K_0H-|a_--b_-|}<0.21\qquad(y=\Ys)
\end{equation}
so $|p_-(\Ys)|\le0.21\,|p_+(\Ys)|$. If $p_+(\Ys)=0$, then $\omega(\Ys)=\zeta(\Ys)=0$; since $\zeta_s(\Ys)\ne0$, the solution would be identically 0. Hence $p_+(\Ys)\ne0$ and $|p_-(\Ys)|<|p_+(\Ys)|$, a contradiction.
\end{proof}

\subsection{There are exactly two growing modes}
\begin{proposition}\label{prop:spectrum}
The following holds for all integers $j\ge8$. The only eigenvalues of $\cL$ on $\cH^j$ with $\Rea\lambda\ge0$ are $\lambda=1$ and one real number $\lambda_1\in(5.6210,5.6213)$, and both have algebraic multiplicity 1. The number $\lambda_1$ and the eigenfunctions of the two eigenvalues do not depend on $j$. Moreover, the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item The eigenfunction for $\lambda=1$ is $g_0$ of \eqref{eq:g0}. It corresponds to shifting the origin of time.
\item Let $(\omega_1,\zeta_1)$ be the solution of \eqref{eq:mode} which corresponds by Lemma~\ref{lem:modeeq} to the eigenfunction for $\lambda=\lambda_1$ (taken to be real-valued), and set $u_1:=(\lambda_1-2)\zeta_1-3P\omega_1$. Then $\omega_1$ and $u_1$ are real analytic on $0\le y<\infty$, and $\omega_1(0)\ne0$. For all $y\ge0$, $e^{\lambda_1s}(\omega_1,u_1)$ is a solution of the equations \eqref{eq:liny} linearized around the self-similar solution.
\item There is a constant $C_j$ such that $\norm{e^{s\cL}v}_j\le C_je^{\lambda_1s}\norm v_j$ for all $s\ge0$ and $v\in\cH^j$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{The number of eigenvalues.} Consider the polygonal line joining $0\to19i\to8+19i\to19+8i\to19$ in this order. On the second edge the imaginary part is 19, on the fourth edge the real part is 19, and the third edge is at distance $27/\sqrt2>19$ or more from the origin. Hence the closed region bounded by the polygonal line and its complex conjugate contains $\{\Rea\lambda\ge0,|\lambda|\le19\}$. By \chkcount, $E\ne0$ on the polygonal line, and the argument of $E$ changes by exactly $-2\pi$ as we proceed in this direction ($E(0)$ and $E(19)$ are real). Since $E(\bar\lambda)=\overline{E(\lambda)}$, the argument changes by $4\pi$ when we go once around the boundary of the region in the positive direction. By the argument principle, there are exactly two zeros of $E$ in the region, counted with multiplicity.

By Lemma~\ref{lem:Eeig}(c), $\lambda=1$ is a zero of $E$, and by Check 5 of Appendix~\ref{I:app:computer}, $E$ has different signs at $5.6210$ and $5.6213$, so that it also has a zero between these two numbers. Hence the two zeros found in this way are the only ones, and both are simple. The statements on the eigenvalues and their algebraic multiplicities follow from Proposition~\ref{prop:large} and Lemma~\ref{lem:Eeig}. Being an eigenvalue is equivalent to $E(\lambda)=0$, and the eigenfunctions are made from $(\omega_c,\zeta_c)$, so neither depends on $j$.

\emph{(i) and (ii).} (i) is Lemma~\ref{lem:Eeig}(c). By Lemma~\ref{lem:Eeig}(a), $(\omega_1,\zeta_1)$ in (ii) is a nonzero constant multiple of $(\omega_c,\zeta_c)$ and extends real analytically to $[0,\infty)$, so $\omega_1(0)\ne0$. The computation in the proof of Lemma~\ref{lem:modeeq} is valid for all $y\ge0$, so $e^{\lambda_1s}(\omega_1,u_1)$ satisfies \eqref{eq:liny} for all $y\ge0$.

\emph{(iii).} Use Proposition~\ref{I:prop:semigroup}(iii) with $\beta=0$, and split $v$ into $\Pi v$ and $(1-\Pi)v$. Under $e^{s\cL}$, the norm of the latter grows at most by a constant factor which does not depend on $s$. The former is a linear combination of the eigenfunctions of the two eigenvalues $1$ and $\lambda_1$, which have algebraic multiplicity 1, so under $e^{s\cL}$ the respective coefficients are multiplied by $e^s$ and $e^{\lambda_1s}$.
\end{proof}
The number $\lambda_1/2$ is the exponent of the rate of growth measured in the proper time of the fluid at the center, and the value $2.81055\ldots$ obtained numerically by Koike, Hara and Adachi \cite{KHA} lies in the range $2.8105<\lambda_1/2<2.8107$ obtained from the proposition.

\subsection{Estimates for the equations without linearization}\label{subsec:nonlinest}
To distinguish them from the self-similar solution, we write a solution of \eqref{eq:ss} as $\sigma,\tV,\tM,\tG$, and set $\sigma=\log H+\omega$, $\tV=V+u$, $\varpi=\sqrt3\,\Gb\,\omega$ and $v=(\varpi,\bu)$. Here $\nabla$ and $\dv$ are taken with respect to $\bx$, and $\hat\bx=\bx/|\bx|$. Equations \eqref{eq:ss} become
\begin{equation}\label{eq:pert}
\begin{aligned}
\pa_s\varpi&=-\bB\cdot\nabla\varpi-\mathfrak a(\dv\bu+d\,u)+(\bB\cdot\nabla\log\Gb)\,\varpi+\sqrt3\,\Gb F_1,\\
\pa_s\bu&=-(\bB\cdot\nabla)\bu-\mathfrak a\,\mathfrak q\,(\nabla\varpi-\varpi\nabla\log\Gb)+F_2\,\hat\bx,
\end{aligned}
\end{equation}
\[
\begin{gathered}
\mathfrak a:=e^{-\omega},\qquad\mathfrak q:=\frac{\tG^2}{\Gb^2},\qquad\bB:=x'\Bigl(2y+\frac{\mathfrak a\tV}H\Bigr)\hat\bx,\\
F_1:=-1-\Bigl(2y+\frac{\mathfrak a\tV}H\Bigr)\varphi-\frac{\mathfrak a}{3H}\Bigl(V'+\frac{2V}y\Bigr),\quad
F_2:=-\Bigl(2y+\frac{\mathfrak a\tV}H\Bigr)V'-\frac{\mathfrak a}H\Bigl(\tG^2\varphi+\frac{\tM}{y^2}+\frac{yH^4e^{4\omega}}3\Bigr).
\end{gathered}
\]
The pair $v=0$ is a solution, and the linearization at $v=0$ is \eqref{eq:lin}, so \eqref{eq:pert} can also be written as
\begin{equation}\label{eq:pert2}
\pa_sv=\cL v+\cN(v)
\end{equation}
where $\cN(v)$ is the sum of all terms of order two or higher in $v$. In what follows, $N\ge10$ is an integer, and $C$ and $\delta_0$ are constants depending only on the self-similar solution and $N$.

\begin{lemma}\label{lem:nonlin}
If $\norm v_N\le1$ and $\norm{v'}_N\le1$, then
\begin{gather}
\norm{\cN(v)}_{N-1}\le C\norm v_N^2,\qquad\norm{\cN(v)-\cN(v')}_{N-2}\le C(\norm v_N+\norm{v'}_N)\norm{v-v'}_{N-1},\label{eq:Nest}\\
\norm{\bB-\fm\hat\bx}_N+\norm{\mathfrak a-1}_N+\norm{\mathfrak q-1}_N\le C\norm v_N.\label{eq:kest}
\end{gather}
For $j=N,N-1$, the $H^j(B')$ norms of the differences between the values of $\bB,\mathfrak a,\mathfrak q$ at $v$ and at $v'$ are at most $C\norm{v-v'}_j$, and the $H^j(B')$ norm of the difference of what remains of $(F_1,F_2\hat\bx)$ after removing the part linear in $v$ is at most $C(\norm v_N+\norm{v'}_N)\norm{v-v'}_j$.
\end{lemma}
\begin{proof}
Since $N-2>\frac32$, the spaces $H^{N-2}(B')$, $H^{N-1}(B')$ and $H^N(B')$ are closed under products, and composition with smooth functions is bounded. We treat radial components as vector fields. The vector fields $y\hat\bx$, $V\hat\bx$, $\varphi\hat\bx$ and $d\,\hat\bx$ are smooth on $\bar B'$, we have $\tV\hat\bx=V\hat\bx+\bu$, and for $\tM\hat\bx/y^2$ we use Lemma~\ref{lem:G}. The functions $\tV^2$, $\tM/y$, $y\varphi$, $\tV\varphi$ and $d\,u$ are inner products of these vector fields. Hence $\mathfrak q$, $\bB$, $F_1$ and $F_2\hat\bx$ are obtained from smooth functions and vector fields on $\bar B'$, $\omega$, $\bu$ and $\tM\hat\bx/y^2$ by products and by composition with smooth functions. (As a scalar function, $F_2$ is in general not smooth at the center, because it behaves there like a constant multiple of $|\bx|$.) The pair $(F_1,F_2\hat\bx)$ contains no derivatives of $v$ and vanishes at $v=0$. The term $\cN(v)$ is the sum of the part of $(\sqrt3\,\Gb F_1,F_2\hat\bx)$ of order two or higher and of the products of the differences of coefficients $\bB-\fm\hat\bx$, $\mathfrak a-1$, $\mathfrak a\mathfrak q-1$ with derivatives of $v$ of order at most one.
\end{proof}

\begin{lemma}\label{lem:local}
There is $\delta_0\in(0,1)$ such that the following holds. Let $v_0$ be a spherically symmetric pair which is smooth on $\bar B'$, with $\norm{v_0}_N<\delta_0$. Then there is exactly one pair consisting of a number $s_+\in(0,\infty]$ and a smooth solution $v$ of \eqref{eq:pert} on $[0,s_+)\times\bar B'$ such that $v(0)=v_0$, $\norm{v(s)}_N<\delta_0$ for $0\le s<s_+$, and either $s_+=\infty$ or $\norm{v(s)}_N\to\delta_0$ as $s\to s_+$.
\end{lemma}
\begin{proof}
\emph{Step 1: at the edge of $B'$, all characteristics point outward.} Since $\fm>1$ on $\pa B'$, by \eqref{eq:kest} and the Sobolev inequality, if $\delta_0$ is taken small, then for $\norm v_N\le2\delta_0$ we have
\begin{equation}\label{eq:pertoutflow}
\bB\cdot\hat\bx>\mathfrak a\sqrt{\mathfrak q}\qquad(\text{on }\pa B').
\end{equation}
This means that on $\pa B'$ all characteristics leave $B'$.

\emph{Step 2: adding the mass to the unknowns.} Multiplying the first equation of \eqref{eq:pert} by $\mathfrak q$, we obtain a symmetric hyperbolic form for $(\varpi,\bu)$. However, $\mathfrak q$ and $F_2$ contain the interior mass $\tM$. Therefore we add to the unknowns the difference $\tilde\bG$ between $\bG:=\tM y^{-2}\hat\bx$ and its value for the self-similar solution. Using the coordinates $\by:=y\,\hat\bx$ of $\R^3$, we obtain from \eqref{eq:Ms}
\begin{equation}\label{eq:Gs}
\pa_s\bG=-2(\by\cdot\nabla_{\by})\bG-2\bG-\frac43e^{3\sigma}\tV\hat\bx.
\end{equation}
Hence the equations for $(\varpi,\bu,\tilde\bG)$ form a quasilinear symmetric hyperbolic system whose coefficients are determined only by $\bx$ and the values of the unknowns at that point.

\emph{Step 3: extension to the whole space and local solutions.} By Lemma~\ref{lem:G}, $\norm{\tilde\bG(0)}_{H^N(B')}\le C\norm{v_0}_N$. We extend $v_0$ and $\tilde\bG(0)$ to compactly supported spherically symmetric data on all of $\R^3$ whose $H^N$ norms are at most a constant multiple of the original ones. We also modify, outside $B'$ and preserving spherical symmetry, the coefficients and inhomogeneous terms determined by the self-similar solution, so that their derivatives of all orders are bounded on all of $\R^3$ and the coefficient corresponding to $\mathfrak q$ is bounded below by a positive number. The inhomogeneous terms are modified by multiplying by a smooth cutoff function, so that the original property that they vanish when the unknowns are 0 is preserved. The standard local existence theorem \cite{Kato,Majda} applies to this system: the existence time is determined only by an upper bound for the $H^N$ norm, and solutions with smooth initial values are smooth.

\emph{Step 4: in $B'$, this is a solution of the original equations.} In $B'$, the quantity $\mathsf j:=\dv_{\by}\bG-e^{4\sigma}$ satisfies $\pa_s\mathsf j=-2(\by\cdot\nabla_{\by})\mathsf j-4\mathsf j$ and is initially 0. The characteristics of this equation point out of $B'$, so $\mathsf j=0$ in $B'$. A spherically symmetric vector field which is smooth at the origin is determined by its divergence, so $\bG$ coincides with the one determined by $\sigma$, and the resulting $v$ is a solution of \eqref{eq:pert} on $B'$.

\emph{Step 5: uniqueness and continuation.} In $B'$, $\bG$ is determined by the interior values alone, and at the edge the boundary term is at most 0 by \eqref{eq:pertoutflow}. Therefore an energy estimate for the difference of two solutions with $\norm v_N,\norm{v'}_N<\delta_0$ gives
\[
\norm{v(s)-v'(s)}_{L^2(B')}\le Ce^{Cs}\norm{v(0)-v'(0)}_{L^2(B')}.
\]
In particular, the solution in $B'$ does not depend on the choice of extension and is uniquely determined. Since the existence time is determined only by an upper bound for the $H^N$ norm, the solution can be continued as long as $\norm v_N<\delta_0$.
\end{proof}

\begin{lemma}\label{lem:top}
After taking $\delta_0$ smaller, the following holds. Let $v,v'$ be smooth solutions of \eqref{eq:pert} on $[s_0,s]$ satisfying $\norm v_N<\delta_0$ and $\norm{v'}_N<\delta_0$. The constant $C$ does not depend on $s_0$ or $s$.
\begin{enumerate}[label=(\roman*),nosep]
\item For the derivatives of highest order, we have
\begin{equation}\label{eq:top}
\norm{v(s)}_N\le C\Bigl\{e^{-(s-s_0)}\norm{v(s_0)}_N+\sup_{s_0\le s'\le s}\bigl(\norm{v(s')}_{N-1}+\norm{v(s')}_N^2\bigr)\Bigr\}.
\end{equation}
\item For the difference of the two solutions, we have
\begin{equation}\label{eq:topdiff}
\norm{v(s)-v'(s)}_{N-1}\le C\Bigl\{\norm{v(s_0)-v'(s_0)}_{N-1}+\sup_{s_0\le s'\le s}\norm{v(s')-v'(s')}_{N-2}\Bigr\}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Set $\cE:=\frac12\int_{B'}(\mathfrak q|\nabla^N\varpi|^2+|\nabla^N\bu|^2)$, differentiate \eqref{eq:pert} $N$ times, and compute the rate of change of $\cE$. The procedure is the same as in the proof of Proposition~\ref{I:prop:semigroup}(ii), and the only differences are the following.
\begin{itemize}[nosep]
\item The coefficients $\fm\hat\bx$, $1$, $1$ are replaced by $\bB$, $\mathfrak a$, $\mathfrak q$. By \eqref{eq:kest} and the Sobolev inequality, the changes of these coefficients and of their first derivatives are at most $C\norm v_N$, so the rate of change of $\cE$ changes by at most $C\norm v_N\cE$. For the $L^2$ norm of the products of derivatives of the coefficients of order two or higher with derivatives of $v$, the part coming from the original coefficients is at most $C\norm v_{N-1}$, and the rest is at most $C\norm v_N^2$ by the Sobolev inequality.
\item From \eqref{eq:pert} and \eqref{eq:kest} we have $|\pa_s\mathfrak q|\le C\norm v_N$, so the contribution of the time dependence of $\mathfrak q$ is also at most $C\norm v_N\cE$.
\item The boundary terms are at most 0 by \eqref{eq:pertoutflow}.
\item The parts of $\sqrt3\,\Gb F_1$ and $F_2\hat\bx$ which are linear in $v$ are contained in the terms of \eqref{eq:lin} without derivatives, which have already been counted. The $H^N(B')$ norm of the rest is at most $C\norm v_N^2$ by Lemma~\ref{lem:nonlin}.
\end{itemize}
From the above,
\[
\frac d{ds}\cE\le-2\bigl(a_0N-a_1-C\norm v_N\bigr)\cE+C\bigl(\norm v_{N-1}+\norm v_N^2\bigr)\norm v_N.
\]
Since $N\ge10$, we have $a_0N-a_1\ge4.6$, and we take $C\delta_0\le1$. Since $\norm v_N\le C(\cE^{1/2}+\norm v_{N-1})$, the right-hand side is at most $-4\cE+C(\norm v_{N-1}+\norm v_N^2)^2$. Integrating, we obtain \eqref{eq:top}.

(ii) The difference $w:=v-v'$ satisfies the linear equations obtained by taking the coefficients of \eqref{eq:pert} at their values at $v$, with the addition of the terms in which the differences of the coefficients at $v$ and at $v'$ are multiplied by derivatives of $v'$, and of the differences of $\sqrt3\,\Gb F_1$ and of $F_2\hat\bx$. We compute the rate of change of $\frac12\int_{B'}(\mathfrak q|\nabla^{N-1}w_\varpi|^2+|\nabla^{N-1}w_{\bu}|^2)$ (where $w=(w_\varpi,w_{\bu})$) in the same way as in (i). By Lemma~\ref{lem:nonlin}, the terms with the differences of the coefficients and the differences of the parts of $\sqrt3\,\Gb F_1$ and $F_2\hat\bx$ of order two or higher are at most $C\delta_0\norm w_{N-1}$ in $H^{N-1}(B')$. Since $N\ge10$ gives $a_0(N-1)-a_1\ge3.61$, if $\delta_0$ is small, then the rate of change is at most $-4\times$(this energy)$+C\norm w_{N-2}^2$, and \eqref{eq:topdiff} follows.
\end{proof}

\section{The equations and the collapsing solution used as the reference}\label{sec:ref}

From this section on we treat solutions without any symmetry assumption. In this section we fix the coordinates, the coordinate condition and the unknowns for that purpose, and prepare the solutions starting from initial data on a ball $B_*$. First, we combine the density and the velocity of the fluid into a single one-form. Next, using coordinates whose unit of length shrinks as time proceeds, we express the self-similar solution in a form which does not depend on time. If we impose the wave gauge condition relative to the self-similar solution, then the equations become a quasilinear symmetric hyperbolic system.

The speed of light and the gravitational constant are set equal to 1. The indices $\mu,\nu,\dots$ run from 0 to 3. Here $\Ric(g)$ is the Ricci curvature and $d\Omega^2$ is the metric of the unit sphere.

\subsection{The equations}
We consider the Einstein equations \eqref{eq:EE} for gravity and a radiation fluid. We combine the density $\rho$ and the four-velocity $\mathsf u$ into a single one-form
\begin{equation}\label{eq:wdef}
\bw_\mu:=f\,\mathsf u_\mu,\qquad f:=(4\pi\rho)^{1/4}.
\end{equation}
Since $f^2=-g^{\mu\nu}\bw_\mu\bw_\nu$, the quantities $\rho$ and $\mathsf u$ are determined by $\bw$ and $g$. The first equation of \eqref{eq:EE} is the same as
\begin{equation}\label{II:eq:ricw}
\Ric(g)_{\mu\nu}=\cS_{\mu\nu}(g,\bw):=\frac83f^2\,\bw_\mu\bw_\nu+\frac23f^4\,g_{\mu\nu},\qquad f^2=-g^{\alpha\beta}\bw_\alpha\bw_\beta.
\end{equation}
We call the pair $(g,\bw)$ a \emph{gravity--fluid pair}.

\begin{lemma}\label{lem:fluid}
The equations $\nabla^\mu T_{\mu\nu}=0$ are equivalent to the following set of two equations.
\begin{equation}\label{II:eq:potential}
\bw^\mu(\nabla_\mu\bw_\nu-\nabla_\nu\bw_\mu)=0,\qquad\nabla^\mu(f^2\bw_\mu)=0 .
\end{equation}
Moreover, if we set
\begin{equation}\label{eq:fA}
\fA^{\mu\alpha\beta}:=\mathsf u^\mu(g^{\alpha\beta}+2\mathsf u^\alpha\mathsf u^\beta)-\mathsf u^\alpha g^{\mu\beta}-\mathsf u^\beta g^{\mu\alpha}
\end{equation}
then \eqref{II:eq:potential} is equivalent to $\fA^{\mu\alpha\beta}\nabla_\mu\bw_\beta=0$. In terms of the components in an orthonormal frame whose timelike direction is $\mathsf u$,
\begin{equation}\label{eq:fApos}
\fA^{\mu\alpha\beta}\zeta_\mu\psi_\alpha\psi_\beta=\zeta_0(3\psi_0^2+|\vec\psi|^2)-2\psi_0\,\vec\zeta\cdot\vec\psi,\qquad\zeta_0:=\zeta(\mathsf u),\ \psi_0:=\psi(\mathsf u)
\end{equation}
and this is positive definite in $\psi$ if $\zeta_0>|\vec\zeta|/\sqrt3$.
\end{lemma}
\begin{proof}
From $4\pi T_{\mu\nu}=\frac43f^2\bw_\mu\bw_\nu+\frac13f^4g_{\mu\nu}$ and $f\nabla_\nu f=-\bw^\mu\nabla_\nu\bw_\mu$ we obtain
\[
4\pi\nabla^\mu T_{\mu\nu}=\tfrac43\bigl\{\nabla^\mu(f^2\bw_\mu)\,\bw_\nu+f^2\bw^\mu(\nabla_\mu\bw_\nu-\nabla_\nu\bw_\mu)\bigr\}.
\]
The second term is orthogonal to $\bw$ and the first term is parallel to $\bw$, so the vanishing of the left-hand side is equivalent to the vanishing of both terms. Expanding by means of $\nabla_\mu f=-\mathsf u^\beta\nabla_\mu\bw_\beta$, we obtain
\[
\fA^{\mu\alpha\beta}\nabla_\mu\bw_\beta=f^{-1}\bw_\mu(\nabla^\mu\bw^\alpha-\nabla^\alpha\bw^\mu)-f^{-2}\mathsf u^\alpha\nabla^\mu(f^2\bw_\mu)
\]
and the second equivalence follows for the same reason. Finally, \eqref{eq:fApos} follows from the definition.
\end{proof}

\subsection{The self-similar collapsing solution}\label{subsec:selfsim}
We describe spherically symmetric solutions in the comoving coordinates $(t,R)$ by the metric \eqref{I:eq:metric} and the equations \eqref{I:eq:red} of Section~\ref{sec:eq}. Since $g(\mathsf u,\cdot)=-f^{-1}dt$ by \eqref{I:eq:metric}, we then have
\begin{equation}\label{eq:wdt}
\bw=-dt.
\end{equation}
The coordinate $t$ has only the freedom of adding a constant. Radial null geodesics satisfy $dR/dt=f^{-1}(V\pm\Gamma)$. Let $\Gamma>0$. If $\Gamma+V<0$, then the area of the sphere $(t,R)$ decreases along both future-directed null directions, so the sphere is a closed trapped surface.

We consider the self-similar solution \eqref{I:eq:exact}. Here $H$ and $V$ are the functions of Proposition~\ref{I:prop:profile}, and $P$, $\bar M$, $\Gb$ are the functions of \eqref{I:eq:pfun}. The functions $H$ and $V(y)/y$ are smooth functions of $y^2$. By Proposition~\ref{I:prop:profile}(iii), $\Gb^2-V^2=1-2\bar M/y>0$, that is, $\Gb>|V|$. We denote the length in which the speed of light is 1, the flow velocity measured in this length, and related quantities by
\begin{equation}\label{eq:pfun}
x(y):=\int_0^y\frac H\Gb\,dz,\qquad a:=\frac P\Gb,\qquad a_x:=\frac\Gb H\,\frac{da}{dy},\qquad b_x:=a\,\frac{\Gb}{H}\,\frac{(yH)'}{yH}
\end{equation}
($x$ and $\fm$ of Section~\ref{I:sec:linear} are the ones for which the sound speed is 1, and are $\sqrt3$ times $x$ and $a$ here).

\begin{proposition}[the flow velocity in the self-similar solution]\label{prop:profile}
\begin{enumerate}[label=(\roman*),nosep]
\item For $0<y\le0.2455$ we have $a>0$. In this range, $a=1/\sqrt3$ only at $\Ys=0.0702879026\ldots$, and $a=1$ only at $\Yc=0.2021346820\ldots$ (with error at most $1.5\times10^{-9}$). We have $a<1$ for $y<\Yc$, and $a>1$ for $\Yc<y\le0.2455$. Moreover, $a'(\Ys)>0$ and $a'(\Yc)>0$.
\item For $0\le y\le0.215$ we have $a_x\ge\mu_0$ and $b_x\ge\mu_0$, where $\mu_0:=0.398$ (at $y=0$, $a_x=b_x=1$).
\end{enumerate}
\end{proposition}
The proof is carried out by computing $H$ and $V$ again with error bounds (\chkA). For the part of (i) with $0.215\le y\le0.2455$ we also use \chkE.

The point $y=\Ys$ is the sonic point, where the flow velocity becomes equal to the sound speed. The hypersurface $y=\Yc$ is the past light cone of the point ($t=0$, $R=0$) where the density becomes infinite. Indeed, if we take $y=R/t^2$ as a coordinate, then by \eqref{eq:conf} below the speed of ingoing light is equal to $(a-1)\Gb/H$, which vanishes at $y=\Yc$.

\subsection{Coordinates shrinking under the similarity transformation}\label{subsec:sscoord}
In the part $t<0$ we use the coordinates
\begin{equation}\label{eq:sy}
s:=-\log(-t)\in\R,\qquad\by:=\frac R{t^2}\,\omega\in\R^3\quad(\omega\in\Sph^2),\qquad y=|\by|.
\end{equation}
The time $t=-1$ corresponds to $s=0$, and $t\to0$ corresponds to $s\to\infty$. We denote the gravity--fluid pair determined by the self-similar solution by $(\hg,\hw)$, and we also call it the \emph{self-similar solution}. We write its $f$ as $\hf:=e^sH$. We set
\[
\bfa(\by):=\frac PH\,\frac\by{|\by|},\qquad\gamma:=H^2\Bigl(\frac{dy^2}{\Gb^2}+y^2d\Omega^2\Bigr),\qquad n:=\pa_s+\bfa^k\pa_{y^k}.
\]
Then $\bfa$ is a smooth vector field on $\R^3$ and $\gamma$ is a smooth Riemannian metric on $\R^3$, and by \eqref{I:eq:metric}
\begin{equation}\label{eq:conf}
\begin{gathered}
\hg=\Omega_0^2\,\tg,\qquad\Omega_0:=\frac{e^{-2s}}H,\qquad\tg=-ds^2+\gamma_{kl}(dy^k-\bfa^kds)(dy^l-\bfa^lds),\\
\hw=-e^{-s}ds.
\end{gathered}
\end{equation}
Here $n$ is the unit normal, with respect to $\tg$, of the hypersurfaces $s=$ const, and the fluid four-velocity of the self-similar solution is $\Omega_0^{-1}n$. With $x$ of \eqref{eq:pfun}, we have $\gamma=dx^2+(yH)^2d\Omega^2$ and $\bfa=a\,\pa_x$. Therefore the covariant derivative $\nabla\bfa$ with respect to $\gamma$ is symmetric, and its eigenvalues are $a_x$ (radial direction) and $b_x$ (directions tangent to the spheres, double). By Proposition~\ref{prop:profile}(ii),
\begin{equation}\label{eq:mu0}
(\nabla\bfa)(X,X)\ge\mu_0|X|_\gamma^2\qquad(|\by|\le0.215).
\end{equation}
This means that, seen in the self-similar coordinates, the flow expands in every direction at no less than a fixed positive rate. This inequality gives the damping term in the estimate of the energies of derivatives of high order (Proposition~\ref{prop:semigroup}(ii)).

The speed of light for fixed $s$ is 1 with respect to $\gamma$. That is, $s$ increases along future-directed causal curves, and the curves satisfy
\begin{equation}\label{eq:causal}
\Bigl|\frac{d\by}{ds}-\bfa\Bigr|_\gamma\le1.
\end{equation}
Since $|\bfa|_\gamma=a$, outside the past light cone $y=\Yc$ every causal curve moves away from the center.

\begin{lemma}\label{lem:outflow}
Let $\Yc<y_1<y_2\le0.2455$.
\begin{enumerate}[label=(\roman*),nosep]
\item A causal curve which is future-directed with respect to $\hg$ cannot enter $\{|\by|<y_1\}$ from $\{|\by|\ge y_1\}$.
\item There is a number $s_1$ such that no future-directed causal curve with respect to $\hg$ starting from $|\by|\ge y_1$ stays in $\{|\by|\le y_2\}$ while $s$ increases by $s_1$.
\item (i) and (ii) also hold if $\hg$ is replaced by a Lorentzian metric $g$ such that the components of $e^{4s}(g-\hg)$ in the coordinates $(s,\by)$ are uniformly small, with the smallness depending on $y_1$ and $y_2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $s$ increases along future-directed causal curves, it can be used as the parameter of the curve. With $x$ of \eqref{eq:pfun}, it follows from $\bfa=a\,\pa_x$ and \eqref{eq:causal} that, on the part of the curve where $|\by|>0$,
\begin{equation}\label{eq:xspeed}
a-1\le\frac{d}{ds}x(|\by|)\le a+1.
\end{equation}
By Proposition~\ref{prop:profile}(i), the minimum $c$ of $a-1$ on $[y_1,0.2455]$ is positive, and $a-1>0$ also slightly inside $y_1$. If the curve entered $\{|\by|<y_1\}$ from $\{|\by|\ge y_1\}$, then $x(|\by|)$ would decrease immediately after a point where $|\by|=y_1$, which contradicts \eqref{eq:xspeed}. Hence (i) follows. While $y_1\le|\by|\le y_2$, $x(|\by|)$ increases at a speed of at least $c$, so (ii) holds with $s_1>\{x(y_2)-x(y_1)\}/c$. For $y_1\le|\by|\le0.2455$, and also slightly inside $y_1$, a causal curve with respect to $g$ satisfies \eqref{eq:causal} with the right-hand side replaced by $1+C\delta$, where $\delta$ is the size of the components of $e^{4s}(g-\hg)$. If $C\delta<\frac12c$, then the same argument applies.
\end{proof}

For a number $S$, set $\theta_S(s,\by):=(s+S,\by)$. Then
\begin{equation}\label{eq:homothety}
\theta_S^*\hg=e^{-4S}\hg,\qquad\theta_S^*\hw=e^{-S}\hw.
\end{equation}
In general, if $(g,\bw)$ is a solution of \eqref{eq:EE}, then $(c^4g,c\,\bw)$ is also a solution for $c>0$ ($f$ is multiplied by $c^{-1}$, and the density by $c^{-4}$). This is called \emph{rescaling} the solution.

Set $\bar B:=\{|\by|\le Y\}$, $Y:=0.215$. Then $\Yc<Y$, and $a>1$ at $|\by|=Y$.

\subsection{Spherically symmetric perturbations of the self-similar solution}\label{subsec:sph}
We write a spherically symmetric solution close to the self-similar solution, in the coordinates $(t,R)$, as
\begin{equation}\label{eq:sphpert}
f=e^{s}\,H(y)\,e^{\varpi(s,y)},\qquad V=V(y)+\upsilon(s,y).
\end{equation}
The equations for $(\varpi,\upsilon)$ do not contain $s$ explicitly. The linearized equations are \eqref{eq:liny} with $\omega$ and $u$ written as $\varpi$ and $\upsilon$. We say that $(\varpi,\upsilon)$ is smooth if the function $\varpi$ and the vector field $\upsilon\,\by/|\by|$ are smooth. By Proposition~\ref{prop:spectrum}, among their solutions which are smooth on $0\le y\le0.087$, the ones proportional to $e^{\lambda s}$ ($\Rea\lambda\ge0$) are only the constant multiples of the following two.
\begin{enumerate}[label=(\alph*),nosep]
\item $\lambda=1$: the one which shifts the origin of the time $t$, namely $(\varpi,\upsilon)=e^s(1+2y\varphi,\,2yV')$, $\varphi:=H'/H$.
\item $\lambda=\lambda_1$, $5.6210<\lambda_1<5.6213$: $(\varpi,\upsilon)=e^{\lambda_1s}(\omega_1(y),u_1(y))$. Here $\omega_1$ and $u_1$ are real analytic on $[0,\infty)$ and satisfy the linearized equations for all $y\ge0$, and $\omega_1(0)\ne0$.
\end{enumerate}
Both have algebraic multiplicity 1. The constant multiple in (b) is chosen so that $\omega_1(0)=\sigma_1$, where $\sigma_1$ is the double precision number closest to $0.1$. This choice only fixes the unit for the size of the perturbation, and it is made to agree with the computation of \chkF.

We write the perturbation of the gravity--fluid pair corresponding to (b) as
\begin{equation}\label{eq:gm}
\gm=(\delta g,\delta\bw),\qquad\delta\bw=0.
\end{equation}
Here $\delta g$ is the derivative of $g$ of \eqref{I:eq:metric} in the direction $(\varpi,\upsilon)=e^{\lambda_1s}(\omega_1,u_1)$. The pair $\gm$ is a spherically symmetric smooth solution of the equations \eqref{eq:EE} linearized around the self-similar solution, and it does not change the area radius. The components of $e^{4s}\delta g$ in the coordinates $(s,\by)$ are proportional to $e^{\lambda_1s}$. The mode (a) is merely a change of coordinates. Up to constant multiples, the only growing spherically symmetric mode which actually changes gravity or the fluid is $\gm$.

\begin{lemma}\label{lem:sphmodes}
Let $\Rea\lambda\ge0$. If a solution $(\varpi,\upsilon)$ of the linearized equations which is smooth on $\R\times\bar B$ has the form $e^{\lambda s}\sum_{m\le m_0}s^m(\varpi_m(y),\upsilon_m(y))$, then it is a linear combination of (a) and (b).
\end{lemma}
\begin{proof}
On $0\le y\le0.087$, the solution is a linear combination of (a) and (b) by Proposition~\ref{prop:spectrum} (since the algebraic multiplicities are 1, there are no terms containing powers of $s$). Since (a) and (b) are solutions on all of $\R\times\bar B$, after subtracting this linear combination it suffices to prove the claim for a solution which vanishes on $0\le y\le0.087$.

We compare the coefficients of $e^{\lambda s}s^m$ in the linearized equations. If the coefficient of the perturbation of the mass $M$ is also added to the unknowns, then $(\varpi_m,\upsilon_m)$ satisfies a system of first-order linear ordinary differential equations in $y$ whose inhomogeneous terms are given by $(\varpi_{m+1},\upsilon_{m+1})$. For $y>0$, its only singular point is the point $\Ys<0.087$ where the flow velocity is equal to the sound speed, and at $y=0.087$ all the unknowns vanish. Therefore, starting from $m=m_0$ and proceeding from larger to smaller $m$, we see by uniqueness that they also vanish on $0.087\le y\le Y$.
\end{proof}

\subsection{The wave gauge relative to the self-similar solution}\label{subsec:gauge}
Let $\hn$ be the covariant derivative of $\hg$, let $\hG^\lambda_{\mu\nu}$ be its coefficients, and let $\hR^\lambda{}_{\mu\kappa\nu}$ be its curvature ($\hat\Ric_{\mu\nu}=\hR^\lambda{}_{\mu\lambda\nu}$). For a Lorentzian metric $g$, we consider the vector field
\begin{equation}\label{eq:Gdef}
\cG^\lambda:=g^{\mu\nu}\bigl(\Gamma^\lambda_{\mu\nu}-\hG^\lambda_{\mu\nu}\bigr).
\end{equation}
We call $\cG=0$ the \emph{wave gauge condition relative to the self-similar solution}. Under this condition, by the following identity, the principal part of the Ricci curvature becomes the wave operator acting on each component of the metric. Since we later also take as the reference a solution other than the self-similar one, we let the reference metric be arbitrary.

\begin{lemma}\label{lem:ricid}
Let $\hg$ be an arbitrary smooth Lorentzian metric, and construct $\hn$, $\hG$, $\hR$ and $\cG$ from $\hg$ as above. Then
\begin{equation}\label{eq:ricid}
g^{\alpha\beta}\hn_\alpha\hn_\beta g_{\mu\nu}+2\bigl(\Ric(g)_{\mu\nu}-\nabla_{(\mu}\cG_{\nu)}\bigr)=\cF_{\mu\nu}(\hn g,\hn g)+g^{\alpha\beta}\bigl(g_{\mu\lambda}\hR^\lambda{}_{\alpha\nu\beta}+g_{\nu\lambda}\hR^\lambda{}_{\alpha\mu\beta}\bigr).
\end{equation}
Here, setting $C^\lambda{}_{\mu\nu}:=\Gamma^\lambda_{\mu\nu}-\hG^\lambda_{\mu\nu}=\frac12g^{\lambda\kappa}(\hn_\mu g_{\kappa\nu}+\hn_\nu g_{\kappa\mu}-\hn_\kappa g_{\mu\nu})$, we have
\[
\cF_{\mu\nu}=-2C^\lambda{}_{\nu\kappa}C^\kappa{}_{\lambda\mu}-(\hn_\mu g^{\alpha\beta})\hn_\alpha g_{\beta\nu}-(\hn_\nu g^{\alpha\beta})\hn_\alpha g_{\beta\mu}
\]
and this is a quadratic form in $\hn g$ whose coefficients involve $g$ and its inverse.
\end{lemma}
\begin{proof}
Since the difference of the two connections is $C$, we have
\[
\Ric(g)_{\mu\nu}=\hat\Ric_{\mu\nu}+\hn_\lambda C^\lambda{}_{\mu\nu}-\hn_\nu C^\lambda{}_{\lambda\mu}+C^\lambda{}_{\lambda\kappa}C^\kappa{}_{\mu\nu}-C^\lambda{}_{\nu\kappa}C^\kappa{}_{\lambda\mu}.
\]
Setting $D_\beta:=g^{\lambda\alpha}\hn_\lambda g_{\alpha\beta}$ and $T_\beta:=g^{\alpha\kappa}\hn_\beta g_{\alpha\kappa}$, we have $C^\lambda{}_{\lambda\mu}=\frac12T_\mu$, $\cG_\beta=D_\beta-\frac12T_\beta$ and $\nabla_\mu\cG_\nu=\hn_\mu\cG_\nu-C^\lambda{}_{\mu\nu}\cG_\lambda$. We substitute these into $2(\Ric(g)_{\mu\nu}-\nabla_{(\mu}\cG_{\nu)})$.

\emph{Terms with second derivatives.} Interchanging the order of covariant derivatives, we obtain
\[
-g^{\alpha\beta}\hn_\alpha\hn_\beta g_{\mu\nu}+g^{\alpha\beta}[\hn_\alpha,\hn_\mu]g_{\beta\nu}+g^{\alpha\beta}[\hn_\alpha,\hn_\nu]g_{\beta\mu}+\tfrac12g^{\alpha\beta}[\hn_\mu,\hn_\nu]g_{\alpha\beta}.
\]
The last term is the trace of $\hR$ in its first two indices, so it is 0. The sum of the second and third terms is the sum of $-2\hat\Ric_{\mu\nu}$ and the terms of the right-hand side of \eqref{eq:ricid} which contain the curvature. The term $-2\hat\Ric_{\mu\nu}$ cancels the term $2\hat\Ric_{\mu\nu}$ contained in $2\Ric(g)_{\mu\nu}$.

\emph{Terms quadratic in the first derivatives.} Since $\hn_\lambda g^{\lambda\kappa}=-g^{\kappa\beta}D_\beta$, the terms containing $D$ and $T$ are
\[
-2D_\beta C^\beta{}_{\mu\nu}+T_\beta C^\beta{}_{\mu\nu}+2\bigl(D_\beta-\tfrac12T_\beta\bigr)C^\beta{}_{\mu\nu}=0.
\]
The term $(\hn_\mu g^{\alpha\beta})\hn_\nu g_{\alpha\beta}$ is symmetric in $\mu,\nu$, and the sum of its coefficients is $-1+\frac12+\frac12=0$. The sum of the remaining terms is $\cF_{\mu\nu}$.
\end{proof}

In what follows, $\hg$ is again the metric of the self-similar solution. We take as unknowns
\begin{equation}\label{eq:unknown}
h:=g-\hg,\qquad\psi:=\hf^{-1}(\bw-\hw)
\end{equation}
and we call the equations obtained by setting $\cG$ equal to zero,
\begin{equation}\label{eq:reduced}
\begin{gathered}
g^{\alpha\beta}\hn_\alpha\hn_\beta h_{\mu\nu}=\cF_{\mu\nu}(\hn h,\hn h)+g^{\alpha\beta}\bigl(g_{\mu\lambda}\hR^\lambda{}_{\alpha\nu\beta}+g_{\nu\lambda}\hR^\lambda{}_{\alpha\mu\beta}\bigr)-2\cS_{\mu\nu}(g,\bw),\\
\fA^{\mu\alpha\beta}\nabla_\mu\bw_\beta=0
\end{gathered}
\end{equation}
the \emph{reduced equations}. The pair $(h,\psi)=0$ is a solution of them.

They form a quasilinear symmetric hyperbolic system for $(h,\hn h,\psi)$. Indeed, the first equation is a wave equation with principal part $g^{\alpha\beta}\hn_\alpha\hn_\beta$, so adding $\hn h$ to the unknowns yields a first-order symmetric hyperbolic system. The second equation expresses $\fA^{\mu\alpha\beta}\hn_\mu\psi_\beta$ by an expression in $(h,\hn h,\psi)$ which contains no derivatives of them. Since $\fA$ is symmetric in $\alpha,\beta$ and its component in the time direction is positive definite by \eqref{eq:fApos}, this is also symmetric hyperbolic.

\begin{lemma}\label{lem:gauge}
If $(g,\bw)$ is a smooth solution of \eqref{eq:reduced}, then $\cG$ satisfies the homogeneous linear wave equation
\begin{equation}\label{eq:Gwave}
\nabla^\mu\nabla_\mu\cG_\nu+\Ric(g)_{\nu\mu}\cG^\mu=0.
\end{equation}
If $\cG=0$ and the constraint equations $(G_{\mu\nu}-8\pi T_{\mu\nu})N^\nu=0$ ($N$ is the unit normal) hold on a spacelike hypersurface, then $\cG=0$ in its domain of dependence, and $(g,\bw)$ is a solution of \eqref{eq:EE}.

If, instead of $(\hg,\hw)$, we take as the reference an arbitrary pair consisting of a smooth Lorentzian metric and a timelike one-form, then \eqref{eq:reduced} can be defined in the same form, and this lemma holds without change.
\end{lemma}
\begin{proof}
From \eqref{eq:ricid} and \eqref{eq:reduced} we have $\Ric(g)_{\mu\nu}=\cS_{\mu\nu}+\nabla_{(\mu}\cG_{\nu)}$. Since $g^{\mu\nu}\cS_{\mu\nu}=0$, it follows that $G_{\mu\nu}=8\pi T_{\mu\nu}+\nabla_{(\mu}\cG_{\nu)}-\frac12g_{\mu\nu}\nabla^\lambda\cG_\lambda$. Taking the divergence and using the contracted Bianchi identity and $\nabla^\mu T_{\mu\nu}=0$, which follows from Lemma~\ref{lem:fluid}, we obtain \eqref{eq:Gwave}.

If $\cG=0$ on the hypersurface, then the constraint equations become $(\nabla_\mu\cG_\nu+\nabla_\nu\cG_\mu-g_{\mu\nu}\nabla^\lambda\cG_\lambda)N^\nu=0$. Since the tangential derivatives vanish, this means $\nabla_N\cG=0$. By the uniqueness of solutions of linear wave equations, $\cG=0$ in the domain of dependence, and $\Ric(g)=\cS$.

The argument so far has not used the assumption that the reference pair is a solution of \eqref{eq:EE}.
\end{proof}

\subsection{Initial data}\label{subsec:data}
We consider pairs $(\gd,K)$ of a Riemannian metric $\gd$ and a symmetric tensor $K$ on a three-dimensional manifold. Let $N$ be the future-directed unit normal and adopt the convention $K_{ij}=\nabla_iN_j$. Then the constraint equations are
\begin{equation}\label{eq:constraint}
\begin{gathered}
16\pi E=\mathrm{Scal}(\gd)+(\tr K)^2-|K|^2,\qquad8\pi\bj_l=\nabla^iK_{il}-\nabla_l\tr K,\\
E:=T(N,N),\qquad\bj_l:=T(N,\pa_l).
\end{gathered}
\end{equation}
If $v$ is the speed of the fluid relative to $N$, then
\begin{equation}\label{eq:EJ}
E=\rho\,\frac{3+v^2}{3(1-v^2)},\qquad|\bj|=\rho\,\frac{4v}{3(1-v^2)},\qquad\frac{|\bj|}E=\frac{4v}{3+v^2}.
\end{equation}
The last ratio is strictly increasing on $0\le v<1$ and takes all values in $[0,1)$. Therefore, for $(\gd,K)$ satisfying $E>|\bj|$, there is exactly one pair of a density $\rho>0$ and a velocity satisfying the constraint equations, and it is determined as a smooth function of $(E,\bj)$. Indeed, setting $\theta:=|\bj|^2/E^2\in[0,1)$, from \eqref{eq:EJ} we have
\[
v=\frac{3\sqrt\theta}{2+\sqrt{4-3\theta}},\qquad\rho=\frac{3E(1-v^2)}{3+v^2}
\]
and the velocity of the fluid relative to $N$ is the vector $-\{3/(2+\sqrt{4-3\theta})\}\,\bj/E$. Since $\theta$ is a smooth function of $(E,\bj)$, these are smooth also where $\bj=0$.

That is, \emph{initial data for a radiation fluid and gravity are precisely the pairs $(\gd,K)$ satisfying the inequality $E>|\bj|$}, and the 12 components of $\gd$ and $K$ can be chosen freely within the range of this inequality. This includes perturbations corresponding to gravitational waves as well as rotation.

\emph{The initial hypersurface and the ball $B_*$.} We take as the initial hypersurface $\Sigma$ the hypersurface of Section~\ref{subsec:exactpolar} in the self-similar solution. That is, it is the spherically symmetric spacelike hypersurface whose unit normal $N$ satisfies $N(R)=0$ and which passes through $t=-2$ at the center. In this section we write the curve representing $\Sigma$ as $t=\tS(R)$ (it is $\tS^{\mathrm{ss}}$ of Section~\ref{subsec:exactpolar}). By Lemma~\ref{lem:exactS} and Proposition~\ref{I:prop:profile}(v), we have $\tS<-1.9$, and along $\Sigma$ the quantity $y=R/\tS(R)^2$ is a strictly increasing function of $R$ whose supremum is larger than $0.54$. Let $R_2$ be the value of $R$ at which $y=0.24$ on $\Sigma$, and set
\[
B_*:=\{x\in\R^3:|x|\le R_2\}.
\]
We take as coordinates on $\Sigma$ the Cartesian coordinates $x$ with $|x|=R$. We denote by $\sd_*$ the restriction to $B_*$ of the $(\gd,K)$ induced on $\Sigma$ by the self-similar solution. We measure the size of a pair $(b,k)$ of symmetric tensors on $B_*$ by
\begin{equation}\label{eq:Cm}
\norm{(b,k)}_{C^m}:=\sup_{B_*}\Bigl(\sum_{|I|\le m}|\pa^Ib_{ij}|+\sum_{|I|\le m-1}|\pa^Ik_{ij}|\Bigr).
\end{equation}
For $\eps_0>0$, we denote the set of all smooth pairs $\sd=(\gd,K)$ on $B_*$ satisfying $\norm{\sd-\sd_*}_{C^m}<\eps_0$ by
\begin{equation}\label{eq:cO}
\cO=\cO(m,\eps_0).
\end{equation}
If $\eps_0$ is small, then $E>|\bj|$ for all elements of $\cO$. The set $\cO$ is an open subset of the space of all smooth pairs of symmetric tensors on $B_*$ (a separable Fr\'echet space). \emph{No symmetry whatsoever is assumed.}

\emph{Solutions starting from the initial data.} The solution with initial data $\sd\in\cO$ is constructed as follows. On $B_*$ we set $h_{ij}=\gd_{ij}-\hg_{ij}$ and $h_{0\mu}=0$ (the index 0 refers to the direction of the unit normal of $\Sigma$ in the self-similar solution), we choose the normal derivative of $h_{ij}$ so that the second fundamental form is $K$, and we choose the normal derivative of $h_{0\mu}$ so that $\cG=0$ ($\cG=0$ is a system of linear equations for these derivatives which is uniquely solvable). The unknown $\psi$ is determined from $\rho$ and the velocity given by \eqref{eq:EJ}.

\begin{lemma}\label{lem:early}
For an integer $j\ge4$ and a number $s_0>0$, if $m$ is taken large depending on $j$, then there are $\eps_0>0$ and $C$ such that for every $\sd\in\cO(m,\eps_0)$ there is a smooth solution of \eqref{eq:reduced} with the above initial values on the whole of the part of $\{s\le s_0,\ |\by|\le0.23\}$ lying to the future of $\Sigma$. It is a solution of \eqref{eq:EE}, and the derivatives of $(h,\psi)$ of order at most $j+2$ are at most $C\norm{\sd-\sd_*}_{C^m}$. Moreover, for a smooth pair $b$ of symmetric tensors on $B_*$, let $(\dot h_b,\dot\psi_b)$ be the solution, on the same region, of the equations \eqref{eq:reduced} linearized at $(h,\psi)=0$ whose initial values are the derivatives at $\sd_*$ in the direction $b$ of the above initial values. Its derivatives of order at most $j+2$ are at most $C\norm b_{C^m}$. If $\sd,\sd'\in\cO(m,\eps_0)$ and $\epsilon:=\max(\norm{\sd-\sd_*}_{C^m},\norm{\sd'-\sd_*}_{C^m})$, and if we subtract $(\dot h_{\sd-\sd'},\dot\psi_{\sd-\sd'})$ from the difference between the solutions $(h,\psi)$ for $\sd$ and for $\sd'$, then the derivatives of order at most $j+2$ of the result are at most $C\epsilon\norm{\sd-\sd'}_{C^m}$.
\end{lemma}
Since $\tS<-1.9$, the ball $B_*$ lies in the range $s<-\log1.9<-\frac12$. Therefore, in particular, this solution is defined on the whole of $[-\frac12,s_0]\times\{|\by|\le0.23\}$.
\begin{proof}
\emph{Domain of the solution.} By Lemma~\ref{lem:exactS}, $B_*$ is given, as a subset of $\Sigma$, by an equation $s=s_\Sigma(\by)$, $|\by|\le0.24$, where $s_\Sigma$ is a smooth function. Let $\cD$ be the set of all points with $|\by|\le0.24$ and $0\le s-s_\Sigma(\by)\le s_0-\min s_\Sigma$. It is compact and contains the part of $\{s\le s_0,\ |\by|\le0.24\}$ lying to the future of $\Sigma$. The hypersurfaces on which $s-s_\Sigma(\by)$ is constant are the images of $B_*$ under the maps $\theta_S$, so by \eqref{eq:homothety} they are all spacelike with respect to $\hg$. We solve the equations along this family of hypersurfaces. By Lemma~\ref{lem:outflow}(i), in the self-similar solution every past-directed causal curve starting from a point of $\cD$ stays in $|\by|\le0.24$, and if it is past-inextendible, it meets $\Sigma$ at a point of $B_*$. That is, $\cD$ is contained in the domain of dependence of $B_*$. By Lemma~\ref{lem:outflow}(iii), also for metrics close to the self-similar solution, a past-directed causal curve cannot leave $\cD$ through $\{|\by|=0.24\}$. Therefore the values on $\cD$ of a solution of \eqref{eq:reduced} are determined by the initial values on $B_*$ alone.

\emph{Existence and estimates.} The initial values are given only on $B_*$. We therefore first extend them smoothly to a slightly larger ball by a linear extension operator that increases the norm of each order by at most a constant factor (the extended part need not satisfy the constraint equations; by the previous paragraph, the solution on $\cD$ does not depend on the extension). There is the solution $(h,\psi)=0$ on $\cD$, so by the continuity of solutions of quasilinear symmetric hyperbolic systems with respect to the initial values \cite{Kato,Majda}, if $\eps_0$ is small, then there is a smooth solution on the whole of $\cD$, and its derivatives of order at most $j+2$ are at most $C\norm{\sd-\sd_*}_{C^m}$.

\emph{Dependence on the initial values.} The equations linearized at $(h,\psi)=0$ form a linear symmetric hyperbolic system with smooth coefficients, so $(\dot h_b,\dot\psi_b)$ exists on the whole of $\cD$, and its estimate follows from the energy inequality. To estimate the difference between two solutions, we arrange the components of $(h,\hn h,\psi)$ in a column $U$ and write \eqref{eq:reduced} as a symmetric hyperbolic system $A^\mu(U)\pa_\mu U=F(U)$ (here $A^\mu(U)$ and $F(U)$ also depend smoothly on the point, and $F(0)=0$). Let $U$ and $U'$ be the columns formed from the solutions for $\sd$ and for $\sd'$, and let $\dot U$ be the column formed in the same way from $(\dot h_{\sd-\sd'},\dot\psi_{\sd-\sd'})$. If we set $q:=U-U'$, then
\[
\begin{aligned}
A^\mu(U)\pa_\mu q&=F(U)-F(U')-\{A^\mu(U)-A^\mu(U')\}\pa_\mu U',\\
A^\mu(0)\pa_\mu(q-\dot U)-F'(0)(q-\dot U)&=F(U)-F(U')-F'(0)q\\
&\quad-\{A^\mu(U)-A^\mu(U')\}\pa_\mu U'-\{A^\mu(U)-A^\mu(0)\}\pa_\mu q.
\end{aligned}
\]
The right-hand side of the first equation is linear in $q$, and its coefficients contain first derivatives of $U'$. Each term on the right-hand side of the second equation is the product of $q$ or a first derivative of $q$ and a quantity that is $O(\epsilon)$ together with its derivatives. Since all characteristics leave $\cD$ at $|\by|=0.24$, the energy inequality can be used on $\cD$ along the above family of hypersurfaces. On the initial hypersurface, estimates of the same form hold, because the initial values are smooth functions of the point, of the derivatives of $\gd$ of order at most 2, and of the derivatives of $K$ of order at most 1. Hence $q$, with its derivatives up to an order one lower than for $U$, is bounded by $C\norm{\sd-\sd'}_{C^m}$, and $q-\dot U$, with its derivatives up to an order one lower still, is bounded by $C\epsilon\norm{\sd-\sd'}_{C^m}$. If $m$ is taken large depending on $j$, the loss of derivatives causes no problem.

\emph{It is a solution of \eqref{eq:EE}.} The initial values satisfy $\cG=0$ and the constraint equations, so this follows from Lemma~\ref{lem:gauge}. We took $0.23$ in the statement smaller than $0.24$ so that the part $\{|\by|\le0.23\}$ is determined by the data in the interior of $B_*$ alone.
\end{proof}

\section{The semigroup of the linearized equations}\label{sec:linear}

In this section we study the reduced equations linearized around the self-similar solution. We show that, also when the perturbation of the initial data has no symmetry, the components which grow or do not change in size form a finite-dimensional space, and the rest decays exponentially. In the shrinking coordinates the flow expands in every direction, so the energies of derivatives of high order decay, up to terms of lower order. The statement on the spectrum follows from this.

\subsection{The unknowns}\label{subsec:var}
For $(h,\psi)$ of \eqref{eq:unknown}, we take as unknowns the components, in the coordinates $(s,\by)$, of
\[
\tilde h:=e^{4s}h,\qquad\tilde\psi:=e^{2s}\psi.
\]
The coefficients of $e^{4s}\hg$ do not contain $s$, and \eqref{eq:homothety} holds. Hence, when \eqref{eq:reduced} is written as equations for $(\tilde h,\tilde\psi)$, the coefficients do not contain $s$ explicitly. We identify the hypersurfaces $s=$ const with $\{|\by|<Y\}=:B$, and regard $\tilde h$ as a set of tensor fields on $B$, namely the function $\tilde h(n,n)$, the one-form $\tilde h(n,\cdot)$, and the symmetric covariant 2-tensor $\tilde h(\cdot,\cdot)$. In the same way, we regard $\tilde\psi$ as a pair of the function $\tilde\psi_n:=\tilde\psi(n)$ and the one-form $\tilde\psi_{\parallel}$. For lengths and covariant derivatives $\nabla$ of tensor fields on $B$ we use $\gamma$. For a tensor field $\sT$ on $B$ depending on $s$, we set
\begin{equation}\label{eq:D}
\bD\sT:=\pa_s\sT+\nabla_{\bfa}\sT
\end{equation}
and we call
\[
\Phi:=(\tilde h,\ \bD\tilde h,\ \tilde\psi)
\]
the \emph{state}. Equations \eqref{eq:reduced} can be written as
\begin{equation}\label{eq:evol}
\pa_s\Phi=\cL\Phi+\cQ(\Phi).
\end{equation}
Here $\cL$ is a linear differential operator independent of $s$, and $\cQ$ consists of the terms of order two or higher in $\Phi$. The terms of $\cQ$ that contain second derivatives of $\tilde h$ or first derivatives of $\tilde\psi$ are linear in these derivatives, with coefficients of order at least one in $\Phi$.

For an integer $j\ge0$ we set $\bfH^j:=H^{j+1}(B)\times H^j(B)\times H^j(B)$, and we denote the norm of $\Phi$ by $\norm\Phi_j$. When we consider eigenvalues, we also consider complex-valued functions.

\subsection{Energy inequalities}
\emph{Principal part.} Since $\hg=\Omega_0^2\tg$, the principal part of the first equation of the linearized \eqref{eq:reduced} is $\Omega_0^{-2}(-\bD^2\tilde h+\Delta_\gamma\tilde h)$. The principal part of the fluid equation has the quadratic form of \eqref{eq:fApos} as its coefficients, so it is given by
\[
3\,\bD\tilde\psi_n=\dv\tilde\psi_{\parallel},\qquad\bD\tilde\psi_{\parallel}=\nabla\tilde\psi_n.
\]

\emph{Commutation with derivatives.} From \eqref{eq:D},
\begin{equation}\label{eq:Dcomm}
\bD(\nabla_i\sT)=\nabla_i(\bD\sT)-(\nabla_i\bfa^k)\nabla_k\sT+(\text{products of the curvature of }\gamma\text{, }\bfa\text{ and }\sT).
\end{equation}
That is, each time we differentiate, one term multiplied by $-\nabla\bfa$ is added. Since $\nabla\bfa$ is positive definite by \eqref{eq:mu0}, this term has the effect of decreasing the size of the derivatives.

\emph{Symmetric form.} If we set
\[
\Upsilon:=\bigl(\bD\tilde h,\ \nabla\tilde h,\ \sqrt3\,\tilde\psi_n,\ \tilde\psi_{\parallel}\bigr)
\]
then the equation $\pa_s\Phi=\cL\Phi$ takes the form
\begin{equation}\label{eq:symlin}
\bD\Upsilon=\sfS^k\nabla_k\Upsilon+\mathsf B_1\Upsilon+\mathsf B_0\tilde h
\end{equation}
(the equation for $\nabla\tilde h$ is \eqref{eq:Dcomm} with $\sT=\tilde h$). Here $\mathsf B_1$ and $\mathsf B_0$ are linear maps whose coefficients are tensor fields smooth on $\bar B$. The map $\sfS^k$ is the symmetric map which has $\gamma^{ik}$ between the components of $\bD\tilde h$ and those of $\nabla\tilde h$, and $\gamma^{ik}/\sqrt3$ between $\sqrt3\tilde\psi_n$ and $\tilde\psi_{\parallel}$. Since $\sfS$ is made from $\gamma$ alone,
\begin{equation}\label{eq:parallel}
\nabla\sfS=0,\qquad|\ip{\sfS^k\zeta_k\Upsilon}\Upsilon|\le|\zeta|_\gamma|\Upsilon|^2.
\end{equation}
Let $d\mu$ be the volume element of $\gamma$, and set
\[
\cE_j(\Phi):=\frac12\int_B|\nabla^j\Upsilon|^2d\mu.
\]

As in Section~\ref{I:sec:linear}, we use Lemma~\ref{lem:essgrowth} to derive the statement on the spectrum from energy inequalities.

\begin{proposition}\label{prop:semigroup}
\begin{enumerate}[label=(\roman*),nosep]
\item The equation $\pa_s\Phi=\cL\Phi$ defines a $C_0$ semigroup $e^{s\cL}$ on each $\bfH^j$. If $\Phi_0\in C^\infty(\bar B)$, then $e^{s\cL}\Phi_0$ is the unique solution which is smooth on $[0,\infty)\times\bar B$.
\item There are a constant $\mathsf c_1$ independent of $j$, and constants $C_j$, such that for $j\ge1$ and solutions smooth on $\bar B$,
\begin{equation}\label{eq:linen}
\frac d{ds}\cE_j(\Phi)\le-2(\mu_0j-\mathsf c_1)\,\cE_j(\Phi)+C_j\norm\Phi_{j-1}\,\cE_j(\Phi)^{1/2},\qquad\mu_0=0.398 .
\end{equation}
\item Let $\mu_0j-\mathsf c_1\ge2$. On $\bfH^j$, the part of the spectrum of $\cL$ with $\Rea\lambda>-\frac12$ consists only of finitely many eigenvalues of finite algebraic multiplicity, and their generalized eigenvectors belong to $C^\infty(\bar B)$ and do not depend on $j$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) \emph{Extension to the whole space.} We modify $\gamma$, $\bfa$ and the coefficients of the equations for $\bD\tilde h$ and $\tilde\psi$ in \eqref{eq:symlin} outside $B$ so that they are smooth on all of $\R^3$, their derivatives of all orders are bounded, and $\gamma$ remains uniformly positive definite. For $\nabla\tilde h$ we use \eqref{eq:Dcomm} with the modified $\gamma$ and $\bfa$, and the matrices $\sfS^k$ are again made from the modified $\gamma$. The resulting linear symmetric hyperbolic equations define a $C_0$ semigroup on $H^{j+1}(\R^3)\times H^j(\R^3)\times H^j(\R^3)$.

\emph{The solution in $B$ is determined by the data in $B$ alone.} For a smooth solution, integration by parts gives
\[
\frac d{ds}\int_B(|\Upsilon|^2+|\tilde h|^2)d\mu\le C\int_B(|\Upsilon|^2+|\tilde h|^2)d\mu-\oint_{\pa B}\bigl\{a(Y)|\Upsilon|^2-\ip{\sfS^k\nu_k\Upsilon}\Upsilon+a(Y)|\tilde h|^2\bigr\}
\]
($\nu$ is the outward unit normal). By \eqref{eq:parallel} and $a(Y)>1$, the boundary term is at most 0. Since smooth states are dense, the space of states that vanish on $B$ is preserved by the semigroup on the whole space, and a $C_0$ semigroup is defined on the quotient space, which is $\bfH^j$. A solution with smooth initial values belongs to $\bfH^j$ for all $j$, and by the equation it is also smooth in $s$, so it is smooth on $[0,\infty)\times\bar B$. The uniqueness of smooth solutions follows by applying the above inequality to the difference of two solutions. The set of all states in $C^\infty(\bar B)$ is dense, is preserved by the semigroup and is contained in the domain of the generator, so it is a core of $\cL$ \cite[Chapter~II, Proposition~1.7]{EngelNagel}.

(ii) We apply $\nabla^j$ to \eqref{eq:symlin}. When we use \eqref{eq:Dcomm} $j$ times and interchange the order of covariant derivatives, the only extra terms are those containing the curvature of $\gamma$ and those containing derivatives of $\bfa$ of order at least 2, and both contain only derivatives of $\Upsilon$ of order at most $j-1$. Since $\sfS$ is parallel,
\[
\pa_s\nabla^j\Upsilon=\sfS^k\nabla_k\nabla^j\Upsilon-\nabla_{\bfa}\nabla^j\Upsilon-\sum_{i=1}^j(\nabla\bfa)_{(i)}\nabla^j\Upsilon+\mathsf B_1\nabla^j\Upsilon+\mathsf r_j
\]
where $(\nabla\bfa)_{(i)}$ means that $\nabla\bfa$ is applied to the $i$-th derivative index, and $|\mathsf r_j|$ is at most a constant multiple of the sizes of the derivatives of $\Upsilon$ of order at most $j-1$ and of the derivatives of $\tilde h$ of order at most $j$. The contributions of the terms to the rate of change of $\cE_j$ are as follows.
\begin{itemize}[nosep]
\item The third term: since $\nabla\bfa$ is symmetric and satisfies \eqref{eq:mu0}, the contribution is at most $-2\mu_0j\,\cE_j$.
\item The first and second terms: integrating by parts, we obtain from them the sum of $\frac12\int_B(\dv\bfa)|\nabla^j\Upsilon|^2d\mu$ and the boundary term $-\frac12\oint_{\pa B}\{a(Y)|\nabla^j\Upsilon|^2-\ip{\sfS^k\nu_k\nabla^j\Upsilon}{\nabla^j\Upsilon}\}\le0$.
\item The remaining terms: the contribution is at most $2\sup_B|\mathsf B_1|\,\cE_j+C_j\norm\Phi_{j-1}\cE_j^{1/2}$.
\end{itemize}
Hence \eqref{eq:linen} holds with $\mathsf c_1:=\sup_B(\frac12|\dv\bfa|+|\mathsf B_1|)$. The constant $\mathsf c_1$ does not depend on $j$.

(iii) Set $\ip\Phi\Phi_*:=2\cE_j(\Phi)+\norm\Phi_0^2$. This is equivalent to the square of the norm of $\bfH^j$. Since $\cL$ is a bounded operator from $\bfH^1$ to $\bfH^0$, for $\Phi$ smooth on $\bar B$ we obtain from $\mu_0j-\mathsf c_1\ge2$ and \eqref{eq:linen}
\[
\Rea\ip{\cL\Phi}\Phi_*\le-4\cE_j(\Phi)+C\norm\Phi_{j-1}\cE_j(\Phi)^{1/2}+C\norm\Phi_1\norm\Phi_0\le-\ip\Phi\Phi_*+C\norm\Phi_0^2.
\]
In the second inequality we used the interpolation inequality $\norm\Phi_{j-1}\le\epsilon\norm\Phi_j+C_\epsilon\norm\Phi_0$, valid for every $\epsilon>0$. The embedding $\bfH^j\to\bfH^0$ is compact, so it follows from Lemma~\ref{lem:essgrowth} with $c=1$ that the part with $\Rea\lambda>-\frac12$ consists only of finitely many eigenvalues of finite algebraic multiplicity.

Let $j'>j$. Where $\Rea\lambda$ is large, the resolvent on $\bfH^{j'}$ is the restriction of the one on $\bfH^j$. The set obtained by removing finitely many points from $\{\Rea\lambda>-\frac12\}$ is connected, so the same holds there. Hence the spectral projections, which are integrals of the resolvent over contours enclosing the eigenvalues, are also such that the one on $\bfH^{j'}$ is the restriction of the one on $\bfH^j$. Since $\bfH^{j'}$ is dense in $\bfH^j$ and the range of the projection is finite-dimensional, the range is contained in $\bfH^{j'}$. Since $j'$ is arbitrary, the range is contained in $C^\infty(\bar B)$ and does not depend on $j$.
\end{proof}

\subsection{The gauge condition}\label{subsec:gaugelin}
We have $\cG_\mu=g^{\alpha\beta}(\hn_\alpha h_{\beta\mu}-\frac12\hn_\mu h_{\alpha\beta})$. The components of $\cG_\mu$ in the coordinates $(s,\by)$ can be written in terms of $\tilde h$ and its first derivatives in a form which does not contain $s$ explicitly. We denote its linearization in $\Phi$ by $\sG\Phi$, and set
\[
\cK\Phi:=\bigl(\sG\Phi,\ (\sG\cL+\nabla_{\bfa}\sG)\Phi\bigr)\in H^j(B)\times H^{j-1}(B).
\]
The second component is equal to $\bD(\sG\Phi)$ when $\Phi(s)=e^{s\cL}\Phi_0$. The equation \eqref{eq:Gwave} linearized around the self-similar solution defines a semigroup $e^{s\cL_\cG}$ for $(\cG,\bD\cG)$ on $H^j(B)\times H^{j-1}(B)$. The same statements as in Proposition~\ref{prop:semigroup} hold also for $\cL_\cG$. This is because the coefficients of this equation do not depend on $s$ after multiplication by $e^{-4s}$, its principal part is the same as that of the equation for $\tilde h$, and the proof of Proposition~\ref{prop:semigroup} uses only these facts. We take $j$ so large that Proposition~\ref{prop:semigroup}(iii) can be used for both $\cL$ and $\cL_\cG$. We choose and fix $\nu\in(0,\frac12)$ such that there is no eigenvalue of either $\cL$ or $\cL_\cG$ in $-\nu\le\Rea\lambda<0$. Let $\sfP$ and $\sfP_\cG$ be the respective spectral projections for the eigenvalues with $\Rea\lambda\ge0$. Then
\begin{equation}\label{eq:decay}
\norm{e^{s\cL}(1-\sfP)}_{\bfH^j\to\bfH^j}\le Ce^{-\nu s}\qquad(s\ge0).
\end{equation}

\begin{lemma}\label{lem:intertwine}
We have $\cK e^{s\cL}=e^{s\cL_\cG}\cK$ and $\cK\sfP=\sfP_\cG\cK$.
\end{lemma}
\begin{proof}
The first identity: since the self-similar solution is a solution of \eqref{eq:EE}, \eqref{eq:Gwave} holds for solutions of \eqref{eq:reduced} around it, and linearizing this, we see that for smooth solutions of $\pa_s\Phi=\cL\Phi$, $\sG\Phi$ satisfies the linearized \eqref{eq:Gwave}. A solution in $B$ is uniquely determined by the value of $(\cG,\bD\cG)$ at $s=0$. This proves the first identity for smooth $\Phi$. Since smooth states are dense and $\cK$ is bounded from $\bfH^j$ to $H^j(B)\times H^{j-1}(B)$, it holds on $\bfH^j$. The second identity: by the first one, $\cK(\lambda-\cL)^{-1}=(\lambda-\cL_\cG)^{-1}\cK$ when $\Rea\lambda$ is large. Both sides are holomorphic on the connected set obtained by removing finitely many points from $\{\Rea\lambda>-\nu-\delta\}$ ($\delta>0$ is a small number), so they are equal there. The spectral projections are integrals of the resolvents over contours enclosing the eigenvalues with $\Rea\lambda\ge0$.
\end{proof}

Let $\Euu$ be the finite-dimensional real space consisting of the real-valued functions in the range of $\sfP$, and set
\begin{equation}\label{eq:Ec}
\Ecc:=\{\Phi\in \Euu:\cK\Phi=0\}.
\end{equation}
The spaces $\Euu$ and $\Ecc$ are preserved by $\cL$. Since rotations and reflections of $\by$ do not change the self-similar solution, $\Euu$ and $\Ecc$ are also preserved by the action of the orthogonal group $O(3)$. We choose a subspace $\Eg$, preserved by the action of $O(3)$, such that $\Euu=\Ecc\oplus \Eg$, and denote the projections for this decomposition by $\pi_{\rm c}$ and $\pi_{\rm g}$. Since $\cK$ is injective on $\Eg$ and $\Eg$ is finite-dimensional, Lemma~\ref{lem:intertwine} gives
\begin{equation}\label{eq:Pg}
\norm{\pi_{\rm g}\sfP\Phi}\le C\norm{\cK\sfP\Phi}=C\norm{\sfP_\cG\cK\Phi}\le C\norm{\cK\Phi}_{H^j\times H^{j-1}}.
\end{equation}
For the state of a solution of \eqref{eq:EE} with $\cG=0$, $\cK\Phi$ consists only of terms of order two or higher in $\Phi$, so $\pi_{\rm g}\sfP\Phi$ is also only of second order in $\Phi$.

Let $\Phi\in \Ecc$. Since $\Ecc$ is finite-dimensional and preserved by $\cL$, $e^{s\cL}\Phi$ is defined for all $s\in\R$ and is smooth on $\R\times\bar B$. The linearization of $\cG$ is 0 for every $s$, so by the linearized version of Lemma~\ref{lem:gauge}, $e^{s\cL}\Phi$ represents a solution $(\delta g,\delta\bw)$ of the equations \eqref{eq:EE} linearized around the self-similar solution. In the next section we find all such solutions.

\subsection{States adapted to the wave gauge}\label{subsec:state}
In later sections we make states also from solutions with changed coordinates and from solutions which do not satisfy the wave gauge condition. For a gravity--fluid pair $(g,\bw)$ defined near $\{s=0\}\times\bar B$, for which the hypersurface $\{s=0\}$ is spacelike, we define its \emph{state adapted to the wave gauge} at $s=0$ as follows, and denote it by $\st(g,\bw)$. For the values of $h_{\mu\nu}$, $\pa_sh_{kl}$ and $\psi$ at $s=0$, we use those of $(g,\bw)$. For the value of $\pa_sh_{0\mu}$, we do not use that of $(g,\bw)$, but determine it so that $\cG=0$ at $s=0$. This determines it uniquely: when the index of $\cG$ is lowered, the terms containing $\pa_sh_{0\mu}$ are $\frac12g^{00}\pa_sh_{00}$ in $\cG_0$ and $g^{00}\pa_sh_{0i}$ in $\cG_i$, and $g^{00}<0$ on a spacelike hypersurface.

\emph{Relation with the original pair.} If $(g,\bw)$ is a solution of \eqref{eq:EE}, then the solution of \eqref{eq:reduced} whose value at $s=0$ is $\st(g,\bw)$ is a solution of \eqref{eq:EE} by Lemma~\ref{lem:gauge}, and the metric, second fundamental form and fluid on the hypersurface $\{s=0\}$ are the same as those of $(g,\bw)$. Therefore the two coincide near the hypersurface up to a change of coordinates. Since the components $g_{\mu\nu}$ of the metric are also equal on the hypersurface, this change of coordinates is equal to the identity map on the hypersurface, including first derivatives.

\emph{Linearization.} We denote by $\st'(\delta g,\delta\bw)$ the linearization of $\st$ at $(\hg,\hw)$. If $(\delta g,\delta\bw)$ is a solution of the linearized equations \eqref{eq:EE}, then the solution of the linearized reduced equations starting from $\st'(\delta g,\delta\bw)$ can be written as $(\delta g,\delta\bw)+\Lie_\zeta(\hg,\hw)$. Here $\zeta$ is a vector field which satisfies a certain (inhomogeneous) linear wave equation and vanishes at $s=0$ together with its first derivatives.

\emph{Size of the nonlinear part.} We denote by $\norm{(\delta g,\delta\bw)}_j$ the sum, at $s=0$, of the $H^{j+1}(B)$ norm of the components of $e^{4s}\delta g$, the $H^j(B)$ norm of the components of $\pa_s(e^{4s}\delta g)$, and the $H^j(B)$ norm of the components of $e^s\delta\bw$. The map $\st$ is nonlinear only in the determination of $\pa_sh_{0\mu}$. The quantity $\cG$ is a smooth function of $h$ and its first derivatives, and is linear in the first derivatives. If $j\ge2$, then $H^{j+1}(B)$ and $H^j(B)$ are closed under products. Hence, if the sizes $\norm\cdot_j$ of two pairs $(\delta g,\delta\bw)$ and $(\delta'g,\delta'\bw)$ are both at most $\delta$ and $\delta$ is small, then
\begin{equation}\label{eq:stquad}
\begin{aligned}
\norm{\st(\hg+\delta g,\hw+\delta\bw)-\st(\hg+\delta'g,\hw+\delta'\bw)-\st'(\delta g-\delta'g,\,&\delta\bw-\delta'\bw)}_j\\
&\le C\delta\,\norm{(\delta g-\delta'g,\,\delta\bw-\delta'\bw)}_j.
\end{aligned}
\end{equation}
In particular, the difference between $\st(\hg+\delta g,\hw+\delta\bw)$ and $\st'(\delta g,\delta\bw)$ is at most $C\norm{(\delta g,\delta\bw)}_j^2$.

\emph{Other hypersurfaces and other reference pairs.} The same construction can be used for any spacelike hypersurface and any smooth reference pair (the second half of Lemma~\ref{lem:gauge}). Fix a compact part of the hypersurface and smooth coordinates near it in which the hypersurface is $\{x^0=0\}$, and let $k\ge1$. If, near this part, the difference between a solution and the reference pair is at most $\delta$, including derivatives of order at most $k$, and if $\delta$ is small, then the initial values made in this way are there at most $C\delta$, including derivatives of order at most $k$ for the metric and the fluid and of order at most $k-1$ for the normal derivative of the metric. Here the difference of the fluids is measured by $\bw-\hw$. With this convention, $C$, and how small $\delta$ has to be, depend only on $k$ and on bounds for the components of the reference metric $\hg$, their derivatives of order at most $k$, the inverse matrix of $\hg$, and $1/|\hg^{00}|$. For the same estimate of the normalized unknown $\psi=\hf^{-1}(\bw-\hw)$, they depend also on bounds for $\hf^{-1}$ and its derivatives of order at most $k$. We use the construction in this form in Section~\ref{subsec:stab} and in Part~III.

\section{Modes that grow or do not change in size are, except for one, changes of coordinates}\label{sec:modes}

The goal of this section is the following proposition. Here $\Lie_\xi$ denotes the Lie derivative, and we set $\Lie_\xi(\hg,\hw):=(\Lie_\xi\hg,\Lie_\xi\hw)$. This is the perturbation obtained when the self-similar solution is moved by the change of coordinates generated by $\xi$, and it is not an actual perturbation of gravity or of the fluid. Moreover, $\gm$ is the spherically symmetric growing perturbation of Section~\ref{subsec:sph}.

\begin{proposition}\label{prop:modes}
Let $\Rea\lambda\ge0$. Let $(\delta g,\delta\bw)$ be a (complex-valued) solution, smooth on $\R\times\bar B$, of the equations \eqref{eq:EE} linearized around the self-similar solution, such that the components of $e^{4s}\delta g$ and $e^s\delta\bw$ in the coordinates $(s,\by)$ have the form
\begin{equation}\label{eq:modeform}
e^{\lambda s}\sum_{m=0}^{m_0}s^m\phi_m(\by)
\end{equation}
and the $\phi_m$ consist only of components of spherical harmonics of finitely many degrees. Then there are a vector field $\xi$ smooth on $\R\times\bar B$ and a number $\kappa$ such that $(\delta g,\delta\bw)=\Lie_\xi(\hg,\hw)+\kappa\,\gm$.
\end{proposition}

That is, if a perturbation of this form grows or does not change in size, its components of degree $l\ge1$ in spherical harmonics are merely changes of coordinates. In the proof, we examine the perturbations separately for each degree $l$ of spherical harmonics and each parity under reflection. The perturbations with $l=0$ are treated in Lemma~\ref{lem:l0}, the even perturbations with $l\ge2$ in Lemma~\ref{lem:pol2}, the odd perturbations in Lemma~\ref{lem:axial}, and the even perturbations with $l=1$ in Lemma~\ref{lem:pol1}. For the perturbations with $l\ge2$ and the even perturbations with $l=1$ we use rigorous computer-assisted computations.

\subsection{Vorticity, and smoothness at the center}
\begin{lemma}\label{lem:vort}
Under the assumptions of Proposition~\ref{prop:modes}, $d(\delta\bw)=0$. Consequently, there is a function $\delta\chi$ smooth on $\R\times\bar B$ such that $\delta\bw=-d(\delta\chi)$.
\end{lemma}
\begin{proof}
Let $n=\pa_s+a\,\pa_x$ be the vector field of Section~\ref{subsec:sscoord} which is proportional to the fluid four-velocity of the self-similar solution, and set $\varpi_2:=d(\delta\bw)$. It suffices to show that $\varpi_2=0$.

\emph{Step 1: preservation along the fluid.} Since $\hw=-dt$, we have $d\hw=0$. Hence, linearizing the first equation of \eqref{II:eq:potential}, we obtain $i_n\varpi_2=0$. Since $d\varpi_2=0$, it follows that $\Lie_n\varpi_2=0$.

\emph{Step 2: coordinates which distinguish the fluid particles.} With $x$ of \eqref{eq:pfun} as the variable, set $\mathsf F:=x\exp\int_0^x(\frac1a-\frac1{x'})dx'$. Since $a$ is an odd function of $x$ with $a_x(0)=1$ (Proposition~\ref{prop:profile}(ii)), we have $a=x+O(x^3)$ near $x=0$, and $a>0$ away from the center (Proposition~\ref{prop:profile}(i)). Hence $\mathsf F$ is a smooth odd function of $y$, is strictly increasing, and satisfies $a\,\mathsf F_x=\mathsf F$. Therefore the map $\mathsf X(s,\by):=e^{-s}\mathsf F(|\by|)\by/|\by|$ satisfies $n(\mathsf X)=0$. The pair $(s,\mathsf X)$ is a smooth coordinate system, and the range of $\mathsf X$ is all of $\R^3$ when $s\in\R$ varies. The sets where $\mathsf X$ is constant are the world lines of the fluid particles, and they are connected. Hence, by Step 1, there is a smooth closed two-form $\varpi_0$ on $\R^3$ such that $\varpi_2=\mathsf X^*\varpi_0$.

\emph{Step 3: comparison of degrees.} The components of $\delta\bw$ have the form of a product of $e^{(\lambda-1)s}$ and a polynomial in $s$ of degree at most $m_0$, and $\mathsf X(s+c,\by)=e^{-c}\mathsf X(s,\by)$. Hence the components $\varpi_{0,ij}$ of $\varpi_0$ in Cartesian coordinates satisfy
\[
(z\cdot\pa_z+\lambda+1)^{m_0+1}\varpi_{0,ij}(z)=0.
\]
The part of degree $k$ of the Taylor expansion at $z=0$ is multiplied by $(k+\lambda+1)^{m_0+1}$. This is not 0 since $\Rea\lambda\ge0$, so all Taylor coefficients of $\varpi_{0,ij}$ vanish. On each half-line starting from the origin, $\varpi_{0,ij}$ is the product of $|z|^{-\lambda-1}$ and a polynomial in $\log|z|$, and it vanishes to all orders at the origin only if it is identically 0. Hence $\varpi_2=0$.
\end{proof}

\begin{lemma}\label{lem:center}
Let $\xi$ be a vector field smooth on $\{(s,\by):0<|\by|<y_1\}$, and suppose that $\Lie_\xi\hg$ extends to a smooth tensor field on $\{|\by|<y_1\}$. Then $\xi$ extends to a smooth vector field on $\{|\by|<y_1\}$.
\end{lemma}
\begin{proof}
Set $k:=\Lie_\xi\hg$. Since $\hn_\mu\hn_\nu\xi_\lambda=\frac12(\hn_\mu k_{\nu\lambda}+\hn_\nu k_{\mu\lambda}-\hn_\lambda k_{\mu\nu})+(\text{products of }\hR\text{ and }\xi)$, along every curve $(\xi,\hn\xi)$ satisfies a linear ordinary differential equation with coefficients smooth on $\{|\by|<y_1\}$. We fix one point $\mathsf p$ with $|\by|\ne0$, solve this equation along line segments in the coordinates $(s,\by)$ starting from the value of $(\xi,\hn\xi)$ at $\mathsf p$, and regard the value at the end point $\mathsf q$ of the segment as a function of $\mathsf q$. This is smooth in $\mathsf q$. The set of end points of the segments which meet $\by=0$ is a closed set without interior points. For the other $\mathsf q\ (|\by|\ne0)$, this value is equal to $(\xi,\hn\xi)(\mathsf q)$. By continuity, they are equal everywhere in $|\by|\ne0$. This is the desired extension.
\end{proof}

\subsection{Spherically symmetric perturbations}
\begin{lemma}\label{lem:l0}
Proposition~\ref{prop:modes} holds for spherically symmetric $(\delta g,\delta\bw)$.
\end{lemma}
\begin{proof}
For spherically symmetric $\delta\bw=-d(\delta\chi)$, we can take $\delta\chi$ to be spherically symmetric as well, and we choose its additive constant so that $\delta\chi$ is the product of $e^{(\lambda-1)s}$ and a polynomial in $s$ whose coefficients are functions of $\by$ (of degree at most $m_0$, or at most $m_0+1$ if $\lambda=1$). Let $\delta R$ be the change of the area radius $R$ caused by $\delta g$. Then $\delta R/R$ is a smooth spherically symmetric function. The field $\xi:=\delta\chi\,\pa_t+\delta R\,\pa_R$ is smooth on $\R\times\bar B$, satisfies $\Lie_\xi\hw=-d(\delta\chi)$, and the change of the area radius caused by $\Lie_\xi\hg$ is $\delta R$. Hence for $(\delta g,\delta\bw)-\Lie_\xi(\hg,\hw)$ we have $\delta\bw=0$ and $\delta R=0$. This is a perturbation which preserves, to first order, the conditions that $\bw=-dt$ and that $R$ is the area radius, that is, the form \eqref{I:eq:metric}. Indeed, the part of a spherically symmetric metric in the $(t,R)$ directions is determined by the three quantities $g^{-1}(dt,dt)=-f^2$, $g^{-1}(dt,dR)=-fV$ and $g^{-1}(dR,dR)=\Gamma^2-V^2$, and by $V=\mathsf u(R)$ and the constraint equation for the mass $M$, these are determined by $f$ and $V$ alone. Therefore the remaining perturbation is represented by a solution $(\varpi,\upsilon)$ of the linearization of \eqref{I:eq:red}. The components of $\Lie_\xi(\hg,\hw)$ also have the form \eqref{eq:modeform} (the degree of the polynomial in $s$ may increase by one), so Lemma~\ref{lem:sphmodes} applies, and $(\varpi,\upsilon)$ is a linear combination of the shift of the origin of $t$ ($\xi=\pa_t$) and $\gm$. The field $\pa_t=e^s(\pa_s+2y^k\pa_{y^k})$ is smooth.
\end{proof}

\subsection{Decomposition into spherical harmonics}\label{subsec:harm}
Let $l\ge1$, and let $Y$ be a spherical harmonic of degree $l$ (the radius of the ball $\bar B$ is also denoted by $Y$, but in this section the radius appears only in the inequalities $y\le Y$, $|\by|\le Y$ and as an end point of intervals). Let $\gamma_{\Sph}$ be the metric of the unit sphere and $D_{\Sph}$ its covariant derivative. We set $(x^a)=(s,x)$ ($x$ is that of \eqref{eq:pfun}) and write $\hg=\hg_{ab}dx^adx^b+R^2\gamma_{\Sph}$. Let $\nabla_a$ be the covariant derivative of $\hg_{ab}$.

Since the linearized equations are preserved by rotations and by the reflection $\by\mapsto-\by$, the parts of a perturbation belonging to the individual $Y$ can be treated separately. Each of them can be divided further into a part multiplied by $(-1)^l$ and a part multiplied by $(-1)^{l+1}$ under the reflection, and these can also be treated separately. The part multiplied by $(-1)^l$ (an \emph{even perturbation}) can be written as
\begin{equation}\label{eq:polar}
\delta g=h_{ab}Y\,dx^adx^b+2j_a\,dx^a\,d_{\Sph}Y+R^2\bigl(KY\gamma_{\Sph}+\mathsf K_2\,D_{\Sph}d_{\Sph}Y\bigr),\qquad\delta\bw=-d(\delta\chi\,Y).
\end{equation}
For $l=1$ we have $D_{\Sph}d_{\Sph}Y=-Y\gamma_{\Sph}$, so we set $\mathsf K_2=0$. If we add the change of coordinates $\Lie_\xi(\hg,\hw)$ with $\xi=Y\xi^a\pa_a+\sM\,\mathrm{grad}_{\Sph}Y$, then
\begin{equation}\label{eq:polgauge}
\begin{gathered}
h_{ab}\to h_{ab}+\nabla_a\xi_b+\nabla_b\xi_a,\qquad j_a\to j_a+\xi_a+R^2\pa_a\sM,\\
K\to K+\tfrac2R\xi^a\pa_aR\ \ (\text{for }l=1\text{, in addition }-2\sM),\quad\mathsf K_2\to\mathsf K_2+2\sM\ (l\ge2),\quad\delta\chi\to\delta\chi+\xi^a\pa_at.
\end{gathered}
\end{equation}
The part multiplied by $(-1)^{l+1}$ (an \emph{odd perturbation}) can be written, using $\mathsf Y:=*d_{\Sph}Y$, as
\begin{equation}\label{eq:axial}
\delta g=2k_a\,dx^a\,\mathsf Y+\mathsf k_2\,(D_{\Sph}\mathsf Y)^{\text{sym}}.
\end{equation}
By Lemma~\ref{lem:vort}, $\delta\bw=0$ for odd perturbations. If we add the change of coordinates given by $\xi=\zeta\mathsf Y^\sharp$ ($\mathsf Y^\sharp$ is the vector field corresponding to $\mathsf Y$ with respect to $\gamma_{\Sph}$), then $k_a\to k_a+R^2\pa_a\zeta$ and $\mathsf k_2\to\mathsf k_2+2R^2\zeta$. For $l=1$ the symmetric part of $D_{\Sph}\mathsf Y$ is 0.

\emph{Background functions.} We use the following functions determined by the self-similar solution. These symbols are used only in this section and in Appendix~\ref{app:computer}. In particular, $\eta$ is different from the small number $\eta$ of Section~\ref{sec:renorm}. Derivatives are with respect to $x$ and are denoted by $'$ or by a subscript $x$.
\begin{equation}\label{eq:bgfun}
W:=\frac{\Gb}{yH},\quad U:=\frac V{yH},\quad\mathsf N:=\frac1{(yH)^2},\quad q:=(\log H)_x,\quad\eta:=H^2 .
\end{equation}
From the equations of the self-similar solution,
\begin{equation}\label{eq:bgrel}
\begin{gathered}
aW=U+2,\qquad\mathsf N=W^2-U^2+2\eta(1+\tfrac23U),\qquad(1-3a^2)q=a(2aW-1-\tfrac23\eta),\\
a_x=-1-2aq-2U,\qquad\eta_x=2q\eta,\qquad\mathsf N_x=-2\mathsf N(W+q),\\
W_x=\tfrac12U^2+U\mathsf q-\tfrac32W^2-\eta+\tfrac12\mathsf N-qW,\quad U_x=W(\mathsf q-U)-qU,\quad\mathsf q:=-3(1+aq)-2U.
\end{gathered}
\end{equation}

\subsection{Even perturbations of degree at least 2}\label{subsec:pol2}
Let $l\ge2$ and $L:=l(l+1)$. First we consider the case $m_0=0$, that is, the case where the components of $e^{4s}\delta g$ and $e^s\delta\bw$ are proportional to $e^{\lambda s}$ alone. We add the change of coordinates given by $\sM=-\frac12\mathsf K_2$ and $\xi_a=-j_a-R^2\pa_a\sM$, so that $j_a=0$ and $\mathsf K_2=0$ (the Regge--Wheeler gauge). This change is smooth on $0<|\by|\le Y$. The trace-free part of the components of the linearized Einstein equations tangent to the spheres gives $\hg^{ab}h_{ab}=0$. Therefore, with $\theta_x:=dx-a\,ds$, we can write
\begin{equation}\label{eq:polvar}
\begin{gathered}
\delta g=\Omega_0^2e^{\lambda s}Y\bigl\{\sfA(ds^2+\theta_x^2)-2\sfC\,ds\,\theta_x+(yH)^2K\gamma_{\Sph}\bigr\},\\
\delta\bw=-d\bigl(e^{(\lambda-1)s}T\,Y\bigr),\qquad\frac{\delta\rho}\rho=e^{\lambda s}w\,Y
\end{gathered}
\end{equation}
with functions $\sfA$, $\sfC$, $K$, $T$ and $w$ of $x$ alone. Furthermore we set
\[
\alpha:=\sfA-\sfC,\qquad\beta:=\sfA+\sfC,\qquad J:=K',\qquad\sv:=\tfrac12\sfC-T'.
\]
Then $Z:=(\alpha,\beta,K,J,T,w,\sv)$ satisfies the following system of linear ordinary differential equations.
\begin{equation}\label{eq:polsys}
\begin{aligned}
(1-a)\alpha'&=-\{4aW-2-\lambda+2(3a-1)q\}\alpha+\lambda K+(1+a)J+\tfrac{16}3\eta T,\\
(1+a)\beta'&=\{4aW-2-\lambda+2(3a+1)q\}\beta-\lambda K+(1-a)J-\tfrac{16}3\eta T,\\
K'&=J,\qquad T'=\tfrac12\sfC-\sv,\\
J'&=\{\tfrac12(\mathsf f_0-\mathsf g_0)+\mathsf f_1+\mathsf g_1+\tfrac14L\mathsf N\}\alpha+\{\tfrac12(\mathsf f_0+\mathsf g_0)+\mathsf f_1-\mathsf g_1+\tfrac14L\mathsf N\}\beta\\
&\quad+\Bigl\{\tfrac12L\mathsf N-\mathsf N+\lambda\Bigl(1-2aW-3aq+\frac2{1-a^2}\Bigr)\Bigr\}K\\
&\quad+\Bigl\{a-2(1+a^2)W-(1+3a^2)q+\frac{4a}{1-a^2}\Bigr\}J+\tfrac{16}3\eta\Bigl(2-aW+\frac2{1-a^2}\Bigr)T-2\eta w,\\
\tfrac34a\,w'+\sv'&=-\tfrac34\lambda w-(2aW+3aq-1)\sfA-(W+2q)\sfC-\tfrac12(\lambda K+aJ)\\
&\quad-2(W+q)\sv+(\tfrac83\eta-L\mathsf N)T,\\
\tfrac14w'+a\sv'&=a(W+2q)\sfC+q\sfA+\tfrac12J+\{2a(W+q)-2-\lambda\}\sv,
\end{aligned}
\end{equation}
\[
\mathsf f_0:=W^2+U^2-\tfrac{8\eta}{3(1-a^2)},\quad\mathsf g_0:=2WU+\tfrac{8a\eta}{3(1-a^2)},\quad\mathsf f_1:=\tfrac\lambda{1-a^2},\quad\mathsf g_1:=\tfrac\lambda2\bigl(W+\tfrac{2a}{1-a^2}\bigr).
\]
It also satisfies the following three constraint relations.
\begin{equation}\label{eq:polcon}
\begin{aligned}
0={}&\{-3L\mathsf N+6(W^2+U^2)+8\eta+6U\lambda\}\sfA+\{-3L\mathsf Na+12WU+6W\lambda\}\sfC\\
&+\{3(L-2)\mathsf N+6\lambda(\lambda+U-2)\}K+\{6a(\lambda-2)-4a\eta\}J+16\eta(\lambda-1-2aW)T,\\
0={}&\{-3L\mathsf Na-6a(W^2+U^2)+24a\eta+6W\lambda\}\sfA+\{-3L\mathsf N-12aWU+24a^2\eta+8\eta+6U\lambda\}\sfC\\
&+\{-3(L-2)\mathsf Na+\lambda(4a\eta-6W)\}K+\{6(2-\lambda)+4a^2\eta\}J\\
&+16a\eta(2aW+3\lambda-7)T+16\eta(1-3a^2)\sv,\\
0={}&w+4a\sv-4(\lambda-1)T-2\sfA-2a\sfC .
\end{aligned}
\end{equation}
The relations \eqref{eq:polsys} and \eqref{eq:polcon} are the linearized \eqref{II:eq:ricw} and the definition of $\delta\rho/\rho$, written for \eqref{eq:polvar}. That they follow from the linearized equations, and that the constraint relations are preserved by \eqref{eq:polsys}, were verified by exact computation as identities of rational functions (Section~\ref{subsec:formcheck}). The values of the coefficients were also checked by another method (Appendix~\ref{app:check}).

Let $L\ge6$ be a real number, and let $l\ge2$ be the positive solution of $L=l(l+1)$. In what follows we consider only the solutions of \eqref{eq:polsys} which satisfy \eqref{eq:polcon}.

\begin{lemma}\label{lem:conrank}
Let $\lambda\in\C$ and $L\ge6$. The three relations of \eqref{eq:polcon} are linearly independent at $y=\Ys$ and $y=\Yc$, and therefore near these points.
\end{lemma}
\begin{proof}
Only the third relation contains $w$, so it suffices to examine the first and second relations. Since $\Ys>0.0702$, by Proposition~\ref{I:prop:profile}(iii) we have $V>0$, hence $U>0$, at $\Ys$ and $\Yc$.

\emph{The light cone.} At $y=\Yc$ we have $a=1$; the coefficient $16\eta(1-3a^2)$ of $\sv$ in the second relation is not 0, and the first relation does not contain $\sv$. Hence they can fail to be linearly independent only if all coefficients of the first relation vanish. If the coefficients of $J$ and $T$ in the first relation are both 0, then $2+\frac23\eta=\lambda=1+2aW=2U+5$, so $q=0$ by \eqref{eq:bgrel}. However, from $a_x(\Yc)>0$ (Proposition~\ref{prop:profile}(ii)) and $U(\Yc)>0$ we get $q(\Yc)=-\frac12(1+a_x(\Yc)+2U(\Yc))<0$. Hence this does not happen.

\emph{The sonic point.} At $y=\Ys$ we have $a^2=\frac13$, and $\eta=3U+\frac92$ by \eqref{eq:bgrel}. The determinant of the matrix formed by the coefficients of $J$ and $T$ in the first and second relations is $288(2U+3)(\lambda-2)(\lambda-2U-5)$, and the determinant of the matrix formed by the coefficients of $K$ and $J$ is $-72(2U+3)$ for $\lambda=2$ and $-12(2U+3)\{(L-2)\mathsf N+6(2U+5)(U+1)\}$ for $\lambda=2U+5$. Since $U(\Ys)>0$, for every $\lambda$ at least one of the two determinants is not 0.
\end{proof}

Since the constraint relations are preserved by \eqref{eq:polsys} and are linearly independent near $\Ys$ (Lemma~\ref{lem:conrank}), the solution space is four-dimensional. The coefficients extend to complex values of $y$ in the range where $H$ and $V$ extend holomorphically. By \chkE, there is a closed set $\cD\subset\C$ (a union of three rectangles in the half-plane $\Rea y\ge0$) which contains the segment $[0,\Yc]$ of the real axis and the paths used in the computations below, such that the only singular points of \eqref{eq:polsys} in $\cD$ are $y=0,\Ys,\Yc$. All of them are regular singular points. The point $0$ lies on the boundary of $\cD$, and both $\cD$ and $\cD\setminus\{0\}$ are simply connected.

\emph{The center.} If we take $(\alpha,\beta,K,xJ,T/x,w,\sv)$ as unknowns, then the exponents at $x=0$ are, for the solutions satisfying the constraint relations, $l$, $l-1$, $-l-1$, $-l-2$ (this was verified in Section~\ref{subsec:formcheck}, together with \eqref{eq:exponents} below). Therefore the space of solutions for which these unknowns are bounded is two-dimensional. Such solutions are said to be \emph{regular at the center}.

\emph{The sonic point and the light cone.} On the kernel of the constraint relations, the residue matrix has rank at most 1. Hence three of the exponents are 0, the last one is the trace of this matrix, and the exponents are
\begin{equation}\label{eq:exponents}
\Ys:\ 0,0,0,\ \frac{2-\lambda}{a_x(\Ys)}-1;\qquad\Yc:\ 0,0,0,\ \frac{2-\lambda}{a_x(\Yc)}-2.
\end{equation}
Since $a_x(\Ys)=2.198\ldots$ and $a_x(\Yc)=1.350\ldots$ (\eqref{eq:axval} of Appendix~\ref{app:computer}), if $\Rea\lambda\ge0$, then the real part of the last exponent is at most $-0.09$ and at most $-0.51$, respectively. In particular, the last exponent is not 0, so that the residue matrix has rank 1 and is diagonalizable. Therefore a solution bounded there is analytic there, and the space of such solutions is three-dimensional. Such solutions are said to be \emph{regular at the sonic point} and \emph{regular at the light cone}.

\emph{Pairs to be ruled out.} We call $(\lambda,L)$ a \emph{pair to be ruled out} if there is a nonzero solution $Z$ on the segment $(0,\Yc]$ which is regular at all three of the center, the sonic point and the light cone. If the $Z$ determined by the original perturbation is not 0, then $(\lambda,L)$ is a pair to be ruled out. Indeed, $\delta g$ and $\delta\bw$ are smooth on $\R\times\bar B$, so $Z$ is smooth on $0<y\le Y$ and is regular at $y=\Ys$ and $\Yc$. Moreover, since they are components of smooth tensor fields, as $y\to0$ the quantities $h_{ab}$, $K$, $\mathsf K_2$ are $O(y^{l-2})$ and $j_a$ is $O(y^{l-1})$, and, since $l\ge2$, $Z$ after performing \eqref{eq:polgauge} is also bounded in the sense of the unknowns at the center. For real $y$, the coefficients of \eqref{eq:polsys} and \eqref{eq:polcon} are polynomials in $\lambda$ with real coefficients. Hence, taking the complex conjugate of the solution, we see that $(\lambda,L)$ is a pair to be ruled out if and only if $(\bar\lambda,L)$ is.

\emph{Reformulation using a path below the real axis.} The equations are singular at $\Ys$, which lies in the middle of the segment, so in the computation for the next proposition and in the proof of Lemma~\ref{lem:contL} we use paths passing below the real axis. Take one point $\mathsf J$ in the part of $\cD$ below the real axis. The solutions near $\mathsf J$ form a four-dimensional space. Each of them can be continued analytically along paths in $\cD$ below the real axis that approach the center, $\Ys$ and $\Yc$. In general, the continuation is singular at these points themselves. Then $(\lambda,L)$ is a pair to be ruled out if and only if there is a nonzero solution near $\mathsf J$ whose continuation obtained in this way is regular at all three of the center, the sonic point and the light cone. Indeed, a solution regular at the sonic point and at the light cone is analytic there, so it does not change when one goes around $\Ys$ or $\Yc$. Since $\cD\setminus\{0\}$ is simply connected, the solutions in either case extend to single-valued holomorphic functions on all of $\cD\setminus\{0\}$ (Section~\ref{subsec:domain}).

\begin{proposition}[computer-assisted]\label{prop:polcover}
Let $L\ge6$ and $\Rea\lambda\ge0$. If $|\lambda|^2+L\ge10^8$ or $\Rea\lambda=0$, then $(\lambda,L)$ is not a pair to be ruled out.
\end{proposition}
\begin{proof}
This is by \chkB. The idea is as follows. In $\cD$ we take three paths, from the center to $\mathsf J$, from $\mathsf J$ to the sonic point, and from $\mathsf J$ to the light cone. Along each path we choose a function $\mathcal M$ with values in Hermitian matrices, and set $Q:=\ip{\mathcal MZ}Z$. Suppose that $\mathcal M$ can be chosen so that $Q$ multiplied by a suitable positive function is strictly increasing along the path. We denote $Q$ on the three paths by $Q_1$, $Q_{\mathrm s}$ and $Q_{\mathrm c}$, in this order. On the path starting from the center, for a solution $Z\ne0$ regular at the center, the product of $Q_1$ and the positive function tends to $0$ at the center, so $Q_1(\mathsf J)>0$ at the end point of the path. On the path from $\mathsf J$ to the sonic point, for a solution regular at the sonic point, the product of $Q_{\mathrm s}$ and the positive function tends to $0$ at the end point, so $Q_{\mathrm s}(\mathsf J)\le0$. Also on the path to the light cone, $Q_{\mathrm c}(\mathsf J)\le0$. If $\mathcal M$ is chosen so that $\theta_1Q_{\mathrm s}+\theta_2Q_{\mathrm c}-Q_1>0$ ($\theta_1,\theta_2\ge0$) holds at $\mathsf J$, then a contradiction arises, and $Z=0$. We divide the range of $(\lambda,L)$ into boxes, choose the paths and $\mathcal M$ for each box, and verify these inequalities by interval arithmetic which takes rounding errors into account.
\end{proof}

\begin{lemma}\label{lem:contL}
If $\Rea\lambda\ge0$ and $L\ge6$, then $(\lambda,L)$ is not a pair to be ruled out.
\end{lemma}
\begin{proof}
\emph{Step 1: expressing the pairs to be ruled out as zeros of one function.} Take $\delta>0$ small and let $\Rea\lambda>-\delta$. We work in the four-dimensional space of solutions near $\mathsf J$. The space of solutions regular at the center (two-dimensional) moves holomorphically in $\lambda$ and continuously in $(\lambda,L)$. This is because there is a gap of at least 4 between the exponents $l,l-1$ and $-l-1,-l-2$. More precisely, with $-\log x$ as the variable, the solutions bounded as $x\to0$ are the solutions of the integral equation given by the method of variation of constants, in which the part belonging to $l,l-1$ is integrated from a fixed point and the part belonging to $-l-1,-l-2$ from $x=0$. Near $x=0$ this equation can be solved by the contraction mapping principle, and its solutions depend on $\lambda$ and $L$ in the same way as the coefficients. The space of solutions regular at the sonic point and the space of solutions regular at the light cone (three-dimensional) move in the same way, since the real part of the last exponent of \eqref{eq:exponents} is negative. Therefore linear functionals on the four-dimensional space having these spaces as kernels can be chosen holomorphically in $\lambda$ and continuously in $(\lambda,L)$. Let $\mathsf E(\lambda,L)$ be the determinant of the $2\times2$ matrix formed by the values of the two functionals on a basis of the space of solutions regular at the center. By the reformulation above, $(\lambda,L)$ is a pair to be ruled out if and only if $\mathsf E(\lambda,L)=0$. It is enough to make these choices locally near each $(\lambda,L)$.

Let $\cL_*$ be the set of all $L\in[6,10^8]$ for which $(\lambda,L)$ is a pair to be ruled out for some $\lambda$ with $\Rea\lambda\ge0$. By Proposition~\ref{prop:polcover}, we then have $|\lambda|<10^4$ and $\Rea\lambda>0$.

\emph{Step 2: $\cL_*$ is closed.} If $L_k\in\cL_*$ converges to $L$, then the corresponding $\lambda_k$ are bounded, so the limit $\lambda$ of a subsequence satisfies $\mathsf E(\lambda,L)=0$ and $\Rea\lambda\ge0$.

\emph{Step 3: $\cL_*$ is open in $[6,10^8]$.} Let $L\in\cL_*$, $\mathsf E(\lambda,L)=0$ and $\Rea\lambda>0$. Fix $L$, and consider the set of all points near which $\mathsf E(\cdot,L)$ is identically 0. By the identity theorem, this is a subset of the connected set $\{\Rea\lambda>-\delta\}$ which is both open and closed. By Proposition~\ref{prop:polcover}, it contains no point of the imaginary axis, so it is empty. Hence the above $\lambda$ is an isolated zero, and by Hurwitz's theorem, for $L'$ close to $L$ the function $\mathsf E(\cdot,L')$ has a zero near $\lambda$.

\emph{Step 4: conclusion.} By Proposition~\ref{prop:polcover}, $10^8\notin\cL_*$. Since $[6,10^8]$ is connected, $\cL_*$ is empty. The case $L\ge10^8$ is contained in Proposition~\ref{prop:polcover}.
\end{proof}

\begin{lemma}\label{lem:pol2}
An even perturbation of degree $l\ge2$ with $m_0=0$ which satisfies the assumptions of Proposition~\ref{prop:modes} is equal to $\Lie_\xi(\hg,\hw)$. Here $\xi=e^{\lambda s}\hat\xi(\by)$ is a vector field smooth on $\R\times\bar B$, and the components of $\hat\xi$ in the coordinates $(s,\by)$ do not depend on $s$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:contL}, $(\lambda,l(l+1))$ is not a pair to be ruled out, so the $Z$ determined by the perturbation vanishes on $0<y\le\Yc$. Since $Z$ is smooth at $y=\Yc$, its derivatives of all orders vanish at $y=\Yc$. A solution whose derivatives of all orders vanish at a regular singular point is identically 0, and there is no singular point of \eqref{eq:polsys} in $\Yc<y\le Y$, so $Z=0$ on $0<y\le Y$. Hence the perturbation after transforming to the Regge--Wheeler gauge is 0, and there is a vector field $\xi=e^{\lambda s}\hat\xi(\by)$, smooth on $0<|\by|\le Y$, such that $(\delta g,\delta\bw)=\Lie_\xi(\hg,\hw)$. By Lemma~\ref{lem:center}, $\xi$ is smooth on $\R\times\bar B$.
\end{proof}

\subsection{Odd perturbations}\label{subsec:axial}
Set $F_{ab}:=\pa_a(k_b/R^2)-\pa_b(k_a/R^2)=:\varPi\,\eps_{ab}$ ($\eps_{ab}$ is the area element of $\hg_{ab}$). For $l\ge2$, we add the change of coordinates given by $\zeta=-\frac1{2R^2}\mathsf k_2$, so that $\mathsf k_2=0$. Since $\delta\bw=0$, it follows from the linearized equations that
\begin{equation}\label{eq:axeq}
\nabla^b(R^4F_{ab})+(l-1)(l+2)k_a=0.
\end{equation}

\emph{The equation for perturbations of degree at least 2.} Let $l\ge2$ and $m_0=0$. Then $\phi:=e^{-(\lambda-2)s}R^3\varPi$ is a function of $x$ alone. Eliminating $k_a$ from \eqref{eq:axeq}, we obtain $\Box_{\hg_{ab}}(R^3\varPi)=\{L/R^2-6M/R^3+4\pi(\rho-p)\}R^3\varPi$, that is,
\begin{equation}\label{eq:axmode}
-\bigl((1-a^2)\phi'\bigr)'+2(\lambda-2)a\phi'+\{(\lambda-2)a_x+(\lambda-2)^2+\mathsf V_1\}\phi=0,\qquad\mathsf V_1:=L\mathsf N-4\eta(U+\tfrac43).
\end{equation}
We consider this also when $L\ge6$ is a real number. The only singular points in $[0,\Yc]$ are $y=0$ and $y=\Yc$, and the exponents are $l+1$, $-l$ at $y=0$, and $0$ and
\[
\mathsf h:=\frac{2-\lambda}{a_x(\Yc)}
\]
at $y=\Yc$. A solution such that $\phi''$ is bounded near $y=\Yc$ is said to be \emph{regular at the light cone}.

\begin{lemma}\label{lem:axend}
If $\delta>0$ is small, then for $\Rea\lambda>-\delta$ and $L\ge6$, the space of solutions of \eqref{eq:axmode} regular at the light cone is one-dimensional, and these solutions are analytic at $\Yc$. This space moves holomorphically in $\lambda$ and continuously in $(\lambda,L)$.
\end{lemma}
\begin{proof}
Since $a_x(\Yc)=1.350\ldots$, if $\delta$ is small, then the real part of $\mathsf h$ is at most $1.49$. Set $r:=x-x(\Yc)$. Since $1-a^2=-2a_x(\Yc)r+O(r^2)$, near $r=0$ equation \eqref{eq:axmode} takes the form
\[
r\phi''+(1-\mathsf h+O(r))\phi'+\Bigl(\frac{\mathsf Q_1}{2a_x(\Yc)}+O(r)\Bigr)\phi=0,\qquad\mathsf Q_1:=(\lambda-2)a_x(\Yc)+(\lambda-2)^2+\mathsf V_1(\Yc)
\]
with analytic coefficients.

\emph{The analytic solution.} If we set $\phi_{\rm c}=\sum_{k\ge0}c_kr^k$, then $k(k-\mathsf h)c_k$ is a linear combination of $c_0,\dots,c_{k-1}$, and for $k=1$ we have $(1-\mathsf h)c_1=-\frac{\mathsf Q_1}{2a_x(\Yc)}c_0$. For $k\ge2$ we have $k-\mathsf h\ne0$. Thus, setting $c_0:=1-\mathsf h$ and $c_1:=-\mathsf Q_1/(2a_x(\Yc))$ and determining $c_2,c_3,\dots$ successively, we obtain an analytic solution $\phi_{\rm c}$ which is holomorphic in $\lambda$ and continuous in $(\lambda,L)$. The solution $\phi_{\rm c}$ is not identically 0. Indeed, if $\mathsf h\ne1$, then $c_0\ne0$. If $\mathsf h=1$, then $\lambda-2=-a_x(\Yc)$, so $\mathsf Q_1=\mathsf V_1(\Yc)$. At $a=1$ we have $\mathsf N=4U+4+2\eta+\frac43U\eta$ by \eqref{eq:bgrel}, so from $L\ge6$ and $U(\Yc)>0$ (proof of Lemma~\ref{lem:conrank}) we get $\mathsf V_1(\Yc)\ge24(U+1)+4\eta(U+\frac53)>0$, and $c_1\ne0$.

\emph{The other solutions.} For a solution $\phi$ which is not a constant multiple of $\phi_{\rm c}$, $\phi''$ is not bounded near $r=0$. Indeed, if $\mathsf h$ is neither $0$ nor $1$, then $\phi$ contains a nonzero part with exponent $\mathsf h$, and $\Rea\mathsf h<2$. If $\mathsf h=0$, then $\phi$ contains a nonzero constant multiple of $\log|r|$. If $\mathsf h=1$, then $\phi(\Yc)\ne0$, and the equation gives $r\phi''\to-\frac{\mathsf V_1(\Yc)}{2a_x(\Yc)}\phi(\Yc)\ne0$ as $r\to0$.
\end{proof}

\begin{proposition}[computer-assisted]\label{prop:axcover}
Let $L\ge6$ and $\Rea\lambda\ge0$. If $|\lambda|^2+L\ge10^8$ or $\Rea\lambda=0$, then the only solution of \eqref{eq:axmode} on the segment $(0,\Yc]$ which is bounded near $y=0$ and regular at the light cone is 0.
\end{proposition}
\begin{proof}
This is by \chkC. The method of verification is the same as for Proposition~\ref{prop:polcover}. The sonic point is not a singular point of this equation, so a single path from the center to the light cone suffices.
\end{proof}

\begin{lemma}\label{lem:axial}
Consider an odd perturbation of degree $l\ge1$ which satisfies the assumptions of Proposition~\ref{prop:modes}. Suppose that $l=1$, or that $l\ge2$ and $m_0=0$. Then there is a vector field $\xi$ smooth on $\R\times\bar B$ such that the perturbation is equal to $\Lie_\xi(\hg,\hw)$. If $l\ge2$ and $m_0=0$, then one can take $\xi=e^{\lambda s}\hat\xi(\by)$ (the components of $\hat\xi$ in the coordinates $(s,\by)$ do not depend on $s$).
\end{lemma}
\begin{proof}
\emph{Degree 1.} By \eqref{eq:axeq}, $R^4\varPi$ is constant. Since $k_a$ are components of a tensor field smooth on $\R\times\bar B$, $R^4\varPi\to0$ as $R\to0$, and hence $\varPi=0$. Therefore, on $0<|\by|\le Y$, there is a function $\zeta(s,x)$ with $k_a/R^2=\pa_a\zeta$, and $(\delta g,\delta\bw)=\Lie_\xi(\hg,\hw)$ there with $\xi=\zeta\mathsf Y^\sharp$. By Lemma~\ref{lem:center}, $\xi$ extends to a smooth vector field on $\R\times\bar B$.

\emph{Degree at least 2.} Since the original perturbation is smooth, $\phi$ is bounded at $y=0$ and regular at the light cone. We show that $\phi=0$. Let $\Rea\lambda>-\delta$. The space of solutions bounded near $y=0$ is one-dimensional, since there is a gap between the exponents $l+1$ and $-l$, and for the same reason as in Step 1 of the proof of Lemma~\ref{lem:contL} it moves holomorphically in $\lambda$ and continuously in $(\lambda,L)$. At one point of the segment $(0,\Yc)$, let $\mathsf E_1(\lambda,L)$ be the Wronskian made from a nonzero element of this space and the solution of Lemma~\ref{lem:axend} regular at the light cone. There is a nonzero solution satisfying both conditions if and only if $\mathsf E_1(\lambda,L)=0$. Now we carry out the argument of Steps 2 to 4 of the proof of Lemma~\ref{lem:contL} for $\mathsf E_1$ instead of $\mathsf E$, using Proposition~\ref{prop:axcover} instead of Proposition~\ref{prop:polcover}; this shows that there is no such solution whenever $\Rea\lambda\ge0$ and $L\ge6$. Hence $\phi=0$ for $y\le\Yc$, and for the same reason as in the proof of Lemma~\ref{lem:pol2}, $\phi=0$ on all of $y\le Y$. From $\varPi=0$ and \eqref{eq:axeq} we obtain $k_a=0$. Therefore the original perturbation is $\Lie_\xi(\hg,\hw)$ with $\xi=e^{\lambda s}\hat\xi(\by)$, and $\xi$ is smooth by Lemma~\ref{lem:center}.
\end{proof}

\subsection{Even perturbations of degree 1}\label{subsec:pol1}
Translations and changes to coordinates moving with constant velocity are included among the even perturbations of degree 1.

\begin{lemma}\label{lem:pol1}
An even perturbation of degree 1 with $m_0=0$ which satisfies the assumptions of Proposition~\ref{prop:modes} is equal to $\Lie_\xi(\hg,\hw)$. Here $\xi=e^{\lambda s}\hat\xi(\by)$ is a vector field smooth on $\R\times\bar B$, and the components of $\hat\xi$ in the coordinates $(s,\by)$ do not depend on $s$.
\end{lemma}
Until the end of this subsection, let $l=1$ and $m_0=0$; we prove this lemma in four steps. Since the self-similar solution is real, the complex conjugate of the perturbation also satisfies the linearized equations, and conjugation replaces $\lambda$ by $\bar\lambda$ and $\Lie_\xi(\hg,\hw)$ by $\Lie_{\bar\xi}(\hg,\hw)$. We may therefore assume that $\Ima\lambda\ge0$. In the first three steps we examine the inside $|\by|<\Yc$ of the light cone, and in the last step the outside.

\emph{Step 1: choosing coordinates.} We change coordinates so that $j_a=0$ and $\hg^{ab}h_{ab}=0$ on $0\le y<\Yc$. By \eqref{eq:polgauge}, if we set $\xi_a=-j_a-R^2\pa_a\sM$ and $\sM=\sm/R$, then the condition becomes
\begin{equation}\label{eq:l1gaugeode}
\Box\sm-\frac{\Box R}R\,\sm=\frac1R\Bigl(\frac12\hg^{ab}h_{ab}-\nabla^aj_a\Bigr)
\end{equation}
($\Box$ is the wave operator of $\hg_{ab}$). If $\sm=e^{(\lambda-2)s}\hat\sm(x)$, this is a second-order linear ordinary differential equation for $\hat\sm$, in which the coefficient of $\hat\sm''$ is proportional to $1-a^2$ and the coefficient of $\hat\sm$ contains $\Omega_0^2\Box R/R=\frac43\eta(1+U)$. The coefficient of $\hat\sm''$ vanishes at $y=\Yc$, and a solution smooth at the center does not necessarily extend smoothly beyond $y=\Yc$. Therefore in this step we consider only $y<\Yc$. By the parity of the components of smooth tensor fields, the coefficients and the right-hand side are smooth even functions of $x$ (the coefficient of $\hat\sm'$ is an odd function), and $x=0$ is not a singular point of the equation. If we take a solution with $\hat\sm'(0)=0$, then $\hat\sm$ is a smooth even function on $[0,\Yc)$. In this case $\xi_a=-j_a-R\pa_a\sm+\sm\pa_aR$ and $\sM=\sm/R$, and near the center the part in which $\sm$ is not differentiated is the sum of two vector fields: the product of the vector field of a translation and a smooth function, and a smooth vector field which vanishes at the center. The remaining terms are also smooth, so $\xi$ is a smooth vector field on $|\by|<\Yc$.

\emph{Step 2: the remaining equations.} In these coordinates, the perturbation can be written in the form \eqref{eq:polvar}, and \eqref{eq:polsys} and \eqref{eq:polcon} with $L=2$ hold (item (1) of Section~\ref{subsec:formcheck}). When $L=2$, $K$ appears in these relations only in the forms $\lambda K$ and $K'=J$. We therefore regard $Z_1:=(\alpha,\beta,\lambda K,J,T,w,\sv)$ as the unknown. The conditions of Step 1 do not yet fix the coordinates completely. That a vector field $\xi=e^{\lambda s}Y(\tau_0n+\tau_1\pa_x)+\sM\,\mathrm{grad}_{\Sph}Y$ preserves the conditions is the same as $\nabla^a\xi_a=0$ and $\pa_a\sM=-\xi_a/R^2$, and for $\tau_0$ and $\tau_1$ this becomes
\begin{equation}\label{eq:tau}
\begin{gathered}
\tau_0'=\mathsf r_0\tau_0+\mathsf r_1\tau_1,\qquad\tau_1'=\mathsf r_2\tau_0+\mathsf r_3\tau_1,\\
\mathsf r_0=\frac{2(W+q)-a(5+4aq+2U-\lambda)}{1-a^2},\qquad\mathsf r_1=\frac{2aW-\lambda-a_x}{1-a^2},\\
\mathsf r_2=\frac{5+4aq+2U-\lambda-2a(W+q)}{1-a^2},\qquad\mathsf r_3=\frac{2q-a(2a(W+q)-\lambda-a_x)}{1-a^2}.
\end{gathered}
\end{equation}
The components of the quantity $\mathsf c_0\tau_0+\mathsf c_1\tau_1$ which is then added to $Z_1$ are as follows.
\begin{equation}\label{eq:l1col}
\begin{aligned}
\alpha:&\ \tfrac2{1-a}\bigl\{(2-\lambda-(1+a)W+\tfrac23a\eta)\tau_0-(a(1+a)W+\tfrac23a\eta-2a-\lambda)\tau_1\bigr\},\\
\beta:&\ \tfrac2{1+a}\bigl\{(2-\lambda+(1-a)W-\tfrac23a\eta)\tau_0+(a(1-a)W-\tfrac23a\eta+2a-\lambda)\tau_1\bigr\},\\
\lambda K:&\ 2(\lambda U-\mathsf N)\tau_0+2(\lambda W-a\mathsf N)\tau_1,\\
J:&\ 2(U_x+\mathsf r_0U+\mathsf r_2W)\tau_0+2(\mathsf r_1U+W_x+\mathsf r_3W+\mathsf N)\tau_1,\\
T:&\ \tau_0,\qquad w:\ 4(1+aq)\tau_0+4q\tau_1,\qquad\sv:\ -(W+q)\tau_0+3(1-aW-aq)\tau_1.
\end{aligned}
\end{equation}
That \eqref{eq:l1col} satisfies \eqref{eq:polsys} and \eqref{eq:polcon} with $L=2$, for $(\tau_0,\tau_1)$ satisfying \eqref{eq:tau}, was also verified by exact computation as identities of rational functions (Section~\ref{subsec:formcheck}).

\emph{Step 3: nothing else remains.} We show that $Z_1$ is equal to $\mathsf c_0\tau_0+\mathsf c_1\tau_1$ for some $(\tau_0,\tau_1)$ satisfying \eqref{eq:tau}. To this end, we determine $\tau_0$ and $\tau_1$ pointwise so that two components of $\bar Z:=Z_1-\mathsf c_0\tau_0-\mathsf c_1\tau_1$ vanish. Which two are made to vanish, and which of the remaining components are taken as the unknown $\mathsf V$, is chosen according to the size of $|\lambda|$ as follows (here $\sfC=\frac12(\beta-\alpha)$).
\begin{center}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{55mm}>{\raggedright\arraybackslash}p{68mm}@{}}
\toprule
Range of $\lambda$ & Components of $\bar Z$ which are set to zero & Components of $\bar Z$ which are taken as the unknown $\mathsf V$\\
\midrule
$|\lambda|\le8$ & $T$ and $w$ & $(\sfC,J,\sv)$\\
$|\lambda|\ge8$ & $T$ and $\sfC$ & $(w,\sv)$\\
\bottomrule
\end{tabular}
\end{center}
In both cases, \eqref{eq:polsys} and \eqref{eq:polcon} give a system of linear ordinary differential equations which is closed in $\mathsf V$ alone (for $|\lambda|\le8$, one constraint relation remains).
\begin{proposition}[computer-assisted]\label{prop:pol1cover}
Let $\Rea\lambda\ge0$ and $\Ima\lambda\ge0$. In $\cD$ there is a path joining the center $y=0$ and the sonic point $y=\Ys$ which satisfies the following two conditions.
\begin{enumerate}[label=(\roman*),nosep]
\item On the path, except at both ends, the denominators of the coefficients of the system for $\mathsf V$ do not vanish.
\item On the path, the only solution of the system for $\mathsf V$ (and, for $|\lambda|\le8$, also of the constraint relation) which is bounded near both ends is 0.
\end{enumerate}
\end{proposition}
\begin{proof}
This is by \chkD. The method of verification is the same as for Proposition~\ref{prop:polcover}.
\end{proof}

\emph{Proof that $\mathsf V=0$.} On the segment $(0,\Ys]$, $\mathsf V$ is bounded near $y=0$ and is smooth at $y=\Ys$. Indeed, the perturbation is smooth on $|\by|<\Yc$, so as $y\to0$, $\sfA$, $K$, $T$, $w$ are $O(y)$, $\sfC$ is $O(y^2)$, $J$, $\sv$ are $O(1)$, and $q$ vanishes to exactly first order in $y$ (by \eqref{eq:bgrel}, $q/a\to1-\frac23H(0)^2\ne0$). Since $Z_1$ is smooth at the regular singular point $\Ys$ of \eqref{eq:polsys}, it is analytic there. Indeed, its Taylor series converges to a solution, and the derivatives of all orders of the difference between $Z_1$ and this solution vanish at $\Ys$, so that the difference is 0 as in the proof of Lemma~\ref{lem:pol2}. Hence $Z_1$ extends to a single-valued holomorphic function on the part of $\cD\setminus\{0\}$ with $\Rea y<\Yc$ (Section~\ref{subsec:domain}). The quantity $\mathsf V$ is a linear combination of the components of $Z_1$ whose coefficients are meromorphic functions on $\cD$, so $\mathsf V$ also extends, except to the points where the denominators of the coefficients vanish, and away from these points it satisfies the system for $\mathsf V$. By \eqref{eq:l1col}, the quantity by which one divides in making $\mathsf V$ is $q$ for $|\lambda|\le8$, and (a nonzero constant multiple of) $aW(1+a^2)+\frac23a^2\eta-2a^2-\lambda$ divided by $1-a^2$ for $|\lambda|\ge8$; neither vanishes at $\Ys$. Indeed, at $\Ys$ we have $a_x>0$ (Proposition~\ref{prop:profile}(ii)) and $U>0$ (Proposition~\ref{I:prop:profile}(iii)), so $q<0$ by the formula for $a_x$ in \eqref{eq:bgrel}. Moreover, since $a^2=\frac13$, the formula for $q$ in \eqref{eq:bgrel} gives $2aW=1+\frac23\eta$, so $aW(1+a^2)+\frac23a^2\eta-2a^2-\lambda$ is equal to $\frac23\eta-\lambda$, and at $\Ys$ we have $\frac23\eta=\frac23H(\Ys)^2=3.96\ldots<8$ (Appendix~\ref{I:app:computer}). By \chkD, among the exponents at the center only one has a non-negative real part, and it is an integer (0 for $|\lambda|\le8$, and 1 for $|\lambda|\ge8$), so a $\mathsf V$ bounded on the segment is bounded on a whole neighborhood of $y=0$. Hence, by Proposition~\ref{prop:pol1cover}, $\mathsf V=0$ on the path, and by the identity theorem, $\mathsf V=0$ on $0<y\le\Ys$.

\emph{The perturbation is a change of coordinates.} Take a subinterval of $(0,\Ys)$ on which none of the denominators appearing in the elimination vanishes (they are analytic functions which are not identically 0, so that their zeros are isolated). On it, by \eqref{eq:polcon}, the remaining components of $\bar Z$ also vanish, and $Z_1=\mathsf c_0\tau_0+\mathsf c_1\tau_1$. From the equations for $T$ and $w$ (for $T$ and $\sfC$ when $|\lambda|\ge8$), $(\tau_0,\tau_1)$ satisfies \eqref{eq:tau}. Since the coefficients of \eqref{eq:tau} have no singular point in $0<y<\Yc$, we can extend $(\tau_0,\tau_1)$ from this subinterval to $0<y<\Yc$ as a solution of \eqref{eq:tau}. Then $Z_1-\mathsf c_0\tau_0-\mathsf c_1\tau_1$ is a solution of \eqref{eq:polsys} with $L=2$ which vanishes on the subinterval, and hence for $0<y<\Ys$. Since it is smooth at $y=\Ys$, it vanishes on all of $0<y<\Yc$.

By \eqref{eq:tau}, there is $\sM(s,x)$ with $\pa_a\sM=-\xi_a/R^2$. If $\lambda\ne0$, then $\sM$ can be taken proportional to $e^{\lambda s}$, and $K$ also agrees. If $\lambda=0$, then $\tau_0+a\tau_1=0$, that is, $\xi_s=0$, by the formula for $\lambda K$ in \eqref{eq:l1col}, so $\sM$ does not depend on $s$; since $J=K'$ agrees, $K$ agrees up to an additive constant. Adding a constant to $\sM$ changes only $K$, by a constant, so we can arrange that $K$ agrees as well. Hence on $0<|\by|<\Yc$ the perturbation is $\Lie_\xi(\hg,\hw)$ with $\xi=e^{\lambda s}\hat\xi(\by)$. By Lemma~\ref{lem:center}, $\xi$ is smooth on $|\by|<\Yc$.

\emph{Step 4: outside the light cone.} Solving the linear ordinary differential equation for $(\xi,\hn\xi)$ in the proof of Lemma~\ref{lem:center} outward along the lines with $s$ and $\by/|\by|$ fixed, we extend $\xi$ to a vector field $\tilde\xi$ smooth on all of $\R\times\bar B$. The self-similar solution is preserved by the similarity transformations which shift $s$, so $\tilde\xi$ is also proportional to $e^{\lambda s}$. We may replace $\tilde\xi$ by its even component of degree 1 (nothing changes on $|\by|<\Yc$). Then $(\delta g,\delta\bw)-\Lie_{\tilde\xi}(\hg,\hw)$ is smooth and vanishes on $|\by|<\Yc$.

For this difference, we perform the change of coordinates of Step 1 on $y\ge\Yc$. Equation \eqref{eq:l1gaugeode} has a regular singular point at $y=\Yc$, and the derivatives of all orders of its right-hand side vanish at $y=\Yc$, so there is exactly one solution on $[\Yc,Y]$ whose derivatives of all orders vanish at $y=\Yc$. Indeed, the solutions of the homogeneous equation grow or decay at most like a power of $y-\Yc$, so the integrals in the method of variation of constants, taken from $y=\Yc$, converge and give such a solution, and it is unique for the same reason as in the proof of Lemma~\ref{lem:pol2}. After the change, $Z_1$ is a solution of \eqref{eq:polsys} whose derivatives of all orders vanish at $y=\Yc$, so it vanishes on $[\Yc,Y]$. Also $K$ vanishes, by $K'=J=0$ and $K(\Yc)=0$. Hence the difference is 0 on $|\by|<\Yc$, and on $|\by|\ge\Yc$ it is a change of coordinates by a smooth vector field whose derivatives of all orders vanish at $|\by|=\Yc$; putting these together, we obtain $\xi=e^{\lambda s}\hat\xi(\by)$, smooth on $\R\times\bar B$, such that $(\delta g,\delta\bw)=\Lie_\xi(\hg,\hw)$. This proves Lemma~\ref{lem:pol1}.

\subsection{Proof of Proposition~\ref{prop:modes}}
\begin{proof}[Proof of Proposition~\ref{prop:modes}]
It suffices to prove the proposition for each degree and parity. The case $l=0$ has been proved in Lemma~\ref{lem:l0}, and the odd perturbations with $l=1$ in Lemma~\ref{lem:axial}, for any $m_0$. We prove the remaining cases by induction on $m_0$. The case $m_0=0$ has been proved in Lemmas~\ref{lem:pol2}, \ref{lem:axial} and~\ref{lem:pol1}, with vector fields of the form $\xi=e^{\lambda s}\hat\xi(\by)$.

Let $m_0\ge1$. The self-similar solution is preserved by the similarity transformations which shift $s$, so the result of applying $(\pa_s-\lambda)^{m_0}$ to \eqref{eq:modeform}, that is, $e^{\lambda s}m_0!\,\phi_{m_0}$, is also a solution of the linearized equations. Hence the perturbation represented by $e^{\lambda s}\phi_{m_0}$ is $\Lie_{e^{\lambda s}\hat\xi}(\hg,\hw)$. In terms of the components used in \eqref{eq:modeform}, the difference between $\Lie_{s^{m_0}e^{\lambda s}\hat\xi}(\hg,\hw)$ and $s^{m_0}\Lie_{e^{\lambda s}\hat\xi}(\hg,\hw)$ has the form of a product of $e^{\lambda s}$ and a polynomial in $s$ of degree at most $m_0-1$. Therefore, subtracting $\Lie_{s^{m_0}e^{\lambda s}\hat\xi}(\hg,\hw)$ from the original perturbation, we reduce to the case of smaller $m_0$.
\end{proof}

\subsection{The structure of the space of growing modes}\label{subsec:Ec}
For an element $\Phi$ of $\Ecc$ in \eqref{eq:Ec}, $e^{s\cL}\Phi$ represents a solution of the linearized \eqref{eq:EE}. Since $\Ecc$ is finite-dimensional and preserved by rotations and by $\cL$, $\Phi$ has only components of spherical harmonics of finitely many degrees, and the solution is a sum of terms of the form \eqref{eq:modeform} for finitely many $\lambda$ with $\Rea\lambda\ge0$. By Proposition~\ref{prop:modes}, there are a smooth vector field $\xi$ and a number $\kappa(\Phi)$ such that
\begin{equation}\label{eq:kappa}
\text{the perturbation represented by}\ e^{s\cL}\Phi=\Lie_\xi(\hg,\hw)+\kappa(\Phi)\,\gm.
\end{equation}

\begin{proposition}\label{prop:Ec}
\begin{enumerate}[label=(\roman*),nosep]
\item $\kappa(\Phi)$ is determined by $\Phi$ alone, $\kappa:\Ecc\to\R$ is linear, and $\kappa\circ\cL=\lambda_1\kappa$.
\item If $\zeta$ is a vector field smooth near $\{s=0\}\times\bar B$, then $\st'(\Lie_\zeta(\hg,\hw))$ belongs to the kernel of $\cK$, and $\kappa(\sfP\,\st'(\Lie_\zeta(\hg,\hw)))=0$.
\item $\Phi_1:=\sfP\,\st'(\gm)$ belongs to $\Ecc$, is spherically symmetric, and satisfies $\kappa(\Phi_1)=1$.
\item Setting $\Ex:=\ker\kappa$, we have $\Ecc=\Ex\oplus\R\Phi_1$, and $\Ex$ is preserved by $\cL$ and by the action of $O(3)$. For $\Phi\in\Ex$, a vector field $\xi_\Phi$ smooth on $\R\times\bar B$ such that the perturbation represented by $e^{s\cL}\Phi$ is $\Lie_{\xi_\Phi}(\hg,\hw)$ can be chosen linearly in $\Phi$ and compatibly with the action of $O(3)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) We show that there is no smooth $\xi$ with $\gm=\Lie_\xi(\hg,\hw)$. Suppose there were one. Averaging over $SO(3)$, we may assume that $\xi$ is spherically symmetric. Since $\gm$ does not change the area radius, the $R$ component of $\xi$ is 0. Since $\delta\bw=0$ for $\gm$, we have $d(\xi^t)=0$, that is, $\xi$ is a constant multiple of $\pa_t$. Then the components of $e^{4s}\Lie_\xi\hg$ are proportional to $e^s$, whereas those of $\gm$ are proportional to $e^{\lambda_1s}$, and $\lambda_1\ne1$. This contradicts $\gm\ne0$. Hence $\kappa$ is uniquely determined and is linear. The perturbation represented by $\cL\Phi$ is the derivative in $s$ of the perturbation represented by $\Phi$, namely $(\Lie_{\pa_s}+4)\delta g$ and $(\Lie_{\pa_s}+1)\delta\bw$. Since $\Lie_{\pa_s}\hg=-4\hg$ and $\Lie_{\pa_s}\hw=-\hw$, this operation takes $\Lie_\xi(\hg,\hw)$ to $\Lie_{[\pa_s,\xi]}(\hg,\hw)$, and $\gm$ to $\lambda_1\gm$.

(ii) and (iii). Let $\Psi$ be $\st'(\Lie_\zeta(\hg,\hw))$ in (ii), and $\st'(\gm)$ in (iii).

\emph{Step 1: the solution starting from $\Psi$.} $\Psi$ is the state of a solution of the linearized \eqref{eq:EE}, made so that the linearization of $\cG$ vanishes at $s=0$. Hence $\cK\Psi=0$, and $\sfP\Psi\in\Ecc$ by Lemma~\ref{lem:intertwine}. The perturbation represented by $e^{s\cL}\Psi$ has, for $s\ge0$, the form $\kappa_0\gm+\Lie_{\zeta_1}(\hg,\hw)$. Here $\kappa_0=0$ in (ii) and $\kappa_0=1$ in (iii), and $\zeta_1$ is some vector field. In (iii), this is what was stated about $\st'$ in Section~\ref{subsec:state}. In (ii), $\st'(\Lie_\zeta(\hg,\hw))$ is determined by the values of $\zeta$ and $\pa_s\zeta$ at $s=0$ alone. Let $\zeta_1$ be the solution on $s\ge0$ of the linear wave equation $\hn^\mu\hn_\mu\zeta_1^\nu+\hat\Ric^\nu{}_\mu\zeta_1^\mu=0$ with these as initial values. This equation expresses that the linearization of $\cG$ vanishes for $\Lie_{\zeta_1}(\hg,\hw)$, so $\Lie_{\zeta_1}(\hg,\hw)$ is a solution of the linearized \eqref{eq:reduced}, and its state at $s=0$ is equal to $\Psi$.

\emph{Step 2: removing the decaying part.} By \eqref{eq:decay}, $e^{s\cL}(1-\sfP)\Psi$ is $O(e^{-\nu s})$ as $s\to\infty$, including derivatives of all orders. The perturbation represented by $e^{s\cL}\sfP\Psi$ is given by \eqref{eq:kappa}. Hence, for $\kappa_1:=\kappa_0-\kappa(\sfP\Psi)$ and some vector field $\zeta_2$,
\[
\kappa_1\gm+\Lie_{\zeta_2}(\hg,\hw)=O(e^{-\nu s}).
\]
Here $O(e^{-\nu s})$ is an estimate for the components of $e^{4s}\delta g$ and $e^s\delta\bw$ in the coordinates $(s,\by)$ and their derivatives. Averaging over $SO(3)$, we may assume that $\zeta_2=\zeta_2^t\pa_t+\zeta_2^R\pa_R$ is spherically symmetric.

\emph{Step 3: $\kappa_1=0$.} From the $\delta\bw$ part we obtain $d(\zeta_2^t)=O(e^{-(1+\nu)s})$, that is, $\zeta_2^t=c+O(e^{-(1+\nu)s})$ for some constant $c$. From the change of the area radius, $\zeta_2^R=R\cdot O(e^{-\nu s})$. Since $\pa_t=e^s(\pa_s+2y^k\pa_{y^k})$ and $R\pa_R=y^k\pa_{y^k}$, the components of $\zeta_2-c\,\pa_t$ in the coordinates $(s,\by)$ are $O(e^{-\nu s})$, and hence $\kappa_1\gm+c\Lie_{\pa_t}(\hg,\hw)=O(e^{-\nu s})$. The components of the first and second terms on the left-hand side are proportional to $e^{\lambda_1s}$ and $e^s$, respectively, and $\lambda_1\ne1$, so $\kappa_1=0$, that is, $\kappa(\sfP\Psi)=\kappa_0$. This gives (ii) and, in (iii), $\kappa(\Phi_1)=1$. Since $\gm$ is spherically symmetric, so is $\Phi_1$.

(iv) The first statement follows from (i) and (iii). For $\xi_\Phi$, it suffices to choose it on a basis of $\Ex$, extend linearly, and average over $O(3)$.
\end{proof}
By (i) and (iii), $\cL\Phi_1-\lambda_1\Phi_1\in\Ex$. Whether this element is 0 is not used in what follows. We denote by $\pi_{\rm x}$ the projection onto $\Ex$ for the decomposition $\Ecc=\Ex\oplus\R\Phi_1$.

\section{The outcome of the growing mode: two spherically symmetric solutions}\label{sec:family}

By the preceding section, apart from those that amount only to changes of coordinates, the only modes that do not decay are the constant multiples of the spherically symmetric $\gm$. In this section we construct the two spherically symmetric solutions that depart from the self-similar solution in the positive and the negative direction of $\gm$ (Lemma~\ref{lem:smallamp}), and we determine their outcome by rigorous computer-assisted computations (Proposition~\ref{prop:family}). For the solution that departs in the positive direction a closed trapped surface forms, and for the solution that departs in the negative direction the fluid turns around to expansion and becomes dilute.

\subsection{Where the solutions begin to depart from the self-similar solution}
We take $\varpi$ of \eqref{eq:sphpert} and the vector field $\upsilon\by/|\by|$ as unknowns.

\begin{lemma}\label{lem:smallamp}
Let $\sigma\in\{1,-1\}$ and $Y'>0.087$. There exist a number $s_-$ and a spherically symmetric solution \eqref{eq:sphpert} of \eqref{I:eq:red}, smooth on $(-\infty,s_-]\times\{|\by|\le Y'\}$, such that for all $k\ge0$ and all $s\le s_-$
\begin{equation}\label{eq:smallamp}
\Bigl\|(\varpi,\upsilon\by/|\by|)-\sigma e^{\lambda_1s}(\omega_1,u_1\by/|\by|)\Bigr\|_{C^k}\le C_ke^{2\lambda_1s}
\end{equation}
and such a solution is unique. Here $\|\cdot\|_{C^k}$ is the maximum over $\{s\}\times\{|\by|\le Y'\}$ of the derivatives with respect to $(s,\by)$ of order at most $k$.
\end{lemma}
\begin{proof}
\emph{Preparation.} The functions $\omega$ and $u$ of Section~\ref{I:sec:linear} are $\varpi$ and $\upsilon$ here, and the ball $B'$ there is $\{|\by|<0.087\}$ in the coordinates $\by$. We write $\norm v_j$ for the norm of the pair $v:=(\sqrt3\,\Gb\varpi,\ \upsilon\,\by/|\by|)$ given by the integrals over $B'$ of the squares of its derivatives of order at most $j$ (since $\bx=x(|\by|)\by/|\by|$ is a smooth change of coordinates, the norms defined with derivatives in $\bx$ and in $\by$ are equivalent). In this section we write the equation \eqref{eq:pert2} for $v$ as $\pa_sv=\cL'v+\cN'(v)$. We take an integer $N\ge10$. We use Proposition~\ref{prop:spectrum}(iii) at orders $N-1$ and $N-2$, and also Lemma~\ref{lem:nonlin}, Lemma~\ref{lem:local} and Lemma~\ref{lem:top}. The number $\delta_0$ is that of Lemma~\ref{lem:top}, and $C$ denotes a constant depending on $N$. We set
\[
\mathsf g_1:=(\sqrt3\,\Gb\omega_1,\ u_1\by/|\by|),\qquad\epsilon(s):=e^{\lambda_1s}.
\]
By Proposition~\ref{prop:spectrum}(ii), $e^{s\cL'}\mathsf g_1=\epsilon(s)\mathsf g_1$.

\emph{Step 1: uniform estimates for solutions starting at early times.} For a natural number $n$, let $v_n$ be the solution with $v_n(-n)=\sigma\epsilon(-n)\mathsf g_1$, and set $W_n:=v_n-\sigma\epsilon\,\mathsf g_1$. Then $W_n(-n)=0$ and $\pa_sW_n=\cL'W_n+\cN'(v_n)$. We show that, for suitably chosen numbers $\mathsf K,\mathsf A$ and $s_N$ not depending on $n$, the solution $v_n$ is defined for $-n\le s\le s_N$ and
\begin{equation}\label{eq:smallboot}
\norm{v_n(s)}_N\le\mathsf K\epsilon(s),\qquad\norm{W_n(s)}_{N-1}\le\mathsf A\epsilon(s)^2.
\end{equation}
If \eqref{eq:smallboot} holds up to $s$ and $\mathsf K\epsilon(s)<\delta_0$, then Proposition~\ref{prop:spectrum}(iii) and \eqref{eq:Nest} give
\[
\norm{W_n(s)}_{N-1}\le C\int_{-n}^se^{\lambda_1(s-s')}\mathsf K^2\epsilon(s')^2ds'\le\frac C{\lambda_1}\mathsf K^2\epsilon(s)^2
\]
and \eqref{eq:top} gives
\[
\norm{v_n(s)}_N\le C\bigl\{2\norm{\mathsf g_1}_N\,\epsilon(s)+(\mathsf A+\mathsf K^2)\epsilon(s)^2\bigr\}.
\]
We set $\mathsf K:=8C\norm{\mathsf g_1}_N$ and $\mathsf A:=2C\mathsf K^2/\lambda_1$, and choose $s_N$ so that $C(\mathsf A+\mathsf K^2)\epsilon(s_N)\le\mathsf K/4$ and $\mathsf K\epsilon(s_N)<\delta_0$. Then the right-hand sides are at most $\frac12\mathsf A\epsilon^2$ and $\frac12\mathsf K\epsilon$, respectively. As long as $\norm{v_n}_N<\delta_0$, the solution extends and remains smooth (Lemma~\ref{lem:local}). Hence, by continuity, $v_n$ is defined on the whole of $[-n,s_N]$, and \eqref{eq:smallboot} holds there.

\emph{Step 2: the limit $n\to\infty$.} For $n<n'$, set $w:=v_n-v_{n'}$, and define a function $\mathsf q$ by $\mathsf q(s):=\sup_{-n\le s'\le s}\epsilon(s')^{-1}\norm{w(s')}_{N-1}$. We have $\norm{w(-n)}_{N-1}=\norm{W_{n'}(-n)}_{N-1}\le\mathsf A\epsilon(-n)^2$. By Proposition~\ref{prop:spectrum}(iii) and the second inequality of \eqref{eq:Nest},
\[
\norm{w(s)}_{N-2}\le C\epsilon(s)\Bigl\{\frac{\norm{w(-n)}_{N-1}}{\epsilon(-n)}+\int_{-n}^s2\mathsf K\epsilon(s')\,\mathsf q(s)\,ds'\Bigr\}\le C'\epsilon(s)\bigl\{\epsilon(-n)+\epsilon(s)\mathsf q(s)\bigr\}.
\]
Substituting this into \eqref{eq:topdiff}, we obtain $\mathsf q(s)\le C''\{\epsilon(-n)+\epsilon(s_N)\mathsf q(s)\}$. If we take $s_N$ smaller still, so that $C''\epsilon(s_N)\le\frac12$, then $\mathsf q(s)\le2C''\epsilon(-n)$. Therefore $v_n$ converges, in the norm with derivatives of order up to $N-1$, uniformly on compact subsets of $(-\infty,s_N]$. The limit $v$ is a solution and satisfies $\norm{v-\sigma\epsilon\,\mathsf g_1}_{N-1}\le\mathsf A\epsilon^2$.

\emph{Step 3: smoothness.} Since $v_n$ does not depend on $N$, $v$ does not depend on $N$ either. As $N$ can be taken arbitrarily large and the $C^1$ norm of $v$ is bounded for $s\le s_{10}$, the standard results on the regularity of solutions of quasilinear symmetric hyperbolic systems \cite{Majda} show that $v$ is smooth for $s\le s_{10}$. Derivatives with respect to $s$ can be converted into derivatives with respect to $\by$ by means of the equation. Hence \eqref{eq:smallamp} holds on $B'$ (when $k$ is large, on the part $s_N\le s\le s_{10}$ the left-hand side is bounded and $e^{2\lambda_1s}$ is bounded below by a positive constant, so it suffices to take $C_k$ large).

\emph{Step 4: extension to $|\by|\le Y'$.} As in Step 2 of the proof of Lemma~\ref{lem:local}, we include among the unknowns also the difference $\tilde\bG$ between $\bG$, which represents the mass, and its value for the self-similar solution, and treat the equations as a symmetric hyperbolic system. Its characteristics are the sound characteristics, the fluid particle world lines and the characteristics of \eqref{eq:Gs} (lines along which $|\by|$ grows in proportion to $e^{2s}$). By Proposition~\ref{I:prop:profile}(ii) and the inequality $P>0$ shown in Section~\ref{subsec:order}, $a>1/\sqrt3$ for $y>\Ys$, so that all of them move outward there when viewed in the coordinates $(s,\by)$. Hence there is a number $s'$ such that, for solutions close to the self-similar solution, a characteristic followed into the past from a point of $\{|\by|\le Y'\}$ for the time $s'$ ends in $\{|\by|\le0.08\}$. Consequently, the solution on $\{s\}\times\{|\by|\le Y'\}$ is determined by its values on $\{s-s'\}\times B'$ alone. If $s$ is sufficiently close to $-\infty$, the perturbation at $s-s'$ is small together with its derivatives of order up to 10, so the solution extends over this range for the finite time $s'$ with bounded derivatives of order up to one, and is smooth \cite{Kato,Majda} (the range of $s$ for which this extension is possible does not depend on $k$ in \eqref{eq:smallamp}). That the extension is a solution of the original equations is seen as in Step 4 of the proof of Lemma~\ref{lem:local}.

Let $v^{\rm a}$ be the triple consisting of $(\varpi,\upsilon\by/|\by|)=\sigma e^{\lambda_1s}(\omega_1,u_1\by/|\by|)$ and the $\tilde\bG$ determined by the linearized relation $\dv_{\by}\tilde\bG=4H^4\varpi$, and let $W$ be the difference between the triple $(\varpi,\upsilon\by/|\by|,\tilde\bG)$ of the extended solution and $v^{\rm a}$. Since $e^{\lambda_1s}(\omega_1,u_1)$ is a smooth solution of the linearized equations for all $y\ge0$ (Proposition~\ref{prop:spectrum}(ii)), $v^{\rm a}$ satisfies the equations before linearization with an error bounded, in derivatives of every order, by $C_ke^{2\lambda_1s}$. Therefore $W$ satisfies a linear symmetric hyperbolic system, whose coefficients are smooth functions of the two triples and their first derivatives, with this error added. At $s-s'$, the derivatives of $W$ of each order are at most $C_ke^{2\lambda_1s}$ by \eqref{eq:smallamp} on $B'$ (for the component $\tilde\bG$ we also use Lemma~\ref{lem:G}). Since the characteristics move outward, energy estimates over the finite time $s'$, applied to the differentiated equations, show that the derivatives of $W$ of each order are at most $C_ke^{2\lambda_1s}$ on $\{|\by|\le Y'\}$ as well. That is, \eqref{eq:smallamp} holds also on $\{|\by|\le Y'\}$.

\emph{Step 5: uniqueness.} Let $v,v'$ be two solutions satisfying the conditions. If the estimate for $\mathsf q$ in Step 2 is started from an arbitrary $s_0$ instead of $-n$, then, where $s$ is sufficiently close to $-\infty$, we have on $B'$
\[
\epsilon(s)^{-1}\norm{(v-v')(s)}_{N-1}\le C\epsilon(s_0)^{-1}\norm{(v-v')(s_0)}_{N-1}\le C\epsilon(s_0).
\]
Letting $s_0\to-\infty$ gives $v=v'$. For later $s$, $v=v'$ follows from the uniqueness of solutions for given initial values. The agreement on $\{|\by|\le Y'\}$ follows from the fact that the solution there is determined by its values on $B'$ alone.
\end{proof}

For the solutions with $\sigma=1$ and $\sigma=-1$, we set $z:=\sigma e^{\lambda_1s}$ and define
\[
H(z,y):=H(y)e^{\varpi(s,y)},\qquad V(z,y):=V(y)+\upsilon(s,y),\qquad H(0,y):=H(y),\quad V(0,y):=V(y).
\]
Then \eqref{eq:smallamp} says that, as $z\to0$,
\begin{equation}\label{II:eq:Uexp}
\log H(z,y)=\log H(y)+z\,\omega_1(y)+O(z^2),\qquad V(z,y)=V(y)+z\,u_1(y)+O(z^2).
\end{equation}
Here the terms $O(z^2)$ remain $O(z^2)$ after any number of differentiations by $z\pa_z$ and $\pa_{\by}$ (for $V$, this is a statement on the vector field obtained by multiplying the remainder by $\by/|\by|$). Since the equations do not contain $s$ explicitly, adding a constant to $s$ again gives a solution. Hence, for every $z_0\ne0$,
\begin{equation}\label{II:eq:family}
f=e^sH(z_0e^{\lambda_1s},y),\qquad V=V(z_0e^{\lambda_1s},y),\qquad s=-\log(-t),\ y=\frac R{t^2}
\end{equation}
is a solution of \eqref{I:eq:red}. We write $\cU[z_0]$ for the pair of gravitational field and fluid that it defines. Here $z_0$ is the value of $z$ at $s=0$. By the operation of rescaling solutions (end of Section~\ref{subsec:sscoord}),
\begin{equation}\label{II:eq:Ushift}
e^{4S}\,\theta_S^*(\text{metric of }\cU[z_0]),\ e^S\,\theta_S^*(\text{one-form of }\cU[z_0])\quad\text{form the pair}\quad\cU[z_0e^{\lambda_1S}].
\end{equation}
That is, all the $\cU[z_0]$ with $z_0>0$ are rescalings of a single spacetime. The same is true for $z_0<0$.

\subsection{The range followed by computer}
We set $z_+:=4.6$, $z_-:=-3$ and $Y_1:=0.2799999997$. Precisely, $z_+$ is the double precision number closest to $4.6$, which is smaller than $4.6$ by less than $4\times10^{-16}$; where $4.6$ is written as a value of $z$ below, this number is meant. For $\cU[z_\pm]$, the time at which $z=z_\pm$ is $s=0$, that is, $t=-1$. We therefore set $t':=t+1$. The range $t'\le0$ corresponds to $|z|\le|z_\pm|$.

\begin{proposition}[computer-assisted]\label{prop:family}
\begin{enumerate}[label=(\roman*),nosep]
\item $H(z,y)$ and $V(z,y)$ extend to the range $z_-\le z\le z_+$, $0\le y\le Y_1$, and \eqref{II:eq:family} is a smooth solution of \eqref{I:eq:red} in this range. Moreover, $H\ge0.70$ and $\Gamma^2\ge0.23$.
\item Set $F(z,y):=2y+\dfrac{V-\Gamma}H$ (this is the speed of ingoing radial light viewed in the coordinates $(s,y)$). For $z<0$ let $\vartheta:=0.0033$ and $\vartheta':=0$, and for $z>0$ let $\vartheta:=0.0005$ and $\vartheta':=0.006$. For $z_-\le z\le z_+$, $z\ne0$,
\begin{equation}\label{eq:barrier}
F(z,\Yc+\vartheta|z|)<\lambda_1\vartheta|z|
\end{equation}
and in the same range
\begin{equation}\label{eq:barrier2}
F(z,\Yc-\vartheta'|z|)>-\lambda_1\vartheta'|z|.
\end{equation}
\item $\cU[z_-]$ extends to $t'>0$ as follows. There is a continuous polygonal function $\rho_-$ on $[0,T_-]$ with $\rho_-(0)=0.2121$, $\rho_-(T_-)=0$ and $T_-<0.4843$, and $\cU[z_-]$ extends as a smooth solution of \eqref{I:eq:red} up to $\{0\le t'\le T_-,\ 0\le R\le\rho_-(t')+0.05\}$. For $R\le\rho_-(t')$,
\[
0.29\le f\le4.57,\qquad\Gamma\ge0.85,\qquad\pa_RV+\frac{2V}R\ge4.9
\]
and on the polygonal line $\rho_-'>f^{-1}(V-\Gamma)$ (at the corners this holds for both the left and the right slope).
\item $\cU[z_+]$ extends to $t'>0$ as follows. There are a smooth increasing function $R_{\mathrm e}$ and a continuous polygonal function $\rho_+$ on $[0,T_+]$ such that $|R_{\mathrm e}(t')-(0.025+0.05\,t')|\le2\times10^{-5}$, $\rho_+(0)=0.2045$, $\rho_+(T_+)=R_{\mathrm e}(T_+)$ and $T_+<0.3170$, and $\cU[z_+]$ extends as a smooth solution of \eqref{I:eq:red} up to $\{0\le t'\le T_+,\ R_{\mathrm e}(t')\le R\le\rho_+(t')+0.05\}$. For $R_{\mathrm e}(t')\le R\le\rho_+(t')$ we have $0.70\le f\le5.40$ and $\Gamma\ge0.33$, and on $\rho_+$ we have $\rho_+'>f^{-1}(V-\Gamma)$. On $R=R_{\mathrm e}(t')$,
\begin{equation}\label{eq:trapped}
\Gamma+V\le-0.0628,\qquad R_{\mathrm e}'(t')-f^{-1}(V+\Gamma)\ge0.061.
\end{equation}
The solution is smooth also on $t'=0$, $R\le R_{\mathrm e}(0)$, and there $\Gamma>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
This follows from Check 6 of Appendix~\ref{app:computer} (Section~\ref{subsec:chkF}). The idea is as follows.

\emph{Step 1: a differential inequality for the difference from an approximate solution.} We use an explicit approximate solution which is a polynomial of degree 150 in $z$ and whose coefficients of $z^0$ and $z^1$ are determined by the true $(H,V)$ and the true $(\omega_1,u_1)$. We measure the size of the difference by the quantity $\cE(z)$ (\eqref{eq:energy}), built from an energy containing derivatives up to third order. The differential inequality
\begin{equation}\label{eq:Eineq}
\frac{d\cE}{ds}\le\kappa(z)\cE+\mathsf C(z)\cE^2+\varrho(z)\qquad(|z|=e^{\lambda_1s})
\end{equation}
holds as long as the following three conditions are satisfied: $\cE\le10^{-5}$; the ratio of $\Gamma^2$ for the true solution to that for the approximate solution lies between $0.999$ and $1.001$; and both sound characteristics move outward at the outer end $y=Y_1$ (the equation for the mass in \eqref{eq:hum} contains no derivative with respect to $y$, so it needs no condition there). Here $\kappa,\mathsf C,\varrho$ are explicit functions obtained rigorously; for $|z|\le0.1$, $\kappa$ and $\mathsf C$ are constants, $\varrho=\varrho_2z^2$, and $\kappa\le9.56<2\lambda_1$. The conditions on the ratio of $\Gamma^2$ and on the sound characteristics are satisfied if $\cE$ is small (because, for the approximate solution, $H$ and $\Gamma^2$ are bounded below by positive numbers and both sound characteristics move outward at $y=Y_1$ with positive speed). That they are satisfied for the values of $\cE$ in the range used in the integration below is verified within the computations of the appendix. We set $\mathsf b:=2\varrho_2/(2\lambda_1-\kappa)$.

\emph{Step 2: small $|z|$.} The solution of Lemma~\ref{lem:smallamp} (with $Y'>Y_1$) and this approximate solution are both of the form $(H(y),V(y))+z(\omega_1H,u_1)+O(z^2)$, where the terms $O(z^2)$ remain $O(z^2)$ after differentiations with respect to $\by$. The quantity $\cE$ is built from the differences of $\log H$, of $V/y$, and of the mass divided by $y^3$, and from their derivatives with respect to $y^2$. All of these are controlled by derivatives with respect to $\by$, because $V/y=\int_0^1\pa_yV(z,ry)\,dr$, the mass of the true solution divided by $y^3$ is $\int_0^1H(z,ry)^4r^2dr$, and $\pa g/\pa(y^2)=\frac12\int_0^1g''(ry)\,dr$ for every smooth even function $g$; the mass of the approximate solution is a separate polynomial in $z$, whose terms of order $z^0$ and $z^1$ agree with those of the true solution. Hence there is a number $C_0$ such that $\cE\le C_0z^2$ as $z\to0$ (the size of $C_0$ need not be known). Set $\delta:=\frac14(2\lambda_1-\kappa)>0$. If $|z|$ is sufficiently small, all the conditions of Step 1 are satisfied and $\mathsf C\,C_0z^2\le\delta$, so that $d\cE/ds\le(\kappa+\delta)\cE+\varrho_2z^2$. Integrating from $s_0<s$ gives
\[
\cE(s)\le C_0\,e^{(\kappa+\delta)(s-s_0)+2\lambda_1s_0}+\frac{\varrho_2e^{2\lambda_1s}}{2\lambda_1-\kappa-\delta}.
\]
Since $\kappa+\delta<2\lambda_1$, the first term tends to 0 as $s_0\to-\infty$. The second term is equal to $\frac23\mathsf bz^2$. Hence $\cE<\mathsf bz^2$ where $z\ne0$ and $|z|$ is small.

\emph{Step 3: the whole range $|z|\le0.1$.} We verify within the computations of the appendix that $\kappa\mathsf bz^2+\mathsf C\mathsf b^2z^4+\varrho_2z^2<2\lambda_1\mathsf bz^2$ for $0<|z|\le0.1$. The right-hand side is the derivative of $\mathsf bz^2$ with respect to $s$, so comparison with \eqref{eq:Eineq} shows that $\cE$ cannot reach $\mathsf bz^2$ from below. Hence $\cE<\mathsf bz^2$ on the whole range $0<|z|\le0.1$.

\emph{Step 4: beyond.} We integrate \eqref{eq:Eineq} successively over small intervals up to $z_\pm$, and further into $t'>0$. Since $\cE$ controls the maxima of $\log H$ and $V\by/|\by|$, regarded as functions on a region of $\R^3$, and of their first derivatives, the solution extends and remains smooth (\cite{Majda}, Section~\ref{subsec:chkF}). The inequalities in (i) to (iv) are verified from the values of the approximate solution and the upper bound for the difference, by computations with error bounds.
\end{proof}

\emph{Meaning of the proposition.} The quantity $\pa_RV+2V/R$ is equal to the expansion $\dv\mathsf u:=\nabla_\mu\mathsf u^\mu$ of the fluid. Indeed, $\nabla_\mu(f^2\bw^\mu)=0$ and $\bw^\mu=f\,\mathsf u^\mu$ give $\mathsf u(f)=-\frac f3\dv\mathsf u$, and it suffices to compare this with the first equation of \eqref{I:eq:red}. Hence, in the range of (iii), $\dv\mathsf u\ge4.9$, and the density keeps decreasing along every fluid particle. This is used in Theorem~\ref{thm:exit}(ii). The first inequality of \eqref{eq:trapped} in (iv) expresses that the sphere $R=R_{\mathrm e}(t')$ is a closed trapped surface. By the second, the hypersurface $\{R=R_{\mathrm e}(t')\}$ swept out by these spheres is a spacelike hypersurface that moves outward faster than outgoing light. Here even outgoing light proceeds in the direction of decreasing area radius. These facts are used in Theorem~\ref{thm:exit}(iii).

\subsection{The range reached by light}
\begin{lemma}\label{lem:rays}
Let $z_0\ne0$ and set $z(s):=z_0e^{\lambda_1s}$. According to the sign of $z_0$, we write $z_\pm$ for $z_+$ or $z_-$ (and similarly for $\vartheta$, $\vartheta'$, $\rho_\pm$, $T_\pm$). In $\cU[z_0]$, consider an ingoing radial null geodesic emanating from a point $(s_0,y_0)$ with $|z(s_0)|\le|z_\pm|$, up to the time when it reaches the center.
\begin{enumerate}[label=(\roman*),nosep]
\item If $y_0\le\Yc+\vartheta|z(s_0)|$, then the ray remains in $y\le\Yc+\vartheta|z(s)|$ until $|z|=|z_\pm|$. After that, in the coordinates $(t',R)$ rescaled so that the time at which $|z|=|z_\pm|$ is $t'=0$, it remains in $R\le\rho_\pm(t')$. In particular, if $z_0<0$, it reaches the center at some time $t'\le T_-$. If $z_0>0$, then at some time $t'\le T_+$ it reaches the center, or $\{t'=0,\ R\le R_{\mathrm e}(0)\}$, or $\{R=R_{\mathrm e}(t')\}$.
\item If $y_0\ge\Yc-\vartheta'|z(s_0)|$, then, as long as the ray is in $y\le Y_1$, it remains in $y\ge\Yc-\vartheta'|z(s)|$ until $|z|=|z_\pm|$. In particular, if it is in $y\le Y_1$ until $|z|=|z_\pm|$, then $y\ge0.174$ at that time.
\end{enumerate}
Statement (i) holds also for curves whose radial speed (counted positive in the outward direction), viewed in the coordinates $(s,y)$ and $(t',R)$, is at most that of ingoing radial light, and (ii) for curves whose radial speed is at least that. What (i) says about reaching the center or another set is meant for curves that are continued until then.
\end{lemma}
\begin{proof}
(i) Since $|z|=e^{\lambda_1s}|z_0|$, we have $\frac d{ds}(\Yc+\vartheta|z|)=\lambda_1\vartheta|z|$. By \eqref{eq:barrier}, even if the ray reaches the boundary $y=\Yc+\vartheta|z|$ from below, its speed there is strictly smaller than that of the boundary, so it does not cross the boundary. At the time when $|z|=|z_\pm|$, we have $y\le\Yc+3\times0.0033<0.2121=\rho_-(0)$ if $z_0<0$, and $y\le\Yc+4.6\times0.0005<0.2045=\rho_+(0)$ if $z_0>0$; thereafter the claim follows in the same way from the inequalities for the slopes of the polygonal lines in Proposition~\ref{prop:family}(iii) and (iv).

(ii) This follows from \eqref{eq:barrier2} in the same way as (i). The last statement of (ii) holds because $\Yc-4.6\times0.006>0.174$.

The final assertion of the lemma is due to the fact that (i) uses only that the speed of the ray is smaller than that of the boundary, and (ii) only that it is larger.
\end{proof}

\section{Iteration of the operation of advancing time and rescaling}\label{sec:renorm}

In this section we study the development of initial data close to the self-similar solution as follows: each time we have advanced by a fixed time $S$ in the coordinate $s$, we magnify lengths by the factor $e^{2S}$ and choose the coordinates anew. The idea of iterating the operation of advancing time and rescaling, and of counting the number of directions that grow under this operation, was proposed for the spherically symmetric collapse of a radiation fluid by Koike, Hara, and Adachi \cite{KHA,HKA}. By Section~\ref{sec:modes}, there is only one direction that is expanded by this operation, namely the spherically symmetric direction $\gm$. We define a function $\cc$ of the initial data as the size of the component in this direction, referred back to the initial time. If $\cc\ne0$, then after finitely many steps the solution comes close to one of the two spherically symmetric solutions of Section~\ref{sec:family}. The error can be made as small as needed by taking the open set of initial data small.

We choose an integer $\jj\ge700$ such that Proposition~\ref{prop:semigroup}(iii) can be used for $\cL$ and $\cL_\cG$ at all orders not less than $\jj-5$, and we fix it until the end of this paper. The number $\jj$ is taken large because derivatives of high order are used in Part III. The quantities $\nu$, $\sfP$, $\Ecc=\Ex\oplus\R\Phi_1$, $\Eg$, $\kappa$ and so on are those of Section~\ref{sec:linear} and Section~\ref{sec:modes}. Unless stated otherwise, the constants $C$ of this section depend only on $\jj$.

\subsection{Nonlinear estimates}
We say that a state $u=(\tilde h,\bD\tilde h,\tilde\psi)$ smooth on $\bar B$ \emph{satisfies the constraints} if the values at $s=0$ of $g$, $\pa_sg$ and $\bw$ determined by $u$ satisfy $\cG=0$ and $(G_{\mu\nu}-8\pi T_{\mu\nu})N^\nu=0$.

\begin{lemma}\label{lem:nl}
There exist $\delta_2>0$ and $C$ such that the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item Let $S_0>0$. If $\norm u_{\jj}$ is small, depending on $S_0$, then there is a unique smooth solution of \eqref{eq:evol} on $[0,S_0]\times\bar B$ with $\Phi(0)=u$, and $\norm{\Phi(s)}_{\jj}\le C(S_0)\norm u_{\jj}\le\delta_2$. The difference of the solutions $\Phi$, $\Phi'$ for two initial values $u$, $u'$ satisfies $\norm{\Phi(s)-\Phi'(s)}_{\jj-1}\le C(S_0)\norm{u-u'}_{\jj-1}$. If $u$ satisfies the constraints, then $\Phi$ represents a solution of \eqref{eq:EE}.
\item Let $\Phi$ be a smooth solution of \eqref{eq:evol} on $[s_0,s_1]\times\bar B$ with $\norm\Phi_{\jj}\le\delta_2$, and let $\Phi=\Phi^{(1)}+W$ with $\pa_s\Phi^{(1)}=\cL\Phi^{(1)}$. If $\Phi^{(1)}$ is also smooth, then
\begin{equation}\label{eq:topW}
\begin{aligned}
\norm{W(s_1)}_{\jj}\le C\Bigl\{&e^{-(s_1-s_0)}\norm{W(s_0)}_{\jj}\\
&+\sup_{s_0\le s\le s_1}\bigl(\norm{W(s)}_{\jj-1}+\norm{\Phi(s)}_{\jj}^2+\norm{\Phi(s)}_{\jj}\norm{\Phi^{(1)}(s)}_{\jj+1}\bigr)\Bigr\}.
\end{aligned}
\end{equation}
Here $C$ does not depend on $s_1-s_0$.
\item Let $\Phi$, $\Phi'$ be two solutions as in (ii), and let $\delta:=\sup_s\max(\norm\Phi_{\jj},\norm{\Phi'}_{\jj})$, $\Phi-\Phi'=w^{(1)}+W$, where $w^{(1)}$ is smooth and $\pa_sw^{(1)}=\cL w^{(1)}$. Then
\begin{equation}\label{eq:topdW}
\begin{aligned}
\norm{W(s_1)}_{\jj-1}\le C\Bigl\{&e^{-(s_1-s_0)}\norm{W(s_0)}_{\jj-1}\\
&+\sup_{s_0\le s\le s_1}\bigl(\norm{W(s)}_{\jj-2}+\delta\norm{(\Phi-\Phi')(s)}_{\jj-1}+\delta\norm{w^{(1)}(s)}_{\jj}\bigr)\Bigr\}.
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The form of the equations.} Since $a(Y)>1$ at $|\by|=Y$, all characteristics of \eqref{eq:reduced} leave $B$ if $\norm\Phi_{\jj}\le\delta_2$ is small. Hence no boundary condition is needed, and the solution in $B$ is determined by the initial values in $B$ alone. The equations for $\Upsilon$ form a quasilinear symmetric hyperbolic system obtained from \eqref{eq:symlin} by changing the coefficients by $O(|\Phi|)$ (the equations for $\nabla\tilde h$ become symmetric after multiplication by the matrix of the coefficients of $\nabla_i\nabla_j$ when the principal part is written in terms of $\bD$ and $\nabla$; in the self-similar solution this matrix is $\gamma^{ij}$ up to a positive factor, so it is positive definite if $|\Phi|$ is small).

(i) Existence, uniqueness and the estimate for $\norm{\Phi(s)}_{\jj}$ follow from the standard theory \cite{Kato,Majda} of solutions of quasilinear symmetric hyperbolic systems near the solution $0$. The difference of two solutions satisfies a homogeneous linear symmetric hyperbolic system whose coefficients are determined by $\Phi$ and $\Phi'$. First derivatives of $\Phi'$ appear in the coefficients, but since $\norm{\Phi'}_{\jj}$ is bounded, the energy inequality of order $\jj-1$ can be used, and the estimate for the difference follows. The last statement is Lemma~\ref{lem:gauge}.

(ii) $W$ satisfies $\pa_sW=\cL W+\cQ(\Phi)$. The derivatives of highest order in $\cQ(\Phi)$ appear linearly with coefficients $O(|\Phi|)$. Consider the energy $\cE$ of this equation for derivatives of order $\jj$. The terms arising from $\cQ(\Phi)$ are of the following three kinds.
\begin{itemize}[nosep]
\item Terms containing derivatives of highest order of $W$. We move these to the left-hand side and construct $\cE$ with the symmetric matrices of the modified coefficients. By the same computation as in the proof of Proposition~\ref{prop:semigroup}(ii), the contribution of the change of the coefficients is at most $C\norm\Phi_{\jj}\cE$. Since $a(Y)>1$, the boundary terms remain at most 0 if $\delta_2$ is small.
\item Terms containing derivatives of highest order of $\Phi^{(1)}$. Their $L^2$ norm is at most $C\norm\Phi_{\jj}\norm{\Phi^{(1)}}_{\jj+1}$.
\item The remaining terms. By the Sobolev inequality, their $L^2$ norm is at most $C(\norm W_{\jj-1}+\norm\Phi_{\jj}^2)$.
\end{itemize}
Since $\mu_0\jj-\mathsf c_1\ge2$, we have $\frac d{ds}\cE\le-2\cE+C\mathsf r\,\cE^{1/2}$ if $\delta_2$ is small (here $\mathsf r$ is the sum of the upper bounds for the second and third kinds of terms above). Integrating this gives \eqref{eq:topW}.

(iii) $W$ satisfies $\pa_sW=\cL W+\cQ(\Phi)-\cQ(\Phi')$. We carry out the same computation as in (ii) with the energy for derivatives of order $\jj-1$. The terms of $\cQ(\Phi)-\cQ(\Phi')$ containing derivatives of highest order are terms consisting of a coefficient $O(|\Phi|)$ times derivatives of highest order of $\Phi-\Phi'=w^{(1)}+W$, and terms consisting of the difference of the coefficients for $\Phi$ and $\Phi'$ times derivatives of highest order of $\Phi'$. The former are treated as in (ii). In the latter, the order of the derivatives of $\Phi'$ is higher by just 1 than that of $\Phi-\Phi'$, but since $\norm{\Phi'}_{\jj}\le\delta$, their $L^2$ norm is at most $C\delta\norm{\Phi-\Phi'}_{\jj-1}$.
\end{proof}

\subsection{Choosing the coordinates anew}\label{subsec:regauge}
We choose an inner product on $\Ex$ that is invariant under the action of $O(3)$, and let $\phi_1,\dots,\phi_J$ be an orthonormal basis with respect to it. Let $\xi_i:=\xi_{\phi_i}$ be the vector fields of Proposition~\ref{prop:Ec}(iv). Let $\chi$ be a smooth function of $|\by|$ alone that is 1 for $|\by|\le0.205$ and 0 for $|\by|\ge0.21$, and for $\alpha\in\R^J$ let $\Psi_\alpha$ be the time-1 flow of the vector field $\sum_i\alpha_i\chi\xi_i$. If $|\alpha|$ is small, then $\Psi_\alpha$ is defined near $\{|s|\le1\}\times\bar B$, and it is the identity map for $|\by|\ge0.21$. We set
\[
\tilde\phi_i:=\st'\bigl(\Lie_{\chi\xi_i}(\hg,\hw)\bigr).
\]
This is a state smooth on $\bar B$.

\begin{lemma}\label{lem:phit}
$\sfP\tilde\phi_i=\phi_i$.
\end{lemma}
\begin{proof}
The perturbation represented by $e^{s\cL}\phi_i$ is $\Lie_{\xi_i}(\hg,\hw)$, and the linearization of $\cG$ is 0; hence $\phi_i=\st'(\Lie_{\xi_i}(\hg,\hw))$. Therefore $\tilde\phi_i-\phi_i=\st'(\Lie_{(\chi-1)\xi_i}(\hg,\hw))$ is supported in $0.205\le|\by|\le Y$. Solutions of the linearization of \eqref{eq:evol} do not propagate faster than light, and $0.205>\Yc$; hence, by Lemma~\ref{lem:outflow}, $e^{s'\cL}(\tilde\phi_i-\phi_i)=0$ for some $s'$. Since $e^{s'\cL}$ commutes with $\sfP$ and is invertible on $\Euu$, we have $\sfP(\tilde\phi_i-\phi_i)=0$.
\end{proof}

Let $\cN$ be the set of all smooth states $u$ satisfying the constraints and
\begin{equation}\label{eq:norm}
\pi_{\rm x}\pi_{\rm c}\sfP u=0
\end{equation}
and let $\cN(\delta):=\{u\in\cN:\norm u_{\jj}\le\delta\}$. The condition \eqref{eq:norm} expresses that the coordinates have been chosen so that there is no growing mode represented by a change of coordinates. For $u\in\cN$ we set
\begin{equation}\label{eq:zdef}
\sfz(u):=\kappa(\pi_{\rm c}\sfP u)\in\R,\qquad u_{\rm s}:=u-\sfz(u)\Phi_1.
\end{equation}
Here $\sfz$ is given by the values of the bounded linear functional $\kappa\pi_{\rm c}\sfP$ on $\bfH^{\jj-5}$, and $\sfz(u)$ is the size of the component in the direction of $\gm$. For the difference $w=u-u'$ of $u,u'\in\cN$ we define $\sfz(w)$ and $w_{\rm s}$ by the same formulas. The map $w\mapsto w_{\rm s}$ is linear. By \eqref{eq:norm}, $\sfP u=\sfz(u)\Phi_1+\pi_{\rm g}\sfP u$, that is,
\begin{equation}\label{eq:Pus}
\sfP u_{\rm s}=\pi_{\rm g}\sfP u,\qquad\sfP w_{\rm s}=\pi_{\rm g}\sfP w.
\end{equation}
Since $u$ satisfies $\cG=0$ and the constraints, $\cG$ and $\bD\cG$ are 0 at $s=0$. Now $\cK u$ is the value of their linearizations about $\Phi=0$, and is therefore equal to terms of order 2 and higher in $\Phi$. Hence, by \eqref{eq:Pg}, if $u,u'\in\cN(\delta)$ and $\delta\le\delta_2$, then
\begin{equation}\label{eq:Pgquad}
\norm{\sfP u_{\rm s}}\le C\norm u_{\jj}^2,\qquad\norm{\sfP w_{\rm s}}\le C\delta\norm w_{\jj-1}
\end{equation}
(since $\Euu$ is finite dimensional, this does not depend on the choice of the norm).

The next lemma describes how the state changes when the coordinates are changed by $\Psi_\alpha$. We split the solution into the sum of $\zeta$ times a fixed solution $\Phi^\sharp$ of the linearized equations and the remainder $W$, and we show that the state after the change of coordinates is the sum of the corresponding parts and an error of quadratic size. This lemma is used both in the operation of the next subsection and in the construction of the initial state from the initial data (Section~\ref{subsec:initialstate}).

\begin{lemma}[The state after choosing the coordinates anew]\label{lem:regauge}
Let $\Phi^\sharp$ be a solution of $\pa_s\Phi^\sharp=\cL\Phi^\sharp$, smooth in a neighborhood of $[-\frac12,\frac12]\times\bar B$, with $\cK\Phi^\sharp=0$ (it may be 0). Let $\Phi$ be a smooth solution of \eqref{eq:evol} on $[-\frac12,\frac12]\times\bar B$ satisfying $\cG=0$ and the constraints, and let $(g,\bw)$ be the solution of \eqref{eq:EE} that it represents. For $\zeta\in\R$ and small $\alpha\in\R^J$, set $W:=\Phi-\zeta\Phi^\sharp$ and define $E$ by
\begin{equation}\label{eq:regauge}
\st\bigl(\Psi_\alpha^*(g,\bw)\bigr)=\zeta\,\Phi^\sharp(0)+\sum_i\alpha_i\tilde\phi_i+E.
\end{equation}
We write $W'$ and $E'$ for the same quantities for $\Phi'$, $\zeta'$, $\alpha'$. Let $\delta$ be a number not less than any of $|\zeta|$, $|\zeta'|$, $|\alpha|$, $|\alpha'|$, and $\norm{\Phi(s)}_{\jj}$, $\norm{\Phi'(s)}_{\jj}$ for $|s|\le\frac12$, and set
\[
d:=|\zeta-\zeta'|+|\alpha-\alpha'|+\sup_{|s|\le1/2}\norm{(\Phi-\Phi')(s)}_{\jj-1}.
\]
If $\delta$ is small, depending on $\Phi^\sharp$, then the following hold. Here $C$ is a constant depending only on $\jj$, and $C^\sharp$ is a constant depending also on $\Phi^\sharp$.
\begin{enumerate}[label=(\roman*),nosep]
\item $\norm E_{\jj}\le C\norm{W(-\frac14)}_{\jj}+C^\sharp\delta^2$ and $\norm{E-W(0)}_{\jj-1}\le C^\sharp\delta^2$.
\item $\norm{E-E'}_{\jj-1}\le C\norm{(W-W')(-\frac14)}_{\jj-1}+C^\sharp\delta d$ and $\norm{(E-E')-(W-W')(0)}_{\jj-2}\le C^\sharp\delta d$.
\item Set $\delta_0:=|\zeta|+\sup_{|s|\le1/2}\norm{\Phi(s)}_{\jj}$. There is a number $c^\sharp>0$, determined by $\Phi^\sharp$ alone, such that, if $\delta_0$ is small, depending on $\Phi^\sharp$, then there is exactly one $\alpha$ in the range $|\alpha|\le c^\sharp$ with $\st(\Psi_\alpha^*(g,\bw))\in\cN$, and $|\alpha|\le C\norm{\sfP\Phi(0)}+C^\sharp\delta_0^2$. For such $\alpha$, $\alpha'$ for $\Phi$, $\Phi'$,
\[
\Bigl\|\sum_i(\alpha-\alpha')_i\phi_i+\pi_{\rm x}\pi_{\rm c}\sfP(\Phi-\Phi')(0)\Bigr\|\le C^\sharp\delta\Bigl(|\zeta-\zeta'|+\sup_{|s|\le1/2}\norm{(\Phi-\Phi')(s)}_{\jj-1}\Bigr).
\]
If $(g,\bw)$ is invariant under the action of $O(3)$, then $\Psi_\alpha$ commutes with the action of $O(3)$, and $\st(\Psi_\alpha^*(g,\bw))$ is also invariant.
\end{enumerate}
(i) and (ii), including the definitions of $\delta$ and $d$, remain valid with $\jj+1$ in place of $\jj$.
\end{lemma}
\begin{proof}
We write $\mathsf q^\sharp$ and $\mathsf w$ for the components of the metric and the one-form of $\Phi^\sharp$ and $W$, respectively. Then $(g,\bw)=(\hg,\hw)+\zeta\mathsf q^\sharp+\mathsf w$. For the size of pairs on the hypersurface $s=0$ we use $\norm\cdot_j$ as defined before \eqref{eq:stquad}.

\emph{Step 1: splitting into three parts.} Since $\Psi_\alpha^*$ is linear,
\begin{equation}\label{eq:pull}
\Psi_\alpha^*(g,\bw)-(\hg,\hw)=\bigl\{\Psi_\alpha^*(\hg,\hw)-(\hg,\hw)\bigr\}+\zeta\Psi_\alpha^*\mathsf q^\sharp+\Psi_\alpha^*\mathsf w.
\end{equation}
Since $\Psi_\alpha$ is the flow of a smooth vector field, including derivatives of all orders, the first term is $\sum_i\alpha_i\Lie_{\chi\xi_i}(\hg,\hw)+O(|\alpha|^2)$, and the difference between the second term and $\zeta\mathsf q^\sharp$ is at most $C^\sharp|\alpha||\zeta|$.

\emph{Step 2: the third term.} $\Psi_\alpha^*\mathsf w$ and its derivative with respect to $s$ on the hypersurface $s=0$ are determined by $\mathsf w$ and its first derivatives on the hypersurface $\Psi_\alpha(\{0\}\times\bar B)$. If $|\alpha|$ is small, this hypersurface is a spacelike hypersurface lying in $|s|<\frac18$, and it coincides with the hypersurface $s=0$ for $|\by|\ge0.21$. $W$ satisfies a linear symmetric hyperbolic system whose coefficients are determined by $\Phi$, and whose only inhomogeneous term is the one arising from $\zeta\Phi^\sharp$, of size at most $C^\sharp|\zeta|\norm\Phi_{\jj}$. At $|\by|=Y$, all characteristics go outward. Hence the energy inequality between the hypersurface $s=-\frac14$ and the hypersurface $\Psi_\alpha(\{0\}\times\bar B)$ gives
\[
\norm{\Psi_\alpha^*\mathsf w}_{\jj}\le C\norm{W(-\tfrac14)}_{\jj}+C^\sharp\delta^2.
\]
The same estimate holds on the hypersurfaces $\Psi_{\tau\alpha}(\{0\}\times\bar B)$ ($0\le\tau\le1$). Since $\Psi_\alpha^*\mathsf w-\mathsf w$ is the integral with respect to $\tau$ of $\Psi_{\tau\alpha}^*\bigl(\sum_i\alpha_i\Lie_{\chi\xi_i}\mathsf w\bigr)$, using one extra derivative of $\mathsf w$ we obtain $\norm{\Psi_\alpha^*\mathsf w-\mathsf w}_{\jj-1}\le C^\sharp|\alpha|\delta$.

\emph{Step 3: (i).} The norm $\norm\cdot_{\jj}$ of the right-hand side of \eqref{eq:pull} is at most $C^\sharp\delta$; hence, by \eqref{eq:stquad}, $\st(\Psi_\alpha^*(g,\bw))$ differs from the image of the right-hand side of \eqref{eq:pull} under the linear map $\st'$ by at most $C^\sharp\delta^2$. Since $\cK\Phi^\sharp=0$, the linearization of $\cG$ vanishes on $\mathsf q^\sharp$, and $\st'(\mathsf q^\sharp)=\Phi^\sharp(0)$. Hence, by Step 1, the norm $\norm\cdot_{\jj}$ of the difference between $E$ and $\st'(\Psi_\alpha^*\mathsf w)$ is at most $C^\sharp\delta^2$, and the first inequality of (i) follows from Step 2. For the second inequality it suffices to compare $\st'(\mathsf w)$ with $W(0)$. They differ only in the components $\pa_sh_{0\mu}$, and the difference is a linear expression in the linearization of $\cG$ for $W$, that is, in the linearization of $\cG$ for $\Phi$. Since $\Phi$ satisfies $\cG=0$, the linearization of $\cG$ is equal to terms of order 2 and higher in $\Phi$, and is at most $C\delta^2$.

\emph{Step 4: (ii).} We take the difference between \eqref{eq:pull} for $(\Phi,\zeta,\alpha)$ and for $(\Phi',\zeta',\alpha')$. The difference of the first terms is the sum of $\sum_i(\alpha-\alpha')_i\Lie_{\chi\xi_i}(\hg,\hw)$ and a term of size at most $C\delta|\alpha-\alpha'|$. The difference of the second terms is the sum of $(\zeta-\zeta')\mathsf q^\sharp$ and a term of size at most $C^\sharp\delta(|\zeta-\zeta'|+|\alpha-\alpha'|)$. We split the difference of the third terms as
\[
\Psi_\alpha^*(\mathsf w-\mathsf w')+(\Psi_\alpha^*-\Psi_{\alpha'}^*)\mathsf w'.
\]
If one extra derivative of $\mathsf w'$ is used, the latter term is seen to be at most $C^\sharp\delta|\alpha-\alpha'|$ in $\norm\cdot_{\jj-1}$. $W-W'$ satisfies a linear symmetric hyperbolic system whose coefficients are determined by $\Phi$, and whose inhomogeneous terms are the term arising from $(\zeta-\zeta')\Phi^\sharp$ and the difference of the coefficients for $\Phi$ and $\Phi'$ times derivatives of $\Phi'$. At order $\jj-1$ these are at most $C^\sharp\delta d$ (we use $\norm{\Phi'}_{\jj}\le\delta$). Hence, as in Step 2,
\[
\norm{\Psi_\alpha^*(\mathsf w-\mathsf w')}_{\jj-1}\le C\norm{(W-W')(-\tfrac14)}_{\jj-1}+C^\sharp\delta d,\quad\norm{\Psi_\alpha^*(\mathsf w-\mathsf w')-(\mathsf w-\mathsf w')}_{\jj-2}\le C^\sharp\delta d.
\]
Using \eqref{eq:stquad} at order $\jj-1$ and applying $\st'$ as in Step 3, we obtain (ii). The difference between $\st'(\mathsf w-\mathsf w')$ and $(W-W')(0)$ is determined by the difference of the terms of order 2 and higher of $\cG$ for $\Phi$ and $\Phi'$, and is therefore at most $C\delta\norm{(\Phi-\Phi')(0)}_{\jj-1}$.

\emph{Step 5: (iii).} Since $(g,\bw)$ is a solution of \eqref{eq:EE}, $\st(\Psi_\alpha^*(g,\bw))$ satisfies the constraints. Applying $\pi_{\rm x}\pi_{\rm c}\sfP$ to \eqref{eq:regauge}, we see by Lemma~\ref{lem:phit} that \eqref{eq:norm} is equivalent to
\begin{equation}\label{eq:alphaeq}
\sum_i\alpha_i\phi_i=-\pi_{\rm x}\pi_{\rm c}\sfP\bigl\{\zeta\Phi^\sharp(0)+E\bigr\}.
\end{equation}
Here $E$ depends on $\alpha$. Fix $\Phi$ and $\zeta$, and let $|\alpha|,|\alpha'|\le c^\sharp$. By (ii), the right-hand sides for the two values of $\alpha$ differ by at most $C^\sharp(\delta_0+c^\sharp)|\alpha-\alpha'|$, and by (i), the size of the right-hand side is at most $C^\sharp\delta_0+C^\sharp(\delta_0+c^\sharp)^2$. Hence, if we take $c^\sharp$ small and then $\delta_0$ small, the contraction mapping principle shows that there is exactly one solution $\alpha$ in the range $|\alpha|\le c^\sharp$. From $\zeta\Phi^\sharp(0)+W(0)=\Phi(0)$ and the second inequality of (i),
\[
\Bigl\|\sum_i\alpha_i\phi_i+\pi_{\rm x}\pi_{\rm c}\sfP\Phi(0)\Bigr\|\le C^\sharp(\delta_0+|\alpha|)^2
\]
and the estimate for $|\alpha|$ follows. The estimate for the differences follows in the same way from the second inequality of (ii) (the term $C^\sharp\delta|\alpha-\alpha'|$ appearing on the right-hand side can be moved to the left-hand side, because $\delta$ is small).

Suppose that $(g,\bw)$ is invariant under the action of $O(3)$, and let $O\in O(3)$. The choice of $\xi_\Phi$ is compatible with the action of $O(3)$, and $\chi$ is a function of $|\by|$ alone; hence $\Psi_{O\alpha}=O\circ\Psi_\alpha\circ O^{-1}$, where $O\alpha$ is the image of $\alpha$ under $O$. Therefore $O\alpha$ also satisfies the condition. Since $|O\alpha|=|\alpha|$ by the choice of the basis, uniqueness gives $O\alpha=\alpha$.

The last statement holds because the proofs of (i) and (ii) use of $\jj$ only that it satisfies the condition at the beginning of this section.
\end{proof}

\subsection{A single step of the operation}\label{subsec:onestep}
Let $S\ge1$. Let $(g,\bw)$ be the solution whose value at $s=0$ is $u\in\cN$. If $\norm u_{\jj}$ is small, depending on $S$, then it exists on $[0,S+1]\times\bar B$. As stated below \eqref{eq:homothety}, $(e^{4S}\theta_S^*g,e^S\theta_S^*\bw)$ is also a solution of \eqref{eq:EE}, and it is defined on $[-S,1]\times\bar B$. Its state on the hypersurface $\{s=0\}$ is equal to $\Phi(S)$. For $\alpha\in\R^J$ we set
\begin{equation}\label{II:eq:Rdef}
\sfR u:=\st\bigl(\Psi_\alpha^*(e^{4S}\theta_S^*g,\ e^S\theta_S^*\bw)\bigr)
\end{equation}
and we choose $\alpha$ so that $\sfR u$ satisfies \eqref{eq:norm}.

\begin{proposition}\label{prop:step}
There exist numbers $S\ge1$, $\delta_1\in(0,\delta_2]$ and $C_S$ such that for every $u\in\cN(\delta_1)$ there is a unique $\alpha$ satisfying $|\alpha|\le C_S\norm u_{\jj}$ and $\sfR u\in\cN$, and the following holds. Let $u,u'\in\cN(\delta_1)$, $w:=u-u'$ and $\delta:=\max(\norm u_{\jj},\norm{u'}_{\jj})$. Then
\begin{gather}
\norm{(\sfR u)_{\rm s}}_{\jj}\le\tfrac14\norm{u_{\rm s}}_{\jj}+C_S\bigl(|\sfz(u)|+\norm u_{\jj}^2\bigr),\label{eq:R1}\\
\bigl|\sfz(\sfR u-\sfR u')-e^{\lambda_1S}\sfz(w)\bigr|\le C_S\,\delta\,\norm w_{\jj-1},\label{eq:R2}\\
\norm{(\sfR u-\sfR u')_{\rm s}}_{\jj-1}\le\tfrac14\norm{w_{\rm s}}_{\jj-1}+C_S\bigl(|\sfz(w)|+\delta\norm w_{\jj-1}\bigr).\label{eq:R3}
\end{gather}
The solutions $\Phi$, $\Phi'$ of \eqref{eq:evol} with values $u$, $u'$ at $s=0$ are smooth on $[0,S+1]\times\bar B$, and if $\alpha$ and $\alpha'$ denote the vectors $\alpha$ for $u$ and $u'$, then for $0\le s\le S+1$
\begin{equation}\label{eq:stepbd}
\norm{\Phi(s)}_{\jj}\le C_S\norm u_{\jj},\qquad\norm{\Phi(s)-\Phi'(s)}_{\jj-1}\le C_S\norm w_{\jj-1},\qquad|\alpha-\alpha'|\le C_S\norm w_{\jj-1}.
\end{equation}
Moreover, $\sfR0=0$, and if $u$ is invariant under the action of the orthogonal group $O(3)$, then $\Psi_\alpha$ commutes with the action of $O(3)$ and $\sfR u$ is also invariant.
\end{proposition}
\begin{proof}
Here $C$ denotes constants not depending on $S$, and $C_S$ constants depending on $S$; both may differ from one occurrence to the next. The first two inequalities of \eqref{eq:stepbd} follow from Lemma~\ref{lem:nl}(i).

\emph{Step 1: up to the new choice of coordinates.} Set $\Phi(s)=\sfz(u)e^{s\cL}\Phi_1+W(s)$. Then $W(0)=u_{\rm s}$ and $\pa_sW=\cL W+\cQ(\Phi)$. Since $\norm{\cQ(\Phi)}_{\jj-1}\le C_S\norm u_{\jj}^2$ for $0\le s\le S+1$, \eqref{eq:decay} and \eqref{eq:Pgquad} give
\begin{equation}\label{eq:W1}
\norm{W(s)}_{\jj-1}\le Ce^{-\nu s}\norm{u_{\rm s}}_{\jj-1}+C_S\norm u_{\jj}^2,\qquad\norm{\sfP W(s)}\le C_S\norm u_{\jj}^2.
\end{equation}
The function $\Phi^{(1)}:=\sfz(u)e^{s\cL}\Phi_1$ is smooth, and $\norm{\Phi^{(1)}}_{\jj+1}\le C_S\norm u_{\jj}$. Using \eqref{eq:topW} first on $[0,\frac12s]$ and then on $[\frac12s,s]$, we obtain for $S-1\le s\le S+1$
\begin{equation}\label{eq:W2}
\norm{W(s)}_{\jj}\le Ce^{-\nu S/2}\norm{u_{\rm s}}_{\jj}+C_S\norm u_{\jj}^2.
\end{equation}

\emph{Step 2: choosing the coordinates anew.} We use Lemma~\ref{lem:regauge} with $\Phi^\sharp(s):=e^{(s+S)\cL}\Phi_1$ and $\zeta:=\sfz(u)$, taking the state $\Phi(s+S)$ of the rescaled solution in place of $\Phi$. The function $W$ of the lemma is $W(s+S)$, and $C^\sharp$ is a constant depending on $S$. From (i) of the lemma and from \eqref{eq:W1} and \eqref{eq:W2},
\begin{equation}\label{eq:RuE}
\begin{gathered}
\sfR u=\sfz(u)e^{S\cL}\Phi_1+\sum_i\alpha_i\tilde\phi_i+E,\\
\norm E_{\jj}\le Ce^{-\nu S/2}\norm{u_{\rm s}}_{\jj}+C_S(|\alpha|+\norm u_{\jj})^2,\qquad\norm{\sfP E}\le C_S(|\alpha|+\norm u_{\jj})^2.
\end{gathered}
\end{equation}
By (iii), if $\norm u_{\jj}$ is small, there is exactly one small $\alpha$ with $\sfR u\in\cN$. From \eqref{eq:alphaeq} and \eqref{eq:RuE},
\begin{equation}\label{eq:alphabd}
|\alpha|\le C_S(|\sfz(u)|+\norm u_{\jj}^2).
\end{equation}

\emph{Step 3: \eqref{eq:R1}.} We apply $\kappa\pi_{\rm c}\sfP$ to \eqref{eq:RuE}. By Proposition~\ref{prop:Ec}(i), $\kappa(e^{S\cL}\Phi_1)=e^{\lambda_1S}$, and $\kappa(\phi_i)=0$; hence $\sfz(\sfR u)=e^{\lambda_1S}\sfz(u)+O(C_S\norm u_{\jj}^2)$. Therefore
\[
(\sfR u)_{\rm s}=\sfz(u)(e^{S\cL}-e^{\lambda_1S})\Phi_1+\sum_i\alpha_i\tilde\phi_i+E+O(C_S\norm u_{\jj}^2)
\]
and \eqref{eq:alphabd} and \eqref{eq:RuE} give $\norm{(\sfR u)_{\rm s}}_{\jj}\le Ce^{-\nu S/2}\norm{u_{\rm s}}_{\jj}+C_S(|\sfz(u)|+\norm u_{\jj}^2)$. Since $C$ does not depend on $S$, we take $S$ so large that $Ce^{-\nu S/2}\le\frac14$.

\emph{Step 4: differences.} Let $W'$ and $E'$ be the same quantities for $u'$. We have $\Phi-\Phi'=\sfz(w)e^{s\cL}\Phi_1+(W-W')$, where $W-W'$ is equal to $w_{\rm s}$ at $s=0$ and satisfies $\pa_s(W-W')=\cL(W-W')+\cQ(\Phi)-\cQ(\Phi')$. Since $\norm{\cQ(\Phi)-\cQ(\Phi')}_{\jj-2}\le C_S\delta\norm w_{\jj-1}$, it follows as in Step 1, from \eqref{eq:decay}, the second inequality of \eqref{eq:Pgquad} and \eqref{eq:topdW}, that for $S-1\le s\le S+1$
\[
\norm{(W-W')(s)}_{\jj-1}\le Ce^{-\nu S/2}\norm{w_{\rm s}}_{\jj-1}+C_S\delta\norm w_{\jj-1},\qquad\norm{\sfP(W-W')(s)}\le C_S\delta\norm w_{\jj-1}.
\]
From Lemma~\ref{lem:regauge}(ii) and the second inequality of \eqref{eq:stepbd},
\begin{gather*}
\sfR u-\sfR u'=\sfz(w)e^{S\cL}\Phi_1+\sum_i(\alpha-\alpha')_i\tilde\phi_i+(E-E'),\\
\norm{E-E'}_{\jj-1}\le Ce^{-\nu S/2}\norm{w_{\rm s}}_{\jj-1}+C_S\delta(\norm w_{\jj-1}+|\alpha-\alpha'|),\\
\norm{\sfP(E-E')}\le C_S\delta(\norm w_{\jj-1}+|\alpha-\alpha'|)
\end{gather*}
(in the last formula we have used that $\sfP$ is bounded on $\bfH^{\jj-2}$ as well). When $\pi_{\rm x}\pi_{\rm c}\sfP$ is applied to the first formula, the left-hand side is 0; hence $|\alpha-\alpha'|\le C_S(|\sfz(w)|+\delta\norm w_{\jj-1})$ if $\delta$ is small. This contains the third inequality of \eqref{eq:stepbd}. The estimates \eqref{eq:R2} and \eqref{eq:R3} follow as in Step 3 (taking $S$ larger still if necessary).

\emph{Step 5: the remaining statements.} If $u=0$, then $\alpha=0$ satisfies the condition, so that $\sfR0=0$. The statement about the action of $O(3)$ follows from Lemma~\ref{lem:regauge}(iii).
\end{proof}

The number $S$ of Proposition~\ref{prop:step} may be taken as large as we like. For use in Lemma~\ref{lem:infuture}, we take it so that also $S\ge1+\int_0^YH/\Gb\,dy$ (the integral on the right-hand side is the length, measured in the metric $\gamma$, from the center to $|\by|=Y$). From now on until the end of this paper we fix $S$, and we write $C$ for $C_S$ as well. Since $S\ge1$ and $\lambda_1>5$, we have $e^{\lambda_1S}>100$.

\subsection{Iteration of the operation}\label{subsec:iterate}
Let $\sfK>0$. For the difference $w$ of two elements of $\cN$, we consider the condition
\begin{equation}\label{eq:conecond}
\norm{w_{\rm s}}_{\jj-1}\le\sfK|\sfz(w)|.
\end{equation}
It expresses that the component of $w$ in the direction of $\gm$ is not small compared with the other components.

\begin{lemma}\label{lem:cone}
There is $\sfK_0\ge1$ such that for every $\sfK\ge\sfK_0$ there is $\delta_3\in(0,\delta_1]$ for which the following holds for $u,u'\in\cN(\delta_3)$, $w:=u-u'\ne0$, $w':=\sfR u-\sfR u'$ and $\delta:=\max(\norm u_{\jj},\norm{u'}_{\jj})$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $w$ satisfies \eqref{eq:conecond}, then $\sfz(w)\ne0$, $w'$ also satisfies \eqref{eq:conecond}, and $|\sfz(w')-e^{\lambda_1S}\sfz(w)|\le C(\sfK)\,\delta\,|\sfz(w)|$. In particular, $\sfz(w')$ has the same sign as $\sfz(w)$, and $|\sfz(w')|\ge2|\sfz(w)|$.
\item If $w$ does not satisfy \eqref{eq:conecond}, then $\norm{w'_{\rm s}}_{\jj-1}\le\frac12\norm{w_{\rm s}}_{\jj-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $\norm w_{\jj-1}\le\norm{w_{\rm s}}_{\jj-1}+C|\sfz(w)|$. In (a), $\sfz(w)\ne0$ since $w\ne0$, and $\norm w_{\jj-1}\le(\sfK+C)|\sfz(w)|$; hence \eqref{eq:R2} gives the estimate for $\sfz(w')$, and \eqref{eq:R3} gives $\norm{w'_{\rm s}}_{\jj-1}\le(\frac14\sfK+C+C\delta(\sfK+C))|\sfz(w)|\le2\sfK|\sfz(w)|\le\sfK|\sfz(w')|$. In (b), by \eqref{eq:R3}, $\norm{w'_{\rm s}}_{\jj-1}\le(\frac14+C/\sfK+C\delta(1+C/\sfK))\norm{w_{\rm s}}_{\jj-1}$. It suffices to take $\sfK_0$ large and then $\delta_3$ small.
\end{proof}
Part (a) expresses that \eqref{eq:conecond} is preserved under iteration of the operation, and that the component in the direction of $\gm$ at least doubles at each step. Part (b) expresses that, as long as \eqref{eq:conecond} does not hold, the remaining components, other than that in the direction of $\gm$, are at least halved at each step.

\begin{lemma}\label{lem:bdd}
There exist a constant $C$ not depending on $\sfK$, and $\eta_1>0$, such that the following holds. Let $0<\eta\le\eta_1$, $u_0\in\cN$, $\norm{u_0}_{\jj}\le\eta$, and set $u_{n+1}:=\sfR u_n$. If $|\sfz(u_i)|\le\eta$ for $0\le i<n$, then $u_n$ is defined, and $\norm{u_i}_{\jj}\le C\eta\le\delta_3$ for $i\le n$. Furthermore,
\begin{equation}\label{eq:bdd}
\norm{(u_n)_{\rm s}}_{\jj}\le2^{-n}\norm{(u_0)_{\rm s}}_{\jj}+C\sum_{i<n}2^{-(n-1-i)}|\sfz(u_i)|.
\end{equation}
\end{lemma}
\begin{proof}
We take a constant $C_1\ge1$ such that for all $u\in\cN$
\[
\norm u_{\jj}\le\norm{u_{\rm s}}_{\jj}+C_1|\sfz(u)|,\qquad|\sfz(u)|\le C_1\norm u_{\jj},\qquad\norm{u_{\rm s}}_{\jj}\le C_1\norm u_{\jj}.
\]
If $C_S\norm{u_i}_{\jj}\le\frac14$, then the term $C_S\norm{u_i}_{\jj}^2$ on the right-hand side of \eqref{eq:R1} is at most $\frac14(\norm{(u_i)_{\rm s}}_{\jj}+C_1|\sfz(u_i)|)$; hence, with $C_2:=C_S+C_1$,
\begin{equation}\label{eq:halfstep}
\norm{(u_{i+1})_{\rm s}}_{\jj}\le\tfrac12\norm{(u_i)_{\rm s}}_{\jj}+C_2|\sfz(u_i)|.
\end{equation}
We set $C_3:=C_1+2C_2+C_1(e^{\lambda_1S}+1)$ and take $\eta_1$ such that $C_3\eta_1\le\delta_3$, $C_SC_3\eta_1\le\frac14$ and $C_SC_3^2\eta_1\le1$.

We show by induction on $i$ that $\norm{u_i}_{\jj}\le C_3\eta$ for $i\le n$. This is clear for $i=0$. Suppose that it holds for $i\le k$ ($k<n$). Since $C_3\eta\le\delta_3\le\delta_1$, $u_{k+1}$ is defined. Since \eqref{eq:halfstep} holds for $i\le k$ and $|\sfz(u_i)|\le\eta$,
\[
\norm{(u_{k+1})_{\rm s}}_{\jj}\le2^{-(k+1)}\norm{(u_0)_{\rm s}}_{\jj}+C_2\sum_{i\le k}2^{-(k-i)}|\sfz(u_i)|\le(C_1+2C_2)\eta.
\]
Setting $u'=0$ in \eqref{eq:R2}, we obtain $|\sfz(u_{k+1})|\le e^{\lambda_1S}\eta+C_S(C_3\eta)^2\le(e^{\lambda_1S}+1)\eta$. Hence $\norm{u_{k+1}}_{\jj}\le C_3\eta$. The bound \eqref{eq:bdd} was obtained along the way, in the display above. The constants $C_1$, $C_2$, $C_3$ do not depend on $\sfK$ ($\eta_1$ depends on $\sfK$ through $\delta_3$).
\end{proof}

\subsection{From the initial data to the initial state}\label{subsec:initialstate}
We choose an integer $m$ such that Lemma~\ref{lem:early} can be used with $j=\jj+2$ and $s_0=1$, and we fix it until the end of this paper. For a smooth pair $\sd$ on $B_*$ with $\norm{\sd-\sd_*}_{C^m}$ small, let $(g,\bw)$ be the solution of Lemma~\ref{lem:early}. It is defined in a neighborhood of $[-\frac12,\frac12]\times\bar B$. Let $\Phi$ be its state; using Lemma~\ref{lem:regauge}(iii) with $\Phi^\sharp=0$ and $\zeta=0$, we find that there is exactly one small $\alpha\in\R^J$ with $\st(\Psi_\alpha^*(g,\bw))\in\cN$. We write $\alpha(\sd)$ for this $\alpha$ and set
\[
\sfI(\sd):=\st\bigl(\Psi_{\alpha(\sd)}^*(g,\bw)\bigr)\in\cN.
\]
The state $\sfI(\sd)$ is determined by $\sd$ on $B_*$ alone.

Let $\se$ be the perturbation of $(\gd,K)$ that $\gm$ induces on $\Sigma$ over $B_*$. It is a smooth, spherically symmetric pair of symmetric tensors on $B_*$.

\begin{lemma}\label{lem:initial}
If $\epsilon:=\max(\norm{\sd-\sd_*}_{C^m},\norm{\sd'-\sd_*}_{C^m})$ is small, then the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item $|\alpha(\sd)|\le C\norm{\sd-\sd_*}_{C^m}$ and $|\alpha(\sd)-\alpha(\sd')|\le C\norm{\sd-\sd'}_{C^m}$. There is a bounded linear map $\sfI'$ from $C^m(B_*)$ to $\bfH^{\jj-1}$ such that
\begin{equation}\label{eq:Iest}
\norm{\sfI(\sd)}_{\jj}\le C\norm{\sd-\sd_*}_{C^m},\qquad\norm{\sfI(\sd)-\sfI(\sd')-\sfI'(\sd-\sd')}_{\jj-1}\le C\,\epsilon\,\norm{\sd-\sd'}_{C^m}.
\end{equation}
\item $\sfz(\sfI'\se)=1$.
\item If $\sd$ is invariant under the action of $O(3)$, then $\Psi_{\alpha(\sd)}$ commutes with the action of $O(3)$ and $\sfI(\sd)$ is also invariant.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\Phi$ and $\Phi'$ be the states of the solutions of Lemma~\ref{lem:early} for $\sd$ and $\sd'$. For a smooth pair $b$ of symmetric tensors on $B_*$, we write $\dot\Phi_b$ for the state of the solution $(\dot h_b,\dot\psi_b)$ of the linearized equations in Lemma~\ref{lem:early}. It is linear in $b$, and $\norm{\dot\Phi_b}_{\jj+1}\le C\norm b_{C^m}$ for $|s|\le\frac12$. By Lemma~\ref{lem:early}, for $|s|\le\frac12$ we have $\norm\Phi_{\jj+1}\le C\norm{\sd-\sd_*}_{C^m}$, and the difference between $\Phi-\Phi'$ and $\dot\Phi_{\sd-\sd'}$ is at most $C\epsilon\norm{\sd-\sd'}_{C^m}$ in $\norm\cdot_{\jj+1}$.

(i) The two estimates for $\alpha(\sd)$ follow from Lemma~\ref{lem:regauge}(iii). If we define $\dot\alpha(b)\in\R^J$, linear in $b$, by $\sum_i\dot\alpha(b)_i\phi_i=-\pi_{\rm x}\pi_{\rm c}\sfP\dot\Phi_b(0)$, then by the same lemma the difference between $\alpha(\sd)-\alpha(\sd')$ and $\dot\alpha(\sd-\sd')$ is at most $C\epsilon\norm{\sd-\sd'}_{C^m}$. We therefore set
\[
\sfI'b:=\dot\Phi_b(0)+\sum_i\dot\alpha(b)_i\tilde\phi_i.
\]
The first inequality of \eqref{eq:Iest} follows from Lemma~\ref{lem:regauge}(i), and the second from the second inequality of Lemma~\ref{lem:regauge}(ii), used with $\jj+1$ in place of $\jj$.

(ii) The solution of the linearization of \eqref{eq:EE} with initial value $\se$ for which the linearization of $\cG$ vanishes is equal, on the domain of dependence of $B_*$, to $\gm+\Lie_\zeta(\hg,\hw)$ (where $\zeta$ is a smooth vector field). Indeed, the perturbation of the fluid is determined by the perturbation of $(\gd,K)$ through the linearized constraint equations, so the two induce the same perturbation of the initial data on $\Sigma$. Therefore $\sfI'\se=\st'(\gm)+\st'(\Lie_\zeta(\hg,\hw))+\sum_i\dot\alpha(\se)_i\tilde\phi_i$, and $\sfz(\sfI'\se)=1$ follows from Proposition~\ref{prop:Ec}(ii) and (iii), Lemma~\ref{lem:phit} and $\kappa(\phi_i)=0$.

(iii) The construction of the solution of Lemma~\ref{lem:early} is unchanged under the action of $O(3)$; hence, if $\sd$ is invariant, so is the solution. The claim therefore follows from Lemma~\ref{lem:regauge}(iii).
\end{proof}

\subsection{The function $\cc$}\label{subsec:c}
\emph{The order in which the constants are chosen.} The constants used below are chosen in the following order. Each is chosen depending on the earlier ones, and no earlier one is chosen again.
\begin{enumerate}[label=(\arabic*),nosep]
\item The orders of differentiation $\jj$ and $m$. They were fixed at the beginning of this section and in Section~\ref{subsec:initialstate}.
\item The time interval $S$. It was fixed after Proposition~\ref{prop:step}.
\item The constant $\sfK$ of the condition \eqref{eq:conecond}. It is taken large, with $\sfK\ge\sfK_0$, so as to satisfy the finitely many conditions stated in the proof of Proposition~\ref{prop:c} and below \eqref{eq:Uz}, and is then fixed. The number $\delta_3$ of Lemma~\ref{lem:cone} and the number $\eta_1$ of Lemma~\ref{lem:bdd} are determined depending on this $\sfK$.
\item The number $\eta>0$ that determines the upper limit of the size of the states. It is taken small, so as to satisfy finitely many conditions of the form ``smaller than a certain positive number'', determined by $\jj$, $m$, $S$, $\sfK$ and the self-similar solution alone, and is then fixed. The conditions of this section are the following three: $Ce^{\lambda_1S}\eta\le\min(\eta_1,\delta_3)$ (where $C$ is a constant, not depending on $\eta$, that appears in the proofs of Proposition~\ref{prop:c} and Proposition~\ref{prop:shadow}); the condition on the product at the end of the proof of Proposition~\ref{prop:c}(iv); and the condition that, for $|z|,|z'|\le4e^{\lambda_1S}\eta$, the state $\sfU(z)$ of Section~\ref{subsec:compsph} is defined, \eqref{eq:Uz} holds, and, if $z\ne z'$, the difference $\sfU(z)-\sfU(z')$ satisfies \eqref{eq:conecond} and $\sfz(\sfU(z)-\sfU(z'))/(z-z')\ge\frac12$. The remaining conditions are stated where they are used, in the next section, in Part III and in Part IV.
\item The size $\eps_0>0$ of the set of initial data. It is taken small, depending on $\eta$ and the preceding constants.
\end{enumerate}

For some number $\eps_*>0$, $\sfI(\sd)$ is defined for all smooth pairs $\sd$ with $\norm{\sd-\sd_*}_{C^m}<\eps_*$ and satisfies the estimates of Lemma~\ref{lem:initial}.

\begin{proposition}\label{prop:c}
If $\eps_0$ is small (depending on $\eta$), then there is a function $\cc:\cO(m,\eps_0)\to\R$ such that the following hold. Set $u_0:=\sfI(\sd)$ and $u_{n+1}:=\sfR u_n$.
\begin{enumerate}[label=(\roman*),nosep]
\item $\cc(\sd_*)=0$ and $|\cc(\sd)-\cc(\sd')|\le C\norm{\sd-\sd'}_{C^m}$.
\item If $\sd$ and $\sd+r\se$ ($r\in\R$) both belong to $\cO(m,\eps_0)$, then $\cc(\sd+r\se)=\cc(\sd)+r$.
\item If $\cc(\sd)=0$, then $u_n$ is defined for all $n$, and $\norm{u_n}_{\jj}\le C(\frac34)^n\norm{\sd-\sd_*}_{C^m}$.
\item If $\cc(\sd)\ne0$, then there is a smallest $n$ with $|\sfz(u_n)|>\frac12\eta$; if we write $n_{\rm e}=n_{\rm e}(\sd)$ for it, then the sign of $\sfz(u_{n_{\rm e}})$ is the same as that of $\cc(\sd)$, $\frac12\eta<|\sfz(u_{n_{\rm e}})|\le e^{\lambda_1S}\eta$, and
\begin{equation}\label{eq:csize}
C^{-1}\eta\le|\cc(\sd)|\,e^{\lambda_1n_{\rm e}S}\le C\eta.
\end{equation}
Here $C$ does not depend on $\eta$ or $\eps_0$. For $n\le n_{\rm e}$, $\norm{u_n}_{\jj}\le C\eta$.
\item $\cc$ does not depend on the choice of $\eta$. That is, the function constructed in the same way with $\eta$ replaced by a smaller $\eta'$ is equal to the original $\cc$ for those $\sd$ for which both are defined.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1: preparation.} Let $\sfK_1\ge1$ be a constant to be determined later, set $r_0:=\sfK_1\eps_0$, and take $\eps_0$ such that $(1+\sfK_1\norm\se_{C^m})\eps_0<\eps_*$. Let $\sd\in\cO(m,\eps_0)$, and for $|r|\le r_0$ set $u_0(r):=\sfI(\sd+r\se)$ and $u_{n+1}(r):=\sfR u_n(r)$. By Lemma~\ref{lem:initial}, if $\eps_0$ is small, depending on $\sfK_1$, then
\begin{equation}\label{eq:u0r}
\begin{gathered}
\tfrac12\le\frac{\sfz(u_0(r)-u_0(r'))}{r-r'}\le2,\qquad\norm{(u_0(r)-u_0(r'))_{\rm s}}_{\jj-1}\le C|r-r'|,\\
\norm{u_0(r)}_{\jj}\le C(\eps_0+|r|),\qquad|\sfz(u_0(r))-r|\le C\eps_0+C(\eps_0+|r|)^2.
\end{gathered}
\end{equation}
Here $C$ does not depend on $\sfK_1$. Since we take $\sfK\ge2C$, the difference $u_0(r)-u_0(r')$ satisfies \eqref{eq:conecond} when $r\ne r'$.

We say that $r$ \emph{stays} if $u_n(r)$ is defined and $|\sfz(u_n(r))|\le\frac12\eta$ for all $n$. Otherwise, by Lemma~\ref{lem:bdd} there is a smallest $n=n(r)$ with $|\sfz(u_n(r))|>\frac12\eta$. We write $\mathsf s(r)$ for the sign of $\sfz(u_{n(r)}(r))$.

\emph{Step 2: at most one $r$ stays.} If $r\ne r'$ both stay, then Lemma~\ref{lem:cone}(a) gives $|\sfz(u_n(r)-u_n(r'))|\ge2^n|\sfz(u_0(r)-u_0(r'))|\to\infty$, which contradicts the fact that the left-hand side is at most $\eta$.

\emph{Step 3: there is an $r$ that stays.} Set $I_\pm:=\{r\in[-r_0,r_0]:r\text{ does not stay, and }\mathsf s(r)=\pm\}$. We show that $I_\pm$ are nonempty open subsets of $[-r_0,r_0]$. Since $[-r_0,r_0]$ is connected, it then follows that there is an $r$ that does not belong to $I_+\cup I_-$.

That $I_+$ is open: let $r\in I_+$ and $n=n(r)$. For $i<n$ we have $|\sfz(u_i(r))|\le\frac12\eta$; hence, if $r'$ is close to $r$, we obtain successively in $i$ that $|\sfz(u_i(r'))|\le\eta$ and, by Lemma~\ref{lem:bdd}, that $u_{i+1}(r')$ is defined. The states $u_i(r')$ ($i\le n$) defined in this way depend continuously on $r'$ in $\bfH^{\jj-1}$ (\eqref{eq:R2}, \eqref{eq:R3}). If $r'$ is close to $r$, then $\sfz(u_n(r'))>\frac12\eta$, so that $n(r')\le n$. If $n(r')=n$, then $\mathsf s(r')=+$. Suppose that there are $r'$ with $n(r')=i<n$ arbitrarily close to $r$. Then $|\sfz(u_i(r))|=\frac12\eta$. Setting $u'=0$ in \eqref{eq:R2}, we see that $\sfz(u_{i+1}(r))$ has the same sign as $\sfz(u_i(r))$ and size larger than $\frac12\eta$; hence $n=i+1$ and $\sfz(u_i(r))=\frac12\eta$. Therefore $\mathsf s(r')=+$ for such $r'$ close to $r$ as well. The same applies to $I_-$.

That $\pm r_0\in I_\pm$: if we take $\sfK_1$ large compared with the constant $C$ of \eqref{eq:u0r}, and then $\eps_0$ small, then $|\sfz(u_0(\pm r_0))\mp r_0|\le\frac12r_0$ and $\norm{u_0(\pm r_0)}_{\jj}\le2Cr_0$. Hence $|\sfz(u_0(\pm r_0))|\ge\frac12r_0$ and $\norm{(u_0(\pm r_0))_{\rm s}}_{\jj-1}\le(4C+\norm{\Phi_1}_{\jj-1})|\sfz(u_0(\pm r_0))|$. Since we take $\sfK\ge4C+\norm{\Phi_1}_{\jj-1}$, the difference between $u_0(\pm r_0)$ and $0\in\cN$ satisfies \eqref{eq:conecond}. By Lemma~\ref{lem:cone}(a), $\sfz(u_n(\pm r_0))$ keeps the sign $\pm$ and at least doubles in size at each step; hence $\pm r_0\in I_\pm$.

We let $r_*(\sd)$ be the unique number $r$ that stays, and define $\cc(\sd):=-r_*(\sd)$.

\emph{Step 4: (i) and (ii).} If $\sd=\sd_*$, then $u_0(0)=0$, so that $r_*(\sd_*)=0$. Set $r_*:=r_*(\sd)$, $r_*':=r_*(\sd')$ and $w_0:=\sfI(\sd+r_*\se)-\sfI(\sd'+r'_*\se)$. Since both stay, for the same reason as in Step 2, $w_0$ either is 0 or does not satisfy \eqref{eq:conecond}. By Lemma~\ref{lem:initial}, for some $C$ not depending on $\sfK_1$ and some $C(\sfK_1)$ depending on $\sfK_1$,
\begin{gather*}
|r_*-r'_*|\le|\sfz(w_0)|+C\norm{\sd-\sd'}_{C^m}+C(\sfK_1)\eps_0|r_*-r_*'|,\\
|\sfz(w_0)|\le\sfK^{-1}\norm{(w_0)_{\rm s}}_{\jj-1}\le C\sfK^{-1}(|r_*-r_*'|+\norm{\sd-\sd'}_{C^m}).
\end{gather*}
We take $\sfK\ge4C$ in advance. If we then take $\eps_0$ so that $C(\sfK_1)\eps_0\le\frac14$, we obtain $|r_*-r'_*|\le C\norm{\sd-\sd'}_{C^m}$, and (i) follows.

We show (ii). We have $(\sd+r\se)+(r_*(\sd)-r)\se=\sd+r_*(\sd)\se$. By (i), $|r_*(\sd)|\le C\eps_0$, and since $\sd$ and $\sd+r\se$ belong to $\cO(m,\eps_0)$, we also have $|r|\le C\eps_0$. If $\sfK_1$ is taken large compared with these constants $C$, then $|r_*(\sd)-r|\le r_0$. Hence $r_*(\sd+r\se)=r_*(\sd)-r$ by the uniqueness of Step 2.

\emph{Step 5: (iii).} If $\cc(\sd)=0$, then $r=0$ stays. Since $0\in\cN$ remains 0 under iteration of the operation, for the same reason as in Step 2 the difference $u_n$ between $u_n$ and 0 either is 0 or does not satisfy \eqref{eq:conecond}, for every $n$. By Lemma~\ref{lem:cone}(b), $\norm{(u_n)_{\rm s}}_{\jj-1}\le2^{-n}C\norm{\sd-\sd_*}_{C^m}$ and $|\sfz(u_n)|\le\sfK^{-1}\norm{(u_n)_{\rm s}}_{\jj-1}$, and \eqref{eq:bdd} gives $\norm{u_n}_{\jj}\le C(n+1)2^{-n}\norm{\sd-\sd_*}_{C^m}$.

\emph{Step 6: (iv).} Since $r=0$ does not stay, $n_{\rm e}=n(0)$ is defined. That $\norm{u_n}_{\jj}\le C\eta$ for $n\le n_{\rm e}$ follows from Lemma~\ref{lem:bdd}. Since $|\sfz(u_0)|\le C\eps_0<\frac12\eta$, we have $n_{\rm e}\ge1$. Setting $u'=0$ in \eqref{eq:R2} and using $|\sfz(u_{n_{\rm e}-1})|\le\frac12\eta$, we obtain $|\sfz(u_{n_{\rm e}})|\le e^{\lambda_1S}\eta$.

Set $u_n^*:=u_n(r_*)$ and $w_n:=u_n-u_n^*$. Then $w_0$ satisfies \eqref{eq:conecond}, and by \eqref{eq:u0r}, $\sfz(w_0)$ has the same sign as $\cc(\sd)$ and $\frac12|\cc(\sd)|\le|\sfz(w_0)|\le2|\cc(\sd)|$. Hence, for $n\le n_{\rm e}$, the sign of $\sfz(w_n)$ is the same as that of $\cc(\sd)$, and $|\sfz(w_n)|\le2^{-(n_{\rm e}-n)}|\sfz(w_{n_{\rm e}})|$. Since $|\sfz(u^*_{n_{\rm e}})|\le\frac12\eta<|\sfz(u_{n_{\rm e}})|$, the sign of $\sfz(u_{n_{\rm e}})$ is also the same.

As in Step 5, $\norm{u_n^*}_{\jj}\le C(\frac34)^n\eps_0$. Hence, if $\eps_0$ is small, $\frac14\eta\le|\sfz(w_{n_{\rm e}})|\le2e^{\lambda_1S}\eta$. Moreover, from $|\sfz(u_n)|\le2^{-(n_{\rm e}-n)}|\sfz(w_{n_{\rm e}})|+C(\frac34)^n\eps_0$ and \eqref{eq:bdd}, we have $\delta_n\le C(\frac34)^{n_{\rm e}-n}\eta+C(\frac34)^n\eps_0$ for $\delta_n:=\max(\norm{u_n}_{\jj},\norm{u_n^*}_{\jj})$. By Lemma~\ref{lem:cone}(a),
\begin{equation}\label{eq:zprod}
\frac{\sfz(w_{n_{\rm e}})}{e^{\lambda_1n_{\rm e}S}\sfz(w_0)}=\prod_{n<n_{\rm e}}\bigl(1+O(\delta_n)\bigr).
\end{equation}
Here the constant in $O(\delta_n)$ depends on $\sfK$. Since $\sum_n\delta_n\le C\eta$, the right-hand side lies between $\frac12$ and $2$ if $\eta$ is taken small, depending on $\sfK$. Hence \eqref{eq:csize} follows.

\emph{Step 7: (v).} Let $\eta'<\eta$. An $r$ that stays with respect to $\eta'$ also stays with respect to $\eta$. When $\eta$ is replaced by $\eta'$, $\eps_0$ and the interval $[-r_0,r_0]$ in which $r$ is sought may change as well. By (i), however, the size of the $r$ that stays is in both cases at most $C\norm{\sd-\sd_*}_{C^m}$. Since we take $\sfK_1$ larger than this $C$, this $r$ belongs to both intervals. Since only one $r$ stays, $r_*(\sd)$ is the same for both.
\end{proof}

\begin{corollary}\label{cor:Z}
Set $\cZ:=\{\sd\in\cO(m,\eps_0):\cc(\sd)=0\}$.
\begin{enumerate}[label=(\roman*),nosep]
\item For every $\sd\in\cO(m,\eps_0)$, there is at most one $r$ with $\sd+r\se\in\cZ$.
\item $\cZ$ is closed in $\cO(m,\eps_0)$ (in the $C^m$ topology) and has no interior points.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) follows immediately from Proposition~\ref{prop:c}(ii). (ii) Since $\cc$ is continuous in the $C^m$ topology, $\cZ$ is closed. By (i), arbitrarily close to every point of $\cZ$ there are points $\sd+r\se$ that do not belong to $\cZ$.
\end{proof}

\subsection{Comparison with the two spherically symmetric solutions}\label{subsec:compsph}
We consider the family $\cU[z]$ ($z\ne0$) of spherically symmetric solutions of Section~\ref{sec:family} that depart in the positive and the negative direction of $\gm$, and set $\cU[0]:=(\hg,\hw)$. When $z$ is small, $\cU[z]$ is defined near $\{|s|\le1\}\times\bar B$. By \eqref{II:eq:Uexp}, including derivatives of all orders, $\cU[z]=(\hg,\hw)+z\gm+O(z^2)$, and its derivative with respect to $z$ is $\gm+O(|z|)$.

Since $\cU[z]$ is a solution of \eqref{eq:EE}, $\st(\Psi_\alpha^*\cU[z])$ satisfies the constraints. The map $\mathsf F(\alpha,z):=\pi_{\rm x}\pi_{\rm c}\sfP\,\st(\Psi_\alpha^*\cU[z])$ is of class $C^1$ near $(\alpha,z)=(0,0)$, $\mathsf F(0,0)=0$, and its derivative with respect to $\alpha$ at $(0,0)$ is $\alpha\mapsto\sum_i\alpha_i\phi_i$ by Lemma~\ref{lem:phit}, hence invertible. Therefore, by the implicit function theorem, there is exactly one small $\alpha=\alpha(z)$ with $\mathsf F(\alpha,z)=0$. If we set
\[
\sfU(z):=\st\bigl(\Psi_{\alpha(z)}^*\cU[z]\bigr)\in\cN
\]
then $\sfU(0)=0$. The derivatives of $\alpha(z)$ and $\sfU(z)$ with respect to $z$ differ from their values at $z=0$ only by $O(|z|)$. Consequently, for the smooth state $\mathsf p_1:=\st'(\gm)+\sum_i\alpha_i'(0)\tilde\phi_i$,
\begin{equation}\label{eq:Uz}
\norm{\sfU(z)}_{\jj}\le C|z|,\qquad\norm{\sfU(z)-\sfU(z')-(z-z')\mathsf p_1}_{\jj-1}\le C(|z|+|z'|)|z-z'|,\qquad\sfz(\mathsf p_1)=1.
\end{equation}
The last formula follows from Proposition~\ref{prop:Ec}(iii) and $\kappa(\phi_i)=0$. We take the constant $\sfK$ of \eqref{eq:conecond} so as to satisfy also $\sfK\ge2\norm{(\mathsf p_1)_{\rm s}}_{\jj-1}+2$. Then, when $z\ne z'$ are small, the difference $\sfU(z)-\sfU(z')$ satisfies \eqref{eq:conecond}. Since $\cU[z]$ is spherically symmetric, for the same reason as in the proof of Lemma~\ref{lem:regauge}(iii), $\Psi_{\alpha(z)}$ commutes with the action of $O(3)$ and $\sfU(z)$ is invariant under the action of $O(3)$. By Proposition~\ref{prop:step}, $\sfR^n\sfU(z)$ is also invariant.

\begin{proposition}\label{prop:shadow}
Let $\eta$ be as fixed in Section~\ref{subsec:c}. There is a constant $C_*$ not depending on $\eta$ such that the following holds. For every $\eps'>0$, if $\eps_0>0$ is taken small, then for every $\sd\in\cO(m,\eps_0)$ with $\cc(\sd)\ne0$ there is a number $z_0$ of the same sign as $\cc(\sd)$, with $|z_0|\le\eps'$, such that, with $n_{\rm e}=n_{\rm e}(\sd)$, the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item For all $z$ of the same sign as $z_0$ with $|z|\le|z_0|$, and for all $i\le n_{\rm e}$, $\norm{\sfR^i\sfU(z)}_{\jj}\le C_*\eta$.
\item For all $i\le n_{\rm e}$,
\begin{equation}\label{eq:shadowi}
\norm{u_i-\sfR^i\sfU(z_0)}_{\jj-1}\le C_*2^{-i}(\eps_0+|z_0|).
\end{equation}
\item For the final state,
\begin{equation}\label{eq:shadow}
\sfz(\sfR^{n_{\rm e}}\sfU(z_0))=\sfz(u_{n_{\rm e}}),\qquad\norm{u_{n_{\rm e}}-\sfR^{n_{\rm e}}\sfU(z_0)}_{\jj-1}\le\eps'.
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\cc(\sd)>0$; the case $\cc(\sd)<0$ is the same. Set $n:=n_{\rm e}$ and $\eta_2:=2e^{\lambda_1S}\eta$.

\emph{Step 1: the dependence of $\sfR^i\sfU(z)$ on $z$.} For $i\le n$, let $Z_i$ be the set of all $0\le z\le2\eta_2$ such that, for all $i'\le i$, $\sfR^{i'}\sfU(z)$ is defined and $|\sfz(\sfR^{i'}\sfU(z))|\le\eta_2$, and set $f_i(z):=\sfz(\sfR^i\sfU(z))$. If $z\in Z_i$, then $\norm{\sfU(z)}_{\jj}\le C\eta_2$ by \eqref{eq:Uz}; hence, using Lemma~\ref{lem:bdd} with $C\eta_2$ in place of $\eta$, we find that $\sfR^{i'}\sfU(z)$ is defined for $i'\le i+1$ and that its norm $\norm\cdot_{\jj}$ is at most $C\eta_2=:C_*\eta\le\delta_3$. If $z,z'\in Z_i$ and $z<z'$, then by Lemma~\ref{lem:cone}(a) and \eqref{eq:Uz}, for $i'\le i+1$,
\begin{equation}\label{eq:monoz}
f_{i'}(z')-f_{i'}(z)\ge2^{i'-1}(z'-z).
\end{equation}
By \eqref{eq:R2} and \eqref{eq:R3}, $f_{i'}$ is continuous on $Z_i$.

\emph{Step 2: $Z_i$ is a closed interval $[0,\bar z_i]$, and $f_i(\bar z_i)=\eta_2$.} We show this by induction on $i$. For $i=0$ it holds, since $f_0(z)=z+O(z^2)$ by \eqref{eq:Uz}. Suppose that it holds for $i$. By Step 1, $f_{i+1}$ is defined on $[0,\bar z_i]$, continuous and strictly increasing, and $f_{i+1}(0)=0$. Since the difference $\sfR^i\sfU(\bar z_i)-0$ satisfies \eqref{eq:conecond}, Lemma~\ref{lem:cone}(a) gives $f_{i+1}(\bar z_i)\ge2f_i(\bar z_i)=2\eta_2$. As $Z_{i+1}=\{z\in[0,\bar z_i]:f_{i+1}(z)\le\eta_2\}$, the statement holds for $i+1$ as well.

\emph{Step 3: the choice of $z_0$, and (i).} We have $\sfz(u_n)\in(\frac12\eta,e^{\lambda_1S}\eta]$, $f_n(0)=0$ and $f_n(\bar z_n)=\eta_2$; hence, by the intermediate value theorem, there is $z_0\in(0,\bar z_n)$ with $f_n(z_0)=\sfz(u_n)$. Since $[0,z_0]\subset Z_n$, (i) follows from Step 1. By \eqref{eq:monoz}, $z_0\le2^{1-n}\eta_2$.

\emph{Step 4: (ii) and (iii).} Set $w_i:=u_i-\sfR^i\sfU(z_0)$. If $w_i\ne0$ satisfied \eqref{eq:conecond} for some $i\le n$, then Lemma~\ref{lem:cone}(a) would give $\sfz(w_n)\ne0$, contrary to the choice of $z_0$. Hence, for every $i\le n$, $w_i$ either is 0 or does not satisfy \eqref{eq:conecond}. By Lemma~\ref{lem:cone}(b), $\norm{(w_i)_{\rm s}}_{\jj-1}\le2^{-i}\norm{(w_0)_{\rm s}}_{\jj-1}\le C2^{-i}(\eps_0+z_0)$, and $|\sfz(w_i)|\le\sfK^{-1}\norm{(w_i)_{\rm s}}_{\jj-1}$; hence (ii) follows, after taking $C_*$ larger if necessary.

Since $|\cc(\sd)|\le C\eps_0$ by Proposition~\ref{prop:c}(i), \eqref{eq:csize} shows that $n_{\rm e}(\sd)$ tends to infinity uniformly as $\eps_0\to0$. Hence, if $\eps_0$ is small, depending on $\eta$ and $\eps'$, then $z_0\le2^{1-n}\eta_2\le\eps'$, and (iii) also follows from the case $i=n$ of (ii).
\end{proof}

\section{The outcome after the growing mode has become large}\label{sec:exit}

The development of initial data with $\cc(\sd)\ne0$ comes, after finitely many steps of the operation, close to one of the two spherically symmetric solutions of Section~\ref{sec:family} (Proposition~\ref{prop:shadow}). In this section we first embed the sequence of solutions constructed in Section~\ref{sec:renorm} into the maximal development $M$ of the initial data. Next, we examine the subsequent development on the whole future domain of dependence of a small ball at the center, and show that no singularity forms if $\cc(\sd)<0$, while if $\cc(\sd)>0$ all singularities lie in the future of a ball bounded by a closed trapped surface (Theorem~\ref{thm:exit}). Finally, we show that the density becomes infinite when $\cc(\sd)=0$ (Proposition~\ref{prop:critical}).

\subsection{The spacetimes considered}\label{subsec:M}
Let $\sd\in\cO(m,\eps_0)$. Let $\Sigma'$ be a 3-dimensional manifold without boundary, and let $\sd'$ be a smooth pair $(\gd,K)$ on $\Sigma'$ satisfying $E>|\bj|$, with $B_*\subset\Sigma'$ and $\sd'|_{B_*}=\sd$. Let $M$ be the smooth maximal globally hyperbolic development of \eqref{eq:EE} with initial data $\sd'$ \cite{CBG} (the reference \cite{CBG} treats the vacuum case, but since $E>|\bj|$ implies that the density is positive everywhere, the same applies in the presence of the fluid; see ``Theorems quoted from the literature'' in Section~\ref{subsec:outline}). We write $g_M$ and $\bw_M$ for its metric and for the one-form representing the fluid. The data outside $B_*$ are arbitrary. The statements below hold for every such $M$.

\emph{Causal curves.} A causal curve is an oriented continuous curve that admits a Lipschitz continuous parameter and whose tangent vector is almost everywhere a nonzero causal vector. It is called future-directed (past-directed) if the tangent vector is almost everywhere future-directed (past-directed), and causal curves are assumed to be of one of these two kinds. We write $J^+(A)$, $I^+(A)$, $J^-(A)$ for the causal future, the chronological future and the causal past of a subset $A\subset M$. A set $A$ is said to be \emph{acausal} if no two distinct points of $A$ are joined by a causal curve. For a closed set $A$, we write $D^+(A)$ for the set of all points $p$ of $J^+(A)$ such that every past-inextendible causal curve through $p$ intersects $A$, and call it the \emph{future domain of dependence} of $A$. The solution on $D^+(A)$ is determined by the data on $A$ alone. Unless stated otherwise, all of these are taken in $M$.

\emph{Singularities.} In Section~\ref{subsec:result}, reaching a singularity was described by means of causal geodesics that are not future complete. The statements of this part are about all future-inextendible causal curves in $M$, not only geodesics. We do not distinguish between the cases where the curvature blows up, where the smoothness of the solution is lost as in a shock wave, and where the boundary of the maximal development is reached.

\emph{The constant $\eta$.} The function $\cc$ does not depend on the choice of $\eta$ (Proposition~\ref{prop:c}(v)). Therefore $\cc$ does not change even if further conditions are imposed on $\eta$ from this section on.

We use the following four properties of the domain of dependence.

\begin{lemma}[Properties of the domain of dependence]\label{lem:dod}
Let $A\subset M$ be a compact acausal set.
\begin{enumerate}[label=(D\arabic*),ref=(D\arabic*),nosep]
\item\label{it:dod1} If $A'\subset D^+(A)$ is also a compact acausal set, then $D^+(A')\subset D^+(A)$.
\item\label{it:dod2} A future-directed causal curve from a point of $A$ to a point of $D^+(A)$ is contained in $D^+(A)$.
\item\label{it:dod3} If a future-directed causal curve starts at a point not belonging to $D^+(A)$ and reaches a point of $D^+(A)$, then it intersects $A$ exactly once on the way.
\item\label{it:dod4} $D^+(A)$ is a closed subset of $M$.
\end{enumerate}
\end{lemma}
\begin{proof}
In this proof, all curves followed into the past are past-inextendible causal curves.

\ref{it:dod1} A curve followed into the past from a point of $D^+(A')$ passes through a point of $A'$. Since $A'\subset D^+(A)$, the part of the curve to the past of that point intersects $A$.

\ref{it:dod2} Let the curve be $\varphi:[0,h]\to M$ with $\varphi(0)\in A$ and $\varphi(h)\in D^+(A)$, and let $0<\tau<h$. If the part of $\varphi$ on $[\tau,h]$ is joined to a curve followed into the past from $\varphi(\tau)$, we obtain a curve followed into the past from $\varphi(h)$, which therefore intersects $A$. Since $A$ is acausal and $M$ contains no closed causal curve, the part of $\varphi$ on $[\tau,h]$ does not intersect $A$. Hence the intersection point lies on the part to the past of $\varphi(\tau)$, and $\varphi(\tau)\in D^+(A)$.

\ref{it:dod3} Let the curve be $\varphi:[0,h]\to M$, and suppose that $\varphi$ does not intersect $A$. For every curve followed into the past from $\varphi(0)$, joining $\varphi$ to it yields a curve followed into the past from $\varphi(h)\in D^+(A)$, which therefore intersects $A$, and the intersection point lies on the part to the past of $\varphi(0)$. Hence $\varphi(0)\in D^+(A)$, contrary to the assumption. That there is only one intersection follows from the facts that $A$ is acausal and that $M$ contains no closed causal curve.

\ref{it:dod4} Let $p_k\in D^+(A)$ and $p_k\to p\in M$. Since $M$ is globally hyperbolic and $A$ is compact, $J^+(A)$ is closed \cite[Section~6.6]{HawkingEllis}, and $p\in J^+(A)$. If $p\notin D^+(A)$, there is a curve $\alpha$, followed into the past from $p$, that does not intersect $A$. Since $J^+(A)\cap J^-(p)$ is compact, $\alpha$ cannot remain in it \cite[Section~6.4]{HawkingEllis}, and there is a point $x$ on $\alpha$ that does not belong to $J^+(A)$. The set $W:=M\setminus A$ is open in $M$ and contains $\alpha$. Take a point $x'\in I^-(x)$ sufficiently close to $x$, so that $x'\notin J^+(A)$ and there is a timelike curve from $x'$ to $x$ in $W$. Since there is a causal curve from $x$ to $p$ in $W$ (a part of $\alpha$), there is also a timelike curve from $x'$ to $p$ in $W$. The set of all points reached from $x'$ by timelike curves in $W$ is open; hence, if $k$ is large, there is a timelike curve from $x'$ to $p_k$ in $W$. We join to it a curve followed into the past from $x'$. Since $x'\notin J^+(A)$, the joined part does not intersect $A$ either. Thus there is a curve followed into the past from $p_k$ that does not intersect $A$, contrary to $p_k\in D^+(A)$.
\end{proof}

The next lemma is used repeatedly, through Part III, to show that a solution constructed separately, emanating from some spacelike hypersurface in $M$, is in fact a part of $M$.

\begin{lemma}[Gluing solutions and embedding them into $M$]\label{lem:glue}
Let $D$ be a 4-dimensional manifold without boundary, and let $(g',\bw')$ be a smooth solution of \eqref{eq:EE} on $D$. Let $A\subset D$ be a compact set contained in some spacelike hypersurface, let $D_+\subset D$ be a compact set containing $A$, and assume the following two conditions.
\begin{enumerate}[label=(\alph*),nosep]
\item Every inextendible causal curve followed into the past in $D$ from a point of $D_+$ reaches $A$. It is contained in $D_+$ until it reaches $A$, and after passing through $A$ it does not return to $D_+$.
\item There is a diffeomorphism $\iota_0$ from a neighborhood of $A$ to an open subset of $M$ preserving the metric and the one-form, and $\iota_0(A)$ is acausal in $M$.
\end{enumerate}
Then there is a diffeomorphism $\iota$ from a neighborhood of $D_+$ to an open subset of $M$ that preserves the metric and the one-form and is equal to $\iota_0$ near $A$. Such an $\iota$ is uniquely determined near $D_+$. Every inextendible causal curve followed into the past in $M$ from a point of $\iota(D_+)$ is contained in $\iota(D_+)$ until it reaches $\iota_0(A)$. In particular, $\iota(D_+)\subset D^+(\iota_0(A))$.
\end{lemma}
Since the one-form $\bw$ is determined by the future-directed four-velocity of the fluid, a map preserving the metric and the one-form also preserves the time orientation.
\begin{proof}
In this proof, all curves followed into the past are causal curves that are past-inextendible in the spacetime in question.

\emph{Step 1: enlarging the hypersurface and the region slightly.} Let $\cT$ be a spacelike hypersurface containing $A$. We write $(q,\sigma)$ for the point reached from a point $q$ of $\cT$ by going along the geodesic orthogonal to $\cT$ by the length $\sigma$, counted as positive toward the future. We take a small compact neighborhood $A_2$ of $A$ in $\cT$ and a small $\sigma_0>0$. We may assume that the set of all points $(q,\sigma)$ with $q\in A_2$ and $|\sigma|\le\sigma_0$ is contained in the domain of definition of $\iota_0$, that $(q,\sigma)$ are coordinates for it, and that there $\sigma$ is strictly increasing along future-directed causal curves. Let $A_1$ be the interior of $A_2$ in $\cT$, and set
\[
\bar Q:=\{(q,\sigma):q\in A_2,\ -\sigma_0\le\sigma\le0\},\qquad Q_-:=\{(q,\sigma):q\in A_1,\ -\sigma_0<\sigma<0\}.
\]
If $\sigma_0$ is fixed and $A_2$ is made smaller still, then the following two properties also hold.
\begin{itemize}[nosep]
\item \emph{$D_+\cap\bar Q=A$.} Otherwise there is a sequence of points $(q_k,\sigma_k)\notin A$ of $D_+$ with $\sigma_k\le0$ and $q_k$ approaching a point $q$ of $A$. Following the geodesic orthogonal to $\cT$ into the past from $(q_k,\sigma_k)$, we reach $(q_k,-\sigma_0)$ without passing through $A$; hence $(q_k,-\sigma_0)\in D_+$ by (a). Since $D_+$ is closed, $(q,-\sigma_0)\in D_+$. This means that a curve followed into the past from $q\in A$ returns to $D_+$, contrary to (a).
\item \emph{$\iota_0(A_2)$ is acausal in $M$.} Otherwise there are two sequences of points $q_k\ne q_k'$ approaching $A$ with a future-directed causal curve from $\iota_0(q_k)$ to $\iota_0(q_k')$. Passing to subsequences, let the limits be $q,q'\in A$. Since $M$ is globally hyperbolic, $\iota_0(q')\in J^+(\iota_0(q))$, and therefore $q=q'$ by (b). Since $M$ satisfies the strong causality condition, for large $k$ these curves are contained in a prescribed small neighborhood of $\iota_0(q)$. A spacelike hypersurface is acausal within a small neighborhood of each of its points, so this is a contradiction.
\end{itemize}

Let $Q_+$ be the set of all points $p$ of $D\setminus\bar Q$ such that every curve followed into the past from $p$ in $D$ intersects $\bar Q$, and moreover the point where it first intersects $\bar Q$ belongs to $A_1$; and set
\[
\hat D:=Q_-\cup A_1\cup Q_+.
\]
By (a) and $D_+\cap\bar Q=A$, we have $D_+\subset A_1\cup Q_+$. A curve followed into the past from a point of $Q_+$ is contained in $Q_+$ until it reaches $A_1$, and then enters $Q_-$. Indeed, an arbitrary curve followed into the past from an intermediate point $x$ can be joined to the part of the original curve up to $x$. Since $\sigma$ strictly decreases toward the past, a curve in $\hat D$ does not leave $Q_-$ after entering $Q_-$.

$\hat D$ is open. Indeed, suppose that there is a sequence of points $p_k\notin\hat D$ approaching a point $p\in A_1\cup Q_+$. If $k$ is large, then $p_k\notin\bar Q$, and there is a curve followed into the past from $p_k$ that either does not intersect $\bar Q$ or has its first point of intersection with $\bar Q$ outside $A_1$. Passing to a subsequence, these curves, parametrized by length measured in a complete Riemannian metric, approach uniformly on compact ranges a curve $\alpha$ followed into the past from $p$ \cite[Theorem~3.1]{Minguzzi}. The curve $\alpha$ first intersects $\bar Q$ at a point $q$ of $A_1$ ($q=p$ if $p\in A_1$), and there it passes from the side $\sigma>0$ to the side $\sigma<0$. Hence, for large $k$, the curve followed into the past from $p_k$ also first intersects $\bar Q$ at a point of $A_1$ near $q$. This is a contradiction.

\emph{Step 2: gluing.} Set $M_-:=M\setminus J^+(\iota_0(A_2))$. Since $M$ is globally hyperbolic and $A_2$ is compact, $J^+(\iota_0(A_2))$ is closed, and $M_-$ is open. Since $\iota_0(A_2)$ is acausal, $\iota_0(Q_-)\subset M_-$. Let $\hat M$ be the spacetime obtained by gluing $M_-$ and $\hat D$, identifying each point $p$ of $Q_-$ with $\iota_0(p)$. On $\hat M$, a smooth solution of \eqref{eq:EE} is determined by $(g_M,\bw_M)$ and $(g',\bw')$.

$\hat M$ is a Hausdorff space. Otherwise there is a sequence of points $p_k$ of $Q_-$ converging in $\hat D$ to $x\in\hat D\setminus Q_-$ such that $\iota_0(p_k)$ converges in $M_-$ to $y\in M_-$. Since the closure of $Q_-$ in $\hat D$ is $Q_-\cup A_1$, we have $x\in A_1$ and $y=\iota_0(x)\in\iota_0(A_2)$. This contradicts $y\in M_-$.

\emph{Step 3: a Cauchy hypersurface of the glued spacetime.} We take a smooth spacelike Cauchy hypersurface $\Sigma''$ of $M$ so far in the past that $\Sigma''\cap J^+(\iota_0(A_2))=\emptyset$ (this is possible because $M$ is foliated by a family of smooth spacelike Cauchy hypersurfaces \cite{BernalSanchez}). Let $c$ be a causal curve in $\hat M$ that is inextendible both to the future and to the past. When $c$ is followed into the past, by Step 1 it passes from points of $A_1\cup Q_+$ into $Q_-$ (while $c$ stays in $Q_+$, it cannot end at a point of $D$ outside $\hat D$: if we extend it in $D$ beyond such a point, Step 1 shows that the point belongs to $Q_+\cup A_1\subset\hat D$), and once it has entered $M_-$ it does not leave $M_-$ (because $M_-$ contains its causal past in $M$, and the only way to pass toward the past from $M_-$ to $\hat M\setminus M_-$ would be to pass from $Q_-$ to $A_1$). Hence the part of $c$ contained in $M_-$ is a nonempty part of $c$ on its past side. This is a curve that is past-inextendible in $M$ (if it had a past endpoint in $M$, then, since the causal past of a point of $M_-$ is contained in $M_-$, that endpoint would be a point of $M_-$ and would be an endpoint in $\hat M$ as well). If we extend it in $M$ until it is future-inextendible, the added part is contained in $J^+(\iota_0(A_2))$. The extended curve intersects $\Sigma''$ exactly once, and $\Sigma''\subset M_-$; hence $c$ also intersects $\Sigma''$ exactly once. That is, $\Sigma''$ is a Cauchy hypersurface of $\hat M$, and $\hat M$ is globally hyperbolic.

$M$ is also the maximal development of the data on $\Sigma''$. Indeed, the maximal development of the data on $\Sigma''$ contains $M$, and an inextendible causal curve in it intersects $\Sigma''$ exactly once. Every component of the part of this curve contained in $M$ is inextendible in $M$ and therefore intersects $\Sigma''$. Consequently there is only one component, and the curve intersects the Cauchy hypersurface $\Sigma'$ of $M$ exactly once as well. That is, this development is also a development of $\sd'$, and by the maximality of $M$ it is equal to $M$. Hence, by the uniqueness of the maximal development, there is a diffeomorphism from $\hat M$ to an open subset of $M$ that preserves the metric and the one-form and is the identity map near $\Sigma''$. Every point of $M_-$ is joined to a point of $\Sigma''$ by a causal curve in $M_-$, so this map is the identity on $M_-$. Let $\iota$ be its restriction to $\hat D$. Since $\iota=\iota_0$ on $Q_-$, we have $\iota=\iota_0$ near $A$ as well.

\emph{Step 4: the remaining statements.} If two local diffeomorphisms preserving the metric are equal near one point, then they are equal along curves through that point as long as they are defined. Every point of $D_+$ is joined to a point of $A$ by a curve in $D_+$; hence $\iota$ is uniquely determined near $D_+$. Let $p\in D_+$, and pull back to $D$ by $\iota$ the initial part, contained in $\iota(\hat D)$, of a curve followed into the past from $\iota(p)$ in $M$. By (a), this does not leave the compact set $D_+$ until it reaches $A$. Therefore the original curve is contained in $\iota(D_+)$ until it reaches $\iota_0(A)$. Since $M$ is globally hyperbolic, a past-inextendible curve cannot remain in the compact set $\iota(D_+)$ \cite[Section~6.4]{HawkingEllis}. Hence it reaches $\iota_0(A)$.
\end{proof}

\subsection{Embedding the sequence of solutions into $M$}\label{subsec:Jn}
Let $u_0=\sfI(\sd)$ and $u_{n+1}=\sfR u_n$, and for $n$ such that $u_n$ is defined, let $(g_n,\bw_n)$ be the pair of gravitational field and fluid represented by the solution of \eqref{eq:evol} whose value at $s=0$ is $u_n$. It is defined on $[0,S+1]\times\bar B$. When $n\ge1$, it is the solution advanced by the time $S$ from $u_{n-1}$, magnified by the factor $e^{2S}$, with the coordinates chosen anew, and then extended further. Therefore every $(g_n,\bw_n)$, shrunk by the factor $e^{-2nS}$, ought to be a part of $M$. The next lemma states this.

We adopt the following convention on the domains of definition of $J_n$ and so on. We write $\cD_0$ for the part of $\{s\le1,\ |\by|\le0.23\}$ that lies on $\Sigma$ or to the future of $\Sigma$, and the solution of Lemma~\ref{lem:early} is assumed to be defined in a neighborhood of $\cD_0$. That is, we also attach, on the past side of $\Sigma$, a small region of the local solution. If $u_n$ extends, as a smooth state satisfying the constraints, to a ball slightly larger than $\bar B$, then, since all characteristics go outward at $|\by|=Y$, $(g_n,\bw_n)$ also extends, as a solution of \eqref{eq:EE}, to a neighborhood of $[0,S+1]\times\bar B$ \cite{Kato,Majda}. Since $u_0$ is constructed from the solution of Lemma~\ref{lem:early}, and $u_{n+1}$ from $(g_n,\bw_n)$, in both cases in a neighborhood of $\bar B$, all $u_n$ and $(g_n,\bw_n)$ extend in this way, one after another. The maps $j_-$ and $J_n$ of the next lemma are defined in neighborhoods of $\cD_0$ and $[0,S+1]\times\bar B$, respectively, but when we simply speak of the image of $j_-$ or of $J_n$, we mean $j_-(\cD_0)$ or $J_n([0,S+1]\times\bar B)$.

\begin{lemma}[Embedding of the sequence of solutions]\label{lem:Jn}
Let $\eta$ and $\eps_0$ be small. There exist a smooth map $j_-$ from a neighborhood of $\cD_0$ to $M$ and, for every integer $n$ with $0\le n\le n_{\rm e}(\sd)$ if $\cc(\sd)\ne0$ and with $n\ge0$ if $\cc(\sd)=0$, a smooth map $J_n$ from a neighborhood of $[0,S+1]\times\bar B$ to $M$ such that the following hold for all these $n$. Set $\sfS_n:=J_n(\{0\}\times\bar B)$.
\begin{enumerate}[label=(\roman*),nosep]
\item $j_-$ and $J_n$ are diffeomorphisms from these neighborhoods onto open subsets of $M$. $j_-$ embeds the solution of Lemma~\ref{lem:early} into $M$ and is the identity map on the part $|\by|\le0.23$ of $B_*$. We have $J_n^*g_M=e^{-4nS}g_n$ and $J_n^*\bw_M=e^{-nS}\bw_n$. On $\{s=0\}$, including first derivatives,
\[
J_0=j_-\circ\Psi_{\alpha(\sd)},\qquad J_n=J_{n-1}\circ\theta_S\circ\Psi_{\alpha_{n-1}}\quad(n\ge1).
\]
Here $\alpha(\sd)$ is that of Section~\ref{subsec:initialstate}, and $\alpha_{n-1}$ is the $\alpha$ of \eqref{II:eq:Rdef} used when $\sfR u_{n-1}$ is constructed from $u_{n-1}$.
\item $\sfS_n$ is compact and acausal in $M$. We have $J_n([0,S+1]\times\bar B)\subset D^+(\sfS_n)\subset D^+(B_*)$, and $J^+(B_*)\cap J^-(\sfS_n)$ is compact.
\item Let $n\ge1$. $J_{n-1}^{-1}(\sfS_n)=\theta_S\Psi_{\alpha_{n-1}}(\{0\}\times\bar B)$ is a spacelike graph over $|\by|\le Y$ close to $s=S$. The image under $J_{n-1}$ of the part of $[0,S+1]\times\bar B$ lying strictly to the past of it does not intersect $D^+(\sfS_n)$. Consequently, it does not intersect $J_k([0,S+1]\times\bar B)$ for any $k\ge n$ either. The image under $j_-$ of the part of $\cD_0$ that lies strictly to the past of $j_-^{-1}(\sfS_0)=\Psi_{\alpha(\sd)}(\{0\}\times\bar B)$ and satisfies $|\by|\le Y$ does not intersect $D^+(\sfS_0)$ either.
\item Let $0.21\le y_1\le0.215$. Every inextendible causal curve followed into the past in $M$ from a point of $J_n([0,S+1]\times\{|\by|\le y_1\})$ passes, until it reaches $B_*$, through the parts with $|\by|\le y_1$ of the images of $J_n,J_{n-1},\dots,J_0$ and of $j_-$, in this order, with $s$ decreasing within each of them. If $|\by|<y_1$ at the starting point, then $|\by|<y_1$ throughout.
\end{enumerate}
\end{lemma}
\begin{proof}
In this proof, all curves followed into the past are past-inextendible causal curves. By Proposition~\ref{prop:c}(iii) and (iv) and by \eqref{eq:stepbd}, the difference between $(g_n,\bw_n)$ and the self-similar solution $(\hg,\hw)$ is at most $C\eta$ on $[0,S+1]\times\bar B$. Since $\eta$ and $\eps_0$ are small, Lemma~\ref{lem:outflow}(i) and (iii) can be used for $(g_n,\bw_n)$ and for the solution of Lemma~\ref{lem:early}. That is, in these, a curve followed into the past proceeds with $s$ decreasing, and, when $0.21\le y_1\le0.23$, it does not pass from the part $|\by|<y_1$ to the part $|\by|\ge y_1$.

\emph{Step 1: $j_-$.} Set $B_*':=B_*\cap\{|\by|\le0.23\}$. Since $\Sigma'$ is a Cauchy hypersurface of $M$, $B_*'$ is acausal in $M$. In the interior of $B_*$, the initial data of $M$ and of the solution of Lemma~\ref{lem:early} are the same; hence, by the uniqueness of solutions, there is near $B_*'$ a map into $M$ that preserves the metric and the one-form and is the identity map on $B_*'$. A curve followed into the past from a point of $\cD_0$ remains in $|\by|\le0.23$, passes to the past side of $\Sigma$ at a point of $B_*'$, and does not return to $\cD_0$. Hence Lemma~\ref{lem:glue} (with $A=B_*'$ and $D_+=\cD_0$) yields $j_-$, and $j_-(\cD_0)\subset D^+(B_*')\subset D^+(B_*)$.

\emph{Step 2: $J_n$, and (i), (ii).} We construct these successively in $n$. For $n=0$ we set $J_{-1}:=j_-$, $\sfS_{-1}:=B_*'$ and $\cP_0:=\Psi_{\alpha(\sd)}(\{0\}\times\bar B)$, and for $n\ge1$ we set $\cP_n:=\theta_S\Psi_{\alpha_{n-1}}(\{0\}\times\bar B)$. Since $\Psi_\alpha$ is close to the identity map and is the identity map for $|\by|\ge0.21$, $\cP_n$ is a spacelike graph $\{s=\phi_n(\by)\}$ over $|\by|\le Y$, close to $s=0$ (when $n=0$) or to $s=S$ (when $n\ge1$), and lies in the domain of definition of $J_{n-1}$. In the domain of definition of $J_{n-1}$, $s-\phi_n(\by)$ strictly decreases along curves followed into the past.

Suppose that (i) and (ii) hold for $J_{n-1}$ (for $n=0$ this is the result of Step 1). A curve followed into the past from the image under $J_{n-1}$ of a point of $\cP_n$ is, by the last statement of Lemma~\ref{lem:glue}, in the image of $J_{n-1}$ until it reaches $\sfS_{n-1}$, and during this time it does not return to $J_{n-1}(\cP_n)$. After passing through a point of $\sfS_{n-1}$, it does not return to $J_{n-1}(\cP_n)$ either. For if it did, then, since $J_{n-1}(\cP_n)\subset D^+(\sfS_{n-1})$, it would intersect $\sfS_{n-1}$ once more further on, contradicting either the fact that $\sfS_{n-1}$ is acausal or the fact that there is no closed causal curve in $M$. Hence $J_{n-1}(\cP_n)$ is acausal.

The state $u_n$ is the state, adapted to the wave gauge, of the pull-back by $\Psi_{\alpha(\sd)}$ of the solution of Lemma~\ref{lem:early} if $n=0$, and of the pull-back by $\Psi_{\alpha_{n-1}}$ of $(e^{4S}\theta_S^*g_{n-1},e^S\theta_S^*\bw_{n-1})$ if $n\ge1$. As stated in Section~\ref{subsec:state}, $(g_n,\bw_n)$ and the pulled-back pair agree near $\{0\}\times\bar B$ up to a change of coordinates, and this change of coordinates $\chi_n$ is equal to the identity map on $\{s=0\}$, including first derivatives. We therefore set, near $\{0\}\times\bar B$,
\[
\iota_0:=j_-\circ\Psi_{\alpha(\sd)}\circ\chi_0\quad(n=0),\qquad\iota_0:=J_{n-1}\circ\theta_S\circ\Psi_{\alpha_{n-1}}\circ\chi_n\quad(n\ge1).
\]
Then $\iota_0^*g_M=e^{-4nS}g_n$ and $\iota_0^*\bw_M=e^{-nS}\bw_n$, and $\iota_0(\{0\}\times\bar B)=J_{n-1}(\cP_n)$ is acausal. A curve followed into the past from a point of $[0,S+1]\times\bar B$ does not leave through $|\by|=Y$; it proceeds with $s$ decreasing and reaches $\{s=0\}$, and after that it is where $s<0$. Hence, applying Lemma~\ref{lem:glue} to the solution $(e^{-4nS}g_n,e^{-nS}\bw_n)$ with $A=\{0\}\times\bar B$ and $D_+=[0,S+1]\times\bar B$, we obtain $J_n$, and (i) holds. We have $\sfS_n=J_{n-1}(\cP_n)$ and $J_n([0,S+1]\times\bar B)\subset D^+(\sfS_n)$. Since $\sfS_n\subset D^+(\sfS_{n-1})$, Lemma~\ref{lem:dod}\ref{it:dod1} gives $D^+(\sfS_n)\subset D^+(\sfS_{n-1})\subset\dots\subset D^+(B_*)$. Since $M$ is globally hyperbolic and $B_*$ and $\sfS_n$ are compact, $J^+(B_*)\cap J^-(\sfS_n)$ is compact \cite[Section~6.6]{HawkingEllis}.

\emph{Step 3: (iii).} The statement on $J_{n-1}^{-1}(\sfS_n)=\cP_n$ was given in Step 2. Let $p$ be a point of $[0,S+1]\times\bar B$ lying strictly to the past of $\cP_n$. Since $s-\phi_n$ decreases, a curve followed into the past from $J_{n-1}(p)$ does not intersect $\sfS_n$ until it reaches $\sfS_{n-1}$. After that, for the same reason as in Step 2, it does not intersect $\sfS_n$ either. Hence $J_{n-1}(p)\notin D^+(\sfS_n)$. If $k\ge n$, then $J_k([0,S+1]\times\bar B)\subset D^+(\sfS_k)\subset D^+(\sfS_n)$ by (ii) and Step 2. The same applies to $j_-$.

\emph{Step 4: (iv).} By the last statement of Lemma~\ref{lem:glue}, a curve followed into the past from a point of $J_n([0,S+1]\times\bar B)$ is in the image of $J_n$ until it reaches $\sfS_n$, and $s$ decreases there. As stated at the beginning, the condition $|\by|\le y_1$ or $|\by|<y_1$ is preserved during this time. A point $J_n(0,\by)$ of $\sfS_n$ is $\theta_S\Psi_{\alpha_{n-1}}(0,\by)$ in the coordinates of $J_{n-1}$ (if $n=0$, it is $\Psi_{\alpha(\sd)}(0,\by)$ in the coordinates of $j_-$). Since $\Psi_\alpha$ is the identity map for $|\by|\ge0.21$ and maps $\{|\by|<0.21\}$ to itself, the condition is preserved here as well. It suffices to repeat this.
\end{proof}

When the initial data are spherically symmetric, the whole of the above procedure is invariant under the action of the orthogonal group $O(3)$. We state this, since it is used in Part IV.

\begin{lemma}[The case of spherically symmetric initial data]\label{lem:Jsym}
Suppose that $O(3)$ acts smoothly on $\Sigma'$ and preserves $\sd'$. Suppose also that $B_*$ is preserved by this action and that the action there consists of the rotations and reflections of the coordinates $x$. Then the action of $O(3)$ extends in exactly one way to an action on $M$ preserving the metric and the fluid. The map $j_-$ and all the maps $J_n$ of Lemma~\ref{lem:Jn} commute with the rotations and reflections of $\by$ and the action on $M$. In particular, for every $b\in(0,Y]$, $J_n(\{0\}\times\{|\by|\le b\})$ is preserved by the action of $O(3)$ on $M$.
\end{lemma}
\begin{proof}
Let $O\in O(3)$. By the uniqueness of the maximal development, the action of $O$ on $\Sigma'$ extends in exactly one way to a diffeomorphism $O_M$ of $M$ preserving the metric and the fluid. Just as $j_-$ does, $O_M\circ j_-\circ O^{-1}$ embeds the solution of Lemma~\ref{lem:early} into $M$ (this solution is invariant under $O$, since $\sd$ is invariant) and is the identity map on the part $|\by|\le0.23$ of $B_*$; hence it is equal to $j_-$. By Lemma~\ref{lem:initial}(iii) and Proposition~\ref{prop:step}, all $u_n$ are invariant under $O$, and $\Psi_{\alpha(\sd)}$ and $\Psi_{\alpha_n}$ commute with $O$. If $J_{n-1}$ (or $j_-$, when $n=0$) commutes with the action of $O$, then $O_M\circ J_n\circ O^{-1}$ and $J_n$ pull $g_M$ back to the same metric and are equal on $\{s=0\}$, including first derivatives. Hence they are equal everywhere.
\end{proof}

\subsection{The position in the spherically symmetric comparison solution}\label{subsec:position}
By Proposition~\ref{prop:shadow}, if $\cc(\sd)\ne0$, then $u_i$ is close to the state $\sfR^i\sfU(z_0)$ made from the spherically symmetric solution $\cU[z_0]$. In this subsection we determine which hypersurface of $\cU[z_0]$ this state belongs to. In this section we write $(\us,\uby)$ and $\uy=|\uby|$ for the coordinates of the solution $\cU[z]$ of \eqref{II:eq:family}, and we set $\uz:=ze^{\lambda_1\us}$ at points of $\cU[z]$.

\begin{lemma}\label{lem:slice}
There exist $C$ and $\eta_3>0$ such that the following holds when $0<\eta\le\eta_3$. Let $z_0\ne0$ and $n\ge0$, and suppose that $\norm{\sfR^i\sfU(z)}_{\jj}\le C_*\eta$ for all $z$ of the same sign as $z_0$ with $0<|z|\le|z_0|$ and for all $i\le n$ (here $C_*$ is the constant of Proposition~\ref{prop:shadow}). For $i\le n$, we write $(g_{(i)},\bw_{(i)})$ for the pair of gravitational field and fluid represented by the solution of \eqref{eq:evol} whose value at $s=0$ is $\sfR^i\sfU(z_0)$.
\begin{enumerate}[label=(\roman*),nosep]
\item For all $i\le n$, $|z_0|e^{\lambda_1iS}\le C\eta$, and there is a smooth embedding $\Theta_i$ from a neighborhood of $[0,S+1]\times\bar B$ into $\cU[z_0e^{\lambda_1iS}]$, commuting with the action of $O(3)$, such that $(g_{(i)},\bw_{(i)})=\Theta_i^*\,\cU[z_0e^{\lambda_1iS}]$. The difference between the components $(\us,\uby)$ of $\Theta_i$ and $(s,\by)$ is at most $C\eta$ (at most $C|z_0|$ if $i=0$), including derivatives of order at most $\jj-3$.
\item On $\{s=0\}$, including first derivatives, $\Theta_0=\Psi_{\alpha(z_0)}$ and $\Theta_{i+1}=\theta_S^{-1}\circ\Theta_i\circ\theta_S\circ\Psi_\alpha$ ($i<n$). This $\alpha$ is that of \eqref{II:eq:Rdef} used when $\sfR^{i+1}\sfU(z_0)$ is constructed from $\sfR^i\sfU(z_0)$.
\item Set $z_{\rm e}:=z_0e^{\lambda_1nS}$. Then
\begin{equation}\label{eq:asize}
|\sfz(\sfR^n\sfU(z_0))-z_{\rm e}|\le C\eta^2.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
In what follows, $z$ ranges over the numbers of the same sign as $z_0$ with $0<|z|\le|z_0|$. Set $z_{(i)}:=ze^{\lambda_1iS}$, and define $(g_{(i)},\bw_{(i)})$ in the same way for $z$ in place of $z_0$. By induction on $i\le n$, we construct smooth local diffeomorphisms $\Theta_i=\Theta_i(z)$, defined near $\{0\}\times\bar B$ and commuting with the action of $O(3)$, that satisfy the following two conditions.
\begin{enumerate}[label=(\alph*),nosep]
\item $(g_{(i)},\bw_{(i)})=\Theta_i^*\cU[z_{(i)}]$ near $\{s=0\}$. The values and first derivatives of $\Theta_i$ on $\{0\}\times\bar B$ depend continuously on $z$ and approach those of the identity map as $z\to0$.
\item On $\{0\}\times\bar B$, the difference between the components of $\Theta_i$ and $(s,\by)$ is at most $C_1\eta$, including derivatives of order at most $\jj-3$, and $|z_{(i)}|\le C_1\eta$. Here $C_1$ does not depend on $i$, $n$, $z$ or $\eta$.
\end{enumerate}

\emph{Step 1: (a) implies (b).} From $\norm{\sfR^i\sfU(z)}_{\jj}\le C_*\eta$ and \eqref{eq:evol}, on $\{0\}\times\bar B$, $g_{(i)}-\hg$, including derivatives of order at most $\jj-1$, and $\bw_{(i)}-\hw$, including derivatives of order at most $\jj-2$, are at most $C\eta$. In $\cU[z_{(i)}]$ we have $\bw=-d\underline t$ and $\underline t=-e^{-\us}$, and $\underline t$ and the area radius $\underline R$ determine $\Theta_i$.
\begin{itemize}[nosep]
\item \emph{Derivatives of the time.} Comparing $d\underline t=-\bw_{(i)}$ with $dt=-\hw$, we see that $\underline t-t$, up to an additive constant, is at most $C\eta$, including derivatives of order at most $\jj-1$.
\item \emph{The area radius.} Since $\underline R^2$ and $R^2$ are the components of $g_{(i)}$ and $\hg$ in the directions tangent to the spheres, $|\by|^2(\underline R^2/R^2-1)$ is a sum of components of $g_{(i)}-\hg$ multiplied by smooth functions. Dividing by $|\by|^2$ lowers the order of differentiation by two, and $\underline R/R-1$ is at most $C\eta$, including derivatives of order at most $\jj-3$.
\item \emph{The origin of time.} To determine the constant remaining in $\underline t-t$, we consider $Q:=f^{-3}\mathsf u(f)$ at the center $(0,0)$. At the center, $f=e^{\us}H(\uz,0)$, $\mathsf u=f\pa_{\underline t}$ and $\pa_{\underline t}\us=e^{\us}$; hence in $\cU[z_{(i)}]$
\[
Q=\mathsf q(\uz),\qquad\mathsf q(\zeta):=\frac{1+\lambda_1\zeta\pa_\zeta\log H(\zeta,0)}{H(\zeta,0)}=\frac1{H(0)}\bigl\{1+(\lambda_1-1)\sigma_1\zeta+O(\zeta^2)\bigr\}.
\]
Since $(\lambda_1-1)\sigma_1\ne0$, there are $z_*>0$ and $c>0$ such that $|\mathsf q(\zeta)-\mathsf q(0)|\ge c|\zeta|$ for $|\zeta|\le z_*$. Since $Q$ is determined by $(g_{(i)},\bw_{(i)})$ and its first derivatives, $|\mathsf q(\uz)-\mathsf q(0)|\le C\eta$. Therefore $\uz$ at the center satisfies $|\uz|\le C\eta$ if $|\uz|\le z_*$. For fixed $i$, by (a), $\uz=z_{(i)}e^{\lambda_1\us}$ at the center depends continuously on $z$ and approaches 0 as $z\to0$. If $\eta$ is small, $|\uz|$ cannot take values between $C\eta$ and $z_*$; hence $|\uz|\le C\eta$ at the center for all $z$. Then, at the center, $e^{\us}=f/H(\uz,0)=1+O(\eta)$ and $\us=O(\eta)$, and the remaining constant is also $O(\eta)$. Moreover, $|z_{(i)}|=|\uz|e^{-\lambda_1\us}\le C\eta$.
\end{itemize}
This gives (b). When $i=0$, we have $\norm{\sfU(z)}_{\jj}\le C|z|$ by \eqref{eq:Uz}; hence, carrying out the same argument with $|z|$ in place of $\eta$, we find that the differences are at most $C|z|$.

\emph{Step 2: $\Theta_0$.} Since $\sfU(z)=\st(\Psi_{\alpha(z)}^*\cU[z])$, as stated in Section~\ref{subsec:state}, $(g_{(0)},\bw_{(0)})$ agrees with $\Psi_{\alpha(z)}^*\cU[z]$ up to a change of coordinates that is equal to the identity map on $\{s=0\}$, including first derivatives. If we let $\Theta_0$ be the composition of $\Psi_{\alpha(z)}$ and this change of coordinates, then (a) holds. Both commute with the action of $O(3)$.

\emph{Step 3: constructing $\Theta_{i+1}$ from $\Theta_i$.} Let $i\le n$, and suppose that $\Theta_i$ satisfies (a) and (b). By Proposition~\ref{prop:step}, $(g_{(i)},\bw_{(i)})$ is defined on $[0,S+1]\times\bar B$, and there its difference from $(\hg,\hw)$ is at most $C\eta$. By the first equation of \eqref{II:eq:potential}, $d\bw_{(i)}=0$ is preserved along the fluid particle world lines. Hence $\Theta_i$ extends to the whole of $[0,S+1]\times\bar B$ by means of $\underline t$, with $d\underline t=-\bw_{(i)}$, and the area radius $\underline R$, and there too, for the same reason as in Step 1, its difference from the identity map is at most $C\eta$ (at most $C|z|$ if $i=0$), including derivatives of order at most $\jj-3$. In particular, if $\eta$ is small, then $\Theta_i$ is one-to-one, and, since $|z_{(i)}|\le C_1\eta$, its image lies in the range where $\cU[z_{(i)}]$ is defined ($|\uz|\le|z_\pm|$, $\uy\le Y_1$). By the uniqueness of spherically symmetric solutions, $(g_{(i)},\bw_{(i)})=\Theta_i^*\cU[z_{(i)}]$ on $[0,S+1]\times\bar B$.

Let $i<n$. From \eqref{II:eq:Rdef} and \eqref{II:eq:Ushift},
\[
\sfR^{i+1}\sfU(z)=\st\bigl((\theta_S^{-1}\circ\Theta_i\circ\theta_S\circ\Psi_\alpha)^*\,\cU[z_{(i+1)}]\bigr)
\]
(where $\alpha$ is the one used when $\sfR^{i+1}\sfU(z)$ is constructed from $\sfR^i\sfU(z)$). As in Step 2, we compose with a change of coordinates that is equal to the identity map on $\{s=0\}$, including first derivatives, and obtain $\Theta_{i+1}$. Since $\alpha$ and $(g_{(i)},\bw_{(i)})$ depend continuously on $z$, and $\sfR^i\sfU(z)\to0$ and $\alpha\to0$ as $z\to0$, (a) holds for $i+1$. Taking $z=z_0$, we obtain (i) and (ii).

\emph{Step 4: (iii).} Let $\Theta:=\Theta_n(z_0)$, and regard $\zeta:=\Theta-\mathrm{id}$ (the difference of the coordinate components) as a vector field near $\{0\}\times\bar B$. By \eqref{II:eq:Uexp}, $\cU[z_{\rm e}]-(\hg,\hw)-z_{\rm e}\gm=O(z_{\rm e}^2)$; hence, on $\{0\}\times\bar B$, including derivatives of order at most $\jj-4$,
\[
\Theta^*\cU[z_{\rm e}]=(\hg,\hw)+z_{\rm e}\gm+\Lie_\zeta(\hg,\hw)+O(\eta^2).
\]
Since $\sfR^n\sfU(z_0)=\st(\Theta^*\cU[z_{\rm e}])$, \eqref{eq:stquad} gives, in $\bfH^{\jj-5}$,
\[
\sfR^n\sfU(z_0)=\st'\bigl(z_{\rm e}\gm+\Lie_\zeta(\hg,\hw)\bigr)+O(\eta^2).
\]
Since $\sfz$ is bounded on $\bfH^{\jj-5}$, \eqref{eq:asize} follows from Proposition~\ref{prop:Ec}(ii) and (iii).
\end{proof}

From Proposition~\ref{prop:c}(iv), \eqref{eq:shadow} and \eqref{eq:asize}, if $\eta$ is small and $\cc(\sd)\ne0$, then, for $n=n_{\rm e}(\sd)$ and the $z_0$ of Proposition~\ref{prop:shadow},
\begin{equation}\label{II:eq:arange}
\tfrac14\eta\le|z_{\rm e}|\le2e^{\lambda_1S}\eta,\qquad \text{the sign of }z_{\rm e}=z_0e^{\lambda_1nS}\text{ is that of }\cc(\sd).
\end{equation}

The next lemma compares the part of $M$ consisting of the images of the maps $J_i$ with a single spherically symmetric solution. It is used in Part III.

\begin{lemma}[The difference from the spherically symmetric comparison solution]\label{lem:compareJ}
If $\cc(\sd)\ne0$, let $n:=n_{\rm e}(\sd)$, and let $z_0$ be the number of Proposition~\ref{prop:shadow}. If $\cc(\sd)=0$, let $n:=\infty$ and $z_0:=0$ ($\cU[0]$ is the self-similar solution). We write $(g_{\rm b},\bw_{\rm b})$ for the metric and the one-form of $\cU[z_0]$, and set
\[
\hat\eps:=\eps_0+|z_0|,\qquad\varkappa:=\min\Bigl\{\frac18,\ \frac{\log(4/3)}{8S}\Bigr\}.
\]
For a symmetric 2-tensor $h$ and a one-form $\psi$ on $\cU[z_0]$, we write $|(h,\psi)|_k$ for the sum of the absolute values of the derivatives of order at most $k$ of the components of $e^{4\us}h$ and $e^{\us}\psi$ in the coordinates $(\us,\uby)$. If $\eta$ and $\eps_0$ are small, then for every integer $i$ with $0\le i\le n$ there is a smooth embedding $\hat\Theta_i$ from a neighborhood of $[0,S+1]\times\bar B$ into $\cU[z_0]$, commuting with the action of $O(3)$, such that the following hold. Here $C$ does not depend on $\sd$, $i$ or $\eta$.
\begin{enumerate}[label=(\roman*),nosep]
\item The difference between $\hat\Theta_i$ and $\theta_{iS}$, in the coordinate components, is at most $C\eta$ (at most $C|z_0|$ if $i=0$), including derivatives of order at most $\jj-3$.
\item Set $j_i:=J_i\circ\hat\Theta_i^{-1}$. Then on $\hat\Theta_i([0,S+1]\times\bar B)$
\begin{equation}\label{eq:jclose}
\bigl|(j_i^*g_M-g_{\rm b},\ j_i^*\bw_M-\bw_{\rm b})\bigr|_{\jj-5}\le C\hat\eps\,e^{-8\varkappa\us}.
\end{equation}
\item There is $s_*\in(0,\frac14]$, not depending on $\sd$, $i$ or $\eta$, such that if $i+1\le n$, then on $\{0\le s\le s_*,\ 0.2122\le|\by|\le0.2138\}$
\[
J_{i+1}=J_i\circ\theta_S,\qquad\hat\Theta_{i+1}=\hat\Theta_i\circ\theta_S.
\]
Consequently, on the image of this set under $\hat\Theta_{i+1}$, $j_{i+1}=j_i$. Moreover, $J_0=j_-$ on $\{0\le s\le s_*,\ 0.2122\le|\by|\le0.2138\}$.
\item There is exactly one smooth function $\beta_i$, defined for $0\le s\le S+1$, with $\hat\Theta_i(\{|\by|=\beta_i(s)\})\subset\{\uy=0.213\}$, and $|\beta_i-0.213|+|\beta_i'|\le C\eta$. The set $J_i(\{|\by|=\beta_i(s)\})$ is a spacelike hypersurface, and every inextendible causal curve followed into the past in $M$ from a point of it passes, apart from the starting point, through the part $|\by|<\beta_i(s)$ of the image of $J_i$, the part $|\by|<\beta_{i-1}(s)$ of the image of $J_{i-1}$, \dots, and the part $|\by|<\beta_0(s)$ of the image of $J_0$, in this order, with $s$ decreasing, then through the part $|\by|<0.2138$ of the image of $j_-$, and reaches $B_*$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $\cc(\sd)\ne0$, Proposition~\ref{prop:shadow}(i) allows us to use Lemma~\ref{lem:slice}. If $\cc(\sd)=0$, let $\Theta_i$ be the identity map and $(g_{(i)},\bw_{(i)}):=(\hg,\hw)$. Set $\hat\Theta_i:=\theta_{iS}\circ\Theta_i$. Then (i) follows from Lemma~\ref{lem:slice}(i).

\emph{Step 1: (ii).} By \eqref{II:eq:Ushift}, $\hat\Theta_i^*g_{\rm b}=e^{-4iS}g_{(i)}$ and $\hat\Theta_i^*\bw_{\rm b}=e^{-iS}\bw_{(i)}$, and by Lemma~\ref{lem:Jn}(i), $J_i^*g_M=e^{-4iS}g_i$ and $J_i^*\bw_M=e^{-iS}\bw_i$. Hence
\[
j_i^*g_M-g_{\rm b}=(\hat\Theta_i^{-1})^*\bigl\{e^{-4iS}(g_i-g_{(i)})\bigr\},\qquad j_i^*\bw_M-\bw_{\rm b}=(\hat\Theta_i^{-1})^*\bigl\{e^{-iS}(\bw_i-\bw_{(i)})\bigr\}.
\]
Since $\us=iS+O(1)$ on the image of $\hat\Theta_i$, the functions $e^{4\us}e^{-4iS}$ and $e^{\us}e^{-iS}$ are bounded together with their derivatives. If $\cc(\sd)\ne0$, then by \eqref{eq:shadowi} and \eqref{eq:stepbd}, on $[0,S+1]\times\bar B$ the difference of the solutions of \eqref{eq:evol} whose values at $s=0$ are $u_i$ and $\sfR^i\sfU(z_0)$ is at most $C2^{-i}\hat\eps$ in $\norm\cdot_{\jj-1}$. If $\cc(\sd)=0$, it is at most $C(\frac34)^i\eps_0$ by Proposition~\ref{prop:c}(iii). By the Sobolev inequality, \eqref{eq:evol}, and the estimates for the derivatives of $\hat\Theta_i$ of order at most $\jj-3$, the left-hand side of \eqref{eq:jclose} is at most $C(\frac34)^i\hat\eps$. Since $\us\le(i+1)S+2$ on the image of $\hat\Theta_i$, the choice of $\varkappa$ gives $(\frac34)^i\le e^{-8\varkappa iS}\le Ce^{-8\varkappa\us}$.

\emph{Step 2: (iii).} Since $\Psi_\alpha$ is the identity map for $|\by|\ge0.21$, on $\{s=0,\ 0.21\le|\by|\le Y\}$ we have $J_{i+1}=J_i\circ\theta_S$, including first derivatives, by Lemma~\ref{lem:Jn}(i). Both $(g_{i+1},\bw_{i+1})$ and $(e^{4S}\theta_S^*g_i,e^S\theta_S^*\bw_i)$ satisfy the wave gauge condition relative to the self-similar solution (by \eqref{eq:homothety}, this condition is preserved by $\theta_S$ and by the rescaling), and their values and first derivatives there are equal. Since the propagation speed of solutions of the reduced equations is finite, there is $s_*\in(0,\frac14]$, not depending on $\sd$, $i$ or $\eta$, such that the two agree on $\{0\le s\le s_*,\ 0.2122\le|\by|\le0.2138\}$. There $J_{i+1}$ and $J_i\circ\theta_S$ pull $g_M$ back to the same metric and are equal at $s=0$, including first derivatives; hence they agree there. The same applies to $J_0$ and $j_-$.

As for $\hat\Theta_i$, by Lemma~\ref{lem:slice}(ii), on $\{s=0,\ 0.21\le|\by|\le Y\}$, including first derivatives,
\[
\hat\Theta_{i+1}=\theta_{(i+1)S}\circ\theta_S^{-1}\circ\Theta_i\circ\theta_S=\hat\Theta_i\circ\theta_S.
\]
Since $(g_{(i+1)},\bw_{(i+1)})$ and $(e^{4S}\theta_S^*g_{(i)},e^S\theta_S^*\bw_{(i)})$ also agree on $\{0\le s\le s_*,\ 0.2122\le|\by|\le0.2138\}$, for the same reason as above, we have $\hat\Theta_{i+1}=\hat\Theta_i\circ\theta_S$ there.

\emph{Step 3: (iv).} By (i), the $\uy$ component of $\hat\Theta_i$ differs from $|\by|$ by at most $C\eta$, including first derivatives, and it is invariant under the action of $O(3)$. Hence the implicit function theorem determines $\beta_i$. On causal curves followed into the past with respect to $(g_i,\bw_i)$, since $a(0.213)>1$ and $|\beta_i'|\le C\eta$, it follows from \eqref{eq:xspeed} that, if $\eta$ is small, $|\by|-\beta_i(s)$ strictly decreases toward the past at points where $|\by|=\beta_i(s)$. Therefore the hypersurface $\{|\by|=\beta_i(s)\}$ is spacelike with respect to $g_i$, and a curve followed into the past from a point on this hypersurface enters the part $|\by|<\beta_i(s)$ and remains there until it reaches $s=0$.

Let $J_i(0,\by)$, with $|\by|<\beta_i(0)$, be the point where it reaches $s=0$. Let $i\ge1$. If $|\by|\ge0.21$, this point is $J_{i-1}(S,\by)$, and $\beta_i(0)=\beta_{i-1}(S)$ by (iii); hence $|\by|<\beta_{i-1}(S)$. If $|\by|<0.21$, then, as seen in Step 4 of the proof of Lemma~\ref{lem:Jn}, in the coordinates of $J_{i-1}$ we also have $|\by|<0.21<\beta_{i-1}$. Hence the same is repeated within the image of $J_{i-1}$. Finally, a point of the image of $J_0$ with $s=0$ has $|\by|<\beta_0(0)<0.2138$; therefore $|\by|<0.2138$ in the coordinates of $j_-$ as well, and since $a(0.2138)>1$, the curve remains in this range until it reaches $B_*$ (Lemma~\ref{lem:outflow}(i) and (iii)).
\end{proof}
In Part III we write the coordinates $(\us,\uby)$ of $\cU[z_0]$ simply as $(s,\by)$.

\begin{lemma}[The future of points near the center]\label{lem:infuture}
There is a number $\delta_0\in(0,\frac18]$, determined by $S$ and the self-similar solution alone, such that the following holds if $\eta$ is small. Let $i$ be an integer with $0\le i\le n_{\rm e}(\sd)$ if $\cc(\sd)\ne0$, and with $i\ge0$ if $\cc(\sd)=0$, and let $|\by|\le\delta_0$. Then
\begin{equation}\label{eq:infuture}
J_i\bigl(\{S-\tfrac14\le s\le S+\tfrac14\}\times\bar B\bigr)\subset I^+\bigl(J_i(0,\by)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
We use $x$ of \eqref{eq:pfun} and set $x_Y:=x(Y)$. In Section~\ref{subsec:onestep} we took $S$ such that $S\ge1+x_Y$. We take $c\in(0,\frac12]$ such that $x_Y/(1-c)\le x_Y+\frac14$. Since $|\bfa|_\gamma=a$ is 0 at $y=0$, if we take $\delta_0\in(0,\frac18]$ small, then $a(|\by|)+|v|_\gamma\le1-c$ for all points with $|\by|\le\delta_0$ and all vectors $v$ whose length in coordinate components is at most $2\delta_0$.

Let $|\by_0|\le\delta_0$, $|s_1-S|\le\frac14$ and $|\by_1|\le Y$. We follow into the past from $(s_1,\by_1)$ the radial curve with $dx/ds=a+1-c$. Since $a\ge0$, it reaches the center by the time $s$ has decreased by $x_Y/(1-c)$. If $(s',0)$ is the point reached, then $s'\ge S-\frac14-x_Y-\frac14\ge\frac12$. Next, we proceed into the past from $(s',0)$ to $(0,\by_0)$ along $\by=(1-s/s')\by_0$. On this curve, $|d\by/ds|=|\by_0|/s'\le2|\by_0|$. The joined curve lies in $[0,S+1]\times\bar B$ and satisfies $|d\by/ds-\bfa|_\gamma\le1-c$. Since the difference between $(g_i,\bw_i)$ and $(\hg,\hw)$ is at most $C\eta$, this curve is timelike with respect to $g_i$ if $\eta$ is small, depending on $c$. Therefore its image under $J_i$ is a future-directed timelike curve from $J_i(0,\by_0)$ to $J_i(s_1,\by_1)$.
\end{proof}

\subsection{The future of the central ball in the comparison solution}\label{subsec:compfuture}
From this subsection to the end of Section~\ref{subsec:domdep}, let $\cc(\sd)\ne0$ and $n:=n_{\rm e}(\sd)$, let $z_0$ be the number of Proposition~\ref{prop:shadow}, and let $z_{\rm e}:=z_0e^{\lambda_1nS}$ and $\Theta:=\Theta_n$ (Lemma~\ref{lem:slice}). The solution in $M$ magnified by the factor $e^{2nS}$ is close to $\Theta^*\cU[z_{\rm e}]$ on the hypersurface $\{0\}\times\bar B$. We therefore first examine the future of the central ball in $\cU[z_{\rm e}]$. We write $z_\pm$ for $z_-$ if $z_{\rm e}<0$, and for $z_+$ if $z_{\rm e}>0$ (and similarly for $\vartheta$, $\rho_\pm$, $T_\pm$).

In $\cU[z_{\rm e}]$, we use the coordinates $(\us,\uy)$ on the part $|\uz|\le|z_\pm|$, and beyond it the coordinates $(t',R)$ rescaled so that the time at which $|\uz|=|z_\pm|$ is $t'=0$ (Proposition~\ref{prop:family}(iii) and (iv)). By \eqref{II:eq:arange}, the magnification factor of this rescaling lies in a range determined by $\eta$ alone.

Let $\mathsf b\in\{\frac12,\frac34\}$. By Lemma~\ref{lem:slice}(i), if $\eta$ is small, then on $\{0\}\times\bar B$ the quantity $\uy-\mathsf b\,\vartheta|\uz|$ is strictly increasing in $|\by|$, and the set of all $\by$ such that $\Theta(0,\by)$ satisfies $\uy\le\Yc+\mathsf b\,\vartheta|\uz|$ is a closed ball $\{|\by|\le r_{\mathsf b}\}$. Here $r_{\mathsf b}=\Yc+O(\eta)$ and $r_{1/2}<r_{3/4}<0.21$.

\begin{lemma}\label{lem:region}
If $\eta$ is small, there is $\beta_*>0$, depending on $\eta$ alone, such that the following holds for all $z_{\rm e}$ in the range \eqref{II:eq:arange} and all $\Theta$ of Lemma~\ref{lem:slice}. Let $|\beta|\le\beta_*$, and let $\ell^{\mathsf b}_\beta$ be a curve that starts from the sphere $\Theta(\{0\}\times\{|\by|=r_{\mathsf b}\})$ and proceeds radially with the speed obtained by adding $\beta$ to the speed of ingoing light viewed in the coordinates $(\us,\uy)$, $(t',R)$ (speeds are counted positive in the outward direction).
\begin{enumerate}[label=(\roman*),nosep]
\item $\ell^{\mathsf b}_\beta$ lies in $\uy<\Yc+\vartheta|\uz|$ for $|\uz|<|z_\pm|$, and in $R<\rho_\pm(t')$ for $t'\ge0$, and $R\ge0.17$ at $t'=0$. If $z_{\rm e}<0$, it reaches the center while $t'<T_-$, and if $z_{\rm e}>0$, it reaches $R=R_{\mathrm e}(t')$ while $0<t'<T_+$.
\item For all $\beta$ with $|\beta|\le\beta_*$, $\ell^{1/2}_\beta$ lies, compared at the same time, strictly inside $\ell^{3/4}_{-\beta_*}$ until it reaches the center or $R=R_{\mathrm e}(t')$.
\end{enumerate}
\end{lemma}
\begin{proof}
When $\beta=0$, (i) follows from Lemma~\ref{lem:rays}(i) and (ii). Since $\mathsf b<1$, and since \eqref{eq:barrier}, \eqref{eq:barrier2} and the inequalities for the slopes of the polygonal lines in Proposition~\ref{prop:family} are strict inequalities, the inequalities of (i) also hold as strict inequalities. Statement (ii) follows from the fact that ingoing radial null geodesics do not intersect one another. Here the two geodesics start at slightly different times. However, the slope of the hypersurface $\Theta(\{0\}\times\bar B)$ containing the starting points is at most $C\eta$, so the distance that a geodesic moves in between is smaller than the difference of the radii of the two initial spheres; hence, also at the later of the two starting times, $\ell^{1/2}_0$ is strictly inside. The starting point of the curve lies in a compact set of $(z_{\rm e},\us,\uy)$ determined by $\eta$ alone, on which $|\uz|$ is bounded below by a positive number. Hence, by continuity with respect to $\beta$, $\beta_*$ can be taken uniformly.
\end{proof}

Let $\cW$ be the hypersurface obtained by rotating $\ell^{3/4}_{-\beta_*}$. Consider the set of all points of $\cU[z_{\rm e}]$ that lie to the future of $\Theta(\{0\}\times\{|\by|\le r_{3/4}\})$ and inside $\cW$ (boundaries included), and let $\cC$ be this set, with $\{t'>0,\ R<R_{\mathrm e}(t')\}$ removed from it when $z_{\rm e}>0$. Moreover, when $z_{\rm e}>0$, set
\[
\cC_+:=\cC\cap\bigl(\{t'=0,\ R\le R_{\mathrm e}(0)\}\cup\{t'\ge0,\ R=R_{\mathrm e}(t')\}\bigr)
\]
and when $z_{\rm e}<0$, set $\cC_+:=\emptyset$. The set $\cC$ is the range, within the future of the central ball, where $\cU[z_{\rm e}]$ is known to be smooth, and when $z_{\rm e}>0$, it ends on the future side on the hypersurface $\cC_+$ whose edge is a closed trapped surface.

Lemma~\ref{lem:region} remains true if $\beta_*$ is replaced by a smaller positive number. Moreover, $\cC$ is contained in the compact set that is defined in the same way with $\ell^{3/4}_0$ in place of $\ell^{3/4}_{-\beta_*}$ and does not depend on $\beta_*$. On this set, the difference between the speeds of radial outgoing light and radial ingoing light, viewed in the coordinates $(\us,\uy)$, $(t',R)$, is bounded below by a positive number determined by $\eta$ alone. We take $\beta_*$ smaller than this number.

\begin{lemma}\label{lem:Cset}
\begin{enumerate}[label=(\roman*),nosep]
\item $\cC$ is compact, and $\cU[z_{\rm e}]$ is a smooth solution defined in a neighborhood of $\cC$.
\item The boundary of $\cC$ is the union of $\Theta(\{0\}\times\{|\by|\le r_{3/4}\})$, $\cW$ and $\cC_+$. $\cW$ and $\cC_+$ are piecewise smooth spacelike hypersurfaces (if $z_{\rm e}<0$, then $\cW$ has a conical tip at the center), and $\cC$ lies on the past side of each of them. Consequently, a causal curve followed into the past from a point of $\cC$ remains in $\cC$ until it reaches $\Theta(\{0\}\times\{|\by|\le r_{3/4}\})$, and, except at its starting point, does not pass through any point of $\cW$ or $\cC_+$.
\item If $z_{\rm e}>0$, then $\cC_+$ is homeomorphic to a closed ball, and its edge $\pa\cC_+=\cW\cap\cC_+$ is a single sphere $\{t'=t'_*,\ R=R_{\mathrm e}(t'_*)\}$, $0<t'_*<T_+$. $\cC_+$ does not intersect the hypersurface $\Theta(\{0\}\times\bar B)$.
\item If $\delta'>0$ is taken small, depending on $\eta$, then (ii) holds for every metric whose difference from the metric of $\cU[z_{\rm e}]$, including derivatives of order at most one, is at most $\delta'$ in a neighborhood of $\cC$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The compactness and the smoothness on $\cC$ follow from Lemma~\ref{lem:region}(i) and Proposition~\ref{prop:family}. When $z_{\rm e}>0$, since $\cC_+$ is spacelike (proof of (ii) below), $\cU[z_{\rm e}]$ extends smoothly slightly to the future of $\cC_+$ as the local solution for the data on $\cC_+$. $\cC_+$ has a corner along the sphere $\{t'=0,\ R=R_{\mathrm e}(0)\}$, but the hypersurface $\{t'=0\}$ extended slightly outside $R=R_{\mathrm e}(0)$ is a smooth spacelike hypersurface in $\cC$, so that solving from the values on it also covers the future side near the corner.

(ii) $\cW$ is a hypersurface proceeding inward faster than light; hence it is spacelike, and its inner side is the past side. This holds also at the tip that $\cW$ has at the center when $z_{\rm e}<0$. Indeed, the distance $R$ of a causal curve from the center is a Lipschitz continuous function of $t'$, and toward the future it decreases at most at the speed of ingoing light, whereas the radius of $\cW$ decreases faster by $\beta_*$; hence a causal curve followed into the past from the tip is strictly inside $\cW$ immediately after its starting point. $\{t'=0\}$ is a spacelike hypersurface orthogonal to the fluid. By the second inequality of \eqref{eq:trapped}, $\{R=R_{\mathrm e}(t')\}$ is a hypersurface proceeding outward faster than light; hence it is spacelike, and its outer side is the past side. $\cC$ lies inside $\cW$, on the past side of $\{t'=0,\ R\le R_{\mathrm e}(0)\}$, and outside $\{R=R_{\mathrm e}(t')\}$. A causal curve followed into the past cannot pass through a spacelike hypersurface from its past side to its future side; hence the remaining statements follow.

(iii) Let $(t'_*,R_{\mathrm e}(t'_*))$ be the point where $\cW$ reaches $\{R=R_{\mathrm e}(t')\}$. Then $0<t'_*<T_+$ by Lemma~\ref{lem:region}(i). On $\cC_+$ we have $t'\ge0$. On the hypersurface $\Theta(\{0\}\times\bar B)$ we have $|\uz|\le C\eta<|z_\pm|$, that is, $t'<0$.

(iv) For the spacelike hypersurfaces used in (ii), the difference between their slopes and the slope of light is bounded below by a positive constant. This constant is determined by $\beta_*$ for $\cW$, and by Proposition~\ref{prop:family} for $\cC_+$. The comparison at the tip of $\cW$ also remains valid, since the speeds of causal curves change by at most a constant multiple of $\delta'$ (near the center we compare them in the Cartesian coordinates $x$ with $|x|=R$). Since $z_{\rm e}$ and $\Theta$ lie in a compact range determined by $\eta$ alone, $\delta'$ can be taken uniformly.
\end{proof}

\subsection{Stability under small perturbations}\label{subsec:stab}
\begin{lemma}\label{lem:stab}
Let $\delta'>0$. If $\eps_0$ is small, depending on $\eta$ and $\delta'$, then for every $\sd\in\cO(m,\eps_0)$ with $\cc(\sd)\ne0$ there exist a neighborhood $\cV$ of $\cC$ in $\cU[z_{\rm e}]$, a smooth solution $(g',\bw')$ of \eqref{eq:EE} on $\cV$, and a diffeomorphism $\iota:\cV\to M$ onto its image, such that the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item The difference between $(g',\bw')$ and $\cU[z_{\rm e}]$, including derivatives of order at most three, is at most $\delta'$.
\item $\iota^*g_M=e^{-4nS}g'$, $\iota^*\bw_M=e^{-nS}\bw'$, and $\iota\circ\Theta=J_n$ on $\{0\}\times\{|\by|\le r_{3/4}\}$.
\item $\iota(\cC)\subset D^+(\sfS_n)$. Every inextendible causal curve followed into the past in $M$ from a point of $\iota(\cC)$ is in $\iota(\cC)$ until it reaches $\sfS_n$. The set $\iota(\cC)\cap\sfS_n$ is equal to the image of $\{0\}\times\{|\by|\le r_{3/4}\}$ under $J_n$.
\end{enumerate}
\end{lemma}
\begin{proof}
We may assume that $\delta'$ is so small that Lemma~\ref{lem:Cset}(iv) can be used.

\emph{Step 1: initial values on the hypersurface.} By Proposition~\ref{prop:shadow}(iii), the $\bfH^{\jj-1}$ norm of the difference between $u_n$ and $\sfR^n\sfU(z_0)=\st(\Theta^*\cU[z_{\rm e}])$ can be made as small as we like by taking $\eps_0$ small. By $\Theta$ we transfer $(g_n,\bw_n)$ to a solution in $\cU[z_{\rm e}]$ near the hypersurface $\Theta(\{0\}\times\bar B)$. By Lemma~\ref{lem:slice}(i), the derivatives of $\Theta$ of order at most $\jj-3$ are uniformly bounded. Hence the difference between the transferred solution and $\cU[z_{\rm e}]$ on this hypersurface, including derivatives of order at most seven, can be made as small as we like by taking $\eps_0$ small.

\emph{Step 2: the solution near $\cC$.} As stated at the end of Section~\ref{subsec:state}, we form the reduced equations with $\cU[z_{\rm e}]$ as the reference, and their initial values on the hypersurface $\Theta(\{0\}\times\bar B)$ from the transferred solution. The difference between these initial values and those of the reference solution $\cU[z_{\rm e}]$ is small, including derivatives of order at most six. $\cC$, and a region slightly outside it, can be covered by a family of spacelike hypersurfaces starting from the hypersurface $\Theta(\{0\}\times\bar B)$, whose outer edges lie on the spacelike hypersurface obtained by shifting $\cW$ slightly outward. Away from the initial hypersurface we take those on which the time $\us$ or $t'$ is constant. If $z_{\rm e}<0$, we stop slightly after the time at which $\cW$ reaches the center, while the radius of the outer edge is still positive. If $z_{\rm e}>0$, then we take a small number $d>0$, use for $t'\ge d$ only the part $R\ge R_{\mathrm e}(t'-d)$ of these hypersurfaces (on which $\cU[z_{\rm e}]$ is defined by Lemma~\ref{lem:Cset}(i)), and stop slightly after the time at which $\cW$ reaches $\{R=R_{\mathrm e}(t')\}$. All characteristics leave this range at the outer edges and, by the second inequality of \eqref{eq:trapped} and continuity, also at the inner edges $R=R_{\mathrm e}(t'-d)$; hence, by the continuity with respect to the initial values of solutions of quasilinear symmetric hyperbolic systems \cite{Kato,Majda}, there is a solution $(g',\bw')$ smooth in a neighborhood of $\cC$, whose difference from $\cU[z_{\rm e}]$, including derivatives of order at most three, is at most $\delta'$. By Lemma~\ref{lem:gauge}, it is a solution of \eqref{eq:EE}. Since $z_{\rm e}$ lies in the compact range \eqref{II:eq:arange} and the derivatives of $\Theta$ are uniformly bounded, $\eps_0$ can be chosen depending on $\eta$ and $\delta'$ alone.

\emph{Step 3: the embedding into $M$.} We use Lemma~\ref{lem:glue} for the solution $(e^{-4nS}g',e^{-nS}\bw')$ with $A=\Theta(\{0\}\times\{|\by|\le r_{3/4}\})$ and $D_+=\cC$. Assumption (a) follows from Lemma~\ref{lem:Cset}(ii) and (iv) (we take $\cV$ so small that the hypersurface $\Theta(\{0\}\times\bar B)$ divides $\cV$ into a past side and a future side; after passing through $A$, the curve is on the past side of this hypersurface). We check (b). $(g',\bw')$ and the pair obtained by transferring $(g_n,\bw_n)$ by $\Theta$ agree near this hypersurface up to a change of coordinates $\chi$ that is equal to the identity map on the hypersurface, including first derivatives. Set $\iota_0:=J_n\circ\Theta^{-1}\circ\chi$. Then $\iota_0(A)\subset\sfS_n$, so this set is acausal by Lemma~\ref{lem:Jn}(ii). Hence Lemma~\ref{lem:glue} gives (ii) and the first two statements of (iii). By the same lemma, an inextendible causal curve followed into the past from a point of $\iota(\cC)\cap\sfS_n$ reaches a point of $\iota_0(A)\subset\sfS_n$. Since $\sfS_n$ is acausal, the starting point is equal to this point. This proves the last statement of (iii) as well.
\end{proof}

\subsection{The future domain of dependence of the central ball}\label{subsec:domdep}
We set
\[
B_{\rm e}:=J_n(\{0\}\times\{|\by|\le r_{1/2}\})\subset\sfS_n,\qquad B_+:=\iota(\cC_+)\quad(\text{when }\cc(\sd)>0).
\]
Since $J_n(0,0)\in B_{\rm e}$, Lemma~\ref{lem:infuture} also gives $J_n(\{S-\frac14\le s\le S+\frac14\}\times\bar B)\subset J^+(B_{\rm e})$.

\emph{The choice of $\eta$.} The conditions in Lemma~\ref{lem:Jn}, Lemma~\ref{lem:slice}, \eqref{II:eq:arange}, Lemma~\ref{lem:compareJ}, Lemma~\ref{lem:infuture} and Lemma~\ref{lem:region}, those on $r_{\mathsf b}$ in Section~\ref{subsec:compfuture}, and the one used in the proof of Lemma~\ref{lem:DC}(i) below, are all of the form that $\eta$ be smaller than a positive number determined by $\jj$, $S$, $\sfK$ and the self-similar solution alone. We fix $\eta$ so as to satisfy these too (item (4) of the list in Section~\ref{subsec:c}).

\begin{lemma}\label{lem:DC}
If $\delta'$ is small, depending on $\eta$, and $\eps_0$ is small, depending on $\eta$ and $\delta'$, then the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item $\iota(\cW)$ does not intersect $D^+(B_{\rm e})$.
\item If $\cc(\sd)<0$, then $D^+(B_{\rm e})\subset\iota(\cC)$, and if $\cc(\sd)>0$, then
\begin{equation}\label{eq:DC}
D^+(B_{\rm e})\subset\iota(\cC)\cup J^+(B_+).
\end{equation}
\item The image under $\iota$ of the part $\{t'=0,\ R\le0.1\}$ of $\cC$ is contained in $D^+(B_{\rm e})$.
\end{enumerate}
\end{lemma}
\begin{proof}
By the speed of a curve we mean its radial speed viewed in the coordinates $(\us,\uy)$, $(t',R)$.

(i) Let $p\in\cW$. We follow into the past from $p$, radially, a curve whose speed is that of ingoing light of $\cU[z_{\rm e}]$ plus $\frac12\beta_*$. By the choice of $\beta_*$, this speed lies, on $\cC$, between the speeds of ingoing and outgoing light. Hence this curve is timelike in $\cU[z_{\rm e}]$, and, if $\delta'$ is small, also timelike for $g'$. The curve $\ell^{3/4}_{-\beta_*}$ generating $\cW$ proceeds inward faster than ingoing light by $\beta_*$; hence, followed into the past, it moves away outward faster than our curve. Therefore our curve lies inside $\cW$, and by Lemma~\ref{lem:Cset}(ii) and (iv), it passes through $\cC$ and reaches the hypersurface $\Theta(\{0\}\times\{|\by|\le r_{3/4}\})$. This curve and $\ell^{1/2}_{\beta_*/2}$ proceed with the same speed, so they do not intersect. Let $\tau_*$ be the time at which $\ell^{1/2}_{\beta_*/2}$ reaches the center or $R=R_{\mathrm e}(t')$. If the time of $p$ is neither earlier than the start of $\ell^{1/2}_{\beta_*/2}$ nor later than $\tau_*$, then $p$ is outside $\ell^{1/2}_{\beta_*/2}$ by Lemma~\ref{lem:region}(ii). If the time of $p$ is later than $\tau_*$, then the curve followed from $p$ is, at the time $\tau_*$, neither at the center (near the center it moves outward toward the past) nor on $R=R_{\mathrm e}(t')$ (Lemma~\ref{lem:Cset}(ii)), so that it is again outside $\ell^{1/2}_{\beta_*/2}$. Hence, in either case, the point reached satisfies $|\by|>r_{1/2}$ (for two curves that start from this hypersurface and have the same speed, the order from inside to outside agrees with the order of the values of $|\by|$ at the starting points, for the same reason as in the proof of Lemma~\ref{lem:region}(ii)). If the time of $p$ is earlier than the start of $\ell^{1/2}_{\beta_*/2}$, then both the time that passes along $\cW$ up to $p$ and the time from $p$ back to the hypersurface are at most $C\eta(r_{3/4}-r_{1/2})$. For the same reason as in the proof of Lemma~\ref{lem:region}(ii), the distance moved during these times is smaller than the difference of the radii of the two initial spheres; hence the point reached satisfies $|\by|>r_{1/2}$ in this case as well. Its image under $\iota$ is a point of $\sfS_n\setminus B_{\rm e}$. Since $\sfS_n$ is acausal, even if the image of this curve is extended in $M$ until it is past-inextendible, it does not intersect $\sfS_n$ at any other point. Thus there is a past-inextendible causal curve through $\iota(p)$ that does not intersect $B_{\rm e}$, so that $\iota(p)\notin D^+(B_{\rm e})$.

(ii) Let $q\in D^+(B_{\rm e})$. If $q\in B_{\rm e}$, then $q\in\iota(\cC)$. Let $q\notin B_{\rm e}$, and take a future-directed causal curve $\varsigma:[0,1]\to M$ from a point of $B_{\rm e}$ to $q$. By Lemma~\ref{lem:dod}\ref{it:dod2}, all points of $\varsigma$ belong to $D^+(B_{\rm e})$. Let $\tau_1$ be the supremum of the $\tau$ with $\varsigma([0,\tau])\subset\iota(\cC)$. $B_{\rm e}$ is contained in the hypersurface $\iota(\Theta(\{0\}\times\{|\by|<r_{3/4}\}))$, and near this hypersurface $\cC$ contains the whole of its future side; hence $\tau_1>0$. Since $\sfS_n$ is acausal, $\varsigma(\tau)\notin\sfS_n$ for $0<\tau\le1$. Since $\iota(\cC)$ is compact, $\varsigma(\tau_1)\in\iota(\cC)$. If $\tau_1<1$, then $\varsigma(\tau_1)$ is on the boundary of $\iota(\cC)$, so by Lemma~\ref{lem:Cset}(ii) it belongs to $\iota(\cW)$ or $B_+$. By (i), it does not belong to $\iota(\cW)$. Hence $\cc(\sd)>0$, $\varsigma(\tau_1)\in B_+$ and $q\in J^+(B_+)$. If $\tau_1=1$, then $q\in\iota(\cC)$.

(iii) Let $p\in\cC$, $t'(p)=0$, $R(p)\le0.1$. By Lemma~\ref{lem:stab}(iii), an inextendible causal curve followed into the past from $\iota(p)$ is in $\iota(\cC)$ until it reaches $\sfS_n$. If $\delta'$ is small, the radial speed of a causal curve for $g'$ is larger than the speed of ingoing light of $\cU[z_{\rm e}]$ minus $\beta_*$. Since $\ell^{1/2}_{-\beta_*}$ proceeds with exactly this speed, a causal curve cannot pass toward the future from outside $\ell^{1/2}_{-\beta_*}$ to inside it. By Lemma~\ref{lem:region}(i), $\ell^{1/2}_{-\beta_*}$ is at $R\ge0.17$ when $t'=0$, and $p$ is inside it; hence the curve followed into the past also remains inside, and reaches $\sfS_n$ at a point with $|\by|\le r_{1/2}$. Therefore $\iota(p)\in D^+(B_{\rm e})$.
\end{proof}

\begin{theorem}\label{thm:exit}
We fix $\eta$ as above. If $\eps_0$ is small, then the following hold for every $\sd\in\cO(m,\eps_0)$ with $\cc(\sd)\ne0$ and every $M$ as in Section~\ref{subsec:M}. Here $C$ is a constant not depending on $\sd$ or $M$.
\begin{enumerate}[label=(\roman*),nosep]
\item $B_{\rm e}$ is the image of a closed ball of $\R^3$ under a smooth embedding, is spacelike and acausal, and $B_{\rm e}\subset D^+(B_*)$. The set $J^+(B_*)\cap J^-(B_{\rm e})$ is compact, and the density there is at most $C|\cc(\sd)|^{-4/\lambda_1}$. The square root of the area of the sphere $\pa B_{\rm e}$ lies between $C^{-1}|\cc(\sd)|^{2/\lambda_1}$ and $C|\cc(\sd)|^{2/\lambda_1}$.
\item Let $\cc(\sd)<0$. The closure of $D^+(B_{\rm e})$ in $M$ is compact. Consequently, no causal curve that is future-inextendible in $M$ remains in $D^+(B_{\rm e})$. The maximum of the density on $D^+(B_{\rm e})$ lies between $C^{-1}|\cc(\sd)|^{-4/\lambda_1}$ and $C|\cc(\sd)|^{-4/\lambda_1}$. $D^+(B_{\rm e})$ is divided into two parts by a certain spacelike ball, and $\dv\mathsf u>0$ in the part on the future side. That is, the fluid turns around to expansion, and the density decreases along every fluid particle.
\item Let $\cc(\sd)>0$. $B_+$ is a compact acausal set homeomorphic to a closed ball, and is a piecewise smooth spacelike hypersurface. Its edge $\pa B_+$ is a smooth closed trapped surface, and the square root of its area lies between $C^{-1}\cc(\sd)^{2/\lambda_1}$ and $C\cc(\sd)^{2/\lambda_1}$. The closure in $M$ of $D^+(B_{\rm e})\setminus J^+(B_+)$ is compact, and the maximum of the density on this closure lies between $C^{-1}\cc(\sd)^{-4/\lambda_1}$ and $C\cc(\sd)^{-4/\lambda_1}$. Consequently, if a causal curve that is future-inextendible in $M$ remains in $D^+(B_{\rm e})$, then from some point on it is contained in $J^+(B_+)$. Moreover, there is a closed trapped surface inside $D^+(B_{\rm e})$ as well.
\item $B_{\rm e}$ is at the center of the collapse in the following sense. On the region of Lemma~\ref{lem:early}, the difference between the development of $\sd$ and the self-similar solution, including derivatives of order at most five, is at most $C'\eps_0$. For $0\le i\le n$, the maps $J_i$ of Lemma~\ref{lem:Jn} satisfy $J_i^*g_M=e^{-4iS}g_i$, and the difference between $(g_i,\bw_i)$ and the self-similar solution $(\hg,\hw)$ on $[0,S+1]\times\bar B$, including derivatives of order at most five, is at most $C'\eta$. $B_{\rm e}$ is the image of $\{s=0,\ |\by|\le r_{1/2}\}$ under $J_n$, and $|r_{1/2}-\Yc|\le C'\eta$. The set $J^+(B_*)\cap J^-(B_{\rm e})$ is contained in the union of the image of the region of Lemma~\ref{lem:early} and the images $J_i([0,S+1]\times\bar B)$ of the maps $J_i$ ($i<n$). Here $C'$ does not depend on $\eta$ either.
\end{enumerate}
\end{theorem}
Statement (iv) expresses the following: if, each time the time $s$ of the coordinates whose unit is the shrinking length advances by $S$, we magnify lengths by the factor $e^{2S}$, choose the coordinates anew and look at the solution, then, from $B_*$ to $B_{\rm e}$, the solution remains close to the self-similar solution, with an error of the order of the number $\eta$ that was chosen small in advance. Viewed in this way, $B_{\rm e}$ is equal, up to an error of the order of $\eta$, to the ball $\{|\by|\le\Yc\}$, which lies in the hypersurface $\{s=0\}$ inside the past light cone of the point of infinite density of the self-similar solution.
\begin{proof}
We take $\delta'$, depending on $\eta$ alone, as small as required by Lemma~\ref{lem:Cset}(iv), Lemma~\ref{lem:DC} and the argument below, and take $\eps_0$ small, depending on $\eta$ and $\delta'$. When $g'$ is used instead of $g_M$, lengths are multiplied by $e^{2nS}$ and the density is multiplied by $e^{-4nS}$. Since $\eta$ is fixed, \eqref{eq:csize} gives
\begin{equation}\label{eq:scale}
C^{-1}|\cc(\sd)|^{2/\lambda_1}\le e^{-2nS}\le C|\cc(\sd)|^{2/\lambda_1}.
\end{equation}

(i) Since $B_{\rm e}\subset\sfS_n$, the acausality and $B_{\rm e}\subset D^+(B_*)$ follow from Lemma~\ref{lem:Jn}(ii). Since $M$ is globally hyperbolic, $J^+(B_*)\cap J^-(B_{\rm e})$ is compact. By Lemma~\ref{lem:Jn}(iv), it is contained in the union of the image of the region of Lemma~\ref{lem:early} and the sets $J_i([0,S+1]\times\bar B)$ ($i<n$) (by \eqref{eq:csize}, $n\ge1$ if $\eps_0$ is small, and $\sfS_n$ is contained in the image of $J_{n-1}$). The density on the image of $J_i$ is at most $Ce^{4iS}$; hence the estimate of the density follows from \eqref{eq:scale}. The area of $\pa B_{\rm e}$, measured by $g'$, is bounded above and below by positive constants.

(ii) \emph{Inextendible curves.} Since $M$ is globally hyperbolic, a future-inextendible causal curve leaves any compact set completely from some point on \cite[Section~6.4]{HawkingEllis}. By Lemma~\ref{lem:DC}(ii), $D^+(B_{\rm e})$ is contained in the compact set $\iota(\cC)$; hence the first two statements follow.

\emph{Density.} On $\cC$, the density with respect to $g'$ is at most a constant depending on $\eta$ alone, and at the center of $B_{\rm e}$ it is at least a positive constant. The estimate of the density follows from \eqref{eq:scale}.

\emph{Expansion.} $\cC\cap\{t'=0\}$ is a spacelike ball and divides $\cC$ into two parts. By Proposition~\ref{prop:family}(iii), in $\cU[z_{\rm e}]$, $\dv\mathsf u$ is at least a positive constant on $\cC\cap\{t'\ge0\}$; hence, if $\delta'$ is small, $\dv\mathsf u>0$ for $(g',\bw')$ as well. Along the fluid particle world lines, the sign of the rate of change of the density is the same as that of $-\dv\mathsf u$; hence the density decreases. The proof of Lemma~\ref{lem:DC}(iii) also applies to the points of $\cC$ with $R\le0.1$ and small $t'>0$, because $\ell^{1/2}_{-\beta_*}$ is still at $R>0.1$ there. Hence the part on the future side is not empty.

(iii) \emph{That $\pa B_+$ is a closed trapped surface.} If $\delta'$ is small, then $\cC_+$ is spacelike also with respect to $g'$, and the expansions of $\pa\cC_+$ in the two future-directed null directions are both at most a negative constant, by the first inequality of \eqref{eq:trapped} and $V-\Gamma<0$. Its area, measured by $g'$, is bounded above and below by positive constants.

\emph{That $B_+$ is acausal.} Suppose that $p,q\in B_+$, $p\ne q$, are joined by a future-directed causal curve from $p$ to $q$. When this curve is followed into the past from $q$, then by Lemma~\ref{lem:Cset}(ii) and (iv) and Lemma~\ref{lem:stab}(iii), until it reaches $\sfS_n$ it passes through points of $\iota(\cC)$ not belonging to $B_+$. Hence it passes through a point of $\sfS_n$ before reaching $p$, so that $p\in J^-(\sfS_n)$. On the other hand, $p\in\iota(\cC)\subset D^+(\sfS_n)$, so that $p\in J^+(\sfS_n)$. Since $\sfS_n$ is acausal, $p\in\sfS_n$. However, by Lemma~\ref{lem:stab}(iii) and Lemma~\ref{lem:Cset}(iii), $B_+$ does not intersect $\iota(\cC)\cap\sfS_n$. This is a contradiction.

\emph{Inextendible curves and the density.} By \eqref{eq:DC}, $D^+(B_{\rm e})\setminus J^+(B_+)\subset\iota(\cC)$; hence its closure is compact. A future-inextendible causal curve that remains in $D^+(B_{\rm e})$ leaves $\iota(\cC)$ from some point on, for the same reason as in (ii); hence it enters $J^+(B_+)$ and is contained in $J^+(B_+)$ thereafter. The estimate of the density is the same as in (ii) (the center of $B_{\rm e}$ does not belong to $J^+(B_+)$; if it did, a point of $B_+$ would belong to $J^-(\sfS_n)$, which leads to the same contradiction as above).

\emph{A closed trapped surface inside $D^+(B_{\rm e})$.} The sphere $\{t'=0,\ R=R_{\mathrm e}(0)\}$ is a closed trapped surface of $\cU[z_{\rm e}]$ by \eqref{eq:trapped} ($t'=0$), and, if $\delta'$ is small, its image under $\iota$ is a closed trapped surface of $M$. Since $R_{\mathrm e}(0)<0.1$, it is contained in $D^+(B_{\rm e})$ by Lemma~\ref{lem:DC}(iii).

(iv) The estimate on the region of Lemma~\ref{lem:early} is contained in Lemma~\ref{lem:early}. The properties of $J_i$ are given by Lemma~\ref{lem:Jn}, and the statement on $J^+(B_*)\cap J^-(B_{\rm e})$ was shown in (i). Since $\norm{u_i}_{\jj}\le C'\eta$ by Proposition~\ref{prop:c}(iv), the estimate of the difference between $(g_i,\bw_i)$ and $(\hg,\hw)$ follows from \eqref{eq:stepbd}. The statement on $r_{1/2}$ was made before Lemma~\ref{lem:region}.
\end{proof}

\begin{remark}\label{rem:outer}
The part of $D^+(B_*)$ that is not contained in the central region $(J^+(B_*)\cap J^-(B_{\rm e}))\cup D^+(B_{\rm e})$ of the collapse does not shrink even as $\cc(\sd)\to0$. For example, the part $J_0(\{0\}\times\{0.21\le|\by|\le Y\})$ of $\sfS_0$ along its edge is contained in $D^+(B_*)$, and its size is at least a fixed amount independently of $\cc(\sd)$, but it does not intersect the central region.

This can be seen as follows. Since $r_{1/2}<0.21$, by Lemma~\ref{lem:Jn}(iv) (with $y_1=0.21$), an inextendible causal curve followed into the past from a point of $B_{\rm e}$ intersects $\sfS_0$ at a point with $|\by|<0.21$. Since $\sfS_0$ is acausal, this curve does not pass through any point of the part of $\sfS_0$ along its edge. Hence the part along the edge does not intersect $J^-(B_{\rm e})$. Moreover, if a point of the part along the edge belonged to $J^+(B_{\rm e})$, there would be a causal curve from a point of $\sfS_0$ with $|\by|<0.21$ reaching that point through a point of $B_{\rm e}$, which again contradicts the acausality of $\sfS_0$. Since $D^+(B_{\rm e})\subset J^+(B_{\rm e})$, the part along the edge does not intersect $D^+(B_{\rm e})$ either. The exterior of the central region is studied in Part III.
\end{remark}

\subsection{The case $\cc(\sd)=0$}\label{subsec:critical}
\begin{proposition}\label{prop:critical}
Let $\eps_0$ be small and $\cc(\sd)=0$. There is a fluid particle world line, emanating from a point of $B_*$, that satisfies the following.
\begin{enumerate}[label=(\roman*),nosep]
\item The world line is contained in $D^+(B_*)$, and within a finite proper time it reaches an end beyond which it cannot be extended to the future in $M$. As this end is approached, the density and the magnitude $\Ric_{\mu\nu}\Ric^{\mu\nu}=\frac{256}3\pi^2\rho^2$ of the curvature become infinite.
\item For every $i\ge0$, the world line passes through the part $0\le s\le S$ of the image of $J_i$ at points with $|\by|\le C(\frac34)^i\eps_0$.
\end{enumerate}
The solution around this particle approaches the self-similar solution, through the maps $J_i$ of Lemma~\ref{lem:Jn}, as $i\to\infty$. That is, $\norm{u_i}_{\jj}\le C(\frac34)^i\eps_0$.
\end{proposition}
\begin{proof}
The last estimate is Proposition~\ref{prop:c}(iii). Hence, by \eqref{eq:stepbd}, the difference between $(g_i,\bw_i)$ and $(\hg,\hw)$ on $[0,S+1]\times\bar B$, and $|\alpha_i|$, are at most $C(\frac34)^i\eps_0$. We measure the separation of a point $\by$ from the center by $x(|\by|)$, using $x$ of \eqref{eq:pfun}.

\emph{Step 1: existence of the world line.} In $\hg$, the four-velocity of the fluid is proportional to $\pa_s+\bfa^k\pa_{y^k}$; hence $dx/ds=a$ on a fluid particle world line. By \eqref{eq:pfun} and Proposition~\ref{prop:profile}(ii), $da/dx=a_x\ge\mu_0$, so that $a\ge\mu_0x$, and when a world line is followed into the past until $s$ has decreased by at least $\frac12$, $x$ is multiplied by at most the factor $\kappa_1:=e^{-\mu_0/2}<1$. The difference between $(g_i,\bw_i)$ and $(\hg,\hw)$ is at most $C(\frac34)^i\eps_0$, and the difference between $\Psi_{\alpha_i}$ and the identity map is of the same size; hence the following holds. When the fluid particle world line through a point $J_{i+1}(0,\by_{i+1})$ of $\sfS_{i+1}$ is followed into the past, it reaches a point $J_i(0,\by_i)$ of $\sfS_i$, and
\begin{equation}\label{eq:pathcontract}
x(|\by_i|)\le\kappa_1\,x(|\by_{i+1}|)+C(\tfrac34)^i\eps_0.
\end{equation}
We fix $\delta\in(0,x(Y))$ and set $K_i:=J_i(\{0\}\times\{x(|\by|)\le\delta\})$. If $\eps_0$ is small, then by \eqref{eq:pathcontract}, the fluid particle world line through a point of $K_{i+1}$, followed into the past, reaches a point of $K_i$. Let $K_i'$ be the set of all points of $K_0$ whose fluid particle world line intersects $K_i$. Then $K_0\supset K_1'\supset K_2'\supset\cdots$ is a decreasing sequence of nonempty compact sets, so there is a point in their intersection. The fluid particle world line through that point passes through all the $K_i$. Since $K_0\subset D^+(B_*)$, it reaches $B_*$ when followed into the past. Since $K_i\subset D^+(B_*)$, by Lemma~\ref{lem:dod}\ref{it:dod2} the world line is contained in $D^+(B_*)$ up to each of the $K_i$.

\emph{Step 2: (i).} In the image of $J_i$, the density with respect to $g_M$ is $e^{4iS}$ times the density with respect to $g_i$, and the latter is bounded above and below by positive constants. Hence the density becomes infinite, and this world line cannot be extended beyond the place where it has passed through all the $K_i$. The proper time from $K_i$ to $K_{i+1}$ is at most $Ce^{-2iS}$; hence the total proper time is finite. The value of $\Ric_{\mu\nu}\Ric^{\mu\nu}$ is given by \eqref{eq:ricsq}.

\emph{Step 3: (ii).} Let $J_i(0,\by_i)$ be the point at which the world line passes through $\sfS_i$. Since $x(|\by_i|)\le\delta$, using \eqref{eq:pathcontract} repeatedly, we obtain for all $k\ge1$
\[
x(|\by_i|)\le\kappa_1^k\delta+C\sum_{l<k}\kappa_1^l(\tfrac34)^{i+l}\eps_0.
\]
Letting $k\to\infty$, we obtain $|\by_i|\le C(\frac34)^i\eps_0$. The value of $|\by|$ at a point where the world line passes through the part $0\le s\le S$ of the image of $J_i$ is a value on the way when it is followed into the past from the point where it passes through $\sfS_{i+1}$; hence it is also at most $C(\frac34)^i\eps_0$. In the coordinates of $J_i$, the distance of $\sfS_{i+1}$ from $s=S$ is at most $C(\frac34)^i\eps_0$; hence, even if a piece of this part remains to the future of $\sfS_{i+1}$, the change of $|\by|$ on it is at most $C(\frac34)^i\eps_0$.
\end{proof}

\section{Measure zero}\label{sec:measure}

In this section we show that the set of all initial data with $\cc=0$ has measure zero, and we assemble the proof of Theorem~\ref{II:thm:main}. On an infinite-dimensional space there is no translation-invariant measure corresponding to Lebesgue measure. We therefore use the following standard definition of a set of measure zero \cite{Christensen,HSY}.

\begin{definition}\label{def:null}
Let $X$ be a separable Fréchet space. A Borel set $A$ of $X$ is said to have \emph{measure zero} (to be a Haar null set) if there is a Borel probability measure $\mu$ on $X$ with compact support such that $\mu(A+x)=0$ for all $x\in X$. For a Borel set $A$ of the space $x_1+X$, obtained by translating $X$ by an element $x_1$ of a vector space containing $X$, this means that $A-x_1$ has measure zero in $X$.
\end{definition}
In a finite-dimensional space this is equivalent to having Lebesgue measure zero. Translates, Borel subsets and countable unions of sets of measure zero have measure zero, and a set of measure zero has no interior points \cite{Christensen,HSY}. Since the notion is invariant under translations, having measure zero in $x_1+X$ does not depend on the choice of $x_1$.

\begin{lemma}\label{lem:line}
Let $X$ and $x_1+X$ be as in Definition~\ref{def:null}, and let $v\in X$, $v\ne0$. If a Borel set $A$ of $x_1+X$ meets every line in the direction of $v$ in at most one point, then $A$ has no interior points and has measure zero.
\end{lemma}
\begin{proof}
If $A$ had an interior point $x$, then $x+rv\in A$ for all $r\in\R$ close to 0, contrary to the assumption. Let $\mu$ be the distribution of $rv$ when $r$ is uniformly distributed on $[0,1]$. This is a Borel probability measure on $X$ supported on the compact set $\{rv:0\le r\le1\}$. For $x\in X$, $\mu(A-x_1+x)$ is the length of the set of all $r\in[0,1]$ with $(x_1-x)+rv\in A$. By the assumption there is at most one such $r$; hence this value is 0.
\end{proof}

\begin{proposition}\label{prop:measure}
Let $X$ be the separable Fréchet space consisting of all pairs $(b,k)$ of smooth symmetric tensors on $B_*$, with the topology given by the maxima of the derivatives of all orders. Then $\cO=\cO(m,\eps_0)$ is an open subset of $X$. For $\cZ=\{\sd\in\cO:\cc(\sd)=0\}$, the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item $\cZ$ has no interior points and has measure zero in $X$.
\item Let $\sd_0,\sd_1,\dots,\sd_N\in X$ with $\sd_1=\se$. The set of all $\zeta\in\R^N$ with $\sd_0+\sum_{i=1}^N\zeta_i\sd_i\in\cZ$ has Lebesgue measure zero in $\R^N$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Corollary~\ref{cor:Z}, $\cZ$ is closed in the open set $\cO$, hence is a Borel set of $X$, and it meets every line in the direction of $\se$ in at most one point. Hence (i) follows from Lemma~\ref{lem:line}. The set in (ii) is a Borel set of $\R^N$, and, when $\zeta_2,\dots,\zeta_N$ are fixed, there is at most one $\zeta_1$ in it. Hence (ii) follows from Fubini's theorem.
\end{proof}
Statement (ii) expresses that, when the initial data are varied in finitely many directions among which the direction of $\se$ is included, $\cc=0$ holds only for a set of measure zero of the tuples of sizes of the variations.

\subsection*{Proof of Theorem~\ref{II:thm:main}}
Part (1) follows from Proposition~\ref{prop:c}(i) and (ii), Corollary~\ref{cor:Z} and Proposition~\ref{prop:measure}(i). Part (2) follows from Theorem~\ref{thm:exit}(i) and (ii). Part (3) follows from (i) and (iii) of the same theorem. Part (4) is Proposition~\ref{prop:critical}. As for the paragraph after the items, the statement on the position of $B_{\rm e}$ follows from Theorem~\ref{thm:exit}(iv). The compactness of $J^+(B_*)\cap J^-(B_{\rm e})$ and the statements on sizes and densities follow from (i) to (iii) of the same theorem. \qed

\part*{Part III. Out to infinity and to the far future}
\addcontentsline{toc}{part}{Part III. Out to infinity and to the far future}
\section{Initial data on the whole space, and the results of this part}\label{sec:data3}

In Part II we studied the central region of the collapse, which is determined solely by the data on the ball $B_*$. In this part we study the development of asymptotically flat initial data given on the whole of $\R^3$, from the outside of the central region out to future null infinity and to the far future. In this section we define the set of initial data, state the two theorems of this part, and summarize the units of length, the order in which the constants are chosen, and the order of the argument.

\subsection{The reference initial data and the set $\hat\cO$ of initial data}\label{subsec:fardata}
\emph{The reference initial data.} The data $\sd_{\rm r}$ are the initial data of Theorem~\ref{thm:reference} (Section~\ref{subsec:refdata}). Among the facts about $\sd_{\rm r}$ shown in Part I, we use the following three repeatedly.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{it:refa} The data $\sd_{\rm r}$ are smooth, spherically symmetric, and asymptotically flat on $\Sigma=\R^3$, and the density is positive everywhere. For $|x|\le R_\sharp$ they are equal to the data that the self-similar solution induces on $\Sigma$. The number $R_\sharp$ can be taken arbitrarily large.
\item\label{it:refb} The set $J^+(\Sigma)$ in the maximal development of $\sd_{\rm r}$ can be identified with the range $\{R\ge0,\ \tS(R)\le t<0\}$ of the coordinates $(t,R)$, and the solution on it is smooth (Proposition~\ref{prop:outer}, Proposition~\ref{prop:mghd}). Here $t=\tS(R)$ represents $\Sigma$. The metric of this solution multiplied by $f^2$ extends across $R=\infty$ to a smooth Lorentzian metric (Proposition~\ref{prop:outer}(iv)).
\item\label{it:refc} There is a number $c_\sharp>0$, independent of $R_\sharp$, such that for $-c_\sharp R_\sharp^{1/2}\le t<0$ this solution is equal to the self-similar solution at every point of the range in \ref{it:refb} (\eqref{eq:tsharp}, Proposition~\ref{prop:outer}(i)).
\end{enumerate}

\emph{The set $\hat\cO$ of initial data.} Fix a number $R_3>R_2$. Let $\hat{\mathfrak X}$ be the set of all pairs $\sd'=(\gd,K)$ of smooth symmetric tensors on $\R^3$ that are equal to $\sd_{\rm r}$ for $|x|\ge R_3$. It is the separable Fr\'echet space of all smooth pairs that vanish for $|x|\ge R_3$, translated by $\sd_{\rm r}$. Let $\hat\cO$ be the set of all elements of $\hat{\mathfrak X}$ whose difference from $\sd_{\rm r}$ is smaller than $\eps_0$. Here the difference is measured by \eqref{eq:Cm} with the supremum taken over $\{|x|\le R_3\}$ (so the derivatives of $\gd$ of order at most $m$ and those of $K$ of order at most $m-1$ are included). \emph{No symmetry is assumed.} The energy density $E$ and the momentum density $\bj$ are determined by the derivatives of $\gd$ of order at most 2 and the derivatives of $K$ of order at most 1. For $\sd_{\rm r}$, the quantity $E-|\bj|$ is bounded below by a positive constant on $|x|\le R_3$, and $m\ge2$. Hence, if $\eps_0$ is small, then for every element of $\hat\cO$ the tensor $\gd$ is positive definite and $E>|\bj|$ everywhere. The elements of $\hat\cO$ are therefore initial data, and their density is positive everywhere (Section~\ref{subsec:data}).

Since $\sd_{\rm r}$ is equal to $\sd_*$ on $B_*$, the restriction of $\sd'\in\hat\cO$ to $B_*$ belongs to $\cO$. We therefore set $\hat\cc(\sd'):=\cc(\sd'|_{B_*})$. The pair $\se$ chosen in Section~\ref{sec:renorm} is a smooth, spherically symmetric pair on $B_*$. We denote by $\hat\se$ an extension of it to a smooth, spherically symmetric pair on $\R^3$ supported in $\{|x|<R_3\}$. We fix once and for all a way of extending it that depends only on the self-similar solution and $R_3$.

\begin{lemma}\label{lem:extend}
\begin{enumerate}[label=(\roman*),nosep]
\item The set $\hat\cO$ is a nonempty open subset of $\hat{\mathfrak X}$. There is a constant $C_E\ge1$ such that every element of $\cO(m,\eps_0/C_E)$ is the restriction to $B_*$ of an element of $\hat\cO$.
\item The function $\hat\cc$ is Lipschitz continuous on $\hat\cO$ with respect to the difference measured by the maximum of the derivatives of order at most $m$. If $\sd'$ and $\sd'+r\hat\se$ both belong to $\hat\cO$, then $\hat\cc(\sd'+r\hat\se)=\hat\cc(\sd')+r$.
\item The set $\{\sd'\in\hat\cO:\hat\cc(\sd')=0\}$ is a closed subset of $\hat\cO$ with empty interior, and it meets every line in the direction of $\hat\se$ in at most one point. It has measure zero in $\hat{\mathfrak X}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The first statement follows from the definition and the fact that $\sd_{\rm r}\in\hat\cO$. Take a linear operator $\mathsf E$ that extends smooth pairs on $B_*$ to smooth pairs on $\R^3$, is bounded with respect to the maximum of the derivatives of every order, and has its image supported in $\{|x|<R_3\}$. Such an operator is obtained by multiplying a standard operator that extends smooth functions across the boundary of a ball by a cutoff function. Let $C_E$ be the larger of 1 and the operator norm of $\mathsf E$, where pairs on $B_*$ are measured by \eqref{eq:Cm} and the extended pairs by the same expression with the supremum taken over $\{|x|\le R_3\}$. If $\sd\in\cO(m,\eps_0/C_E)$, then $\sd_{\rm r}+\mathsf E(\sd-\sd_*)$ belongs to $\hat\cO$, and, since $\sd_{\rm r}|_{B_*}=\sd_*$, its restriction to $B_*$ is $\sd$. Statement (ii) follows from $\hat\se|_{B_*}=\se|_{B_*}$ and Proposition~\ref{prop:c}(i), (ii). Statement (iii) follows from (ii) and Lemma~\ref{lem:line}.
\end{proof}

For $\sd'\in\hat\cO$, let $M$ be the maximal development of $\sd'$. Then $\Sigma=\R^3$ is a Cauchy hypersurface of $M$. When $\hat\cc(\sd')\ne0$, let $B_{\rm e}\subset D^+(B_*)$ be the ball of Theorem~\ref{thm:exit}. The square root of the area of its boundary is bounded above and below by constant multiples of $|\hat\cc(\sd')|^{2/\lambda_1}$.

\subsection{Results}\label{subsec:farresult}
We say that a causal curve in $M$ \emph{reaches future null infinity} if, from some point on, it is contained in the range where the coordinates $(u,r,\omega)$ along the outgoing null geodesics are defined, and along it the label $u$ of the ray approaches a finite value while the parameter $r$ along the ray tends to infinity. The range where these coordinates are defined is the union of $\iota(\cR_\sharp)$, constructed in Section~\ref{subsec:farsol}, and the set $\cE$ of Section~\ref{subsec:farconst}. When $\hat\cc(\sd')=0$, the set $\cR_\sharp$ and the map $\iota$ depend on a number $u_\sharp<0$, which can be taken arbitrarily close to 0. The maps $\iota$ for different $u_\sharp$ agree on the common range (Proposition~\ref{prop:rect}(iv)), and in this case we take the union over all $u_\sharp$.

\begin{theorem}\label{thm:far}
Take $m$ and $R_\sharp$ large and $\eps_0$ small. Let $\sd'\in\hat\cO$, and let $M$ be its maximal development.
\begin{enumerate}[label=(\roman*),nosep]
\item Suppose that $\hat\cc(\sd')>0$. On $J^+(\Sigma)\setminus J^+(B_{\rm e})$, the density of the fluid and all the scalar quantities formed from the curvature tensor by products and contractions (without differentiating it) are bounded. A future-inextendible causal geodesic in $J^+(\Sigma)$ is future complete if it does not enter $J^+(B_{\rm e})$.
\item Suppose that $\hat\cc(\sd')=0$. The density becomes infinite along the world line of the fluid particle of Proposition~\ref{prop:critical}. From every point of this world line there emanates a future complete null geodesic (light ray) that reaches future null infinity.
\end{enumerate}
\end{theorem}
Statement (i) means that, also in the range out to future null infinity, all singularities lie in the future of $B_{\rm e}$. Statement (ii) means that, for initial data with $\hat\cc=0$, places of arbitrarily large density are visible from infinity even in the absence of symmetry. In the case $\hat\cc(\sd')<0$ the following stronger statement holds.

\begin{theorem}\label{thm:global}
Take $m$ and $R_\sharp$ large and $\eps_0$ small. Suppose that $\sd'\in\hat\cO$ satisfies $\hat\cc(\sd')<0$, and let $M$ be the maximal development of $\sd'$. Then the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item On $J^+(\Sigma)$, the density of the fluid and all the scalar quantities formed from the curvature tensor by products and contractions (without differentiating it) are bounded.
\item Every future-inextendible causal geodesic in $J^+(\Sigma)$ is future complete.
\item The future null infinity of $M$ is complete in the sense of Definition~\ref{I:def:scri}.
\end{enumerate}
\end{theorem}
Theorem~\ref{thm:far} is proved in Section~\ref{sec:far}, and Theorem~\ref{thm:global} in Section~\ref{sec:global}.

\subsection{Units of length}\label{subsec:units}
If a gravity--fluid pair $(g,\bw)$ satisfies \eqref{II:eq:ricw}, then so does $(c^2g,c^{1/2}\bw)$ for every constant $c>0$. Under this change, $f$ is multiplied by $c^{-1/2}$, and the one-form $q$ defined in \eqref{eq:qdef} below does not change. We call this a change of the unit of length. When $\hat\cc(\sd')<0$, we set $\ell:=(|z_0|/3)^{2/\lambda_1}$, where $z_0<0$ is the number of Proposition~\ref{prop:shadow}. The solution $\cU[z_0]$ is equal to the spherically symmetric solution $\cU_-:=\cU[-3]$, which turns around to expansion, with its lengths multiplied by $\ell$ (\eqref{II:eq:Ushift}). The number $\ell$ represents the size of the central region that turns around to expansion. By \eqref{eq:csize} and \eqref{II:eq:arange}, $|z_0|$ is bounded above and below by constant multiples of $|\hat\cc(\sd')|$, and hence $\ell$ is bounded above and below by constant multiples of $|\hat\cc(\sd')|^{2/\lambda_1}$. Since $\ell$ becomes arbitrarily small, we change the unit of length as follows, according to the range under study. Here $K_1$ is a large constant chosen in the next subsection.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{110mm}>{\raggedright\arraybackslash}p{46mm}@{}}\toprule
Sections & Length taken as 1\\\midrule
Section~\ref{sec:ray} (equations and estimates in coordinates along the null geodesics) & independent of the unit\\\addlinespace
Section~\ref{sec:bg} (the spherically symmetric comparison solutions), except Section~\ref{subsec:bgflat} & for lengths in $\cU_-$, the unit of length of $\cU_-$, that is, $\ell$\\\addlinespace
Section~\ref{sec:near} (except Section~\ref{subsec:nearsum}), Section~\ref{sec:far}, Section~\ref{subsec:innerball} (with the exception stated there), Part IV & the unit of length of $M$, unchanged\\\addlinespace
Section~\ref{sec:metric}, Section~\ref{sec:fluid} (estimates in the nearly flat range) & independent of the unit; the light cone under consideration is taken to be $\{u=1\}$\\\addlinespace
Section~\ref{subsec:bgflat}, Section~\ref{subsec:nearsum}, and Section~\ref{sec:start} to Section~\ref{sec:global} except Section~\ref{subsec:innerball} (the case $\hat\cc(\sd')<0$) & $K_1\ell$\\\bottomrule
\end{tabular}
\end{center}

\subsection{The order in which the constants are chosen}\label{subsec:constorder}
The constants used in this part and in Part IV are chosen in the following order. Each number is chosen depending only on the numbers chosen before it. The number $R_3$ of Section~\ref{subsec:fardata} is fixed before all of them. None of the numbers up to and including $\eps_0$ depends on $\sd'$.
\begin{enumerate}[label=(\arabic*),nosep]
\item\label{it:const1} \emph{The number of derivatives and the exponents of the weights.} The number of derivatives $\jj\ge700$, and $S$, $\eta$, $m$, were fixed in Part II (Section~\ref{sec:renorm}). However, we take $\eta$ so small that it also satisfies the conditions stated in Section~\ref{sec:near}, Section~\ref{sec:far}, and Section~\ref{sec:corr} at the places where they are used. None of these conditions depends on the numbers chosen below (in Theorem~\ref{thm:particle}, $\eta$ is taken small depending also on the number $Q$ of that theorem). We set
\[
N:=24,\qquad N_+:=3N=72,\qquad N_1:=\jj-20.
\]
Then $N_1\ge8N_++100$. The numbers $N$ and $N_+$ are the numbers of derivatives used in the estimates inside the light cone, and $N_1$ is the one used in the estimates in coordinates along the outgoing null geodesics. We also set
\[
\varkappa:=\min\Bigl\{\frac18,\ \frac{\log(4/3)}{8S}\Bigr\},\qquad\alpha:=\tfrac12\varkappa,\qquad\mathsf a:=\min\Bigl\{\frac1{16},\varkappa\Bigr\},\qquad\mathsf a':=\tfrac18\alpha=\tfrac1{16}\varkappa.
\]
Here $\varkappa$ and $\alpha$ are the exponents of the weights in the estimates in coordinates along the outgoing null geodesics, and $\mathsf a$ and $\mathsf a'$ are those in the estimates inside the light cone. We have $\mathsf a'\le\frac1{128}$ and $\mathsf a'\le\mathsf a$.
\item\label{it:const2} \emph{The constants in the estimates in the nearly flat range.} These are the constants that appear in the estimates of Section~\ref{sec:metric}, of Section~\ref{sec:fluid}, and of Section~\ref{sec:global} up to and including Section~\ref{subsec:globgeo}. The angle $\theta_{\rm f}$ that divides the range into two in Section~\ref{sec:fluid} is also included among them. The constants of Section~\ref{sec:metric} and Section~\ref{sec:fluid} are taken so that they can be used when the number of derivatives is either $N$ or $N_+$, when the exponent is either $\mathsf a$ or $\mathsf a'$, and when the angle is either $\theta_{\rm f}$ or $\frac12\theta_{\rm f}$. None of them depends on the number $K_1$ below.
\item\label{it:const3} \emph{The number $K_1$.} This number determines which light cones we consider around the central region that has turned around to expansion, namely the times of the points from which they emanate. It is taken sufficiently large, depending on the numbers in \ref{it:const1} and \ref{it:const2}, and fixed. This determines the number $\hat e$ in \eqref{eq:ehat}, which gives the size of $f$ in the nearly flat range, and $\kappa_1:=K_1^{-1/2}$. The statements of Section~\ref{sec:near} and Section~\ref{sec:far} hold for every $K_1$, as long as $K_1$ is at least the lower bound determined in Section~\ref{sec:bg} (the constants there may depend on $K_1$).
\item\label{it:const4} \emph{The angle $\theta$ and the radii $r_0$, $R_4$, $R_\sharp$.} These are chosen in this order. The angle $\theta$ is an angle measured from the null hypersurface formed by the outgoing light, and it determines the range of the solution near the light cone (Proposition~\ref{prop:cone3}). The number $r_0$ represents the place where the solution near the light cone is joined to the solution out to infinity. The numbers $R_4$ and $R_\sharp$ are radii on $\Sigma$ that determine the size of the range in which the data are equal to those of the self-similar solution. The conditions required of each are stated in Section~\ref{subsec:farconst}. Once $R_\sharp$ is chosen, the reference initial data $\sd_{\rm r}$ are determined.
\item\label{it:const5} \emph{The closeness $\eps_0$ of the initial data.} It is taken small, depending on all the numbers above.
\item\label{it:const6} \emph{The number $V$ that represents the place where the coordinates are changed.} This is a number determined by $\sd'$, used from Section~\ref{sec:start} onward when $\hat\cc(\sd')<0$ (\eqref{eq:Vnew}). As $\eps_0\to0$, it becomes arbitrarily large, uniformly in $\sd'$.
\end{enumerate}

\subsection{The order of the argument}\label{subsec:order3}
When $\hat\cc(\sd')\ne0$, the central region of the development, viewed with a small length of the order of $|\hat\cc(\sd')|^{2/\lambda_1}$ as the unit, is close to one of two kinds of spherically symmetric solutions: one in which a trapped surface forms, or one that turns around to expansion. What we have not yet studied is the place where the fluid and the gravitational waves spreading from the central region meet the fluid and the gravitational waves coming toward the center from the surroundings, and the region outside it. The problem is to connect this small length to lengths of order 1, and further to infinity, by estimates that do not depend on this small length. The argument proceeds in the following order.
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Coordinates along the outgoing null geodesics and weighted estimates} (Section~\ref{sec:ray}). We prepare the coordinates and the equations to be used near the null hypersurface formed by the light emitted from the central region. If the quantities that can become arbitrarily large on approaching this hypersurface are given weights according to their size, the energy estimates close.
\item \emph{The spherically symmetric comparison solutions} (Section~\ref{sec:bg}, Appendix~\ref{app:confscri}). The metric of the solution $\cU_-$, which turns around to expansion, shrunk by multiplying it by a function determined by the density of the fluid, extends smoothly across future null infinity and the end point of the far future. We prove this by a rigorous computer-assisted computation. As a result, inside a light cone emanating from a point at a sufficiently late time, $\cU_-$ is close to a thin fluid expanding in a flat spacetime.
\item \emph{The solution near the light cone} (Section~\ref{sec:near}). Using the estimates of (a), we extend the solution from the central region to the vicinity of the null hypersurface outside it. When $\hat\cc(\sd')<0$, we use the labels of the rays with a shift, and extend the solution beyond the null hypersurface that emanates from the place corresponding to the point where, for the self-similar solution, the density becomes infinite.
\item \emph{The range out to future null infinity} (Section~\ref{sec:far}). Since the length along the rays becomes arbitrarily large, we change the weights and extend the solution to infinity. We cover by the solutions obtained so far the part to the future of $\Sigma$ that the influence of the central region has not yet reached, and prove Theorem~\ref{thm:far}. The argument from (a) up to here does not depend on the sign of $\hat\cc$.
\item \emph{Estimates for the metric in the nearly flat range} (Section~\ref{sec:metric}). From here on the results are used in the case $\hat\cc(\sd')<0$. Inside the light cone we use coordinates that satisfy wave equations, and estimate the metric using the same structure as in the proof of the stability of flat spacetime \cite{LR05,LR10}. Since the deviation from flat spacetime is measured separately on each length scale, the constants do not change however large the range is taken.
\item \emph{Estimates for the fluid in the nearly flat range} (Section~\ref{sec:fluid}). The equations of a radiation fluid do not change when the metric is multiplied by a positive function. When the inside of the light cone is mapped to a bounded range by an inversion, the expanding fluid is close to a fluid at rest with constant density. Using this, we close the estimates for the fluid and the metric up to the derivatives of the highest order.
\item \emph{Data on the light cone and wave coordinates} (Section~\ref{sec:start}). We construct in $M$ wave coordinates whose values are prescribed on a light cone $C_0$ emanating from a point on the central line, and derive what was assumed in (e) and (f) from the estimates of (c) and (d).
\item \emph{The solution inside the light cone} (Section~\ref{sec:conclusion}). By (e) through (g), we extend the solution inside $C_0$ up to a size of the order of the number $V$ of Section~\ref{subsec:constorder}.
\item \emph{Coordinates adjusted to infinity} (Section~\ref{sec:newcoord}). The shape of the spherical cross-sections of $C_0$ deviates slightly at infinity from the standard sphere, so the estimates of (e) cannot be extended to infinity in the coordinates of (g). Therefore, far away, we use other wave coordinates adapted to the shape of $C_0$ at infinity.
\item \emph{The exterior and the far future} (Section~\ref{sec:global}). In the coordinates of (i), we estimate the whole of the inside of $C_0$ up to the far future. We divide the whole of the future of $\Sigma$ into three parts, namely a compact part, a part close to future null infinity, and the inside of $C_0$, and prove Theorem~\ref{thm:global}. At the end, we collect in Corollary~\ref{cor:innerball} what can be said from the data on the ball $B_*$ alone.
\end{enumerate}
The two sections of (e) and (f) can be read independently of the other sections.

\section{Coordinates along the outgoing null geodesics and weighted estimates}\label{sec:ray}

In this section, in order to study the vicinity of the null hypersurface formed by the light going out from the central region of the collapse, we define coordinates and a frame along the outgoing null geodesics, and we prepare the equations written in them and estimates for their solutions. The main results are a weighted energy estimate (Lemma~\ref{lem:energy}) and the fact that the differences from a spherically symmetric solution satisfy its assumptions (Proposition~\ref{prop:structure}). Both are used in Section~\ref{sec:near} to extend the solution to the vicinity of this null hypersurface. The equations of Section~\ref{subsec:rayeq} are also used in Section~\ref{sec:far}, with changed weights, for the estimates out to future null infinity.

\subsection{Coordinates, the frame, and the frame quantities}\label{subsec:nu}
\emph{The one-form $q$.} We write $\mathsf u$ for the four-velocity of the fluid (in this section the letter $u$ is used for the label of the ray, defined next) and set
\begin{equation}\label{eq:qdef}
q:=\tfrac2{\sqrt3}f\,\bw=\tfrac2{\sqrt3}f^2\mathsf u_\mu dx^\mu.
\end{equation}
Then $g(q,q)=-\frac43f^4$, and \eqref{II:eq:ricw} and the fluid equations $\nabla^\mu T_{\mu\nu}=0$ become
\begin{equation}\label{II:eq:ricq}
\Ric_{\mu\nu}=2q_\mu q_\nu-\tfrac12g(q,q)g_{\mu\nu},\qquad2(\nabla^\mu q_\mu)q_\nu+2q^\mu\nabla_\mu q_\nu-q^\mu\nabla_\nu q_\mu=0
\end{equation}
(since the trace of $\Ric$ is 0, the equation $\nabla^\mu T_{\mu\nu}=0$ is the same as $\nabla^\mu\Ric_{\mu\nu}=0$). The one-form $q$ determines $f$ and $\bw$.

\emph{Coordinates.} Let $u$ be a function satisfying $g^{-1}(du,du)=0$ such that $l:=-\nabla u$ is future-directed. The integral curves of $l$ are light rays (null geodesics), and $l$ is their tangent vector with respect to an affine parameter. Since $u$ is constant on each ray, we call it the \emph{label} of the ray. For a future-directed causal vector $v$ we have $du(v)=-g(l,v)\ge0$, so $u$ does not decrease along future-directed causal curves. Let $r>0$ be a function satisfying $l(r)=1$, and let $\omega\in\Sph^2$ be angular coordinates that are constant along $l$. In the coordinates $(u,r,\omega)$ we have $l=\pa_r$; coordinates of this kind are known as Newman--Unti coordinates \cite{NewmanUnti}. We fix a constant $u_1$, set, in the range $u<u_1$,
\begin{equation}\label{eq:raycoord}
\sfd:=u_1-u,\qquad\zeta:=\frac{\sfd}r,\qquad\sigma:=-\log\zeta,\qquad X:=\log r
\end{equation}
and use $(\sigma,X,\omega)$ also as coordinates. The quantity $\zeta$ corresponds to the separation from the null hypersurface $\{u=u_1\}$, measured with $r$ as the unit. Since approaching this hypersurface corresponds to $\sigma\to\infty$, we use $\sigma$ as the time variable. The constant $u_1$ is chosen in Section~\ref{subsec:farconst}. When we compare with the self-similar solution we take $u_1=0$, and then $\{u=0\}$ corresponds to the null hypersurface formed by the light emanating to the future from the point where the density becomes infinite.

\emph{Derivatives on the sphere.} The set of all oriented orthonormal frames $(e_1,e_2)$ of $\Sph^2$ can be identified with $SO(3)$. We write $\eth$ for the horizontal lift of $\mathfrak e_0:=\frac1{\sqrt2}(e_1+ie_2)$ on $SO(3)$, and $\bar\eth$ for its complex conjugate. On functions, $\eth\bar\eth+\bar\eth\eth$ is equal to the Laplacian of the standard sphere. A function $w$ on $SO(3)$ is said to have \emph{spin weight} $k$ if it is multiplied by $e^{ik\varphi}$ when $(e_1,e_2)$ is rotated by an angle $\varphi$, so that $\mathfrak e_0$ becomes $e^{i\varphi}\mathfrak e_0$. The operator $\eth$ raises the weight by 1, and $\bar\eth$ lowers it by 1. Let $\mathcal R_1,\mathcal R_2,\mathcal R_3$ be the three vector fields determined by letting $SO(3)$ act on the standard sphere by rotations. They commute with $\eth$, $\bar\eth$, $\pa_\sigma$, $\pa_X$ and preserve the invariant measure $d\mu$. The adjoint of $\eth$ in $L^2(d\mu)$ is $-\bar\eth$.

\emph{The frame.} We take $n$ and complex vectors $m$, $\bar m$ such that $l,n$ are future-directed null vectors with $g(l,n)=-1$, $g(m,\bar m)=1$, and all other inner products vanish. We require that $m$ is determined by a point of $SO(3)$, and that $m$ is also multiplied by $e^{i\varphi}$ when the frame is rotated. Moreover, $n,m$ are parallel along $l$. Then there are functions $p_0,p_+,p_-,U,p_1$ of spin weights $1,0,2,0,1$, respectively ($U$ is real-valued), such that
\begin{equation}\label{II:eq:frame}
\begin{gathered}
r\,l=\mathsf L:=\pa_\sigma+\pa_X,\qquad r\,m=p_0\mathsf L+p_+\eth+p_-\bar\eth,\\
r\,n=\frac1\zeta\pa_\sigma+U\mathsf L+\bar p_1\eth+p_1\bar\eth.
\end{gathered}
\end{equation}
Here $\mathsf L$ corresponds to differentiation by $r\pa_r$ with $u,\omega$ fixed, and $(r\zeta)^{-1}\pa_\sigma$ to differentiation in $u$ with $r,\omega$ fixed.

\emph{Connection coefficients.} We use the quantities made dimensionless by multiplying by $r$,
\begin{equation}\label{eq:conncoef}
\begin{gathered}
\varrho_0:=-r\,g(m,\nabla_{\bar m}l),\quad\varrho_1:=-r\,g(m,\nabla_nl),\quad\varrho_2:=-r\,g(m,\nabla_ml),\\
\mu_0:=r\,g(\bar m,\nabla_mn),\quad\mu_{-1}:=r\,g(\bar m,\nabla_nn),\quad\mu_{-2}:=r\,g(\bar m,\nabla_{\bar m}n),\\
\gamma_+:=-r\,g(n,\nabla_nl),\quad\beta:=r\,g(\bar m,\nabla_mm)^\circ,\quad\gamma_-:=r\,g(\bar m,\nabla_nm)^\circ.
\end{gathered}
\end{equation}
Here ${}^\circ$ means that the part determined by the connection of the standard sphere has been subtracted (because $\eth$ and $\bar\eth$ in \eqref{II:eq:frame} are derivatives using the standard connection). The subscripts denote the spin weight in the case of $\varrho$ and $\mu$; the weight of $\gamma_\pm$ is 0, and that of $\beta$ is 1. The quantities $\varrho_0$ and $\gamma_+$ are real-valued, and $\gamma_-$ is purely imaginary. Since $u$ is a function and the frame is parallel along $l$, all connection coefficients are expressed by these quantities and their complex conjugates.

\emph{Components of $q$, of the Weyl curvature, and of $\nabla q$.} We write the components of $q$ as
\begin{equation}\label{eq:qcomp}
q(n)=-\frac{x_n}r,\qquad q(l)=-\frac{\zeta^2x_l}r,\qquad q(m)=\frac{\zeta x_m}r
\end{equation}
and the components of the Weyl curvature $W$ and of $\nabla q$ as
\begin{equation}\label{eq:normcurv}
\begin{gathered}
(\psi_0,\psi_1,\psi_2,\psi_3,\psi_4):=r^2\bigl(W(l,m,l,m),W(l,n,l,m),W(l,m,\bar m,n),W(l,n,\bar m,n),W(n,\bar m,n,\bar m)\bigr),\\
(\nabla_aq)(b)=\frac{\zeta^{w_b}}{r^2}\varphi_{ab}\quad(a\in\{m,\bar m,n\},\ b\in\{l,m,\bar m,n\}),\qquad w_l=1,\ w_m=w_{\bar m}=0,\ w_n=-1.
\end{gathered}
\end{equation}
Here $W(X,Y,Z,Z')$ is the trace-free part of $g(X,\mathrm R(Z,Z')Y)$, where $\mathrm R(Z,Z')=\nabla_Z\nabla_{Z'}-\nabla_{Z'}\nabla_Z-\nabla_{[Z,Z']}$. The powers of $\zeta$ are adjusted to the sizes, as $\zeta\to0$, of the quantities for the self-similar solution. In the same way we set $(\nabla_lq)(b)=\zeta^{w_b+1}r^{-2}\varphi_{lb}$. By the second equation of \eqref{II:eq:ricq}, $\varphi_{lb}$ is expressed as a function of $\zeta,x_n,x_l,x_m,\varphi_{ab}$ ($a\in\{m,\bar m,n\}$) that is smooth for $x_n>0$, $\zeta\ge0$. Indeed, if the $b$ component of the second equation of \eqref{II:eq:ricq} is multiplied by $r^3\zeta^{-(w_b+1)}$, one obtains an expression that contains no negative powers of $\zeta$, and the determinant of the coefficients of $\varphi_{lb}$ is $16x_n^4$ (Appendix~\ref{app:nearcone}).

In what follows, we call $p_0,p_+,p_-,U,p_1$ in \eqref{II:eq:frame} the frame coefficients, and we call the frame coefficients, the connection coefficients \eqref{eq:conncoef}, and the quantities $x_n,x_l,x_m$, $\psi_j$, $\varphi_{ab}$ of \eqref{eq:qcomp} and \eqref{eq:normcurv} together the \emph{frame quantities}.

\subsection{The normalization of the labels, the unit of length, and the flat values}\label{subsec:useframe}
\emph{The normalization of the labels.} Adding a constant to $u$ does not change $l=-\nabla u$. Hence coordinates and a frame satisfying the conditions of the preceding subsection still satisfy them after a constant is added to $u$. Choosing $u_1$ in \eqref{eq:raycoord} amounts to choosing the normalization of the labels. Among the frame quantities, the only ones that change with $u_1$ are $x_l$, $x_m$, $\varphi_{ab}$, which are normalized by powers of $\zeta$.

\emph{The unit of length.} Let $c>0$, and change the unit of length (Section~\ref{subsec:units}) so that the metric becomes $c^2g$. The one-form $q$ does not change. The coordinates $(cu,cr,\omega)$, the constant $cu_1$, and the frame $c^{-1}(l,n,m)$ satisfy the conditions of the preceding subsection for $c^2g$, and $\zeta$ and all the frame quantities do not change. Therefore the equations and estimates of this section do not depend on the unit of length.

\emph{Flat values.} In flat spacetime, let $u$ be the label of the future light cones with vertices at points of a central line (the proper time of the central line at the vertex), let $r$ be the distance from the center, and take $m=r^{-1}\mathfrak e_0$, which is tangent to the spheres. Then
\begin{equation}\label{eq:flatw}
\varrho_0=-1,\qquad\mu_0=U=-\tfrac12,\qquad p_+=1
\end{equation}
and the other frame coefficients, connection coefficients, and components of the Weyl curvature are 0. We call these values the \emph{flat values}, and we write $w_\flat$ for the flat value of a quantity $w$.

\subsection{The equations satisfied by the frame quantities}\label{subsec:rayeq}
The frame quantities satisfy the following equations. The equations for the derivatives along $l$ of the connection coefficients and the frame coefficients are
\begin{equation}\label{eq:transport}
\begin{aligned}
\mathsf L\varrho_0&=\varrho_0+\varrho_0^2+|\varrho_2|^2+\zeta^4x_l^2,&
\mathsf L\varrho_2&=\varrho_2+2\varrho_0\varrho_2+\psi_0,\\
\mathsf L\varrho_1&=\varrho_1+\varrho_0\varrho_1+\varrho_2\bar\varrho_1+\psi_1-\zeta^3x_lx_m,&
\mathsf L\beta&=\beta+\varrho_0\beta-\varrho_2\bar\beta+\psi_1+\zeta^3x_lx_m,\\
\mathsf L\mu_0&=\mu_0+\varrho_0\mu_0+\varrho_2\mu_{-2}+\psi_2,&
\mathsf L\mu_{-2}&=\mu_{-2}+\varrho_0\mu_{-2}+\bar\varrho_2\mu_0+\zeta^2\bar x_m^2,\\
\mathsf L\mu_{-1}&=\mu_{-1}+\bar\varrho_1\mu_0+\varrho_1\mu_{-2}+\psi_3-\zeta x_n\bar x_m,&
\mathsf L\gamma_-&=\gamma_-+\bar\varrho_1\beta-\varrho_1\bar\beta+\psi_2-\bar\psi_2,\\
\mathsf L\gamma_+&=\gamma_++2|\varrho_1|^2+\psi_2+\bar\psi_2+\zeta^2(x_nx_l+|x_m|^2),\hspace{-20mm}\\
\mathsf Lp_0&=\varrho_0p_0+\varrho_2\bar p_0-\varrho_1,&
\mathsf Lp_+&=p_++\varrho_0p_++\varrho_2\bar p_-,\\
\mathsf Lp_-&=p_-+\varrho_0p_-+\varrho_2\bar p_+,&
\mathsf Lp_1&=p_1+\bar\varrho_1p_-+\varrho_1\bar p_+,\\
\mathsf LU&=-\gamma_++\bar\varrho_1p_0+\varrho_1\bar p_0.
\end{aligned}
\end{equation}
The Bianchi identities are the eight equations, for $j=0,1,2,3$,
\begin{equation}\label{eq:bianchi}
r\,n(\psi_j)-r\,m(\psi_{j+1})=\mathsf W_j,\qquad\mathsf L\psi_{j+1}-r\,\bar m(\psi_j)=\mathsf W'_{j+1}.
\end{equation}
The right-hand sides are as follows and contain no derivatives.
\begin{equation}\label{eq:bianchiW}
\begin{aligned}
\mathsf W_0&=(2U+2\gamma_++2\gamma_--\mu_0)\psi_0-(2p_0+5\varrho_1+\beta)\psi_1+3\varrho_2\psi_2+\zeta^2(\varphi_{ml}x_m-2\varphi_{lm}x_m-\varphi_{mm}x_l),\\
\mathsf W_1&=\mu_{-1}\psi_0+(2U+\gamma_++\gamma_--2\mu_0)\psi_1-(2p_0+3\varrho_1)\psi_2+2\varrho_2\psi_3\\
&\qquad-2\zeta\varphi_{\bar mm}x_m+\zeta^2(\varphi_{nl}x_m-\varphi_{nm}x_l),\\
\mathsf W_2&=2\mu_{-1}\psi_1+(2U-3\mu_0)\psi_2+(\beta-\varrho_1-2p_0)\psi_3+\varrho_2\psi_4+(2\varphi_{ln}-\varphi_{m\bar m})x_n+\varphi_{mn}\bar x_m,\\
\mathsf W_3&=3\mu_{-1}\psi_2+(2U-\gamma_+-\gamma_--4\mu_0)\psi_3+(\varrho_1+2\beta-2p_0)\psi_4+2\zeta^{-1}\varphi_{\bar mn}x_n+\varphi_{nn}\bar x_m-\varphi_{n\bar m}x_n,\\
\mathsf W'_1&=(2+4\varrho_0)\psi_1-2(\bar p_0+\bar\varrho_1-\bar\beta)\psi_0+\zeta^3(\varphi_{ll}x_m-\varphi_{lm}x_l+2\varphi_{ml}x_l),\\
\mathsf W'_2&=(2+3\varrho_0)\psi_2-(2\bar p_0+\bar\varrho_1-\bar\beta)\psi_1-\mu_{-2}\psi_0+\zeta^2(\varphi_{\bar ml}x_m-\varphi_{\bar mm}x_l)+2\zeta^3\varphi_{nl}x_l,\\
\mathsf W'_3&=(2+2\varrho_0)\psi_3-2\bar p_0\psi_2-2\mu_{-2}\psi_1+\zeta(\varphi_{ln}\bar x_m-\varphi_{l\bar m}x_n-2\varphi_{m\bar m}\bar x_m),\\
\mathsf W'_4&=(2+\varrho_0)\psi_4+(\bar\varrho_1-\bar\beta-2\bar p_0)\psi_3-3\mu_{-2}\psi_2+\varphi_{\bar mn}\bar x_m-\varphi_{\bar m\bar m}x_n-2\zeta\varphi_{n\bar m}\bar x_m.
\end{aligned}
\end{equation}
The equation for $q$ is the second equation of \eqref{II:eq:ricq}. Finally, the equations for $Y=\nabla_aq$ ($a\in\{m,\bar m,n\}$) are obtained by differentiating the second equation of \eqref{II:eq:ricq} covariantly and expressing $\nabla_c\nabla_aq-\nabla_a\nabla_cq$ through the curvature:
\begin{equation}\label{eq:Feq}
2(\nabla^cY_c)q_b+2q^c\nabla_cY_b-q^c\nabla_bY_c=\mathsf Q_{ab}.
\end{equation}
Here $r^4\mathsf Q_{ab}$ is a polynomial in $\zeta$, $\zeta^{-1}$, the frame quantities, and $\varphi_{lb}$, and contains no derivatives.

The equations \eqref{eq:transport} and \eqref{eq:bianchi} are the Newman--Penrose equations \cite{NewmanPenrose}, written in this frame after the Ricci curvature is expressed in terms of $q$ by means of \eqref{II:eq:ricq}. All the terms on the right-hand sides of \eqref{eq:transport}, \eqref{eq:bianchi}, and \eqref{eq:Feq} were generated by symbolic computation with the programs accompanying this paper, and their correctness was checked separately by computations without rounding errors (Appendix~\ref{app:nearcone}).

Since the curvature $\psi_j$ and the derivatives $\varphi_{ab}$ of the fluid have also been included among the unknowns, only derivatives of the same order as those of the curvature are needed to determine the connection coefficients. Consequently every unknown can be estimated without losing derivatives. This is why we write the equations in this form. Reducing the Einstein equations with a fluid to a first-order symmetric hyperbolic system by adding unknowns was done by Friedrich \cite{Friedrich98} with a different choice of unknowns (see also the summary in \cite[Section~4.2]{FriedrichRendall}).

\subsection{Weighted estimates}\label{subsec:energy}
In this subsection we prove an estimate for systems of equations of a general form, which is used in the next subsection.

\emph{Setting.} Let $0<\varkappa\le\frac18$, and let $N\ge6$ be an integer. Let $X_{\rm in}$ and $X_{\rm out}$ be smooth functions on $\sigma_0\le\sigma<\sigma_1$ with $X_{\rm out}-X_{\rm in}\ge1$, and set $I(\sigma):=[X_{\rm in}(\sigma),X_{\rm out}(\sigma)]$, $\zeta:=e^{-\sigma}$. For a collection $Z=(Z_1,\dots,Z_K)$ of functions on $\{(\sigma,X):X\in I(\sigma)\}\times SO(3)$ (the spin weight is prescribed for each component), we write $\mathsf Z^\alpha$ for a product of, in total, $|\alpha|$ factors among $\pa_X,\mathcal R_1,\mathcal R_2,\mathcal R_3$, and set
\[
\norm{Z(\sigma)}_N^2:=\sum_{|\alpha|\le N}\int_{I(\sigma)\times SO(3)}|\mathsf Z^\alpha Z|^2\,dX\,d\mu.
\]
For a system of equations for $Z$,
\begin{equation}\label{eq:absys}
\sfA^\sigma\pa_\sigma Z+\sfA^X\pa_XZ+\sfA^+\eth Z+\sfA^-\bar\eth Z+\mathsf BZ=\mathsf F
\end{equation}
we assume the following. Here $c_0,b>0$ are constants. By a ``smooth function'' we mean a smooth function of $(\sigma,X,Z,\bar Z)$ on $|Z|\le c_0$ whose derivatives of each order are bounded by uniform constants.
\begin{enumerate}[label=(A\arabic*),nosep]
\item\label{it:A1} The components are divided into several groups (the first group, the second group, \dots), and $\sfA^\sigma,\sfA^X,\sfA^\pm$, as well as the matrices $\mathsf R^\sigma,\mathsf R^X,\mathsf R^\pm,\mathsf S$ below, do not mix components of different groups. The matrices $\sfA^\sigma$, $\sfA^X$ are Hermitian, and $(\sfA^+)^*=\sfA^-$. There are smooth functions $\mathsf R^\sigma,\mathsf R^X,\mathsf R^\pm,\mathsf S$ such that
\[
\sfA^\sigma=\mathsf S+\zeta^\varkappa\mathsf R^\sigma,\qquad\sfA^X=\mathsf S\mathsf E+\zeta^\varkappa\mathsf R^X,\qquad\sfA^\pm=\zeta^\varkappa\mathsf R^\pm.
\]
Here $\mathsf E$ is a diagonal matrix with entries 0 or 1, and $\mathsf S$ is a Hermitian matrix with $\mathsf S\ge c_0$ that commutes with $\mathsf E$ and is equal to the identity matrix where the entries of $\mathsf E$ are 0.
\item\label{it:A2} Along solutions, $(\pa_\sigma+\pa_X)\mathsf S=\zeta^\varkappa\mathsf s_1+\mathsf s_2$. Here $\mathsf s_1,\mathsf s_2$ are smooth functions, and $\mathsf s_2=0$ when $Z=0$.
\item\label{it:A3} The matrix $\mathsf B$ is a smooth function of $(\sigma,X)$ and does not depend on $Z$. Only components of the $j$th group with $j\le i$ enter the rows of the $i$th group. If $i\ge2$, the part $\mathsf B_{ii}$ of $\mathsf B$ within the $i$th group satisfies $\Rea\langle Y,\mathsf B_{ii}Y\rangle\ge b|Y|^2$. In the first group, $\mathsf S=1$, and $\mathsf B_{11}$ is a constant diagonal matrix whose entries are either 0 or at least $b$. The components of the first group for which the entry of $\mathsf B_{11}$ is 0 are called the \emph{non-decaying components}, and the other components of the first group are called the decaying components of the first group.
\item\label{it:A4} We have $\mathsf F=\zeta^\varkappa\mathsf F_1+\mathsf F_2$, where $\mathsf F_1$, $\mathsf F_2$ are smooth functions. The function $\mathsf F_1$ vanishes at $Z=0$, and $\mathsf F_2$ vanishes at $Z=0$ together with its first derivatives. The rows of $\mathsf F_2$ for the non-decaying components are 0, and the other rows of the first group are sums of products of a decaying component of the first group and a smooth function that vanishes at $Z=0$.
\item\label{it:A5} We have $X_{\rm in}'\sfA^\sigma-\sfA^X\ge0$ at $X=X_{\rm in}(\sigma)$, and $\sfA^X-X_{\rm out}'\sfA^\sigma\ge0$ at $X=X_{\rm out}(\sigma)$.
\end{enumerate}

\begin{lemma}\label{lem:energy}
There are $\zeta_*\in(0,1)$, $\eps_*>0$, and $C$, depending only on $N$ and on the constants appearing in the above assumptions, such that the following holds. If $e^{-\sigma_0}\le\zeta_*$ and $Z$ is a smooth solution of \eqref{eq:absys} on $\sigma_0\le\sigma<\sigma_1$ satisfying $\norm{Z(\sigma_0)}_N\le\eps_*$, then, for all $\sigma\in[\sigma_0,\sigma_1)$,
\[
\norm{Z(\sigma)}_N\le C\norm{Z(\sigma_0)}_N,\qquad\sup_{I(\sigma)\times SO(3)}|\pa_\sigma^a\mathsf Z^\alpha Z|\le C\norm{Z(\sigma_0)}_N\quad(a+|\alpha|\le N-3).
\]
\end{lemma}
\begin{proof}
Here $C$ denotes a constant depending only on $N$ and on the constants appearing in the assumptions. We set $\zeta_0:=e^{-\sigma_0}$ and $\mathsf M(\sigma):=\sup_{\sigma_0\le\sigma'\le\sigma}\norm{Z(\sigma')}_N$. We first estimate $\mathsf M(\sigma)$ assuming that $\zeta_0$ and $\mathsf M(\sigma)$ are smaller than a number determined only by $N$ and the constants appearing in the assumptions. This assumption is removed in the last step.

\emph{Preparations.} Since the length of $I(\sigma)$ is at least 1, the Sobolev inequality in four dimensions gives $\sup|w|\le C\norm w_3$. For $|\alpha|\le N$ and a smooth function $\phi(\sigma,X,Z,\bar Z)$ we have
\begin{equation}\label{eq:moser}
\norm{\mathsf Z^\alpha(\phi w)-\phi\,\mathsf Z^\alpha w}_{L^2}\le C\norm w_{N-1}
\end{equation}
and if $\phi$ vanishes at $Z=0$, then the right-hand side may be replaced by $C\mathsf M\norm w_{N-1}$. Indeed, the quantity inside the norm on the left-hand side is a sum of terms of the form $\mathsf Z^{\alpha'}\phi\,\mathsf Z^{\alpha''}w$ with $|\alpha'|\ge1$, $|\alpha'|+|\alpha''|\le N$, and $\mathsf Z^{\alpha'}\phi$ is a sum of products of derivatives of $Z$ (whose orders add up to at most $|\alpha'|$) multiplied by bounded functions. The maximum of the derivatives of $Z$ of order at most $N-3$ is at most $C\mathsf M$. Since $N\ge6$, in each term there is at most one derivative of $Z$ of order at least $N-2$, and when there is one, $|\alpha''|\le2\le N-4$, so the maximum of $\mathsf Z^{\alpha''}w$ is bounded by $C\norm w_{N-1}$.

If $\zeta_0$ is small, then $\sfA^\sigma\ge\frac12c_0$, so \eqref{eq:absys} can be solved for $\pa_\sigma Z$, and $\norm{\pa_\sigma Z}_{N-1}\le C\norm Z_N$. In particular, the absolute values of the first derivatives of $Z$ are at most $C\mathsf M$.

\emph{The energy inequality.} We write $Z_{(i)}$ for the collection of the components of the $i$th group and set
\[
E_{i,k}:=\frac12\sum_{|\alpha|=k}\int_{I(\sigma)\times SO(3)}\langle\mathsf Z^\alpha Z_{(i)},\sfA^\sigma\mathsf Z^\alpha Z_{(i)}\rangle\,dX\,d\mu,\qquad E_i:=\sum_{k\le N}E_{i,k}.
\]
Then $E_{i,k}$ is bounded above and below by constant multiples of $\sum_{|\alpha|=k}\norm{\mathsf Z^\alpha Z_{(i)}}_{L^2}^2$. Let $|\alpha|=k$, $Y:=\mathsf Z^\alpha Z_{(i)}$, and let $E$ be the term of $E_{i,k}$ corresponding to this $\alpha$. We apply $\mathsf Z^\alpha$ to \eqref{eq:absys}, take the inner product with $Y$, and integrate by parts. Since $\mathsf Z^\alpha$ commutes with $\pa_\sigma,\pa_X,\eth,\bar\eth$, and the adjoint of $\eth$ is $-\bar\eth$, we obtain
\begin{align*}
\frac{dE}{d\sigma}\le{}&\frac12\int\langle Y,(\pa_\sigma\sfA^\sigma+\pa_X\sfA^X+\eth\sfA^++\bar\eth\sfA^-)Y\rangle+\Rea\int\langle Y,\mathsf Z^\alpha(\mathsf F-\mathsf BZ)_{(i)}\rangle\\
&-\Rea\int\langle Y,([\mathsf Z^\alpha,\sfA^\sigma]\pa_\sigma Z+[\mathsf Z^\alpha,\sfA^X]\pa_XZ+[\mathsf Z^\alpha,\sfA^+]\eth Z+[\mathsf Z^\alpha,\sfA^-]\bar\eth Z)_{(i)}\rangle.
\end{align*}
The boundary terms coming from $X=X_{\rm in}$, $X_{\rm out}$ are
\[
-\frac12\int_{SO(3)}\langle Y,(\sfA^X-X_{\rm out}'\sfA^\sigma)Y\rangle\Big|_{X=X_{\rm out}}d\mu-\frac12\int_{SO(3)}\langle Y,(X_{\rm in}'\sfA^\sigma-\sfA^X)Y\rangle\Big|_{X=X_{\rm in}}d\mu
\]
which are at most 0 by \ref{it:A5} and have therefore been discarded. Let us examine the coefficient in the first term on the right-hand side. Since $\mathsf S$ commutes with $\mathsf E$ and is constant where the entries of $\mathsf E$ are 0, we have $\pa_\sigma\mathsf S+\pa_X(\mathsf S\mathsf E)=\{(\pa_\sigma+\pa_X)\mathsf S\}\mathsf E$. Since the first derivatives of $Z$ are bounded, the derivatives of $\zeta^\varkappa\mathsf R^\sigma$, $\zeta^\varkappa\mathsf R^X$, $\zeta^\varkappa\mathsf R^\pm$ are $O(\zeta^\varkappa)$. Hence the coefficient is $\frac12\{(\pa_\sigma+\pa_X)\mathsf S\}\mathsf E+O(\zeta^\varkappa)$, and by \ref{it:A2} the first term is at most $C(\zeta^\varkappa+\mathsf M)\norm Y_{L^2}^2$. In the first group $\mathsf S=1$, so there it is at most $C\zeta^\varkappa\norm Y_{L^2}^2$.

\emph{The commutator terms.} We estimate the third term on the right-hand side. By \eqref{eq:moser}, the contribution of the commutators with $\zeta^\varkappa\mathsf R^\sigma$, $\zeta^\varkappa\mathsf R^X$, $\zeta^\varkappa\mathsf R^\pm$ is at most $C\zeta^\varkappa\mathsf M\norm Y_{L^2}$ (the factor $\zeta$ is not differentiated by $\mathsf Z^\alpha$). What remains is the commutator with $\mathsf S$,
\[
[\mathsf Z^\alpha,\mathsf S]\pa_\sigma Z_{(i)}+[\mathsf Z^\alpha,\mathsf S\mathsf E]\pa_XZ_{(i)}=[\mathsf Z^\alpha,\mathsf S](\pa_\sigma+\pa_X)\mathsf EZ_{(i)}
\]
(the equality holds because $\mathsf S=1$ where the entries of $\mathsf E$ are 0). For the components for which the entry of $\mathsf E$ is 1, it follows from \eqref{eq:absys} that $(\pa_\sigma+\pa_X)Z$ is equal to $\mathsf S^{-1}(\mathsf F-\mathsf BZ)$ plus terms of the form of a product of $\zeta^\varkappa$ and first derivatives of $Z$. Hence, by \ref{it:A3} and \ref{it:A4}, for $|\alpha'|\le k-1$,
\[
\norm{\mathsf Z^{\alpha'}(\pa_\sigma+\pa_X)\mathsf EZ_{(i)}}_{L^2}\le C\Bigl\{\sum_{k'<k}E_{i,k'}^{1/2}+\sum_{j<i}E_j^{1/2}+\zeta^\varkappa\mathsf M+\mathsf M^2\Bigr\}.
\]
Now $[\mathsf Z^\alpha,\mathsf S]w$ is a sum of terms of the form $\mathsf Z^{\alpha'}\mathsf S\,\mathsf Z^{\alpha''}w$ with $|\alpha'|\ge1$. The contribution of the part of $\mathsf Z^{\alpha'}\mathsf S$ that contains derivatives of $Z$ is at most $C\mathsf M^2$, since the size of $w=(\pa_\sigma+\pa_X)\mathsf EZ_{(i)}$ is at most $C\mathsf M$, and the part that contains no derivatives of $Z$ is bounded. Therefore the $L^2$ norm of $[\mathsf Z^\alpha,\mathsf S](\pa_\sigma+\pa_X)\mathsf EZ_{(i)}$ is also bounded by a quantity of the same form as the right-hand side of the above inequality.

\emph{The first group.} Since $\mathsf S=1$, there is no commutator with $\mathsf S$. The operator $\mathsf Z^\alpha$ commutes with $\mathsf B_{11}$. Let $Z_{\rm d}$ be the collection of the decaying components of the first group. Then \ref{it:A3}, \ref{it:A4}, and \eqref{eq:moser} give
\[
\frac{dE_1}{d\sigma}\le-b\norm{Z_{\rm d}}_N^2+C\mathsf M\norm{Z_{\rm d}}_N^2+C\zeta^\varkappa\mathsf M^2.
\]
The second term on the right-hand side comes from the rows of $\mathsf F_2$ for the decaying components of the first group; the rows for the non-decaying components have no term of this form. If $\mathsf M$ is small, then $\frac{dE_1}{d\sigma}\le C\zeta^\varkappa\mathsf M^2$, and since $\int_{\sigma_0}^\infty\zeta^\varkappa d\sigma=\zeta_0^\varkappa/\varkappa$, we obtain $E_1(\sigma)\le E_1(\sigma_0)+C\zeta_0^\varkappa\mathsf M(\sigma)^2$.

\emph{The $i$th group, $i\ge2$.} By the estimates so far and \ref{it:A3}, \ref{it:A4}, if $\zeta_0$ and $\mathsf M$ are small, there is a constant $c>0$ such that
\[
\frac{dE_{i,k}}{d\sigma}\le-c\,E_{i,k}+CE_{i,k}^{1/2}\Bigl\{\sum_{k'<k}E_{i,k'}^{1/2}+\sum_{j<i}E_j^{1/2}+\zeta^\varkappa\mathsf M+\mathsf M^2\Bigr\}.
\]
Therefore $E_{i,k}(\sigma)^{1/2}$ is at most the larger of $E_{i,k}(\sigma_0)^{1/2}$ and $C$ times the supremum over $[\sigma_0,\sigma]$ of the quantity in the braces.

\emph{Conclusion.} By induction on $i$ and, within each group, on $k$, we obtain
\[
\mathsf M(\sigma)\le C_1\{\norm{Z(\sigma_0)}_N+\zeta_0^{\varkappa/2}\mathsf M(\sigma)+\mathsf M(\sigma)^2\}.
\]
Let $C_1\zeta_*^{\varkappa/2}\le\frac14$. As long as $\mathsf M(\sigma)\le\frac1{4C_1}$, we have $\mathsf M(\sigma)\le2C_1\norm{Z(\sigma_0)}_N\le2C_1\eps_*$. If $\eps_*$ is taken small, this is smaller than half of the upper bound assumed at the beginning and smaller than half of $\frac1{4C_1}$, so by the continuity of $\mathsf M$ we have $\mathsf M(\sigma)\le2C_1\norm{Z(\sigma_0)}_N$ for all $\sigma$. This proves the first estimate of the statement. Differentiating \eqref{eq:absys}, solved for $\pa_\sigma Z$, and using induction on $a$, we obtain $\norm{\pa_\sigma^aZ}_{N-a}\le C\norm{Z(\sigma_0)}_N$ ($a\le N-3$). The second estimate follows from this and the Sobolev inequality.
\end{proof}

\subsection{The structure of the equations near the null hypersurface}\label{subsec:nearcone}
In this subsection we show that the differences from a spherically symmetric solution, multiplied by suitable weights, satisfy the assumptions \ref{it:A1} to \ref{it:A5} of the preceding subsection.

\emph{The spherically symmetric comparison solution.} We consider a spherically symmetric solution written in the coordinates and frame of Section~\ref{subsec:nu}. The frame is also taken to be compatible with the action of $O(3)$. We assume that $u$ and $r$, together with the area radius $R$, are given in the range $\sfd\ge\sfd_\sharp$, $0<\zeta\le\zeta_1$. Here $\sfd_\sharp$ is a number that is at least 0, and when $\sfd_\sharp=0$ we consider the range $\sfd>0$. For a spherically symmetric solution, the quantities with nonzero spin weight and $\gamma_-$ are 0. For the remaining quantities
\begin{equation}\label{eq:bgvars}
\varrho_0,\ \mu_0,\ \gamma_+,\ \psi_2,\ p_+,\ U,\ x_n,\ x_l,\ \varphi_{m\bar m}=\varphi_{\bar mm},\ \varphi_{nl},\ \varphi_{nn}
\end{equation}
we consider the following conditions.
\begin{enumerate}[label=(S\arabic*),nosep]
\item\label{it:S1} Each of these quantities is a function of $\log\sfd=X-\sigma$ and $\zeta$ that is smooth for $\sfd\ge\sfd_\sharp$, $0\le\zeta\le\zeta_1$ (including $\zeta=0$), with bounded derivatives of each order.
\item\label{it:S2} There is a constant $c_1>0$ such that $x_n\ge c_1$, $x_l\ge c_1$. At $\zeta=0$ we have $\varrho_0=-1$, $p_+=1$, $\gamma_+=\psi_2=0$.
\end{enumerate}
For functions of $\log\sfd$ and $\zeta$ we have $\mathsf L=-\zeta\pa_\zeta$, so a quantity satisfying \ref{it:S1} becomes $O(\zeta)$ when $\mathsf L$ is applied. Regarded as a function of $(\sigma,X)$, it remains bounded after any number of differentiations by $\pa_\sigma$ and $\pa_X$. From now on we fix one spherically symmetric solution satisfying \ref{it:S1} and \ref{it:S2}, call it the \emph{spherically symmetric comparison solution}, and attach the subscript b to its quantities.

\emph{Weights.} Let $\varkappa\in(0,\frac18]$, and fix a length $r_0>0$. For a frame quantity $w$ of a general solution (and its complex conjugate), we set $w':=w-w_{\rm b}$ (the difference at points with the same values of $(\sigma,X)$) and put
\begin{equation}\label{II:eq:pexp}
p(w):=\begin{cases}1-\varkappa&(w=\psi_4,\gamma_+,\gamma_-,\mu_{-1},U,p_1)\\\frac12-\varkappa&(w=\psi_3)\\0&(\text{the other quantities})\end{cases}.
\end{equation}
Let $Z$ be the collection obtained by listing all of $(r/r_0)^{-2\varkappa}\zeta^{p(w)}w'$ for $w\ne\psi_1,\psi_2,\psi_3$, and, for $j=1,2,3$, both
\begin{equation}\label{eq:pairs}
\Bigl(\frac r{r_0}\Bigr)^{-2\varkappa}\zeta^{p(\psi_j)}\psi_j'\quad\text{and}\quad\Bigl(\frac r{r_0}\Bigr)^{-2\varkappa}\zeta^{p(\psi_{j-1})+1/2}\psi'_j.
\end{equation}
We have $p(\psi_0)=p(\psi_1)=p(\psi_2)=0$, and, since $p(\psi_4)=p(\psi_3)+\frac12$, the component for $\psi_4$ has the second of the two forms in \eqref{eq:pairs}. When the size of $Z$ is of order 1, the size of the difference $w'$ is of order $(r/r_0)^{2\varkappa}\zeta^{-p(w)}$. The quantities that can become large as $\zeta\to0$ are distinguished by \eqref{II:eq:pexp}. We divide the components of $Z$ into groups in the following order.
\begin{equation}\label{eq:groups}
\begin{gathered}
(1)\ \psi_0,\dots,\psi_4;\quad(2)\ \varrho_0,\varrho_2;\quad(3)\ \varrho_1,\beta;\quad(4)\ \mu_0,\mu_{-2};\quad(5)\ p_0,p_+,p_-;\\
(6)\ \gamma_+,\gamma_-,\mu_{-1},p_1;\quad(7)\ U;\quad(8)\ x_n,x_l,x_m;\quad(9)\ \varphi_{mb},\varphi_{\bar mb};\quad(10)\ \varphi_{nb}\qquad(b\in\{l,m,\bar m,n\}).
\end{gathered}
\end{equation}

\emph{Symmetrization of the fluid equations.} For the fluid quantities in the eighth to the tenth groups we use the following symmetrization.
\begin{lemma}\label{lem:fluidsym}
Let $q=\frac2{\sqrt3}f^2\mathsf u_\mu dx^\mu$ and $Q:=-\frac12g(q,q)=\frac23f^4>0$. For a one-form $Y$ (which may be complex-valued), set
\[
\mathfrak L(Y)_b:=2(\nabla^cY_c)q_b+2q^c\nabla_cY_b-q^c\nabla_bY_c
\]
and multiply it by the vector $\bar Y^b+\frac3{4Q}q^bq^c\bar Y_c$. Then the derivative terms take the form $\langle Y,\sfA^a\pa_aY\rangle$ with Hermitian matrices $\sfA^a$, whose quadratic forms are $\langle Y,\sfA^aY\rangle=2J^a$, where
\begin{equation}\label{eq:fluidJ}
J^a:=q^a\Bigl(|Y|_g^2+\frac3{8Q}|q^cY_c|^2\Bigr)-\Rea(q^c\bar Y_c\,Y^a).
\end{equation}
When $Y\ne0$, $J$ is a future-directed timelike vector. In particular, $J^a\eta_{\mathsf c,a}>0$ for every nonzero timelike or null covector $\eta_{\mathsf c}$ satisfying $\eta_{\mathsf c}(l)\ge0$, $\eta_{\mathsf c}(n)\ge0$.
\end{lemma}
\begin{proof}
It suffices to prove this for real-valued $Y$; for complex-valued $Y$ one separates the real and imaginary parts and adds. Put $q\cdot Y:=q^cY_c$ and $W_b:=Y_b+\frac3{4Q}q_b\,(q\cdot Y)$. Since $q^bq_b=-2Q$ implies $q^bW_b=-\frac12q\cdot Y$, we have
\begin{align*}
W^b\mathfrak L(Y)_b&=-(q\cdot Y)\nabla^cY_c+q^c\nabla_c|Y|_g^2-Y^bq^c\nabla_bY_c+\frac3{4Q}(q\cdot Y)q^bq^c\nabla_cY_b\\
&=\nabla_aJ^a+(\text{a quadratic form in }Y\text{, with coefficients that are functions of }q,\nabla q).
\end{align*}
Since $J^a$ is a quadratic form in $Y$, the derivative terms have the form $\langle Y,\sfA^a\pa_aY\rangle$, where $\sfA^a$ is twice the symmetric matrix representing this form.

Write $q=\kappa_q\mathsf u$, $\kappa_q=\sqrt{2Q}$, and $Y=s_Y\mathsf u+Y_\perp$ ($Y_\perp$ is orthogonal to $\mathsf u$). Then $q^cY_c=-\kappa_qs_Y$ and $|Y|_g^2=-|s_Y|^2+|Y_\perp|^2$, so that
\begin{equation}\label{eq:Jpos}
J=\kappa_q\bigl\{(\tfrac34|s_Y|^2+|Y_\perp|^2)\mathsf u+\Rea(\bar s_YY_\perp)\bigr\}.
\end{equation}
Here $|\Rea(\bar s_YY_\perp)|\le|s_Y||Y_\perp|$, and, since $1<4\cdot\frac34$, this is smaller than $\frac34|s_Y|^2+|Y_\perp|^2$ when $Y\ne0$. Hence $J$ is a future-directed timelike vector. Since $\eta_{\mathsf c}$ is timelike or null with values on $l$ and $n$ that are at least 0, its value on a future-directed timelike vector is positive.
\end{proof}

\emph{The structure of the equations.}
\begin{proposition}\label{prop:structure}
Suppose that the spherically symmetric comparison solution satisfies \ref{it:S1} and \ref{it:S2}. We consider the range $r\le e^6r_0$, $\sfd\ge\sfd_\sharp$, and let $X_{\rm in}'=1$, $X_{\rm out}'=-\zeta^\varkappa$. Then the following hold for solutions of \eqref{II:eq:ricq} written in the coordinates and frame of Section~\ref{subsec:nu}.
\begin{enumerate}[label=(\roman*),nosep]
\item $Z$ satisfies equations of the form \eqref{eq:absys}, and \ref{it:A1} to \ref{it:A5} hold in the range where $|Z|$ and $\zeta$ are small. The non-decaying components are only those of $\psi_0$, $\psi_1$, $\psi_2$ of the first form in \eqref{eq:pairs}.
\item In the range where $|Z|$ and $\zeta$ are small, $1+\zeta U\ge\frac12$, and $\sigma$ and $X-\frac1\varkappa\zeta^\varkappa$ increase along future-directed causal curves. The hypersurface $\{X=X_{\rm in}(\sigma)\}$ is null, the hypersurface $\{X=X_{\rm out}(\sigma)\}$ is spacelike, and the range $X_{\rm in}\le X\le X_{\rm out}$ lies on the past side of both hypersurfaces.
\end{enumerate}
The constants in the assumptions \ref{it:A1} to \ref{it:A5}, and how small $|Z|$ and $\zeta$ have to be, depend only on $\varkappa$ and on the constants in \ref{it:S1} and \ref{it:S2}. They do not depend on $u_1$, $r_0$, $\sfd_\sharp$.
\end{proposition}
The condition $X\ge X_{\rm in}(\sigma)$ is of the same form as $\sfd\ge\sfd_\sharp$, and if $\sfd\ge\sfd_\sharp$ holds at $\sigma=\sigma_0$, it holds in the whole range $X\ge X_{\rm in}$. Moreover, the power of $r/r_0$, regarded as a smooth function of $(\sigma,X)$ in the range $r\le e^6r_0$, has bounded derivatives of all orders. Since the constants do not depend on $r_0$, in Section~\ref{sec:near} we can fix the range of $\zeta$ before $r_0$.
\begin{proof}
First we examine the derivative terms, in the order of the curvature (the first group), the connection coefficients and the frame coefficients (the second to the seventh groups), and the fluid (the eighth to the tenth groups), and prove \ref{it:A1} and \ref{it:A2}. Next we examine the terms containing no derivatives and prove \ref{it:A3} and \ref{it:A4}. Finally we prove the boundary condition \ref{it:A5} and (ii).

\emph{Derivative terms: the curvature.} For each of $j=0,1,2,3$ we consider the pair $(\psi_j,\psi_{j+1})$. Let $Z_-$ be the component of $\psi_j$ of the first form in \eqref{eq:pairs} and $Z_+$ the component of $\psi_{j+1}$ of the second form, and use the first equation of \eqref{eq:bianchi} multiplied by $(r/r_0)^{-2\varkappa}\zeta^{p(\psi_j)+1}$ and the second equation multiplied by $(r/r_0)^{-2\varkappa}\zeta^{p(\psi_j)+1/2}$. By \eqref{II:eq:frame}, the matrices of coefficients for $(Z_-,Z_+)$ are
\begin{equation}\label{eq:pairmat}
\begin{gathered}
\sfA^\sigma=\begin{pmatrix}1+\zeta U&-\zeta^{1/2}p_0\\-\zeta^{1/2}\bar p_0&1\end{pmatrix},\qquad\sfA^X=\begin{pmatrix}\zeta U&-\zeta^{1/2}p_0\\-\zeta^{1/2}\bar p_0&1\end{pmatrix},\\
\sfA^+=\begin{pmatrix}\zeta\bar p_1&-\zeta^{1/2}p_+\\-\zeta^{1/2}\bar p_-&0\end{pmatrix},\qquad\sfA^-=(\sfA^+)^*.
\end{gathered}
\end{equation}
Since $\zeta U=\zeta U_{\rm b}+\zeta^\varkappa(r/r_0)^{2\varkappa}Z_U$ and $\zeta p_1=\zeta^\varkappa(r/r_0)^{2\varkappa}Z_{p_1}$ (where $Z_U$, $Z_{p_1}$ are components of $Z$), and $\zeta^{1/2}\le\zeta^\varkappa$, these are of the form \ref{it:A1} with $\mathsf S=1$.

\emph{Derivative terms: the connection coefficients and the frame coefficients.} The equations of the second to the seventh groups are \eqref{eq:transport}. Since $\mathsf L\{(r/r_0)^{-2\varkappa}\zeta^pw'\}=(r/r_0)^{-2\varkappa}\zeta^p\{\mathsf Lw'-(2\varkappa+p)w'\}$, in these groups $\sfA^\sigma=\sfA^X=1$ and $\sfA^\pm=0$.

\emph{Derivative terms: the fluid.} We take $Y=q-q_{\rm b}$ in the eighth group (the componentwise difference from the $q$ of the spherically symmetric comparison solution), $Y=\nabla_mq-(\nabla_mq)_{\rm b}$ and $Y=\nabla_{\bar m}q-(\nabla_{\bar m}q)_{\rm b}$ in the ninth group, and $Y=\nabla_nq-(\nabla_nq)_{\rm b}$ in the tenth group, and use Lemma~\ref{lem:fluidsym}. By \eqref{eq:qcomp} and \eqref{eq:normcurv}, after a common power of $r$ and $\zeta$ is factored out, the components of $Y$ have the form
\[
Y(l)\sim\zeta\phi_l,\qquad Y(m)\sim\phi_m,\qquad Y(\bar m)\sim\phi_{\bar m},\qquad Y(n)\sim\zeta^{-1}\phi_n.
\]
The coefficients of $l$, $\bar m$, $n$ in $J^a$ of \eqref{eq:fluidJ} are $-J(n)$, $J(m)$, $-J(l)$, respectively, and, up to a common factor, their sizes are $\zeta^0$, $\zeta^1$, $\zeta^2$. Since $r\,l=\mathsf L$ and $r\,n=\zeta^{-1}\pa_\sigma+\cdots$ by \eqref{II:eq:frame}, we obtain the form \ref{it:A1}. Here $\mathsf S$ is the matrix representing $-2J(n)$ at $\zeta=0$, and it is a smooth function of $(x_n,x_l,x_m)$. We compute it when $x_m=0$. Since $q^a=r^{-1}(x_nl^a+\zeta^2x_ln^a)$, $Q=\zeta^2x_nx_l/r^2$, $q^cY_c=r^{-1}\zeta(x_n\phi_l+x_l\phi_n)$, and $|Y|_g^2=-2\Rea(\bar\phi_l\phi_n)+|\phi_m|^2+|\phi_{\bar m}|^2$ (with the common factors removed), we have
\[
-r\,J(n)=x_n\Bigl(|Y|_g^2+\frac{3|x_n\phi_l+x_l\phi_n|^2}{8x_nx_l}\Bigr)+\Rea\bigl((x_n\bar\phi_l+x_l\bar\phi_n)\phi_n\bigr)
\]
and $\mathsf S$ represents twice this, namely the quadratic form
\begin{equation}\label{eq:Sform}
\frac{3x_n^2}{4x_l}|\phi_l|^2-\frac{x_n}2\Rea(\bar\phi_l\phi_n)+\frac{11x_l}4|\phi_n|^2+2x_n(|\phi_m|^2+|\phi_{\bar m}|^2).
\end{equation}
The determinant of the $(\phi_l,\phi_n)$ part is $2x_n^2$, so this form is positive definite. If $|Z|$ is small, then $x_m$ is also small, so it is still positive definite. We prove \ref{it:A2}. The matrix $\mathsf S$ depends on $(\sigma,X)$ and $Z$ only through $x_n,x_l,x_m$. Since $\nabla_ln=\nabla_lm=\nabla_ll=0$, it follows from \eqref{eq:qcomp} that
\[
\mathsf Lx_n=x_n-r^2(\nabla_lq)(n),\quad\mathsf Lx_l=3x_l-r^2\zeta^{-2}(\nabla_lq)(l),\quad\mathsf Lx_m=2x_m+r^2\zeta^{-1}(\nabla_lq)(m).
\]
The right-hand sides are smooth functions of $Z$ and $(\sigma,X)$, and when $Z=0$ they are equal to $\mathsf Lx_n$, $\mathsf Lx_l$, $\mathsf Lx_m=0$ of the spherically symmetric comparison solution; hence they are $O(\zeta)$. Therefore \ref{it:A2} holds.

\emph{Terms containing no derivatives: counting the powers.} Into each of \eqref{eq:transport}, \eqref{eq:bianchi}, the second equation of \eqref{II:eq:ricq}, and \eqref{eq:Feq} we substitute $w=w_{\rm b}+w'$, expand, and eliminate $\nabla_lq$. Since the spherically symmetric comparison solution satisfies the same equations, the terms not containing $w'$ cancel. For all the remaining terms we count the powers of $\zeta$ using \eqref{II:eq:pexp} and \ref{it:S1}, \ref{it:S2}. The matrices by which the fluid equations are multiplied for symmetrization are smooth functions of $x_n,x_l,x_m$, so they do not affect the count of powers. The result is as follows.
\begin{enumerate}[label=(\alph*),nosep]
\item Each individual term, viewed in the equations for the components of $Z$, is either a term bounded by $\zeta^\varkappa$ times a smooth function (which is put into $\mathsf F_1$) or a term carrying no power of $\zeta$. The latter are divided into those that are linear in $Z$ (put into $\mathsf B$) and those of degree two or higher (put into $\mathsf F_2$).
\item In the linear terms carrying no power of $\zeta$, only components of the same group, or of groups preceding it in the order of \eqref{eq:groups}, appear.
\item In the first equations of \eqref{eq:bianchi} with $j=0,1,2$ there are no terms carrying no power of $\zeta$, either linear or of degree two or higher. In the other rows of the first group, the only such term of degree two or higher is $\varrho_0'\psi_4$.
\end{enumerate}
For the first group, we verify (a) and (c) below by hand from \eqref{eq:bianchiW}. The program \texttt{near\_light\_cone/structure.py} accompanying this paper counts the powers of $\zeta$, as affine expressions in $\varkappa$ and without rounding errors, in all the terms obtained before the elimination of $\nabla_lq$ (2308 in number). Of these terms, 634 contain derivatives of $w'$ and belong to the derivative terms treated above. For the remaining 1674 terms, (a), (b), (c) were verified by this computation and by the elimination of $\nabla_lq$ explained in Section~\ref{subsec:ncstruct} of Appendix~\ref{app:nearcone}. This computation is part of the proof. From (a), (b), (c) follow \ref{it:A4} and the part of \ref{it:A3} concerning the order of the groups entering $\mathsf B$.

Here the differences of $\psi_1,\psi_2,\psi_3$ have both forms in \eqref{eq:pairs}. In the rows made from the second equation of \eqref{eq:bianchi}, the linear terms in the difference to which the row belongs are expressed by the component of the second form; in all the other terms containing no derivatives of $w'$, these differences are expressed by the components of the first form.

\emph{The terms of the first group.} By \eqref{II:eq:pexp}, the differences of $\psi_4,\gamma_+,\gamma_-,\mu_{-1},U,p_1$ are allowed to be as large as $\zeta^{-(1-\varkappa)}$, and the difference of $\psi_3$ as large as $\zeta^{-(1/2-\varkappa)}$.

The first equations with $j=0,1,2$ are multiplied by $\zeta$. In $\mathsf W_0,\mathsf W_1,\mathsf W_2$ and in $U\mathsf L\psi_j$, $\bar p_1\eth\psi_j$, $p_1\bar\eth\psi_j$ coming from \eqref{II:eq:frame}, each individual term contains at most one of $\psi_4,\gamma_+,\gamma_-,\mu_{-1},U,p_1$, and there is no product of one of these with $\psi_3$. Therefore the size of the terms containing $w'$ is $\zeta\cdot\zeta^{-(1-\varkappa)}=\zeta^\varkappa$ if a difference of one of these quantities enters, $\zeta^{1/2+\varkappa}$ if the difference of $\psi_3$ enters, and at most $\zeta$ otherwise.

The first equation with $j=3$ is multiplied by $\zeta^{3/2-\varkappa}$, and the largest terms are $U\psi_3$, $\gamma_\pm\psi_3$, and the like, of size $\zeta^{3/2-\varkappa}\zeta^{-(1-\varkappa)}\zeta^{-(1/2-\varkappa)}=\zeta^\varkappa$, and $\zeta^{-1}\varphi_{\bar mn}x_n$, of size $\zeta^{1/2-\varkappa}\le\zeta^\varkappa$.

In the second equations, $\mathsf W'_1$, $\mathsf W'_2$, $\mathsf W'_3$ are multiplied by $\zeta^{1/2}$, and $\mathsf W'_4$ by $\zeta^{1-\varkappa}$. The sizes of the terms other than $(2+4\varrho_0)\psi_1$, $(2+3\varrho_0)\psi_2$, $(2+2\varrho_0)\psi_3$, $(2+\varrho_0)\psi_4$ are at most $\zeta^{1/2}$. From these four terms come diagonal linear terms determined by $\varrho_{0,\rm b}=-1+O(\zeta)$, the term $\varrho_0'\psi_4'$, and terms bounded by $\zeta^\varkappa$ times a smooth function.

\emph{Decay rates.} We prove the remaining part of \ref{it:A3}. The linear terms within the same group at $\zeta=0$ are as follows. The decay rate of the component $(r/r_0)^{-2\varkappa}\zeta^pw'$ of $Z$ is $A_w+2\varkappa+p$ when $\mathsf Lw'=-A_ww'$.
\begin{center}\small
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{}}
\toprule
Component & $A_w$ & Decay rate\\
\midrule
$\varrho_0,\varrho_2,p_0$ & $1$ & $1+2\varkappa$\\
$\varrho_1,\beta,\mu_0,\mu_{-2},p_+,p_-$ & $0$ & $2\varkappa$\\
$\gamma_+,\gamma_-,\mu_{-1},p_1$ & $-1$ & $\varkappa$\\
$U$ & $0$ & $1+\varkappa$\\
$x_n,x_l,x_m$, $\varphi_{nb}$ & $0$ & $2\varkappa$\\
$\psi_1,\psi_2,\psi_3,\psi_4$ of the second form in \eqref{eq:pairs} & $2,1,0,-1$ & $\frac52+2\varkappa,\ \frac32+2\varkappa,\ \frac12+2\varkappa,\ \varkappa$\\
$\psi_0,\psi_1,\psi_2,\psi_3$ of the first form in \eqref{eq:pairs} & (equations in the $n$ direction) & $0,\ 0,\ 0,\ \frac12-\varkappa$\\
\bottomrule
\end{tabular}
\end{center}
For $\varphi_{mb}$ in the ninth group, the linear terms within the same group are determined by
\[
\mathsf L\varphi_{ml}=-\tfrac32\varphi_{ml}+\tfrac{x_l}{x_n}\varphi_{mn},\quad\mathsf L\varphi_{mn}=-\tfrac12\varphi_{mn},\quad\mathsf L\varphi_{mm}=-\tfrac12\varphi_{mm},\quad\mathsf L\varphi_{m\bar m}=-\tfrac32\varphi_{m\bar m}
\]
($\varphi_{\bar mb}$ is its complex conjugate). After multiplication by the matrix of \eqref{eq:Sform}, the quadratic form of the $(\varphi_{ml},\varphi_{mn})$ part becomes $\frac{9x_n^2}{8x_l}|\phi_l|^2-\frac{5x_n}4\Rea(\bar\phi_l\phi_n)+\frac{13x_l}8|\phi_n|^2$, which is positive definite. In the eighth and tenth groups, the only linear term within the same group is $2\varkappa\mathsf S$, which comes from the weight $(r/r_0)^{-2\varkappa}$. In the ninth and the tenth groups we have used that, for the spherically symmetric comparison solution, $\varphi_{m\bar m}=\varphi_{\bar mm}=x_n$ at $\zeta=0$. Indeed, since $q$ has no components in the directions of $m,\bar m$, we have $(\nabla_mq)(\bar m)=-q(\nabla_m\bar m)$, which gives $\varphi_{m\bar m}=-\varrho_0x_n+\zeta^2\mu_0x_l$ (see \eqref{eq:bgform}), and $\varrho_0=-1$ at $\zeta=0$. This proves \ref{it:A3} and \ref{it:A4}.

\emph{The boundary conditions and (ii).} The matrices $\sfA^\sigma$, $\sfA^X$ are the components, in the $d\sigma$ and $dX$ directions, of the derivative terms of the equations. Hence, for a function $\phi(\sigma,X)$, the matrix $\pa_\sigma\phi\,\sfA^\sigma+\pa_X\phi\,\sfA^X$ is a linear combination of the matrices \eqref{eq:pairmat} in the first group, is $\mathsf L\phi$ in the second to the seventh groups, and, for the fluid, is the matrix representing $2J^a\pa_a\phi$ up to a positive common factor.

First, let $\phi=\sigma-X=-\log\sfd$. Since $\mathsf L\phi=0$, $r\,m(\phi)=0$, and $r\,n(\phi)=\zeta^{-1}>0$, the one-form $d\phi$ is null, and the hypersurfaces $\{\sfd\text{ is constant}\}$ are null. The matrix $\sfA^\sigma-\sfA^X$ is the diagonal matrix with diagonal entries $1,0$ in the first group, is 0 in the second to the seventh groups, and is positive definite for the fluid by Lemma~\ref{lem:fluidsym}. Hence $\sfA^\sigma-\sfA^X\ge0$, and, since $X_{\rm in}'=1$, the condition of \ref{it:A5} at $X=X_{\rm in}$ follows. Since $\phi$ does not decrease toward the future, the range $X\ge X_{\rm in}$ lies on the past side of the hypersurface $X=X_{\rm in}$.

Next, let $\phi=X-\frac1\varkappa\zeta^\varkappa$. We have $d\phi=dX+\zeta^\varkappa d\sigma$, $\mathsf L\phi=1+\zeta^\varkappa$, $r\,n(\phi)=U(1+\zeta^\varkappa)+\zeta^{\varkappa-1}$, and $r\,m(\phi)=p_0(1+\zeta^\varkappa)$. Since $|U|\le C+C|Z|\zeta^{\varkappa-1}$ and $|p_0|\le C|Z|$, if $\zeta$ and $|Z|$ are small, then $r\,n(\phi)\ge\frac12\zeta^{\varkappa-1}$, and $|r\,m(\phi)|^2$ is smaller than the product of $\mathsf L\phi$ and $r\,n(\phi)$. Hence $d\phi$ is timelike, and $\phi$ increases along future-directed causal curves. Since $X_{\rm out}'=-\zeta^\varkappa$, $\phi$ is constant on the hypersurface $X=X_{\rm out}(\sigma)$, this hypersurface is spacelike, and the range $X\le X_{\rm out}$ lies on its past side. The condition of \ref{it:A5} at $X=X_{\rm out}$ is $\sfA^X+\zeta^\varkappa\sfA^\sigma\ge0$. This is obvious in the second to the seventh groups, and for the fluid it follows from Lemma~\ref{lem:fluidsym}. In the first group, by \eqref{eq:pairmat}, the diagonal entries of $\sfA^X+\zeta^\varkappa\sfA^\sigma$ are $\zeta^\varkappa+\zeta U(1+\zeta^\varkappa)\ge\frac12\zeta^\varkappa$ and $1+\zeta^\varkappa$, and the absolute value of the off-diagonal entries is $\zeta^{1/2}|p_0|(1+\zeta^\varkappa)$; hence, if $\zeta$ is small, the determinant is positive and the matrix is positive definite.

Finally, let $\phi=\sigma$. We have $\mathsf L\sigma=1$, $r\,n(\sigma)=\zeta^{-1}(1+\zeta U)$, and $r\,m(\sigma)=p_0$. Since $|\zeta U|\le C\zeta+C|Z|\zeta^\varkappa$, if $\zeta$ and $|Z|$ are small, then $1+\zeta U\ge\frac12$ and $|p_0|^2<\zeta^{-1}(1+\zeta U)$. Hence $d\sigma$ is timelike, and $\sigma$ increases along future-directed causal curves.
\end{proof}

The factor $(r/r_0)^{2\varkappa}$ in the weights expresses that the differences decrease as $r\to0$, and this prevents the differences from piling up over a long range of $\log r$. The smaller $\varkappa$ is taken, the weaker the decay that needs to be assumed for the initial values, but the rates in \ref{it:A3} also become smaller. It is essential that $\varkappa>0$.

\section{The spherically symmetric comparison solutions}\label{sec:bg}

In this section we collect the properties of the spherically symmetric solutions with which $M$ is compared. There are two such solutions.
\begin{itemize}[nosep]
\item The part of $\cU[z_0]$ where $|z|\le\bar z$. Here $\cU[z_0]$ denotes the solution of \eqref{II:eq:family} when $z_0\ne0$, and the self-similar solution when $z_0=0$. We have $z:=z_0e^{\lambda_1s}$, $s:=-\log(-t)$, and $\bar z$ is a small number determined in this section. This part is used outside the central region, regardless of the sign of $\hat\cc(\sd')$.
\item The whole of the solution $\cU_-:=\cU[-3]$, which turns around to expansion. It is used when $\hat\cc(\sd')<0$, for comparison from the time when the central region begins to leave the neighborhood of the self-similar solution onward. This includes the time when the density is largest, the expansion after it, and the region out to future null infinity.
\end{itemize}

Two facts are used in later sections. First, near future null infinity both solutions satisfy the conditions \ref{it:S1}, \ref{it:S2} of Section~\ref{subsec:nearcone} (Lemma~\ref{lem:bg}, Lemma~\ref{lem:bgS}). These are the conditions assumed on the comparison solution when the solution is extended to the vicinity of the null hypersurface in Section~\ref{sec:near}. Second, in the far future $\cU_-$ is close to a thin fluid expanding in a flat spacetime, and, when the unit of length is taken large, its deviation from the flat values becomes small (Lemma~\ref{lem:bgflat}). This is used when the solution inside the light cone is studied as a deviation from flat spacetime.

The statements about $\cU_-$ are derived from the fact that $\cU_-$, viewed with the metric multiplied by $f^2$, extends smoothly across future null infinity and the end point of the far future. This fact is proved in Appendix~\ref{app:confscri} with the use of a computer. Lengths in $\cU_-$ are measured in the unit of $\cU_-$ (in Section~\ref{subsec:bgflat}, in $K_1$ times this unit), and lengths in $\cU[z_0]$ in the unit in which \eqref{II:eq:family} is written (Section~\ref{subsec:units}).

\subsection{The outer variables and the radial null geodesics}\label{subsec:cmp}
In this subsection we study $\cU[z_0]$ away from the center, and see that it is close to the self-similar solution and how the radial null geodesics travel.

\emph{The outer variables.} We use the coordinates $(t,R)$ of \eqref{I:eq:metric} and set $y=R/t^2$. Then $f=e^sH(z,y)$ and $V=V(z,y)$. In the range where $y$ is large we use
\begin{equation}\label{eq:outvar}
\tau:=\frac1y=\frac{t^2}R,\qquad\sw:=y\,H(z,y),\qquad\sv:=\frac{V(z,y)}y,\qquad\sN:=\frac M{t^2},\qquad\sG:=(\tau^2+\sv^2-2\sN\tau^3)^{1/2}.
\end{equation}
Here $M$ is the mass in \eqref{eq:MGamma}; from here to the end of this section, $M$ denotes this mass, not the maximal development. The choice \eqref{eq:outvar} amounts to using the variables \eqref{I:eq:outvar} of Section~\ref{subsec:outvar} with $\bar f(R)=R^{-1/2}$, that is, $p=\frac12$, $\kappa=1$, $\Rc(t)=t^2$ (here $X=-2s$, $\eta=\tau$). Therefore
\[
f=e^s\tau\,\sw,\qquad V=\frac\sv\tau,\qquad\Gamma=\frac\sG\tau,\qquad R=\frac{e^{-2s}}\tau,\qquad\frac MR=\sN\tau.
\]
If we write $\pa_s$ for the derivative in $s$ with $\tau$ fixed, the equations \eqref{I:eq:outer} become
\begin{equation}\label{eq:outer}
\begin{aligned}
\pa_s\log\sw-\Bigl(2\tau+\frac\sv\sw\Bigr)\pa_\tau\log\sw-\frac1{3\sw}\pa_\tau\sv&=1,\qquad\pa_\tau\sN=-\sw^4,\\
\pa_s\sv-\Bigl(2\tau+\frac\sv\sw\Bigr)\pa_\tau\sv-\frac{\sG^2}\sw\pa_\tau\log\sw&=-2\sv+\frac1\sw\Bigl(\tau-3\sN\tau^2-\frac{\sw^4\tau^3}3\Bigr).
\end{aligned}
\end{equation}
The value $\tau=0$ corresponds to the limit $R\to\infty$ with $t$ fixed, and the equations have no singularity there either.

\emph{The fluid direction and the radial direction.} For the metric $f^2g$, obtained by multiplying the metric $g$ of the spherically symmetric solution by $f^2$, let $D$ be the unit vector in the direction of the fluid, and let $e$ be the outward radial unit vector orthogonal to it. By \eqref{I:eq:metric},
\begin{equation}\label{eq:bgDe}
D=\frac1f\,\mathsf u=\pa_t+\frac Vf\,\pa_R,\qquad e=\frac\Gamma f\,\pa_R
\end{equation}
($\pa_t$ is the derivative with $R$ fixed). The vectors $D\pm e$ are future-directed null vectors with $(D\pm e)t=1$, and the integral curves of $D+e$ and $D-e$ are the outgoing and ingoing radial null geodesics, respectively. We further set
\begin{equation}\label{eq:bgE}
\ell_\pm:=f(D\pm e)=\mathsf u\pm\Gamma\pa_R,\qquad\hR:=fR,\qquad\mathsf E:=f\,\ell_+(R)=f(V+\Gamma).
\end{equation}
Then $g(\ell_+,\ell_-)=-2$, $\ell_\pm(R)=V\pm\Gamma$, and $\ell_+(R)\,\ell_-(R)=-(1-2M/R)$. In the outer variables,
\begin{equation}\label{eq:outDe}
D\pm e=e^s\Bigl\{\pa_s-\Bigl(2\tau+\frac{\sv\pm\sG}\sw\Bigr)\pa_\tau\Bigr\},\qquad\hR=e^{-s}\sw,\qquad\mathsf E=e^s\,\sw(\sv+\sG).
\end{equation}

The next lemma expresses that, outside the past light cone $y=\Yc$ of the self-similar solution, the flow moves outward faster than light, however far one goes (here $a=P/\Gb$ is the speed of the flow as seen in the coordinates $(s,y)$, divided by the speed of light).

\begin{lemma}\label{lem:aone}
In the self-similar solution, $a(y)>1$ and $H'(y)<0$ for all $y>\Yc$.
\end{lemma}
\begin{proof}
We use $\varphi=H'/H$, $P=2yH+V$, $Q=3H+2V/y-\frac23H^3$, and $\Gb$ of \eqref{I:eq:pfun}. From \eqref{eq:Mbar} and \eqref{eq:prof} we obtain
\[
(\Gb^2-3P^2)\varphi=PQ,\qquad\frac{dP}{dy}=-H-\frac{2V}y+(2yH-3P)\varphi,\qquad\frac{d\Gb^2}{dy}=-2V(Q+3P\varphi).
\]
At a point where $P>0$ and $a=1$, we have $P^2=\Gb^2$, so that the first equation gives $\varphi=-Q/(2P)$, and
\[
\frac{dP^2}{dy}=-2PH-\frac{4PV}y-2yHQ+3PQ,\qquad\frac{d\Gb^2}{dy}=VQ.
\]
Taking the difference and using $2yH+V=P$ and the definition of $Q$, we obtain, at this point,
\begin{equation}\label{eq:aone}
y\,\frac d{dy}\bigl(P^2-\Gb^2\bigr)=yP\Bigl(2Q-2H-\frac{4V}y\Bigr)=4yHP\Bigl(1-\frac{H^2}3\Bigr).
\end{equation}

By Proposition~\ref{prop:profile}(i) we have $a'(\Yc)>0$, so $a>1$ immediately to the right of $\Yc$. Suppose that there is $y_2>\Yc$ with $a(y_2)=1$, and take the smallest one. On $[\Yc,y_2]$ we have $P\ge\Gb>0$, so $\Gb^2-3P^2<0$. Moreover, $V>0$ by Proposition~\ref{I:prop:profile}(iii), so $Q>0$ as long as $H<\sqrt3$, and then $\varphi<0$, that is, $H$ is decreasing. Since $H(\Yc)<1$ (\chkA), we have $H<1$ on the whole of $[\Yc,y_2]$. Then the right-hand side of \eqref{eq:aone} is positive at $y=y_2$. On the other hand, $P^2-\Gb^2$ is positive to the left of $y_2$ and is 0 at $y_2$, so its derivative at $y_2$ is at most 0. This is a contradiction. Hence $a>1$ on the whole range $y>\Yc$, and, for the same reason, $\varphi<0$.
\end{proof}
The speeds of radial light as seen in the coordinates $(s,y)$ are $(P\pm\Gb)/H$, so in the part $y>\Yc$ of the self-similar solution, $y$ increases toward the future along both the outgoing and the ingoing null geodesics. The next lemma states that, if $|z|$ is small, the same holds in the part $y\ge0.21$ of $\cU[z_0]$, and gives the size of the difference of the solution there from the self-similar solution.

\begin{lemma}\label{lem:cmp}
There are $\bar z\in(0,1)$, $c>0$, and $C_k$ for each $k\ge0$, such that the following hold for all $z_0$ with $|z_0|\le\bar z$.
\begin{enumerate}[label=(\roman*),nosep]
\item $\cU[z_0]$ extends, as a smooth solution of \eqref{I:eq:red}, to all $s$ with $|z|\le\bar z$ and to all $y\ge0$.
\item For $0<\tau\le1/0.21$, $(\sw,\sv,\sN)$ are functions of $(z,\tau)$ that, as functions of $(s,\tau)$, are smooth up to and including $\tau=0$, and their differences from those of the self-similar solution are at most $C_k|z|$, even after up to $k$ differentiations by $z\pa_z$ and $\pa_\tau$. There $\sw,\sv,\sG\ge c$ and $1-2\sN\tau\ge\frac12$.
\item In the range of (ii), the outgoing and ingoing radial null geodesics satisfy
\begin{equation}\label{eq:outrays}
\frac{d\tau}{ds}=-c_+,\quad c_+:=2\tau+\frac{\sv+\sG}\sw\ge c;\qquad\frac{d\tau}{ds}=-\tau\,c_-,\quad c_-:=2-\frac{\tau(1-2\sN\tau)}{\sw(\sG+\sv)}\ge c.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The equations of the null geodesics.} By \eqref{eq:outDe}, along the null geodesics $d\tau/ds=-\{2\tau+(\sv\pm\sG)/\sw\}$. For the ingoing null geodesics we substitute $\sv-\sG=-\tau^2(1-2\sN\tau)/(\sG+\sv)$, which is obtained from $\sG^2-\sv^2=\tau^2(1-2\sN\tau)$. These are the same equations as \eqref{eq:rays}.

\emph{The self-similar solution.} Let $z_0=0$. By \eqref{eq:Mbar}, $\sN$ is equal to $\tau\sw^4+\frac23\sw^3\sv$. By Proposition~\ref{I:prop:profile}(iii), (iv), $\sw,\sv,\sN$ are smooth for $0\le\tau\le1/0.0704$, $\sw,\sv>0$, $1-2\sN\tau\ge0.5223$, $\sG^2=\sv^2+\tau^2(1-2\sN\tau)>0$, and
\begin{equation}\label{eq:outhyp}
2\tau\sw+\sv>0,\qquad(2\tau\sw+\sv)^2-\tfrac13\sG^2>0.
\end{equation}
For $\tau>0$ the second inequality follows from the fact that its left-hand side is equal to $(P^2-\frac13\Gb^2)/y^2$ and from Proposition~\ref{I:prop:profile}(ii) (note that $1/\tau\ge0.0704>\Ys$), and for $\tau=0$ it follows from the fact that the left-hand side is equal to $\frac23\sv^2$. By Lemma~\ref{lem:aone}, for $y\ge0.21$, $y$ increases along the ingoing null geodesics, so $c_->0$, and at $\tau=0$ we have $c_-=2$. Hence $c_\pm$ are bounded below by a positive number on $0\le\tau\le1/0.21$.

\emph{The part $y\le0.25$.} Let $z_0\ne0$. Since $\cU[z_0]$ is the solution of Lemma~\ref{lem:smallamp} with the time $s$ shifted, we use that lemma with $Y'=0.25$: if $\bar z$ is small, then $\cU[z_0]$ is smooth for $|z|\le\bar z$, $y\le0.25$, and the estimate for the difference in (ii) holds.

\emph{The part $\tau\le4.5$.} The inequalities \eqref{eq:outhyp} are the case $p=\frac12$ of \eqref{eq:hyp}. Hence, in the range where \eqref{eq:outhyp} holds, multiplying the first equation of \eqref{eq:outer} by $3\sG^2$ turns the system, as in \eqref{eq:symm}, into a symmetric hyperbolic system whose time direction is the direction of decreasing $\tau$. Its characteristics are the lines of constant $s$ and the sound characteristics $d\tau/ds=-\{2\tau+(\sv\pm\sG/\sqrt3)/\sw\}$. On the sound characteristics, by \eqref{eq:outhyp}, the right-hand side is negative and its absolute value is bounded below by a positive constant. Therefore, when $\tau$ decreases along a characteristic, $s$ either stays unchanged or increases by at most a constant multiple of the amount by which $\tau$ decreases. Consequently the solution at a point $(s_1,\tau)$, $0\le\tau\le4.5$, is determined solely by the values on the part $s_1-C\le s\le s_1$ of the line $\tau=4.5$.

On the line $\tau=4.5$ we have $y=1/4.5<0.25$, so, by the preceding step, the difference between the values of the solution and those of the self-similar solution, including the derivatives of all orders, is at most $C_k|z_0|e^{\lambda_1s}$. Since \eqref{eq:outer} does not contain $s$ explicitly and the self-similar solution does not depend on $s$, the difference of the two solutions satisfies a linear symmetric hyperbolic system whose coefficients are smooth functions of $\tau$ and of the two solutions, and the energy estimate for it on the region just described \cite{Kato,Majda} holds with constants independent of $s_1$. Therefore, if $\bar z$ is taken small, the solution exists on the whole of $|z|\le\bar z$, $0\le\tau\le4.5$, and its difference from the self-similar solution, including the derivatives of all orders, is at most $C_k|z|$ (the condition on $\bar z$ for the solution to exist is determined by derivatives of low order only, so $\bar z$ does not depend on $k$). Since $\pa_s$ with $\tau$ fixed is equal to $\lambda_1z\pa_z$, this is the estimate for the difference in (ii). For $4\le\tau\le4.5$, this solution is equal to the solution of the preceding step by uniqueness. Moreover, since $\pa_\tau\sN=-\sw^4$ and $\sN$ is the mass divided by $t^2$ on $\tau=4.5$, $M=t^2\sN$ is the integral in \eqref{eq:MGamma} on the extended range as well, and the extended functions satisfy \eqref{I:eq:red}. The remaining inequalities follow by continuity from the case $z_0=0$.
\end{proof}

\subsection{The solution $\cU_-$ which turns around to expansion}\label{subsec:usefamily}
By \eqref{II:eq:Ushift}, all the $\cU[z_0]$ with $z_0<0$ are obtained from one spacetime by changing the unit of length. We therefore take the one with $z_0=-3$ as a representative, denote it by $\cU_-$, and write $g_-$ and $\bw_-=-dt$ for its metric and for the one-form representing the fluid. In $\cU_-$ we have $z=-3e^{\lambda_1s}$, and the time at which $z=-3$ is $t=-1$ ($s=0$). The value $z=-3$ is the end of the range studied in Proposition~\ref{prop:family}. After the time $-1$, in the range studied in (iii) of that proposition, the fluid is expanding, and the density decreases along every particle of the fluid.

\subsection{Future null infinity and the end point of the far future}\label{subsec:bgconf}
In this subsection we summarize what is proved about $\cU_-$ in Appendix~\ref{app:confscri}, and show that $(t,R)$ can be used as coordinates on the whole of $\cU_-$. In the appendix, instead of the area radius $R$, we use a coordinate $\vartheta$ that is constant on each particle of the fluid (\eqref{eq:csvartheta}). The set of all points of $\cU_-$ is
\[
\cQ_-:=\{(t,\vartheta\,\omega):\ t<T_*,\ 0\le\vartheta<\vartheta_\Scri(t),\ \omega\in\Sph^2\}.
\]
Here $T_*$ is a number satisfying $-0.401298<T_*<-0.401173$. With $\hR=fR$ and $X:=\hR/\vartheta$ (a notation used only within this section, unrelated to $X=\log r$ of the other sections; $X$ is a positive function), we have
\[
\gcf:=f^2g_-=-dt^2+X^{-4}d\vartheta^2+\hR^2d\Omega^2,\qquad D=\pa_t|_\vartheta,\qquad e=X^2\pa_\vartheta.
\]
Here $D$ and $e$ are, as in \eqref{eq:bgDe}, the unit vectors for $\gcf$ in the fluid direction and in the radial direction. By Proposition~\ref{prop:confscri} and Proposition~\ref{prop:confscripast}, the following hold.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{it:bga} $\gcf$, $t$, $f$ extend smoothly from $\cQ_-$, across future null infinity $\Scri=\{\vartheta=\vartheta_\Scri(t),\ t<T_*\}$ and its end point $i^+=(T_*,0)$, to an open set in $\R\times\R^3$. There $\gcf$ is a smooth Lorentzian metric. $\Scri$ is a hypersurface formed by ingoing null geodesics for $\gcf$.
\item\label{it:bgb} We have $f>0$ on $\cQ_-$, and $f=0$ on $\Scri$ and at $i^+$. On $\Scri$, $\hR>0$ and $Df=ef<0$. At $i^+$, the first derivatives of $f$ are 0, $D^2f=-e^2f=:F_2>0$, and $D(ef)=0$.
\item\label{it:bgc} $D^3f=0$ at $i^+$. Indeed, at $\vartheta=0$, \eqref{eq:csE} gives $D^2f=fk+\frac43f^3-g_1$ and $Dg_1=fB_1$ (here $g_1$ and $B_1$ are the values of $ef/\vartheta$ and $B/\vartheta$ in the limit $\vartheta\to0$, and $k$ and $B$ are functions of Appendix~\ref{app:confscri}, all smooth near $i^+$). It suffices to differentiate the first equation by $D$ and use $f=Df=0$ at $i^+$.
\item\label{it:bgd} The behavior is also uniform as $t\to-\infty$, in the following sense. Also for $\cU_-$, for $t\le-1$ ($-3\le z<0$) we use the outer variables of \eqref{eq:outvar}. $\Scri$ corresponds to $\tau=0$. There is $\tau_1>0$ such that, for $-3\le z<0$, $0\le\tau\le\tau_1$, the quantities $\sw,\sv,\sN$ are smooth functions of $(z,\tau)$ whose derivatives of any order by $z\pa_z$ and $\pa_\tau$ are bounded and extend continuously to $z=0$, and $\sw,\sv,\sG$ are bounded below by a positive constant. Indeed, in the notation of Appendix~\ref{app:confscri}, $\tau=F/(\chi X)$ (Remark~\ref{rem:cspasttau}). Since $F$ is continuous and positive on the compact set $-3\le z\le0$, $0\le\chi\le0.43$ (Proposition~\ref{prop:confscripast}(ii), (iii)), $\tau$ is bounded below there by a positive number independent of $z$. Hence, if $\tau_1$ is small, the range $0\le\tau\le\tau_1$ lies in $0.43\le\chi\le\chi_\Scri(z)$, where the statements of Remark~\ref{rem:cspasttau} hold and $\sw=\chi X\ge0.43\times0.58$, $\sG=cF-g\ge2.11$. At $\tau=0$ we have $\sv=-p\ge2.23$, so if $\tau_1$ is small, $\sv$ is also bounded below by a positive constant.
\end{enumerate}

\begin{lemma}\label{lem:bgmono}
At points of $\cQ_-$ other than the center, $\ell_+(R)>0$ and $\ell_-(R)<0$. Hence $eR>0$ and $1-2M/R=-\ell_+(R)\,\ell_-(R)>0$ there, and $R$ is strictly increasing in $\vartheta$ on the hypersurfaces $t=$ const. In particular, $(t,R)$ can be used as coordinates on $\cQ_-$.
\end{lemma}
\begin{proof}
Let $\lambda$ be an affine parameter of a radial null geodesic, and let $\mathsf l$ be its tangent vector. By \eqref{II:eq:ricq}, $\Ric(\mathsf l,\mathsf l)=2q(\mathsf l)^2\ge0$, so the Raychaudhuri equation in spherical symmetry,
\begin{equation}\label{eq:raych}
\frac{d^2R}{d\lambda^2}=-\frac R2\,\Ric(\mathsf l,\mathsf l)
\end{equation}
shows that $dR/d\lambda$ does not increase toward the future.

\emph{Outgoing null geodesics.} On an outgoing null geodesic, $d\vartheta/dt=X^2>0$. Since $\vartheta_\Scri(t)\to0$ as $t\to T_*$, the geodesic reaches $\Scri$ before $T_*$, and there $R=\hR/f\to\infty$. If $dR/d\lambda\le0$ at some point, then $R$ does not increase beyond it, which contradicts this. Hence $\ell_+(R)>0$.

\emph{Ingoing null geodesics.} If $dR/d\lambda\ge0$ at some point, then $dR/d\lambda\ge0$ at all points to its past, so $R$ does not increase when we follow the geodesic into the past. However, when an ingoing null geodesic is followed into the past, $\vartheta$ increases, so it does not arrive at the center, and it does not intersect $\Scri$, which consists of ingoing null geodesics, either. Hence $t\to-\infty$. For $t\le-1$, the quantity $\chi:=\vartheta/(-t)$ satisfies $d\chi/ds=\chi-X^2$ on this geodesic, and $X\ge0.58$ by Proposition~\ref{prop:confscripast}(i), so $d\chi/ds\le0.33-0.58^2<0$ where $\chi\le0.33$. Hence $\chi\ge0.33$ sufficiently far in the past. Since $e^{-s}f$ is bounded (Proposition~\ref{prop:confscripast}(ii)), $R=\hR/f=t^2\chi X/(e^{-s}f)$ becomes arbitrarily large as $t\to-\infty$. This is a contradiction. Hence $\ell_-(R)<0$.

Since $eR=\{\ell_+(R)-\ell_-(R)\}/(2f)$, the remaining statements follow.
\end{proof}
By this lemma, the solution extended in Appendix~\ref{app:confscri} using the coordinates $(t,\vartheta)$ is an extension of the solution of the equations \eqref{I:eq:red} in the coordinates $(t,R)$, and, with $\Gamma=f\,eR>0$, the formulas from \eqref{eq:bgDe} to \eqref{eq:outDe} hold for $\cU_-$ as well.

\subsection{The labels of the outgoing null geodesics and coordinates along them}\label{subsec:bglabel}
In this subsection we assign a label $u$ to each outgoing radial null geodesic of a spherically symmetric solution, fix a parameter $r$ along it, and construct the coordinates and frame of Section~\ref{subsec:nu}. We use the notation of \eqref{eq:bgDe}, \eqref{eq:bgE} and consider spherically symmetric solutions with the following two properties.
\begin{enumerate}[label=(n\arabic*),nosep]
\item\label{it:n1} $f^2g$, $t$, $f$, $M$ are smooth up to and including the hypersurface $\Scri$ where $f=0$ (future null infinity). On $\Scri$ we have $\hR>0$ and $Df=ef<0$.
\item\label{it:n2} All the outgoing radial null geodesics in the range under consideration reach $\Scri$. On them $\ell_+(R)>0$.
\end{enumerate}
The two comparison solutions have these properties in the following ranges.
\begin{itemize}[nosep]
\item \emph{$\cU_-$.} We consider the whole solution. Property \ref{it:n1} follows from \ref{it:bga}, \ref{it:bgb} of Section~\ref{subsec:bgconf} and the fact that, using the function $\nu$ of Appendix~\ref{app:confscri}, one can write $M=\hR^3(\frac f3-\nu)$. Property \ref{it:n2} follows from Lemma~\ref{lem:bgmono} and its proof.
\item \emph{$\cU[z_0]$ ($|z_0|\le\bar z$).} We consider the part $\tau\le1/0.21$ and set $\Scri:=\{\tau=0\}$. By Lemma~\ref{lem:cmp} and \eqref{eq:outDe}, the functions in \ref{it:n1} are smooth up to and including $\tau=0$. At $\tau=0$ we have $\sG=\sv$, so $\hR=e^{-s}\sw>0$ and $Df=ef=-e^{2s}\sv<0$. By \eqref{eq:outrays}, an outgoing null geodesic reaches $\Scri$ when $s$ reaches a finite value $s_\infty$. We consider only those among them with $|z_\infty|\le\bar z$, where $z_\infty:=z_0e^{\lambda_1s_\infty}$. On them $\ell_+(R)=(\sv+\sG)/\tau>0$.
\end{itemize}
In Section~\ref{subsec:farconst} we also apply the definitions and lemmas of this subsection to the part of the reference solution (the maximal development of $\sd_{\rm r}$) to the future of $\Sigma$.

From $\mathsf E=f^2(D+e)R$ and $\hR=fR$ we have
\[
\mathsf E=f\,(D+e)\hR-\hR\,(D+e)f
\]
so $\mathsf E$ is smooth up to and including $\Scri$, and $\mathsf E=2\hR|Df|>0$ on $\Scri$. Moreover, since $(D-e)f=0$ on $\Scri$, the vector field $D-e$ is tangent to $\Scri$.

\emph{Labels.} Let $t_\infty$ be the time at which an outgoing null geodesic reaches $\Scri$, and set $s_\infty:=-\log(-t_\infty)$. We determine the label $u=u(t_\infty)$ so that
\begin{equation}\label{eq:bondi}
\frac{du}{dt_\infty}=\frac1{\hR\,|Df|}\Big|_\Scri.
\end{equation}
Then $u$ is strictly increasing in $t_\infty$. It is the Bondi time on $\Scri$ (Remark~\ref{rem:csbondi}). In the outer variables, $\hR|Df|=e^s\sw\sv$ on $\Scri$ and $dt_\infty=e^{-s_\infty}ds_\infty$, so that
\begin{equation}\label{eq:uouter}
\frac{du}{ds_\infty}=e^{-2s_\infty}\,\mathsf k(z_\infty),\qquad\mathsf k(z):=\frac1{\sw\sv}\Big|_{\tau=0}.
\end{equation}

\emph{The constant added to the labels.} By Lemma~\ref{lem:cmp}, $\mathsf k$ is bounded above and below by positive constants for $|z|\le\bar z$, and $\mathsf k(z)-\mathsf k(0)$, even after any number of differentiations by $z\pa_z$, is at most a constant multiple of $|z|$. Since $\lambda_1>2$, the following integral converges. For $\cU[z_0]$ we set
\begin{equation}\label{eq:udef}
u:=-e^{-2s_\infty}\,\mathsf m(z_\infty),\qquad\mathsf m(z):=\tfrac12\,\mathsf k(0)-\int_0^\infty e^{2q}\bigl\{\mathsf k(ze^{-\lambda_1q})-\mathsf k(0)\bigr\}\,dq.
\end{equation}
Putting $s'=s_\infty-q$, we have
\[
u=-\tfrac12\,\mathsf k(0)\,e^{-2s_\infty}+\int_{-\infty}^{s_\infty}e^{-2s'}\bigl\{\mathsf k(z_0e^{\lambda_1s'})-\mathsf k(0)\bigr\}\,ds'
\]
so \eqref{eq:uouter} holds. Also $\mathsf m(z)-\frac12\mathsf k(0)$, even after any number of differentiations by $z\pa_z$, is at most a constant multiple of $|z|$. Hence, if $\bar z$ has been taken small, $\mathsf m$ is bounded above and below by positive constants for $|z|\le\bar z$. For the self-similar solution $u=-\frac12\mathsf k(0)e^{-2s_\infty}$, and the ratio of the label of $\cU[z_0]$ to that of the self-similar solution for the same $s_\infty$ differs from 1 by at most a constant multiple of $|z_\infty|$. This is why the added constant is chosen in this way (Lemma~\ref{lem:bg}(iii)).

For $\cU_-$ we have $z_\infty=-3e^{\lambda_1s_\infty}$. By \ref{it:bgd} of Section~\ref{subsec:bgconf}, $\mathsf k$ is defined for $-3\le z\le0$ and is bounded above and below by positive constants (for $-\bar z\le z\le0$ it is the same function as the $\mathsf k$ of $\cU[z_0]$ with $z_0<0$). We therefore determine the labels of the null geodesics with $t_\infty\le-1$ by \eqref{eq:udef}, and extend the labels of those with $t_\infty>-1$ from there by \eqref{eq:bondi}. As $t_\infty\to-\infty$ we have $\mathsf m(z_\infty)\to\frac12\mathsf k(0)>0$, so $u\to-\infty$. As $t_\infty\to T_*$ we have $u\to\infty$ by Remark~\ref{rem:csbondi}.

\emph{The parameter along the null geodesics.} Along the outgoing null geodesics we define functions $\varLambda$, $r$ by
\begin{equation}\label{eq:elldef}
(D+e)\log\varLambda=-\frac{4\hR f^3}{3\,\mathsf E},\quad\varLambda|_\Scri=1,\qquad r:=R+\int_R^\infty\Bigl(1-\frac1\varLambda\Bigr)dR'.
\end{equation}
Since $\log\varLambda=O(f^4)$ near $\Scri$, $(D+e)R=\mathsf E/f^2$, and $(D+e)t=1$, the integral converges. Near the center, $f/\mathsf E=1/\ell_+(R)$ is bounded, so there is no problem with the first equation. We have $\varLambda\ge1$ and $r\ge R$. In the outer variables, by \eqref{eq:outDe} and \eqref{eq:outrays}, the first equation can be written as
\begin{equation}\label{eq:Lamouter}
\log\varLambda=\int_0^\tau\frac{4\sw^3\tau'^3}{3(\sv+\sG)\,c_+}\,d\tau'
\end{equation}
(an integral along the null geodesic).

When $z_0<0$, if the points of $\cU[z_0]$ are identified with the points of $\cU_-$ by \eqref{II:eq:Ushift}, then, for the null geodesics with $|z_\infty|\le\bar z$, the $u$ and $r$ of $\cU[z_0]$ are the $u$ and $r$ of $\cU_-$ multiplied by the ratio of lengths $\ell=(|z_0|/3)^{2/\lambda_1}$ (Section~\ref{subsec:units}).

\begin{lemma}\label{lem:bglabel}
For a spherically symmetric solution satisfying \ref{it:n1}, \ref{it:n2}, set $l:=\dfrac\varLambda{\ell_+(R)}\,\ell_+$ and $n:=\dfrac{\ell_+(R)}{2\varLambda}\,\ell_-$. Then $l=-\nabla u$, $l(r)=1$, $l(R)=\varLambda$, $n(u)=1$. The vectors $(l,n)$, together with $m=r^{-1}p_+\mathfrak e_0$ tangent to the spheres, where $p_+=r/R$ ($\mathfrak e_0$ is the complex vector of length 1 on the standard sphere), form the frame of Section~\ref{subsec:nu}. The frame quantities that are not 0 for a spherically symmetric solution are
\begin{equation}\label{eq:bgform}
\begin{gathered}
p_+=\frac rR,\qquad\varrho_0=-\frac rR\,\varLambda,\qquad\mu_0=-\frac rR\,\frac{1-2M/R}{2\varLambda},\qquad U=\frac1\varLambda\Bigl\{-\frac{1-2M/R}{2\varLambda}-r\,\pa_u\frac Rr\Bigr\},\\
\gamma_+=-\mathsf LU,\qquad\psi_2=\mathsf L\mu_0-\mu_0-\varrho_0\mu_0,\qquad x_n=\frac{r\,f\,\mathsf E}{\sqrt3\,\varLambda},\qquad\zeta^2x_l=\frac{2\varLambda\,r f^3}{\sqrt3\,\mathsf E},\\
\varphi_{m\bar m}=-\varrho_0x_n+\zeta^2\mu_0x_l,\qquad\varphi_{nl}=2x_l-\pa_\sigma x_l-\zeta U(\mathsf Lx_l-3x_l)+\zeta\gamma_+x_l,\\
\varphi_{nn}=-\pa_\sigma x_n-\zeta U(\mathsf Lx_n-x_n)-\zeta\gamma_+x_n.
\end{gathered}
\end{equation}
Here $\pa_u$ is the derivative with $r$ fixed.
\end{lemma}
\begin{proof}
\emph{$l$ is the tangent vector with respect to an affine parameter.} By definition, $g(l,n)=-1$ and $l(R)=\varLambda$. By \eqref{eq:raych}, the statement that $l$ is the tangent vector with respect to an affine parameter is equivalent to $l(\varLambda)=-\frac R2\Ric(l,l)$. By \eqref{II:eq:ricq} we have $\Ric(l,l)=2q(l)^2=\frac83f^2\bw(l)^2$, and, since $\ell_+(t)=f$ and $\ell_+(R)=\mathsf E/f$ give $\bw(l)=-l(t)=-\varLambda f^2/\mathsf E$, this condition becomes
\[
l(\varLambda)=-\frac43\,\frac{R\,\varLambda^2f^6}{\mathsf E^2}.
\]
Since $l=\varLambda f^2\mathsf E^{-1}(D+e)$, this is the first equation of \eqref{eq:elldef}.

\emph{$l=-\nabla u$.} Since $u$ is constant on each null geodesic, $-\nabla u$ is also a tangent vector of the null geodesic with respect to an affine parameter, and it is $k_u\,l$, a multiple of $l$ by a constant on each geodesic. From $g(l,n)=-1$ we get $k_u=n(u)$. We have $n=\mathsf E(D-e)/(2\varLambda)$, and on $\Scri$ we have $\varLambda=1$, $\mathsf E=2\hR|Df|$, while $D-e$ is tangent to $\Scri$ and $(D-e)t=1$; hence, by \eqref{eq:bondi},
\[
k_u=\tfrac12\,\mathsf E\,(D-e)u=\tfrac12\cdot2\hR|Df|\cdot\frac1{\hR|Df|}=1.
\]
The identity $l(r)=1$ follows from $l(R)=\varLambda$ and the second equation of \eqref{eq:elldef}. That $n$ and $m$ are parallel along $l$ follows from spherical symmetry and the fact that $l$ is the tangent vector with respect to an affine parameter.

\emph{The frame quantities.} We have $n(R)=\ell_+(R)\,\ell_-(R)/(2\varLambda)=-(1-2M/R)/(2\varLambda)$. Applying $r\,n=r\pa_u+U\mathsf L$ to $R=r\cdot(R/r)$, we obtain the formula for $U$ from $\pa_r(r\cdot R/r)=l(R)=\varLambda$. From $\nabla_{\bar m}l=\frac{l(R)}R\bar m$, $g(\bar m,\nabla_mn)=\frac{n(R)}R$, and \eqref{eq:conncoef} we obtain the formulas for $\varrho_0$ and $\mu_0$. The formulas for $\gamma_+$ and $\psi_2$ are the equations for $U$ and $\mu_0$ in \eqref{eq:transport}. From $q=-\frac2{\sqrt3}f\,dt$, $l(t)=\varLambda f^2/\mathsf E$, $n(t)=\mathsf E/(2\varLambda)$, and \eqref{eq:qcomp} we obtain the formulas for $x_n$ and $x_l$.

For the components of $\nabla q$ we use $\nabla_nl=\frac{\gamma_+}r\,l$, $\nabla_nn=-\frac{\gamma_+}r\,n$, and $\nabla_m\bar m=\frac{\mu_0}r\,l-\frac{\varrho_0}r\,n+\cdots$ ($\cdots$ is tangent to the spheres). Since $q$ has no components in the directions of $m,\bar m$, we obtain the formula for $\varphi_{m\bar m}$ from $(\nabla_mq)(\bar m)=-q(\nabla_m\bar m)$. Since $n(\zeta)=-(1+\zeta U)/r$, using $r\,n=\zeta^{-1}\pa_\sigma+U\mathsf L$ in $(\nabla_nq)(l)=-n(\zeta^2x_l/r)-q(\nabla_nl)$ and $(\nabla_nq)(n)=-n(x_n/r)-q(\nabla_nn)$ and simplifying, we obtain the formulas for $\varphi_{nl}$ and $\varphi_{nn}$.
\end{proof}

The next lemma expresses that, near a compact part of $\Scri$, $1/r$ is a coordinate that is smooth up to and including $\Scri$. It is also used in Section~\ref{subsec:farconst} for the part of the reference solution where the labels are bounded.

\begin{lemma}\label{lem:bgcompact}
Consider a solution of Lemma~\ref{lem:bglabel} near a compact part of $\Scri$. Then $(u,\frac1r)$ are coordinates that are smooth up to and including $\Scri$, and $\Scri$ corresponds to $\frac1r=0$. The quantities $\varLambda$, $\frac Rr$, $\frac{2M}R$, $\mathsf E$, $rf$, and $p_+,\varrho_0,\mu_0,U,\gamma_+,\psi_2$ are smooth functions of $(u,\frac1r)$, up to and including $\frac1r=0$. The quantities $\varLambda-1$ and $\frac Rr-1$ are $O(r^{-4})$, $\frac{2M}R$ is $O(r^{-1})$, and $\mathsf E$ and $rf$ are bounded below by a positive constant.
\end{lemma}
\begin{proof}
Near this part of $\Scri$, we call a function that is smooth up to and including $\Scri$ simply smooth. The functions $f$, $\hR$, $\mathsf E$ are smooth, and $\hR,\mathsf E>0$. Since $(D+e)f\ne0$, the outgoing null geodesics cross $\Scri$. Hence $u$ is also smooth. The right-hand side of the first equation of \eqref{eq:elldef} is the product of $f^3$ and a smooth function, so $\log\varLambda$ is the product of $f^4$ and a smooth function. Therefore
\[
r-R=\int\Bigl(1-\frac1\varLambda\Bigr)\frac{\mathsf E}{f^2}\,dt
\]
(integrated along the null geodesic up to $\Scri$) is the product of $f^3$ and a smooth function, and
\[
\frac1r=\frac f{\hR+f\,(r-R)},\qquad rf=\hR+f\,(r-R)
\]
is smooth. On $\Scri$ we have $rf=\hR>0$, $\frac1r=0$, and $(D+e)\frac1r=\hR^{-1}(D+e)f\ne0$. Since $(D+e)u=0$ and $(D-e)u\ne0$, $(u,\frac1r)$ are smooth coordinates near $\Scri$. Since $\frac Rr=1-\frac1r(r-R)$ has the form $1+r^{-4}\times(\text{a smooth function})$, $r\pa_u\frac Rr$ is also the product of $r^{-3}$ and a smooth function. The function $\frac{2M}R=2Mf/\hR$ is smooth and vanishes on $\Scri$. Hence, by \eqref{eq:bgform}, the remaining quantities are smooth as well (as an operator on functions of $\frac1r$, $\mathsf L$ is $-\frac1r\,\pa_{1/r}$).
\end{proof}

\subsection{Conditions (S1) and (S2) near future null infinity}\label{subsec:bgshift}
In this subsection we show that the two comparison solutions satisfy the conditions \ref{it:S1}, \ref{it:S2} of Section~\ref{subsec:nearcone}. The normalization $u_1$ of the labels in \eqref{eq:raycoord} is 0 for $\cU[z_0]$, and for $\cU_-$ we set
\begin{equation}\label{eq:zetashift}
u_1:=3K_1,\qquad\sfd=3K_1-u,\qquad\zeta=\frac{\sfd}r,\qquad\sigma=-\log\zeta.
\end{equation}
Here $K_1$ is the large number of \ref{it:const3} in Section~\ref{subsec:constorder}. For $\cU_-$ we study the range $u\le\frac52K_1$. There $\sfd\ge\frac12K_1>0$. On the side $t\to-\infty$, both solutions are treated by means of the outer variables in the next lemma.

\begin{lemma}\label{lem:bgouter}
Let $\cU$ be $\cU[z_0]$ ($|z_0|\le\bar z$) or $\cU_-$, let $J$ be an interval extending to $-\infty$, and let $\tau_1>0$, $u_1\ge0$. We make the following two assumptions.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{it:outa} For $s\in J$, $0\le\tau\le\tau_1$, the quantities $\sw,\sv,\sN$ are functions of $(z,\tau)$ that are smooth up to and including $\tau=0$, and, for each $k\ge0$, the absolute values of their derivatives by $z\pa_z$ and $\pa_\tau$ up to $k$ times are at most $C_k$. There $\sw,\sv,\sG\ge c>0$.
\item\label{it:outb} If $u$ is the label of an outgoing null geodesic with $s_\infty\in J$, then $\mathsf m_1(s_\infty):=e^{2s_\infty}(u_1-u)$ is at least $c$ and at most $c^{-1}$.
\end{enumerate}
Then the following hold. Let $\zeta=(u_1-u)/r$. The constants $C$, $\zeta_1$, $c_1$, and the constants in the conditions \ref{it:S1}, \ref{it:S2} depend only on $c$, $C_k$, $\tau_1$.
\begin{enumerate}[label=(\roman*),nosep]
\item On the part $0<\tau\le\tau_1$ of the outgoing null geodesics with $s_\infty\in J$, we have $C^{-1}\tau\le\zeta\le C\tau$. On each geodesic, $\zeta$ is strictly increasing in $\tau$, and its derivative is at least $C^{-1}$.
\item There are $\zeta_1\in(0,1)$ and $c_1>0$ such that the conditions \ref{it:S1}, \ref{it:S2} hold for $s_\infty\in J$, $0<\zeta\le\zeta_1$. There $1+\zeta U\ge\frac12$, and $\sigma=-\log\zeta$ increases along future-directed causal curves.
\end{enumerate}
\end{lemma}
\begin{proof}
Here $C$ denotes a constant depending only on the constants in the assumptions. Since $s\le s_\infty$ on an outgoing null geodesic, the part $\tau\le\tau_1$ of a geodesic with $s_\infty\in J$ lies in the range of \ref{it:outa}. We represent a point on a geodesic by $(s_\infty,\tau)$. A function that is smooth for $s_\infty\in J$, $0\le\tau\le\tau_1$, and that, after any number of differentiations by $\pa_{s_\infty}$ and $\pa_\tau$, is bounded by a number determined only by the number of differentiations and the constants in the assumptions, is called a \emph{uniformly smooth function}.

\emph{Quantities along the null geodesics.} Along a null geodesic, put $q:=s_\infty-s$. By \eqref{eq:outDe}, which holds for both solutions, $d\tau/ds=-c_+$ with $c_+=2\tau+(\sv+\sG)/\sw$, and by \ref{it:outa}, $c_+$ is bounded below by a positive constant. Hence
\[
\frac{dq}{d\tau}=\frac1{c_+(z_\infty e^{-\lambda_1q},\tau)},\qquad q|_{\tau=0}=0
\]
so $q$ is a uniformly smooth function and $0\le q\le C$ ($\pa_{s_\infty}$ is equal to $\lambda_1z_\infty\pa_{z_\infty}$). Hence $\sw,\sv,\sN$ of \ref{it:outa}, regarded as functions of the point on the geodesic, are also uniformly smooth. By \eqref{eq:Lamouter}, $\log\varLambda$ is the product of $\tau^4$ and a uniformly smooth function. From $R=e^{-2s}/\tau$, along the geodesic
\begin{equation}\label{eq:dRdtau}
\frac{d\log R}{d\tau}=\frac2{c_+}-\frac1\tau=-\frac{\sv+\sG}{\sw\,c_+\,\tau}
\end{equation}
so the second equation of \eqref{eq:elldef} becomes
\[
\frac rR-1=\int_0^\tau\Bigl(1-\frac1{\varLambda(\tau')}\Bigr)\frac{R(\tau')}{R(\tau)}\,\frac{\sv+\sG}{\sw\,c_+\,\tau'}\,d\tau',\qquad\frac{R(\tau')}{R(\tau)}=\frac\tau{\tau'}\,e^{2q(\tau')-2q(\tau)}.
\]
The integrand is the product of $\tau\,\tau'^2$ and a smooth function, so $\frac rR-1$ is the product of $\tau^4$ and a uniformly smooth function.

\emph{Proof of (i).} By \eqref{eq:uouter}, $d\mathsf m_1/ds_\infty=2\mathsf m_1-\mathsf k(z_\infty)$, so, by \ref{it:outb}, $\mathsf m_1$ remains bounded after any number of differentiations in $s_\infty$. From $u_1-u=e^{-2s_\infty}\mathsf m_1$ and $R=e^{-2s}/\tau$,
\begin{equation}\label{eq:zetatau}
\zeta=\tau\,e^{-2q}\,\mathsf m_1(s_\infty)\,\frac Rr
\end{equation}
so $\zeta/\tau$ is a uniformly smooth function and is bounded above and below by positive constants. On a null geodesic $u$ is constant and $dr/dR=1/\varLambda$, so, by \eqref{eq:dRdtau},
\[
\pa_\tau\log\zeta=-\pa_\tau\log r=\frac Rr\,\frac{\sv+\sG}{\varLambda\,\sw\,c_+\,\tau}
\]
and this is at least $C^{-1}\tau^{-1}$. Hence $\pa_\tau\zeta\ge C^{-1}$.

\emph{Change of variables.} For $\sfd=u_1-u$ we have $\log\sfd=-2s_\infty+\log\mathsf m_1$ and $d\log\sfd/ds_\infty=-\mathsf k(z_\infty)/\mathsf m_1$. The latter quantity is bounded above and below by negative constants and remains bounded after any number of differentiations in $s_\infty$. From this and (i), if $\zeta_1$ is small, the inverse of the map $(s_\infty,\tau)\mapsto(\log\sfd,\zeta)$ is defined on the whole range corresponding to $s_\infty\in J$, $0\le\zeta\le\zeta_1$, and all its derivatives of order 1 or higher are bounded. (For $\cU_-$, $r$ is defined on the whole of each null geodesic. On it $u$ is constant and $l(r)=1$, so that $\zeta$ decreases toward $\Scri$. Since $\zeta\ge C^{-1}\tau_1$ at $\tau=\tau_1$, all points with $0<\zeta\le\zeta_1$ lie in $\tau<\tau_1$ if $\zeta_1<C^{-1}\tau_1$.) Therefore a uniformly smooth function is, for $0\le\zeta\le\zeta_1$, a smooth function of $\log\sfd$ and $\zeta$ whose derivatives of each order are bounded. In what follows we also call such functions uniformly smooth functions. Since $\log\sfd=\log r-\sigma$ and $\zeta=e^{-\sigma}$, for functions of $\log\sfd$ and $\zeta$ we have
\[
\mathsf L=-\zeta\pa_\zeta,\qquad\pa_\sigma=-\pa_{\log\sfd}-\zeta\pa_\zeta.
\]

\emph{Proof of \ref{it:S1}.} Writing the quantities of \eqref{eq:bgform} in the outer variables, from $1/R=e^{2s}\tau$ and \eqref{eq:outDe} we obtain
\begin{equation}\label{eq:bgouterform}
\begin{gathered}
p_+=\frac rR,\qquad\varrho_0=-\frac rR\,\varLambda,\qquad\mu_0=-\frac rR\,\frac{1-2\sN\tau}{2\varLambda},\qquad U=-\frac1\varLambda\Bigl\{\frac{1-2\sN\tau}{2\varLambda}+\frac1\zeta\,\pa_\sigma\frac Rr\Bigr\},\\
x_n=\frac r{\sqrt3\,R}\,\frac{\sw^2(\sv+\sG)}\varLambda,\qquad x_l=\frac{2r}{\sqrt3\,R}\,\frac{\sw^2\varLambda}{\sv+\sG}\Bigl(\frac\tau\zeta\Bigr)^2
\end{gathered}
\end{equation}
(for $\pa_u$ with $r$ fixed we have $r\pa_u=\zeta^{-1}\pa_\sigma$). Since $\frac Rr-1$ is the product of $\zeta^4$ and a uniformly smooth function, $\zeta^{-1}\pa_\sigma\frac Rr$ is also uniformly smooth. Hence all these quantities are uniformly smooth functions. By \eqref{eq:bgform}, $\gamma_+,\psi_2,\varphi_{m\bar m},\varphi_{nl},\varphi_{nn}$ are formed from them by multiplication and by $\pa_\sigma$, $\mathsf L$, so they are uniformly smooth as well.

\emph{Proof of \ref{it:S2}.} Since $\sw,\sv,\sG$ and $\tau/\zeta$ are bounded below by positive constants, $x_n$, $x_l$ are bounded below by a positive constant. At $\zeta=0$ we have $\tau=0$ and $\varLambda=\frac rR=1$, and anything to which $\mathsf L=-\zeta\pa_\zeta$ has been applied is 0, so $\varrho_0=-1$, $p_+=1$, $\gamma_+=-\mathsf LU=0$, and $\psi_2=\mathsf L\mu_0-\mu_0-\varrho_0\mu_0=0$.

\emph{$\sigma$ increases.} Since $U$ is bounded, if $\zeta_1$ is taken small, then $1+\zeta U\ge\frac12$. By \eqref{II:eq:frame},
\begin{equation}\label{eq:sigmainc}
r\,l(\sigma)=1,\qquad r\,n(\sigma)=\frac{1+\zeta U}\zeta
\end{equation}
and both are positive. A future-directed causal vector is a linear combination of $l$ and $n$, with coefficients that are at least 0 and not both 0, plus a vector tangent to the spheres; hence $\sigma$ increases along future-directed causal curves.
\end{proof}

\emph{The case of $\cU[z_0]$.} We first state the results for $\cU[z_0]$. The normalization of the labels is $u_1=0$, so $\sfd=-u$ and $\zeta=-u/r$.

\begin{lemma}\label{lem:bg}
After $\bar z$ is chosen smaller if necessary, there are $\zeta_1\in(0,1)$, $c_1>0$, $C$, and $C_k$ for each $k\ge0$, such that the following hold for all $z_0$ with $|z_0|\le\bar z$.
\begin{enumerate}[label=(\roman*),nosep]
\item $u$, $r$, $\omega$ satisfy the conditions on the coordinates in Section~\ref{subsec:nu}. On the null geodesics with $|z_\infty|\le\bar z$, for $\tau\le1/0.21$, we have $C^{-1}\tau\le\zeta\le C\tau$ and $C^{-1}e^{-2s}\le-u\le Ce^{-2s}$, and on each null geodesic $\zeta$ is strictly increasing in $\tau$. Moreover, $1+\zeta U\ge C^{-1}$, and $\sigma=-\log\zeta$ increases along future-directed causal curves.
\item The quantities \eqref{eq:bgvars} satisfy the conditions \ref{it:S1}, \ref{it:S2} for $|z_\infty|\le\bar z$, $0<\zeta\le\zeta_1$. The constants in them do not depend on $z_0$. (Since $-u$ is strictly decreasing in $s_\infty$, the range $|z_\infty|\le\bar z$ has the form $\sfd\ge\sfd_\sharp$ of \ref{it:S1}; when $z_0=0$ it is the whole range $\sfd>0$.)
\item In the range of (ii), the differences between the values of the quantities \eqref{eq:bgvars} for $\cU[z_0]$ and their values for the self-similar solution $\cU[0]$ at points with the same $u$ and $r$ are at most $C_k|z_\infty|$, even after up to $k$ differentiations in $\log(-u)$ and $\zeta$. For $\varrho_0$, $p_+$, $\gamma_+$, $\psi_2$, and $\varphi_{m\bar m}-x_n$, the difference is the product of $\zeta$ and a function bounded in this way.
\item Let $u_1\ge0$, and take $u_1$ instead of 0 as the normalization of the labels. In the part of the range of (ii) where $-u\ge u_1$, statement (iii) also holds for $\zeta=(u_1-u)/r$ and $\log(u_1-u)$. The constants $C_k$ do not depend on $u_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(ii), and the statements in (i) on $\zeta$, $u$.} That $u$, $r$, $\omega$ satisfy the conditions of Section~\ref{subsec:nu} was shown in Lemma~\ref{lem:bglabel}. Let $J:=\{s:|z_0|e^{\lambda_1s}\le\bar z\}$ ($J=\R$ if $z_0=0$), $\tau_1:=1/0.21$, $u_1:=0$. Assumption \ref{it:outa} of Lemma~\ref{lem:bgouter} follows from Lemma~\ref{lem:cmp}. Since $\mathsf m_1(s_\infty)=\mathsf m(z_\infty)$, assumption \ref{it:outb} follows from what was stated after \eqref{eq:udef}. Neither set of constants depends on $z_0$. Hence we obtain (ii) and the statement in (i) on $\zeta$. Since $-u=e^{-2s}\,e^{-2(s_\infty-s)}\,\mathsf m(z_\infty)$ and $0\le s_\infty-s\le C$, the estimate for $-u$ also follows.

\emph{Proof of (iii).} By Lemma~\ref{lem:cmp}, the differences between $\sw$, $\sv$, $\sN$, $c_+$ and their values at $z=0$, even after any number of differentiations by $z\pa_z$ and $\pa_\tau$, are at most a constant multiple of $|z|$. On a null geodesic $|z|\le|z_\infty|$. Taking differences in the equation for $q$ in the proof of Lemma~\ref{lem:bgouter}, in \eqref{eq:Lamouter}, and in the subsequent formula for $\frac rR$, and combining them with the estimate for $\mathsf m(z_\infty)-\mathsf m(0)$, we see that the differences between $q$, $\log\varLambda$, $\frac Rr$, $\mathsf m$ and their values for the self-similar solution at points with the same $\tau$ (for the self-similar solution these quantities are functions of $\tau$ only, so it does not matter that the values of $s_\infty$ at points with the same $u$ differ between the two solutions), even after any number of differentiations by $\pa_{s_\infty}$ and $\pa_\tau$, are at most a constant multiple of $|z_\infty|$. By \eqref{eq:zetatau}, the same holds for the difference of $\zeta/\tau$. Since $\pa_\tau\zeta\ge C^{-1}$, the difference of the values of $\tau$ at points with the same $\zeta$, regarded as a function of $\log(-u)$ and $\zeta$, is also at most a constant multiple of $|z_\infty|$, including the derivatives of all orders. Substituting these into \eqref{eq:bgouterform} and \eqref{eq:bgform}, we obtain the first half (the difference of $\frac Rr-1$ is the product of $\zeta^4$ and a function bounded in this way, so the factor $\zeta^{-1}$ in the formula for $U$ causes no problem). The quantities in the second half take, at $\zeta=0$, the same values $-1,1,0,0,0$ for both solutions. Hence, if $F(\log(-u),\zeta)$ is the difference, then $F=\zeta\int_0^1(\pa_\zeta F)(\log(-u),\zeta x)\,dx$, and the claim follows from the first half.

\emph{Proof of (iv).} If the normalization of the labels is changed to $u_1$, then $\zeta$ is multiplied by $\rho:=1+u_1/(-u)$. By the powers of $\zeta$ in \eqref{eq:qcomp}, \eqref{eq:normcurv}, among the quantities \eqref{eq:bgvars}, $x_l$, $\varphi_{nl}$, $\varphi_{nn}$ are multiplied by $\rho^{-2}$, $\rho^{-1}$, $\rho$, respectively, and the other quantities do not change. The factor $\rho$ is a function of $u$ only, the same for every solution. For $-u\ge u_1$ we have $1\le\rho\le2$, and the absolute value of any derivative of $\rho$ in $\log(-u)$ is at most 1. The derivative of $\log(u_1-u)=\log(-u)+\log\rho$ with respect to $\log(-u)$ is $1/\rho\ge\frac12$, so changing the variables from $\log(-u)$, $\zeta$ to $\log(u_1-u)$, $\rho\zeta$ does not change the estimates for the derivatives except for the constants. Hence the claim follows from (iii).

\emph{The lower bound for $1+\zeta U$.} For $\zeta\le\zeta_1$ we have $1+\zeta U\ge\frac12$ by Lemma~\ref{lem:bgouter}(ii). We now consider the whole range $\tau\le1/0.21$. Let $z_0=0$. Since $s_\infty-s$, $\mathsf m$, $\frac Rr$ are functions of $\tau$ only, $\zeta$ is also a function of $\tau$ only. Since $n$ is a vector in the direction of the ingoing null geodesics, \eqref{eq:outrays} gives $n(\tau)=-\tau\,c_-\,n(s)$. From $n=\mathsf E(D-e)/(2\varLambda)$ and \eqref{eq:outDe} we have $r\,n(s)=\frac rR\cdot\frac{\sw(\sv+\sG)}{2\varLambda\tau}$. Hence, by the second equation of \eqref{eq:sigmainc},
\[
1+\zeta U=-r\,n(\zeta)=\frac{d\zeta}{d\tau}\,\tau\,c_-\,r\,n(s)=\frac{d\zeta}{d\tau}\cdot c_-\cdot\frac rR\cdot\frac{\sw(\sv+\sG)}{2\varLambda}
\]
and all the factors on the right-hand side are bounded below by positive constants for $0\le\tau\le1/0.21$. When $z_0\ne0$, too, $1+\zeta U$ is a function of $(s_\infty,\tau)$, and, for the same reason as in the proof of (iii), its difference from the value for $z_0=0$ is at most a constant multiple of $|z_\infty|$. Hence, if $\bar z$ is chosen smaller if necessary, $1+\zeta U$ is bounded below by a positive constant independent of $z_0$. Therefore, by \eqref{eq:sigmainc}, $\sigma$ increases along future-directed causal curves on the whole range $\tau\le1/0.21$.
\end{proof}
From now on we choose $\bar z$ so that this lemma holds, and fix it.

\emph{The lower bound $K_0$ for $K_1$.} Next we state the results for $\cU_-$. Let $u_*$ be the label of the null geodesic of $\cU_-$ with $t_\infty=-1$. We fix a number $K_0\ge1$ determined by $\cU_-$ alone, taken so large that the following two statements hold.
\begin{enumerate}[label=(k\arabic*),nosep]
\item\label{it:k1} $3K_0-u_*\ge1$.
\item\label{it:k2} If $K_1\ge K_0$, then \eqref{eq:bgscaled} of Section~\ref{subsec:bgflat} holds, and every step in the proof of Lemma~\ref{lem:bgflat} that uses the largeness of $K_1$ is valid.
\end{enumerate}
Among the conditions in Section~\ref{sec:near} that require $K_1$ to be large, those determined by $\cU_-$ alone are also arranged to hold if $K_1\ge K_0$. In what follows let $K_1\ge K_0$.

\begin{lemma}\label{lem:bgS}
Let $K_1\ge K_0$, and take $u_1=3K_1$ as the normalization of the labels. There are $\zeta_1\in(0,1)$ and $c_1>0$, determined by $K_1$, such that $\cU_-$ satisfies the conditions \ref{it:S1}, \ref{it:S2} on $\{u\le\frac52K_1,\ 0<\zeta\le\zeta_1\}$. The constants in them depend only on $K_1$. Moreover, there $1+\zeta U\ge\frac12$, and $\sigma$ increases along future-directed causal curves.
\end{lemma}
\begin{proof}
We divide the outgoing null geodesics into two parts according to the time $t_\infty$ at which they reach $\Scri$.

\emph{The part $t_\infty\le-1$.} We use Lemma~\ref{lem:bgouter} with $J:=(-\infty,0]$. Assumption \ref{it:outa} is \ref{it:bgd} of Section~\ref{subsec:bgconf}. By \eqref{eq:uouter},
\[
\mathsf m_1(s_\infty)=e^{2s_\infty}(3K_1-u_*)+\int_{s_\infty}^0e^{-2(s'-s_\infty)}\,\mathsf k(-3e^{\lambda_1s'})\,ds'.
\]
Let $\mathsf k_0>0$ be a lower bound of $\mathsf k$. By \ref{it:k1}, the right-hand side is at least $e^{2s_\infty}+\frac12\mathsf k_0(1-e^{2s_\infty})\ge\min\{1,\frac12\mathsf k_0\}$. The right-hand side is also at most the sum of $3K_1-u_*$ and $\frac12$ times an upper bound of $\mathsf k$. Hence assumption \ref{it:outb} holds with constants depending only on $K_1$.

\emph{The part $t_\infty\ge-2$, $u\le\frac52K_1$.} The corresponding part of $\Scri$ is compact, so Lemma~\ref{lem:bgcompact} can be used. Since $\sfd=3K_1-u\ge\frac12K_1$, $\log\sfd$ lies in a bounded range, and $u=3K_1-\sfd$, $\frac1r=\zeta/\sfd$; hence, if $\zeta_1$ is small, a function of $(u,\frac1r)$ that is smooth up to and including $\frac1r=0$ is, for $0\le\zeta\le\zeta_1$, a smooth function of $\log\sfd$ and $\zeta$ whose derivatives of each order are bounded. By \eqref{eq:bgform},
\[
x_n=\frac{rf\,\mathsf E}{\sqrt3\,\varLambda},\qquad x_l=\frac{2\varLambda\,(rf)^3}{\sqrt3\,\mathsf E\,\sfd^2}
\]
and these are also smooth and bounded below by a positive constant. The remaining quantities are formed from them by multiplication and by $\pa_\sigma$, $\mathsf L$. Hence \ref{it:S1} holds. At $\zeta=0$ we have $\varLambda=\frac rR=1$, so the values in \ref{it:S2} are obtained in the same way as in the proof of Lemma~\ref{lem:bgouter}. Since $U$ is bounded, if $\zeta_1$ is small, then $1+\zeta U\ge\frac12$, and, by \eqref{eq:sigmainc}, $\sigma$ increases along future-directed causal curves.

It suffices to take as $\zeta_1$ and $c_1$ the smaller of those for the two parts.
\end{proof}

\subsection{Near the end point of the far future}\label{subsec:bgiplus}
In this subsection we show that, near $i^+$, if the times of the light leaving the central line and of the light arriving at the central line are taken as coordinates, the metric of $\cU_-$ takes a form close to the metric of flat spacetime. This is used in the next subsection.

For a point $p$ of $\cQ_-$, let $u_{\rm c}(p)$ and $v_{\rm c}(p)$ be, respectively, the time at which the outgoing radial null geodesic through $p$ left the center and the time at which the ingoing one arrives at the center, both expressed in the proper time measured by $g_-$ on the central line. We consider only points near $i^+$. The origin of the proper time is fixed in the proof below. We set $e_0:=2/F_2$ ($F_2$ is the number of \ref{it:bgb} in Section~\ref{subsec:bgconf}).

\begin{lemma}\label{lem:bgiplus}
There is $\alpha_0>0$ such that the following holds in the range $u_{\rm c}\ge\alpha_0^{-1}$. Set $\alpha:=1/u_{\rm c}$ and $\beta:=1/v_{\rm c}$ (we have $0\le\beta\le\alpha\le\alpha_0$; $\beta=0$ is $\Scri$, and $\beta=\alpha$ is the center). There are functions $\mathsf W_1,\mathsf R_2,f_1,t_2$ that are smooth on $[-\alpha_0,\alpha_0]^2$ and symmetric in $(\alpha,\beta)$, a smooth function $\phi_1$ of one variable, and a constant $c_0$, such that
\begin{equation}\label{eq:bgiplus}
\begin{gathered}
g_-=-\mathsf W\,du_{\rm c}dv_{\rm c}+R^2d\Omega^2,\qquad\mathsf W=1+(\alpha-\beta)^2\mathsf W_1,\qquad R=\tfrac12(v_{\rm c}-u_{\rm c})+\tfrac12(\alpha-\beta)^3\mathsf R_2,\\
f=e_0\,\alpha\beta\,(1+f_1),\qquad t-T_*=-\tfrac12e_0(\alpha+\beta)+t_2,\qquad u=u_{\rm c}+c_0+\alpha\,\phi_1(\alpha).
\end{gathered}
\end{equation}
Here $f_1$ vanishes at $(0,0)$, and $t_2$ vanishes at $(0,0)$ together with its first derivatives.
\end{lemma}
\begin{proof}
\emph{Null coordinates.} Set $\check t:=t-T_*$. Let $\check u(p)$ and $\check v(p)$ be the values of $\check t$ at the time when the outgoing null geodesic through $p$ leaves the center and at the time when the ingoing one arrives at the center. We extend the range of $(t,\vartheta)$ to $\vartheta<0$ by the reflection $\vartheta\to-\vartheta$. Since $X$ is an even function of $\vartheta$, $-dt^2+X^{-4}d\vartheta^2$ is a smooth two-dimensional Lorentzian metric, and $\check u$, $\check v$ are smooth functions that are interchanged by the reflection. Hence $(\check u,\check v)$ are smooth coordinates near $i^+$, and a smooth spherically symmetric function is a symmetric smooth function of $(\check u,\check v)$. A symmetric smooth function is a smooth function of $\check u+\check v$ and $(\check u-\check v)^2$, so, if it vanishes at $\check u=\check v$, it is divisible by $(\check u-\check v)^2$. In these coordinates, the center is $\check u=\check v$, and $\Scri$ is $\check v=0$.

\emph{$f$ and the area radius.} We write $\gcf$, $\hR=fR$, and $f$ as
\[
\gcf=-\hat{\mathsf W}d\check u\,d\check v+\hR^2d\Omega^2,\qquad\hR=\tfrac12(\check v-\check u)\,\mathsf x_1,\qquad f=\check u\check v\,F_3.
\]
Here $\hat{\mathsf W}$ and $\mathsf x_1$ are symmetric smooth functions. Since $t$ is the proper time for $\gcf$ at the center and $\gcf$ is smooth at the center, $\hat{\mathsf W}$ and $\mathsf x_1$ are equal to 1 at $\check u=\check v$.

We show that $f$ is divisible by $\check u\check v$. First, $f$ vanishes on the line $\check v=0$. This is so on the part $\check u\le0$, because that part is $\Scri$ including $i^+$. The part $\check u>0$ is, after reflection, the outgoing null geodesic emanating from $i^+$ to the future, and near $i^+$ it lies in the range to which the solution was extended in Proposition~\ref{prop:confscri}(ii). On this null geodesic, the equations of \eqref{eq:csray} with the upper sign are linear homogeneous ordinary differential equations for $f$ and $(D+e)f$. Since $f=0$ and $df=0$ at $i^+$, $f=0$ on this geodesic as well. Since $f$ is symmetric, it also vanishes on $\check u=0$. Hence $F_3$ is a symmetric smooth function. At the center $f=\check t^2F_3(\check t,\check t)$, so, by \ref{it:bgb}, \ref{it:bgc} of Section~\ref{subsec:bgconf},
\begin{equation}\label{eq:bgF3}
F_3(\check t,\check t)=\tfrac12F_2+O(\check t^2)=\frac1{e_0}+O(\check t^2).
\end{equation}

\emph{The proper time at the center.} At the points of $\cQ_-$ near $i^+$ we have $\check u,\check v<0$. The proper time $\sT$ for $g_-$ at the center satisfies $d\sT=d\check t/f$. By \eqref{eq:bgF3}, $1/f=e_0\check t^{-2}+(\text{a smooth function of }\check t)$, so
\[
\sT=-\frac{e_0}{\check t}+\text{const}+O(\check t)
\]
and there is no logarithmic term. We fix the origin of the proper time so that this constant is 0. Then $\sT(\check t)=-e_0\check t^{-1}+\mathsf t(\check t)$, where $\mathsf t$ is smooth and $\mathsf t(0)=0$. Since $u_{\rm c}=\sT(\check u)$ and $v_{\rm c}=\sT(\check v)$, the quantities $\alpha=-\check u/e_0+O(\check u^3)$ and $\beta=-\check v/e_0+O(\check v^3)$ are smooth functions of $\check u$ and $\check v$, respectively, and the same holds for the inverses. Therefore a symmetric smooth function of $(\check u,\check v)$ is a symmetric smooth function of $(\alpha,\beta)$. The formula for $f$ follows from this and $F_3(0,0)=1/e_0$, and the formula for $t-T_*$ follows from this and $t-T_*=\frac12(\check u+\check v)+(\check u-\check v)^2\times(\text{a smooth function})$.

\emph{$\mathsf W$ and $R$.} From $d\check u=f(\check u,\check u)\,du_{\rm c}$, $d\check v=f(\check v,\check v)\,dv_{\rm c}$, and $g_-=f^{-2}\gcf$ we obtain
\[
\mathsf W=\hat{\mathsf W}\,\frac{f(\check u,\check u)f(\check v,\check v)}{f(\check u,\check v)^2}=\hat{\mathsf W}\,\frac{F_3(\check u,\check u)F_3(\check v,\check v)}{F_3(\check u,\check v)^2}.
\]
This is a symmetric smooth function, equal to 1 at $\alpha=\beta$. Hence $\mathsf W-1$ is divisible by $(\alpha-\beta)^2$. Moreover, from
\[
v_{\rm c}-u_{\rm c}=e_0\,\frac{\check v-\check u}{\check u\check v}\bigl\{1+\check u\check v\times(\text{a symmetric smooth function})\bigr\},\qquad R=\frac{\hR}f=\frac{(\check v-\check u)\,\mathsf x_1}{2\check u\check v\,F_3}
\]
we see that one can write $R=\frac12(v_{\rm c}-u_{\rm c})\,\mathsf R_3$. Here $\mathsf R_3$ is a symmetric smooth function near $(\alpha,\beta)=(0,0)$ (including where $\alpha$ or $\beta$ is negative). Since $g_-$ is smooth at the center and $\mathsf W=1$ at the center, we have $\mathsf R_3=1$ for $\alpha=\beta>0$, and by continuity $\mathsf R_3(0,0)=1$.

\emph{$\mathsf R_3=1$ on $\Scri$.} Write $u=\phi(u_{\rm c})$. The vector $n$ of Lemma~\ref{lem:bglabel} is parallel to $\pa_{u_{\rm c}}$, the derivative with $v_{\rm c}$ fixed, and $n(u)=1$, so $n=\phi'(u_{\rm c})^{-1}\pa_{u_{\rm c}}$. The quantity $n(R)=-(1-2M/R)/(2\varLambda)$ is bounded near a point of $\Scri$ (Lemma~\ref{lem:bgcompact}). On the other hand,
\[
\pa_{u_{\rm c}}R=-\tfrac12\mathsf R_3+\tfrac12(v_{\rm c}-u_{\rm c})\,\pa_{u_{\rm c}}\mathsf R_3
\]
so, letting $v_{\rm c}\to\infty$ with $u_{\rm c}$ fixed, we must have $\pa_{u_{\rm c}}\{\mathsf R_3(\alpha,0)\}=0$. Hence $\mathsf R_3(\alpha,0)=\mathsf R_3(0,0)=1$ for $\alpha\ge0$.

\emph{The formula for $R$.} We show that, for $\alpha,\beta\ge0$, $\mathsf R_3-1$ is the product of $\alpha\beta(\alpha-\beta)^2$ and a smooth function. If $\alpha_0$ is taken small, $\rho:=\mathsf R_3-1$ is smooth and symmetric on $[-\alpha_0,\alpha_0]^2$. As shown above, $\rho(\alpha,0)=0$ and $\rho(\alpha,\alpha)=0$ for $0\le\alpha\le\alpha_0$, and by symmetry also $\rho(0,\alpha)=0$. Hence, for $\alpha,\beta\ge0$, the integral of $\pa_\alpha\pa_\beta\rho$ over $[0,\alpha]\times[0,\beta]$ equals $\rho(\alpha,\beta)$, and one can write
\[
\rho(\alpha,\beta)=\alpha\beta\,\rho_1(\alpha,\beta),\qquad\rho_1(\alpha,\beta):=\int_0^1\!\!\int_0^1(\pa_\alpha\pa_\beta\rho)(s\alpha,s'\beta)\,ds\,ds'.
\]
Here $\rho_1$ is smooth and symmetric on $[-\alpha_0,\alpha_0]^2$. Moreover, $\rho_1(\alpha,\alpha)=\alpha^{-2}\rho(\alpha,\alpha)=0$ for $\alpha>0$, and by continuity $\rho_1(0,0)=0$. Set $m:=\frac12(\alpha+\beta)$, $d:=\frac12(\alpha-\beta)$. The function $\rho_1(m+sd,\,m-sd)$ of $s$ is even by symmetry, so, if $\alpha,\beta\ge0$, it vanishes at $s=0$ together with its first derivative. Therefore, for $\alpha,\beta\ge0$, Taylor's formula gives
\[
\rho_1(\alpha,\beta)=(\alpha-\beta)^2\,\mathsf R_2(\alpha,\beta),\qquad\mathsf R_2(\alpha,\beta):=\frac14\int_0^1(1-s)\bigl\{(\pa_\alpha-\pa_\beta)^2\rho_1\bigr\}(m+sd,\,m-sd)\,ds.
\]
Here $\mathsf R_2$ is smooth and symmetric on $[-\alpha_0,\alpha_0]^2$. Since $v_{\rm c}-u_{\rm c}=(\alpha-\beta)/(\alpha\beta)$, the formula for $R$ follows from $R=\frac12(v_{\rm c}-u_{\rm c})(1+\rho)$.

\emph{The label $u$.} We have $l=-\nabla u=(2\phi'/\mathsf W)\,\pa_{v_{\rm c}}$. Since $\pa_{v_{\rm c}}=-\beta^2\pa_\beta$, the formula for $R$ gives $\pa_{v_{\rm c}}R\to\frac12$ as $v_{\rm c}\to\infty$. Since $l(R)=\varLambda=1$ on $\Scri$, we have $\phi'(u_{\rm c})=\mathsf W(\alpha,0)=1+\alpha^2\mathsf W_1(\alpha,0)$. From $du_{\rm c}=-\alpha^{-2}d\alpha$ we get $\phi=u_{\rm c}-\int\mathsf W_1(\alpha,0)\,d\alpha$, and we obtain the formula for $u$.
\end{proof}

\subsection{Closeness to flat spacetime when the unit of length is taken large}\label{subsec:bgflat}
In this subsection we state, with the size of the error in terms of $K_1$, that $\cU_-$ is close to a thin fluid expanding in a flat spacetime near the light cones formed by the null geodesics whose labels are of the order of $K_1$, and inside them. This is used in Section~\ref{sec:near} and Section~\ref{sec:start} at the places that are the starting points of the estimates inside the light cone.

Lengths are measured with $K_1$ times the unit of $\cU_-$ as the unit (Section~\ref{subsec:units}; this is the unit used from Section~\ref{sec:start} onward in the table there). That is, in this subsection $u,r,R,u_{\rm c},v_{\rm c}$ denote the quantities of the preceding subsections divided by $K_1$, and $g_-$, $f$, $\bw_-$ denote those of the preceding subsections multiplied by $K_1^{-2}$, $K_1^{1/2}$, $K_1^{-1/2}$, respectively. The normalization of the labels is $u_1=3$. We set
\begin{equation}\label{eq:ehat}
\hat e:=e_0K_1^{-3/2}
\end{equation}
and, for the null coordinates $u,v$, $0<u\le v$, of flat spacetime, whose metric is $\eta=-du\,dv+\frac14(v-u)^2d\Omega^2$ (this $\eta$ is unrelated to the number $\eta$ of Part~II and to the variable $\eta$ of \eqref{I:eq:outvar}), we set
\begin{equation}\label{eq:wflat}
f_\flat:=\frac{\hat e}{uv},\qquad\bw_\flat:=\tfrac12\hat e\,d\Bigl(\frac1u+\frac1v\Bigr).
\end{equation}
Then $\eta^{-1}(\bw_\flat,\bw_\flat)=-f_\flat^2$. This represents a radiation fluid that exerts no gravity and expands inside the light cone $\{u>0\}$ of flat spacetime. For this fluid, $x_n$, $x_l$ of \eqref{eq:qcomp} are
\begin{equation}\label{eq:xflat}
x_{n,\flat}:=\frac{\hat e^2}{\sqrt3}\,\frac r{u^3(u+2r)},\qquad x_{l,\flat}:=\frac{2\hat e^2}{\sqrt3}\,\frac{r^3}{(3-u)^2\,u\,(u+2r)^3}
\end{equation}
($v=u+2r$, $\zeta=(3-u)/r$).

Numbers such as $\frac14$, $48$, $20$ in the next lemma indicate the range under consideration. They include a margin so that the range can be narrowed little by little in later sections, and their actual values have no significance.

\begin{lemma}\label{lem:bgflat}
There are constants $C_k$ for each $k\ge0$ such that the following hold for all $K_1\ge K_0$.
\begin{enumerate}[label=(\roman*),nosep]
\item With $\tilde x^0:=\frac12(u_{\rm c}+v_{\rm c})$, $\tilde x^i:=\frac12(v_{\rm c}-u_{\rm c})\,\omega^i$ as coordinates, on $\{u_{\rm c}\ge\frac14,\ v_{\rm c}\le48\}$ the derivatives of order at most $k$ of the components of $g_--\eta$ are at most $C_kK_1^{-2}$. The derivatives of order at most $k$ of the components of $\hat e^{-1}(\bw_--\bw_\flat)$ are at most $C_kK_1^{-1}$ (here $\eta$ and $\bw_\flat$ are taken with $u=u_{\rm c}$, $v=v_{\rm c}$).
\item Let $\frac12\le u\le2$ and $r\ge1$. For each quantity $w$ among $\varrho_0,\mu_0,U,p_+,\gamma_+,\psi_2$, we have $w-w_\flat=r^{-1}K_1^{-1}w_1$, where $w_1$ is a function of $(u,\frac1r)$ that is smooth on $[\frac12,2]\times[0,1]$ and whose derivatives of order at most $k$ are at most $C_k$. Also $\hat e^{-2}(x_n-x_{n,\flat})$ and $\hat e^{-2}(x_l-x_{l,\flat})$ have the form $K_1^{-1}w_1$ with such a function $w_1$.
\item On $\{u=1\}$, let $R_{\rm b}(r)$ be $R$ regarded as a function of $r$, and let $r_{\rm c}$ be the value of $r$ at the center. Then $0\le r_{\rm c}\le C_0K_1^{-1}$, $R_{\rm b}$ is smooth on $[r_{\rm c},\infty)$, and $R_{\rm b}(r_{\rm c})=0$. The derivatives of order at most $k$ of $R_{\rm b}(r)-r$ are at most $C_kK_1^{-1}$ for $r\le20$. For $r\ge1$, $R_{\rm b}(r)-r$ is the product of $K_1^{-1}$ and a smooth function of $\frac1r\in[0,1]$ whose derivatives of order at most $k$ are at most $C_k$. Moreover, on $\{\frac12\le u\le2,\ r\le20\}$, $u-u_{\rm c}$ and $r-\frac12(v_{\rm c}-u_{\rm c})$, as functions of $(u_{\rm c},v_{\rm c})$, are at most $C_kK_1^{-1}$, including the derivatives of order at most $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The formulas of Lemma~\ref{lem:bgiplus} in the new unit.} Set $\alpha:=1/u_{\rm c}$, $\beta:=1/v_{\rm c}$ (in the new unit). The $\alpha,\beta$ of Lemma~\ref{lem:bgiplus} are these divided by $K_1$. A function that is smooth in the range $0<\alpha\le4$, $0\le\beta\le\alpha$ (including $\beta=0$, $\beta=\alpha$) and whose derivatives of all orders in $(\alpha,\beta)$ are bounded by constants independent of $K_1$ is called a \emph{uniformly smooth function}, and every such function is written $\Xi$ (it may be different at each occurrence). If $K_0$ of \ref{it:k2} in Section~\ref{subsec:bgshift} is taken so that $K_0\ge4/\alpha_0$, then Lemma~\ref{lem:bgiplus} gives
\begin{equation}\label{eq:bgscaled}
\begin{gathered}
\mathsf W=1+K_1^{-2}(\alpha-\beta)^2\Xi,\qquad R=\tfrac12(v_{\rm c}-u_{\rm c})+K_1^{-4}(\alpha-\beta)^3\Xi,\qquad f=\hat e\,\alpha\beta\,(1+K_1^{-1}\Xi),\\
K_1^{-1/2}(t-T_*)=-\tfrac12\hat e\,\{\alpha+\beta+K_1^{-1}\Xi\},\qquad u=u_{\rm c}+K_1^{-1}c_0+K_1^{-2}\Xi.
\end{gathered}
\end{equation}
Here the first four functions $\Xi$ are symmetric in $(\alpha,\beta)$, and the last $\Xi$ is a function of $\alpha$ only.

\emph{Proof of (i).} If we set $\tilde\rho:=\frac12(v_{\rm c}-u_{\rm c})$, then $\alpha-\beta=2\tilde\rho\,\alpha\beta$. For $v_{\rm c}\le48$,
\[
g_--\eta=-(\mathsf W-1)\{(d\tilde x^0)^2-d\tilde\rho^2\}+(R^2-\tilde\rho^2)d\Omega^2,\qquad\mathsf W-1=K_1^{-2}\tilde\rho^2\,\Xi,\quad R^2-\tilde\rho^2=K_1^{-4}\tilde\rho^4\,\Xi
\]
and these two functions $\Xi$ are also symmetric. A symmetric $\Xi$ is a smooth function of $\tilde x^0$ and $\tilde\rho^2$. Since $\tilde\rho\,d\tilde\rho=\sum\tilde x^id\tilde x^i$ and $\tilde\rho^4d\Omega^2=\tilde\rho^2\sum(d\tilde x^i)^2-(\sum\tilde x^id\tilde x^i)^2$, the statement about the metric follows. In the new unit $\bw_-=-K_1^{-1/2}dt$, so differentiating the formula for $t$ in \eqref{eq:bgscaled} gives the statement about the one-form.

\emph{$\varLambda$ and $r-R$.} Let $\frac14\le\alpha\le4$. Since $D+e$ is parallel to $\pa_{v_{\rm c}}$ and $(D+e)t=1$, \eqref{eq:elldef} can be written as
\[
\pa_{v_{\rm c}}\log\varLambda=-\frac43\,\frac{Rf^2(\pa_{v_{\rm c}}t)^2}{\pa_{v_{\rm c}}R},\qquad r-R=\int_{v_{\rm c}}^\infty\Bigl(1-\frac1\varLambda\Bigr)\pa_{v_{\rm c}}R\,dv_{\rm c}.
\]
These formulas do not change when the unit of length is changed (in the new unit, $t$ is read as $K_1^{-1/2}t$). From $\pa_{v_{\rm c}}=-\beta^2\pa_\beta$ and \eqref{eq:bgscaled},
\[
\pa_{v_{\rm c}}t=\tfrac12\hat e\,\beta^2(1+K_1^{-1}\Xi),\qquad\pa_{v_{\rm c}}R=\tfrac12+K_1^{-4}\Xi,\qquad\beta R=\Xi
\]
so the right-hand side of the first formula is $\hat e^4\beta^5\Xi$. Since $dv_{\rm c}=-\beta^{-2}d\beta$, integrating from $\Scri$ ($\beta=0$) we obtain
\begin{equation}\label{eq:bgLam}
\log\varLambda=\hat e^4\beta^4\,\Xi,\qquad r-R=\hat e^4\beta^3\,\Xi,\qquad\hat e^4=e_0^4K_1^{-6}.
\end{equation}

\emph{The coordinates $(u,\frac1r)$.} Let $\frac12\le u\le2$ and $r\ge1$. By \eqref{eq:bgscaled} and \eqref{eq:bgLam}, $1-\beta/\alpha$ is bounded below by a positive constant, and
\[
u=\frac1\alpha+K_1^{-1}\Xi,\qquad\frac1r=2\beta\Bigl(1-\frac\beta\alpha\Bigr)^{-1}(1+K_1^{-1}\Xi).
\]
The inverse of the map $(\alpha,\beta)\mapsto(\frac1\alpha,2\beta(1-\frac\beta\alpha)^{-1})$, obtained by dropping the error terms, is $(u,\frac1r)\mapsto(\frac1u,\frac1r(2+\frac ur)^{-1})$, which is smooth on $[\frac12,2]\times[0,1]$. Hence, if $K_1\ge K_0$ (\ref{it:k2}), the inverse of $(\alpha,\beta)\mapsto(u,\frac1r)$ is also smooth there, and its difference from the inverse of the map without the error terms is at most a constant multiple of $K_1^{-1}$, including the derivatives of all orders. Therefore, in this range, a uniformly smooth function is a smooth function of $(u,\frac1r)$ on $[\frac12,2]\times[0,1]$ whose derivatives of each order are bounded by constants independent of $K_1$.

\emph{Proof of (ii).} Substituting \eqref{eq:bgscaled} and \eqref{eq:bgLam} into \eqref{eq:bgform} and
\[
1-\frac{2M}R=-\frac4{\mathsf W}\,\pa_{u_{\rm c}}R\,\pa_{v_{\rm c}}R,\qquad U=n(r)=(\pa_{u_{\rm c}}u)^{-1}\pa_{u_{\rm c}}r,\qquad\pa_{u_{\rm c}}=-\alpha^2\pa_\alpha
\]
we find that, for each of the six quantities $w$, $w-w_\flat$ is the product of $K_1^{-1}$ and a function that is smooth on $[\frac12,2]\times[0,1]$ and whose derivatives are bounded independently of $K_1$. By Lemma~\ref{lem:bgcompact}, on $\Scri$ ($\frac1r=0$) we have $\varLambda=\frac rR=1$, $\frac{2M}R=0$, and $r\pa_u\frac Rr=0$, so $w=w_\flat$ there. Hence this function is divisible by $\frac1r$.

For $x_n$, $x_l$, from \eqref{eq:qcomp} and $q=\frac2{\sqrt3}f\,\bw_-$ we have
\[
x_n=\tfrac2{\sqrt3}\,r\,f\,n(t),\qquad\zeta^2x_l=\tfrac2{\sqrt3}\,r\,f\,l(t),\qquad n=(\pa_{u_{\rm c}}u)^{-1}\pa_{u_{\rm c}},\qquad l=\frac2{\mathsf W}(\pa_{u_{\rm c}}u)\,\pa_{v_{\rm c}}
\]
(where $t$ is read as $K_1^{-1/2}t$), and, when \eqref{eq:bgscaled} is substituted, the part without the error terms becomes \eqref{eq:xflat}. Since $r\beta=(2+\frac ur)^{-1}(1+K_1^{-1}\Xi)$ is smooth up to and including $\frac1r=0$, the difference has the form in (ii).

\emph{Proof of (iii).} On $\{u=1\}$, by \eqref{eq:bgscaled}, $\alpha$ is constant, and it differs from 1 by at most $CK_1^{-1}$. Since $\pa_{v_{\rm c}}r=\varLambda^{-1}\pa_{v_{\rm c}}R>0$, $r$ is a strictly increasing smooth function of $v_{\rm c}$, and $r\to\infty$ as $v_{\rm c}\to\infty$. Hence $R_{\rm b}$ is smooth on $[r_{\rm c},\infty)$. At the center $R=0$, so $r_{\rm c}$ is the value of $r-R$ in \eqref{eq:bgLam} at $\beta=\alpha$. Since $\varLambda\ge1$ implies $r\ge R$, we have $0\le r_{\rm c}\le CK_1^{-1}$.

We have $R_{\rm b}(r)-r=-\hat e^4\beta^3\,\Xi$. For $r\le20$, $v_{\rm c}$ is a smooth function of $r$, and for $r\ge1$, as seen above, $\beta$ is a smooth function of $\frac1r$; in both cases the derivatives of all orders are bounded independently of $K_1$. Hence the statements about $R_{\rm b}(r)-r$ follow. The last statement follows from $u-u_{\rm c}=K_1^{-1}c_0+K_1^{-2}\Xi$ and $r-\frac12(v_{\rm c}-u_{\rm c})=K_1^{-4}(\alpha-\beta)^3\Xi+\hat e^4\beta^3\Xi$.
\end{proof}

\section{The solution near the light cone}\label{sec:near}

In this section we study, in the maximal development $M$ of $\sd'\in\hat\cO$, the solution near the null hypersurface generated by the light that comes out of the central region of the collapse, and we show that it is close to the spherically symmetric solution $\cU[z_0]$, with constants that do not depend on the size of $\hat\cc(\sd')$. The main result is Proposition~\ref{prop:cone3}. The solution starts from a spacelike hypersurface around the central region and continues until the length $r$ along the outgoing rays becomes of the order of a length $r_0$ fixed in advance. Beyond that, we extend it to future null infinity in Section~\ref{sec:far}.

The light leaves the central region, whose length scale is of the order of $|\hat\cc(\sd')|^{2/\lambda_1}$, and reaches places where the length scale is of the order of 1. As $\eps_0\to0$, the ratio of these two lengths becomes arbitrarily large, so that the continuous dependence of solutions on the initial values alone would give estimates whose constants depend on $\hat\cc(\sd')$. We therefore divide the region into two parts according to the quantity $\zeta$, which is the distance to the null hypersurface measured in units of the length $r$ along the ray. The part where $\zeta$ is larger than a fixed number $\theta$ lies, after the length is rescaled at each place, in a fixed compact set, so that continuity with respect to the initial values can be used there. In the part $\zeta\le\theta$ we use the weighted estimates of Section~\ref{subsec:energy}. The constants in these estimates do not depend on how close one comes to the null hypersurface.

\begin{figure}[t]\centering
\setlength{\unitlength}{1mm}
\begin{picture}(160,58)(0,0)
\put(0,0){\pdfdraw{q 0.93 g 80.00 28.80 m 110.00 29.30 l 160.00 30.60 l 210.00 32.20 l 260.00 34.00 l 305.00 36.00 l 305.00 159.00 l 210.20 159.00 l h f Q}}
\put(0,0){\pdfdraw{q 0.84 g 14.00 55.00 m 24.00 54.60 l 28.00 53.00 l 58.00 30.60 l 64.00 28.60 l 66.00 28.57 l 110.00 29.30 l 160.00 30.60 l 210.00 32.20 l 260.00 34.00 l 281.30 34.95 l 195.00 121.20 l 23.30 78.30 l 24.00 78.50 l 24.00 114.00 l 14.00 104.00 l h f Q}}
\put(0,0){\pdfdraw{q 0.68 g 23.30 78.30 m 195.00 121.20 l 95.90 150.90 l h f Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 80.00 28.80 m 210.20 159.00 l S Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 14.00 28.00 m 14.00 164.00 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 14.00 28.00 m 62.00 28.50 l 110.00 29.30 l 160.00 30.60 l 210.00 32.20 l 260.00 34.00 l 305.00 36.00 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.60 w 1 j 1 J 14.00 55.00 m 24.00 54.60 l 28.00 53.00 l 58.00 30.60 l 64.00 28.60 l 66.00 28.57 l 110.00 29.30 l 160.00 30.60 l 210.00 32.20 l 260.00 34.00 l 292.00 35.42 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 23.30 78.30 m 195.00 121.20 l 95.90 150.90 l 14.00 69.00 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.00 w 1 j 1 J 14.00 62.00 m 108.00 156.00 l S Q}}
\put(0,0){\pdfdraw{q 0.00 g 15.70 62.00 m 15.70 62.94 14.94 63.70 14.00 63.70 c 13.06 63.70 12.30 62.94 12.30 62.00 c 12.30 61.06 13.06 60.30 14.00 60.30 c 14.94 60.30 15.70 61.06 15.70 62.00 c h f Q}}
\put(2.5,21.9){\makebox(0,0)[c]{\small $o_1$}}
\put(2.1,33.9){\makebox(0,0)[c]{\small $\cX_{\rm c}$}}
\put(9.9,12.3){\makebox(0,0)[c]{\small \scriptsize \shortstack{central\\[-2pt]region}}}
\put(21.9,14.5){\makebox(0,0)[c]{\small $\cS$}}
\put(49.4,24.3){\makebox(0,0)[c]{\small $\cX$}}
\put(39.5,42.3){\makebox(0,0)[c]{\small $\cT$}}
\put(92.4,40.2){\makebox(0,0)[c]{\small $\cE$}}
\put(39.9,56.4){\makebox(0,0)[l]{\small $C_0$}}
\put(65.6,36.7){\makebox(0,0)[c]{\small $\zeta=\theta$}}
\put(63.5,7.8){\makebox(0,0)[c]{\small $\Sigma$}}
\put(52.9,2.8){\makebox(0,0)[c]{\small (a) $\hat\cc(\sd')<0$}}
\put(0,0){\pdfdraw{q 0.84 g 343.00 53.60 m 372.00 31.40 l 379.00 29.03 l 445.00 31.00 l 445.00 92.75 l 361.20 71.80 l h f Q}}
\put(0,0){\pdfdraw{q 0.68 g 361.20 71.80 m 445.00 92.75 l 445.00 155.60 l h f Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 0.50 w 1 j 1 J 330.00 28.00 m 330.00 64.00 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 330.00 28.00 m 378.00 29.00 l 445.00 31.00 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 1.60 w 1 j 1 J 341.00 55.00 m 372.00 31.40 l 379.00 29.03 l 445.00 31.00 l S Q}}
\put(0,0){\pdfdraw{q [1.5 1.5] 0 d 0.00 G 1.60 w 1 j 1 J 334.00 60.40 m 341.00 55.00 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 445.00 92.75 m 361.20 71.80 l S Q}}
\put(0,0){\pdfdraw{q 0.00 G 0.60 w 1 j 1 J 343.00 53.60 m 445.00 155.60 l S Q}}
\put(0,0){\pdfdraw{q 0.00 g 331.70 64.00 m 331.70 64.94 330.94 65.70 330.00 65.70 c 329.06 65.70 328.30 64.94 328.30 64.00 c 328.30 63.06 329.06 62.30 330.00 62.30 c 330.94 62.30 331.70 63.06 331.70 64.00 c h f Q}}
\put(121.5,12.3){\makebox(0,0)[c]{\small \scriptsize \shortstack{central\\[-2pt]region}}}
\put(132.6,14.5){\makebox(0,0)[c]{\small $\cS$}}
\put(145.3,20.8){\makebox(0,0)[c]{\small $\cX$}}
\put(149.6,37.4){\makebox(0,0)[c]{\small $\cT$}}
\put(149.6,27.9){\makebox(0,0)[c]{\small $\zeta=\theta$}}
\put(144.6,7.8){\makebox(0,0)[c]{\small $\Sigma$}}
\put(136.9,40.9){\makebox(0,0)[r]{\small $u=u_\sharp$}}
\put(136.9,2.8){\makebox(0,0)[c]{\small (b) $\hat\cc(\sd')\ge0$}}
\end{picture}
\caption{The regions used in this section (schematic). The vertical dotted line is the center, the future is upward, and light travels at $45^\circ$. (a) The case $\hat\cc(\sd')<0$. The thick line is the initial hypersurface $\cS$, which continues up to the central line. The light gray region is the finite-time region $\cX$, the dark gray region is the region $\cT$ near the light cone, and the lightest gray region at the right end is the spherically symmetric part $\cE$ (which overlaps $\cX$ and $\cT$); the dotted line along its left edge is $\{u=2u_3\}$. The set $\cX_{\rm c}$ is the part of $\cX$ near the central line (Section~\ref{subsec:tube}). (b) The case $\hat\cc(\sd')\ge0$, near the center. The initial hypersurface $\cS$ ends before it reaches the central line (when $\hat\cc(\sd')=0$, it continues up to the point marked by the black dot). The number $u_\sharp$ is the upper bound of the labels of the rays in the region in which the estimates are proved (Section~\ref{subsec:farconst}).}\label{fig:near}
\end{figure}

The regions and points that we use are as follows (Figure~\ref{fig:near}).
\begin{itemize}[nosep]
\item \emph{The initial hypersurface $\cS$} (Section~\ref{subsec:tube}). This is a spherically symmetric spacelike hypersurface in $\cU[z_0]$, obtained by joining the hypersurface $\{y=0.213\}$ to the part of $\Sigma$ away from the center. A neighborhood of $\cS$ is mapped into $M$ by means of the solution in the central region constructed in Part~II.
\item \emph{The finite-time region $\cX$} (Section~\ref{subsec:start1}). This is the part of $\cU[z_0]$ from $\cS$ toward the future up to the place where $\zeta=\frac12\theta$.
\item \emph{The region $\cT$ near the light cone} (Section~\ref{subsec:farnear}). This is the part where $\zeta\le\theta$ and $r$ is at most of the order of $r_0$. It is described in coordinates adapted to the outgoing rays.
\item \emph{The spherically symmetric part $\cE$} (Section~\ref{subsec:farconst}). This is a subset of the part of $M$ that is determined solely by the data on the part $\{|x|>R_3\}$ of $\Sigma$. There the solution equals the development of $\sd_{\rm r}$.
\item \emph{The point $o_1$ and the light cone $C_0$} (Section~\ref{subsec:nearsum}). These are used only when $\hat\cc(\sd')<0$. The point $o_1$ lies on the central line in the central region that has turned around to expansion, and $C_0$ is the future light cone with vertex at that point.
\end{itemize}
Only the following three things change with the sign of $\hat\cc(\sd')$. First, the comparison solution $\cU[z_0]$ and the reference label $u_1$ from which $\zeta$ is measured (the table in Section~\ref{subsec:farconst}). Second, the initial hypersurface $\cS$ continues up to the central line only when $\hat\cc(\sd')<0$. Third, when $\hat\cc(\sd')<0$, the coordinates adapted to the outgoing rays are chosen so that they connect to a light cone whose vertex is a point on the central line. Throughout this section, when we say that a causal curve traced toward the past reaches or arrives at a set, the curve is understood to be past-inextendible.

\subsection{The comparison solution, the labels of the rays, and the spherically symmetric part $\cE$}\label{subsec:farconst}\label{subsec:start0}
\emph{The comparison solution.} Let $\sd'\in\hat\cO$ and write $\cc:=\hat\cc(\sd')$. If $\cc\ne0$, let $n:=n_{\rm e}(\sd'|_{B_*})$ and let $z_0$ be the number of Proposition~\ref{prop:shadow}. If $\cc=0$, let $n:=\infty$ and $z_0:=0$. The sign of $z_0$ is equal to the sign of $\cc$. Put $\hat\eps:=\eps_0+|z_0|$. We compare $M$ with the spherically symmetric solution $\cU[z_0]$ (\eqref{II:eq:family}; $\cU[0]$ denotes the self-similar solution). Let $(s,\by)$, $y=|\by|$, be the coordinates of $\cU[z_0]$, and put $z:=z_0e^{\lambda_1s}$. We write $(g_{\rm b},\bw_{\rm b})$ for its metric and the one-form representing the fluid. As $\eps_0\to0$, we have $\hat\eps\to0$ uniformly in $\sd'$ (Proposition~\ref{prop:shadow}). When $\cc\ne0$, it follows from \eqref{II:eq:arange} that $|z_0|e^{\lambda_1nS}$ is bounded above and below by constant multiples of $\eta$. Hence, as $\eps_0\to0$, we also have $n\to\infty$ uniformly in $\sd'$. Moreover, $|z|\le C\eta$ for $s\le(n+1)S+1$ ($C$ depends only on $S$). The number $\eta$ is chosen so small that every outgoing ray emanating from a point of the hypersurface $\{y=0.213\}$ with $s\le(n+1)S+1$ satisfies the condition $|z_\infty|\le\bar z$ of Section~\ref{subsec:bglabel} (by \eqref{eq:outrays}, $s_\infty-s$ is bounded).

When $\cc<0$, $\cU[z_0]$ is $\cU_-$ with lengths multiplied by $\ell$ (Section~\ref{subsec:units}). Namely, setting
\[
s_\ell:=\frac1{\lambda_1}\log\frac3{|z_0|},\qquad\ell=e^{-2s_\ell}
\]
we have $z_0e^{\lambda_1s_\ell}=-3$, so that the map $\theta_{s_\ell}$, which adds $s_\ell$ to $s$, is a map from $\cU_-$ to $\cU[z_0]$ satisfying $\theta_{s_\ell}^*g_{\rm b}=\ell^2g_-$ and $\theta_{s_\ell}^*\bw_{\rm b}=\ell^{1/2}\bw_-$ (\eqref{II:eq:Ushift}). By means of this map we identify points of $\cU_-$ with points of $\cU[z_0]$. If we write $(s_-,\by)$ for the coordinates of $\cU_-$, then $s=s_-+s_\ell$. Since $\cU_-$ lies in the range $t<T_*<0$ (Section~\ref{subsec:bgconf}), $(s_-,\by)$ can be used as coordinates on all of $\cU_-$. By \eqref{II:eq:arange}, $s_\ell-nS$ belongs to a bounded interval $[b_1,b_2]$ determined only by $\eta$ and $S$. As $\eps_0\to0$, we have $\ell\to0$ uniformly in $\sd'$.

\emph{How we measure the size of differences.} We measure the size of a symmetric 2-tensor $h$ and a one-form $\psi$ on $\cU[z_0]$ by $|(h,\psi)|_k$ of Lemma~\ref{lem:compareJ}. This is the sum of the absolute values of the derivatives of order at most $k$ of the components of $e^{4s}h$ and $e^s\psi$ in the coordinates $(s,\by)$, and it amounts to measuring lengths in units of the local scale $e^{-2s}$. This size does not change when a map adding a constant to $s$ is combined with a change of the unit of length (\eqref{eq:homothety}).

In what follows, $C$ in this section denotes a constant that does not depend on $\sd'$, $n$, $z_0$, or on $u_\sharp$, which is chosen below. We take $\eps_0$ small depending on all the numbers up to $\theta,r_0,R_4,R_\sharp$ below. When $\cc=0$, the conditions imposed on $\eps_0$ do not depend on $u_\sharp$ either.

\emph{The labels of the rays and the parameter along the rays.} We attach to the outgoing radial null geodesics of $\cU[z_0]$ the label $u$ of Section~\ref{subsec:bglabel}, and we take as the parameter along the rays the $r$ of the same section (when $\cc<0$, these are $u$ and $r$ of $\cU_-$ multiplied by $\ell$). Then $l:=-\nabla u$ is future-directed null, $l(r)=1$, and the ratio of $r$ to the area radius $R$ approaches 1 as $r\to\infty$. We set
\begin{equation}\label{eq:fard}
u_1:=\begin{cases}0&(\cc\ge0)\\3K_1\ell&(\cc<0)\end{cases},\qquad\sfd:=u_1-u,\qquad\zeta:=\frac{\sfd}r,\qquad\sigma:=-\log\zeta,\qquad X:=\log r
\end{equation}
and we consider the range $\sfd>0$. The quantity $\zeta$ corresponds to the distance to the null hypersurface $\{u=u_1\}$, measured in units of $r$. The hypersurface $\{u=0\}$ corresponds to the null hypersurface emanating from the point of the self-similar solution at which the density becomes infinite. When $\cc<0$, in order to obtain estimates up to places beyond this hypersurface, we shift the reference value of the label toward the future by $3K_1\ell$. The upper bound $u_\sharp$ of the labels in the region on which we prove the estimates, and two slightly larger numbers $u_\sharp<u_\sharp^+<\hat u_\sharp$ used in the proofs, are chosen as in the following table, and we put $\sfd_\sharp:=u_1-u_\sharp>0$. The three numbers in the row $\cc>0$ are the labels of the outgoing rays of $\cU[z_0]$ emanating from the points of the hypersurface $\{y=0.213\}$ with $s=(n+1)S+c$; the values of $c$ are indicated.
\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{33mm}l>{\raggedright\arraybackslash}p{36mm}ll@{}}\toprule
case & comparison solution & $u_1$ & upper bound $u_\sharp$ of the labels & $u_\sharp^+$ & $\hat u_\sharp$\\\midrule
$\cc>0$ & $\cU[z_0]$, $z_0>0$ & $0$ & label of the ray with $c=\frac14$ & $c=\frac5{16}$ & $c=\frac38$\\\addlinespace
$\cc=0$ & self-similar solution $\cU[0]$ & $0$ & any number with $-\frac18|u_3|\le u_\sharp<0$ & $\frac12u_\sharp$ & $\frac14u_\sharp$\\\addlinespace
$\cc<0$ & $\cU[z_0]$, $z_0<0$ & $3K_1\ell$ & $2K_1\ell$ & $\frac{17}8K_1\ell$ & $\frac94K_1\ell$\\\bottomrule
\end{tabular}
\end{center}
If $\cc\ge0$, these labels are negative numbers. When $\cc=0$, $|u_\sharp|$ can be taken arbitrarily small ($u_3$ is a negative number chosen immediately below). In every case, the ratio of the values of $\sfd$ at adjacent members of $u_\sharp$, $u_\sharp^+$, $\hat u_\sharp$ is at least a fixed number larger than 1. Moreover, on $\{u\le\hat u_\sharp,\ 0<\zeta\le\zeta_1\}$, $\cU[z_0]$ satisfies, as a function of $\log\sfd$ and $\zeta$, the conditions \ref{it:S1} and \ref{it:S2} of Section~\ref{subsec:nearcone}. The constants in these conditions do not depend on $\sd'$ or $u_\sharp$ (Lemma~\ref{lem:bg}, Lemma~\ref{lem:bgS}; $\zeta_1$ is the smaller of the numbers $\zeta_1$ of the two lemmas).

\emph{The numbers $u_3$, $\sfd_0$, $\sft_0$, and the conditions on $\theta$, $r_0$, $R_4$, $R_\sharp$.} In the self-similar solution $\cU[0]$, let $u_3<0$ be the label of the outgoing ray emanating from the sphere $|x|=R_3$ of $\Sigma$, and set
\[
\sfd_0:=6|u_3|,\qquad\sft_0:=-\log\sfd_0.
\]
If $\eps_0$ is small, then $u_1\le\frac1{16}|u_3|$ and $\sfd_\sharp\le\frac18|u_3|$, and $u\le2u_3$ in the range $\sfd\ge\sfd_0/e$ (because $6/e>2+\frac1{16}$). The places where the label is at most $2u_3$ are in the range that is not reached by the influence of the perturbation in $|x|\le R_3$. The conditions imposed on the numbers in \ref{it:const4} of Section~\ref{subsec:constorder} are as follows. The numbers are chosen in this order.
\begin{enumerate}[label=(r\arabic*),nosep]
\item\label{it:theta} $\theta$ satisfies $0<\theta\le\frac1{10}$, $\theta\le\frac12\zeta_1$, and $\theta^\varkappa/\varkappa\le\frac14$. The range $\zeta\le2\theta$ is contained in the range of small $\zeta$ referred to in Proposition~\ref{prop:structure}, and $\theta$ is at most the number $\zeta_*$ that arises when Lemma~\ref{lem:energy} is applied with order $N=N_1$ to the equations of that proposition. Furthermore, $3\theta$ is at most the number $\zeta_{\cS}$ of Lemma~\ref{lem:Sgeom}(ii). None of these conditions depends on $r_0$, $R_4$, or $R_\sharp$ (the final statement of Proposition~\ref{prop:structure}, and Lemma~\ref{lem:Sgeom}(ii)).
\item\label{it:r0} $r_0\ge1$ satisfies $\sfd_0/r_0\le\frac12\theta$ and is as large as required by Lemma~\ref{lem:rect}.
\item\label{it:R4} $R_4>R_3+1$ is so large that the following two properties hold. First, every ingoing radial null geodesic traced toward the past from a point of the self-similar solution on the future side of $\Sigma$ with $\zeta\ge\frac12\theta$ and $r\le e^6r_0$ reaches either the part $|x|\le R_4-1$ of $\Sigma$ or the hypersurface $\{y=0.213\}$. Second, in the self-similar solution, the label of the outgoing ray emanating from the sphere $|x|=R_4$ of $\Sigma$ is smaller than $-2\sfd_0$. Also, $t\ge\tS(R_4+2)$ on the part $|x|\le R_4+2$ of $\Sigma$.
\item\label{it:Rsharp} $R_\sharp\ge R_4+2$ satisfies $c_\sharp R_\sharp^{1/2}\ge-\tS(R_4+2)$ and is so large that it meets the condition for determining $\sd_{\rm r}$ (Section~\ref{subsec:refdata}).
\end{enumerate}
A number $R_4$ as in \ref{it:R4} exists for the following reason. In the part $y\ge0.213$, by \eqref{eq:outrays}, $\tau$ increases toward the past by at least a fixed factor each time $s$ decreases by 1. At a point with $\zeta\ge\frac12\theta$, $\tau$ is at least a positive number determined by $\theta$ (Lemma~\ref{lem:bg}(i)). Hence $s$ decreases only by a bounded amount before a ray as in the first property reaches $\Sigma$ or $\{y=0.213\}$, and $R=e^{-2s}/\tau$ is bounded as well, because $R\le r\le e^6r_0$ at the starting point (a ray starting from a point with $y<0.213$ remains in this range and reaches $\Sigma$ at a place with $|x|<R_3$). The other two properties hold because, as $|x|\to\infty$ on $\Sigma$, $\tS$ decreases to $-\infty$ (Lemma~\ref{lem:exactS}) and the label is at most $-C^{-1}\tS^2$ (Lemma~\ref{lem:bg}(i)).

Since $t$ increases toward the future, it follows from the last condition of \ref{it:R4}, from \ref{it:Rsharp}, and from \ref{it:refc} of Section~\ref{subsec:fardata} that, in the development of $\sd_{\rm r}$, the solution equals the self-similar solution at all places reached by proceeding toward the future from the part $|x|\le R_4+2$ of $\Sigma$.

\emph{The labels of the rays in the development of $\sd_{\rm r}$.} The part $J^+(\Sigma)$ of the development of $\sd_{\rm r}$ has the properties \ref{it:n1} and \ref{it:n2} of Section~\ref{subsec:bglabel}. Indeed, using the variables $X$, $\eta$ of \eqref{I:eq:outvar} (here, and only here, $X$ denotes this variable, which is determined by $t$), $t$ is a function of $X$ alone, $fR=-t\,\sw$, $f=-t\,e^{-X}\eta\,\sw$, and $M=e^X\sN$. By Proposition~\ref{prop:outer}(iii), (iv), the quantities $f^2g$, $t$, $f$, $M$ are smooth across the hypersurface $\Scri=\{\eta=0\}$, which corresponds to $R=\infty$, and $fR>0$ on $\Scri$. By \eqref{eq:rays}, the direction of the ingoing rays is tangent to $\Scri$, and along the outgoing rays $\eta$ decreases to 0 with positive speed. Hence, for $D$ and $e$ of \eqref{eq:bgDe}, we have $(D-e)f=0$ and $(D+e)f<0$ on $\Scri$, that is, $Df=ef<0$. This proves \ref{it:n1}. Property \ref{it:n2} is Lemma~\ref{lem:bounds}(i), (iii).

We therefore use the label $u$ of \eqref{eq:bondi} and the parameter $r$ of \eqref{eq:elldef} also for the outgoing rays of this development. The constant added to $u$ is chosen so that, on the outgoing rays emanating from the part $|x|\le R_4+2$ of $\Sigma$, the label coincides with the $u$ of the self-similar solution $\cU[0]$. Lemma~\ref{lem:bglabel} and Lemma~\ref{lem:bgcompact} hold for this solution as well. In particular, in parts where $u$ stays in a compact interval of labels of rays of this development and $R$ is bounded below by a positive number, $r/R\to1$ as $r\to\infty$, and among the frame coefficients and connection coefficients of Section~\ref{subsec:nu}, those that do not vanish in a spherically symmetric solution, namely $p_+,U,\varrho_0,\mu_0,\gamma_+$, are bounded functions of $u$ and $1/r$ that are smooth up to and including $1/r=0$.

\emph{The spherically symmetric part $\cE$.} The future domain of dependence in $M$ of the part $\{|x|>R_3\}$ of $\Sigma$ (the set of all points $p\in J^+(\Sigma)$ such that every past-inextendible causal curve through $p$ meets this part) is isometric to the corresponding part of the development of $\sd_{\rm r}$, that is, the part outside the hypersurface generated by the outgoing rays emanating from $|x|=R_3$, because the data there are equal to $\sd_{\rm r}$. Indeed, for a point $p$ of this part of the development of $\sd_{\rm r}$, Lemma~\ref{lem:glue} with $D_+=J^-(p)\cap J^+(\Sigma)$ and $A=J^-(p)\cap\Sigma$ embeds $D_+$ into the domain of dependence in $M$ by an isometry that is the identity on $A$. Since the development of $\sd_{\rm r}$ is also a maximal development (Proposition~\ref{prop:mghd}), the same holds with the two developments interchanged. By the uniqueness of the embeddings, the two maps are inverse to each other. We write $u^{\rm o},r^{\rm o},\omega^{\rm o}$ for the functions that assign to a point of this domain of dependence the values of $u,r,\omega$ in the development of $\sd_{\rm r}$ (the superscript o indicates that they are determined solely by the data on the outer part of $\Sigma$). Let $\cE$ be the part of this domain of dependence where the label $u^{\rm o}$ is at most $2u_3$, and regard it as a part of the development of $\sd_{\rm r}$. At points of $\cE$ we also write simply $u,r$ for $u^{\rm o},r^{\rm o}$, and we define $\sfd$ and $\zeta$ from these by \eqref{eq:fard}. A point of $\cE$ with label smaller than $2u_3$ has a neighborhood in $J^+(\Sigma)$ that is contained in $\cE$.

\begin{lemma}\label{lem:cE}
\begin{enumerate}[label=(\roman*),nosep]
\item An inextendible causal curve traced toward the past in $M$ from a point of $\cE$ remains in $\cE$ until it reaches $\Sigma$, and it arrives at the part $|x|>R_3$ of $\Sigma$.
\item $R\ge R_3$ on $\cE$. The outgoing ray through a point of $\cE$ continues within $\cE$, with $r\to\infty$ along it.
\item At the points of $\cE$ that lie on outgoing rays emanating from the part $|x|\le R_4+2$ of $\Sigma$, the solution equals the self-similar solution $\cU[0]$. The values of $u$ and $r$ are also equal to those of $\cU[0]$. All points of $\cE$ whose label is at least $-2\sfd_0$ are of this kind.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Since $\cE$ is contained in the future domain of dependence of the part $\{|x|>R_3\}$ of $\Sigma$, the curve passes through this domain of dependence and arrives at the part $\{|x|>R_3\}$ of $\Sigma$. Since $-\nabla u$ is future-directed null, $u$ does not increase along a past-directed causal curve within the domain of dependence. Hence the label remains at most $2u_3$.

(ii) When an outgoing ray is traced toward the past, the area radius $R$ decreases (Lemma~\ref{lem:bounds}(i)). By (i), this ray passes through $\cE$ and arrives at a point of $\Sigma$ where $R=|x|>R_3$; the first half follows. The second half follows from the fact that the label is constant along the ray and from Lemma~\ref{lem:bounds}(iii).

(iii) On the whole of the outgoing rays emanating from the part $|x|\le R_4+2$ of $\Sigma$, the solution equals the self-similar solution, as we saw above. The values of $u$ agree by definition, and those of $r$ agree because it is determined solely by integration along the ray. Since $\Sigma$ is spacelike, the label of the outgoing rays emanating from it decreases strictly with respect to $|x|$. Hence, by the second condition of \ref{it:R4}, the outgoing rays with label at least $-2\sfd_0$ emanate from the part $|x|<R_4$ of $\Sigma$.
\end{proof}

\subsection{The proposition on the solution near the light cone}\label{subsec:farnear}
Let the functions that determine the range of $X$ be
\[
\sigma_0:=\log\frac1\theta,\qquad X_{\rm in}(\sigma):=\sigma+\log\sfd_\sharp,\qquad X_{\rm out}(\sigma):=\log r_0+4+\frac1\varkappa e^{-\varkappa\sigma}
\]
and take $\sigma_1$ such that $X_{\rm out}(\sigma_1)-X_{\rm in}(\sigma_1)=1$. Since $\sfd=e^{X-\sigma}$, the condition $X\ge X_{\rm in}(\sigma)$ is the same as $u\le u_\sharp$. The relations $X_{\rm in}'=1$ and $X_{\rm out}'=-\zeta^\varkappa$ are of the form assumed in Proposition~\ref{prop:structure}. Since $r_0\ge2\sfd_0/\theta$ and $\sfd_\sharp\le\frac18|u_3|$, we have $\sigma_1>\sigma_0+1$.

\begin{proposition}\label{prop:cone3}
Let $\theta$, $r_0$, $R_4$, $R_\sharp$ be numbers satisfying the conditions \ref{it:theta} to \ref{it:Rsharp}. If $\eps_0$ is small depending on these numbers, then the following holds for all $\sd'\in\hat\cO$. On
\[
\cT:=\{(\sigma,X):\sigma_0\le\sigma<\sigma_1,\ X_{\rm in}(\sigma)\le X\le X_{\rm out}(\sigma)\}\times\Sph^2
\]
there is a smooth solution $(g',\bw')$ of \eqref{II:eq:ricq} such that the coordinates $(\sigma,X,\omega)$, that is, $u=u_1-e^{X-\sigma}$, $r=e^X$, and $\omega$, satisfy the conditions of Section~\ref{subsec:nu}, and the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item The difference between each frame quantity $w$ of Section~\ref{subsec:nu} and its value $w_{\rm b}$ for $\cU[z_0]$ at the point with the same $u,r$ is at most $C\hat\eps\,(r/r_0)^{2\varkappa}\zeta^{-p(w)}$, including derivatives of order at most $N_1-3$ with respect to $\pa_\sigma$, $\pa_X$, and rotations. Here $p(w)$ is that of \eqref{II:eq:pexp}.
\item On $\{u\le2u_3\}$, $w$ is equal to the value of the self-similar solution $\cU[0]$ at the point with the same $u,r$ (for $x_l$, $x_m$ and $\varphi_{ab}$, which are normalized by powers of $\zeta$, the $\zeta$ determined by the $u_1$ of \eqref{eq:fard} is used for the values of $\cU[0]$ as well).
\item There is a diffeomorphism $\iota$ from the part $X\le\log r_0+3$ of $\cT$ onto its image in $M$, such that $(g',\bw')$ is the pullback of the metric and the fluid of $M$. The part $u\le2u_3$ is mapped to the points of $\cE$ with the same $u,r,\omega$.
\end{enumerate}
\end{proposition}

In later sections we increase the upper bound $u_\sharp$ of the labels slightly, or, when $\cc=0$, we let $u_\sharp$ approach 0. For this purpose we also prove the following.

\begin{lemma}\label{lem:usharp}
Proposition~\ref{prop:cone3} holds, with the same $\eps_0$ and $C$, when $u_\sharp$ is replaced by any number $u'$ with $u_\sharp\le u'<u_\sharp^+$. When $\cc=0$, $\eps_0$ and $C$ do not depend on $u_\sharp$. The solutions $(g',\bw')$ and the maps $\iota$ obtained for two numbers taken as the upper bound of the labels coincide on the common part of the sets $\cT$.
\end{lemma}

\emph{Outline of the proof.} The proof of Proposition~\ref{prop:cone3} and Lemma~\ref{lem:usharp} is divided into the following five steps, each of which occupies one subsection.
\begin{enumerate}[label=(\alph*),nosep]
\item We construct the initial hypersurface $\cS$ and map a neighborhood of it into $M$ (Section~\ref{subsec:tube}).
\item We construct the solution arising from the data on $\cS$ up to the place where $\zeta=\frac12\theta$, and embed it in $M$ (Section~\ref{subsec:start1}).
\item Near the hypersurface $\{\zeta=\theta\}$, we choose coordinates and a frame adapted to the outgoing rays, and estimate the initial values of the difference from $\cU[z_0]$ (Section~\ref{subsec:start2}).
\item Using the weighted estimates, we extend the solution to all of $\cT$ and prove (i) and (ii) (Section~\ref{subsec:cont}).
\item We embed the solution on $\cT$ into $M$ and prove (iii) (Section~\ref{subsec:embed}).
\end{enumerate}
In Section~\ref{subsec:embed} we also collect the properties of the image of the embedding that are used in later sections. In Section~\ref{subsec:nearsum} we collect, for the case $\cc<0$, the estimates near the point $o_1$ and near the light cone $C_0$.

\subsection{The initial hypersurface and the map from its neighborhood into $M$}\label{subsec:tube}
In this subsection we construct the initial hypersurface $\cS$ in $\cU[z_0]$ (Lemma~\ref{lem:Sgeom}). Then we map a neighborhood of $\cS$ into $M$ (Lemma~\ref{lem:tube}), using the embeddings $j_-$ and $J_i$ of the solutions in the central region given in Lemma~\ref{lem:Jn}.

\emph{The hypersurface $\cS_0$.} In the part $|z|\le\bar z$, $y\ge0.21$ of $\cU[z_0]$, $y$ increases strictly along future-directed causal curves (\eqref{eq:outrays}; $\tau=1/y$ decreases along both ingoing and outgoing rays). Hence the hypersurface $\{y=0.213\}$ is spacelike, and its past side is the side $y<0.213$, that is, the side of the center. Let $\Sigma$ be the hypersurface expressed as $t=\tS(R)$ in the coordinates $(t,R)$; in $\cU[z_0]$ too, we write $\Sigma$ for the hypersurface expressed by this equation. In this section $\tS$ denotes the function $\tS^{\mathrm{ss}}$ of Section~\ref{subsec:exactpolar}, which expresses the hypersurface in the self-similar solution; for $R\le R_\sharp$ it is equal to the function expressing the hypersurface of $\sd_{\rm r}$ (Lemma~\ref{I:lem:slice}(i)). Along $\Sigma$, $y$ is a strictly increasing function of $|x|$, with $y<0.70$ and $\tS<-1.9$ (Lemma~\ref{lem:exactS}, Proposition~\ref{I:prop:profile}(v)). We join these two hypersurfaces smoothly near the sphere $\Sigma\cap\{y=0.213\}$ as follows. Set
\[
\tau_{\rm a}:=t-\tS(R),\qquad\tau_{\rm b}:=y-0.213.
\]
Near this sphere, both increase strictly along future-directed causal curves. We choose a small number $h_0\in(0,5\times10^{-4}]$, depending only on the self-similar solution, and take a smooth convex function $\mathsf h:\R\to\R$ with $\mathsf h(x)=\max\{x,0\}$ for $|x|\ge h_0$. By convexity, $0\le\mathsf h'\le1$ and $\mathsf h(x)\ge\max\{x,0\}$. The function
\[
\tau_{\rm b}-\mathsf h(\tau_{\rm b}-\tau_{\rm a})
\]
is a smoothing of $\min\{\tau_{\rm a},\tau_{\rm b}\}$, and its differential is $(1-\mathsf h')d\tau_{\rm b}+\mathsf h'd\tau_{\rm a}$, so that it too increases strictly along future-directed causal curves. Hence the hypersurface on which this function vanishes is spacelike. Where $|\tau_{\rm a}-\tau_{\rm b}|\ge h_0$, this hypersurface coincides with $\{\tau_{\rm a}=0\}$ or with $\{\tau_{\rm b}=0\}$, and in the remaining places $0\le\tau_{\rm a},\tau_{\rm b}\le2h_0\le10^{-3}$. We then let $\cS_0$ be the hypersurface that is equal to this hypersurface near this sphere, to $\Sigma$ outward along $\Sigma$ up to $|x|=R_4+1$, and to $\{y=0.213\}$ toward the future side along $\{y=0.213\}$. The hypersurface $\cS_0$ is equal to $\Sigma$ for $y\ge0.22$ and to $\{y=0.213\}$ for $s\ge-\frac12$, and its remaining part lies on $\Sigma$ or to its future, where $0.213\le y\le0.22$ and $s<-\frac12$ (since $t\le-1.9+10^{-3}$, we have $s=-\log(-t)<-\frac12$).

\emph{The hypersurface $\cS$.} When $\cc\ge0$, let $\cS$ be the part $s\le(n+1)S+\frac12$ of $\cS_0$ (all of $\cS_0$ if $\cc=0$). When $\cc<0$, we continue $\cS$ up to the central line as follows. The hypersurfaces $\{s=\text{constant}\}$ are spacelike, because $\bw_{\rm b}=-dt$ is timelike. Near the sphere $\{s=nS+\frac12,\ y=0.213\}$ set
\[
\tau_1:=s-nS-\tfrac12,\qquad\tau_2:=y-0.213,\qquad\tau_3:=\tau_2+\mathsf h(\tau_1-\tau_2).
\]
The function $\tau_3$ is a smoothing of $\max\{\tau_1,\tau_2\}$, and for the same reason as above it increases strictly along future-directed causal curves. Let $\cS$ be the spherically symmetric spacelike hypersurface that is equal to $\{\tau_3=0\}$ near this sphere, to $\{s=nS+\frac12\}$ further inside, and to $\cS_0$ outside. Since $\tau_1,\tau_2\le0$ on $\{\tau_3=0\}$, the part of $\cS$ constructed here, that is, the part which is not contained in $\cS_0$, lies in the range $y\le0.213$, $s\le nS+\frac12$.

In either case, set $\tilde\cS:=\cS\cup(\Sigma\cap\{|x|>R_4+1\})$. We write $\cU^+$ for the set of all points of $\cU[z_0]$ that lie on $\tilde\cS$ or to its future (when $\cc>0$, with the additional requirement that the label be at most the label of the outgoing ray emanating from the boundary sphere $\{y=0.213,\ s=(n+1)S+\frac12\}$ of $\cS$). If $\cc\ge0$, then $y\ge0.213$ on $\cU^+$. When $\cc<0$, we also use the part near the central line
\[
\cX_{\rm c}:=\{p\in\cU^+:\ u(p)\le48K_1\ell,\ R(p)\le24K_1\ell\}.
\]
When $\cc\ge0$, we set $\cX_{\rm c}:=\emptyset$.

\begin{lemma}\label{lem:Sgeom}
If $\eps_0$ is small, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $\tilde\cS$ is spacelike with respect to $g_{\rm b}$. An inextendible causal curve with respect to $g_{\rm b}$ traced toward the past from $p\in\cU^+$ meets $\tilde\cS$ exactly once, and it stays in $\cU^+$ until it does. If $q_-(p)$ denotes the point where the ingoing radial null geodesic traced toward the past from $p$ meets $\tilde\cS$ (if $p$ lies on the central line, this point is determined only up to a rotation), then every other such curve meets $\tilde\cS$ on the sphere through $q_-(p)$ or at a point that lies closer to the center along $\tilde\cS$.
\item There is a positive number $\zeta_{\cS}$ such that $\zeta\ge\zeta_{\cS}$ on $\tilde\cS$. When $\cc<0$, we also have $\zeta\ge\zeta_{\cS}$ at those points with $u\le\frac94K_1\ell$ of the portion, up to where it reaches $\cS$, of any causal curve with respect to $g_{\rm b}$ traced toward the past from a point of $\cX_{\rm c}$. The number $\zeta_{\cS}$ depends only on $K_1$ and on the numbers fixed in Part~II. It does not depend on $\theta,r_0,R_4,R_\sharp$ or on $\sd'$, $u_\sharp$.
\item If $\cc<0$, then $u\le\frac14K_1\ell$ on $\cS$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\Sigma$ is a spacelike hypersurface in the self-similar solution. As $|x|\to\infty$, $y$ approaches $y_{\rm p}<0.70$, and $\Sigma$, with lengths magnified by the factor $e^{2s}$, approaches the hypersurface $\{y=y_{\rm p}\}$. Since $\{y=y_{\rm p}\}$ is also spacelike, $\Sigma$ is spacelike uniformly in $|x|$. Since $|z|\le|z_0|$ on $\Sigma$, it follows from Lemma~\ref{lem:cmp} that it is spacelike also in $\cU[z_0]$ if $|z_0|$ is small. That the remaining part is spacelike was explained in its construction (since $h_0$ was chosen depending only on the self-similar solution, the same holds in $\cU[z_0]$ if $|z_0|$ is small).

When $\cc<0$, $\tilde\cS$ extends from the central line to $R=\infty$ and divides $\cU[z_0]$ into two sides. When $\cc\ge0$, the label $u$ decreases strictly outward along $\tilde\cS$, so that $\tilde\cS$ divides the part of $\cU[z_0]$ formed by the outgoing rays which meet it into two sides. Since $\tilde\cS$ is spacelike, a causal curve traced toward the past passes through it only from the future side to the past side. Hence such a curve, started from a point of $\cU^+$, meets $\tilde\cS$ at most once, and it stays in $\cU^+$ until it does (when $\cc\ge0$, it does not leave the part just mentioned, because $u$ does not increase toward the past). We show that it necessarily meets it. In a spherically symmetric metric, the radial direction of propagation of a causal curve lies between those of the ingoing and outgoing rays.

First, suppose that $|z|\le\bar z$ and $y\ge0.213$ on the curve. By \eqref{eq:outrays}, $\tau=1/y\le1/0.213$ increases, when traced toward the past, by at least a fixed factor each time $s$ decreases by 1. Hence the curve meets $\tilde\cS$ before $s$ has decreased by more than a bounded amount. Next, let $\cc<0$ and start from a general point. By \ref{it:bga} of Section~\ref{subsec:bgconf}, $\Scri$ is a hypersurface generated by ingoing rays, and $\cU_-$ lies on its past side. Hence a curve traced toward the past does not approach $\Scri$, and while $t$ varies over a bounded range, it stays in a compact subset of $\cU_-$. Since the curve is inextendible, $t\to-\infty$ unless it meets $\tilde\cS$. Since $\eta$ is small compared with $\bar z$, the time at which $z=-\bar z$ is later than the time at which $s=nS+\frac12$. If the curve has not met $\cS$ while $s$ decreases to $nS+\frac12$, then $y\ge0.212$ there, and from that point on the argument given above applies.

The last assertion holds because the radial direction of propagation of the curve lies between those of the ingoing and outgoing rays, so that the curve stays on the central side of the ingoing ray traced toward the past from $p$.

(ii) On the part of $\tilde\cS$ lying on $\Sigma$, the part lying on the hypersurface $\{y=0.213\}$, and the junction between them, $y\le0.70$, that is, $\tau\ge1/0.70$. Since $|z_\infty|\le\bar z$, it follows from Lemma~\ref{lem:bg}(i) and $u_1\ge0$ that $\zeta\ge-u/r\ge C^{-1}\tau$, which is at least a fixed positive number. We consider the remaining part, in the case $\cc<0$, in $\cU_-$ and in the units of length of $\cU_-$. On the part of $\cS$ not contained in $\cS_0$ we have $y\le0.213$ and $nS+\frac12-h_0\le s\le nS+\frac12$. Since $s_\ell-nS\in[b_1,b_2]$, this part is contained in a compact set determined only by $b_1,b_2$. On $\cX_{\rm c}$ we have $u\le48K_1$ and $R\le24K_1$, so that it stays away from $\Scri$ and $i^+$, and, where $y\ge0.213$, $e^{-2s_-}=R/y$ is also bounded. Hence $\cX_{\rm c}$ and the portions, up to where they reach $\cS$, of the curves traced toward the past from it are also contained in a compact set determined only by $K_1,b_1,b_2$. On the part $u\le\frac94K_1$ of these compact sets we have $3K_1-u\ge\frac34K_1$ and $r$ is bounded, so that $\zeta$ is bounded below by a positive number.

(iii) On the part of $\cS$ lying on $\Sigma$, the part lying on $\{y=0.213\}$, and the junction between them, the label is negative (the label of a ray with $|z_\infty|\le\bar z$ is negative by \eqref{eq:udef}). At points of the remaining part, $y\le0.213$ and $z\ge-\bar z$. Let $u_{\rm m}$ be the label of the outgoing ray of $\cU_-$ emanating from the central point at the time when $z=-\bar z$. The outgoing ray through the point under consideration leaves the center at an earlier time, so that its label is at most $u_{\rm m}\ell$. Since $u_{\rm m}$ is determined by $\cU_-$ alone, it suffices to require $K_0\ge4u_{\rm m}$ when $K_0$ is chosen in Section~\ref{subsec:bgshift}.
\end{proof}

In the next lemma we use the maps $\hat\Theta_i$ and $j_i=J_i\circ\hat\Theta_i^{-1}$ of Lemma~\ref{lem:compareJ} and the number $s_*\in(0,\frac14]$. Here $\hat\Theta_i$ is an embedding of a neighborhood of $[0,S+1]\times\bar B$ into $\cU[z_0]$ that differs by at most $C\eta$ from the map $\theta_{iS}$, which adds $iS$ to $s$. The map $j_i$ is the map $J_i$, which embeds into $M$ the solution in the central region after the $i$-th rescaling, written in the coordinates of $\cU[z_0]$. In this subsection, the image of $J_i$ means the image $J_i([0,S+1]\times\bar B)$ of the closed cylinder, as in Lemma~\ref{lem:Jn}(ii) and (iii), although $J_i$ is defined on a slightly larger set.

\begin{lemma}\label{lem:tube}\label{lem:startsurf}
If $\eps_0$ is small, there is a smooth diffeomorphism $\sj$ from a neighborhood of $\cS$ onto an open subset of $M$ such that the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $\bigl|(\sj^*g_M-g_{\rm b},\ \sj^*\bw_M-\bw_{\rm b})\bigr|_{\jj-7}\le C\hat\eps\,e^{-8\varkappa s}$.
\item On $\Sigma$, $\sj$ is the identity map. For $s\le0$, $\sj$ is equal to the map $j_-$ that embeds into $M$ the solution of Lemma~\ref{lem:early}, the coordinates $(s,\by)$ being regarded as the coordinates of that solution (where $|\by|>0.23$, $j_-$ is understood to be extended outward along $\Sigma$). For $s\ge\frac12s_*$, we have $\sj=j_i$ on $iS+\frac12s_*\le s\le(i+1)S+\frac12s_*$ for every $i$ with $i<n$, and, if $n<\infty$, $\sj=j_n$ for $s\ge nS+\frac12s_*$.
\item $\sj(\cS)$ is contained in $J^+(\Sigma)$ and is acausal in $M$. An inextendible causal curve traced toward the past in $M$ from a point of $\sj(\cS)$ does not meet $\sj(\cS)$ except at its starting point. If the starting point does not belong to $\Sigma$, the curve passes, on the past side (the central side) of $\sj(\cS)$, through the images of the $J_i$ in decreasing order of $i$, finally passes through the image of $j_-$, and reaches $\Sigma$ at a point with $y\le0.22$.
\item If $n<\infty$, then $J^+(\Sigma)\cap J^-(\sj(\cS))$ is compact.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: the solution near $\Sigma$.} We extend $j_-$ outward along $\Sigma$. Take a small $\delta_1>0$ and a large $c_1$, and set
\[
W_1:=\{|t-\tS(R)|\le\delta_1,\ R\le R_4+2-c_1|t-\tS(R)|\}.
\]
We take $c_1$ larger than $|dR/d(t-\tS(R))|$ along the radial null directions there. Then a causal curve traced from a point of $W_1$ toward $\Sigma$, either to the past or to the future, does not leave $W_1$ before it reaches $\Sigma$. The difference between $\sd'$ and the data that the self-similar solution determines on $\Sigma$ is smaller than $\eps_0$ for $|x|\le R_3$ and is 0 for $R_3\le|x|\le R_4+2$ (because $R_\sharp\ge R_4+2$). Hence, if $\delta_1$ and $\eps_0$ are small, the solution of the equations \eqref{eq:reduced}, reduced with the self-similar solution as reference, with the initial values determined from $\sd'$ in the same way as in Section~\ref{subsec:data}, exists on $W_1$, and its difference from the self-similar solution is at most $C\eps_0$, including derivatives of order at most $\jj$ \cite{Kato,Majda}. By Lemma~\ref{lem:gauge}, this is a solution of \eqref{eq:EE}. On the common part of $W_1$ and the set $\cD_0$ of Section~\ref{subsec:Jn} (the part of $\{s\le1,\ |\by|\le0.23\}$ that lies on $\Sigma$ or to the future of $\Sigma$), it is a solution of the same equations with the same initial values as the solution of Lemma~\ref{lem:early}, and hence equal to it (by Lemma~\ref{lem:outflow}(i), (iii), the causal curves traced from there to $\Sigma$ stay in $|\by|\le0.23$). Thus a single solution is determined on $W_0:=\cD_0\cup W_1$. Since $\Sigma$ is a Cauchy hypersurface of $M$, it is acausal in $M$. We apply Lemma~\ref{lem:glue} with $A=\Sigma\cap\{|x|\le R_4+2\}$ and $D_+=W_0\cap J^+(\Sigma)$. The isometry $\iota_0$ near $A$ is obtained from the uniqueness of solutions, because this solution and $M$ have the same data on $\Sigma$. In this way we obtain a map that embeds into $M$ the solution on a neighborhood of $W_0\cap J^+(\Sigma)$ and is the identity map on $A$. By the uniqueness of the embedding, it is equal to $j_-$ on $\cD_0$, so we denote it also by $j_-$.

\emph{Step 2: the definition of $\sj$.} Take a smooth function $\chi(s)$ with $0\le\chi\le1$ that is 0 for $s\le\frac14s_*$ and 1 for $s\ge\frac13s_*$, and set, for the components in the coordinates $(s,\by)$,
\[
\Theta^\flat:=(1-\chi)\,\mathrm{id}+\chi\,\hat\Theta_0^{-1}.
\]
Near $\cS$ we define $\sj$ as follows.
\begin{enumerate}[label=(\alph*),nosep]
\item For $s\le\frac12s_*$, $\sj:=j_-\circ\Theta^\flat$ (which is $j_-$ for $s\le\frac14s_*$).
\item For $0\le i<n$, on $iS+\frac12s_*\le s\le(i+1)S+\frac12s_*$, $|y-0.213|\le6\times10^{-4}$, $\sj:=j_i$.
\item If $n<\infty$, then, on $s\ge nS+\frac12s_*$, $|y-0.213|\le6\times10^{-4}$, $\sj:=j_n$. When $\cc<0$, we set $\sj:=j_n$ also on the whole of $\{nS+\frac14\le s\le nS+\frac34,\ y\le0.2136\}$.
\end{enumerate}
If $\eta$ is small, the maps on the right-hand sides are defined in the respective places (Lemma~\ref{lem:compareJ}(i)). Near the interfaces, adjacent expressions are equal. Indeed, by Lemma~\ref{lem:compareJ}(i), (iii), we have $j_{i+1}=j_i$ where $s$ is between $(i+1)S+\frac13s_*$ and $(i+1)S+\frac23s_*$ and $|y-0.213|\le6\times10^{-4}$, and $j_-\circ\hat\Theta_0^{-1}=J_0\circ\hat\Theta_0^{-1}=j_0$ where $s$ is between $\frac13s_*$ and $\frac23s_*$ and $|y-0.213|\le6\times10^{-4}$. Hence $\sj$ is smooth, and (ii) holds.

\emph{Step 3: (i).} For $s\ge\frac12s_*$, (i) is \eqref{eq:jclose}. For $s\le\frac12s_*$, the difference between $j_-^*(g_M,\bw_M)$ and the self-similar solution is at most $C\eps_0$, and the difference between $(g_{\rm b},\bw_{\rm b})$ and the self-similar solution is at most $C|z_0|$. Since the difference between $\Theta^\flat$ and the identity map is at most $C|z_0|$, including derivatives of order at most $\jj-3$ (the case $i=0$ of Lemma~\ref{lem:compareJ}(i)), (i) follows. For $|x|\le R_4+1$, $s$ is bounded, so that $e^{-8\varkappa s}$ is bounded below by a positive constant.

\emph{Step 4: $\sj$ is a diffeomorphism onto its image.} Each right-hand side in Step 2 is a composition of local diffeomorphisms ($\Theta^\flat$ is close to the identity map, including first derivatives), so $\sj$ is a local diffeomorphism. We show that it is one-to-one near $\cS$. We use the following fact.
\begin{equation}\label{eq:tubestage}
\begin{minipage}{0.86\linewidth}
If $0\le s'\le S+s_*$ and $0.2122\le|\by'|\le0.2138$, and if $J_i(s',\by')$ belongs to the image of $J_k$ for some $k>i$, then $s'\ge S$, $J_i(s',\by')=J_{i+1}(s'-S,\by')$, and $k=i+1$.
\end{minipage}
\end{equation}
Indeed, $\Psi_\alpha$ is the identity map for $|\by'|\ge0.21$, so that $J_i^{-1}(\sfS_{i+1})$ is $\{s=S\}$ there. If $s'<S$, then by Lemma~\ref{lem:Jn}(iii), $J_i(s',\by')$ does not belong to the image of $J_k$. Hence $s'\ge S$, and the second relation follows from Lemma~\ref{lem:compareJ}(iii). Since $s'-S\le s_*<S$, if $k\ge i+2$, applying the same argument to $J_{i+1}$ gives a contradiction.

Let $p\ne p'$ with $\sj(p)=\sj(p')$. If the same expression is used at $p$ and $p'$, we have a contradiction, because $j_-$ and $j_i$ are one-to-one and $\Theta^\flat$, being close to the identity map, is one-to-one as well. Suppose that $j_i$ of (b) is used at $p$ and $j_k$ with $k>i$ at $p'$. Putting $(s',\by'):=\hat\Theta_i^{-1}(p)$, we obtain from \eqref{eq:tubestage} that $k=i+1$ and $\sj(p')=J_{i+1}(s'-S,\by')$. Since $J_{i+1}$ is one-to-one and $\hat\Theta_{i+1}(s'-S,\by')=\hat\Theta_i(s',\by')=p$ by Lemma~\ref{lem:compareJ}(iii), we get $p'=p$, a contradiction. Finally, suppose that (a) is used at $p$ and $j_k$ at $p'$, and put $q:=\Theta^\flat(p)$. Since $j_-(q)=\sj(p')$ belongs to the image of $J_k$, it belongs to $D^+(\sfS_0)$ by Lemma~\ref{lem:Jn}(ii). In particular it belongs to $J^+(\Sigma)$, so that $q$ lies on $\Sigma$ or on its future side. If $s<0$ at $q$, then a causal curve traced toward the past from $j_-(q)$ proceeds within the image of $j_-$, with $s$ decreasing, down to $\Sigma$, and therefore does not meet $\sfS_0$, a contradiction ($\sfS_0$ is equal to $\{s=0\}$ for $|\by|\ge0.21$, and everywhere it differs from $\{s=0\}$ by at most $C\eps_0$. When $s$ is close to 0 at $q$, $|\by|$ is close to 0.213, so that $s$ decreases by a definite amount before the curve enters $|\by|<0.21$). Hence $s\ge0$ at $q$, and since $|\by|$ of $q$ is close to 0.213, we have $j_-(q)=J_0(q)$. By \eqref{eq:tubestage}, $k=0$, and since $J_0$ is one-to-one, $p'=\hat\Theta_0(q)$. Since $s\ge\frac12s_*$ at $p'$, we have $s\ge\frac13s_*$ both at $q$ and at $p$ if $|z_0|$ is small. Hence $q=\hat\Theta_0^{-1}(p)$ and $p=p'$, a contradiction.

\emph{Step 5: (iii) and (iv).} The hypersurface $\cS$ lies on $\Sigma$ or to its future. Where $s\le\frac12s_*$, $\Theta^\flat(\cS)$ also lies on $\Sigma$ or to its future, and by Lemma~\ref{lem:glue} the map $j_-$ takes such points into $J^+(\Sigma)$. Where $s\ge\frac12s_*$, $\sj(\cS)$ is contained in the images of the $J_i$, which are contained in $D^+(B_*)$ by Lemma~\ref{lem:Jn}(ii). Hence $\sj(\cS)\subset J^+(\Sigma)$. By (i), $\sj(\cS)$ is a spacelike hypersurface in $M$, and its past side is the image of the past side of $\cS$, that is, of the central side. Hence a causal curve traced toward the past crosses $\sj(\cS)$ only from the future side to the past side. A curve traced toward the past from a point of $\Sigma$ does not return to $J^+(\Sigma)$, and so does not meet $\sj(\cS)$ at any other point either. Let us start from a point $\sj(p)$ of $\sj(\cS)$ that does not belong to $\Sigma$.

When $\sj(p)$ belongs to the image of $J_i$, by Lemma~\ref{lem:Jn}(iv) the curve passes through the images of $J_i,J_{i-1},\dots,J_0$ and the image of $j_-$, in this order, with $s$ decreasing. In the part of the image of $J_k$ used here (for $k<n$, the part where $s$ is at most about $S+s_*$), $\sj(\cS)$ is the hypersurface $J_k(\{|\by|=\beta_k(s)\})$ of Lemma~\ref{lem:compareJ}(iv) (when $\cc<0$ and $k=n$, this hypersurface continued up to the central line by a hypersurface close to $\{s=\text{constant}\}$), and in the part $s\le\frac12s_*$ of the image of $J_0$ and in the image of $j_-$, it is $j_-\circ\Theta^\flat(\cS)$. All of these are spacelike, so that within one image the curve does not return from the past side of this hypersurface to the future side. Where it passes from the image of $J_k$ to the image of $J_{k-1}$, if $|\by|\ge0.21$, then by Lemma~\ref{lem:compareJ}(iii) the two hypersurfaces fit together, and if $|\by|<0.21$, then $|\by|<0.21$ also in the image it has passed into, so that the curve is still on the past side after the passage. Hence the curve stays on the past side of $\sj(\cS)$ until it reaches $\Sigma$. The point where it reaches $\Sigma$ is also on the past side of $\cS$. Since $\tau_{\rm a}=0$ on $\Sigma$, if this point is near the place where the corner of $\cS_0$ was smoothed, then $\tau_{\rm b}<\mathsf h(\tau_{\rm b})$. Since $\mathsf h(x)=x$ for $x\ge h_0$, we get $\tau_{\rm b}<h_0$, that is, $y<0.213+h_0<0.22$. Hence the curve reaches $\Sigma$ at a point with $y\le0.22$ that does not belong to $\cS$. After that it does not return to $J^+(\Sigma)$. This shows that the curve does not return to $\sj(\cS)$. Therefore $\sj(\cS)$ is acausal.

If $n<\infty$, then $\cS$ is compact, and hence so is $\sj(\cS)$. Since $M$ is globally hyperbolic and $\Sigma$ is a Cauchy hypersurface, (iv) follows \cite[Section~6.6]{HawkingEllis}.
\end{proof}

\subsection{The development for a finite time and its embedding into $M$}\label{subsec:start1}
In this subsection we construct the solution arising from the data on $\cS$ up to the place where $\zeta=\frac12\theta$ (Lemma~\ref{lem:cauchy}) and embed it in $M$ (Lemma~\ref{lem:embed}). Between the point where an outgoing ray leaves $\cS$ and the point where it reaches $\zeta=\frac12\theta$, $s$ increases only by a bounded amount. Hence, if lengths are measured in units of the local scale $e^{-2s}$, it suffices to use the continuous dependence of solutions on the initial values within a fixed compact set.

\emph{The region $\cX$.} Let $\cX$ be the set of all $p\in\cU^+$ with $q_-(p)\notin\Sigma\cap\{|x|>R_4\}$ that satisfy at least one of the following.
\begin{enumerate}[label=(x\arabic*),nosep]
\item\label{it:xray} $u(p)\le\hat u_\sharp$ and $\zeta(p)\ge\frac12\theta$.
\item\label{it:xcen} $\cc<0$ and $p\in\cX_{\rm c}$.
\end{enumerate}
If $\cc<0$ and $\eps_0$ is small, then $\cX_{\rm c}\subset\cX$. Indeed, when lengths are measured in units of $\ell$, the ingoing rays traced toward the past from the points of $\cX_{\rm c}$ meet $\tilde\cS$ within a compact set determined only by $K_1$ and the numbers fixed in Part~II (see the proof of Lemma~\ref{lem:Sgeom}(ii)), and $\Sigma$ does not intersect this set if $\ell$ is small.

\emph{Widening the light cones slightly.} In order to construct the solution on $\cX$, we need that causal curves traced toward the past do not leave the region under consideration before they reach $\cS$. Since the metric of the solution to be constructed differs slightly from $g_{\rm b}$, we widen the light cones slightly. For $0<\delta\le1$ set
\[
g_{\rm b}^\delta:=g_{\rm b}-\delta\,e^{-4s}ds^2.
\]
Since $\{s=\text{constant}\}$ is spacelike with respect to $g_{\rm b}$, $g_{\rm b}^\delta$ is also a Lorentzian metric, and these hypersurfaces are spacelike with respect to $g_{\rm b}^\delta$ as well. A vector that is causal with respect to $g_{\rm b}$ is causal also with respect to $g_{\rm b}^\delta$. Let $\hat\cX$ be the union of the portions, up to where they reach $\tilde\cS$, of all causal curves with respect to $g_{\rm b}^\delta$ traced toward the past from points of $\cX$ (so that $\cX\subset\hat\cX$).

\begin{lemma}\label{lem:hatX}
There is a $\delta>0$, determined only by $\theta,r_0,R_4,K_1$, such that the following holds if $\eps_0$ is small. Here the curves traced toward the past are understood to be causal with respect to $g_{\rm b}^\delta$ and inextendible.
\begin{enumerate}[label=(\roman*),nosep]
\item If $p\in\cU^+$, $u(p)\le\hat u_\sharp$, $\zeta(p)\ge\frac12\theta$, and $\sfd(p)\le\frac12\theta e^6r_0$, then $p\in\cX$.
\item A curve traced toward the past from a point of $\cX$ reaches $\cS$ before $s$ has decreased by $C$. The point reached there does not belong to $\Sigma\cap\{|x|\ge R_4+\frac12\}$. The set $\hat\cX$ is compact. A curve traced toward the past from a point of $\hat\cX$ reaches $\cS$, stays in $\hat\cX$ until it does, and does not return to $\hat\cX$ afterward.
\item At a point of $\hat\cX$ with $u\le\hat u_\sharp$ we have $\zeta\ge\frac12\theta$, and if moreover $\zeta\le\zeta_1$, then $\zeta$ increases strictly along curves traced toward the past through that point. If a point $p$ of $\hat\cX$ satisfies $u(p)\le\frac12(u_\sharp^++\hat u_\sharp)$, then $u\le\hat u_\sharp$ on every curve traced toward the past from $p$ until it reaches $\cS$.
\item A curve traced toward the past from a point of $\hat\cX$ with $u\le\frac54u_3$ reaches $\cS$ at a point of the part $|x|>R_3$ of $\Sigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
In Step 1 we prove these statements for causal curves with respect to $g_{\rm b}$ traced toward the past, and in Step 2 we show that the same holds for $g_{\rm b}^\delta$ if $\delta$ is small.

\emph{Step 1: causal curves with respect to $g_{\rm b}$.} We prove (i). On the outgoing ray through $p$, $\sfd$ is constant and $r$ increases without bound toward the future. If $p'$ denotes the point where $\zeta=\frac12\theta$, then $r(p')=2\sfd(p)/\theta\le e^6r_0$. The past-directed causal curve that goes from $p'$ along this ray to $p$ and then from $p$ along the ingoing ray meets $\tilde\cS$ at $q_-(p)$. Hence, by Lemma~\ref{lem:Sgeom}(i), $q_-(p)$ lies on the sphere through $q_-(p')$ or closer to the center. It therefore suffices to show that $q_-(p')\notin\Sigma\cap\{|x|\ge R_4-\frac12\}$.

Suppose that $r(p')\ge r_0$. Since $\sfd(p')=\frac12\theta\,r(p')$, the values of $u$ and $r$ at $p'$ lie in a bounded range determined only by $\theta$ and $r_0$. As $\eps_0\to0$, we have $u_1\to0$, and in this range the metric and $u,r$ of $\cU[z_0]$ approach those of $\cU[0]$ uniformly. Hence, by the first condition of \ref{it:R4}, $q_-(p')$ does not belong to $\Sigma\cap\{|x|\ge R_4-\frac12\}$ if $\eps_0$ is small. Next, suppose that $r(p')<r_0$. Since $\frac12\theta\le\zeta_1$, it follows from Lemma~\ref{lem:bg}(i) and Lemma~\ref{lem:bgS} that $\{u\le\hat u_\sharp,\ \zeta=\frac12\theta\}$ is a spacelike hypersurface. Since $u$ decreases as one proceeds outward along a spacelike spherically symmetric hypersurface, $r=2\sfd/\theta$ increases outward on this hypersurface. Hence the point $p''$ of this hypersurface with $r=r_0$ lies farther out than $p'$. The farther out a point lies on a spacelike hypersurface, the farther out lies the ingoing ray through it, so that $q_-(p')$ is closer to the center than $q_-(p'')$. The claim has already been shown for $p''$. This proves (i).

We prove the assertions of (ii) concerning curves. By Lemma~\ref{lem:Sgeom}(i), a curve traced toward the past from $p\in\cX$ meets $\tilde\cS$ on the sphere through $q_-(p)$ or at a point closer to the center. Since $q_-(p)\notin\Sigma\cap\{|x|>R_4\}$, the point of intersection belongs to $\cS$ and does not belong to $\Sigma\cap\{|x|>R_4\}$. We examine the amount by which $s$ decreases up to that point. Suppose first that $y(p)\ge0.213$, that $|z_\infty|\le\bar z$ for the outgoing ray through $p$, and that $\zeta(p)\ge\frac12\theta$. When $\cc\ge0$, every point of $\cX$ satisfies these conditions. Then $\tau\ge C^{-1}\theta$ by Lemma~\ref{lem:bg}(i) (also when $\cc<0$: by $|z_\infty|\le\bar z$ and \eqref{eq:udef} we have $-u\ge C^{-1}\ell$, so $\sfd=3K_1\ell-u$ is at most $C$ times $-u$, and hence $-u/r\ge C^{-1}\theta$). By \eqref{eq:outrays}, the curve meets $\tilde\cS$ or reaches a point with $y=0.213$ before $s$ has decreased by $C$. When $\cc\ge0$, it has met $\tilde\cS$ by then, because $y\ge0.213$ on $\cU^+$. When $\cc<0$, it remains to consider the points with $y=0.213$ which the curve reaches before it meets $\tilde\cS$, and the points $p\in\cX$ which do not satisfy the above conditions. If lengths are measured in units of $\ell$, all of these points belong to a compact set determined only by $\theta$ and $K_1$. For the points of $\cX_{\rm c}$ this was shown in the proof of Lemma~\ref{lem:Sgeom}(ii). Of the other points, those with $|z_\infty|\le\bar z$ satisfy $y\le0.213$; on them $s\ge nS+\frac12-h_0$, and $s-nS$ is also bounded above, because $|z|\le|z_\infty|\le\bar z$. Those with $|z_\infty|>\bar z$ satisfy \ref{it:xray}; on them $u/\ell$ is bounded below by the label of the ray of $\cU_-$ with $z_\infty=-\bar z$ and is at most $\frac94K_1$, and $R\le r=\sfd/\zeta\le2(3K_1\ell-u)/\theta$ is at most $C\ell$. Hence, as in the proof of Lemma~\ref{lem:Sgeom}(ii), the amount by which $s$ decreases from these points on is bounded.

We prove (iii). The label $u$ does not increase toward the past. While one traces toward the past from a point satisfying \ref{it:xray}, $\zeta$ increases strictly as long as $\zeta\le\zeta_1$ (Lemma~\ref{lem:bg}(i), Lemma~\ref{lem:bgS}), so that $\zeta\ge\frac12\theta$ remains true. When one traces toward the past from a point of $\cX_{\rm c}$, at places where $u\le\hat u_\sharp$ we have $\zeta\ge3\theta$ by Lemma~\ref{lem:Sgeom}(ii) and \ref{it:theta}. We prove (iv). A curve traced toward the past from a point with $u\le\frac54u_3$ reaches $\tilde\cS$ with $u\le\frac54u_3$ still holding. As one proceeds outward along $\tilde\cS$, $u$ decreases, and in $\cU[0]$ we have $u=u_3$ at $|x|=R_3$. As $\eps_0\to0$, $\cU[z_0]$ approaches $\cU[0]$ near the part $u\le\frac98u_3$ of $\tilde\cS$. Hence, if $\eps_0$ is small, the point that is reached lies in the part $|x|>R_3$ of $\Sigma$, at least a fixed positive distance away from $|x|=R_3$.

\emph{Step 2: causal curves with respect to $g_{\rm b}^\delta$.} All the facts shown in Step 1 are expressed by inequalities that hold with a margin. We show by compactness that they also hold for small $\delta$. Let $p\in\cX$ and take the integer $i$ with $s(p)-iS\in[0,S)$. If we pull back by $\theta_{iS}$ and magnify lengths by the factor $e^{2iS}$, then by \eqref{II:eq:Ushift} $g_{\rm b}$ becomes the metric of $\cU[a]$, $a=z_0e^{\lambda_1iS}$, and $g_{\rm b}^\delta$ becomes the metric determined from it by the same formula. As we saw in Step 1, the point $p$ and the curves with respect to $g_{\rm b}$ traced toward the past from $p$ to $\cS$ lie, in the pulled-back coordinates, in a compact set determined only by $\theta,r_0,R_4,K_1$. Moreover, $|a|$ is bounded. In this compact set, $\Sigma$ appears only when $|i|$ is at most a fixed number, and the neighborhood of the hypersurface $\{s=nS+\frac12\}$ appears only when $n-i$ is at most a fixed number; otherwise $\tilde\cS$ is $\{y=0.213\}$. Furthermore, $\hat u_\sharp$ and $u_1$ multiplied by $e^{2iS}$ (the labels after the magnification) also lie in a bounded range. Hence the collection of all tuples consisting of $a$, these two numbers, and $\tilde\cS$ within this compact set is contained in a compact family. Where $\zeta\ge\frac12\theta$, we have $r\ge C^{-1}e^{-2s}$, so that $\sfd=\zeta r$ after the magnification is bounded below by a positive number. (Here $r$ is not the area radius. By \eqref{eq:elldef} we have $r\ge R$, and $r$ is positive also on the central line. Hence, near the central line, a neighborhood of which meets $\cX$ only when $\cc<0$, $r$ is bounded below by a positive constant times $\ell$, and the inequality holds there as well.) Therefore $\log\sfd$ is uniformly continuous on this family, uniformly in $i$.

Let $\delta_k\to0$ and $\eps_{0,k}\to0$, and suppose that for each $k$ a causal curve with respect to $g_{\rm b}^{\delta_k}$ traced toward the past is given. In this compact set the curves, parametrized by $s$, are uniformly Lipschitz continuous. Hence a subsequence converges uniformly to a curve in some $\cU[a]$ that is causal with respect to $g_{\rm b}$. Therefore, by Step 1 and an argument by contradiction, we can take a $\delta>0$ determined only by $\theta,r_0,R_4,K_1$ such that the following holds.
\begin{itemize}[nosep]
\item $\tilde\cS$ is spacelike with respect to $g_{\rm b}^\delta$ as well. A curve traced toward the past from a point of $\cX$ reaches $\cS$, before $s$ has decreased by $C$, at a point not belonging to $\Sigma\cap\{|x|\ge R_4+\frac12\}$.
\item While one traces toward the past from a point of $\hat\cX$ with $u\le\hat u_\sharp$ down to $\cS$, $\log\sfd$ does not decrease by more than a small number $\epsilon_1>0$ fixed in advance.
\item Where $\log\sfd\ge\log(u_1-\hat u_\sharp)-\epsilon_1$ and $\frac12\theta\le\zeta\le\zeta_1$, $\zeta$ increases strictly along curves traced toward the past.
\item On the portion, up to where it reaches $\cS$, of a curve traced toward the past from a point of $\cX_{\rm c}$, we have $\zeta\ge2\theta$ at points where $\sfd>0$ and $\log\sfd\ge\log(u_1-\hat u_\sharp)-\epsilon_1$.
\item (iv) holds.
\end{itemize}
The number $\epsilon_1$ is taken smaller than the difference between the values of $\log\sfd$ where the label is $\frac12(u_\sharp^++\hat u_\sharp)$ and where it is $\hat u_\sharp$, and such that Lemma~\ref{lem:bg} and Lemma~\ref{lem:bgS} can still be used in the range $\log\sfd\ge\log(u_1-\hat u_\sharp)-\epsilon_1$. The fourth item holds for the following reason. The set $\cX_{\rm c}$ is nonempty only when $\cc<0$, and then the values of $\sfd$ where the label is $\frac12(u_\sharp^++\hat u_\sharp)$ and where it is $\hat u_\sharp$ are $\frac{13}{16}K_1\ell$ and $\frac{12}{16}K_1\ell$, respectively, so that $\epsilon_1<\log\frac{13}{12}$. The proof of Lemma~\ref{lem:Sgeom}(ii) used only $\sfd\ge\frac34K_1\ell$ and the upper bound for $r$; hence, where $\log\sfd\ge\log(u_1-\hat u_\sharp)-\epsilon_1$, we have $\zeta\ge\frac{12}{13}\zeta_{\cS}\ge\frac{36}{13}\theta$ on the curves for $g_{\rm b}$.

(iii) and the assertions of (ii) concerning curves follow from these. The set $\cX$ is closed and lies in a bounded range of $s$ and $y$ (when $\cc=0$, it follows from $u\le\hat u_\sharp<0$ and $\zeta\ge\frac12\theta$ that the upper bound of $s$ is determined by $\hat u_\sharp$ and $\theta$), so it is compact. By the convergence of sequences of curves, $\hat\cX$ is compact as well. A curve traced toward the past from a point of $\hat\cX$ is a continuation of a curve emanating from a point of $\cX$; hence it stays in $\hat\cX$ until it reaches $\cS$, and since $\tilde\cS$ is spacelike, it does not return afterward.
\end{proof}
In what follows we fix $\delta$ such that this lemma holds.

\begin{lemma}\label{lem:cauchy}
If $\eps_0$ is small, there are a smooth solution $(g',\bw')$ of \eqref{eq:EE} on a neighborhood of $\hat\cX$ and a diffeomorphism $\sj'$ from a neighborhood of $\cS\cap\hat\cX$ onto an open subset of $M$ such that the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $\sj'=\sj$ on $\cS$, and $(\sj'^*g_M,\sj'^*\bw_M)=(g',\bw')$.
\item On $\hat\cX$, $\bigl|(g'-g_{\rm b},\ \bw'-\bw_{\rm b})\bigr|_{\jj-10}\le C\hat\eps\,e^{-8\varkappa s}$.
\item Near $\hat\cX$, a vector that is causal with respect to $g'$ is causal with respect to $g_{\rm b}^\delta$. Consequently, an inextendible causal curve with respect to $g'$ traced toward the past from a point of $\hat\cX$ reaches $\cS$, stays in $\hat\cX$ until it does, and does not return to $\hat\cX$ afterward.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: a new choice of coordinates near $\cS$.} As the reference for the reduced equations \eqref{eq:reduced}, we use $(g_{\rm b},\bw_{\rm b})$ instead of the self-similar solution (the second half of Lemma~\ref{lem:gauge}). The gauge condition $\cG=0$ then amounts to saying that the identity map is a wave map from the metric under consideration to $g_{\rm b}$. Accordingly, let $\Upsilon$ be the wave map from $\sj^*g_M$ to $g_{\rm b}$ whose value and first derivatives on $\cS$ are equal to those of the identity map. It exists near $\cS$, as the solution of an initial value problem for a semilinear wave equation, and on a neighborhood of $\cS\cap\hat\cX$ it is a diffeomorphism onto its image. If we put $\sj':=\sj\circ\Upsilon^{-1}$, then $\sj'=\sj$ on $\cS$, and $(\sj'^*g_M,\sj'^*\bw_M)$ satisfies \eqref{eq:EE} and $\cG=0$, and hence the reduced equations.

The second derivatives of $\Upsilon$ on $\cS$ are determined algebraically by the $\cG$ formed from $\sj^*g_M$. Hence, by Lemma~\ref{lem:tube}(i), the differences between $(\sj'^*g_M,\sj'^*\bw_M)$ and $(g_{\rm b},\bw_{\rm b})$ in their values and first derivatives on $\cS$ are at most $C\hat\eps\,e^{-8\varkappa s}$, including derivatives of order at most $\jj-8$ along $\cS$ (the size of derivatives is measured with $e^{-2s}$ as the unit of length).

\emph{Step 2: existence of the solution, and (ii).} We solve the reduced equations with these values and first derivatives as initial values. For an integer $i$, let $\hat\cX_i$ be the union of the part $iS\le s\le(i+1)S$ of $\hat\cX$ and the portions, down to $\cS$, of the curves with respect to $g_{\rm b}^\delta$ traced toward the past from it. As in Step 2 of the proof of Lemma~\ref{lem:hatX}, we pull back by $\theta_{iS}$ and magnify lengths by the factor $e^{2iS}$. Then $\hat\cX_i$ is contained in a compact set independent of $i$ and $\sd'$, and the derivatives of all orders of the reference solution $\cU[a]$ are uniformly bounded, since $|a|$ is bounded. The difference between the initial values and the values of the reference solution is at most $C\hat\eps\,e^{-8\varkappa iS}$. If the difference is 0, the solution is the reference solution itself. Since solutions of quasilinear symmetric hyperbolic systems depend continuously on the initial values \cite{Kato,Majda}, if $\eps_0$ is small, the solution exists on a neighborhood of $\hat\cX_i$, and by the Sobolev inequality its difference from the reference solution is at most $C\hat\eps\,e^{-8\varkappa iS}$, including derivatives of order at most $\jj-10$.

Here we have used that the values of the solution are determined by the initial values in $\hat\cX_i$ alone. The reason is as follows. Where the difference between the solution and the reference solution is at most $C\hat\eps$, the components of a causal vector $v$, with $e^{-2s}$ as the unit of length, are at most $C|ds(v)|$. Hence, if $g'(v,v)\le0$, then $g_{\rm b}(v,v)\le C\hat\eps\,e^{-4s}ds(v)^2$, and if $C\hat\eps\le\delta$, then $v$ is causal with respect to $g_{\rm b}^\delta$. This is also the first half of (iii). The influence of the part of the reduced equations concerning the fluid propagates within the light cone, by \eqref{eq:fApos}. Therefore the solution at a point of $\hat\cX_i$ is determined solely by the initial values at the points of $\cS\cap\hat\cX_i$ that are reached by the curves with respect to $g_{\rm b}^\delta$ traced toward the past from that point.

The solutions for different $i$ agree on their common domains by the uniqueness of solutions. If $(g',\bw')$ denotes the solution obtained by putting them together, then (ii) holds. The same holds when the numbers in the definition of $\hat\cX$ are relaxed slightly, so the solution is defined on a neighborhood of $\hat\cX$.

\emph{Step 3: (i) and (iii).} On $\cS$, $\cG=0$ and the constraint equations hold. Hence, by Lemma~\ref{lem:gauge}, $(g',\bw')$ is a solution of \eqref{eq:EE}. Near $\cS$, $(\sj'^*g_M,\sj'^*\bw_M)$ is also a solution of the same equations with the same initial values, and hence equal to $(g',\bw')$. The second half of (iii) follows from the first half and Lemma~\ref{lem:hatX}(ii).
\end{proof}

\begin{lemma}\label{lem:embed}
There is a diffeomorphism $\iota_{\cX}$ from a neighborhood of $\hat\cX$ onto an open subset of $M$ such that $(\iota_{\cX}^*g_M,\iota_{\cX}^*\bw_M)=(g',\bw')$ and $\iota_{\cX}=\sj$ on $\cS$. An inextendible causal curve traced toward the past in $M$ from a point of $\iota_{\cX}(\hat\cX)$ stays in $\iota_{\cX}(\hat\cX)$ until it reaches $\sj(\cS)$; after that it reaches $\Sigma$ as in Lemma~\ref{lem:tube}(iii) and does not return to $\iota_{\cX}(\hat\cX)$. In particular, $\iota_{\cX}(\hat\cX\setminus\cS)$ does not intersect $J^-(\sj(\cS))$.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:glue} with a small neighborhood $D$ of $\hat\cX$, $A=\cS\cap\hat\cX$, $D_+=\hat\cX$, and $\iota_0=\sj'$. By Lemma~\ref{lem:hatX}(ii), $A$ and $D_+$ are compact. Assumption (a) is Lemma~\ref{lem:cauchy}(iii), and assumption (b) is Lemma~\ref{lem:cauchy}(i) and Lemma~\ref{lem:tube}(iii). This gives $\iota_{\cX}$ and the assertion on the curves up to where they reach $\sj(\cS)$.

That a curve traced toward the past from a point of $\sj(\cS)$ does not pass through any other point of $\sj(\cS)$ was shown in Lemma~\ref{lem:tube}(iii). If a curve traced toward the past from a point of $\sj(\cS)$ passed later through a point of $\iota_{\cX}(\hat\cX\setminus\cS)$, it would reach $\sj(\cS)$ again from there on, contradicting this. Hence the remaining assertions follow.
\end{proof}

\subsection{Coordinates and a frame near the hypersurface $\{\zeta=\theta\}$}\label{subsec:start2}
In this subsection we choose, near the hypersurface $\{\zeta=\theta\}$ in the solution of Lemma~\ref{lem:cauchy}, coordinates and a frame satisfying the conditions of Section~\ref{subsec:nu}, and we examine the initial values for the weighted estimates (Lemma~\ref{lem:startcoord}). In what follows we attach the superscript b to $u,r,\omega,\sfd,\zeta,\sigma,X$ of $\cU[z_0]$ in order to distinguish them from the new coordinates. The new coordinates are based on those of $\cU[z_0]$, but in two parts we use different ones.
\begin{itemize}[nosep]
\item Where everything is determined solely by the data on the part $|x|>R_3$ of $\Sigma$, we take them equal to the coordinates of $\cE$. This ensures that Proposition~\ref{prop:cone3}(ii) and the assertion of (iii) concerning $\cE$ hold.
\item When $\cc<0$, where the label is of the order of $K_1\ell$, we take coordinates determined by light cones whose vertices are points on the central line. This makes $\{u=\text{constant}\}$ a light cone. It is used in Section~\ref{subsec:nearsum}.
\end{itemize}

Define the region and the hypersurface by
\[
\cY:=\bigl\{p\in\cU^+:\ u^{\rm b}\le\hat u_\sharp,\ \sfd^{\rm b}\le\theta e^{9/2}r_0,\ \tfrac12\theta\le\zeta^{\rm b}\le\tfrac{17}{16}\theta\bigr\},\qquad\Sigma_\theta:=\cY\cap\{\zeta^{\rm b}=\theta\}.
\]
Since $\theta e^{9/2}\le\frac12\theta e^6$, we have $\cY\subset\cX$ by Lemma~\ref{lem:hatX}(i). The set $\cY$ stays away from the central line. Indeed, if one follows the outgoing ray through a point of $\cY$ toward the past, one arrives at $\tilde\cS$ or at a point of the central line belonging to $\cU^+$ (the latter only when $\cc<0$), and there $\zeta^{\rm b}\ge3\theta$ by Lemma~\ref{lem:Sgeom}(ii) and \ref{it:theta}. Along the ray $\sfd^{\rm b}=\zeta^{\rm b}r^{\rm b}$ is constant, and $\zeta^{\rm b}\le\frac{17}{16}\theta$ on $\cY$, so $r^{\rm b}$ grows at least by the factor $\frac{48}{17}$ in between. Since $dR/dr^{\rm b}=\varLambda\ge1$ (Lemma~\ref{lem:bglabel}), we have $\frac{31}{48}r^{\rm b}\le R\le r^{\rm b}$ on $\cY$. Moreover, on $\cY$, $y$ is bounded above and below by positive constants (when $\cc<0$, the part where the label is at least a negative constant times $\ell$ is contained, in units of $\ell$, in a compact set away from the central line). Hence, by $e^{-2s}=R/y$, the ratio of $e^{-2s}$ to $r^{\rm b}$ is bounded above and below by positive constants. Therefore, by Lemma~\ref{lem:cauchy}(ii), if on $\cY$ lengths are measured in units of $r^{\rm b}$, the difference between $(g',\bw')$ and $(g_{\rm b},\bw_{\rm b})$ is at most $C\hat\eps\,(r^{\rm b})^{4\varkappa}$, including derivatives of order at most $\jj-10=N_1+10$.

\emph{(1) Coordinates determined by the outer part of $\Sigma$.} Consider a point $p$ of $\hat\cX$ with $u^{\rm b}\le\frac54u_3$. By Lemma~\ref{lem:embed}, Lemma~\ref{lem:cauchy}(iii), and Lemma~\ref{lem:hatX}(ii), (iv), a causal curve traced toward the past in $M$ from $\iota_{\cX}(p)$ reaches the part $R_3<|x|<R_4+\frac12$ of $\Sigma$. Hence $\iota_{\cX}(p)$ belongs to the future domain of dependence of the part $|x|>R_3$ of $\Sigma$, and $u^{\rm o},r^{\rm o},\omega^{\rm o}$ of Section~\ref{subsec:farconst} are defined there. We regard these as functions of $p$ by means of $\iota_{\cX}$. As noted after the condition \ref{it:Rsharp}, the solution is equal to the self-similar solution $\cU[0]$ in this part of the domain of dependence. Hence, on this part of $\hat\cX$, $\iota_{\cX}$ can be regarded as an isometry $\Phi$ that maps $(g',\bw')$ to the metric and the fluid of $\cU[0]$. If we regard points of $\cU[z_0]$ and $\cU[0]$ as the same when their coordinates $(s,\by)$ are equal, then $\Phi$ is the identity map on $\Sigma$.

This part is contained in a fixed compact subset of $\cU[z_0]$, and there $g'$, $g_{\rm b}$, and the metric of $\cU[0]$ differ from one another by at most $C\hat\eps$, including derivatives of order at most $\jj-10$. Since $\Phi$ maps the unit normal of $\Sigma$ to the unit normal, its first derivatives on $\Sigma$ differ from those of the identity map by at most $C\hat\eps$. If $\Gamma'$ and $\hat\Gamma$ denote the connection coefficients of $g'$ and of the metric of $\cU[0]$, an isometry satisfies
\[
\pa_\mu\pa_\nu\Phi^\lambda=\Gamma'^\kappa_{\mu\nu}\,\pa_\kappa\Phi^\lambda-\hat\Gamma^\lambda_{\alpha\beta}(\Phi)\,\pa_\mu\Phi^\alpha\,\pa_\nu\Phi^\beta.
\]
The points of the part under consideration are joined to points of $\Sigma$ by timelike curves that run within this part. We regard this equation as an ordinary differential equation for $(\Phi,\pa\Phi)$ along such a curve. If $\Gamma'=\hat\Gamma$, the identity map is a solution, and $\Gamma'-\hat\Gamma$ is at most $C\hat\eps$; hence the difference between $\Phi$ and the identity map is also at most $C\hat\eps$. Differentiating this equation repeatedly shows that the same holds for derivatives of order at most $\jj-10$. The differences between $u,r$ of $\cU[z_0]$ and of $\cU[0]$ are at most $C|z_0|$ in this part (\eqref{eq:udef}, \eqref{eq:elldef}, Lemma~\ref{lem:cmp}). Hence the difference between $(u^{\rm o},r^{\rm o},\omega^{\rm o})$ and $(u^{\rm b},r^{\rm b},\omega^{\rm b})$ is at most $C\hat\eps$, including derivatives of order at most $N_1+8$.

\emph{(2) Coordinates determined by light cones with vertices on the central line.} Let $\cc<0$. For $\frac38K_1\ell\le u_0\le\frac52K_1\ell$, let $\mathfrak c(u_0)$ be the point on the central line of $\cU[z_0]$ whose label is $u_0$. Since $u^{\rm b}\le\frac14K_1\ell$ on $\cS$ by Lemma~\ref{lem:Sgeom}(iii), $\mathfrak c(u_0)$ lies on the future side of $\cS$ and belongs to $\cX_{\rm c}$. The curve $\mathfrak c$ is timelike also with respect to $g'$. Set
\[
\nu_{\rm c}(u_0):=\{-g'(\dot{\mathfrak c},\dot{\mathfrak c})\}^{1/2},\qquad\mathfrak e_{(0)}:=\frac{\dot{\mathfrak c}}{\nu_{\rm c}}
\]
and orthonormalize the coordinate basis $\pa_{x^i}$ ($x^i=R\,\omega^i$) of $\cU[z_0]$ with respect to $g'$ by the Gram--Schmidt procedure, to obtain an orthonormal frame $\mathfrak e_{(0)},\mathfrak e_{(1)},\mathfrak e_{(2)},\mathfrak e_{(3)}$ along $\mathfrak c$. Let $r_{\rm c}(u_0)$ be the value of $r^{\rm b}$ at $\mathfrak c(u_0)$. Consider the null geodesics with respect to $g'$ that emanate toward the future from $\mathfrak c(u_0)$ with initial tangent vector
\begin{equation}\label{eq:conestart}
\frac1{\nu_{\rm c}(u_0)}\Bigl(\mathfrak e_{(0)}+\sum_i\omega^i\,\mathfrak e_{(i)}\Bigr),\qquad\omega\in\Sph^2
\end{equation}
and let the value of the affine parameter at the vertex be $r_{\rm c}(u_0)$. We define the coordinates of the point at which the parameter has the value $r$ to be $(u^{\rm c},r^{\rm c},\omega^{\rm c}):=(u_0,r,\omega)$. If $g'=g_{\rm b}$, these are equal to $(u^{\rm b},r^{\rm b},\omega^{\rm b})$. Indeed, the limit of $l=-\nabla u^{\rm b}$ at the vertex along the ray in the direction $\omega$ is a constant multiple of $\mathfrak e_{(0)}+\sum\omega^i\mathfrak e_{(i)}$, and it follows from $g_{\rm b}(l,\dot{\mathfrak c})=-du^{\rm b}(\dot{\mathfrak c})=-1$ that this constant is $1/\nu_{\rm c}$.

We check that these coordinates can be used near the part of $\hat\cX$ where $\frac12K_1\ell\le u^{\rm b}\le\hat u_\sharp$. If lengths are measured in units of $\ell$, this part is contained in a compact subset of $\cU_-$ determined only by $K_1$ and $\theta$, and $g'-g_{\rm b}$ is at most $C\hat\eps\,\ell^{4\varkappa}$, including derivatives of order at most $N_1+10$. For $\xi\in\R^3$, let $F'(u_0,\xi)$ be the point reached by proceeding from $\mathfrak c(u_0)$ along the geodesic with tangent vector $\nu_{\rm c}^{-1}(|\xi|\mathfrak e_{(0)}+\sum\xi^i\mathfrak e_{(i)})$ until the parameter has increased by 1, and let $F_{\rm b}$ be the map constructed in the same way from $g_{\rm b}$. Here $\xi=(r^{\rm c}-r_{\rm c}(u_0))\,\omega^{\rm c}$. Since $F'$ and $F_{\rm b}$ are smooth functions of $(u_0,|\xi|,\xi)$, they are smooth away from $\xi=0$ and Lipschitz continuous up to and including $\xi=0$, and the Lipschitz constant of $F'-F_{\rm b}$ is at most $C\hat\eps\,\ell^{4\varkappa}$. The map $F_{\rm b}$ is a one-to-one map onto its image. Since $\cU[z_0]$ is spherically symmetric, $u^{\rm b}$ and $(r^{\rm b}-r_{\rm c}(u^{\rm b}))\,\omega^{\rm b}$ are Lipschitz continuous functions of $(t,x)$ near the center, and the inverse of $F_{\rm b}$ is also Lipschitz continuous. Hence, if $\eps_0$ is small, $F'$ has the same properties. Indeed, $F'(a)=p$ is equivalent to $a=F_{\rm b}^{-1}\bigl(p-(F'-F_{\rm b})(a)\bigr)$, and since the Lipschitz constant of $F'-F_{\rm b}$ is small, the right-hand side is a contraction in $a$. Therefore $(u^{\rm c},r^{\rm c},\omega^{\rm c})$ are coordinates that are smooth away from the central line, and $u^{\rm c}$ is Lipschitz continuous up to and including the central line. With respect to $g'$ too, we have $-\nabla u^{\rm c}=\pa_{r^{\rm c}}$ away from the central line, and these coordinates satisfy the conditions on the coordinates in Section~\ref{subsec:nu}. Indeed, consider the vector field that describes the change of the point when $u_0$ or $\omega$ is varied with $r^{\rm c}-r_{\rm c}(u_0)$ fixed. Since the tangent vectors of these geodesics are all null, the inner product of this vector field and the tangent vector with respect to $g'$ is constant along each geodesic. By its value at the vertex, it is 0 when $\omega$ is varied, and when $u_0$ is varied it is $-1$, the inner product of \eqref{eq:conestart} and $\dot{\mathfrak c}=\nu_{\rm c}\mathfrak e_{(0)}$. If lengths are measured in units of $\ell$, then $u^{\rm c}-u^{\rm b}$ is at most $C\hat\eps\,\ell^{4\varkappa}$, and at places at least a fixed distance away from the central line, the difference between $(u^{\rm c},r^{\rm c},\omega^{\rm c})$ and $(u^{\rm b},r^{\rm b},\omega^{\rm b})$ is at most $C\hat\eps\,\ell^{4\varkappa}$, including derivatives of order at most $N_1+8$.

\emph{(3) How they are joined.} On $\Sigma_\theta$ we define $(u,r,\omega)$ as follows.
\begin{itemize}[nosep]
\item For $u^{\rm b}\le\frac74u_3$, we take $(u^{\rm o},r^{\rm o},\omega^{\rm o})$.
\item When $\cc<0$, for $u^{\rm b}\ge\frac58K_1\ell$, we take $(u^{\rm c},r^{\rm c},\omega^{\rm c})$.
\item Where $\frac32u_3\le u^{\rm b}$, and either $\cc\ge0$ or $u^{\rm b}\le\frac12K_1\ell$, we take $(u^{\rm b},r^{\rm b},\omega^{\rm b})$.
\item In the remaining parts, that is, on $\frac74u_3\le u^{\rm b}\le\frac32u_3$ and, when $\cc<0$, on $\frac12K_1\ell\le u^{\rm b}\le\frac58K_1\ell$, we take the average of the two coordinate systems on either side, with weights that are smooth functions of $u^{\rm b}$ (for $\omega$, we take the average in $\R^3$ and divide by its length).
\end{itemize}
Next we extend these to a neighborhood of $\Sigma_\theta$. The function $u$ is required to satisfy $g'^{-1}(du,du)=0$ and to be such that $l=-\nabla u$ is future-directed and close to the direction of the outgoing rays. Since $\Sigma_\theta$ is spacelike, the values of $u$ on $\Sigma_\theta$ determine $l$ on $\Sigma_\theta$, and $u$ is extended so as to be constant along the null geodesics with initial tangent vector $l$. We extend $r$ and $\omega$ by $l(r)=1$ and $l(\omega)=0$. If $\hat\eps=0$, these are $(u^{\rm b},r^{\rm b},\omega^{\rm b})$, and the integral curves of $l$ are the outgoing rays of $\cU[z_0]$.

\begin{lemma}\label{lem:startcoord}
Put $\sfd_\sharp^+:=u_1-u_\sharp^+$, and let $\cY_1$ be the set of all points of $\cY$ with $(1+\hat\eps^{1/2})(u_1-\hat u_\sharp)\le\sfd^{\rm b}\le(1-\hat\eps^{1/2})\,\theta e^{9/2}r_0$. If $\eps_0$ is small, the above $(u,r,\omega)$ are defined on a neighborhood of $\cY_1$ and satisfy, with respect to $g'$, the coordinate conditions of Section~\ref{subsec:nu}. For the $\sfd,\zeta,\sigma,X$ determined by \eqref{eq:raycoord} from $u_1$ and these coordinates, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $\frac1{r^{\rm b}}(u-u^{\rm b})$, $\frac r{r^{\rm b}}-1$, and $\omega-\omega^{\rm b}$ are at most $C\hat\eps\,(r^{\rm b})^{4\varkappa}$, including derivatives of order at most $N_1+7$ with respect to $(\sigma^{\rm b},X^{\rm b},\omega^{\rm b})$. In particular, $\sfd/\sfd^{\rm b}$, $r/r^{\rm b}$, and $\zeta/\zeta^{\rm b}$ differ from 1 by at most $C\hat\eps$.
\item Where $u\le2u_3$, we have $(u,r,\omega)=(u^{\rm o},r^{\rm o},\omega^{\rm o})$.
\item When $\cc<0$, where $u\ge\frac{11}{16}K_1\ell$, we have $(u,r,\omega)=(u^{\rm c},r^{\rm c},\omega^{\rm c})$.
\item The part $\log(\sfd_\sharp^+/\theta)\le X\le X_{\rm out}(\sigma_0)$ of the hypersurface $\{\sigma=\sigma_0\}$ is contained in $\cY_1$. There is a frame as in Section~\ref{subsec:nu} with $p_0=0$ on this hypersurface such that, for the $Z$ of Section~\ref{subsec:nearcone} formed with $\cU[z_0]$ as the spherically symmetric comparison solution and $r_0$ as the unit of length in the weights, we have $\norm{Z(\sigma_0)}_{N_1}\le C\hat\eps$ on this part. Also $|Z|\le C\hat\eps$ on $\cY_1$, and therefore Proposition~\ref{prop:structure}(ii) can be used. For $u\le2u_3$, $Z$ is equal to the one formed from the difference between $\cU[0]$ and $\cU[z_0]$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i).} On $\Sigma_\theta$, it follows from (1), (2), and the estimate of $g'-g_{\rm b}$ on $\cY$ that the differences listed in (i) are at most $C\hat\eps\,(r^{\rm b})^{4\varkappa}$, including derivatives of order at most $N_1+8$ (where the coordinates of (1) are used, $r^{\rm b}$ is bounded above and below by positive constants, and where the coordinates of (2) are used, the ratio of $r^{\rm b}$ to $\ell$ is bounded above and below by positive constants). The length of an integral curve of $l$ from $\Sigma_\theta$ to a point of $\cY$ is at most a constant multiple of $r^{\rm b}$. Since solutions of the geodesic equation depend smoothly on the metric and the initial values, the difference between the integral curves of $l$ and the outgoing rays of $\cU[z_0]$ is of the same size. The outgoing rays of $\cU[z_0]$ cover all of $\cY$, so that $(u,r,\omega)$ are defined on a neighborhood of $\cY_1$ and the first half of (i) holds. Since $\sfd-\sfd^{\rm b}=u^{\rm b}-u$ and $\sfd^{\rm b}=\zeta^{\rm b}r^{\rm b}\ge\frac12\theta r^{\rm b}$, the second half follows as well.

\emph{(ii) and (iii).} At the point where the integral curve of $l$ through a point with $u\le2u_3$ meets $\Sigma_\theta$, we have $u^{\rm b}<\frac74u_3$ by (i). Since $u^{\rm o}$ is the label of $\cU[0]$ pulled back by $\Phi$, its gradient is null with respect to $g'$, and $r^{\rm o}$ and $\omega^{\rm o}$ are also extended by the same rules as $r$ and $\omega$. Hence (ii) holds. (iii) follows in the same way from the fact that, if $u\ge\frac{11}{16}K_1\ell$, then $u^{\rm b}>\frac58K_1\ell$ at the point of intersection, and from the definition of $(u^{\rm c},r^{\rm c},\omega^{\rm c})$.

\emph{(iv).} In the part of $\{\sigma=\sigma_0\}$ under consideration, $\sfd\ge\sfd_\sharp^+$, and since $X_{\rm out}(\sigma_0)\le\log r_0+\frac{17}4$, we have $\sfd=\theta r\le\theta e^{17/4}r_0$. By (i), this part is contained in $\cY_1$. The hypersurface $\{\sigma=\sigma_0\}$ is spacelike because it is close to $\Sigma_\theta$, and it intersects $\{u=\text{constant}\}$ in the spheres $\{u,r\text{ constant}\}$. On this hypersurface let $m$ be tangent to these spheres and such that it can be written as $r\,m=p_+\eth+p_-\bar\eth$ with $p_+>|p_-|$. It follows from the polar decomposition of the metric on the sphere with respect to the standard metric that such an $m$ is determined uniquely and smoothly. Let $n$ be the null vector with $g'(l,n)=-1$ and $g'(n,m)=0$, and extend $n$ and $m$ by parallel transport along $l$. On $\{\sigma=\sigma_0\}$ we have $p_0=0$. In $\cU[z_0]$ and $\cU[0]$, this frame is the frame of Section~\ref{subsec:nearcone} that is compatible with the action of $O(3)$.

The frame quantities are smooth functions of the derivatives of order at most 2 of the metric, the derivatives of order at most 1 of $\bw'$, and the derivatives of order at most 3 of the coordinates $u,r,\omega$. Hence, by (i) and the estimate of $g'-g_{\rm b}$, on $\{\sigma=\sigma_0\}$ the difference $w'$ from the value of $\cU[z_0]$ at the point with the same $(\sigma,X)$ is at most $C\hat\eps\,e^{4\varkappa X}$, including derivatives of order at most $N_1$ with respect to $\pa_X$ and rotations. The components of $Z$ are obtained by multiplying this by $e^{-2\varkappa X}$ and by a factor depending only on $\theta,r_0$, so that
\[
\norm{Z(\sigma_0)}_{N_1}^2\le C\hat\eps^2\int_{-\infty}^{\log r_0+5}e^{4\varkappa X}\,dX\le C\hat\eps^2.
\]
Here $C$ does not depend on the lower end of the range of $X$, that is, on $u_\sharp$ and $n$. At the other points of $\cY_1$, $n$ and $m$ are obtained from their values on $\{\sigma=\sigma_0\}$ by parallel transport along $l$ over a length at most a constant multiple of $r^{\rm b}$. Parallel transport is determined by a linear ordinary differential equation. If lengths are measured in units of $r^{\rm b}$, its coefficients differ from those for $\cU[z_0]$ by at most $C\hat\eps\,(r^{\rm b})^{4\varkappa}$, including derivatives of first order. Hence $n$ and $m$ differ from those of $\cU[z_0]$ by an amount of the same size, including derivatives of first order, and $|Z|\le C\hat\eps$ on $\cY_1$ as well. The last assertion follows from (ii) and from the fact that $\Phi$ is an isometry.
\end{proof}

\subsection{The weighted estimates and the extension of the solution to all of $\cT$}\label{subsec:cont}
In this subsection we construct the solution of Proposition~\ref{prop:cone3} and prove (i) and (ii). We write $X_{\rm in}^+=\sigma+\log\sfd_\sharp^+$, $\sigma_1^+$, and $\cT^+$ for $X_{\rm in}$, $\sigma_1$, and $\cT$ defined with $u_\sharp^+$ in place of $u_\sharp$. We also write $\cT(u')$ for the $\cT$ defined with a $u'$ satisfying $u_\sharp\le u'<u_\sharp^+$. Since $X_{\rm out}$ does not depend on $u_\sharp$ and $X_{\rm in}^+<X_{\rm in}$, we have $\sigma_1<\sigma_1^+$ and $\cT(u')\subset\cT^+$. We construct the solution on $\cT^+$ from the outset and restrict it to $\cT(u')$.

\begin{proof}[Proof of the existence of the solution of Proposition~\ref{prop:cone3} and of (i) and (ii)]
\emph{Estimates.} Let $\sigma_0<\sigma_2\le\sigma_1^+$. Suppose that there is a smooth solution $(g',\bw')$ of \eqref{II:eq:ricq} on $\cT^+\cap\{\sigma<\sigma_2\}$ such that the coordinates $(\sigma,X,\omega)$ and the frame satisfy the conditions of Section~\ref{subsec:nu}, and that near $\{\sigma=\sigma_0\}$ it is equal to the solution of Lemma~\ref{lem:cauchy} written in the coordinates and the frame of Lemma~\ref{lem:startcoord}. The solution $\cU[z_0]$ satisfies the conditions \ref{it:S1} and \ref{it:S2} for $\sfd\ge\sfd_\sharp^+$ and $\zeta\le\zeta_1$, and $r\le e^{17/4}r_0$ on $\cT^+$. Hence, by Proposition~\ref{prop:structure}, $Z$ is a solution of a system of equations satisfying \ref{it:A1} to \ref{it:A5}. By Lemma~\ref{lem:startcoord}(iv) and \ref{it:theta}, if $\eps_0$ is small, Lemma~\ref{lem:energy} can be applied with order $N_1$, and for $\sigma_0\le\sigma<\sigma_2$ we have
\begin{equation}\label{eq:Zcont}
\norm{Z(\sigma)}_{N_1}\le C\hat\eps,\qquad\sup|\pa_\sigma^a\mathsf Z^\alpha Z|\le C\hat\eps\quad(a+|\alpha|\le N_1-3).
\end{equation}
Here $C$ does not depend on $\sigma_2$, $u_\sharp$, or $\sd'$.

\emph{Extension of the solution.} Let $\sigma_2$ now denote the supremum of the numbers $\sigma_2$ for which a solution as above exists. By Lemma~\ref{lem:startcoord}, $\sigma_2>\sigma_0$. The solution is uniquely determined by its values on $\{\sigma=\sigma_0\}$, so it is defined on all of $\cT^+\cap\{\sigma<\sigma_2\}$. Suppose that $\sigma_2<\sigma_1^+$. By \eqref{eq:Zcont}, the coefficients of the system are bounded, including first derivatives; hence, since the initial values are smooth, the derivatives of all orders of $Z$ are bounded for $\sigma<\sigma_2$ \cite{Majda}. (As in the proof of Lemma~\ref{lem:energy}, the boundary terms have a favorable sign by \ref{it:A5}, so that the usual estimates for the derivatives of every order hold although the range of $X$ has ends.) Therefore the solution, the coordinates, and the frame extend smoothly up to the hypersurface $\{\sigma=\sigma_2\}$, including both ends of the range of $X$. This hypersurface is spacelike (Proposition~\ref{prop:structure}(ii)).

We extend $(g',\bw')$ on $\sigma\le\sigma_2$ slightly, as a pair consisting of a smooth Lorentzian metric and a one-form, beyond both ends of the range of $X$ and into $\sigma>\sigma_2$, and call it $(\check g,\check\bw)$. In the extended part, \eqref{eq:EE} need not hold. We solve the equations reduced with $(\check g,\check\bw)$ as reference, taking as initial values the values and first derivatives of $(\check g,\check\bw)$ on the hypersurface $\{\sigma=\sigma_2\}$. The solution exists near this hypersurface, and $\cG=0$ on this hypersurface. We also extend the coordinates and the frame along $l$ from their values on this hypersurface. By Proposition~\ref{prop:structure}(ii), along past-directed causal curves $u$ does not increase and $X-\frac1\varkappa\zeta^\varkappa$ decreases. The points of $\cT^+$ are those with $\sigma_0\le\sigma<\sigma_1^+$, $u\le u_\sharp^+$, and $X-\frac1\varkappa\zeta^\varkappa\le\log r_0+4$; hence, if $\delta'>0$ is small, a causal curve traced toward the past from a point of the part $\sigma_2\le\sigma<\sigma_2+\delta'$ of $\cT^+$ reaches the hypersurface $\{\sigma=\sigma_2\}$ at a point of $\cT^+$. Since the constraint equations hold there, it follows from Lemma~\ref{lem:gauge} that the solution satisfies \eqref{eq:EE} in this part of $\cT^+$. In this part, the solution written in the coordinates and the frame adapted to the rays does not depend on the choice of the extension. Indeed, whichever extension one starts from, $Z$ satisfies the same system with the same initial values on the hypersurface $\{\sigma=\sigma_2\}$, so the results are equal by uniqueness in the domain of dependence. This contradicts the fact that $\sigma_2$ is the supremum. Therefore $\sigma_2=\sigma_1^+$, the solution is defined on all of $\cT^+$, and \eqref{eq:Zcont} holds.

\emph{Relation to the solution of Lemma~\ref{lem:cauchy}.} Suppose that the point $p'$ that represents $p\in\cY_1$ in the coordinates of Lemma~\ref{lem:startcoord} belongs to $\cT^+$. Then the solution near $p'$ is equal to the solution of Lemma~\ref{lem:cauchy} near $p$ written in these coordinates and this frame. Indeed, on a causal curve with respect to $g'$ traced toward the past from $p$, until it reaches $\{\sigma=\sigma_0\}$, we have $\sfd\ge\sfd_\sharp^+$, $\zeta\le\theta$, and $X\le\log r_0+\frac{17}4$ (Proposition~\ref{prop:structure}(ii)), and $\zeta^{\rm b}$ increases (Lemma~\ref{lem:hatX}(iii)). Hence, by Lemma~\ref{lem:startcoord}(i), the curve does not leave $\cY_1$. The two solutions are equal near $\{\sigma=\sigma_0\}$, and so they are equal by the uniqueness of solutions.

\emph{(i) and (ii).} By \eqref{II:eq:pexp}, \eqref{eq:pairs}, and \eqref{eq:Zcont}, $w-w_{\rm b}$ is at most $C\hat\eps(r/r_0)^{2\varkappa}\zeta^{-p(w)}$, including derivatives of order at most $N_1-3$ with respect to $\pa_\sigma$, $\pa_X$, and rotations. This is (i). We prove (ii). In the part $u\le2u_3$ of $\cT^+$, let $Z^{\rm o}$ be the $Z$ formed from the difference between the value of $\cU[0]$ at the point with the same $u,r$ and the value of $\cU[z_0]$. In this part the difference between $\cU[0]$ and $\cU[z_0]$ is at most $C|z_0|$ (Lemma~\ref{lem:bg}(iii), (iv); also when $\cc<0$, we have $|z_\infty|\le C|z_0|$ on the rays of $\cU[z_0]$ passing through this part), and $r$ is bounded below by a positive constant, so that $|Z^{\rm o}|\le C\hat\eps$. Now $Z$ and $Z^{\rm o}$ are solutions of the same system, and by Lemma~\ref{lem:startcoord}(iv) they are equal on $\{\sigma=\sigma_0\}$. Since $u$ does not increase toward the past, a causal curve traced toward the past from a point of the part $u\le2u_3$ stays in this part until it reaches $\{\sigma=\sigma_0\}$. Hence, by the uniqueness of solutions, $Z=Z^{\rm o}$ for $u\le2u_3$. This is (ii).
\end{proof}

\subsection{The embedding of the solution on $\cT$ into $M$}\label{subsec:embed}
In this subsection we embed the solution of the preceding subsection into $M$ and complete the proof of Proposition~\ref{prop:cone3} and Lemma~\ref{lem:usharp}. Then we study how the images of $\cX$ and $\cT$ overlap and how they are related to $\cE$ (Lemma~\ref{lem:overlap}). Using this, we prove three lemmas that are used in Sections~\ref{sec:far} and~\ref{sec:global} (Lemmas~\ref{lem:conepast}, \ref{lem:startregion}, and \ref{lem:tobase}).

\emph{The compact part $\cT_+$.} Let $u_\sharp\le u'<u_\sharp^+$. Along a causal curve traced toward the past, $X$ may increase slightly; what is known to decrease is $X-\frac1\varkappa\zeta^\varkappa$. We therefore enlarge the part $X\le\log r_0+3$ of $\cT(u')$ slightly as follows.
\begin{equation}\label{eq:Tplus}
\sigma_*:=\log r_0+3-\log(u_1-u'),\qquad\cT_+:=\Bigl\{p\in\cT(u'):\ X-\frac1\varkappa\zeta^\varkappa\le\log r_0+3-\frac1\varkappa e^{-\varkappa\sigma_*}\Bigr\}.
\end{equation}
The set $\cT_+$ has the following properties.
\begin{itemize}[nosep]
\item The part $X\le\log r_0+3$ of $\cT(u')$ is contained in $\cT_+$. Indeed, there $\sigma=X-\log\sfd\le\sigma_*$, that is, $\zeta\ge e^{-\sigma_*}$.
\item On $\cT_+$ we have $\sigma\le\sigma_*$ and $X\le\log r_0+\frac{13}4$. Indeed, since $X\ge\sigma+\log(u_1-u')$, the value on $\cT_+$ of the increasing function $\sigma+\log(u_1-u')-\frac1\varkappa e^{-\varkappa\sigma}$ of $\sigma$ is at most its value at $\sigma=\sigma_*$. The estimate of $X$ follows from $\zeta^\varkappa/\varkappa\le\frac14$.
\item $\cT_+$ is compact. Indeed, when $\sigma=\sigma_*$, the difference between $X_{\rm out}(\sigma)$ and $\sigma+\log(u_1-u')$ is larger than 1, so that $\cT_+$ stays away from the upper end in $\sigma$ of $\cT(u')$.
\item A causal curve traced toward the past from a point of $\cT_+$ stays in $\cT_+$ until it reaches the hypersurface $\{\sigma=\sigma_0\}$ (Proposition~\ref{prop:structure}(ii)).
\end{itemize}

\begin{proof}[Proof of Proposition~\ref{prop:cone3}(iii) and of Lemma~\ref{lem:usharp}]
\emph{The embedding.} Put $A:=\cT_+\cap\{\sigma=\sigma_0\}$. Near $A$, the solution of Lemma~\ref{lem:cauchy}, written in the coordinates and the frame of Lemma~\ref{lem:startcoord}, continues also on the side $\sigma<\sigma_0$. Let $D$ be a small neighborhood of $\cT_+$, and let $\iota_0$ be the map that regards a point near $A$ as a point near $\cY_1$ by means of the coordinates of Lemma~\ref{lem:startcoord} and maps it by $\iota_{\cX}$. We check the assumptions of Lemma~\ref{lem:glue} for $D_+=\cT_+$.

We show assumption (a). In $D$, $\sigma$ increases strictly toward the future. Hence an inextendible curve traced toward the past from a point of $\cT_+$ reaches $A$ and stays in $\cT_+$ until it does; after that it is in the region $\sigma<\sigma_0$ and does not return to $\cT_+$.

We show assumption (b). The map $\iota_0$ is a diffeomorphism onto an open subset of $M$ that preserves the metric and the fluid. We show that $\iota_0(A)$ is acausal. Let $P=\iota_{\cX}(p)\in\iota_0(A)$ with $p\in\cY_1$, and consider a causal curve traced toward the past in $M$ from $P$. By Lemma~\ref{lem:embed}, it stays in $\iota_{\cX}(\hat\cX)$ until it reaches $\sj(\cS)$, and after that it does not return to $\iota_{\cX}(\hat\cX)$. We pull back to $\hat\cX$ the portion up to where it reaches $\sj(\cS)$. Since $u\le u'<u_\sharp^+$ at $p$, it follows from Lemma~\ref{lem:startcoord}(i) and Lemma~\ref{lem:hatX}(iii) that $u^{\rm b}\le\hat u_\sharp$ on the pulled-back curve. While the curve is in $\cY_1$, $\sigma$ decreases strictly, so that it does not return to $\{\sigma=\sigma_0\}$. Also, during this time $u\le u'$ and $X\le\log r_0+\frac{13}4+\frac14$, so that by Lemma~\ref{lem:startcoord}(i), $\sfd^{\rm b}$ is inside the range in the definition of $\cY_1$. Hence the curve leaves $\cY_1$ only when $\zeta^{\rm b}$ exceeds $\frac{17}{16}\theta$. By Lemma~\ref{lem:hatX}(iii), $\zeta^{\rm b}>\frac{17}{16}\theta$ also afterward. Since $\zeta^{\rm b}\le(1+C\hat\eps)\theta$ at the points of $\cY_1$ that correspond to $A$, the curve does not return to $\iota_0(A)$. Therefore $\iota_0(A)$ is acausal.

Hence, by Lemma~\ref{lem:glue}, there is a diffeomorphism $\iota_{\cT}$ from a neighborhood of $\cT_+$ onto an open subset of $M$ that preserves the metric and the fluid and is equal to $\iota_0$ near $A$. A causal curve traced toward the past in $M$ from a point of $\iota_{\cT}(\cT_+)$ stays in $\iota_{\cT}(\cT_+)$ until it reaches $\iota_0(A)$. Setting $\iota:=\iota_{\cT}$, we obtain the first half of (iii).

\emph{Relation to $\cE$.} Let $p\in\cT(u')$ with $X(p)\le\log r_0+3$ and $u(p)\le2u_3$. We trace the integral curve of $l$ through $p$ toward the past down to a point $p_0$ of $\{\sigma=\sigma_0\}$. By Lemma~\ref{lem:startcoord}(ii), $\iota(p_0)$ is a point of the future domain of dependence of the part $|x|>R_3$ of $\Sigma$, and the values of $u^{\rm o},r^{\rm o},\omega^{\rm o}$ there are equal to $u,r,\omega$ of $p_0$. Since $u(p_0)\le2u_3$, we have $\iota(p_0)\in\cE$. Since $\iota$ is an isometry, it maps the integral curve of $l$ from $p_0$ to $p$ to the null geodesic emanating from $\iota(p_0)$ with initial tangent vector $-\nabla u^{\rm o}$. This is an outgoing ray of $\cE$, and it continues within $\cE$, with $r\to\infty$ along it (Lemma~\ref{lem:cE}(ii)). The functions $r$ and $r^{\rm o}$ give the same affine parameter on this geodesic. Hence $\iota(p)$ is the point of $\cE$ with the same $u,r,\omega$. This proves Proposition~\ref{prop:cone3} for $u'$.

\emph{Lemma~\ref{lem:usharp}.} For every $u'$ with $u_\sharp\le u'<u_\sharp^+$, the solution is the restriction of the same solution on $\cT^+$, and $\eps_0$ and $C$ do not depend on $u'$. The maps $\iota$ for two numbers $u'$ are equal at the points of $\{\sigma=\sigma_0\}$ on the integral curve of $l$ through a point of the common part, and they map this curve to null geodesics with the same initial point and tangent vector; hence they are equal on the common part.

Let $\cc=0$. The constants $C$ and the conditions on $\eps_0$ from Section~\ref{subsec:tube} up to this point did not depend on $u_\sharp$. For two values of $u_\sharp$, the definitions of $\cS$, $\sj$, the initial values of the reduced equations, and the coordinates near $\Sigma_\theta$ are the same. Hence, by the uniqueness of solutions, the solutions and $\iota_{\cX}$ on the common part of the sets $\hat\cX$, and then the solutions and $\iota_{\cT}$ on the common part of the sets $\cT$, are all equal.
\end{proof}

In what follows, $\cT_+$ and $\iota_{\cT}$ are those for $u'=u_\sharp$. The same statements hold for the other $u'$.

\begin{lemma}\label{lem:overlap}
If $\eps_0$ is small, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item If the point $p'$ that represents $p\in\cY_1$ in the coordinates of Lemma~\ref{lem:startcoord} belongs to $\cT_+$, then $\iota_{\cX}(p)=\iota_{\cT}(p')$.
\item If $p\in\hat\cX$, $p'\in\cT_+$, and $\iota_{\cX}(p)=\iota_{\cT}(p')$, then $p\in\cY_1$, and $p'$ is the point that represents $p$ in the coordinates of Lemma~\ref{lem:startcoord}.
\item If $p\in\hat\cX$ and $\iota_{\cX}(p)\in\cE$, then $u^{\rm b}(p)\le\frac{15}8u_3$. Conversely, if $p\in\hat\cX$ and $u^{\rm b}(p)\le\frac94u_3$, then some neighborhood of $\iota_{\cX}(p)$ in $J^+(\Sigma)$ is contained in $\cE$.
\item $\iota_{\cX}(\hat\cX\setminus\cS)\cup\iota_{\cT}(\cT_+)$ does not intersect $J^-(\sj(\cS))$. Consequently, a causal curve traced toward the past from a point of $\sj(\cS)$ does not enter this set.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) We trace the integral curve of $l$ through $p'$ toward the past down to a point $p_0'$ of $\{\sigma=\sigma_0\}$. As we saw in Section~\ref{subsec:cont}, the corresponding curve lies in $\cY_1$. At $p_0'\in A$, the values of $\iota_{\cX}$ and $\iota_{\cT}$ are equal. Both maps send this curve to null geodesics with the same initial point and tangent vector, so that the images of $p$ and $p'$ are also equal.

(ii) We trace the integral curve of $l$ through $p'$ toward the past down to a point $p_0'\in A$ of $\{\sigma=\sigma_0\}$, and let $p_0\in\cY_1$ be the point corresponding to $p_0'$. The image of this curve under $\iota_{\cT}$ is a past-directed null geodesic from $\iota_{\cX}(p)$ to $\iota_{\cX}(p_0)$. Its final point $\iota_{\cX}(p_0)$ belongs to $\iota_{\cX}(\hat\cX\setminus\cS)$, so that by Lemma~\ref{lem:embed} the whole curve lies in $\iota_{\cX}(\hat\cX)$. Pulling it back to $\hat\cX$, we obtain a future-directed null geodesic $\gamma$ from $p_0$ to $p$ whose tangent vector at $p_0$ is $l$. As long as $\gamma$ is in $\cY_1$, it is an integral curve of $l$. During this time $u=u(p')\le u_\sharp$ and $X\le\log r_0+\frac{13}4$, so that $\sfd^{\rm b}$ is inside the range in the definition of $\cY_1$ and $u^{\rm b}<\hat u_\sharp$. The quantity $\zeta^{\rm b}$ is at most $(1+C\hat\eps)\theta$ at $p_0$ and decreases strictly along $\gamma$ (Lemma~\ref{lem:hatX}(iii)). At points of $\hat\cX$ with $u^{\rm b}\le\hat u_\sharp$, we have $\zeta^{\rm b}\ge\frac12\theta$. Hence $\gamma$ does not leave $\cY_1$ before it reaches $p$. Therefore $p\in\cY_1$, and the coordinates of $p$ are $u,r,\omega$ of $p'$.

(iii) Let $p\in\hat\cX$ with $\iota_{\cX}(p)\in\cE$, and suppose that $u^{\rm b}(p)>\frac{15}8u_3$. Take a curve from $p$ toward the past that proceeds in the direction of the outgoing ray of $\cU[z_0]$ with the direction of the ingoing ray added in a small proportion $\epsilon_2$. If $\hat\eps$ is small depending on $\epsilon_2$, this is a timelike curve with respect to $g'$, and it reaches a point $q$ of $\cS$ before $s$ has decreased by $C$. When $\hat\cc(\sd')<0$, however, it may arrive at the center before reaching $\cS$. In that case we trace from there on toward the past along the central line down to $\cS$, and let $q$ be the point reached. This $q$ does not belong to $\Sigma$. If the curve does not arrive at the center, then, since $u^{\rm b}$ is constant on outgoing rays of $\cU[z_0]$, we have $u^{\rm b}(q)>\frac{31}{16}u_3$ provided that $\epsilon_2$ has been taken small. By Lemma~\ref{lem:cE}(i), the image of this curve stays in $\cE$ until it reaches $\Sigma$. Suppose that $q\in\Sigma$. Then the label of $q$ in $\cE$ is equal to its label in $\cU[0]$ (Lemma~\ref{lem:hatX}(ii) and Lemma~\ref{lem:cE}(iii)). This differs from $u^{\rm b}(q)$ by at most $C|z_0|$, and hence is larger than $2u_3$, contradicting the definition of $\cE$. Suppose that $q\notin\Sigma$. Then a causal curve traced toward the past from $\sj(q)$ reaches $\Sigma$ at a point with $y\le0.22$ (Lemma~\ref{lem:tube}(iii)). Since $y=0.24$ occurs at $|x|=R_2<R_3$, this contradicts Lemma~\ref{lem:cE}(i). Hence the first half holds. We show the second half. If $u^{\rm b}(p)\le\frac94u_3$, then by (1) of Section~\ref{subsec:start2}, $\iota_{\cX}(p)$ belongs to the future domain of dependence of the part $|x|>R_3$ of $\Sigma$, and $u^{\rm o}(p)\le\frac94u_3+C\hat\eps<2u_3$. Hence the second half holds.

(iv) For $\iota_{\cX}(\hat\cX\setminus\cS)$, this was shown in Lemma~\ref{lem:embed}. A causal curve traced toward the past from a point of $\iota_{\cT}(\cT_+)$ reaches $\iota_0(A)\subset\iota_{\cX}(\hat\cX\setminus\cS)$. If a point of $\iota_{\cT}(\cT_+)$ belonged to $J^-(\sj(\cS))$, then a point of $\iota_0(A)$ would also belong to $J^-(\sj(\cS))$, contradicting what has just been said.
\end{proof}

The next lemma states where a curve traced toward the past from a point of $\cT$ goes. It is used in Section~\ref{sec:far}, when the solution is extended to infinity and embedded in $M$.
\begin{lemma}\label{lem:conepast}
For the $\iota$ of Proposition~\ref{prop:cone3}, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item Let $p\in\cT$ with $X(p)\le\log r_0+3$. Then $\iota(p)$ belongs to $\cE$ only when $u(p)\le2u_3$.
\item Let $p\in\cT$ with $X(p)\le\log r_0+2$, and consider a causal curve traced toward the past in $M$ from $\iota(p)$. Until it reaches the image of the hypersurface $\{\sigma=\sigma_0\}$, the curve proceeds within the image of the part $X\le\log r_0+3$ of $\cT$, with $\sigma$ decreasing. After that it enters neither $\iota(\cT\cap\{X\le\log r_0+3,\ \zeta\le\frac12\theta\})$ nor the part $\sfd\le\sfd_0$, $r\ge r_0$ of $\cE$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\iota(p)\in\cE$. We trace the outgoing ray through $p$ toward the past down to a point $p_0$ of $\{\sigma=\sigma_0\}$. By Lemma~\ref{lem:cE}(i), $\iota(p_0)\in\cE$. At the point of $\cY_1$ corresponding to $p_0$ we have $u^{\rm b}\le\frac{15}8u_3$ by Lemma~\ref{lem:overlap}(iii). It follows from Lemma~\ref{lem:startcoord}(i) and the definition of the coordinates on $\Sigma_\theta$ that $u=u^{\rm o}$ on the ray through $p_0$. Since $u^{\rm o}\le2u_3$ on $\cE$, we obtain $u(p)=u(p_0)\le2u_3$.

(ii) Until it reaches the image of $\{\sigma=\sigma_0\}$, the curve is in $\iota_{\cT}(\cT_+)$, and $\sigma$ decreases strictly. Since $X-\frac1\varkappa\zeta^\varkappa$ also decreases, we have $X\le X(p)+\frac14\le\log r_0+3$. This is the first half.

After that, the curve stays in $\iota_{\cX}(\hat\cX)$ until it reaches $\sj(\cS)$. At the point of $\cY_1$ corresponding to the point of $\{\sigma=\sigma_0\}$ we have $u\le u_\sharp$, so that $u^{\rm b}\le\hat u_\sharp$ on the curve from there on (Lemma~\ref{lem:startcoord}(i), Lemma~\ref{lem:hatX}(iii)). Also, at this point $\zeta^{\rm b}\ge(1-C\hat\eps)\theta$, and $\zeta^{\rm b}$ increases toward the past as long as $\zeta^{\rm b}\le\zeta_1$ (Lemma~\ref{lem:hatX}(iii)). Hence $\zeta^{\rm b}\ge(1-C\hat\eps)\theta$ on this portion of the curve. If a point of this portion were also the image of a point $p'$ of $\cT$ with $X\le\log r_0+3$ and $\zeta\le\frac12\theta$, then Lemma~\ref{lem:overlap}(ii) and Lemma~\ref{lem:startcoord}(i) would give $\zeta(p')\ge(1-C\hat\eps)\theta$, a contradiction. If a point of this portion belongs to $\cE$, then by Lemma~\ref{lem:overlap}(iii) and (1) of Section~\ref{subsec:start2}, the value of $\zeta$ in $\cE$ is also at least $(1-C\hat\eps)\theta$, so that if $\sfd\le\sfd_0$, then $r=\sfd/\zeta\le\frac32\sfd_0/\theta\le\frac34r_0$.

By Lemma~\ref{lem:overlap}(iv), the curve after it has reached $\sj(\cS)$ does not enter $\iota_{\cT}(\cT_+)$. If it reached $\sj(\cS)$ at a point of $\Sigma$, then it does not return to $J^+(\Sigma)$ afterward, and so does not enter $\cE$ either. If it reached it at a point not belonging to $\Sigma$, then the curve reaches $\Sigma$ at a point with $y\le0.22$ (Lemma~\ref{lem:tube}(iii)), and so by Lemma~\ref{lem:cE}(i) it does not enter $\cE$.
\end{proof}

The next lemma summarizes the facts on the part from $\cS$ to the hypersurface $\{\zeta=\frac34\theta\}$; it is used in the lemma of Section~\ref{sec:far} that divides $J^+(\Sigma)$.
\begin{lemma}\label{lem:startregion}
Let $u'\ge u_3$ be a number with $u_1-u'\ge\frac65\sfd_\sharp$, and let $\cX'$ be the set of all points of $\cU[z_0]$ that lie on the hypersurface $\cS$ or to its future and satisfy
\[
\zeta\ge\tfrac34\theta,\qquad\tfrac52u_3\le u\le u'.
\]
Then $\cX'$ is a compact set contained in $\cX$, and $r\le\frac13r_0$ on it. If we denote by $\iota$ also the restriction of $\iota_{\cX}$ of Lemma~\ref{lem:embed} to a neighborhood of $\cX'$, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $\iota=\sj$ on $\cS$, and the future side of $\cS$ is mapped to the future side of $\sj(\cS)$.
\item If $p\in\cX'$ and $\zeta(p)\le\frac{15}{16}\theta$, then $\iota(p)$ is also the image, under the $\iota$ of Proposition~\ref{prop:cone3}, of a point in the interior of $\cT$ with $X\le\log r_0+1$.
\item If $p\in\cX'$ and $u(p)\le\frac94u_3$, then some neighborhood of $\iota(p)$ in $J^+(\Sigma)$ is contained in $\cE$. Conversely, every point of $\cE$ with $u\ge\frac94u_3$ and $\zeta\ge\frac78\theta$ belongs to $\iota(\cX')$.
\item When the same point of $M$ is represented by two coordinate systems, as in (ii) and (iii), the ratios of the two values of $\sfd$ and of the two values of $\zeta$ differ from 1 by at most $C\hat\eps$.
\end{enumerate}
\end{lemma}
\begin{proof}
On $\cX'$ we have $\sfd\le u_1+\frac52|u_3|\le\frac12\sfd_0$, so that $r=\sfd/\zeta\le\frac23\sfd_0/\theta\le\frac13r_0$. Also, since $u\le u'<u_\sharp$ and $\frac12\sfd_0\le\frac12\theta e^6r_0$, we have $\cX'\subset\cX$ by Lemma~\ref{lem:hatX}(i). Since $\cX'$ is a closed subset of $\cX$, it is compact. (i) is Lemma~\ref{lem:embed}.

(ii) The point $p$ belongs to $\cY$, and since $\sfd^{\rm b}(p)\ge\frac65\sfd_\sharp$, it belongs to $\cY_1$ as well. If $p'$ denotes the point that represents $p$ in the coordinates of Lemma~\ref{lem:startcoord}, then by Lemma~\ref{lem:startcoord}(i), $\frac58\theta<\zeta(p')<\theta$, $\sfd(p')>\sfd_\sharp$, and $X(p')\le\log r_0$. Hence $p'$ is in the interior of $\cT$, and by Lemma~\ref{lem:overlap}(i), $\iota_{\cX}(p)=\iota_{\cT}(p')$.

The first half of (iii) is Lemma~\ref{lem:overlap}(iii). We show the second half. Let $P\in\cE$ be a point whose label is at least $\frac94u_3$ and where $\zeta\ge\frac78\theta$. We trace the outgoing ray of $\cE$ through $P$ toward the past down to a point $P_0$ of $\Sigma$. The label of the ray is between $\frac94u_3$ and $2u_3$, and $\zeta\ge\frac78\theta$ on the ray. By Lemma~\ref{lem:cE}(iii), the solution is equal to $\cU[0]$ on this ray, and $P_0$ lies in the part $R_3<|x|<R_4$ of $\Sigma$; hence $P_0\in\cS$, and $P_0\in\cX'$ if $\eps_0$ is small ($\zeta^{\rm b}\ge3\theta$ on $\cS$). Consider the largest portion of the ray starting at $P_0$ that is contained in $\iota_{\cX}(\cX')$. Since $\cX'$ is compact, its final point can be written as $\iota_{\cX}(q)$ with $q\in\cX'$. Since $u^{\rm b}(q)\le\frac{15}8u_3$ by Lemma~\ref{lem:overlap}(iii), (1) of Section~\ref{subsec:start2} applies, and $u^{\rm b}(q)$ and $\zeta^{\rm b}(q)$ differ from the values in $\cE$ by at most $C\hat\eps$, so that $\frac52u_3<u^{\rm b}(q)<u'$ and $\zeta^{\rm b}(q)>\frac34\theta$. Hence the points near $q$ that lie on $\cS$ or to its future belong to $\cX'$. The ray remains on the future side of $\sj(\cS)$ also when it proceeds toward the future from $\iota_{\cX}(q)$, so that the final point is $P$.

(iv) is, for (ii), Lemma~\ref{lem:startcoord}(i), and, for (iii), the estimate in (1) of Section~\ref{subsec:start2}.
\end{proof}

The next lemma is used to relate points of $\cT$ to points of the hypersurface $\{y=0.213\}$ when we study the future of the central region.
\begin{lemma}\label{lem:tobase}
Let $\cc\ge0$. Let $p$ be a point of the $\cX'$ of Lemma~\ref{lem:startregion}, or a point of $\cT$ with $X\le\log r_0+3$. Let $s_+$ be the value of $s$ at the place where the outgoing ray of $\cU[z_0]$ with label $u(p)$ emanates from the hypersurface $\{y=0.213\}$, and suppose that $s_+\ge0$. Then there is a point $q$ of $\{y=0.213\}$ with $|s(q)-s_+|<\frac1{16}$ such that
\begin{equation}\label{eq:tobase}
\iota(p)\in J^+(\sj(q)).
\end{equation}
\end{lemma}
\begin{proof}
Let $p\in\hat\cX$ with $u^{\rm b}(p)\le\hat u_\sharp$, and let $s_+$ here be the above value for the ray with label $u^{\rm b}(p)$. Suppose that $s_+\ge-\frac1{16}$ (we allow slightly negative values because of the use in the next paragraph). As in the proof of Lemma~\ref{lem:overlap}(iii), take a curve from $p$ toward the past that proceeds in the direction of the outgoing ray of $\cU[z_0]$ with the direction of the ingoing ray added in a small proportion $\epsilon_2$. If $\hat\eps$ is small depending on $\epsilon_2$, this is a timelike curve with respect to $g'$. When the outgoing ray through $p$ is traced toward the past, it reaches $\{y=0.213\}$ at a point with $s=s_+$. As long as $s$ has not decreased by more than $C$, the values of $s$ and $y$ on the two curves differ by at most $C\epsilon_2$; hence, if $\epsilon_2$ is taken small, the curve reaches $\{y=0.213\}$ at a point $q\in\cS$ with $|s(q)-s_+|<\frac1{32}$. Mapping the curve by $\iota_{\cX}$, we obtain $\iota_{\cX}(p)\in J^+(\sj(q))$. When $p\in\cX'$, this suffices.

Let $p\in\cT$ with $X(p)\le\log r_0+3$. We trace the integral curve of $l$ through $p$ toward the past down to a point $p_0'$ of $\{\sigma=\sigma_0\}$, and let $p_0\in\cY_1$ be the point corresponding to $p_0'$. Then $\iota(p)\in J^+(\iota_{\cX}(p_0))$. By Lemma~\ref{lem:startcoord}(i), the ratio of $u^{\rm b}(p_0)$ to $u(p)$ differs from 1 by at most $C\hat\eps$ (since $u_1=0$, we have $\sfd=-u$). For the label $u$ of the rays emanating from $\{y=0.213\}$, the derivative of $\log(-u)$ with respect to $s$ is bounded above by a negative constant. Indeed, its derivative with respect to $s_\infty$ is $-\mathsf k(z_\infty)/\mathsf m(z_\infty)$ (\eqref{eq:uouter}, \eqref{eq:udef}), and the derivative of $s_\infty$ with respect to the value of $s$ on $\{y=0.213\}$ is bounded below by a positive constant, because $ds/d\tau=-1/c_+$ along the rays (\eqref{eq:outrays}) and the derivative of $1/c_+$ with respect to $s$ is bounded. Hence the difference between $s_+$ and the value corresponding to $s_+$ for $p_0$ is at most $C\hat\eps$. The assertion follows from what was shown in the preceding paragraph applied to $p_0$.
\end{proof}

\subsection{Estimates near the light cone emanating from a point on the central line when $\cc<0$}\label{subsec:nearsum}
In this subsection let $\cc<0$; we collect what is used in Section~\ref{sec:start} to construct the initial values of the solution inside the light cone. First we define the part $\cZ$ of $M$ under consideration and coordinates on it. Then we give properties of the causal curves traced toward the past from it (Lemma~\ref{lem:nearpast}) and estimates of the difference between the solution and flat spacetime (Proposition~\ref{prop:nearsum}).

\emph{The unit of length.} From here on, in this subsection and in the arguments on the solution inside the light cone in Sections~\ref{sec:start} to~\ref{sec:global}, we measure lengths in units of $K_1\ell$ (this length itself is measured in the unit of length of $M$). Namely, let
\begin{equation}\label{eq:unit}
g:=(K_1\ell)^{-2}g_M,\qquad\bw:=(K_1\ell)^{-1/2}\bw_M,\qquad q:=\tfrac2{\sqrt3}f\,\bw
\end{equation}
be the metric on $M$ and the one-form representing the fluid (where $f=\{-g^{-1}(\bw,\bw)\}^{1/2}$). The symbols $u,r,R,\sfd$, as well as the argument of $\mathfrak c$ and the argument and the values of $r_{\rm c}$ (Section~\ref{subsec:start2}), denote the corresponding quantities of the preceding subsections divided by $K_1\ell$. Since $\cU[z_0]$ measured in units of $\ell$ is $\cU_-$, these are the same units as in Section~\ref{subsec:bgflat}, and we use the coordinates $u_{\rm c},v_{\rm c},\tilde x$ of that section, as well as $f_\flat,\bw_\flat$ and $x_{n,\flat},x_{l,\flat}$, as they are. We have $u_1=3$ and $\zeta=(3-u)/r$. The letter $X$ denotes, as before, the logarithm of $r$ measured in the unit of length of $M$; that is, $X=\log(K_1\ell\,r)$. The $\mathfrak e_{(\mu)}$ of \eqref{eq:conestart} denote those multiplied by $K_1\ell$, so that they are orthonormal with respect to $g$. The function $\nu_{\rm c}$ and the form of \eqref{eq:conestart} are unchanged.

\emph{The coordinates and the set $\cZ$.} Consider the images of the points $\mathfrak c(u)$ on the central line, and set
\[
o_1:=\iota_{\cX}(\mathfrak c(1)).
\]
On the part $\frac12\le u^{\rm b}\le\frac94$ of $\hat\cX$ we have the coordinates $(u^{\rm c},r^{\rm c},\omega^{\rm c})$, and on $\cT_+$ we have the coordinates $(u,r,\omega)$. By means of $\iota_{\cX}$ and $\iota_{\cT}$, we regard these as coordinates on the images in $M$, and we write both of them as $(u,r,\omega)$. Let $\cZ$ be the set of all points of $M$ that belong to this part of $\iota_{\cX}(\hat\cX)$ or to $\iota_{\cT}(\cT_+)$ and satisfy
\[
\tfrac34\le u\le\tfrac32,\qquad X\le\log r_0+3.
\]
The set $\cZ$ contains the portion $\{r=r_{\rm c}(u)\}$ of the central line.

\begin{lemma}\label{lem:nearpast}
If $\eps_0$ is small, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item The coordinates $(u,r,\omega)$ of a point of $\cZ$ are uniquely determined ($\omega$ is not determined on the central line). Every $(u,r,\omega)$ with $\frac34\le u\le\frac32$, $r\ge r_{\rm c}(u)$, and $X\le\log r_0+3$ is the coordinate triple of exactly one point of $\cZ$. When $\frac34\le u_0\le\frac32$, the point whose coordinates are $(u_0,r,\omega)$ is the point, with parameter value $r$, of the null geodesic emanating from $\iota_{\cX}(\mathfrak c(u_0))$ with \eqref{eq:conestart} as its initial tangent vector. Here the value of the parameter at $\iota_{\cX}(\mathfrak c(u_0))$ is taken to be $r_{\rm c}(u_0)$. Also, if $p\in\hat\cX$ and $\iota_{\cX}(p)\in\cZ$, then the difference between $u$ of $\iota_{\cX}(p)$ and the label $u^{\rm b}(p)$ in $\cU[z_0]$ is at most the product of $\hat\eps$ and a number depending only on $K_1,\theta,r_0,R_4,R_\sharp$.
\item Consider a causal curve traced toward the past in $M$ from a point of $\cZ$ with $X\le\log r_0+2$. The curve leaves $\cZ$ only through a point where $u=\frac34$, and until then $u$ does not increase. If the curve is timelike, $u$ decreases strictly. After it has left $\cZ$, it does not return to $\cZ$. Moreover, the curve reaches $\sj(\cS)$ only after it has left $\cZ$.
\item $\cZ$ does not intersect $J^-(\sj(\cS))$. In particular, $o_1$ lies on the future side of $\sj(\cS)$, and a causal curve traced toward the past from a point of $\sj(\cS)$ does not enter $\cZ$.
\item Let $\frac34\le u_0\le\frac32$. A point of $\cZ$ with $X\le\log r_0+2$ belongs to $J^+(\iota_{\cX}(\mathfrak c(u_0)))$ if and only if $u\ge u_0$ there. If $u>u_0$, this point is reached from $\iota_{\cX}(\mathfrak c(u_0))$ by a future-directed timelike curve.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\iota_{\cX}(p)=\iota_{\cT}(p')$ with $p\in\hat\cX$ and $p'\in\cT_+$, and suppose that either $u^{\rm c}(p)$ or $u(p')$ is at least $\frac{23}{32}$. By Lemma~\ref{lem:overlap}(ii), $p\in\cY_1$, and $p'$ is the point that represents $p$ in the coordinates of Lemma~\ref{lem:startcoord}. Since the differences between $u^{\rm c}$, $u^{\rm b}$, and the $u$ of Lemma~\ref{lem:startcoord} are small, the $u$ of Lemma~\ref{lem:startcoord} is at least $\frac{11}{16}$ at $p$. Hence, by Lemma~\ref{lem:startcoord}(iii), $(u^{\rm c},r^{\rm c},\omega^{\rm c})$ at $p$ are equal to $(u,r,\omega)$ of $p'$. Since each of $\iota_{\cX}$ and $\iota_{\cT}$ is one-to-one, it follows that the coordinates are determined.

Let $(u,r,\omega)$ be values in the range described in (i). By Lemma~\ref{lem:hatX}(i), (iii), the part $\frac12\le u^{\rm b}\le\frac94$ of $\hat\cX$ is the part of $\cU^+$ described by this condition and $\zeta^{\rm b}\ge\frac12\theta$. By Lemma~\ref{lem:Sgeom}(iii), this part consists of the whole of the portions, from the central line up to $\zeta^{\rm b}=\frac12\theta$, of the outgoing rays of $\cU[z_0]$ with labels between $\frac12$ and $\frac94$. Hence, if $\zeta\ge\frac34\theta$, there is a point in this part whose coordinates $(u^{\rm c},r^{\rm c},\omega^{\rm c})$ are $(u,r,\omega)$. If $\zeta\le\theta$, then $(u,r,\omega)$ is a point of $\cT_+$. There is only one point of $\cZ$ with coordinates $(u,r,\omega)$. Indeed, each of the two parts contains at most one such point, so that it suffices to consider a point $p$ of the above part of $\hat\cX$ and a point $p'$ of $\cT_+$ with the same coordinates. Since $\zeta(p')\le\theta$ and the differences between $(u^{\rm c},r^{\rm c})$ and $(u^{\rm b},r^{\rm b})$ are small, we have $\zeta^{\rm b}(p)\le\frac{17}{16}\theta$. The other conditions in the definition of $\cY_1$ follow from $\frac34\le u\le\frac32$ and $X\le\log r_0+3$, so that $p\in\cY_1$. By Lemma~\ref{lem:startcoord}(iii), $p'$ is the point that represents $p$ in the coordinates of that lemma, so that $\iota_{\cX}(p)=\iota_{\cT}(p')$ by Lemma~\ref{lem:overlap}(i). The assertion on the null geodesic is, in the part $\hat\cX$, the very definition of $(u^{\rm c},r^{\rm c},\omega^{\rm c})$. In the part $\cT_+$, it follows from the fact that the integral curves of $l$ are null geodesics and $r$ is their affine parameter. The estimate of the difference between $u$ and $u^{\rm b}$ was shown in (2) of Section~\ref{subsec:start2}.

(ii) We define a function $\bar u$ on the part of $\cN_0:=\iota_{\cX}(\hat\cX)\cup\iota_{\cT}(\cT_+)$ where the label is at most $\frac94$ as follows. At points where the coordinate $u$ is defined, $\bar u:=\max\{u,\frac{23}{32}\}$, and at points of $\iota_{\cX}(\hat\cX)$ with $u^{\rm b}\le\frac12$, $\bar u:=\frac{23}{32}$. It follows from what we saw in the proof of (i) that $\bar u$ is a uniquely determined continuous function. We show that $\bar u$ does not increase along past-directed causal curves. On $\cT_+$, and on $\hat\cX$ away from the central line, $-\nabla u$ is future-directed null, so that $u$ does not increase toward the past and decreases strictly along timelike curves. On $\hat\cX$, $u^{\rm c}$ is Lipschitz continuous up to and including the central line, so that $u^{\rm c}$ is differentiable almost everywhere along a curve and equals the integral of its derivative. At almost all points of the set of parameter values at which the curve is on the central line, the tangent vector of the curve is tangent to the central line and past-directed, so that the derivative of $u^{\rm c}$ is negative. Hence the same holds also for curves passing through the central line.

Let $P\in\cZ$ with $X(P)\le\log r_0+2$, and consider a causal curve traced toward the past from $P$. By Lemma~\ref{lem:embed} and the properties of $\iota_{\cT}$, the curve is in $\cN_0$ until it reaches $\sj(\cS)$. Since the label at $P$ is at most $\frac32$, Lemma~\ref{lem:startcoord}(i) and Lemma~\ref{lem:hatX}(iii) show that the label is at most $\frac94$ along this part of the curve, so that $\bar u$ is defined there. Until then $\bar u$ does not increase, and $X\le\log r_0+\frac94$ within $\iota_{\cT}(\cT_+)$. At points of $\iota_{\cX}(\hat\cX)$ with $u\ge\frac34$, $K_1\ell\,r$ is at most a constant multiple of $\ell$, so that $X\le\log r_0+3$ always holds. Hence, as long as $\bar u\ge\frac34$, the curve is in $\cZ$ and $\bar u=u$. Once $\bar u<\frac34$, it remains true that $\bar u<\frac34$ within $\cN_0$, so that the curve does not return to $\cZ$. Since $u^{\rm b}\le\frac14$ on $\cS$ (Lemma~\ref{lem:Sgeom}(iii)), the curve reaches $\sj(\cS)$ after $\bar u<\frac34$ has occurred. After that, by Lemma~\ref{lem:overlap}(iv), the curve does not enter $\iota_{\cX}(\hat\cX\setminus\cS)\cup\iota_{\cT}(\cT_+)$, and does not enter $\cZ$ either.

(iii) Since $u^{\rm b}\le\frac14$ on $\cS$, we have $\cZ\subset\iota_{\cX}(\hat\cX\setminus\cS)\cup\iota_{\cT}(\cT_+)$. Hence this follows from Lemma~\ref{lem:overlap}(iv).

(iv) Let $P\in\cZ$ be a point with $X\le\log r_0+2$. Suppose that $u(P)\ge u_0$. One can go from $P$ toward the past along the null geodesic of (i) to $\iota_{\cX}(\mathfrak c(u(P)))$, and then toward the past along the central line to $\iota_{\cX}(\mathfrak c(u_0))$; hence $P\in J^+(\iota_{\cX}(\mathfrak c(u_0)))$. If $u(P)>u_0$, this curve contains a timelike portion and is not a null geodesic, so that its two ends are joined by a timelike curve as well \cite[Proposition~4.5.10]{HawkingEllis}. Conversely, suppose that $P\in J^+(\iota_{\cX}(\mathfrak c(u_0)))$. Then there is a past-directed causal curve from $P$ to $\iota_{\cX}(\mathfrak c(u_0))\in\cZ$. By (ii), this curve does not leave $\cZ$, and $u$ does not increase. Hence $u(P)\ge u_0$.
\end{proof}
By (i) and (iv), the hypersurface $\{u=1\}$ is the future light cone with vertex at $o_1$. In Section~\ref{sec:start} we let $C_0$ be the continuation of this cone to future null infinity by means of the solution of Section~\ref{sec:far}.

In the next proposition, (i) gives estimates near the vertex $o_1$ in terms of the coordinates $\tilde x$, (ii) gives estimates along the light cone up to $X=\log r_0+3$, and (iii) gives the relation between these two coordinate systems. On $\{\frac34\le u\le\frac32,\ r\ge1\}$, we write $|\cdot|_k$ for the sum of the absolute values of the derivatives of order at most $k$ with respect to $\pa_u$ (with $r,\omega$ fixed), $\mathsf L=r\pa_r$ (with $u,\omega$ fixed), and the rotations $\mathcal R_1,\mathcal R_2,\mathcal R_3$. The frame is the one defined in Section~\ref{subsec:start2} on the hypersurface $\{\sigma=\sigma_0\}$, extended by parallel transport along $l$ in both directions, those of increasing and of decreasing $r$.

\begin{proposition}\label{prop:nearsum}
Let $\cc<0$, $K_1\ge K_0$, and $0\le k\le N_1-4$, and suppose that $\eps_0$ is small depending on $K_1$ and on the $\theta,r_0,R_4,R_\sharp$ chosen accordingly. Here $C$ denotes a constant that does not depend on $K_1$ or $\sd'$, and $C(K_1)$ a constant that may depend on $K_1$, $\theta$, $r_0$, $R_4$, $R_\sharp$, but not on $\sd'$.
\begin{enumerate}[label=(\roman*),nosep]
\item (Near the vertex.) The coordinates $\tilde x$ of Lemma~\ref{lem:bgflat}(i), transferred to $M$ by $\iota_{\cX}$, are coordinates on the part corresponding to $\{u_{\rm c}\ge\frac13,\ v_{\rm c}\le45\}$. There, including derivatives of order at most $k$ with respect to $\tilde x$, the components of $g-\eta$ are at most $CK_1^{-2}+C(K_1)\hat\eps$, and the components of $\hat e^{-1}(\bw-\bw_\flat)$ are at most $CK_1^{-1}+C(K_1)\hat\eps$. The point $o_1$ is a point with $|\tilde x^0-1|\le CK_1^{-1}$ and $\tilde x^i=0$. Moreover, for $\frac34\le u\le\frac32$, $\nu_{\rm c}(u)-1$ and the components of $\mathfrak e_{(\mu)}-\pa_{\tilde x^\mu}$ at $\mathfrak c(u)$ are at most $CK_1^{-1}+C(K_1)\hat\eps$, including derivatives of order at most $k$ with respect to $u$.
\item (Along the light cone.) For $\frac34\le u\le\frac32$, $r\ge1$, $X\le\log r_0+3$, and for each quantity $w$ among the frame coefficients, the connection coefficients, and the components of the Weyl curvature,
\begin{equation}\label{eq:nearw}
|w-w_\flat|_k\le CK_1^{-1}r^{-1}+C(K_1)\hat\eps\Bigl(\frac{K_1\ell\,r}{r_0}\Bigr)^{2\varkappa}r^{p(w)}.
\end{equation}
Here $p(w)$ is that of \eqref{II:eq:pexp}. Also,
\begin{equation}\label{eq:nearx}
\hat e^{-2}\bigl\{|x_n-x_{n,\flat}|_k+|x_l-x_{l,\flat}|_k+|x_m|_k\bigr\}\le CK_1^{-1}+C(K_1)\hat\eps\Bigl(\frac{K_1\ell\,r}{r_0}\Bigr)^{2\varkappa}.
\end{equation}
\item (Relation between the two coordinate systems.) The points with $\frac34\le u\le\frac32$, $5\le r\le15$ belong to the range of (i), and $\bigl|\tilde x^0-(u+r)\bigr|_k+\sum_i\bigl|\tilde x^i-r\,\omega^i\bigr|_k\le CK_1^{-1}+C(K_1)\hat\eps$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By \eqref{eq:bgscaled}, on $\{u_{\rm c}\ge\frac13,\ v_{\rm c}\le45\}$, $|u^{\rm b}-u_{\rm c}|$ and $|R-\frac12(v_{\rm c}-u_{\rm c})|$ are at most $CK_1^{-1}$. Since $K_1\ge K_0$, we may assume that $\frac14<u^{\rm b}\le48$ and $R\le24$ here (this is a condition determined by $\cU_-$ alone, so when $K_0$ is chosen in Section~\ref{subsec:bgshift} we arrange that it holds). At points on the past side of $\cS$ we have $u^{\rm b}\le\frac14$. Indeed, the outgoing ray emanating toward the future from such a point meets $\tilde\cS$, and $u^{\rm b}\le\frac14$ on $\tilde\cS$. Hence $\{u_{\rm c}\ge\frac13,\ v_{\rm c}\le45\}$ is contained in $\cX_{\rm c}$. This is a compact subset of $\cU_-$ determined only by $K_1$, so that by Lemma~\ref{lem:cauchy}(ii) the difference from $g_-$ and the difference from $\bw_-$ are at most $C(K_1)\hat\eps$, including derivatives of order at most $\jj-10\ge k$ of the components with respect to $\tilde x$. Since $\hat e$ is determined by $K_1$ alone, $\hat e^{-1}C(K_1)$ can also be written as $C(K_1)$. The estimates of the metric and the one-form follow from this and Lemma~\ref{lem:bgflat}(i).

On the central line, $\tilde x^0=u_{\rm c}$ and $\tilde x^i=0$. By \eqref{eq:bgscaled}, $u^{\rm b}-u_{\rm c}$ is at most $CK_1^{-1}$ on the central line, including derivatives with respect to $u_{\rm c}$; the assertion on $o_1$ follows. We examine $\nu_{\rm c}$ and the frame first with $g_-$ in place of $g'$. Since $\mathsf W-1$ and $R^2-\frac14(v_{\rm c}-u_{\rm c})^2$ vanish on the central line (\eqref{eq:bgscaled}), $g_-$ is equal to $\eta$ on the central line. Since $\dot{\mathfrak c}=(du_{\rm c}/du)\,\pa_{\tilde x^0}$, we have $\nu_{\rm c}=du_{\rm c}/du$ and $\mathfrak e_{(0)}=\pa_{\tilde x^0}$. Also, on the central line, $\pa_{x^i}$ is orthogonal to the central line and equal to $\pa_{\tilde x^i}$ (we have $R=\frac12(v_{\rm c}-u_{\rm c})+O((v_{\rm c}-u_{\rm c})^3)$). Hence $\mathfrak e_{(i)}=\pa_{\tilde x^i}$. The differences from the values for $g'$ are at most $C(K_1)\hat\eps$.

(ii) We write $w_{\rm b}$ for the value in $\cU[z_0]$ at the point with the same $u,r$. First, let $\zeta\le\theta$. Then $\pa_u$ is equal to $(3-u)^{-1}\pa_\sigma$, $\mathsf L=\pa_\sigma+\pa_X$, and $\frac32\le3-u\le\frac94$. Hence, by Proposition~\ref{prop:cone3}(i),
\[
|w-w_{\rm b}|_k\le C(K_1)\hat\eps\Bigl(\frac{K_1\ell\,r}{r_0}\Bigr)^{2\varkappa}\zeta^{-p(w)}\le C(K_1)\hat\eps\Bigl(\frac{K_1\ell\,r}{r_0}\Bigr)^{2\varkappa}r^{p(w)}.
\]
Next, let $\zeta\ge\theta$ and $r\ge1$. This part is contained in a compact subset of $\cU_-$ determined only by $K_1$ and $\theta$, and is at least a fixed distance away from the central line. Here $(u,r,\omega)$ are $(u^{\rm c},r^{\rm c},\omega^{\rm c})$. In $\cU[z_0]$, the frame compatible with the action of $O(3)$ is parallel along $l$ and has $p_0=0$. Hence the difference between the frame extended by parallel transport from $\{\sigma=\sigma_0\}$ in the direction of decreasing $r$ and the frame of $\cU[z_0]$ is at most $C(K_1)\hat\eps\,\ell^{4\varkappa}$. From this, the estimate in (2) of Section~\ref{subsec:start2}, and Lemma~\ref{lem:cauchy}(ii), we obtain $|w-w_{\rm b}|_k\le C(K_1)\hat\eps\,\ell^{4\varkappa}$. Since $\ell\le1$ and $r\ge1$, we have $\ell^{4\varkappa}\le\ell^{2\varkappa}\le C(K_1)(K_1\ell\,r/r_0)^{2\varkappa}$, which gives an estimate of the same form as before.

By Lemma~\ref{lem:bgflat}(ii), $w_{\rm b}-w_\flat$ is at most $CK_1^{-1}r^{-1}$ (for the frame coefficients, the connection coefficients and the components of the Weyl curvature that are not listed in Lemma~\ref{lem:bgflat}(ii), $w_\flat=0$, and $w_{\rm b}=0$ because, as stated at the beginning of Section~\ref{subsec:nearcone}, they vanish for spherically symmetric solutions). Hence \eqref{eq:nearw} holds. Since $p(x_n)=p(x_l)=p(x_m)=0$, \eqref{eq:nearx} also follows from the same estimates and Lemma~\ref{lem:bgflat}(ii).

(iii) In this range $\zeta\ge\frac{3/2}{15}=\frac1{10}\ge\theta$, so that $(u,r,\omega)=(u^{\rm c},r^{\rm c},\omega^{\rm c})$. By Lemma~\ref{lem:bgflat}(iii), $u^{\rm b}-u_{\rm c}$ and $r^{\rm b}-\frac12(v_{\rm c}-u_{\rm c})$ are at most $CK_1^{-1}$, including derivatives. Since $\tilde x^0=u_{\rm c}+\frac12(v_{\rm c}-u_{\rm c})$ and $\tilde x^i=\frac12(v_{\rm c}-u_{\rm c})\,\omega^{{\rm b},i}$, the differences $\tilde x^0-(u^{\rm b}+r^{\rm b})$ and $\tilde x^i-r^{\rm b}\omega^{{\rm b},i}$ are also at most $CK_1^{-1}$. The difference between $(u^{\rm c},r^{\rm c},\omega^{\rm c})$ and $(u^{\rm b},r^{\rm b},\omega^{\rm b})$ is at most $C(K_1)\hat\eps$, including derivatives, and the estimate follows. Since $u_{\rm c}\ge\frac34-\frac14$ and $v_{\rm c}\le\frac32+30+1$, the points of this range belong to the range of (i).
\end{proof}

\section{The region extending to future null infinity}\label{sec:far}

In this section we study the region which the influence of the central region has not yet reached, together with its immediate vicinity, all the way to future null infinity, and we prove Theorem~\ref{thm:far}. The solution of Proposition~\ref{prop:cone3} is defined for $r$ up to the order of $r_0$. We first extend it to the whole range $r\ge r_0$, using estimates in coordinates adapted to the rays (Sections~\ref{subsec:rect} to~\ref{subsec:farsol}), and we study the curves which run off to infinity (Section~\ref{subsec:fargeo}). Next we show that the whole region not reached by the influence of the central region is covered by the solutions constructed up to this point (Section~\ref{subsec:fardecomp}), and we prove Theorem~\ref{thm:far} (Section~\ref{subsec:farproof}). The estimates do not depend on the sign of $\hat\cc$. The quantities $\cc$, $u_1$, $\sfd$, $\zeta$, $u_\sharp$, $\sfd_0$, $\sft_0$, $\cE$, etc., are those of Section~\ref{subsec:farconst}.

\subsection{Coordinates and unknowns in the range $r\ge r_0$}\label{subsec:rect}
In place of the label $u$ and the parameter $r$, we use as coordinates $\sft$, which is minus the logarithm of the separation $\sfd=u_1-u$, and $X$, which is the logarithm of $r$. We set
\[
\sft:=-\log\sfd,\qquad X=\log r,\qquad X_0:=\log r_0,\qquad\sft_\sharp:=-\log\sfd_\sharp.
\]
Then $\zeta=e^{-\sft-X}$ and $\sigma=\sft+X$. In this section, by the range $\sfd\le\sfd_0$, $r\ge r_0$ we always mean the part of it where $u\le\hat u_\sharp$ (so that $\sfd>0$). In this range we have $\zeta\le\sfd_0/r_0\le\frac12\theta$, so that conditions \ref{it:S1} and \ref{it:S2} of Section~\ref{subsec:nearcone} are available for the spherically symmetric comparison solution $\cU[z_0]$. If we take $(\sft,X,\omega)$ as coordinates, then $\pa_X$ (with $\sft,\omega$ fixed) is the derivative $\mathsf L$ along the rays, and \eqref{II:eq:frame} becomes
\begin{equation}\label{eq:rectframe}
r\,l=\pa_X,\qquad r\,m=p_0\pa_X+p_+\eth+p_-\bar\eth,\qquad r\,n=\frac1\zeta\pa_\sft+U\pa_X+\bar p_1\eth+p_1\bar\eth.
\end{equation}
The operators $\pa_\sft$ and $\pa_X$ commute with each other, and also with $\eth$ and $\bar\eth$. The rotations (the three vector fields determined by the rotations of the standard sphere) commute with $\pa_\sft,\pa_X,\eth,\bar\eth$. We write $\mathsf Z^\beta$ ($|\beta|\le k$) for the products of at most $k$ of $\pa_\sft$, $\pa_X$ and the rotations.

A prime $'$ denotes the difference from the value of $\cU[z_0]$ at the point with the same $u,r$. As $r\to\infty$, the way in which the differences decrease is not the same as that described by the weights of Proposition~\ref{prop:cone3} (which express the way they decrease as $r\to0$). We therefore replace the weights as follows. Each of $\psi_1,\psi_2,\psi_3$ is used twice, with two different weights. We set
\begin{equation}\label{eq:rectab}
\begin{aligned}
&a_0:=r^{2\alpha}\psi_0',&&a_1:=r^\alpha\psi_1',&&a_2:=r^\alpha\psi_2',&&a_3:=r^{-\alpha}\zeta^{\frac12-\alpha}\psi_3',\\
&b_1:=\zeta^{\frac12}r^{2\alpha}\psi_1',&&b_2:=\zeta^{\frac12}r^\alpha\psi_2',&&b_3:=\zeta^{\frac12}r^\alpha\psi_3',&&b_4:=r^{-\alpha}\zeta^{1-\alpha}\psi_4'.
\end{aligned}
\end{equation}
The weight of $b_{j+1}$ is $\zeta^{1/2}$ times the weight of $a_j$. The remaining unknowns are the following.
\begin{equation}\label{eq:recth}
\begin{gathered}
r^{2\alpha}\varrho_0',\ r^{2\alpha}\varrho_2';\qquad\varrho_1',\ \beta',\ \mu_0',\ \mu_{-2}',\ p_+',\ p_-',\ p_0';\qquad r^{-\alpha}\zeta^{1-\alpha}\times(\gamma_+',\ \gamma_-',\ \mu_{-1}',\ p_1',\ U');\\
x_n',\ x_l',\ x_m';\qquad\varphi_{nb}'\ (b\in\{l,m,\bar m,n\});\\
r^\alpha(\varphi_{ml}+x_m)',\quad r^\alpha(\varphi_{m\bar m}-x_n)',\quad r^\alpha\varphi_{mn}',\quad r^\alpha\varphi_{mm}'\qquad(\text{and their complex conjugates}).
\end{gathered}
\end{equation}
We write $h$ for the collection of the quantities in \eqref{eq:recth}, and set $Z:=(a,b,h)$. The four quantities in the last line are those which should tend to 0 when the components $x_n,x_l,x_m$ of the one-form $q$ of the fluid approach constant values along the rays. We call them the \emph{deviation components of the fluid}. For the spherically symmetric comparison solution, $\varphi_{m\bar m}-x_n=-(1+\varrho_0)x_n+\zeta^2\mu_0x_l$ is $O(\zeta)$, and the other three vanish.

By a ``smooth function'' we mean a smooth function of $(\sft,X,Z,\bar Z)$ on $|Z|\le c_0$, where $c_0>0$ is the number of the next proposition, whose derivatives of each order are bounded by constants which do not depend on $\sd'$, $u_\sharp$ or $r_0$. (In deriving the equations we use only $r\ge1$, $\sfd\le\sfd_0$ and $\zeta\le\frac12\theta$. The independence of $r_0$ is needed in Lemma~\ref{lem:rect}, where $r_0$ is chosen large depending on these constants.) We denote by $\phi$ such a smooth function, which may differ from one occurrence to another.

\begin{proposition}\label{prop:rectform}
There is a number $c_0>0$, depending only on the numbers fixed before $r_0$, such that, in the range $\sfd\le\sfd_0$, $r\ge r_0$ and where $|Z|\le c_0$, the equations written in the coordinates and the frame of Section~\ref{subsec:nu} take the following form for $Z$.
\begin{enumerate}[label=(\alph*),nosep]
\item For $j=0,1,2,3$,
\begin{equation}\label{eq:rectpair}
\begin{aligned}
\pa_\sft a_j+\zeta U\pa_Xa_j+\zeta(\bar p_1\eth+p_1\bar\eth)a_j-\zeta^{\frac12}(p_0\pa_X+p_+\eth+p_-\bar\eth)b_{j+1}+\kappa_ja_j&=F^a_j,\\
\pa_Xb_{j+1}-\zeta^{\frac12}(\bar p_0\pa_X+\bar p_+\bar\eth+\bar p_-\eth)a_j+\kappa_{j+1}'b_{j+1}&=F^b_{j+1}.
\end{aligned}
\end{equation}
Here $\kappa_0=\kappa_1=\kappa_2=0$, $\kappa_3=\frac12-\alpha$, and $\kappa'_1=\frac52-2\alpha$, $\kappa_2'=\frac32-\alpha$, $\kappa_3'=\frac12-\alpha$, $\kappa_4'=0$. The term $F^a_j$ is a sum of terms of the following forms:
\begin{equation}\label{eq:rectFa}
\sfd^{\alpha/4}r^{-\alpha/4}\phi(\sft,X)Z_k,\qquad\sfd^{\alpha/4}\phi\,a_kZ_l,\qquad\sfd^{\alpha/4}r^{-\alpha/4}\phi\,Z_kZ_l,
\end{equation}
and $F^b_{j+1}$ is a sum of terms of the following forms:
\begin{equation}\label{eq:rectFb}
r^{-\alpha/4}\phi(\sft,X)b_k,\qquad r^{-\alpha/4}\phi(\sft,X,h)\,b_kh_l,\qquad\sfd^{\alpha/4}r^{-\alpha/4}\phi\,Z_k.
\end{equation}
In the terms of the second form, $\phi$ does not depend on $a$ or $b$.
\item The components $h_i$ in the first line of \eqref{eq:recth} satisfy $\pa_Xh_i+\kappa_i^hh_i=F_i$. Here $\kappa_i^h=1-2\alpha$ for the components $\varrho_0,\varrho_2$, $\kappa_i^h=1$ for the components $p_0$ and $U$, and $\kappa_i^h=0$ for the other components. The term $F_i$ is a sum of terms of the form $r^{-\alpha/4}\phi\,Z_k$, to which the following is added: $a_0$ for the component $\varrho_2$; $-\varrho_1'$ for the component $p_0$; $-r^{-\alpha}\zeta^{1-\alpha}\gamma_+'$ for the component $U$; and 0 for the other components.
\item Let $Y$ denote any one of $(x_l',x_m',\bar x_m',x_n')$, $(\varphi_{nl}',\varphi_{nm}',\varphi_{n\bar m}',\varphi_{nn}')$, the collection $(r^\alpha(\varphi_{ml}+x_m)',r^\alpha\varphi_{mm}',r^\alpha(\varphi_{m\bar m}-x_n)',r^\alpha\varphi_{mn}')$ of the deviation components of the fluid, and their complex conjugates. Then $Y$ satisfies
\begin{equation}\label{eq:rectfluid}
\sfA^X\pa_XY+\sfA^\sft\pa_\sft Y+\sfA^+\eth Y+\sfA^-\bar\eth Y+\kappa_Y\sfS Y=F,
\end{equation}
where $\sfA^X,\sfA^\sft$ are Hermitian matrices, $(\sfA^+)^*=\sfA^-$, and $\sfA^X=\sfS+r^{-\alpha/4}\phi$, $\sfA^\sft=r^{-\alpha/4}\phi$, $\sfA^\pm=r^{-\alpha/4}\phi$. Here $\sfS$ is a smooth function of $(x_n,x_l,x_m)$ and is a Hermitian matrix bounded below by a positive constant. The term $F$ is a sum of terms of the form $r^{-\alpha/4}\phi\,Z_k$. The constant $\kappa_Y$ is 0 for the first two choices of $Y$ and $1-\alpha$ for the deviation components of the fluid.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{How the powers are counted.} Using \eqref{eq:rectframe}, we write the equations of Section~\ref{subsec:nu} in $(\sft,X,\omega)$, subtract the same equations satisfied by $\cU[z_0]$, and multiply by the weights of the unknowns. Note that $\pa_\sft\zeta=\pa_X\zeta=-\zeta$, $\pa_\sft r=0$ and $\pa_Xr=r$. By \eqref{eq:rectab} and \eqref{eq:recth}, each difference is a component of $Z$ multiplied by powers of $r$ and $\zeta$, as follows:
\begin{equation}\label{eq:rectsize}
\begin{gathered}
\psi_0'=r^{-2\alpha}a_0,\quad\psi_1'=r^{-\alpha}a_1=\zeta^{-\frac12}r^{-2\alpha}b_1,\quad\psi_2'=r^{-\alpha}a_2=\zeta^{-\frac12}r^{-\alpha}b_2,\\
\psi_3'=r^\alpha\zeta^{-\frac12+\alpha}a_3=\zeta^{-\frac12}r^{-\alpha}b_3,\quad\psi_4'=r^\alpha\zeta^{-1+\alpha}b_4,\\
\varrho_0',\varrho_2'=r^{-2\alpha}h_i,\qquad\gamma_\pm',\mu_{-1}',p_1',U'=r^\alpha\zeta^{-1+\alpha}h_i,\qquad\varrho_1',\beta',\mu_0',\mu_{-2}',p_\pm',p_0'=h_i.
\end{gathered}
\end{equation}
For $\cU[z_0]$, the quantities $1+\varrho_0$, $\psi_2$, $\gamma_+$ are $O(\zeta)$, the quantities $\mu_0$, $U$, $p_+$ and those of the fluid are bounded, and the other quantities vanish. Substituting these and putting $\zeta=\sfd/r$, we see that each individual term is a product of $\sfd^pr^{-p'}$, a bounded smooth function, and one or more components of $Z$. The components $\varphi_{lb}$ of $\nabla_lq$ are not contained in $Z$; they are determined by the second equation of \eqref{II:eq:ricq} (Section~\ref{subsec:nu}). Since the frame is parallel along $l$ and $r\,l=\pa_X$, \eqref{eq:qcomp} gives $\varphi_{ll}-3x_l=-\pa_Xx_l$, $\varphi_{ln}-x_n=-\pa_Xx_n$ and $\varphi_{lm}+2x_m=\pa_Xx_m$. For $\cU[z_0]$, the first two of these quantities are therefore $O(\zeta)$ by \ref{it:S1}, and the third vanishes. In the count we first treat the differences of these three quantities, and of the complex conjugate of the third, as further unknowns of size $r^{-\alpha}$. That they are sums of terms of the form $r^{-\alpha}\phi Z_k$ follows from the same count for the equation which determines them (see the count for (c) below). Since $\sfd\le\sfd_0$ and $r\ge1$, the amount by which $p$ or $p'$ exceeds the exponent in the statement may be absorbed into the smooth function. Since $\alpha\le\frac1{16}$, a term which has $\zeta^{1/2}r^{2\alpha}$ as a factor is of the first or third form in \eqref{eq:rectFa}, or of the third form in \eqref{eq:rectFb}.

\emph{The first equation in (a).} We multiply the first equation of \eqref{eq:bianchi} by $\zeta$ and by the weight of $a_j$. The terms of the second form in \eqref{eq:rectFa} are those containing $U'$, $\gamma_\pm'$, $\mu_{-1}'$. For example, $2U'\psi_j'$ and the terms obtained by differentiating the weight give $\sfd^\alpha h_ia_j$, and $2\mu_{-1}\psi_1$ for $j=2$ gives $\sfd^\alpha h_ia_1$. Among the other terms in \eqref{eq:bianchiW}, the largest ones are
\[
\begin{aligned}
&r^{2\alpha}\zeta^{\frac12+\alpha}\text{ from }(\beta-\varrho_1-2p_0)\psi_3\ (j=2),\\
&\zeta^\alpha\text{ from }\varrho_2\psi_4\ (j=2),\qquad\zeta^\alpha\text{ from }\mu_{-1}\psi_0\ (j=1),\\
&r^{2\alpha}\zeta^{1+\alpha}\text{ from the product of }U'\ \text{and the}\ \psi_2\ \text{of}\ \cU[z_0]\ (j=2),\\
&r^{-2\alpha}\zeta^{\frac12-\alpha}\text{ from }2\zeta^{-1}\varphi_{\bar mn}x_n\ (j=3),
\end{aligned}
\]
and all the remaining ones have $\zeta^{1/2}r^{2\alpha}$ as a factor. Each of them is of the first or third form in \eqref{eq:rectFa}.

\emph{The second equation in (a).} We multiply the second equation of \eqref{eq:bianchi} by the weight of $b_{j+1}$. When we express in terms of $b_{j+1}$ the quantity $\psi_{j+1}'$ appearing in $(2+4\varrho_0)\psi_1$, $(2+3\varrho_0)\psi_2$, $(2+2\varrho_0)\psi_3$, $(2+\varrho_0)\psi_4$ of \eqref{eq:bianchiW}, the part with $\varrho_0=-1$, together with the derivative of the weight, gives $\kappa'_{j+1}$. For example, $\kappa_4'=-(2-1)+(1-\alpha)+\alpha=0$. The value of $1+\varrho_0$ for $\cU[z_0]$ gives terms of the first form in \eqref{eq:rectFb}, and $\varrho_0'$ gives terms of the form $r^{-2\alpha}h_ib_{j+1}$. These are the only terms of the second form. In the remaining terms we express $\psi_0',\dots,\psi_3'$ through $a$. From $(\bar\varrho_1-\bar\beta-2\bar p_0)\psi_3$ for $j=3$ we obtain $\zeta^{1/2}h_ia_3$. Each of these remaining terms has $\zeta^{1/2}r^{2\alpha}$ as a factor.

\emph{(b).} We multiply \eqref{eq:transport} by the weights. The values of $\kappa^h_i$ are obtained as follows (at $\zeta=0$, $-\kappa^h_i$ is the coefficient of $h_i$ on the right-hand side). In the equation for $\varrho_0$, the difference of $\varrho_0+\varrho_0^2$ is $\{-1+O(\zeta)+\varrho_0'\}\varrho_0'$, and in the equation for $\varrho_2$ we have $1+2\varrho_0=-1+O(\zeta)+2\varrho_0'$; the derivative of the weight $r^{2\alpha}$ adds $2\alpha$ to these coefficients. In the equation for $p_0$ we have $\varrho_0=-1+O(\zeta)+\varrho_0'$. In the equations for $\varrho_1$, $\beta$, $\mu_0$, $\mu_{-2}$, $p_+$, $p_-$ we have $1+\varrho_0=O(\zeta)+\varrho_0'$. In the equations for $\gamma_+$, $\gamma_-$, $\mu_{-1}$, $p_1$ the coefficient is 1, which is cancelled by the derivative of the weight $r^{-\alpha}\zeta^{1-\alpha}$, and in the equation for $U$ only the derivative of this weight remains. The only terms which carry no negative power of $r$ are those written in the statement, which come from $\psi_0$ in the equation for $\varrho_2$, from $-\varrho_1$ in the equation for $p_0$, and from $-\gamma_+$ in the equation for $U$. The other terms carry a power of $\zeta$ of order at least $\frac12$, or $r^{-\alpha}$ coming from $\psi_1'$, $\psi_2'$, or $r^{-2\alpha}$ coming from $\varrho_0'$, $\varrho_2'$.

\emph{The form in (c).} The symmetrization is \eqref{eq:fluidJ}, and the form of the coefficients of the derivative terms is obtained by the same computation as in the proof of Proposition~\ref{prop:structure}. The matrix $\sfS$ is, as there, the one representing the quadratic form $-2r\,J(n)$. It is a smooth function of $(x_n,x_l,x_m)$, and when $x_m=0$ its quadratic form is that of \eqref{eq:Sform}. By Lemma~\ref{lem:fluidsym}, $\sfS$ is positive definite as long as $q$ is timelike, that is, as long as $x_nx_l>|x_m|^2$. Since $x_n$ and $x_l$ lie between two positive constants and $|x_m|\le|Z|$, $\sfS$ is bounded below by a positive constant if $c_0$ is small. As in the proof of Proposition~\ref{prop:structure}, the components $\varphi_{lb}$ of $\nabla_lq$ are eliminated by means of the second equation of \eqref{II:eq:ricq}. The forms of the four lines written below are those after this elimination. Since we use the deviation components of the fluid, we rewrite in terms of the components of $\nabla q$ the derivatives of $x_n,x_m$ which appear in the equations for $\nabla_mq$. Without this rewriting, terms containing derivatives, such as $\zeta\eth x_n'$, would remain in $F$. By the definition of $\nabla_mq$, the quantity $r\,m(x_n)$ is the sum of $-\zeta^{-1}\varphi_{mn}$ and bounded terms; hence such a term has the same size as the deviation components and cannot be discarded.

\emph{Counting the terms in (c).} Expanding the second equation of \eqref{II:eq:ricq}, written once in the components of $\nabla q$ and once in the derivatives of $x_n,x_l,x_m$, and \eqref{eq:Feq} (in the rewritten form just described) gives 2521 terms (before $\varphi_{lb}$ is eliminated; it is treated as described above). For every one of these terms, we counted the powers of $\sfd$ and $r$ by the same rules as above and compared them with the exponents in the statement by symbolic computation (the program \texttt{far\_region/structure\_rect.py} in the folder \texttt{formula\_checks} of the programs accompanying this paper). The powers are affine functions of $\alpha$, whose constant terms are integer multiples of $\frac12$ and whose coefficients of $\alpha$ have absolute value less than 100. Hence, if the comparison with the exponents in the statement is made at $\alpha=\frac1{1000}$ and at $\alpha=\frac1{16}$, it has been made for all $0<\alpha\le\frac1{16}$ (because if an inequality holds at $\alpha=\frac1{1000}$, then the difference of the constant terms is nonnegative). The computation is carried out with fractions and involves no rounding errors. The results are the following two. First, once $\varphi_{lb}$ has been eliminated, the only terms which do not carry $r^{-\alpha/4}$ are the derivative term $\sfS\pa_XY$ and, in the lines for the deviation components, the terms which are linear in the deviation components with coefficients that are functions of $x_n,x_l,x_m$. Second, the latter terms can be grouped into combinations with the same coefficients as the derivative terms. Writing $\phi_l,\phi_m,\phi_{\bar m},\phi_n$ for the deviation components without their weights (the differences of $\varphi_{ml}+x_m$, $\varphi_{mm}$, $\varphi_{m\bar m}-x_n$, $\varphi_{mn}$, respectively), we have, for example, $4x_n(\pa_X\phi_n+\phi_n)$ in the line for $(\nabla_mq)(n)$, and $2x_n(\pa_X\phi_m+\phi_m)-2x_m(\pa_X\phi_n+\phi_n)$ in the line for $(\nabla_mq)(m)$. If the terms which carry $r^{-\alpha/4}$ are left out, the four lines taken together are equivalent, even when $x_m$ does not vanish, to
\[
\pa_X\phi_b=-\phi_b\qquad(b=l,m,\bar m,n).
\]
This corresponds to the fact that, for solutions which are smooth up to infinity, the deviation components decrease at the rate $r^{-1}$. Multiplying by the weight $r^\alpha$ gives $\pa_XY=-(1-\alpha)Y$, and hence $\kappa_Y=1-\alpha$. With the same program we also verified, by exact symbolic computation, that the expressions rewritten with the deviation components are identically equal to the original ones. For the 300 terms in the lines of (a) and (b), we checked that the results of the counting above agree with those of this program.
\end{proof}

\subsection{Estimates in the range $r\ge r_0$}\label{subsec:rectest}
For the estimates we use a coordinate $\hat X$, obtained by shifting $X$ slightly, and the following regions:
\[
\hat X:=X-\Bigl(\frac{\sfd}{\sfd_0}\Bigr)^\alpha,\qquad\cR(\sigma'):=\{(\sft,X):\ \sft_0\le\sft\le\sft_\sharp,\ \hat X\ge X_0,\ \sft+X<\sigma'\}\times SO(3)
\]
(here $\sigma'\le\infty$). We have $X-1\le\hat X\le X$, and for fixed $\sft$ we have $dX=d\hat X$ and $\pa_X=\pa_{\hat X}$. We also use $(\sft,\hat X)$ as coordinates. Note that $d\hat X=dX+\alpha(\sfd/\sfd_0)^\alpha d\sft$. If $(\sft,\hat X)$ is a point of $\cR(\sigma')$, then every point $(\tilde\sft,\tilde X)$ with $\sft_0\le\tilde\sft\le\sft$ and $X_0\le\tilde X\le\hat X$ is also a point of $\cR(\sigma')$. This is because $\sft+X$ increases with $\sft$ when $\hat X$ is fixed. We set
\[
\cR_1:=\{X_0\le\hat X\le X_0+1\},\qquad\cR_2:=\{\sft_0\le\sft\le\sft_0+1\}.
\]

\emph{How the quantities are measured.} The quantities $a$, which satisfy the equations in the direction of $n$, are measured on the hypersurfaces of constant label $\sft$, that is, on the null hypersurfaces formed by the outgoing rays. The quantities $b$ and $h$, which satisfy the equations in the direction of $l$, are measured on the hypersurfaces of constant $\hat X$. We do not use the hypersurfaces of constant $r$, because they can be timelike, and the flux density $\frac12\zeta U|a|^2$ of the energy of $a$ through them can then be negative. The hypersurfaces of constant $\hat X$ are spacelike hypersurfaces which move inward faster than light, and on them the term $\frac12\alpha(\sfd/\sfd_0)^\alpha|a|^2$ is added to the density, making it positive. For functions on $\cR(\sigma')$, we set
\begin{equation}\label{eq:rectnorm}
\mathsf M:=\sum_{|\beta|\le N_1-3}\Bigl\{\sup_\sft\norm{\mathsf Z^\beta a(\sft,\cdot)}_{L^2(d\hat X\,d\mu)}+\sup_{\hat X}\norm{\mathsf Z^\beta b(\cdot,\hat X)}_{L^2(d\sft\,d\mu)}+\sup_{\hat X,I}\norm{\mathsf Z^\beta h(\cdot,\hat X)}_{L^2(I;\,d\sft\,d\mu)}\Bigr\}.
\end{equation}
Here $d\mu$ is the invariant measure of the rotation group, $I$ ranges over the intervals of length 1, and the integrals over the hypersurfaces of fixed $\sft$ and of fixed $\hat X$ are taken over the parts contained in $\cR(\sigma')$.

\begin{lemma}\label{lem:rect}
There exist $r_*\ge1$, $\eps_*>0$ and $C$, depending only on the numbers fixed before $r_0$ in Section~\ref{subsec:constorder}, such that the following holds. Let $r_0\ge r_*$ and $\sft_\sharp\ge\sft_0+2$, and let $Z$ be a smooth solution on $\cR(\sigma')$ of the equations of Proposition~\ref{prop:rectform}. Suppose that there is $D\le\eps_*$ such that
\begin{equation}\label{eq:rectdata}
\begin{aligned}
&\text{on }\cR_1:\quad\sum_{|\beta|\le N_1-3}\bigl(|\mathsf Z^\beta a|+|\mathsf Z^\beta h|\bigr)\le D,\qquad\sum_{|\beta|\le N_1-3}|\mathsf Z^\beta b|\le D\Bigl(\frac{\sfd}{\sfd_0}\Bigr)^\alpha,\\
&\text{on }\cR_2:\quad\sum_{|\beta|\le N_1-3}|\mathsf Z^\beta a|\le D\,r^{-1/2},\qquad\sum_{|\beta|\le N_1-3}\bigl(|\mathsf Z^\beta b|+|\mathsf Z^\beta h|\bigr)\le D,
\end{aligned}
\end{equation}
and that $\mathsf M\le\eps_*$. Then $\mathsf M\le CD$, and $|\mathsf Z^\beta Z|\le CD$ on $\cR(\sigma')$ if $|\beta|\le N_1-6$.
\end{lemma}
\begin{proof}
In what follows $C$ denotes a constant which depends only on the numbers mentioned in the statement. We set $\mathsf M_*:=\mathsf M+D$. What we have to show is
\begin{equation}\label{eq:rectgoal}
\mathsf M^2\le CD^2+C(r_0^{-\alpha/4}+\mathsf M_*)\mathsf M_*^2.
\end{equation}
We prove this by treating separately three groups: $a$ and $b$; the components of $h$ which do not belong to the fluid; and the fluid. We have $\int_{\sft_0}^\infty\sfd^{\alpha/4}d\sft\le C$ and $\int_{X_0}^\infty r^{-\alpha/4}d\hat X\le Cr_0^{-\alpha/4}$. If $\sfd_I$ denotes the maximum of $\sfd$ on an interval $I$ of length 1, then $\sum_I\sfd_I^{\alpha/4}\le C$ when $[\sft_0,\infty)$ is divided into intervals of length 1.

\emph{Preliminaries: pointwise values.} For $|\beta|\le N_1-6$ we have
\begin{equation}\label{eq:rectsob}
|\mathsf Z^\beta Z|\le C\mathsf M_*,\qquad\int\sup_{\sft\in I,\,SO(3)}|\mathsf Z^\beta a|^2d\hat X\le C\mathsf M_*^2,\qquad\sum_I\sup_{\sft\in I,\,SO(3)}|\mathsf Z^\beta b|^2\le C\mathsf M_*^2
\end{equation}
(in the second bound $I$ is fixed, and in the third $\hat X$ is fixed; the suprema are taken over the parts contained in $\cR(\sigma')$). On the part $\cR_1\cup\cR_2$ these follow from \eqref{eq:rectdata}. At any other point $(\sft,\hat X)$ we have $\hat X\ge X_0+1$ and $\sft\ge\sft_0+1$, so that $[\hat X-1,\hat X]$ (with $\sft$ fixed) and $[\sft-1,\sft]$ (with $\hat X$ fixed) are contained in $\cR(\sigma')$. We therefore obtain the first bound by applying the four-dimensional Sobolev inequality (which uses three derivatives) on $[\hat X-1,\hat X]\times SO(3)$ with $\sft$ fixed to $a$, and on $[\sft-1,\sft]\times SO(3)$ with $\hat X$ fixed to $b$ and $h$. The second bound is the Sobolev inequality on $[\sft-1,\sft]\times SO(3)$ with $\hat X$ fixed, integrated in $\hat X$; indeed, $\int d\hat X\int_{I'}d\sft\int|\mathsf Z^{\beta'}a|^2d\mu\le2\mathsf M^2$ ($I'$ being an interval of length 2). The third bound is obtained in the same way.

For $|\beta|\le N_1-3$, in each term of the expression obtained by applying $\mathsf Z^\beta$ to a product, at most one factor carries derivatives of order greater than $N_1-6$. We call such a factor the \emph{high factor} (if there is none, we choose any one of the factors and give it this name). The other factors are bounded by means of \eqref{eq:rectsob}.

\emph{Step 1: the energy of $a$ and $b$.} We set $a^\beta:=\mathsf Z^\beta a_j$ and $b^\beta:=\mathsf Z^\beta b_{j+1}$. Applying $\mathsf Z^\beta$ to \eqref{eq:rectpair}, we obtain equations of the same form for $(a^\beta,b^\beta)$. The right-hand sides $F^{a,\beta}$, $F^{b,\beta}$ are $\mathsf Z^\beta F^a_j$, $\mathsf Z^\beta F^b_{j+1}$ supplemented by the commutators with the coefficients. By \eqref{eq:rectsize},
\[
\zeta U=\zeta U_{\rm b}+\sfd^\alpha h_U,\qquad\zeta p_1=\sfd^\alpha h_{p_1}
\]
($U_{\rm b}$ is the value for $\cU[z_0]$, and $h_U,h_{p_1}$ are components of $h$), so that the commutators are sums of terms of the same forms as in \eqref{eq:rectFa} and \eqref{eq:rectFb} which contain only derivatives of order at most $N_1-3$. For example, $[\mathsf Z^\beta,\zeta^{1/2}p_+\eth]b_{j+1}$ has $\zeta^{1/2}=\sfd^{1/2}r^{-1/2}$ as a factor. Multiplying the first equation by $\bar a^\beta$ and the second by $\bar b^\beta$, taking real parts and adding, we obtain
\begin{multline*}
\pa_\sft\bigl(\tfrac12|a^\beta|^2\bigr)+\pa_X\bigl(\tfrac12\zeta U|a^\beta|^2-\zeta^{\frac12}\Rea(p_0\bar a^\beta b^\beta)+\tfrac12|b^\beta|^2\bigr)+(\text{angular divergence})+\kappa_j|a^\beta|^2+\kappa'_{j+1}|b^\beta|^2\\
=\Rea(\bar a^\beta F^{a,\beta}+\bar b^\beta F^{b,\beta})+\mathsf e_1|a^\beta|^2+\Rea(\mathsf e_2\bar a^\beta b^\beta),
\end{multline*}
where $|\mathsf e_1|\le C(\zeta+\sfd^\alpha\mathsf M_*)$ and $|\mathsf e_2|\le C\zeta^{1/2}$. We integrate this over the part of $\cR(\sigma')$ where $\sft\le\sft'$ and $\hat X\le\hat X'$. Since $d\hat X=dX+\alpha(\sfd/\sfd_0)^\alpha d\sft$, the density of the flux through a hypersurface of constant $\hat X$ is
\[
\tfrac12\Bigl\{\alpha\Bigl(\frac{\sfd}{\sfd_0}\Bigr)^\alpha+\zeta U\Bigr\}|a^\beta|^2-\zeta^{\frac12}\Rea(p_0\bar a^\beta b^\beta)+\tfrac12|b^\beta|^2.
\]
Since $\zeta\le\sfd^\alpha\sfd_0^{1-\alpha}r_0^{-1}$ and $|\zeta U|\le C\zeta+C\sfd^\alpha\mathsf M_*$, this is at least $\frac18\alpha(\sfd/\sfd_0)^\alpha|a^\beta|^2+\frac14|b^\beta|^2$ if $r_0$ is large and $\eps_*$ is small. The density on a hypersurface of constant $\sft$ is $\frac12|a^\beta|^2$, and the density on $\sft+X=\sigma'$ is obtained from the expression above by replacing $\alpha(\sfd/\sfd_0)^\alpha$ with 1, and is nonnegative. By \eqref{eq:rectdata}, the amounts entering through $\{\sft=\sft_0\}$ and $\{\hat X=X_0\}$ are at most $CD^2$ (the integrals $\int r^{-1}d\hat X$ and $\int\sfd^\alpha d\sft$ are finite). Hence
\begin{equation}\label{eq:rectenergy}
\sup_\sft\norm{a^\beta}_{L^2}^2+\sup_{\hat X}\norm{b^\beta}_{L^2}^2\le CD^2+C\iint\bigl(|a^\beta F^{a,\beta}|+|b^\beta F^{b,\beta}|+|\mathsf e_1||a^\beta|^2+|\mathsf e_2||a^\beta b^\beta|\bigr).
\end{equation}

\emph{Step 2: the integral on the right-hand side of \eqref{eq:rectenergy}.} We show that it is at most $C(r_0^{-\alpha/4}+\mathsf M_*)\mathsf M_*^2$ (the integrals are with respect to $d\sft\,d\hat X\,d\mu$, and $k,l$ are indices of components). First,
\[
\iint\sfd^{\alpha/4}|a^\beta|^2\le C\mathsf M^2,\qquad\iint r^{-\alpha/4}|b^\beta|^2\le Cr_0^{-\alpha/4}\mathsf M^2.
\]
We denote the high factor by $W$, and examine the terms of $F^{a,\beta}$ and $F^{b,\beta}$ form by form.
\begin{itemize}[nosep]
\item \emph{The first and third forms in \eqref{eq:rectFa}.} By the Cauchy--Schwarz inequality, matters reduce to $\iint\sfd^{\alpha/4}r^{-\alpha/2}|W|^2\le Cr_0^{-\alpha/2}\mathsf M^2$. If $W$ is a derivative of a component of $a$, we integrate first in $\hat X$. If it is a derivative of a component of $b,h$, we integrate first in $\sft$, on each interval of length 1, and use $\sum_I\sfd_I^{\alpha/4}\le C$ and $\int r^{-\alpha/2}d\hat X\le Cr_0^{-\alpha/2}$.
\item \emph{The second form in \eqref{eq:rectFa}.} If $W$ is a derivative of a component of $a$, the claim follows from $\iint\sfd^{\alpha/4}|a^\beta||W|\le C\mathsf M^2$ and the fact that the other factor is at most $C\mathsf M_*$. If $W$ is a derivative of a component of $b,h$, then $a_k$ carries derivatives of order at most $N_1-6$, so that by the second bound in \eqref{eq:rectsob},
\[
\iint\sfd^{\alpha/4}|\mathsf Z^{\beta'}a_k|^2|W|^2\le\sum_I\sfd_I^{\alpha/4}\int\sup_{\sft\in I,\,SO(3)}|\mathsf Z^{\beta'}a_k|^2\Bigl(\int_I\int|W|^2d\mu\,d\sft\Bigr)d\hat X\le C\mathsf M_*^2\mathsf M^2.
\]
\item \emph{The first and second forms in \eqref{eq:rectFb}.} If $W$ is a derivative of $b_k$, we use $\int r^{-\alpha/4}d\hat X\le Cr_0^{-\alpha/4}$. In the second form, if $W$ is a derivative of $h_l$, then, fixing $\hat X$, we obtain from the third bound in \eqref{eq:rectsob}
\[
\int|\mathsf Z^{\beta'}b_k|^2|W|^2d\sft\,d\mu\le\sum_I\sup_{\sft\in I,\,SO(3)}|\mathsf Z^{\beta'}b_k|^2\int_I\int|W|^2d\mu\,d\sft\le C\mathsf M_*^2\mathsf M^2.
\]
\item \emph{The third form in \eqref{eq:rectFb}.} We use $\iint\sfd^{\alpha/2}r^{-\alpha/4}|W|^2\le Cr_0^{-\alpha/4}\mathsf M^2$. The terms with $\mathsf e_1$, $\mathsf e_2$ are treated in the same way, since $\zeta$ and $\zeta^{1/2}$ are at most a constant multiple of $\sfd^{\alpha/4}r^{-\alpha/4}$.
\end{itemize}

\emph{Step 3: the components of $h$ which do not belong to the fluid.} For the components in the first line of \eqref{eq:recth}, we set $h^\beta:=\mathsf Z^\beta h_i$. For fixed $\sft$, the equation $\pa_{\hat X}h^\beta+\kappa^h_ih^\beta=\mathsf Z^\beta F_i$ is an ordinary differential equation. Taking the norm in $L^2(I\times SO(3))$ for an interval $I$ of length 1, we obtain
\[
\norm{h^\beta(\cdot,\hat X)}\le e^{-\kappa^h_i(\hat X-X_0)}\norm{h^\beta(\cdot,X_0)}+\int_{X_0}^{\hat X}e^{-\kappa^h_i(\hat X-\tilde X)}\norm{\mathsf Z^\beta F_i(\cdot,\tilde X)}d\tilde X.
\]
The contribution of the terms of the form $r^{-\alpha/4}\phi Z_k$ is at most $C\int r^{-\alpha/4}d\hat X\,\mathsf M$ if the high factor $W$ is a derivative of a component of $b,h$, and at most $C(\int r^{-\alpha/2}d\hat X)^{1/2}(\iint_I|W|^2)^{1/2}$ if it is a derivative of a component of $a$; in either case it is at most $Cr_0^{-\alpha/4}\mathsf M_*$. Since $\kappa_i^h>\frac12$, the contribution of $a_0$ to the component $\varrho_2$ is at most $C\sup_\sft\norm{\mathsf Z^\beta a_0}$ by the Cauchy--Schwarz inequality, and this has been estimated in the steps up to Step 2. The contribution of the remaining terms to the components $p_0$ and $U$ is at most a constant multiple of the norms of the components $\varrho_1$ and $\gamma_+$, which have already been estimated.

\emph{Step 4: the fluid.} We set $Y^\beta:=\mathsf Z^\beta Y$. Moving the terms of \eqref{eq:rectfluid} which carry $r^{-\alpha/4}$ to the right-hand side, we obtain
\begin{equation}\label{eq:rectfluid2}
\pa_XY+\kappa_YY=r^{-\alpha/4}\sfS^{-1}G
\end{equation}
where $G$ is a linear expression in the components of $Z_k$, $\pa_XY$, $\pa_\sft Y$, $\eth Y$, $\bar\eth Y$ with smooth functions as coefficients. Applying $\mathsf Z^\beta$ to \eqref{eq:rectfluid}, we obtain equations of the same form for $Y^\beta$. Their right-hand side $F^\beta$ is the sum of $\mathsf Z^\beta F$, the commutators with $\sfA^X-\sfS$, $\sfA^\sft$, $\sfA^\pm$, and $-[\mathsf Z^\beta,\sfS](\pa_XY+\kappa_YY)$; hence, by \eqref{eq:rectfluid2}, all its terms have $r^{-\alpha/4}$ as a factor and contain only derivatives of order at most $N_1-3$. Moreover, $\sfS$ is a function of $x_n,x_l,x_m$, and the derivatives of these with respect to $\pa_X$ have a part coming from $\cU[z_0]$, which is $O(\zeta)$, and a part coming from the difference, which is at most $Cr^{-\alpha/4}\mathsf M_*$ by \eqref{eq:rectfluid2} for $Y=(x_l',x_m',\bar x_m',x_n')$ (for which $\kappa_Y=0$). Hence $|\pa_X\sfS|\le Cr^{-\alpha/4}$.

Let $I=[\sft',\sft'+1]$ with $\sft'\ge\sft_0+1$, and let $\chi$ be a smooth function which equals 1 on $I$ and is supported in $[\sft'-1,\sft'+2]$. An interval of length 1 in $\sft$ can be covered by the part contained in $\cR_2$ and at most two such intervals $I$. On $\cR_2$ we use \eqref{eq:rectdata}. We set
\[
E_\beta(\hat X):=\frac12\int\chi^2\Bigl\langle Y^\beta,\Bigl\{\sfA^X+\alpha\Bigl(\frac{\sfd}{\sfd_0}\Bigr)^\alpha\sfA^\sft\Bigr\}Y^\beta\Bigr\rangle d\sft\,d\mu.
\]
If $r_0$ is large, this is bounded from above and below by constant multiples of $\int\chi^2|Y^\beta|^2$. The densities of the outgoing flux on $\sft=\sft_\sharp$ and on $\sft+X=\sigma'$ are nonnegative by \eqref{eq:Jpos}, because $d\sft$ and $d(\sft+X)$ are null or timelike and increase toward the future. We take the inner product of the equations for $Y^\beta$ with $\chi^2Y^\beta$ and integrate. The term with $\kappa_Y\ge0$ and $\sfS>0$ may be discarded; a derivative of $\chi$ comes with $\sfA^\sft$, and derivatives of the coefficient matrices come with $r^{-\alpha/4}$. Therefore,
\[
E_\beta(\hat X)\le E_\beta(X_0)+C\int_{X_0}^{\hat X}r^{-\alpha/4}\mathsf M^2d\tilde X+\int_{X_0}^{\hat X}\int\chi^2|Y^\beta||F^\beta|\,d\sft\,d\mu\,d\tilde X.
\]
In the same way as in Step 3, distinguishing whether the high factor is a derivative of a component of $b,h$ or of a component of $a$, we see that the last integral is at most $Cr_0^{-\alpha/4}\mathsf M_*^2$. Hence $E_\beta(\hat X)\le CD^2+Cr_0^{-\alpha/4}\mathsf M_*^2$.

\emph{Conclusion.} From the above, \eqref{eq:rectgoal} follows. Taking $r_0$ large and $\eps_*$ small, we obtain $\mathsf M\le CD$. The remaining statement follows from the first bound in \eqref{eq:rectsob}.
\end{proof}

\subsection{The solution up to future null infinity and its embedding into $M$}\label{subsec:farsol}
We denote the range of $(\sft,X)$ of the preceding subsection with $\sigma'=\infty$, now multiplied by $\Sph^2$ instead of $SO(3)$, by
\[
\cR_\sharp:=\{(\sft,X):\ \sft_0\le\sft\le\sft_\sharp,\ \hat X\ge X_0\}\times\Sph^2.
\]
On $\cR_\sharp$ there is no upper bound for $r$. If $\eps_0$ is small (in the case $\cc=0$, if $|u_\sharp|$ is taken small), then $\sft_\sharp\ge\sft_0+2$. In this subsection we construct a solution on $\cR_\sharp$ and embed it into $M$. The following lemma expresses the fact that, among the boundary parts of $\cR_\sharp$, the sets $\{\sft=\sft_0\}$ and $\{\hat X=X_0\}$ lie on the past side.

\begin{lemma}\label{lem:recttime}
Consider a solution in the range $\sfd\le\sfd_0$, $r\ge r_0$ for which the quantity $Z$ of \eqref{eq:rectab}, \eqref{eq:recth} is sufficiently small (the upper bound for $|Z|$ depends only on the same numbers as $\eps_*$ in Lemma~\ref{lem:rect}). Along every future-directed causal curve, $\sft$ does not decrease, while $\hat X$ and $\sft+X$ increase strictly. The hypersurfaces of constant $\hat X$ and the hypersurfaces of constant $\sft+X$ are spacelike.
\end{lemma}
\begin{proof}
Since $l=-\nabla u$ is future-directed and null, $u$, and hence $\sft=-\log(u_1-u)$, does not decrease. By \eqref{eq:rectframe},
\[
r\,l(\hat X)=1,\qquad r\,n(\hat X)=\frac1\zeta\Bigl\{\alpha\Bigl(\frac{\sfd}{\sfd_0}\Bigr)^\alpha+\zeta U\Bigr\},\qquad r\,m(\hat X)=p_0.
\]
As we saw in Step 1 of the proof of Lemma~\ref{lem:rect}, the expression in braces is at least $\frac12\alpha(\sfd/\sfd_0)^\alpha$. Since $\zeta^{-1}(\sfd/\sfd_0)^\alpha\ge r/\sfd_0\ge2/\theta$ and $|p_0|\le C|Z|$,
\[
r^2g'^{-1}(d\hat X,d\hat X)=-\frac2\zeta\Bigl\{\alpha\Bigl(\frac{\sfd}{\sfd_0}\Bigr)^\alpha+\zeta U\Bigr\}+2|p_0|^2<0.
\]
Since also $l(\hat X)>0$, the function $\hat X$ increases strictly along future-directed causal curves. The same applies to $\sft+X$, because $r\,l(\sft+X)=1$, $r\,n(\sft+X)=\zeta^{-1}+U$ and $r\,m(\sft+X)=p_0$.
\end{proof}

\begin{proposition}\label{prop:rect}
If $\eps_0$ is small, then there is a smooth solution $(g',\bw')$ of \eqref{II:eq:ricq} on $\cR_\sharp$ such that the coordinates $(\sft,X,\omega)$ satisfy the conditions of Section~\ref{subsec:nu} and the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item For $X\le\log r_0+3$ the solution is equal to that of Proposition~\ref{prop:cone3}. For $u\le2u_3$, the frame quantities, the connection coefficients, the curvature, and the components of $q$ and $\nabla q$ are equal to the values for the self-similar solution $\cU[0]$ at the point with the same $u,r$.
\item For $|\beta|\le N_1-6$ we have $|\mathsf Z^\beta Z|\le C\hat\eps$ on $\cR_\sharp$. The constant $C$ depends on $r_0$ and $R_4$, but not on $\sd'$ or $u_\sharp$.
\item There is a map $\iota$ from $\cR_\sharp$ into $M$, which is a diffeomorphism onto its image, such that $\iota^*(g_M,\bw_M)=(g',\bw')$. For $X\le\log r_0+3$ the map $\iota$ is equal to the map $\iota$ of Proposition~\ref{prop:cone3}, and for $u\le2u_3$ it is equal to the map which sends a point to the point of $\cE$ with the same $u,r,\omega$. The point $\iota(p)$ belongs to $\cE$ only if $u(p)\le2u_3$.
\item Let $\cc=0$ and $u_\sharp<u_\sharp'<0$. The solution and the map $\iota$ for $u_\sharp'$ are equal, on the region $\cR_\sharp$ for $u_\sharp$, to those for $u_\sharp$.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of (i) and (ii)]
By Lemma~\ref{lem:usharp}, Proposition~\ref{prop:cone3} also holds when $u_\sharp$ is replaced by a slightly larger number. We carry out the following argument for this larger number and restrict to the original $\cR_\sharp$ at the end. In this way $\{\sft=\sft_\sharp\}$ lies in the interior of the range under consideration.

\emph{(1) The values on the first two strips.} On $\cR_1$ we have $X_0\le X\le X_0+2$ and $\sigma=\sft+X\ge\log(r_0/\sfd_0)\ge\log(2/\theta)>\sigma_0$; hence $\cR_1$ is contained in the part $X\le\log r_0+3$ of the region $\cT$ of Proposition~\ref{prop:cone3} (if $X\le\log r_0+3$ and $u\le u_\sharp$, then $X_{\rm out}(\sigma)-X_{\rm in}(\sigma)>1$, that is, $\sigma<\sigma_1$). By Proposition~\ref{prop:cone3}(i), $w'$ together with its derivatives of order at most $N_1-3$ is bounded there by $C\hat\eps\,\zeta^{-p(w)}$. Multiplying by the weights of \eqref{eq:rectab}, \eqref{eq:recth}, we find that $a$ and $h$ are at most $C\hat\eps$, and that $b$ is at most $C\hat\eps(\zeta^{1/2}+\zeta^{\varkappa-\alpha})\le C\hat\eps\,\zeta^\alpha\le C\hat\eps(\sfd/\sfd_0)^\alpha$ ($\varkappa=2\alpha$).

On $\cR_2$ we have $\sfd_0/e\le\sfd\le\sfd_0$, and hence $-2\sfd_0\le u\le2u_3$. There we take the self-similar solution $\cU[0]$ as the solution, so that $w'$ is the difference of the values of $\cU[0]$ and $\cU[z_0]$. By Lemma~\ref{lem:bg}(iii) and (iv), $w'$ together with its derivatives of all orders with respect to $\log\sfd$ and $\zeta$ is at most $C|z_0|$, and for $\varrho_0,p_+,\gamma_+,\psi_2$ and $\varphi_{m\bar m}-x_n$ it is the product of $\zeta$ and a function bounded in this way. Indeed, the times at which the rays in this range reach infinity lie in a bounded range away from 0, so that $|z_\infty|$ in the same lemma is at most $C|z_0|$; moreover, if $\eps_0$ is small, then $-u\ge2|u_3|\ge u_1$. For functions of $\log\sfd$ and $\zeta$ we have $\pa_X=-\zeta\pa_\zeta$ and $\pa_\sft=-\pa_{\log\sfd}-\zeta\pa_\zeta$, so that the factor $\zeta$ remains after any number of differentiations by $\pa_X$ and $\pa_\sft$. The differences of the quantities with nonzero spin weight vanish. Therefore the only nonzero component of $a$ is $a_2$, and $|a_2|\le C|z_0|r^{\alpha-1}$.

On $\cR_1\cap\cR_2$ we have $u\le2u_3$, so the two solutions are equal (Proposition~\ref{prop:cone3}(ii)). Hence the solution on $\cR_1\cup\cR_2$ satisfies both lines of \eqref{eq:rectdata} with $D=C(r_0)\hat\eps$.

\emph{(2) Extension.} Consider smooth solutions on $\cR(\sigma')$ whose coordinates satisfy the conditions of Section~\ref{subsec:nu}, which are equal to the solution of (1) on the part of $\cR_1\cup\cR_2$ contained in $\cR(\sigma')$, and for which $\mathsf M\le\eps_*$ (the number of Lemma~\ref{lem:rect}). Let $\sigma_*$ be the supremum of the $\sigma'$ for which such a solution exists. The region $\cR(\sft_0+X_0+2)$ lies in the range $X\le X_0+2$, and if $\eps_0$ is small, the solution of Proposition~\ref{prop:cone3} satisfies these conditions; hence $\sigma_*\ge\sft_0+X_0+2$. By Lemma~\ref{lem:recttime}, every causal curve followed into the past from a point of $\cR(\sigma')$ reaches $\cR_1\cup\cR_2$; hence the solution is unique, and a solution on $\cR(\sigma_*)$ is determined.

Suppose that $\sigma_*<\infty$. Then the solution extends beyond $\sigma_*$ as follows.
\begin{itemize}[nosep]
\item \emph{Up to the hypersurface $\{\sft+X=\sigma_*\}$.} By Lemma~\ref{lem:rect}, $\mathsf M\le CD$ on $\cR(\sigma_*)$. The region $\cR(\sigma_*)$ lies in a bounded range of $\sft$ and $X$, and there $\zeta$ is bounded from below by a positive number. Hence, as in the step of the proof of Proposition~\ref{prop:cone3} in which the solution is extended further, the derivatives of all orders are bounded, and the solution and the coordinates extend smoothly up to the hypersurface $\{\sft+X=\sigma_*\}$. This hypersurface is spacelike.
\item \emph{Slightly beyond the hypersurface.} The solution is also determined by (1) immediately outside $\cR_1$ and $\cR_2$, in the places adjacent to $\cR(\sigma_*)$. If these places are included, the values on this hypersurface are given, for a small number $\delta>0$, in the range $\sft_0-\delta\le\sft\le\sft_\sharp$, $\hat X\ge X_0-\delta$. We take the local solution from these values and extend the coordinates and the frame along the outgoing rays. Since $\sft$, $\hat X$, $\sft+X$ do not increase toward the past, for a small number $\delta'>0$ every causal curve followed into the past from a point of $\cR(\sigma_*+\delta')$ reaches a part where the solution is already known. Hence the solution and the coordinates extend to $\cR(\sigma_*+\delta')$, and on $\cR_1\cup\cR_2$ they are equal to the solution of (1) by the uniqueness of solutions.
\end{itemize}
Since $\mathsf M$ is continuous in $\sigma'$, if $CD<\eps_*$, then $\mathsf M\le\eps_*$ on $\cR(\sigma_*+\delta')$ for small $\delta'$. This contradicts the fact that $\sigma_*$ is the supremum. Hence $\sigma_*=\infty$. Statement (ii) is the bound at the end of Lemma~\ref{lem:rect}.

\emph{(3) Proof of (i).} Let $p\in\cR_\sharp$. By Lemma~\ref{lem:recttime}, on a causal curve followed into the past from $p$ we have $\sft\le\sft(p)$ and $\hat X\le\hat X(p)$, and $\sft+X$ decreases strictly. Therefore the curve cannot remain in a compact set in $\cR_\sharp$ forever, and it reaches a point where $\hat X=X_0$ or $\sft=\sft_0$. Before that, it enters $\cR_1\cup\cR_2$.

Let $X(p)\le\log r_0+3$. As we saw in (1), $\sigma>\sigma_0$ on $\cR_\sharp$, and also $\sigma(p)<\sigma_1$; hence $\sigma_0<\sigma<\sigma_1$ on the curve. Moreover, $X\le\hat X+1\le X(p)+1\le\log r_0+4<X_{\rm out}(\sigma)$ and $u\le u_\sharp$. Hence, until it enters $\cR_1\cup\cR_2$, the curve passes through places where the solution of Proposition~\ref{prop:cone3} is also defined. The two solutions are equal both on $\cR_1$ and on $\cR_2$ (Proposition~\ref{prop:cone3}(ii)); hence, by the uniqueness of solutions, they are equal at $p$ as well. Next, let $u(p)\le2u_3$. Since $u$ does not increase toward the past, the curve runs within $\{u\le2u_3\}$. In this range the solution takes the values of the self-similar solution both on $\cR_1$ and on $\cR_2$. Hence, for the same reason, it takes the values of the self-similar solution at $p$ as well.
\end{proof}
\begin{proof}[Proof of (iii) and (iv)]
We join the solution above to $M$ along a single spacelike hypersurface lying in the two strips, by means of Lemma~\ref{lem:glue} (the lemma on gluing a solution and embedding it into $M$). Here again we argue with $u_\sharp$ replaced by a slightly larger number.

\emph{(1) The map from the two strips.} Let $\iota_0:\cR_1\cup\cR_2\to M$ be the map which is equal on $\cR_1$ to the map $\iota$ of Proposition~\ref{prop:cone3}, and on $\cR_2$ to the map which sends a point to the point of $\cE$ with the same $u,r,\omega$ (Lemma~\ref{lem:cE}(iii)). Such a point of $\cE$ exists for the following reason. The labels of the points of $\cR_2$ lie between $-2\sfd_0$ and $2u_3$. The outgoing rays with these labels emanate from the part $R_3<|x|<R_4$ of $\Sigma$ (condition~\ref{it:R4}). There $\zeta\ge2\theta$ (Lemma~\ref{lem:Sgeom}(ii) and condition~\ref{it:theta}), so that $r\le\sfd_0/(2\theta)\le\frac14r_0$ (condition~\ref{it:r0}). Since $r$ increases to infinity along the rays (Lemma~\ref{lem:cE}(ii)), all of their points with $r\ge r_0$ lie in $\cE$. Since $u\le2u_3$ on $\cR_1\cap\cR_2$, the two are equal there (Proposition~\ref{prop:cone3}(iii)). By (i), $\iota_0$ pulls back the metric and the fluid of $M$ to $(g',\bw')$. The map $\iota_0$ is injective. Indeed, it is injective both on $\cR_1$ and on $\cR_2$. If $p_1\in\cR_1$ and $p_2\in\cR_2$ have the same image, then this image belongs to $\cE$, so that $u(p_1)\le2u_3$ by Lemma~\ref{lem:conepast}(i), and the values of $u,r,\omega$ at $p_1$ and at $p_2$ are both equal to the values of $u,r,\omega$ at the same point of $\cE$.

\emph{(2) The hypersurface along which we glue.} On $\cR_\sharp$ we set
\[
\tau:=(\sft-\sft_0)(\hat X-X_0)\ge0,\qquad\mathsf P:=\{\tau=\tfrac14\}.
\]
If $\tau\le\frac14$, then one of the two factors is at most $\frac12$, so that $\{\tau\le\frac14\}\subset\cR_1\cup\cR_2$. By Lemma~\ref{lem:recttime}, where $\tau>0$, the function $\tau$ increases strictly along future-directed causal curves, and the hypersurfaces of constant $\tau$ are spacelike.

\emph{(3) The set $\iota_0(\mathsf P)$ is acausal in $M$.} Let $a,b\in\mathsf P$, $a\ne b$, and suppose that there is a future-directed causal curve from $\iota_0(a)$ to $\iota_0(b)$. We follow it into the past from $\iota_0(b)$. First we show that $\sft$ and $\hat X$ are defined on the part down to $\iota_0(a)$, and that their values at the two ends are equal to the values at $a$ and at $b$ (we saw in (1) that, when the image of a point of $\cR_1$ belongs to $\cE$, the values of $u,r,\omega$ in $\cE$ are equal to those of the original point).
\begin{itemize}[nosep]
\item Let $\iota_0(b)\in\cE$. Since $\iota_0(a)\in J^+(\Sigma)$, Lemma~\ref{lem:cE}(i) shows that the curve lies in $\cE$. Since $u$ does not increase toward the past, the label is at least its value at $a$ and at most $2u_3$. As the label at $a$ is larger than $-2\sfd_0$, Lemma~\ref{lem:cE}(iii) shows that on the curve the solution is equal to the self-similar solution, and $\sft$ and $\hat X$ are defined.
\item Let $\iota_0(b)\notin\cE$. Then $b\in\cR_1$ and $X(b)\le X_0+2$. At $a$ we have $\sfd\le\sfd_0$, $r\ge r_0$, $\zeta\le\frac12\theta$. Hence, by Lemma~\ref{lem:conepast}(ii), $\iota_0(a)$ is a point which the curve passes before reaching the image of the hypersurface $\{\sigma=\sigma_0\}$, and the part up to it is contained in the image of the part $X\le\log r_0+3$ of $\cT$.
\end{itemize}
In either case, $\sft\ge\sft(a)>\sft_0$ on the curve. Near a point where $\hat X=X_0$, the function $\hat X$ decreases strictly toward the past (Lemma~\ref{lem:recttime}). Since $\hat X(a)>X_0$, we have $\hat X>X_0$ on the curve. Then $\tau$ decreases strictly toward the past, so that $\tau(a)<\tau(b)$. This contradicts $\tau(a)=\tau(b)=\frac14$.

\emph{(4) Embedding of $\{\tau\ge\frac14\}$.} Let $D:=\{\sft>\sft_0,\ \hat X>X_0\}$ (with $u$ smaller than the enlarged $u_\sharp$), and for a large number $L$ set
\[
D_L:=\{\tau\ge\tfrac14,\ \sft\le\sft_\sharp,\ \sft+X\le L\},\qquad\mathsf P_L:=\mathsf P\cap D_L.
\]
The set $D_L$ is compact. Since $\sft$, $\hat X$, $\sft+X$ do not increase toward the past and $\sft+X$ decreases strictly, every inextendible causal curve followed into the past in $D$ from a point of $D_L$ reaches $\mathsf P_L$ after running through $D_L$, and afterwards lies where $\tau<\frac14$ and does not return to $D_L$. The set $\iota_0(\mathsf P_L)$ is contained in $J^+(\Sigma)$ and, by (3), is acausal in $M$. Hence, by Lemma~\ref{lem:glue}, there is exactly one diffeomorphism from a neighborhood of $D_L$ onto an open subset of $M$ which preserves the metric, the fluid and the time orientation and is equal to $\iota_0$ near $\mathsf P_L$, and the image of $D_L$ is contained in $D^+(\iota_0(\mathsf P_L))$. By this uniqueness, the map obtained for a larger $L$ is an extension of the previous one. Consequently, an injective map $\iota$ is determined on the whole of $\{\tau\ge\frac14\}$. The sets $\cR_1\cap\{\tau\ge\frac14\}$ and $\cR_2\cap\{\tau\ge\frac14\}$ are both connected and meet $\mathsf P$, so that $\iota=\iota_0$ on them. On $\{\tau\le\frac14\}$ we set $\iota:=\iota_0$.

\emph{(5) The map $\iota$ is injective.} Let $\tau(b)>\frac14$, $\tau(c)<\frac14$ and $\iota(b)=\iota_0(c)$. By (4), this point belongs to $D^+(\iota_0(\mathsf P))$, and following a causal curve from it into the past we reach the image $\iota_0(a_1)$ of some point of $\mathsf P$. On the other hand, following from $c$ into the future a timelike curve close to the outgoing ray, we pass through $\{\tau\le\frac14\}$ and reach a point $a_2$ of $\mathsf P$. Hence there is a future-directed timelike curve from $\iota_0(a_1)$ to $\iota_0(a_2)$. Since $M$ has no closed causal curves, $a_1\ne a_2$, which contradicts (3). The inverse of $\iota$ is continuous as well. Indeed, suppose that $\iota(p_k)$ converges to $\iota(p)$. By the first statement of Lemma~\ref{lem:farclosed}, $r(p_k)$ is bounded (the part of its proof concerning $\iota(\cR_\sharp)$ uses only that $\iota$ is continuous and injective and preserves the metric). Hence the points $p_k$ belong to a fixed compact part of $\cR_\sharp$, and since $\iota$ is continuous and injective, $p_k\to p$. Therefore the local diffeomorphism $\iota$ is a diffeomorphism onto its image.

\emph{(6) The remaining statements.} The part $X\le\log r_0+3$ and the part $u\le2u_3$ of $\cR_\sharp$ are both connected. We compare the map $\iota$, on the former part, with the map $\iota$ of Proposition~\ref{prop:cone3} and, on the latter part, with the map which sends a point to the point of $\cE$ with the same $u,r,\omega$. By (i), in each case both maps pull back the metric and the fluid of $M$ to $(g',\bw')$, and they are equal on the portion lying in $\cR_1\cup\cR_2$. Hence they are equal on the whole of each part. Let $p\in\cR_\sharp$ and $\iota(p)\in\cE$. We follow the outgoing ray through $p$ into the past to the point $p_0\in\cR_1$ where $\hat X=X_0$. By Lemma~\ref{lem:cE}(i) we have $\iota(p_0)\in\cE$, and hence $u(p)=u(p_0)\le2u_3$ by Lemma~\ref{lem:conepast}(i). This proves (iii).

We prove (iv). The solutions and the maps $\iota$ of Proposition~\ref{prop:cone3} for $u_\sharp$ and for $u_\sharp'$ are constructed from the same values on the hypersurface where the construction starts, in coordinates determined in the same way; hence they are equal on the common range. Since every causal curve followed into the past from a point of $\cR_\sharp$ reaches $\cR_1\cup\cR_2$, the uniqueness of solutions shows that the solutions of Proposition~\ref{prop:rect} are also equal on $\cR_\sharp$. The maps $\iota$ are equal as well, for the same reason as at the beginning of (6).
\end{proof}

\subsection{Curves running off to future null infinity}\label{subsec:fargeo}
At the points of $\iota(\cR_\sharp)\cup\cE$, the label $u$ of the outgoing ray and the parameter $r$ along the ray are determined (for $\cE$ see Section~\ref{subsec:farconst}; at common points the two values are equal by Proposition~\ref{prop:rect}(iii)). In the part where $u$ lies in a bounded range, on $\cE$ too the quantities $p_+,U,\varrho_0,\mu_0,\gamma_+$ are bounded, and the other frame coefficients and connection coefficients vanish (Section~\ref{subsec:farconst}).

\begin{lemma}\label{lem:farclosed}
On every compact subset of $M$, the values of $u$ and $r$ at points belonging to $\iota(\cR_\sharp)\cup\cE$ are bounded. In particular, a sequence of points $p_k$ of $\iota(\cR_\sharp)\cup\cE$ with $r(p_k)\to\infty$ has no subsequence converging in $M$. Moreover, for $u'\le u_\sharp$, the set $\iota(\cR_\sharp\cap\{u\le u'\})\cup\cE$ is a closed subset of $M$.
\end{lemma}
\begin{proof}
Let $K$ be the compact set. Since $M$ is globally hyperbolic, $\mathsf K:=J^+(\Sigma)\cap J^-(K)$ and $\mathsf K\cap\Sigma$ are compact. If we follow into the past the outgoing ray through $p\in K\cap(\iota(\cR_\sharp)\cup\cE)$, the portion lying in $J^+(\Sigma)$ is contained in $\mathsf K$. If $p\in\cE$, this ray emanates from a point of $\mathsf K\cap\Sigma$, so that $u(p)$ is bounded. If $p\in\iota(\cR_\sharp)$, then $\sfd_\sharp\le u_1-u(p)\le\sfd_0$.

Suppose that $r$ is not bounded, and let $p_k\in K\cap(\iota(\cR_\sharp)\cup\cE)$ with $r(p_k)\to\infty$. Since $u(p_k)$ is bounded, if we take a large constant $r_1$, the outgoing ray through $p_k$ attains $r=r_1$ at a point of $J^+(\Sigma)$ belonging to $\iota(\cR_\sharp)$ or to $\cE$. Let $q_k$ be this point. After passing to a subsequence, $q_k$ converges to a point $q$ of $\iota(\cR_\sharp)$ or of $\cE$. The outgoing ray emanating from $q$ exists for all $r\ge r_1$ (on $\cE$ by Lemma~\ref{lem:cE}(ii)), and it has $r$ as an affine parameter, so that it is future-inextendible. The point on it with $r=\rho$ is the limit of the points with $r=\rho$ on the rays through $p_k$, and therefore belongs to $\mathsf K$. Consequently, a future-inextendible causal curve is contained in the compact set $\mathsf K$. This contradicts the global hyperbolicity of $M$.

We show the last statement. If a sequence of points of $\iota(\cR_\sharp\cap\{u\le u'\})\cup\cE$ converges to a point of $M$, then $u$ and $r$ are bounded by what has just been shown. The part of this set on which $u$ and $r$ lie in a fixed bounded range is compact; hence the limit also belongs to this set.
\end{proof}

\begin{lemma}\label{lem:fargeo}
Let $\gamma$ be a future-inextendible causal curve in $M$ which is contained in $\iota(\cR_\sharp)\cup\cE$ from some point on.
\begin{enumerate}[label=(\roman*),nosep]
\item Along $\gamma$, $u$ approaches a finite value and $r\to\infty$. That is, $\gamma$ reaches future null infinity.
\item If $\gamma$ is a geodesic, then it is future complete.
\end{enumerate}
\end{lemma}
\begin{proof}
We consider only the part from that point on. (i) The function $u$ does not decrease along $\gamma$ and is at most the larger of $u_\sharp$ and $2u_3$; hence it approaches a finite value. The part of $\iota(\cR_\sharp)\cup\cE$ on which $u$ lies in a bounded range and $r$ is bounded is contained in a compact set. Since $\gamma$ eventually leaves every compact set for good, $r\to\infty$.

(ii) Let $\lambda$ be an affine parameter of $\gamma$, and write
\[
\gamma'=a\,l+b\,n+\bar c\,m+c\,\bar m,\qquad a,b\ge0,\qquad|c|^2\le ab.
\]
Since $l(u)=m(u)=0$, $n(u)=1$, $l(r)=1$, $m(r)=p_0$ and $n(r)=U$, we have
\[
\frac{du}{d\lambda}=b,\qquad\frac{dr}{d\lambda}=a+bU+2\Rea(\bar c\,p_0)
\]
and $\int b\,d\lambda<\infty$ by (i). We set $\mathsf e:=a+b=-g(\gamma',l+n)$. Writing $\frac{d\mathsf e}{d\lambda}=-g(\gamma',\nabla_{\gamma'}(l+n))$ by means of $\nabla_ll=\nabla_ln=0$ and the coefficients of \eqref{eq:conncoef}, we obtain
\[
\Bigl|\frac{d\mathsf e}{d\lambda}\Bigr|\le\frac Cr\Bigl\{b\,\mathsf e\,|\gamma_+|+|c|\,\mathsf e\,|\varrho_1|+b\,|c|\,|\mu_{-1}|+|c|^2\bigl(|\varrho_0|+|\varrho_2|+|\mu_0|+|\mu_{-2}|\bigr)\Bigr\}.
\]
On $\iota(\cR_\sharp)$, Proposition~\ref{prop:rect}(ii) shows that $\varrho_0,\varrho_1,\varrho_2,\mu_0,\mu_{-2},p_0$ are bounded, and that the absolute values of $\gamma_+,\mu_{-1},U$ are at most $C+C\hat\eps\,r^\alpha\zeta^{\alpha-1}=C+C\hat\eps\,r\,\sfd^{\alpha-1}$. Since $\sfd\ge\sfd_\sharp$, the quantity $r^{-1}(|\gamma_+|+|\mu_{-1}|+|U|)$ is at most a constant $C_\sharp$ depending on $u_\sharp$. The same holds on $\cE$, since these quantities are bounded there as well. Since $|c|\le(ab)^{1/2}\le\mathsf e$ and $|c|^2\le ab\le b\,\mathsf e$,
\begin{equation}\label{eq:loge}
\Bigl|\frac{d\log\mathsf e}{d\lambda}\Bigr|\le C_\sharp\,b+\frac Cr(ab)^{1/2},\qquad\frac{dr}{d\lambda}\ge a-C_\sharp\,rb-C(ab)^{1/2}\ge\tfrac12a-C_\sharp\,rb
\end{equation}
($C_\sharp$ has been redefined, and we may assume that $r\ge1$). Dividing the second inequality by $r^2$ and integrating, we get $\int a\,r^{-2}d\lambda\le2\int r^{-2}\frac{dr}{d\lambda}d\lambda+C_\sharp\int r^{-1}b\,d\lambda<\infty$. Hence the Cauchy--Schwarz inequality gives $\int r^{-1}(ab)^{1/2}d\lambda<\infty$, and therefore $\log\mathsf e$ is bounded. Then there is a constant $C_\gamma$ with $\frac{d\log r}{d\lambda}\le C_\gamma(1+b)$, so that $r\to\infty$ cannot occur while $\lambda$ remains in a finite range. Since $r\to\infty$ by (i), $\gamma$ is future complete.
\end{proof}

\begin{lemma}\label{lem:farbounded}
On $\iota(\cR_\sharp)\cup\cE$, the density of the fluid and the scalar quantities formed from the curvature tensor by products and contractions (without differentiation) are all bounded. The bounds depend only on $\sfd_\sharp$ and on constants fixed before $\eps_0$.
\end{lemma}
\begin{proof}
On $\iota(\cR_\sharp)$, \eqref{eq:qcomp} and Proposition~\ref{prop:rect}(ii) show that the density satisfies $4\pi\rho=\frac32r^{-2}\zeta^2(x_nx_l-|x_m|^2)\le C$. The frame components of the Weyl curvature are $r^{-2}\psi_0,\dots,r^{-2}\psi_4$, and their absolute values are at most $Cr^{-2}(1+r^\alpha\zeta^{\alpha-1})=C(r^{-2}+r^{-1}\sfd^{\alpha-1})$. Since $\sfd\ge\sfd_\sharp$, this is bounded. The Ricci curvature can be expressed through the components of $q$ by \eqref{II:eq:ricq} and is bounded. The scalar quantities are polynomials in the frame components, and hence are bounded.

On $\cE$ we have $R\ge R_3$. The label on $\cE$ is at most $2u_3<u_3$, and hence smaller than the labels of the outgoing rays emanating from the points of the central line on the future side of $\Sigma$. Therefore $\cE$ lies outside (on the past side of) the outgoing light cone of such a point, and $t$ is at most a certain negative number on $\cE$ (Lemma~\ref{lem:bounds}(iii)). Hence the part of $\cE$ on which $R$ is bounded is contained in a compact set. Where $R$ is large, Lemma~\ref{lem:bounds}(i) and (ii) give $2M/R<0.48$ and $R^2f^4\le C/R$. The components of the curvature tensor of a spherically symmetric spacetime in an orthonormal frame comoving with the fluid are linear expressions in $M/R^3$ and $f^4$; hence they are bounded on both parts.
\end{proof}

\subsection{Decomposition of the region not reached by the influence of the central region}\label{subsec:fardecomp}
After removing from $J^+(\Sigma)$ the part $\cF$ reached by the influence of the central region, we cover the rest by five pieces on which estimates are known. Since the choice of $\cF$ differs according to where the result is used, we assume only the conditions required of $\cF$ and prove the statement once and for all.

\emph{The five pieces.} If $\cc\ne0$, let $i:=n$; if $\cc=0$, let $i$ be an arbitrary natural number. We choose a value $u_{\rm e}<u_\sharp$ of the label as follows: when $\cc\ge0$, it is the label of the outgoing ray of $\cU[z_0]$ emanating from the point $y=0.213$, $s=(i+1)S+\frac18$; when $\cc<0$, we set $u_{\rm e}:=\frac54K_1\ell$. We set $\sfd_{\rm e}:=u_1-u_{\rm e}$. When $\cc=0$, we take $|u_\sharp|$ small, depending on $i$. In all cases we may assume that $\sfd_{\rm e}\ge\frac65\sfd_\sharp$ (when $\cc>0$, the ratio of the two numbers is close to $e^{1/4}$ if $\eta$ is small; when $\cc<0$, the ratio is $\frac74$). We use the initial hypersurface $\cS$ of Section~\ref{sec:near} and the map $\sj$ which embeds it into $M$.

Let $\cA_1$ be the portion lying on $\sj(\cS)$ or inside it (on its past side) of the union of the image $j_-(\cD_0)$ of the solution of Lemma~\ref{lem:early} and the images of $J_k$ ($0\le k\le i$) (when $\cc\ge0$ and $k=i$, only the part $0\le s\le S$). We also set
\begin{align*}
\cA_2&:=\{p\in\cU[z_0]:\ \text{$p$ lies on $\cS$ or on its future side,}\ \zeta(p)\ge\tfrac34\theta,\ \tfrac52u_3\le u(p)\le u_{\rm e}\},\\
\cA_3&:=\{p\in\cT:\ X(p)\le\log r_0+2,\ \tfrac52u_3\le u(p)\le u_{\rm e}\},\qquad
\cA_4:=\{p\in\cR_\sharp:\ u(p)\le u_{\rm e}\}.
\end{align*}
Here $u,\zeta$ for $\cA_2$ are those of $\cU[z_0]$, and those for $\cA_3$, $\cA_4$ are those of Propositions~\ref{prop:cone3} and~\ref{prop:rect}, respectively. The maps from $\cA_2$, $\cA_3$, $\cA_4$ into $M$ are those of Lemma~\ref{lem:startregion} (with $u'=u_{\rm e}$), Proposition~\ref{prop:cone3} and Proposition~\ref{prop:rect}, respectively; each of them is denoted by $\iota$. The remaining piece is the spherically symmetric part $\cE$.

\begin{lemma}\label{lem:coreexit}
The set $\cA_1$ is compact. If a future-directed causal curve leaves $\cA_1$ immediately after a point $p_1\in\cA_1$, then either $p_1\in\sj(\cS)$, or $\cc\ge0$ and $p_1\in J_i(\{S\}\times\bar B)$. In the former case, the curve enters the future side of $\sj(\cS)$ immediately after $p_1$.
\end{lemma}
\begin{proof}
For $k<i$, the points of $\cA_1$ that lie in the image of $J_k$ to the future of $\sfS_{k+1}$ belong to the image of $J_{k+1}$. Indeed, let $p$ be such a point. Since it lies on $\sj(\cS)$ or inside it, we have $|\by|\le0.2138$ at $p$ in the coordinates of $J_k$. The fluid trajectory traced to the past from $p$ stays in this range until it reaches $\sfS_{k+1}$ (Lemma~\ref{lem:Jn}(iv)). On $\sfS_{k+1}$, the coordinates of $J_{k+1}$ differ by at most $C\eta$ from the coordinates of $J_k$ with $S$ subtracted from $s$ (Lemma~\ref{lem:Jn}(i)). We parametrize this trajectory by proper time with respect to the metric $e^{4(k+1)S}g_M$. By Lemma~\ref{lem:Jn}(i), Proposition~\ref{prop:c}(iii) and (iv), \eqref{eq:stepbd}, and \eqref{eq:homothety}, in both coordinates the fluid velocity with respect to this metric differs from that of the self-similar solution by at most $C\eta$. Hence, by Gronwall's inequality, the difference between the two coordinates remains at most $C\eta$ along this trajectory. Since $0.2138+C\eta<Y$ and $1+C\eta<S$, the trajectory does not leave the image of $J_{k+1}$ before it reaches $p$. For the same reason, the points of $\cA_1$ that lie in the image of the solution of Lemma~\ref{lem:early} to the future of $\sfS_0$ belong to the image of $J_0$. Hence $\cA_1$ is the union of the portions, lying on $\sj(\cS)$ or inside it, of the following sets: the image of the solution of Lemma~\ref{lem:early} up to $\sfS_0$, the images of $J_k$ with $k<i$ up to $\sfS_{k+1}$, and the image of $J_i$ (when $\cc\ge0$, its part $0\le s\le S$). In the coordinates of the respective solutions, $\sfS_0$, $\sfS_{k+1}$, and $\sj(\cS)$ are represented as graphs (Lemma~\ref{lem:Jn}(iii), Step~5 of the proof of Lemma~\ref{lem:tube}), so that each of these portions is compact, and so is $\cA_1$. Moreover, a future-directed curve can leave $\cA_1$ only at a point of $\sj(\cS)$ or at a point with $s=S$ of the image for $k=i$. When $\cc<0$, the hypersurface $\cS$ continues up to the center at $s=nS+\frac12$, so that the latter case does not occur. Since $\cS$ is spacelike and its inside is the past side, the last statement follows.
\end{proof}

\begin{lemma}\label{lem:fardecomp}
Suppose that $\cF\subset J^+(\Sigma)$ and a number $c_{\rm e}\in(0,\frac1{10})$ satisfy the following three conditions.
\begin{enumerate}[label=(F\arabic*),nosep]
\item\label{it:F1} The causal future of every point of $\cF$ is contained in $\cF$.
\item\label{it:F2} The images under $\iota$ of the points of $\cA_2$, $\cA_3$, $\cA_4$ with $\sfd\le(1+c_{\rm e})\sfd_{\rm e}$ belong to $\cF$.
\item\label{it:F3} If $\cc\ge0$, then $J_i(\{S\}\times\bar B)\subset\cF$.
\end{enumerate}
If $\eps_0$ is small, depending on $c_{\rm e}$, then
\[
J^+(\Sigma)\setminus\cF\ \subset\ \cA:=\cA_1\cup\iota(\cA_2)\cup\iota(\cA_3)\cup\iota(\cA_4)\cup\cE.
\]
The set $\cA$ is a closed subset of $M$, and $\cA_1$, $\iota(\cA_2)$, $\iota(\cA_3)$ are compact. When $\cc=0$, the condition on $\eps_0$ does not depend on $i$ or $\cF$.
\end{lemma}
\begin{proof}
\emph{(1) The set $\cA$ is closed.} The sets $\cA_1$ and $\cA_2$ are compact by Lemmas~\ref{lem:coreexit} and~\ref{lem:startregion}. On $\cA_3$ we have $\sfd\ge\sfd_{\rm e}>\sfd_\sharp$, so that $\sigma\le\log r_0+2-\log\sfd_{\rm e}<\log r_0+3-\log\sfd_\sharp<\sigma_1$. Hence $\cA_3$ is also compact. The set $\iota(\cA_4)\cup\cE$ is closed by Lemma~\ref{lem:farclosed}.

\emph{(2) $\Sigma\subset\cA$.} The points of $\Sigma$ with $y\le0.22$ belong to $\cA_1$. Those whose label in $\cU[z_0]$ is at most $\frac94u_3$ belong to $\cE$. Indeed, if $|x|\ge R_4$, the label in the development of $\sd_{\rm r}$, which decreases outward along $\Sigma$, is smaller than $-2\sfd_0<2u_3$ by \ref{it:R4}. If $|x|\le R_4$, the label in $\cU[0]$ differs from that in $\cU[z_0]$ by at most $C|z_0|$, so that the former is smaller than $2u_3$. The remaining ones lie on the hypersurface $\cS$ and satisfy $\zeta\ge2\theta$, $\frac52u_3<u<u_{\rm e}$; hence they belong to $\iota(\cA_2)$.

\emph{(3) One cannot leave $\cA$.} Let $p\in J^+(\Sigma)\setminus\cF$, and take a future-directed causal curve $\varsigma:[0,1]\to M$ from a point of $\Sigma$ to $p$. By \ref{it:F1}, no point of $\varsigma$ belongs to $\cF$. Take the largest $h_1$ with $\varsigma([0,h_1])\subset\cA$, and suppose that $h_1<1$. Then $p_1:=\varsigma(h_1)\in\cA$, and there are points of $\varsigma$ not belonging to $\cA$ arbitrarily close after $p_1$. We show that in each of the following five cases the portion of $\varsigma$ after $p_1$ is contained in $\cA$ near $p_1$ within $J^+(\Sigma)$. This contradicts the choice of $h_1$; hence $h_1=1$ and $p\in\cA$.

If $p_1=\iota(p')$ with $p'\in\cA_2\cup\cA_3\cup\cA_4$, then $\sfd(p')>(1+c_{\rm e})\sfd_{\rm e}$ by \ref{it:F2}. Below, a point of $M$ is represented in two coordinate systems only in the situations of Lemma~\ref{lem:startregion}(ii) and (iii), Proposition~\ref{prop:cone3}(iii), and Proposition~\ref{prop:rect}(iii). In the situations of Lemma~\ref{lem:startregion}, the ratios of the two values of $\sfd$ and of the two values of $\zeta$ differ from 1 by at most $C\hat\eps$ by (iv) of that lemma; in the situations of the two propositions, the two coordinate systems are equal. If $\eps_0$ is small, this discrepancy is smaller than the gaps between the numbers which appear below. Moreover, a neighborhood within $J^+(\Sigma)$ of a point of $\cE$ whose label is smaller than $2u_3$ is contained in $\cE$.
\begin{itemize}[nosep]
\item The case $p_1\in\cE$. If $\varsigma$ leaves $\cE$, then the label of $p_1$ is $2u_3$. In this case a neighborhood of $p_1$ within $J^+(\Sigma)$ is contained in $\iota(\cA_2)$ if $\zeta(p_1)>\frac78\theta$; in $\iota(\cA_3)$ if $\zeta(p_1)\le\frac78\theta$ and $X(p_1)<\log r_0+2$ (Proposition~\ref{prop:cone3}(iii)); and in $\iota(\cA_4)$ if $X(p_1)\ge\log r_0+2$ (Proposition~\ref{prop:rect}(iii)). In the first case the reason is as follows. By Lemma~\ref{lem:startregion}(iii) we can write $p_1=\iota(q)$ with $q\in\cA_2$. By (iv) of that lemma, $\zeta>\frac34\theta$ and $\frac52u_3<u<u_{\rm e}$ at $q$, so that the points near $q$ which lie on $\cS$ or on its future side belong to $\cA_2$. If $q\in\cS$, then $\cS$ coincides with $\Sigma$ near $q$ by Lemma~\ref{lem:hatX}(iv).
\item The case $p_1\in\cA_1$. Suppose that $\varsigma$ leaves $\cA_1$. If $\cc\ge0$, then $p_1\notin J_i(\{S\}\times\bar B)$ by \ref{it:F3}. Hence, by Lemma~\ref{lem:coreexit}, $p_1=\sj(q_0)$ with $q_0\in\cS$, and $\varsigma$ enters the future side of $\sj(\cS)$ immediately afterwards. If $q_0$ lies on $\Sigma$, or on the part of $\cS$ which joins $\Sigma$ to the hypersurface $\{y=0.213\}$, then $y\le0.24$ and $s<-\frac12$. If $\cc\ge0$ and $q_0$ lies on the hypersurface $\{y=0.213\}$, then $s\le(i+1)S+C\eta$. If $\cc<0$, then $u\le\frac14K_1\ell$ on $\cS$ (Lemma~\ref{lem:Sgeom}(iii)). In every case $\zeta(q_0)\ge2\theta$ and $\frac52u_3<u(q_0)<u_{\rm e}$, so that the points near $q_0$ on the future side of $\cS$ belong to $\cA_2$. Hence $\varsigma$ enters $\iota(\cA_2)$ immediately afterwards (Lemma~\ref{lem:startregion}(i)).
\item The case $p_1=\iota(p_2)$ with $p_2\in\cA_2$. We have $u(p_2)<u_{\rm e}$. If $p_2\in\cS$, then $\varsigma$ enters the future side of $\sj(\cS)$ immediately afterwards. If $u(p_2)\le\frac94u_3$, then a neighborhood of $p_1$ within $J^+(\Sigma)$ is contained in $\cE$ (Lemma~\ref{lem:startregion}(iii)). Hence, if $\varsigma$ leaves $\iota(\cA_2)\cup\cE$, then $\zeta(p_2)=\frac34\theta$ and $u(p_2)>\frac94u_3$. By Lemma~\ref{lem:startregion}(ii) and (iv), $p_1$ is the image of an interior point of $\cT$ with $X\le\log r_0+1$ and $\frac52u_3<u<u_{\rm e}$; hence a neighborhood of it is contained in $\iota(\cA_3)$.
\item The case $p_1=\iota(p_3)$ with $p_3\in\cA_3$. We have $u(p_3)<u_{\rm e}$, and $\sigma$ increases toward the future. If $u(p_3)<2u_3$, then a neighborhood of $p_1$ is contained in $\cE$. Hence, if $\varsigma$ leaves $\iota(\cA_3)\cup\cE$, then $X(p_3)=\log r_0+2$ and $u(p_3)\ge2u_3$. By Proposition~\ref{prop:rect}(iii), a neighborhood of $p_1$ is contained in $\iota(\cA_4)$.
\item The case $p_1=\iota(p_4)$ with $p_4\in\cA_4$. We have $u(p_4)<u_{\rm e}$, and toward the future $\sft$ does not decrease and $\hat X$ increases (Lemma~\ref{lem:recttime}). If $\sft(p_4)=\sft_0$, then the label is smaller than $2u_3$, and a neighborhood of $p_1$ is contained in $\cE$. Hence $\varsigma$ does not leave $\iota(\cA_4)\cup\cE$ immediately after $p_1$.
\end{itemize}

\emph{(4) The condition on $\eps_0$.} When $\cc=0$, the constants of Propositions~\ref{prop:cone3} and~\ref{prop:rect} and of Lemmas~\ref{lem:conepast} and~\ref{lem:startregion} do not depend on $u_\sharp$. Hence the condition imposed on $\hat\eps$ in (3) does not depend on $i$ or $\cF$; it depends only on $c_{\rm e}$.
\end{proof}

The next lemma provides, in the case $\cc\ge0$, sets $\cF$ satisfying these conditions. In the case $\cc<0$, we take for $\cF$, in Section~\ref{subsec:globdecomp}, the future of a point on the central line.

\begin{lemma}\label{lem:corefuture}
Let $\cc\ge0$, and let $\delta_0>0$ be the number of \eqref{eq:infuture}. There is a number $c_{\rm e}>0$, depending neither on $\sd'$ nor on $i$, such that for every point $q$ of $J_i(\{0\}\times\{|\by|\le\delta_0\})$ the set $\cF:=I^+(q)$ satisfies \ref{it:F1}, \ref{it:F2} and \ref{it:F3} together with $c_{\rm e}$. If $\cc>0$, then $\cF:=J^+(B_{\rm e})$ satisfies them as well.
\end{lemma}
\begin{proof}
When $\cc>0$, we have $i=n$ and $J_n(0,0)\in B_{\rm e}$, so that the second half follows from the first. Let $\cF=I^+(q)$. Condition \ref{it:F1} is obvious. By \eqref{eq:infuture},
\begin{equation}\label{eq:farfut}
J_i\bigl(\{S-\tfrac14\le s\le S+\tfrac14\}\times\bar B\bigr)\subset I^+(q)
\end{equation}
so that \ref{it:F3} also holds.

We show \ref{it:F2}. Let $p$ be a point of one of $\cA_2$, $\cA_3$, $\cA_4$ with $\sfd(p)\le(1+c_{\rm e})\sfd_{\rm e}$. If $p\in\cA_4$, then following into the past the outgoing ray through $p$, along which $u$ does not change, we pass through the point with $\hat X=X_0$ and enter $\cT$. Hence we may assume that $p\in\cA_2\cup\cT$. Let $s_+$ be the value of $s$ at the place where the outgoing ray of $\cU[z_0]$ with label $u(p)$ leaves $y=0.213$. By \eqref{eq:tobase}, $\iota(p)$ belongs to the causal future of a point $\sj(q_1)$ of $\sj(\cS)$ with $y=0.213$ and $|s-s_+|<\frac1{16}$. For the rays emanating from $y=0.213$, the derivative of $\log\sfd$ with respect to $s$ is bounded above by a negative constant (see the proof of Lemma~\ref{lem:tobase}), and $\sfd=\sfd_{\rm e}$ at $s=(i+1)S+\frac18$. Since $\sfd_{\rm e}\le\sfd(p)\le(1+c_{\rm e})\sfd_{\rm e}$, if $c_{\rm e}$ is smaller than a fixed number independent of $i$, then $|s_+-(i+1)S-\frac18|<\frac1{32}$, and the value of $s$ at $q_1$ lies between $(i+1)S+\frac1{32}$ and $(i+1)S+\frac7{32}$.

Near $y=0.213$, the map $\sj$ is $J_i$ or $J_{i+1}$ composed with the inverse of a map close to $\theta_{iS}$ or $\theta_{(i+1)S}$, respectively, which is applied first (Lemma~\ref{lem:tube}(ii)). When $\cc>0$, we have $i=n$, so that only the former occurs. When $\cc=0$, there is a transition from the former to the latter where $s$ slightly exceeds $(i+1)S$. Hence $\sj(q_1)$ belongs to $J_i(\{S\le s\le S+\frac14\}\times\bar B)$, or else $\cc=0$ and it belongs to $J_{i+1}(\{0\le s\le\frac14\}\times\bar B)$. In the former case, $\sj(q_1)\in I^+(q)$ by \eqref{eq:farfut}. In the latter case, a causal curve followed into the past from $\sj(q_1)$ reaches $J_{i+1}(\{0\}\times\bar B)$ (Lemma~\ref{lem:Jn}(iv)). On $\{s=0\}$, the map $J_{i+1}$ is obtained by applying successively a map close to the identity, the map which advances $s$ by $S$, and $J_i$ (Lemma~\ref{lem:Jn}(i)). Hence $J_{i+1}(\{0\}\times\bar B)$ is contained in the left-hand side of \eqref{eq:farfut}, and $\sj(q_1)\in I^+(q)$ in this case too. Consequently $\iota(p)\in I^+(q)$.
\end{proof}

\subsection{Light rays reaching future null infinity}\label{subsec:escape}
\begin{lemma}\label{lem:escape}
Let $\cc\ge0$, and let $q$ be a point of $J_i(\{0\}\times\{|\by|\le\delta_0\})$. If $q'\in D^+(B_*)$ satisfies $q'=q$ or $q'\in J^-(q)$, then a future complete light ray which reaches future null infinity emanates from $q'$.
\end{lemma}
\begin{proof}
\emph{(1) Where the boundary of the future of $q'$ lies.} Since $I^+(q)\subset I^+(q')$, Lemmas~\ref{lem:fardecomp} and~\ref{lem:corefuture} give
\begin{equation}\label{eq:farbd}
J^+(\Sigma)\setminus I^+(q')\ \subset\ \cA.
\end{equation}
Moreover, no point of $\cE$ belongs to $J^+(q')$. If one did, then a causal curve followed into the past from that point through $q'$ would reach $\Sigma$ at a point of $B_*$, because $q'\in D^+(B_*)$, which contradicts Lemma~\ref{lem:cE}(i).

\emph{(2) A sequence of light rays going far.} Take $\omega_0\in\Sph^2$ and large numbers $r_k\to\infty$. The image under $\iota$ of the curve $\{r=r_k,\ \omega=\omega_0,\ 2u_3\le u\le u_{\rm e}\}$ in $\cR_\sharp$ starts at a point of $\cE$ and ends at a point of $I^+(q')$ (by \ref{it:F2}). Since $J^+(q')$ is closed and $I^+(q')$ is open, there is a point $p_k$ of $J^+(q')\setminus I^+(q')$ on this curve. Hence there is a light ray $\gamma_k$ from $q'$ to $p_k$, all of whose points belong to $J^+(q')\setminus I^+(q')$.

\emph{(3) The limiting light ray.} With respect to one orthonormal frame at $q'$, we normalize the time component of the initial tangent vector of $\gamma_k$ to 1 and pass to a subsequence, so that the tangent vectors converge. Let $\gamma$ be the future-inextendible light ray with the limiting tangent vector. By Lemma~\ref{lem:farclosed}, $p_k$ leaves every compact subset of $M$ for large $k$. Consequently, every point of $\gamma$ is a limit of points of $\gamma_k$ lying between $q'$ and $p_k$, and belongs to $J^+(q')\setminus I^+(q')$. By (1), $\gamma$ is contained in $\cA\setminus\cE$. Since $M$ is globally hyperbolic, $\gamma$ eventually leaves the compact set $\cA_1\cup\iota(\cA_2)\cup\iota(\cA_3)$ for good and is contained in $\iota(\cA_4)$. By Lemma~\ref{lem:fargeo}, $\gamma$ is future complete and reaches future null infinity.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:far}, and visibility of large curvature from infinity}\label{subsec:farproof}
\begin{proof}[Proof of Theorem~\ref{thm:far}]
(i) Let $\cc>0$. By Lemmas~\ref{lem:corefuture} and~\ref{lem:fardecomp}, $J^+(\Sigma)\setminus J^+(B_{\rm e})\subset\cA$. Since $\cA_1$, $\iota(\cA_2)$, $\iota(\cA_3)$ are compact, the density and the curvature are bounded there. On $\iota(\cA_4)\cup\cE$ this follows from Lemma~\ref{lem:farbounded}. Let $\gamma$ be a future-inextendible causal geodesic in $J^+(\Sigma)$ which does not enter $J^+(B_{\rm e})$; then $\gamma\subset\cA$. A causal geodesic which converges to a point of $M$ can be extended as a geodesic beyond that point, so $\gamma$ has no future end point in $M$. Since $M$ is globally hyperbolic, $\gamma$ eventually leaves the compact set $\cA_1\cup\iota(\cA_2)\cup\iota(\cA_3)$ for good and is contained in $\iota(\cA_4)\cup\cE$. By Lemma~\ref{lem:fargeo}(ii), $\gamma$ is future complete.

(ii) Let $\cc=0$. That the density becomes infinite was shown in Proposition~\ref{prop:critical}. Take a point $q'$ on the world line of the particle. This world line is contained in $D^+(B_*)$. By Proposition~\ref{prop:critical}(ii), at the point where this world line passes through $J_i(\{0\}\times\bar B)$ we have $|\by|\le C\eps_0\le\delta_0$. If $i$ is taken large, that point $q$ lies to the future of $q'$. Hence the statement follows from Lemma~\ref{lem:escape}.
\end{proof}

When $\cc>0$, what we have shown about the interior of $J^+(B_{\rm e})$, that is, about the part after the influence of the central region of the collapse has arrived, concerns only a part near its boundary (by Lemma~\ref{lem:corefuture}, the points of $\iota(\cA_4)$ whose labels are close enough to $u_{\rm e}$ belong to this interior). Nevertheless, the points of $B_{\rm e}$ that are close enough to the center are visible from future null infinity. The curvature there becomes arbitrarily large as $\cc$ approaches 0.

\begin{corollary}\label{cor:largevis}
Take $m$ and $R_\sharp$ large and $\eps_0$ small. There is a constant $C$, independent of $\sd'$, such that the following holds for every $\sd'\in\hat\cO$ with $\hat\cc(\sd')>0$. In $J^+(\Sigma)$ of the maximal development of $\sd'$ there is a point at which the density of the fluid is at least $C^{-1}\hat\cc(\sd')^{-4/\lambda_1}$, and from which a future complete light ray reaching future null infinity emanates.

In particular, for any number $\Lambda$, however large, there is $c_\Lambda>0$ such that $\{\sd'\in\hat\cO:0<\hat\cc(\sd')<c_\Lambda\}$ is a nonempty open subset of $\hat\cO$ and, in the maximal development of every initial data set belonging to it, a future complete light ray reaching future null infinity emanates from a point at which the curvature quantity $\Ric_{\mu\nu}\Ric^{\mu\nu}$ exceeds $\Lambda$ times its maximum on $\Sigma$.
\end{corollary}
\begin{proof}
We set $q:=J_n(0,0)$. Since $q\in D^+(B_*)$ by Lemma~\ref{lem:Jn}(ii), applying Lemma~\ref{lem:escape} with $i=n$ and $q'=q$ yields the desired light ray from $q$. Since $J_n^*g_M=e^{-4nS}g_n$, the density at $q$ is $e^{4nS}$ times the density measured with respect to $g_n$. The difference between $g_n$ and the self-similar solution is at most $C\eta$ (Proposition~\ref{prop:c}(iv)); hence the latter density is at least half the density of the self-similar solution at $(s,\by)=(0,0)$. Since $e^{4nS}\ge C^{-1}\hat\cc(\sd')^{-4/\lambda_1}$ by \eqref{eq:csize}, the first half follows.

The quantity $\Ric_{\mu\nu}\Ric^{\mu\nu}$ is a constant multiple of the square of the density (Proposition~\ref{prop:critical}). The density on $\Sigma$ is bounded by a constant independent of $\sd'$. Hence, if $c_\Lambda$ is taken small, then for $\hat\cc(\sd')<c_\Lambda$ the value of $\Ric_{\mu\nu}\Ric^{\mu\nu}$ at $q$ exceeds $\Lambda$ times its maximum on $\Sigma$. Since $\hat\cc$ is continuous, the set under consideration is open. Since $\hat\cc(\sd_{\rm r})=0$, the data $\sd_{\rm r}+c\,\hat\se$ belong to it for small $c>0$, so that it is nonempty (Lemma~\ref{lem:extend}(ii)).
\end{proof}
This corollary does not mean that a naked singularity is visible. When $\hat\cc(\sd')>0$, the future of the ball bounded by a closed trapped surface is not visible from future null infinity (Corollary~\ref{cor:hide}). What is visible is the large but finite curvature before the trapped surface forms.

\section{Estimates for the metric in the nearly flat range}\label{sec:metric}

This section and the next can be read independently of the other sections. All that is used is the equations \eqref{II:eq:ricq} and properties of flat spacetime. We consider the interior of the light cone $\{u=1\}$ in a spacetime which is close to flat. In this section we estimate the metric, assuming estimates on the force which the fluid exerts on the metric (Proposition~\ref{prop:metric}). In the next section we estimate the fluid, assuming estimates on the metric, and combining the two we derive both sets of estimates from the values on the light cone and near the vertex alone (Proposition~\ref{prop:inside}). The assumptions of that proposition are verified inside $M$ in Section~\ref{sec:start}, and the existence of the solution is shown in Section~\ref{sec:conclusion}. In Section~\ref{sec:global} estimates of the same kind are also needed, in other coordinates and in other regions. We therefore state as independent lemmas the pointwise inequalities and the inequalities which do not depend on the choice of region or weight.

The method for estimating the metric is as follows. We estimate the energy with weights which act with the same strength on every length scale (Section~\ref{subsec:menergy}). The weights are chosen so that most of the nonlinear terms can be absorbed by the spacetime integrals on the left-hand side. The pointwise estimates for derivatives of low order, which are needed for this absorption, are obtained by integration along outgoing rays (Sections~\ref{subsec:mtrans} and~\ref{subsec:mpoint}). At the highest order we change the way in which we differentiate, and use only derivatives in directions for which the fluid can be estimated in the next section (Section~\ref{subsec:mtop}).

\subsection{Coordinates, unknowns, and commuting vector fields}\label{subsec:msetup}
The main symbols used in this section are listed in the following table.
\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{90mm}>{\raggedright\arraybackslash}p{30mm}@{}}\toprule
Symbol & Meaning & Definition\\\midrule
$u$, $v$, $\xi=u/v$ & two null coordinates of flat spacetime and their ratio; $\xi$ is small near the light cone and equals 1 at the center & this subsection\\
$\varpi$, $\cD_c$ & the region inside the light cone $\{u=1\}$ lying to the past of the spacelike hypersurface $\{\varpi=c\}$ & \eqref{eq:Dc}\\
$G$, $\sfH$ & the inverse metric multiplied by the volume factor, and its deviation from the flat value & \eqref{eq:Hdef}\\
$Z$, $\sfH_J$ & rotations, Lorentz transformations and the scaling of flat spacetime, and $\sfH$ Lie differentiated $|J|$ times along them & this subsection\\
$S$, $\Kc_\lambda$, $\sX$ & the vector fields used for the one derivative that is added to the Lie derivatives of order at most $N$ (the scaling and the special conformal transformations); $\sX$ is one of $S$ and $v^{-1}\Kc_\lambda$ & \eqref{eq:Kdef}\\
$\delta(v)$, $\delta_*$ & the size of the deviation from flat spacetime on each length scale $v$, and its upper bound & Section~\ref{subsec:mscale}\\
{\normalsize$\omega_{v_0}$} & a weight concentrated around the scale $v_0$ & \eqref{eq:omega}\\
$\cB_\omega$, $\cE_\omega$, $\cN$ & a weighted spacetime integral, a sum of such integrals, and the square root of the supremum of this sum over all scales & \eqref{eq:Nc}\\
$\sfF$, $\sfF_J$ & the force exerted by the fluid on the metric, and its Lie derivatives & \eqref{eq:Fdef}\\
$|\cdot|_-$, $[\,\cdot\,]_\flat$ & the size of only those components which are small near the light cone, and the size with the one derivative that may become large removed & \eqref{eq:mnot}\\
$\cR[\,\cdot\,]$, $[\,\cdot\,]_\sharp$ & the size of the second derivatives, and a quantity which bounds the nonlinear terms & \eqref{eq:Rdef}, \eqref{eq:sharp}\\\bottomrule
\end{tabular}
\end{center}

\emph{Coordinates and region.} Let $x=(x^0,x^1,x^2,x^3)$ be the standard coordinates of $\R^4$; in this section and the next we write $t$ for $x^0$ (it has nothing to do with the coordinate $t$ of the spherically symmetric solution). We set $\eta:=\mathrm{diag}(-1,1,1,1)$, $r:=|(x^1,x^2,x^3)|$, $\omega^i:=x^i/r$,
\[
u:=t-r,\qquad v:=t+r,\qquad\xi:=\frac uv.
\]
Let $\pa_u:=\frac12(\pa_t-\pa_r)$ and $\pa_v:=\frac12(\pa_t+\pa_r)$, and let $e_A$ ($A=1,2$) be a frame tangent to the spheres, orthonormal with respect to $\eta$ and constant in the directions of $\pa_u$, $\pa_v$. It is defined for $r>0$, and statements about components with respect to it refer to $r>0$. Since the sphere has no continuous frame defined on the whole of it, we only require that it depend measurably on the point $(\omega^1,\omega^2,\omega^3)$ of the unit sphere; near a given point it can be taken to be smooth. If another frame is chosen, the sizes which are defined below by means of components with respect to this frame change only by bounded factors. The dual frame of $(\pa_u,\pa_v,e_A)$ is $(du,dv,e^A)$, and $\eta^{-1}(du,dv)=-2$, $\eta^{-1}(du,du)=\eta^{-1}(dv,dv)=0$. We set
\begin{equation}\label{eq:Dc}
\varpi:=v+\tfrac18\sqrt{uv},\qquad\cD_c:=\{x\in\R^4:\ u\ge1,\ \varpi(x)\le c\}\qquad(c\ge32).
\end{equation}
The set $\cD_c$ is the bounded region enclosed by the future light cone $\{u=1\}$ with vertex at the point $(1,0,0,0)$ and the spacelike hypersurface $\{\varpi=c\}$. This hypersurface is the graph of a Lipschitz continuous function of $(x^1,x^2,x^3)$, and it is smooth except at its point on the axis $r=0$, where it has the shape of the vertex of a cone. We have $v\le\varpi\le\frac98v$. On $\cD_c$ we have $0<\xi\le1$; here $\xi=1$ represents the center $r=0$, and places where $\xi$ is small are near the light cone. For a function $\phi$ we set $|\pa\phi|^2:=\sum_\mu(\pa_\mu\phi)^2$ and $|\bar\pa\phi|^2:=(\pa_v\phi)^2+\sum_A(e_A\phi)^2$. For tensors these are taken component by component in the standard coordinates, and summed. Likewise, for a tensor field $\phi$ we write $|\phi|$ for the sum of the absolute values of its components in the standard coordinates; if the components with respect to the frame are used instead, the size changes only by bounded factors.

\emph{Unknowns.} Let $g$ be a smooth Lorentzian metric on $\cD_c$ or a part of it, and set
\begin{equation}\label{eq:Hdef}
G^{\alpha\beta}:=\sqrt{|\det g|}\,g^{\alpha\beta},\qquad\sfH^{\alpha\beta}:=G^{\alpha\beta}-\eta^{\alpha\beta}.
\end{equation}
We assume that $g$ and $q$ satisfy \eqref{II:eq:ricq} and that the standard coordinates satisfy the wave equation with respect to $g$. The latter condition is the same as
\begin{equation}\label{eq:wavegauge}
\pa_\alpha\sfH^{\alpha\beta}=0.
\end{equation}
The fact that this is exactly linear in $\sfH$ is the advantage of taking as unknowns quantities with upper indices multiplied by $\sqrt{|\det g|}$. For a function $\phi$ we set $\Box_G\phi:=\pa_\alpha(G^{\alpha\beta}\pa_\beta\phi)=G^{\alpha\beta}\pa_\alpha\pa_\beta\phi$.

\emph{Commuting vector fields.} We denote by $Z$ the seven vector fields consisting of $S:=x^\mu\pa_\mu$ (not related to the number $S$ of Part II), $\Omega_{ij}:=x^i\pa_j-x^j\pa_i$ and $\Omega_{0i}:=t\pa_i+x^i\pa_t$, and we write $Z^J$ for a product of $k$ of them, with $|J|=k$. We write $\cL_Z$ for the Lie derivative along $Z$ and $\cL^J$ for the products of these, and set $\sfH_J:=\cL^J\sfH$. Since the components of $Z$ are linear functions of $x$, $\cL_Z$ commutes with the derivative $\pa$ in the standard coordinates. The fields $\Omega_{ij}$, $\Omega_{0i}$ preserve $\eta$, and $\cL_S\eta^{\alpha\beta}=-2\eta^{\alpha\beta}$. Hence $\sfH_J$ also satisfies \eqref{eq:wavegauge}. The difference between $\sfH_J$ and $Z^J\sfH$, in which the components in the standard coordinates are differentiated one by one, is a linear combination, with constant coefficients, of the $\sfH_{J'}$ with $|J'|<|J|$. Moreover, from
\begin{equation}\label{eq:nullZ}
\begin{gathered}
2v\pa_v=S+\omega^i\Omega_{0i},\qquad2u\pa_u=S-\omega^i\Omega_{0i},\\
|e_A\phi|\le\frac Cr\sum_{i<j}|\Omega_{ij}\phi|,\qquad|e_A\phi|\le\frac Ct\sum_i|\Omega_{0i}\phi|
\end{gathered}
\end{equation}
we obtain
\begin{equation}\label{eq:Zgain}
|\pa\phi|\le\frac Cu\sum_Z|Z\phi|,\qquad|\bar\pa\phi|\le\frac Cv\sum_Z|Z\phi|.
\end{equation}

\emph{Vector fields for the additional derivative.} Let $x_\lambda:=\eta_{\lambda\mu}x^\mu$ and $\ip xx:=x_\mu x^\mu=-uv$, and for $\lambda=0,1,2,3$ set
\begin{equation}\label{eq:Kdef}
\Kc_\lambda:=2x_\lambda S-\ip xx\,\pa_\lambda
\end{equation}
(these are the generators of the special conformal transformations). A computation gives
\begin{equation}\label{eq:Knull}
\Kc_0=-(u^2\pa_u+v^2\pa_v),\qquad\omega^i\Kc_i=v^2\pa_v-u^2\pa_u,\qquad\Kc_i-\omega^i\omega^j\Kc_j=uv\,\bigl(\pa_i-\omega^i\omega^j\pa_j\bigr).
\end{equation}
Consequently all of $u\pa_u$, $v\pa_v$, $u\,e_A$ can be written as linear combinations of $S$ and $v^{-1}\Kc_\lambda$ with bounded coefficients. For $\xi\le\frac12$, the rotations $r\,e_A$ appear in these vector fields only with a coefficient of the order of $\xi$. We let $S$ and $\Kc_\lambda$ act on tensor fields by differentiating the components in the standard coordinates one by one. We denote by $\sX$ one of the five fields $S$ and $v^{-1}\Kc_\lambda$ ($\lambda=0,1,2,3$). The factor $v^{-1}$ of $v^{-1}\Kc_\lambda$ is always applied outside the derivatives. For example, when $\sX=v^{-1}\Kc_\lambda$, $\pa\sX\phi$ stands for $v^{-1}\pa(\Kc_\lambda\phi)$, and $\Box_G\sX\phi$ for $v^{-1}\Box_G(\Kc_\lambda\phi)$. The reason for using these vector fields at the highest order is that in the next section the rotational derivatives of the fluid can be estimated only up to one order less than those of the metric, and can be estimated up to the same order only when they are multiplied by $\xi$.

\emph{The force of the fluid.} We raise the indices of the right-hand side of \eqref{II:eq:ricq} with $g$ and multiply by $2|\det g|$, obtaining
\begin{equation}\label{eq:Fdef}
\sfF^{\alpha\beta}:=2|\det g|\,g^{\alpha\mu}g^{\beta\nu}\bigl\{2q_\mu q_\nu-\tfrac12g(q,q)g_{\mu\nu}\bigr\}
\end{equation}
and we set $\sfF_J:=\cL^J\sfF$.

\subsection{The function describing the size, and the proposition on the metric}\label{subsec:mscale}
\emph{The function describing the size.} Let $N\ge24$ be an integer and $0<\mathsf a\le\frac1{16}$. Here $N$ is the order of the derivatives to be estimated. In Section~\ref{sec:conclusion} we take for $N$ the number $N_+=72$ of Section~\ref{subsec:constorder}, and in Section~\ref{sec:global} we take $N=24$. Let $\mathsf I\subset[1,\infty)$ be an interval, $0<\delta_*\le1$ and $C_\delta\ge1$, and consider positive continuous functions $\delta$ on $\mathsf I$ satisfying the following three conditions. For $v_0\in\mathsf I$ we set
\begin{equation}\label{eq:omega}
\omega_{v_0}(v):=\delta(v_0)^{-2}\Bigl\{\Bigl(\frac v{v_0}\Bigr)^{1/8}+\Bigl(\frac{v_0}v\Bigr)^{1/8}\Bigr\}^{-2}\qquad(v>0)
\end{equation}
(this is not to be confused with the position $\omega$ on the sphere).
\begin{enumerate}[label=(D\arabic*),nosep]
\item\label{it:dsize1} $\delta(v)\le\delta_*$, and $\int_{\mathsf I}\delta\,\frac{dv}v\le C_\delta\,\delta_*$.
\item\label{it:dsize2} If $v,v_0\in\mathsf I$, then $\delta(v)\le\delta(v_0)\max\bigl\{\frac v{v_0},\frac{v_0}v\bigr\}^{\mathsf a}$.
\item\label{it:dsize3} For all $v_0\in\mathsf I$, $\int_{\mathsf I}\omega_{v_0}\,\frac{dv}{v^2}\le C_\delta\,\delta_*^{-2}$.
\end{enumerate}
The quantity $\delta(v)$ represents the size of the deviation of the metric from $\eta$ on scales of the order of $v$. The second half of \ref{it:dsize1} expresses that the size of the deviation is small even when it is added up over all scales, and this is essential in what follows. Condition \ref{it:dsize2} expresses that the sizes on neighboring scales do not differ too much. Condition \ref{it:dsize3}, and parts (iv) and (v) of Lemma~\ref{lem:weight}, which rest on it, are used only in the next section. What we use in Section~\ref{sec:conclusion} is $\mathsf I=[1,\bar c]$ and
\begin{equation}\label{eq:delta}
\delta(v)=\kappa_1v^{-\mathsf a}+\eps_1\Bigl(\frac v{\bar c}\Bigr)^{\mathsf a},\qquad\delta_*=\kappa_1+\eps_1\le1,\qquad0<\eps_1\le\kappa_1.
\end{equation}
The first term represents the difference between the spherically symmetric comparison solution and flat spacetime, and the second term the influence of the distant perturbation. This function satisfies \ref{it:dsize1} to \ref{it:dsize3} with $C_\delta=\frac1{\mathsf a}$. Conditions \ref{it:dsize1} and \ref{it:dsize2} are seen at once. Condition \ref{it:dsize3} follows from $\omega_{v_0}(v)\le\delta(v)^{-2}\le\kappa_1^{-2}v^{2\mathsf a}$, which holds by part (ii) of the next lemma (whose proof uses only \ref{it:dsize2}), and from $\kappa_1\ge\frac12\delta_*$ and $\int_1^\infty v^{2\mathsf a-2}dv\le\frac87$. In Section~\ref{sec:global} we use a function which decays like a power of $v$.

\begin{lemma}\label{lem:weight}
Let $v_0\in\mathsf I$.
\begin{enumerate}[label=(\roman*),nosep]
\item $|v\,\omega_{v_0}'|\le\frac14\omega_{v_0}$ for all $v>0$.
\item $\omega_{v_0}(v)\le\delta(v)^{-2}$ for $v\in\mathsf I$, and $\int_{\mathsf I}\omega_{v_0}\,\delta^2\,\frac{dv}v\le16$.
\item If $\frac18v_0\le v\le8v_0$, then $\omega_{v_0}(v)\ge\frac15\delta(v_0)^{-2}$.
\item If $[1,2]\subset\mathsf I$, then $\delta(v)\ge(3\sqrt{C_\delta})^{-1}\delta_*\,v^{-\mathsf a}$ for $v\in\mathsf I$.
\item If $[\frac12v_1,v_1]\subset\mathsf I$, then $\omega_{v_0}(v_1)\,v_1^{-1}\le2C_\delta\,\delta_*^{-2}$.
\item If $c\in\mathsf I$ and $c\le v_0$, then $\omega_{v_0}(v)\le4\,\omega_c(v)$ for $0<v\le c$.
\end{enumerate}
\end{lemma}
\begin{proof}
Setting $y:=(v/v_0)^{1/8}$, we have $\omega_{v_0}(v)=\delta(v_0)^{-2}(y+y^{-1})^{-2}$. (i) This follows from $v\frac d{dv}\log\omega_{v_0}=-\frac14\cdot\frac{y-y^{-1}}{y+y^{-1}}$. (ii) From $(y+y^{-1})^{-2}\le\max\{\frac v{v_0},\frac{v_0}v\}^{-1/4}$ and \ref{it:dsize2} we get $\omega_{v_0}\delta^2\le\max\{\frac v{v_0},\frac{v_0}v\}^{2\mathsf a-1/4}$; since $2\mathsf a\le\frac18$, the right-hand side is at most 1, and its integral with respect to $\frac{dv}v$ is at most $2\int_1^\infty s^{-1/8}\frac{ds}s=16$. (iii) The square of $2^{3/8}+2^{-3/8}<2.07$ is smaller than 5. (iv) For $1\le v\le2$ we have $(2^{1/8}+2^{-1/8})^2<4.05$; hence, using \ref{it:dsize3} with $v_0=1$, we get $\frac1{4.05}\delta(1)^{-2}\cdot\frac12\le C_\delta\delta_*^{-2}$, that is, $\delta(1)\ge(3\sqrt{C_\delta})^{-1}\delta_*$. By \ref{it:dsize2}, $\delta(1)\le\delta(v)v^{\mathsf a}$. (v) By (i), $\omega_{v_0}(v)\ge2^{-1/4}\omega_{v_0}(v_1)$ for $\frac12v_1\le v\le v_1$. We use this in the left-hand side of \ref{it:dsize3} and note that $\int_{v_1/2}^{v_1}v^{-2}dv=v_1^{-1}$. (vi) Since $\frac14y^2\le(y+y^{-1})^{-2}\le y^2$ for $0<y\le1$, the quotient $\omega_{v_0}(v)/\omega_c(v)$ is at most $4\bigl(\frac{\delta(c)}{\delta(v_0)}\bigr)^2\bigl(\frac c{v_0}\bigr)^{1/4}$. By \ref{it:dsize2} and $2\mathsf a\le\frac18$, this is at most 4.
\end{proof}

\emph{Weighted integrals.} For a measurable set $\cD\subset\cD_c$, a positive continuous function $\omega$ of $v$ alone, and a function or tensor field $\phi$, we set
\begin{equation}\label{eq:Nc}
\begin{gathered}
\cB_\omega[\phi;\cD]:=\int_{\cD}\frac\omega{v^2}\bigl\{\xi^{-7/8}|\bar\pa\phi|^2+|\pa\phi|^2\bigr\}dx,\\
\cE_\omega(\cD):=\sum_{|J|\le N}\Bigl\{\cB_\omega[\sfH_J;\cD]+\cB_\omega[S\sfH_J;\cD]+\sum_{\lambda=0}^3\cB_{v^{-2}\omega}[\Kc_\lambda\sfH_J;\cD]\Bigr\},\\
\cN(c)^2:=\sup\bigl\{\cE_{\omega_{v_0}}(\cD_c):\ v_0\in\mathsf I\bigr\}
\end{gathered}
\end{equation}
(this has nothing to do with the set $\cN$ of normalized states of Part II). The weight $v^{-2}\omega$ compensates for the fact that the coefficients of $\Kc_\lambda$ are of the order of $v^2$ rather than of the order of $v$. The boundedness of $\cN(c)$ expresses that, for every scale $v_0$, the integrals of the squares of $v_0^{-1}\pa\sfH_J$ and the like over the range where $v$ is of the order of $v_0$ are bounded by a constant multiple of $\delta(v_0)^2$. The weights are chosen to decay like a power away from $v_0$ in order to handle the influence between neighboring scales within a single inequality.

In what follows $C$ denotes a constant which depends only on $N$, $\mathsf a$ and $C_\delta$; it may differ from place to place. It does not depend on $\delta_*$, $\mathsf I$, $c$ or the solution.

\emph{The proposition on the metric.} We write the components with respect to the frame $(du,dv,e^A)$ as $\sfH_J^{uu}=\sfH_J(du,du)$, $\sfH_J^{uA}=\sfH_J(du,e^A)$, and so on, and set $|\sfH_J|_-:=|\sfH_J^{uu}|+\sum_A|\sfH_J^{uA}|$.

\begin{proposition}\label{prop:metric}
There are $\delta_1>0$ and $C_1,C_2\ge1$ (depending only on $N$, $\mathsf a$, $C_\delta$) such that the following holds. Let $c\ge32$ and $\mathsf I\supset[1,c]$, let $\delta$ satisfy \ref{it:dsize1} to \ref{it:dsize3} on $\mathsf I$ with $\delta_*\le\delta_1$, and suppose that smooth $g$, $q$ on $\cD_c$ satisfy \eqref{II:eq:ricq}, \eqref{eq:wavegauge} and the following three conditions.
\begin{enumerate}[label=(M\arabic*),nosep]
\item\label{it:M1} (Values on the light cone) On $u=1$ we have $\sfH^{uu}=\sfH^{uA}=0$, and for $|J|\le N+1$
\begin{equation}\label{eq:M1}
|\sfH_J|\le\delta(v),\qquad|\bar\pa\sfH_J|\le\frac{\delta(v)}v,\qquad|\sfH_J|_-\le\frac{\delta(v)}v.
\end{equation}
\item\label{it:M2} (The force of the fluid) For all $v_0\in\mathsf I$,
\begin{equation}\label{eq:M2}
\sum_{|J|\le N}\int_{\cD_c}\omega_{v_0}\Bigl\{|\sfF_J|^2+|S\sfF_J|^2+v^{-2}\sum_\lambda|\Kc_\lambda\sfF_J|^2\Bigr\}dx\le1
\end{equation}
and for $|J|\le N-8$ and $\xi\le\frac12$,
\begin{equation}\label{eq:M2pt}
|\sfF_J|\le\delta_*u^{-1}v^{-2},\qquad|\sfF_J^{bc}|\le\delta_*u^{-1/2}v^{-5/2}\quad((b,c)\ne(v,v)).
\end{equation}
\item\label{it:M3} (Provisional bound) $\cN(c)\le2C_1$.
\end{enumerate}
Then $\cN(c)\le C_1$. Moreover, the following pointwise estimates hold on $\cD_c$ with $C=C_2$:
\begin{align}
&|\sfH_J|\le C\delta(v),&&|\pa\sfH_J|\le C\delta(v)(uv)^{-1/2}&&(|J|\le N-3),\label{eq:pw1}\\
&v|\bar\pa\sfH_J|\le C\delta(v),&&|\sfH_J|_-\le C\xi\delta(v)&&(|J|\le N-4),\label{eq:pw2}\\
&v|(\pa_u\sfH_J)^{bc}|\le C\delta_*\ \ ((b,c)\ne(v,v)),&&v|\pa_u\sfH_J|\le C\delta_*\xi^{-1/8}&&(|J|\le N-8).\label{eq:pw3}
\end{align}
The second inequality in \eqref{eq:pw2} and both inequalities in \eqref{eq:pw3} are estimates for $\xi\le\frac12$. Furthermore, for all $v_0\in\mathsf I$, with $\omega=\omega_{v_0}$,
\begin{align}
&\sum_{|J|\le N}\int_{\cD_c}\frac\omega{v^4}\Bigl\{|\sfH_J|^2+v^2|\bar\pa\sfH_J|^2+u^2|\pa\sfH_J|^2+v^4\cR[\sfH_J]^2\Bigr\}dx\le C_2,\label{eq:force0}\\
&\sum_{|J|\le N}\int_{\cD_c\cap\{\xi\le1/2\}}\frac\omega{v^4}\xi^{-2}\Bigl\{|\sfH_J|_-^2+\sum_{i<j}|\Omega_{ij}(\sfH_J^{uu})|^2\Bigr\}dx\le C_2.\label{eq:force1}
\end{align}
Here $\cR[\,\cdot\,]$ is the size of the second derivatives defined in \eqref{eq:Rdef}.
\end{proposition}
Condition \ref{it:M3} is a weakened form of the conclusion. This assumption is removed in the proof of Proposition~\ref{prop:inside} by a continuity argument in $c$. The bounds \eqref{eq:force0} and \eqref{eq:force1} are used in the next section.

For $\xi\ge\frac12$ we have $(uv)^{-1/2}\le\sqrt2/v$, so that \eqref{eq:pw1} gives $|\sfH_J|+v|\pa\sfH_J|\le C\delta(v)$ for all components. The right-hand side of \eqref{eq:pw3} involves not $\delta(v)$ but $\delta_*$, and for the $(v,v)$ component it allows growth as $\xi\to0$. Near the light cone, the product of $v$ and the derivative of the $(v,v)$ component with respect to $u$ may grow like $\log(1/\xi)$. A growth of this kind is a known feature of the Einstein equations in wave coordinates, which Lindblad and Rodnianski \cite{LR05,LR10} dealt with in the vacuum case. In what follows we use the fact that in every nonlinear term this quantity is paired only with quantities which have a margin in size.

The proof is carried out in Section~\ref{subsec:mproof}. In the subsections before that we prepare, in this order, the energy inequality (Section~\ref{subsec:menergy}), the structure of the nonlinear terms (Sections~\ref{subsec:mstructure} and~\ref{subsec:mtop}), integral inequalities (Section~\ref{subsec:mhardy}), pointwise estimates (Sections~\ref{subsec:mtrans} and~\ref{subsec:mpoint}), and estimates for the nonlinear terms (Section~\ref{subsec:mnl}).

\subsection{The energy inequality}\label{subsec:menergy}
\begin{lemma}\label{lem:Menergy}
There are numerical constants $\eps_\flat>0$ and $C$ such that the following holds. Let $c\ge32$, let $\cD\subset\cD_c$ be a closed set, and let $\phi$ be a smooth function on $\cD_c$ which vanishes outside $\cD$. Let $\omega$ be a positive $C^1$ function of $v$ alone satisfying $-\frac94\omega\le v\,\omega'\le\frac14\omega$. Suppose that the symmetric matrix $G=\eta^{-1}+\sfH$ on $\cD$, smooth up to the boundary, satisfies \eqref{eq:wavegauge}, $\sfH^{uu}=\sfH^{uA}=0$ on $u=1$, and
\begin{equation}\label{eq:Mass}
|\sfH|\le\eps_\flat,\qquad|\sfH^{uu}|\le\eps_\flat\xi,\qquad v|(\pa_t\sfH)^{uu}|\le\eps_\flat,\qquad v|\pa_t\sfH|\le\eps_\flat\xi^{-1/8}
\end{equation}
(the second and third conditions are considered only in the range $\xi\le\frac12$). Then
\begin{equation}\label{eq:Menergy}
\cB_\omega[\phi;\cD]\le C\Bigl\{\int_{\cD\cap\{u=1\}}\frac\omega v|\bar\pa\phi|^2r^2dv\,d\omega_0+\int_{\cD}\frac\omega v|\Box_G\phi||\pa\phi|\,dx\Bigr\}
\end{equation}
where $d\omega_0$ is the area element of the unit sphere.
\end{lemma}
We use this lemma with $\omega=\omega_{v_0}$ and with $\omega=v^{-2}\omega_{v_0}$. Both satisfy the condition by Lemma~\ref{lem:weight}(i). In this section we use it with $\cD=\cD_c$. The reason for allowing a smaller $\cD$ is that in Section~\ref{sec:global} the lemma is applied to functions $\phi$ multiplied by a cutoff function.
\begin{proof}
\emph{The weight.} We set $W:=v^{-1}\omega(v)(2-\xi^{1/8})$. Writing $W_u,W_v$ for the derivatives when $u,v$ are regarded as independent variables, we deduce from $-\frac94\omega\le v\omega'\le\frac14\omega$ that
\begin{equation}\label{eq:Wuv}
W_u=-\frac18\,\xi^{-7/8}\frac\omega{v^2},\qquad-7\,\frac\omega{v^2}\le W_v\le\frac\omega{v^2}\Bigl\{-\frac34(2-\xi^{1/8})+\frac18\xi^{1/8}\Bigr\}\le-\frac58\,\frac\omega{v^2}.
\end{equation}
The fact that $-W_u$ is large compared with $\omega/v^2$ as $\xi\to0$ is the reason why the quantity $|\bar\pa\phi|^2$ multiplied by $\xi^{-7/8}$ can be estimated. Including in the weight a function of the distance from the light cone in order to estimate spacetime integrals of the derivatives in directions along the light cone is a method also used in \cite[Section~6]{LR10}.

\emph{The energy flux and its divergence.} Let $\phi_\alpha:=\pa_\alpha\phi$, $\phi_t:=\pa_t\phi$ and $G(d\phi,d\phi):=G^{\alpha\beta}\phi_\alpha\phi_\beta$, and set
\[
\cJ^\alpha:=W\bigl\{G^{\alpha\beta}\phi_\beta\phi_t-\tfrac12\delta^\alpha_0G(d\phi,d\phi)\bigr\}.
\]
Outside $\cD$ we put $\cJ=0$. From $\pa_\alpha G^{\alpha\beta}=0$ we obtain
\begin{equation}\label{eq:divJ}
\pa_\alpha\cJ^\alpha=W\,\Box_G\phi\,\phi_t+\bigl\{G^{\alpha\beta}\phi_\beta\,\pa_\alpha W\,\phi_t-\tfrac12\pa_tW\,G(d\phi,d\phi)\bigr\}-\tfrac12W(\pa_tG^{\alpha\beta})\phi_\alpha\phi_\beta.
\end{equation}
We have $\pa_tW=W_u+W_v$, and when $G=\eta^{-1}$, the expression in braces is, by \eqref{eq:Wuv},
\[
-W_u\bigl\{2(\pa_v\phi)^2+\tfrac12|\nabla\!\!\!\!/\,\phi|^2\bigr\}-W_v\bigl\{2(\pa_u\phi)^2+\tfrac12|\nabla\!\!\!\!/\,\phi|^2\bigr\}\ge c_0\frac\omega{v^2}\bigl\{\xi^{-7/8}|\bar\pa\phi|^2+|\pa\phi|^2\bigr\}
\]
(here $|\nabla\!\!\!\!/\,\phi|^2=\sum_A(e_A\phi)^2$, and $c_0>0$ is a numerical constant).

\emph{The errors due to non-flatness.} Among the contributions from $\sfH$ to the expression in braces, those which are multiplied by $W_u$ are
\[
W_u\bigl\{\tfrac12\sfH^{uu}\phi_u^2+\sfH^{uu}\phi_u\phi_v+(\sfH^{uv}-\tfrac12\sfH^{vv})\phi_v^2+(\sfH^{uA}-\sfH^{vA})\phi_v\phi_A-\tfrac12\sfH^{AB}\phi_A\phi_B\bigr\}
\]
(here $\phi_u=\pa_u\phi$, and so on). Only $\sfH^{uu}$ multiplies $\phi_u^2$; hence, for $\xi\le\frac12$, the second condition in \eqref{eq:Mass} shows that this is at most $C\eps_\flat\frac\omega{v^2}\{\xi^{-7/8}|\bar\pa\phi|^2+|\pa\phi|^2\}$. For $\xi\ge\frac12$ we have $\xi^{-7/8}\le2$, so that the same upper bound follows from the first condition alone. The contributions multiplied by $W_v$ are at most $C\eps_\flat\frac\omega{v^2}|\pa\phi|^2$. The last term of \eqref{eq:divJ}, split for $\xi\le\frac12$ into the term containing $(\pa_t\sfH)^{uu}\phi_u^2$ and the terms containing $\phi_v$ or $\phi_A$, is at most
\[
C\eps_\flat\frac\omega{v^2}\bigl\{|\pa\phi|^2+\xi^{-1/8}|\bar\pa\phi||\pa\phi|\bigr\}\le C\eps_\flat\frac\omega{v^2}\bigl\{|\pa\phi|^2+\xi^{-1/4}|\bar\pa\phi|^2\bigr\}
\]
and for $\xi\ge\frac12$ it is at most $C\eps_\flat\frac\omega{v^2}|\pa\phi|^2$. Hence, if $\eps_\flat$ is small, the sum of all these is at most half of the lower bound obtained for $G=\eta^{-1}$.

\emph{The boundary terms.} We integrate \eqref{eq:divJ} over $\cD_c$. Neither the function $W$ nor the hypersurface $\{\varpi=c\}$ is smooth at $r=0$, but $W$ is Lipschitz continuous, and the hypersurface is the graph of a Lipschitz continuous function. Moreover, $\cJ$ is a quadratic expression in $d\phi$, so that it is Lipschitz continuous also across the boundary of $\cD$. Hence the divergence theorem can be used. The hypersurface $\{\varpi=c\}$ contributes $\cJ(d\varpi)=W\{G(d\varpi,d\phi)\phi_t-\frac12\varpi_tG(d\phi,d\phi)\}$. Since $\varpi_u=\frac1{16}\xi^{-1/2}$ and $1\le\varpi_v\le2$, we have $\eta^{-1}(d\varpi,d\varpi)=-4\varpi_u\varpi_v\le-\frac14\xi^{-1/2}$, and by \eqref{eq:Mass}, $G(d\varpi,d\varpi)<0$ if $\eps_\flat$ is small. That is, $d\varpi$ is a timelike covector with the same orientation as $dt$. Since $\pa_t$ is also timelike with respect to $G$, the standard property of the energy flux of a scalar field gives $\cJ(d\varpi)\le0$. On the hypersurface $\{u=1\}$, it follows from $\sfH^{uu}=\sfH^{uA}=0$ that
\[
\cJ(du)=W\bigl\{G^{uv}\phi_v^2-\tfrac12G^{vv}\phi_v^2-G^{vA}\phi_v\phi_A-\tfrac12G^{AB}\phi_A\phi_B\bigr\}
\]
which does not contain $\phi_u$. Since $\cD_c$ lies on the side $\{u\ge1\}$, the integral $\int_{\cD_c}\pa_\alpha\cJ^\alpha dx$ is the sum of a nonpositive term from $\{\varpi=c\}$ and a term whose absolute value is at most $C\int_{\{u=1\}}\frac\omega v|\bar\pa\phi|^2r^2dv\,d\omega_0$. From this, the lower bound for the term in braces, and $W\le2\omega/v$, we obtain \eqref{eq:Menergy}.
\end{proof}

\subsection{The commuted equations and the structure of the nonlinear terms}\label{subsec:mstructure}
The conclusion of this subsection is that among the quadratic nonlinear terms there is only one kind which can become large near the light cone, namely one which appears in the equation for the $(v,v)$ component (Lemma~\ref{lem:Mstructure}(ii)). This corresponds to the structure of the Einstein equations in wave coordinates known as the weak null condition \cite{LR05,LR10}.

When $G^{\alpha\beta}$ is taken as the unknown, the Einstein equations in wave coordinates can be written, on the basis of the Landau--Lifshitz form \cite[\S96]{LL}, as
\begin{equation}\label{eq:EEH}
\begin{gathered}
\Box_G\sfH^{\alpha\beta}=\cQ^{\alpha\beta}+\sfF^{\alpha\beta},\\
\begin{aligned}
\cQ^{\alpha\beta}={}&\pa_\mu\sfH^{\alpha\nu}\pa_\nu\sfH^{\beta\mu}+\tfrac12G^{\alpha\beta}G_{\lambda\mu}\pa_\rho\sfH^{\lambda\nu}\pa_\nu\sfH^{\mu\rho}-G^{\alpha\lambda}G_{\mu\nu}\pa_\rho\sfH^{\beta\nu}\pa_\lambda\sfH^{\mu\rho}\\
&-G^{\beta\lambda}G_{\mu\nu}\pa_\rho\sfH^{\alpha\nu}\pa_\lambda\sfH^{\mu\rho}+G_{\lambda\mu}G^{\nu\rho}\pa_\nu\sfH^{\alpha\lambda}\pa_\rho\sfH^{\beta\mu}\\
&+\tfrac18\bigl(2G^{\alpha\lambda}G^{\beta\mu}-G^{\alpha\beta}G^{\lambda\mu}\bigr)\bigl(2G_{\nu\rho}G_{\sigma\tau}-G_{\rho\sigma}G_{\nu\tau}\bigr)\pa_\lambda\sfH^{\nu\tau}\pa_\mu\sfH^{\rho\sigma}.
\end{aligned}
\end{gathered}
\end{equation}
Here $G_{\alpha\beta}$ is the inverse matrix of $G^{\alpha\beta}$. In the original formula $g^{\alpha\beta}$ and $g_{\alpha\beta}$ appear in equal numbers, so that they may be replaced by $G^{\alpha\beta}$ and $G_{\alpha\beta}$. Moreover, the trace of the right-hand side of \eqref{II:eq:ricq} vanishes, so that the term coming from the energy-momentum tensor is $\sfF^{\alpha\beta}$ of \eqref{eq:Fdef}.

Let $\phi$ be a symmetric tensor field of rank 2 with components $\phi^{\alpha\beta}$. We write its components with respect to the frame as $\phi^{uu}=\phi(du,du)$, $\phi^{uA}=\phi(du,e^A)$, and so on. By $\pa_\mu\phi$ we mean the tensor field obtained by differentiating the components in the standard coordinates one by one, and $(\pa_u\phi)^{bc}$ and the like are its components with respect to the frame. Since $du,dv,e^A$ of the frame are constant in the directions of $\pa_u,\pa_v$, we have $(\pa_u\phi)^{bc}=\pa_u(\phi^{bc})$ and $(\pa_v\phi)^{bc}=\pa_v(\phi^{bc})$. We set
\begin{equation}\label{eq:mnot}
\begin{gathered}
|\phi|_-:=|\phi^{uu}|+\sum_A|\phi^{uA}|,\qquad[\phi]_\flat:=|\bar\pa\phi|+\sum_{(b,c)\ne(v,v)}|(\pa_u\phi)^{bc}|,\\
|\bar\pa\phi|_-:=\sum_A|(\pa_v\phi)^{uA}|+|(\pa_v\phi)^{uu}|+\sum_A|(e_A\phi)^{uu}|.
\end{gathered}
\end{equation}
Here $|\bar\pa\phi|_-$ collects, among the derivatives along the light cone of the components entering $|\phi|_-$, those which carry one more factor of $\xi$. Since \eqref{eq:wavegauge} holds for $\sfH_J$ as well, in the frame it reads
\begin{equation}\label{eq:gaugeframe}
(\pa_u\sfH_J)^{ub}=-(\pa_v\sfH_J)^{vb}-\sum_A(e_A\sfH_J)^{Ab}.
\end{equation}
Consequently $(\pa_u\sfH_J)^{ub}$ is at most $C|\bar\pa\sfH_J|$ for every $b$.

\begin{lemma}\label{lem:Mstructure}
Suppose that $\sfH$ satisfies \eqref{eq:wavegauge} and \eqref{eq:EEH}.
\begin{enumerate}[label=(\roman*),nosep]
\item There are constants $c^J_{J'}$, $c^J_{J_1J_2}$ such that
\begin{equation}\label{eq:EEJ}
\Box_G\sfH_J=\sum_{|J'|\le|J|}c^J_{J'}\cL^{J'}(\cQ+\sfF)+\sum_{\substack{|J_1|+|J_2|\le|J|\\|J_2|<|J|}}c^J_{J_1J_2}\,\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu\sfH_{J_2}.
\end{equation}
\item There is a numerical constant $\eps_\flat>0$ such that, if $|\sfH_{J'}|\le\eps_\flat$ for $|J'|\le|J|/2$, then for $\xi\le\frac12$
\begin{equation}\label{eq:Qall}
|\cL^J\cQ|\le C\sum(1+|\sfH_{J_4}|)\bigl\{|\bar\pa\sfH_{J_1}||\pa\sfH_{J_2}|+[\sfH_{J_1}]_\flat[\sfH_{J_2}]_\flat+|\sfH_{J_3}|_-|\pa\sfH_{J_1}||\pa\sfH_{J_2}|\bigr\}.
\end{equation}
The sum runs over $|J_1|+|J_2|+|J_3|+|J_4|\le|J|$. If $|\sfH_{J'}|\le\eps_\flat$ for all $|J'|\le|J|$, then for $(b,c)\ne(v,v)$ and $\xi\le\frac12$
\begin{equation}\label{eq:Qbc}
|(\cL^J\cQ)^{bc}|\le C\sum\bigl\{|\bar\pa\sfH_{J_1}|[\sfH_{J_2}]_\flat+|\bar\pa\sfH_{J_1}|_-|\pa\sfH_{J_2}|+|\sfH_{J_3}|_-|\pa\sfH_{J_1}||\pa\sfH_{J_2}|\bigr\}.
\end{equation}
For $\xi\ge\frac12$, if $|\sfH_{J'}|\le\eps_\flat$ for $|J'|\le|J|/2$, then $|\cL^J\cQ|\le C\sum(1+|\sfH_{J_4}|)|\pa\sfH_{J_1}||\pa\sfH_{J_2}|$. The constants $C$ here depend only on $|J|$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} We have $\cL_ZG=\cL_Z\sfH+c_Z\eta^{-1}$, where $c_{\Omega}=0$ and $c_S=-2$. Since $\cL_Z$ commutes with $\pa$ and satisfies the product rule,
\[
\cL_Z\bigl(G^{\mu\nu}\pa_\mu\pa_\nu\phi\bigr)=G^{\mu\nu}\pa_\mu\pa_\nu\cL_Z\phi+c_ZG^{\mu\nu}\pa_\mu\pa_\nu\phi+(\cL_Z\sfH-c_Z\sfH)^{\mu\nu}\pa_\mu\pa_\nu\phi.
\]
Using this in an induction on $|J|$, we obtain \eqref{eq:EEJ}.

\emph{(ii) The series of contracted products.} The term $\cQ$ is a sum of contractions of products of $G^{\alpha\beta}$, $G_{\alpha\beta}$ and $\pa\sfH$. Setting $G^{\alpha\beta}=\eta^{\alpha\beta}+\sfH^{\alpha\beta}$ and expanding $G_{\alpha\beta}$ into a power series in $\sfH$, we see that $\cQ$ is a convergent series of contractions of products of $\eta^{\alpha\beta}$, $\eta_{\alpha\beta}$, a number of factors $\sfH$, and two factors $\pa\sfH$. Even after applying $\cL_Z$, since $\cL_Z\eta$ is a constant multiple of $\eta$, the term $\cL^J\cQ$ is a series of contractions of products of $\eta$, a number of factors $\sfH_{J'}$, and two factors $\pa\sfH_{J''}$, in which the sum of the lengths of the multi-indices is at most $|J|$. At most one multi-index has length exceeding $|J|/2$, so that the other factors without derivatives are at most $\eps_\flat$. The estimate for $\xi\ge\frac12$ is obtained by bounding each term of the series by the product of the sizes of its factors. In what follows let $\xi\le\frac12$.

\emph{Counting boost weights.} To the elements of the frame we assign integers, called boost weights (they have nothing to do with the weight $\omega$ of the energy): $+1$ to $\pa_u$ and $dv$, $-1$ to $\pa_v$ and $du$, and 0 to $e_A$ and $e^A$. The only nonzero components of $\eta$ and $\eta^{-1}$ are those whose boost weights add up to zero. Hence, in a product appearing in the $(b,c)$ component of $\cL^J\cQ$, the sum of the boost weights of the components of the factors is equal to the sum of the boost weights of $b$ and $c$, which is 2 if $(b,c)=(v,v)$ and at most 1 otherwise. Here the boost weights of the components of $\sfH_{J'}$ are negative for $\sfH^{uu}$, $\sfH^{uA}$ and nonnegative for the others. By \eqref{eq:gaugeframe}, the only components of $\pa\sfH_{J''}$ which cannot be bounded by $|\bar\pa\sfH_{J''}|$ are $(\pa_u\sfH)^{AB}$, $(\pa_u\sfH)^{vA}$ and $(\pa_u\sfH)^{vv}$, whose boost weights are 1, 2 and 3, respectively.

\emph{Case distinction.} If there is a factor entering $|\sfH_{J_3}|_-$, the product is bounded by the last term of \eqref{eq:Qall}, \eqref{eq:Qbc}. If there is none, the factors without derivatives have nonnegative boost weight, so that the sum of the boost weights of the two factors $\pa\sfH$ is at most 2 for the $(v,v)$ component and at most 1 for the others.

For the $(v,v)$ component, the case where neither of the two can be bounded by $|\bar\pa\sfH_{J''}|$ occurs only when both are of the form $(\pa_u\sfH)^{AB}$, and then the product is bounded by $[\,\cdot\,]_\flat[\,\cdot\,]_\flat$.

For the components other than $(v,v)$, at least one of the two can be bounded by $|\bar\pa\sfH_{J''}|$. If the other one is not $(\pa_u\sfH)^{vv}$, the product is bounded by the first term of \eqref{eq:Qbc}. If it is $(\pa_u\sfH)^{vv}$, then the boost weight of the former is at most $-2$. No derivative with respect to $\pa_u$ has boost weight $-2$ or less, and the only derivatives with respect to $\pa_v$, $e_A$ whose boost weight is $-2$ or less are those which enter $|\bar\pa\sfH_{J''}|_-$. Hence the product is bounded by the second term of \eqref{eq:Qbc}.
\end{proof}

The next estimates are obtained by examining how $\cL_Z$ mixes the components with respect to the frame.
\begin{lemma}\label{lem:Mframe}
Let $\phi$ be a smooth symmetric tensor field of rank 2. For $\xi\le\frac12$ and for each component $(b,c)$,
\begin{equation}\label{eq:framegain}
\begin{gathered}
u|(\pa_u\pa_u\phi)^{bc}|+v|(\pa_v\pa_u\phi)^{bc}|\le C\sum_{|J|\le1}|(\pa_u\cL^J\phi)^{bc}|,\\
|\bar\pa\phi|_-\le\frac Cv\sum_{|J|\le1}|\cL^J\phi|_-.
\end{gathered}
\end{equation}
The second derivatives in the standard coordinates, contracted with the frame, satisfy, for each component of $\phi$ in the standard coordinates,
\begin{equation}\label{eq:hessframe}
\begin{gathered}
\pa^2_{uA}\phi=e_A(\pa_u\phi)+\tfrac1{2r}e_A\phi,\qquad\pa^2_{vA}\phi=e_A(\pa_v\phi)-\tfrac1{2r}e_A\phi,\\
\pa^2_{AB}\phi=(\nabla\!\!\!\!/^2\phi)_{AB}+\tfrac1r\delta_{AB}(\pa_v\phi-\pa_u\phi).
\end{gathered}
\end{equation}
Here $\nabla\!\!\!\!/$ is the covariant derivative for the metric of the sphere of radius $r$.
\end{lemma}
\begin{proof}
We fix a point, regard $\omega$ at that point as a constant, and set $B:=\omega^i\Omega_{0i}$. The field $B$ is the generator of the Lorentz transformations in the direction of $\omega$, and $\cL_B$ and $\cL_S$ merely multiply each of $du,dv,e^A$ at that point by a constant (in this computation $du,dv,e^A$ are regarded as one-forms with constant coefficients in the standard coordinates). By the first two formulas in \eqref{eq:nullZ}, at that point $2u\,\pa_u\psi$ and $2v\,\pa_v\psi$ are the sums of $\cL_S\psi\mp\cL_B\psi$ and constant multiples of $\psi$ taken component by component ($\psi$ may be a tensor with any number of indices). Taking $\psi=\pa\phi$, contracting the derivative index with $\pa_u$ and using $\cL_Z\pa\phi=\pa\cL_Z\phi$, we obtain the first estimate in \eqref{eq:framegain}. Taking $\psi=\phi$, we see that $(\pa_v\phi)^{uA}$ and $(\pa_v\phi)^{uu}$ are bounded by the right-hand side of the second estimate.

For $(e_A\phi)^{uu}$, we take a linear combination $R$ of the rotations $\Omega_{ij}$ such that $R=re_A$ at that point. Since $\cL_Rdu=0$, we have $(\cL_R\phi)^{uu}=R(\phi^{uu})$, and from $du=dt-\omega_idx^i$ we obtain $e_A(\phi^{uu})=(e_A\phi)^{uu}-\frac2r\phi^{uA}$. Since $r\ge\frac v4$, the second estimate follows. The formulas \eqref{eq:hessframe} follow from $e_A(\omega^i)=\frac1re_A^i$.
\end{proof}

\subsection{The derivatives used at the highest order}\label{subsec:mtop}
At the highest order we use $S$ and $\Kc_\lambda$. As stated in Section~\ref{subsec:msetup}, this is because the derivatives in these directions are the only ones for which the fluid can be estimated at the highest order in the next section. In this subsection we examine these derivatives applied to the equations and to the nonlinear terms.

By \eqref{eq:Knull}, at each point and for every covector $\psi_\mu$,
\begin{equation}\label{eq:Xspan}
|u\,\psi_u|+|v\,\psi_v|+\sum_A|u\,\psi_A|\le C\sum_\sX|\sX^\mu\psi_\mu|\le C'\Bigl\{|u\,\psi_u|+|v\,\psi_v|+\sum_A|u\,\psi_A|\Bigr\}.
\end{equation}
Accordingly we define the size of the second derivatives, for $\xi\le\frac12$, by
\begin{equation}\label{eq:Rdef}
\cR[\phi]:=\xi|\pa^2_{uu}\phi|+\xi\sum_A|\pa^2_{uA}\phi|+|\pa^2_{uv}\phi|+|\pa^2_{vv}\phi|+\sum_A|\pa^2_{vA}\phi|+|\nabla\!\!\!\!/^2\phi|+\frac1v|\pa\phi|
\end{equation}
and for $\xi>\frac12$ we let it be the sum of the sizes of all second derivatives in the standard coordinates and $\frac1v|\pa\phi|$. By \eqref{eq:hessframe}, for $\xi\le\frac12$ the quantity $\pa^2_{AB}\phi$ is also bounded by $C\cR[\phi]$. Hence, for a symmetric tensor $\sfK$ of rank 2 and $\xi\le\frac12$,
\begin{equation}\label{eq:KR}
|\sfK^{\mu\nu}\pa_\mu\pa_\nu\phi|\le C\bigl\{\xi^{-1}|\sfK|_-+|\sfK|\bigr\}\cR[\phi].
\end{equation}

\emph{Relation with the Lie derivative.} Set $\Omega_{\mu\lambda}:=x_\mu\pa_\lambda-x_\lambda\pa_\mu$ (since $x_0=-t$, the one with $\mu=0$, $\lambda=i$ is $-1$ times $\Omega_{0i}$ of Section~\ref{subsec:msetup}). Since $\Kc_\lambda=x_\lambda S-x^\mu\Omega_{\mu\lambda}$, the field $\sX$ is a linear combination $\sX=\sum_Zc_ZZ$ with coefficients which are functions $c_Z$ satisfying $|c_Z|\le C$. We set
\begin{equation}\label{eq:cZ}
\sfC_\mu{}^\alpha:=\sum_Zc_Z\,\pa_\mu Z^\alpha=
\begin{cases}\delta_\mu^\alpha&(\sX=S),\\ v^{-1}\{\eta_{\lambda\mu}x^\alpha+x_\lambda\delta^\alpha_\mu-x_\mu\delta^\alpha_\lambda\}&(\sX=v^{-1}\Kc_\lambda)\end{cases}.
\end{equation}
Since the components of $Z$ are linear functions, the relation between $\sX$ acting on the components in the standard coordinates and the Lie derivative is, for tensor fields $T^\alpha$, $\psi_\mu$,
\begin{equation}\label{eq:XLie}
\sX T^\alpha=\sum_Zc_Z(\cL_ZT)^\alpha+\sfC_\gamma{}^\alpha T^\gamma,\qquad\sX\psi_\mu=\sum_Zc_Z(\cL_Z\psi)_\mu-\sfC_\mu{}^\alpha\psi_\alpha
\end{equation}
and similarly when there are more indices. From $x_\mu dx^\mu=-\frac12v\,du-\frac12u\,dv$ and $x^\alpha\pa_\alpha=u\pa_u+v\pa_v$, the components with respect to the frame satisfy, for $\xi\le\frac12$,
\begin{equation}\label{eq:Msize}
|\sfC_v{}^u|+\sum_A\bigl\{|\sfC_v{}^A|+|\sfC_A{}^u|\bigr\}\le C\xi,\qquad\text{and the other components are at most }C.
\end{equation}
That is, the coefficients which mix components that may become large into other components carry a factor of $\xi$.

\begin{lemma}\label{lem:MXid}
Let $\phi$ be a smooth function.
\begin{enumerate}[label=(\roman*),nosep]
\item If $G=\eta^{-1}+\sfH$ satisfies \eqref{eq:wavegauge}, then
\begin{equation}\label{eq:BoxX}
\begin{aligned}
\Box_G(S\phi)&=S\,\Box_G\phi+2\Box_G\phi-(\cL_S\sfH+2\sfH)^{\mu\nu}\pa_\mu\pa_\nu\phi,\\
\Box_G(\Kc_\lambda\phi)&=\Kc_\lambda\Box_G\phi+4x_\lambda\Box_G\phi-(\cL_{\Kc_\lambda}\sfH+4x_\lambda\sfH)^{\mu\nu}\pa_\mu\pa_\nu\phi+G^{\mu\nu}(\pa_\mu\pa_\nu\Kc_\lambda^\alpha)\pa_\alpha\phi.
\end{aligned}
\end{equation}
Here $\pa_\mu\pa_\nu\Kc^\alpha_\lambda$ is constant, and $\eta^{\mu\nu}\pa_\mu\pa_\nu\Kc_\lambda^\alpha=-4\delta^\alpha_\lambda$.
\item $T_\mu:=\sX(\pa_\mu\phi)$ satisfies
\begin{equation}\label{eq:dX}
\begin{aligned}
|T|&\le C\bigl\{|\pa\sX\phi|+|\pa\phi|\bigr\},\\
|T_v|+\sum_A|T_A|&\le C\bigl\{|\bar\pa\sX\phi|+|\bar\pa\phi|+\xi|\pa\phi|\bigr\}.
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For a vector field $X$ we have in general $\Box_G(X\phi)=X\Box_G\phi-(\cL_XG)^{\mu\nu}\pa_\mu\pa_\nu\phi+G^{\mu\nu}(\pa_\mu\pa_\nu X^\alpha)\pa_\alpha\phi$. The formulas follow from $\cL_S\eta^{-1}=-2\eta^{-1}$, $\cL_{\Kc_\lambda}\eta^{-1}=-4x_\lambda\eta^{-1}$ and $\eta^{-1}=G-\sfH$. Moreover, $\pa_\mu\pa_\nu\Kc_\lambda^\alpha=2\eta_{\lambda\mu}\delta^\alpha_\nu+2\eta_{\lambda\nu}\delta^\alpha_\mu-2\eta_{\mu\nu}\delta^\alpha_\lambda$.

(ii) This follows from $\pa_\mu(S\phi)=S\pa_\mu\phi+\pa_\mu\phi$ and
\begin{equation}\label{eq:dK}
\pa_\mu(\Kc_\lambda\phi)=\Kc_\lambda\pa_\mu\phi+2\eta_{\lambda\mu}S\phi+2x_\lambda\pa_\mu\phi-2x_\mu\pa_\lambda\phi.
\end{equation}
Note that $v^{-1}|S\phi|\le|\bar\pa\phi|+\xi|\pa\phi|$, and that the contractions of $x_\mu$ with $\pa_v$ and $e_A$ are $-\frac u2$ and 0.
\end{proof}

\begin{lemma}\label{lem:MXstructure}
Suppose that $\sfH$ satisfies \eqref{eq:wavegauge}. In (i) to (iii) below, $C$ depends only on $|J|$, $|J_1|$, $|J_2|$.
\begin{enumerate}[label=(\roman*),nosep]
\item $T_\mu{}^{\alpha\beta}:=\sX(\pa_\mu\sfH_J^{\alpha\beta})$ satisfies $T_\mu{}^{\mu\beta}=0$.
\item For $\xi\le\frac12$,
\begin{gather}
|(\pa_u\sX\sfH_J)^{uu}|+\sum_A|(\pa_u\sX\sfH_J)^{uA}|\le C\bigl\{|\bar\pa\sX\sfH_J|+|\bar\pa\sfH_J|+\xi|\pa\sfH_J|\bigr\},\label{eq:Xgauge}\\
|\sX\sfH_J|_-+|\cL_S\sfH_J|_-+\frac1v|\cL_{\Kc_\lambda}\sfH_J|_-\le C\sum_{|J'|\le1}|\cL^{J'}\sfH_J|_-+C\xi|\sfH_J|.\label{eq:Xminus}
\end{gather}
\item For $\xi\le\frac12$,
\begin{equation}\label{eq:XHdd}
\bigl|\sX\bigl(\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu\sfH_{J_2}\bigr)\bigr|\le C\sum_{\sfK\in\{\sfH_{J_1},\,\sX\sfH_{J_1}\}}\bigl(\xi^{-1}|\sfK|_-+|\sfK|\bigr)\sum_{|J'|\le1}\cR[\cL^{J'}\sfH_{J_2}].
\end{equation}
For $\xi>\frac12$, the same inequality holds with $\xi^{-1}|\sfK|_-$ removed from the right-hand side.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} Since \eqref{eq:wavegauge} holds for $\sfH_J$, it suffices to differentiate it component by component.

\emph{(ii)} When $\sX=S$, we have $\pa_\mu(S\sfH_J)^{\mu\beta}=0$, so that \eqref{eq:Xgauge} follows by the same computation as \eqref{eq:gaugeframe}. Let $\sX=v^{-1}\Kc_\lambda$. Using \eqref{eq:dK} with $\phi=\sfH_J^{\mu\beta}$ and contracting over $\mu$, we obtain from (i)
\[
\pa_\mu(\Kc_\lambda\sfH_J)^{\mu\beta}=2\eta_{\lambda\mu}S\sfH_J^{\mu\beta}-2x_\mu\pa_\lambda\sfH_J^{\mu\beta}.
\]
We contract $\beta$ with $du$ or $e^A$ and write the sum over $\mu$ in the frame; then $(\pa_u\Kc_\lambda\sfH_J)^{u\beta}$ is expressed through $(\pa_v\Kc_\lambda\sfH_J)^{v\beta}$, $(e_B\Kc_\lambda\sfH_J)^{B\beta}$ and the right-hand side. The first term on the right-hand side is at most $C\{u|\pa\sfH_J|+v|\bar\pa\sfH_J|\}$. The second term is $v(\pa_\lambda\sfH_J)^{u\beta}+u(\pa_\lambda\sfH_J)^{v\beta}$, and since $(\pa_u\sfH_J)^{u\beta}$ is expressed by \eqref{eq:gaugeframe}, it has the same upper bound as the first term. Multiplying by $v^{-1}$, we obtain \eqref{eq:Xgauge}.

The estimate \eqref{eq:Xminus} for $\sX\sfH_J$ follows from \eqref{eq:XLie} and \eqref{eq:Msize}: in $\sfC_\gamma{}^u\sfH_J^{\gamma\beta}$ and $\sfC_\gamma{}^A\sfH_J^{\gamma u}$, the components of $\sfH_J$ other than the $(u,u)$ and $(u,A)$ components carry coefficients of the order of $\xi$. The difference between $\cL_{\Kc_\lambda}\sfH_J$ and $\Kc_\lambda\sfH_J$ is, by $\pa_\gamma\Kc_\lambda^\alpha=2\eta_{\lambda\gamma}x^\alpha+2x_\lambda\delta^\alpha_\gamma-2x_\gamma\delta^\alpha_\lambda$, an expression of the same form with $2v\,\sfC$.

\emph{(iii)} The term in which $\sX$ falls on $\sfH_{J_1}$ is estimated by \eqref{eq:KR}. As for the term in which $\sX$ falls on $\pa_\mu\pa_\nu\sfH_{J_2}$, let $\psi$ be one of the components of $\sfH_{J_2}$ in the standard coordinates; then by \eqref{eq:XLie},
\[
\sX\pa_\mu\pa_\nu\psi=\sum_Zc_Z\,\pa_\mu\pa_\nu(Z\psi)-\sfC_\mu{}^\alpha\pa_\alpha\pa_\nu\psi-\sfC_\nu{}^\alpha\pa_\alpha\pa_\mu\psi.
\]
By \eqref{eq:Msize}, the contractions of the right-hand side in $(\mu,\nu)$ with $(u,u)$ and $(u,A)$ are at most $C\xi^{-1}\cR$. In the contraction with $(u,v)$, the quantities $\pa^2_{uu}\psi$, $\pa^2_{uA}\psi$ are multiplied by $\sfC_v{}^u$, $\sfC_v{}^A$, and in the contractions with $(v,A)$ and $(A,B)$ the quantity $\pa^2_{uA}\psi$ is multiplied by $\sfC_v{}^u$, $\sfC_A{}^u$, while neither $\pa^2_{uu}\psi$ nor $\pa^2_{uA}\psi$ appears in the contraction with $(v,v)$; hence all of these are at most $C\cR$. The difference between $Z\psi$ and the components of $\cL_Z\sfH_{J_2}$ is a linear combination, with constant coefficients, of the components of $\sfH_{J_2}$. For $\xi>\frac12$, the quantity $\cR$ contains all second derivatives, so that there is no need to distinguish the components.
\end{proof}

\subsection{Hardy- and Sobolev-type inequalities and estimates for second derivatives}\label{subsec:mhardy}
The three inequalities of this subsection do not use the equations for the metric. Each of them holds with constants which do not depend on $c$ or on the weight.

\begin{lemma}\label{lem:Mhardy}
Let $c\ge32$, and let $\omega$ be a positive continuous function of $v$ alone. Let $\phi$ be a bounded measurable function on $\cD_c\cap\{r>0\}$ which, for each fixed $v$ and each fixed position $\omega_0\in\Sph^2$ on the sphere, is Lipschitz continuous in $u$. For $0<a\le1$ and $0\le b\le\frac12$,
\begin{align}
\int_{\cD_c}\frac\omega{v^4}\xi^{a-1}|\phi|^2dx&\le C_a\Bigl\{\int_{\{u=1\}\cap\cD_c}\frac\omega v|\phi|^2dv\,d\omega_0+\int_{\cD_c}\frac\omega{v^2}|\pa_u\phi|^2dx\Bigr\},\label{eq:H1}\\
\int_{\cD_c\cap\{\xi\le1/2\}}\frac\omega{v^2u^2}\xi^{-b}|\phi|^2dx&\le C\Bigl\{\int_{\{u=1\}\cap\cD_c}\omega\,v^b|\phi|^2dv\,d\omega_0+\int_{\cD_c\cap\{\xi\le1/2\}}\frac\omega{v^2}\xi^{-b}|\pa_u\phi|^2dx\Bigr\}.\label{eq:H2}
\end{align}
Here $C$ is a numerical constant and $C_a$ is a constant depending only on $a$.
\end{lemma}
\begin{proof}
We have $dx=\frac12r^2du\,dv\,d\omega_0$. For fixed $v$ and $\omega_0$, the range of $u$ within $\cD_c$ is $1\le u\le u_+$ for some $u_+\le v$. For $1<u_*\le u_+$ and a positive, continuous and integrable function $p$ on $[1,u_*)$, set $P(u):=\int_u^{u_*}p\,du'$. Integration by parts and the Schwarz inequality give
\[
\int_1^{u_*}p\,|\phi|^2du\le2P(1)\,|\phi|^2\big|_{u=1}+4\int_1^{u_*}\frac{P^2}p|\pa_u\phi|^2du.
\]

To show \eqref{eq:H1}, we take $u_*=u_+$ and $p=\xi^{a-1}r^2$. Since $r=\frac12(v-u)$, for $u\le\frac v2$ we have $P\le C_av^3$ and $p\ge\frac1{16}\xi^{a-1}v^2$, while for $u\ge\frac v2$ we have $P\le C(v-u)^3$ and $p\ge\frac14(v-u)^2$. Hence $P^2/p\le C_av^2r^2$ in both cases, and it suffices to multiply by $\omega v^{-4}$ and integrate in $v,\omega_0$.

To show \eqref{eq:H2}, we take $u_*=\min\{u_+,\frac v2\}$ and $p=\xi^{-b}u^{-2}r^2$ (for $v\le2$, the part $\xi\le\frac12$ does not contribute to the integral). Since $P\le Cv^{2+b}u^{-1-b}$, we have $P^2/p\le C\xi^{-b}r^2$. It suffices to multiply by $\omega v^{-2}$ and integrate.
\end{proof}

\begin{lemma}\label{lem:Mhess}
There are numerical constants $\eps_\flat>0$ and $C$ such that the following holds. Let $\cD\subset\cD_c$ be a measurable set determined by the range of $(u,v)$ alone (and hence invariant under rotations), and let $\omega$ be a positive continuous function of $v$ alone. If $G=\eta^{-1}+\sfH$ satisfies \eqref{eq:wavegauge} and $|\sfH|\le\eps_\flat$ on $\cD$, and $|\sfH|_-\le\eps_\flat\xi$ for $\xi\le\frac12$, then for every function $\phi$ which is smooth in a neighborhood of the closure of $\cD$,
\begin{equation}\label{eq:Mhess}
\int_{\cD}\omega\,\cR[\phi]^2dx\le C\Bigl\{\cB_\omega[\phi;\cD]+\cB_\omega[S\phi;\cD]+\sum_\lambda\cB_{v^{-2}\omega}[\Kc_\lambda\phi;\cD]+\int_{\cD}\omega|\Box_G\phi|^2dx\Bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Derivatives other than the second derivatives along the spheres.} By the first inequality in \eqref{eq:dX}, $|\sX\pa_\mu\phi|\le C\{|\pa\sX\phi|+|\pa\phi|\}$ for every $\mu$ of the standard coordinates. If this right-hand side is divided by $v$, squared, multiplied by $\omega$ and integrated, the result is contained in the right-hand side of \eqref{eq:Mhess}.

For $\xi\ge\frac12$, \eqref{eq:Knull} shows that $v\pa_\nu$ is a linear combination of $S$ and $v^{-1}\Kc_\lambda$ with bounded coefficients. Hence $v|\pa\pa\phi|\le C\sum_\sX|\sX\pa\phi|$, and $\cR[\phi]$ is estimated in this range.

For $\xi\le\frac12$, we use \eqref{eq:Xspan} with $\psi_\nu=\pa_\nu\pa_\mu\phi$. Contracting $\mu$ with $\pa_u$, we see that $u|\pa^2_{uu}\phi|+v|\pa^2_{uv}\phi|+u\sum_A|\pa^2_{uA}\phi|$ is at most $C\sum_\sX|\sX\pa\phi|$, and, contracting with $\pa_v$ and $e_A$, that $v|\pa^2_{vv}\phi|$ and $v|\pa^2_{vA}\phi|$ have the same upper bound. Dividing by $v$, we obtain estimates for the terms of $\cR[\phi]$ other than $\nabla\!\!\!\!/^2\phi$.

\emph{The second derivatives along the spheres.} Let $\xi\le\frac12$. We use the wave equation. We have $\Box_\eta\phi=-4\pa^2_{uv}\phi+\frac2r(\pa_v\phi-\pa_u\phi)+\Delta\!\!\!\!/\,\phi$ and $r\ge\frac v4$, so that \eqref{eq:hessframe} and the assumptions on $\sfH$ give
\begin{align*}
|\Delta\!\!\!\!/\,\phi|&\le|\Box_G\phi|+|\sfH^{\mu\nu}\pa_\mu\pa_\nu\phi|+4|\pa^2_{uv}\phi|+\frac Cv|\pa\phi|\\
&\le|\Box_G\phi|+C\Bigl\{\xi|\pa^2_{uu}\phi|+\xi\sum_A|\pa^2_{uA}\phi|+|\pa^2_{uv}\phi|+|\pa^2_{vv}\phi|+\sum_A|\pa^2_{vA}\phi|+\frac1v|\pa\phi|\Bigr\}+C\eps_\flat|\nabla\!\!\!\!/^2\phi|.
\end{align*}
A sphere of radius $r$ for fixed $u,v$ is either contained in $\cD$ or disjoint from $\cD$. On the spheres, integration by parts and the positivity of the Gauss curvature give $\int|\nabla\!\!\!\!/^2\phi|^2\le\int|\Delta\!\!\!\!/\,\phi|^2$. We square the inequality above, multiply by $\omega$, integrate, and absorb the last term by taking $\eps_\flat$ small.
\end{proof}

\begin{lemma}\label{lem:Msob}
Let $c\ge32$, and let $t_0,u_0,v_0$ be the values of $t,u,v$ at $x_0\in\cD_c$. For every function $\phi$ which is smooth in a neighborhood of
\[
\cD(x_0):=\cD_c\cap\bigl\{\tfrac18v_0\le v\le8v_0,\ t\ge\tfrac35t_0\bigr\}
\]
we have
\begin{equation}\label{eq:sob}
|\phi(x_0)|^2\le\frac C{u_0v_0^3}\sum_{|J|\le3}\int_{\cD(x_0)}|Z^J\phi|^2dx
\end{equation}
where $C$ is a numerical constant.
\end{lemma}
\begin{proof}
By the four-dimensional Sobolev inequality, the square of the value of a function at the vertex of a cone of given height and opening angle is bounded by a constant times the sum of the integrals over the cone of the squares of its derivatives of order at most 3. Accordingly, in coordinates adapted to $x_0$, we take a cone with vertex $x_0$, contained in $\cD(x_0)$, whose height and opening angle do not depend on $x_0$ or $c$.

\emph{Near the light cone.} When $u_0\le\frac14v_0$, we take $(\log u,\log v,\omega)$ as coordinates. Where the distance from $x_0$ is at most $\frac12$, we have $\xi\le\frac14e^{\sqrt2/2}<0.51$, so that $r\ge\frac15v$, and also $v\ge e^{-1/2}v_0$, $v\le e^{1/2}v_0$, $t\ge e^{-1/2}t_0>\frac35t_0$. The boundaries of $\cD_c$ are $\log u=0$ and $\log\varpi=\log c$. The partial derivative of $\log\varpi=\log v+\log(1+\frac18\xi^{1/2})$ with respect to $\log u$ lies between 0 and $\frac1{16}$, and that with respect to $\log v$ is at least $\frac{15}{16}$. Hence, if we take a cone with a small opening angle whose axis is the direction in which $\log u$ increases and $\log v$ decreases by the same amount, it lies within $\cD_c$. In these coordinates, $dx$ is of the order of the product of $u_0v_0^3$ and $d(\log u)\,d(\log v)\,d\omega$. By \eqref{eq:nullZ}, the fields $u\pa_u$, $v\pa_v$, $\Omega_{ij}$ are linear combinations of the $Z$ with coefficients whose derivatives are bounded; hence the derivatives of order at most 3 in these coordinates are bounded by a constant times $\sum_{|J|\le3}|Z^J\phi|$.

\emph{Away from the light cone.} When $u_0\ge\frac14v_0$, we take $x/v_0$ as coordinates. Where the distance from $x_0/v_0$ is at most $\frac1{16}$, we have $u\ge\frac18v$, $\frac9{10}v_0\le v\le\frac{11}{10}v_0$, $t\ge\frac9{10}t_0$. For $u\ge\frac18v$, the identity $\pa_\lambda=-\frac1{uv}\{x^\mu\Omega_{\mu\lambda}+x_\lambda S\}$ shows that $v_0\pa_\lambda$ is a linear combination of the $Z$ with coefficients whose derivatives are bounded. Moreover, $dx$ is of the order of the product of $u_0v_0^3$ and $d(x/v_0)$. When $u_0\le\frac54$, we take the cone to have axis $\pa_t$ and to consist of future-directed causal vectors. In this case $v_0\le5$, so that $\varpi\le\frac98\cdot\frac{11}{10}v_0<32\le c$ on the cone, and $u$ is at least $u_0$. When $u_0\ge\frac54$, we take the cone to have axis $-\pa_t$ and to consist of past-directed causal vectors. In past-directed causal directions neither $u$ nor $v$ increases, so that $\varpi$ does not increase either. If the height of the cone, measured in $t/v_0$, is $\frac1{40}$, then $u\ge u_0-\frac1{20}v_0\ge\frac45u_0\ge1$ on the cone.
\end{proof}

\subsection{Derivatives transverse to the light cone}\label{subsec:mtrans}
Of the first derivatives of $\sfH_J$ multiplied by $v$, only the one transverse to the light cone, $v\,\pa_u\sfH_J$, may become large near the light cone. We estimate it by regarding the wave equation as an ordinary differential equation along curves close to the outgoing rays. We collect in a lemma the inequality at a single point and the integration along the curves which are needed for this. This lemma is also used in the study of the values on the light cone. We set
\begin{equation}\label{eq:Lprimedef}
L':=\pa_v+\lambda\,\pa_u+\sum_A\lambda^Ae_A,\qquad\lambda:=-\frac{\sfH^{uu}}{4-2\sfH^{uv}},\qquad\lambda^A:=-\frac{\sfH^{uA}}{2-\sfH^{uv}}
\end{equation}
and for an integer $k\ge0$ we set
\[
Y_J:=r\,\pa_u\sfH_J,\qquad P_1:=\sum_{|J|\le k}\Bigl(\sum_{(b,c)\ne(v,v)}|Y_J^{bc}|^2\Bigr)^{1/2},\qquad P_2:=\sum_{|J|\le k}|Y_J|.
\]
Here $(b,c)$ runs over all ordered pairs other than $(v,v)$, so that $P_1$ does not depend on the choice of the frame $e_A$. Since $P_1$, $P_2$ may fail to be differentiable at points where one of the terms vanishes, their derivatives are understood as derivatives at almost every point.

\begin{lemma}\label{lem:Mtrans}
Let $k\ge0$ be an integer and $A\ge1$. There are $\eps_\sharp>0$ and $C$, depending only on $k$ and $A$, such that the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item Suppose that $\sfH$ satisfies \eqref{eq:wavegauge} and \eqref{eq:EEH} near a point where $u\ge1$ and $\xi\le\frac12$. Let $0<\delta\le\eps_\sharp$ and $0<\delta_*\le1$, and suppose that at that point
\begin{equation}\label{eq:transhyp}
\begin{aligned}
&|\sfH_J|\le A\,\delta\ \ (|J|\le k+2),&&|\sfH_J|_-\le A\,\xi\,\delta\ \ (|J|\le k+1),\\
&|\sfF_J|\le A\,\delta_*u^{-1}v^{-2}\ \ (|J|\le k),&&|\sfF_J^{bc}|\le A\,\delta_*u^{-1/2}v^{-5/2}\ \ (|J|\le k,\ (b,c)\ne(v,v)).
\end{aligned}
\end{equation}
Then at that point $|\lambda|+\sum_A|\lambda^A|\le C\xi\delta$ and
\begin{equation}\label{eq:transP}
\begin{aligned}
|L'P_1|&\le\frac{C\delta}v\bigl\{1+P_1+\xi P_2+\xi P_2^2\bigr\}+C\delta_*u^{-1/2}v^{-3/2},\\
|L'P_2|&\le\frac{C\delta}v\bigl\{1+P_2+\xi P_2^2\bigr\}+\frac CvP_1^2+C\delta_*u^{-1}v^{-1}.
\end{aligned}
\end{equation}
\item Suppose that, on a connected part of an integral curve of $L'$ lying in $\{u\ge1,\ \xi\le\frac12\}$, the assumptions of (i) hold with $\delta$ a function $\delta(v)$ of $v$, and that the integral $\int\delta(v)\frac{dv}v$ over this part is at most $A\delta_*$. Let $\delta_*\le\eps_\sharp$, and suppose that at the point of this part where $v$ is smallest, $P_1\le A\delta_*$ and $P_2\le A\delta_*\xi^{-1/8}$. Then $P_1\le C\delta_*$ and $P_2\le C\delta_*\xi^{-1/8}$ on the whole of this part. The absolute value of the variation of $\log u$ on this part is at most $C\delta_*$.
\end{enumerate}
\end{lemma}
In \eqref{eq:transP}, it is only in the inequality for $P_2$, which involves the $(v,v)$ component, that the square $P_1^2$ of the other components appears without a small coefficient. Since the integral $\int\frac{dv}v$ along the curves is at most of the order of $1+\log\frac1\xi$, only the $(v,v)$ component of $Y_J$ may become large near the light cone.
\begin{proof}
In this proof $C$ depends only on $k$ and $A$. Since $\xi\le\frac12$, we have $r\ge\frac v4$.

\emph{Step 1: rewriting the equation.} Let $|J|\le k$, let $\phi$ be one of the components of $\sfH_J$ in the standard coordinates, and let $\psi:=r\pa_u\phi$. From $\Box_\eta\phi=-\frac4r\pa_v\psi+\frac2r\pa_v\phi+\Delta\!\!\!\!/\,\phi$, \eqref{eq:hessframe}, $\pa_u\pa_u\phi=\frac1r\pa_u\psi+\frac1{2r^2}\psi$ and $\pa_v\pa_u\phi=\frac1r\pa_v\psi-\frac1{2r^2}\psi$, multiplying $\Box_G\phi$ by $-\frac r4$ and rearranging, we obtain
\begin{equation}\label{eq:Lprime}
\begin{aligned}
&\bigl(1-\tfrac12\sfH^{uv}\bigr)\pa_v\psi-\tfrac14\sfH^{uu}\pa_u\psi-\tfrac12\sfH^{uA}e_A\psi\\
&\quad=\tfrac12\pa_v\phi+\tfrac r4\Delta\!\!\!\!/\,\phi+\tfrac1{8r}\bigl(\sfH^{uu}-2\sfH^{uv}\bigr)\psi+\tfrac14\sfH^{uA}e_A\phi\\
&\qquad+\tfrac r4\bigl\{\sfH^{vv}\pa_v\pa_v\phi+2\sfH^{vA}\pa^2_{vA}\phi+\sfH^{AB}\pa^2_{AB}\phi\bigr\}-\tfrac r4\Box_G\phi.
\end{aligned}
\end{equation}
The left-hand side is equal to $(1-\frac12\sfH^{uv})L'\psi$. By \eqref{eq:transhyp}, $|\lambda|+\sum_A|\lambda^A|\le C\xi\delta$.

By \eqref{eq:transhyp} and \eqref{eq:Zgain}, $|\bar\pa\sfH_J|\le C\delta/v$ for $|J|\le k+1$, and for $|J|\le k$ the second derivatives with respect to $\pa_v$ and $e_A$ (when both directions are tangent to the sphere, the components of $\nabla\!\!\!\!/^2$ in \eqref{eq:hessframe}) are at most $C\delta/v^2$. Hence the sum of the terms on the right-hand side of \eqref{eq:Lprime} other than $-\frac r4\Box_G\phi$ is at most $\frac{C\delta}v(1+|\psi|)$. Here the factor $|\psi|$ arises only from the terms containing $\psi$ and from the terms coming from $-\frac1r\delta_{AB}\pa_u\phi$ in $\pa^2_{AB}\phi$, and both of these contain the $\psi$ for the same component of $\sfH_J$.

\emph{Step 2: estimate of $\Box_G\sfH_J$.} Using \eqref{eq:EEJ}, we split $\Box_G\sfH_J$ into three parts.

Consider $\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu\sfH_{J_2}$ ($|J_1|+|J_2|\le|J|$, $|J_2|<|J|$). The product of $r$ and its $(b,c)$ component is at most
\[
C\frac{\delta}v\sum_{|J'|\le|J|}\bigl\{|Y_{J'}^{bc}|+\xi|Y_{J'}|\bigr\}+C\frac{\delta^2}v.
\]
Indeed, in the term with $\pa_u\pa_u$ the coefficient satisfies $|\sfH_{J_1}^{uu}|\le A\xi\delta$, and by \eqref{eq:framegain}, $r$ times this term is bounded by the product of $\xi\delta\cdot\frac1u=\frac\delta v$ and $|Y_{J'}^{bc}|$ for the same component. The term with $\pa_v\pa_u$ and the term with $\frac1r\pa_u$ in $\pa^2_{AB}$ are also bounded by the product of $\frac\delta v$ and the same component. In the term with $\pa^2_{uA}$ the components get mixed, but the coefficient $\sfH_{J_1}^{uA}$ carries a factor of $\xi$. The remaining terms contain only derivatives with respect to $\pa_v$ and $e_A$, and are therefore at most $C\delta^2/v$.

Consider $\cL^{J'}\cQ$. By \eqref{eq:Qall}, \eqref{eq:Qbc}, together with $|\bar\pa\sfH_{J'}|\le C\delta/v$, $|\bar\pa\sfH_{J'}|_-\le C\xi\delta/v$ (by \eqref{eq:framegain}), $|\sfH_{J'}|_-\le A\xi\delta$, $|\pa\sfH_{J'}|\le\frac Cv(\delta+P_2)$ and $[\sfH_{J'}]_\flat\le\frac Cv(\delta+P_1)$, the quantity $r|\cL^{J'}\cQ|$ is, for the components other than $(v,v)$, at most
\[
\frac{C\delta}v\bigl\{\delta+P_1+\xi P_2+\xi(\delta+P_2)^2\bigr\}
\]
and, for the $(v,v)$ component, at most this plus $\frac{C\delta}v(\delta+P_2)+\frac Cv(\delta+P_1)^2$.

As for the fluid term, \eqref{eq:transhyp} gives $r|\sfF_{J'}|\le C\delta_*u^{-1}v^{-1}$, and for the components other than $(v,v)$ it is at most $C\delta_*u^{-1/2}v^{-3/2}$.

\emph{Step 3: conclusion of (i).} Since $\psi$ refers to components in the standard coordinates, we convert it to the components $Y_J^{bc}$ with respect to the frame. Since $P_1$ does not depend on the choice of the frame $e_A$, we may choose, along the integral curve of $L'$ through the point, a frame which is parallel along the projection of this curve to the unit sphere. The projection moves with a speed of at most $\sum_A|\lambda^A|/r$, so that along $L'$ the forms $du,dv,e^A$ change only at a rate of at most $C\sum_A|\lambda^A|/r\le C\xi\delta/v$. Therefore the difference between $L'(Y_J^{bc})$ and $(L'Y_J)^{bc}$ is at most $\frac{C\delta}v\xi P_2$. Combining the estimates of Steps 1 and 2, we obtain \eqref{eq:transP}.

\emph{Step 4: proof of (ii).} Since $L'v=1$, we use $v$ as the parameter of the curve. Since $|\frac{d\log u}{dv}|=\frac{|\lambda|}u\le\frac{C\delta(v)}v$, the variation of $\log u$ is at most $C\delta_*$. Consequently, on the curve $u$ is almost unchanged, and $\xi$ decreases in proportion to $v^{-1}$, up to constant factors.

Let $C'\ge2A$, and consider the interval, starting from the initial point, on which $P_1\le C'\delta_*$ and $P_2\le C'\delta_*\xi^{-1/8}$ hold. From $\int\delta\frac{dv}v\le A\delta_*$, $\int u^{-1/2}v^{-3/2}dv\le C$, $\int\frac{dv}v\le\log\frac1\xi+C\le C\xi^{-1/8}$ (where $\xi$ is the value at the end point of the integration) and \eqref{eq:transP} we obtain
\[
P_1\le C''\delta_*(1+C'\delta_*+C'^2\delta_*^2),\qquad P_2\le C''\delta_*\xi^{-1/8}\bigl(1+C'\delta_*+C'^2\delta_*\bigr)
\]
where $C''\ge A$ does not depend on $C'$. If we set $C':=4C''$ and take $\eps_\sharp$ so small that $C'\eps_\sharp+C'^2\eps_\sharp\le1$, the right-hand sides become at most $\frac12C'\delta_*$ and $\frac12C'\delta_*\xi^{-1/8}$, respectively. Hence the assumed bounds hold up to the end of this part.
\end{proof}

\subsection{Pointwise estimates}\label{subsec:mpoint}
In this subsection we derive \eqref{eq:pw1}, \eqref{eq:pw2} and \eqref{eq:pw3} from the energy estimates. In Section~\ref{sec:global} the region has a hypersurface of constant $t$ as one more part of its boundary. In order to cover that case as well, we state the result for the part $t\ge t_1$. In the present section we use it with $t_1=0$.

\begin{lemma}\label{lem:Mpoint}
For every $A\ge1$ there are $\delta_1>0$ and $C_2\ge1$ (depending only on $N$, $\mathsf a$, $C_\delta$, $A$) such that the following holds. Let $t_1\ge0$ and $c\ge\max\{32,4t_1\}$, and set $\cD:=\cD_c\cap\{t\ge t_1\}$. Let $\mathsf I\supset[\max\{1,t_1\},c]$, and let $\delta$ satisfy \ref{it:dsize1} to \ref{it:dsize3} on $\mathsf I$ with $\delta_*\le\delta_1$. Suppose that a smooth $\sfH$ on $\cD$ satisfies \eqref{eq:wavegauge}, \eqref{eq:EEH} and the following four conditions.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{it:Mpa} On $\cD\cap\{u=1\}$ we have $\sfH^{uu}=\sfH^{uA}=0$, and for $|J|\le N-3$, $|\sfH_J|\le A\delta(v)$ and $|\sfH_J|_-\le A\,\delta(v)\,v^{-1}$.
\item\label{it:Mpb} For $v_0\in\mathsf I$ with $2t_1\le v_0\le c$, $\sum_{|J|\le N}\int_{\cD}\frac{\omega_{v_0}}{v^2}|\pa\sfH_J|^2dx\le A$.
\item\label{it:Mpc} For $|J|\le N-8$ and $\xi\le\frac12$, $\sfF_J$ satisfies \eqref{eq:M2pt}.
\item\label{it:Mpd} On $\cD\cap\{v\le4t_1\}$, \eqref{eq:pw1}, \eqref{eq:pw2} and \eqref{eq:pw3} hold with $C=A$ (if $t_1=0$, this condition is void).
\end{enumerate}
Then \eqref{eq:pw1}, \eqref{eq:pw2} and \eqref{eq:pw3} hold on the whole of $\cD$ with $C=C_2$.
\end{lemma}
\begin{proof}
In this proof $C$ may depend on $A$ as well. In Step 1 we obtain from the integral estimates pointwise estimates with a slight loss near the light cone. In Step 2 we estimate the derivatives along the light cone and the components which are small near the light cone. In Step 3 we estimate the remaining derivatives, those transverse to the light cone, by means of Lemma~\ref{lem:Mtrans}. By \ref{it:Mpd}, we need only consider points with $v\ge4t_1$. There $t\ge\frac12v\ge2t_1$.

\emph{Step 1: \eqref{eq:pw1}.} Let $u_0,v_0$ be the values of $u,v$ at $x_0\in\cD$, and let $v_0\ge4t_1$. On the set $\cD(x_0)$ of Lemma~\ref{lem:Msob} we have $t\ge\frac35\cdot2t_1$, so that $\cD(x_0)\subset\cD$. By Lemma~\ref{lem:weight}(iii) and \ref{it:Mpb}, $\int_{\cD(x_0)}v_0^{-2}|\pa\sfH_J|^2dx\le C\delta(v_0)^2$ for $|J|\le N$. Applying Lemma~\ref{lem:Msob} to each component of $\pa\sfH_J$, we find that $|\pa\sfH_J|\le C\delta(v_0)(u_0v_0)^{-1/2}$ at $x_0$ for $|J|\le N-3$. Fixing $v$ and $\omega$ and integrating in $u$ from $u=1$, we obtain from \ref{it:Mpa}
\[
|\sfH_J|\le A\,\delta(v)+C\delta(v)\int_1^u(u'v)^{-1/2}du'\le C\delta(v)
\]
(since $v\ge4t_1$, the path of integration lies within $\cD$).

\emph{Step 2: \eqref{eq:pw2}.} The first inequality follows from \eqref{eq:Zgain} and Step 1. Hence \eqref{eq:gaugeframe} gives $|\pa_u(\sfH_J^{uu})|+\sum_A|\pa_u(\sfH_J^{uA})|\le C\delta(v)/v$, and integrating from $u=1$, we obtain the second inequality from \ref{it:Mpa} and $\frac1v\le\xi$.

\emph{Step 3: \eqref{eq:pw3}.} Let $k=N-8$. The bounds \eqref{eq:pw1}, \eqref{eq:pw2} are available for $|J|\le N-4$; hence, by these and \ref{it:Mpc}, the assumptions of Lemma~\ref{lem:Mtrans}(i) hold on $\cD\cap\{\xi\le\frac12\}$ with $\delta=\delta(v)$ (and with a different constant in place of $A$). The bound $\int\delta\frac{dv}v\le C_\delta\delta_*$ is \ref{it:dsize1}. Since $\lambda=0$ on $u=1$, the integral curves of $L'$ do not cross $\{u=1\}$. Moreover, $\varpi_v\ge1$, $\varpi_u=\frac1{16}\xi^{-1/2}$ and $|\lambda|\le C\xi\delta_*$ give $L'\varpi\ge1-C\delta_*>0$. Hence, following an integral curve of $L'$ in the direction of decreasing $v$ from a point of $\cD$ with $\xi\le\frac12$ and $v\ge4t_1$, we arrive, within $\cD$, at a point where $\xi=\frac12$ or at a point where $v=4t_1$. At a point where $\xi=\frac12$ we have $P_2\le C\delta_*$ by \eqref{eq:pw1}, and at a point where $v=4t_1$ we have $P_1\le C\delta_*$ and $P_2\le C\delta_*\xi^{-1/8}$ by \ref{it:Mpd}. Therefore \eqref{eq:pw3} follows from Lemma~\ref{lem:Mtrans}(ii) and $r\ge\frac v4$.
\end{proof}

\subsection{Estimates for the nonlinear terms}\label{subsec:mnl}
In this subsection we bound pointwise the nonlinear terms in \eqref{eq:EEJ} and in the equations obtained by applying $\sX$ to it. For a symmetric tensor field $\phi$ of rank 2 we set
\begin{equation}\label{eq:sharp}
[\phi]_\sharp:=\begin{cases}
\dfrac1v|\pa\phi|+\dfrac{\xi^{-1/8}}v|\bar\pa\phi|+\dfrac{\xi^{-1/8}}{uv}|\phi|_-+\dfrac{\xi^{-1/4}}{v^2}|\phi|&(\xi\le\tfrac12),\\[2mm]
\dfrac1v|\pa\phi|+\dfrac1{v^2}|\phi|&(\xi>\tfrac12)
\end{cases}.
\end{equation}
By definition, for a measurable set $\cD\subset\cD_c$ and a positive continuous function $\omega$ of $v$ alone,
\begin{equation}\label{eq:sharpint}
\int_{\cD}\omega\,[\phi]_\sharp^2dx\le C\Bigl\{\cB_\omega[\phi;\cD]+\int_{\cD\cap\{\xi\le1/2\}}\frac\omega{v^2u^2}\xi^{-1/4}|\phi|_-^2dx+\int_{\cD}\frac\omega{v^4}\xi^{-1/2}|\phi|^2dx\Bigr\}.
\end{equation}
The last two integrals on the right-hand side can be estimated by Lemma~\ref{lem:Mhardy}. Using the constants $c^J_{J'}$ of \eqref{eq:EEJ}, we write the term coming from the force of the fluid as
\[
\widetilde{\sfF}_J:=\sum_{|J'|\le|J|}c^J_{J'}\,\sfF_{J'}.
\]

\begin{lemma}\label{lem:Mnl}
Let $A\ge1$. There are $\eps_\sharp>0$ and $C$, depending only on $N$ and $A$, such that the following holds. Suppose that $\sfH$ satisfies \eqref{eq:wavegauge} and \eqref{eq:EEH} near a point of $\cD_c$, and let $0<\delta_*\le\eps_\sharp$. Suppose that at that point, for $|J|\le\frac N2+4$, we have, when $\xi\le\frac12$,
\begin{equation}\label{eq:lowpw}
|\sfH_J|+v|\bar\pa\sfH_J|+\sum_{(b,c)\ne(v,v)}v|(\pa_u\sfH_J)^{bc}|\le A\delta_*,\qquad|\sfH_J|_-\le A\,\xi\delta_*,\qquad v|\pa_u\sfH_J|\le A\,\xi^{-1/8}\delta_*,
\end{equation}
and, when $\xi>\frac12$, $|\sfH_J|+v|\pa\sfH_J|\le A\delta_*$. Then at that point the following hold for $|J|\le N$.
\begin{enumerate}[label=(\roman*),nosep]
\item We have $\displaystyle\bigl|\Box_G\sfH_J-\widetilde{\sfF}_J\bigr|\le C\delta_*\sum_{|J'|\le N}[\sfH_{J'}]_\sharp$.
\item Let $b_\sX$ be $2v$ when $\sX=S$, and $4x_\lambda$ when $\sX=v^{-1}\Kc_\lambda$. Then
\begin{equation}\label{eq:MerrX}
\Bigl|\Box_G\sX\sfH_J-\Bigl(\sX+\frac{b_\sX}v\Bigr)\widetilde{\sfF}_J\Bigr|\le\frac{16}v|\pa\sfH_J|+C\delta_*\sum_{|J'|\le N}\Bigl\{\cR[\sfH_{J'}]+[\sfH_{J'}]_\sharp+\sum_{\sX'}[\sX'\sfH_{J'}]_\sharp\Bigr\}.
\end{equation}
Here $\sX'$ runs over the five fields $S$ and $v^{-1}\Kc_\lambda$.
\end{enumerate}
The operators $\Box_G$ and $\sX$ act on the components in the standard coordinates one by one. By $[v^{-1}\Kc_\lambda\sfH_J]_\sharp$ we mean $v^{-1}[\Kc_\lambda\sfH_J]_\sharp$.
\end{lemma}
\begin{proof}
In this proof $C$ depends only on $N$ and $A$. We take $\eps_\sharp$ such that $A\eps_\sharp$ is at most $\eps_\flat$ of Lemma~\ref{lem:Mstructure}. In the products in \eqref{eq:EEJ} for $|J|\le N$, the sum of the lengths of the multi-indices is at most $N$, so that at most one multi-index has length exceeding $\frac N2$. Accordingly, factor by factor, we use \eqref{eq:lowpw} for those whose multi-index has length at most $\frac N2$, and keep the remaining factor, of which there is at most one, on the right-hand side.

\emph{(i) The case $\xi\le\frac12$.} First we bound $\cL^{J'}\cQ$ by \eqref{eq:Qall}. If all the multi-indices of the factors without derivatives have length at most $\frac N2$, then $|\sfH_{J_3}|_-\le A\xi\delta_*$. The products in which the one of the two factors $\pa\sfH$ to which we apply \eqref{eq:lowpw} appears as $|\bar\pa\sfH_{J_1}|$ or $[\sfH_{J_1}]_\flat$, and the products containing $|\sfH_{J_3}|_-$, are at most $C\frac{\delta_*}v|\pa\sfH_{J''}|$. A product in which the factor to which we apply \eqref{eq:lowpw} is $|\pa\sfH_{J_2}|$ and the other one is $|\bar\pa\sfH_{J_1}|$ is at most $C\frac{\delta_*}v\xi^{-1/8}|\bar\pa\sfH_{J_1}|$. If the multi-index of one of the factors $\sfH_{J''}$ without derivatives has length exceeding $\frac N2$, then \eqref{eq:lowpw} is available for both factors $\pa\sfH$, and the product is at most $C\delta_*^2v^{-2}\xi^{-1/4}|\sfH_{J''}|$. All of these are bounded by $C\delta_*[\sfH_{J''}]_\sharp$ with $|J''|\le N$.

Next we examine the second sum in \eqref{eq:EEJ}. By \eqref{eq:Zgain}, \eqref{eq:framegain} and \eqref{eq:hessframe},
\[
\bigl|\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu\sfH_{J_2}\bigr|\le C\Bigl\{\frac1u|\sfH_{J_1}|_-+\frac1v|\sfH_{J_1}|\Bigr\}\sum_{|J''|\le|J_2|+1}|\pa\sfH_{J''}|.
\]
If $|J_1|\le\frac N2$, the expression in braces is at most $C\delta_*/v$, and $|J_2|+1\le N$. If $|J_1|>\frac N2$, then $|J_2|+1\le\frac N2+1$, so that $|\pa\sfH_{J''}|\le C\frac{\delta_*}v\xi^{-1/8}$. In either case the term is bounded by the right-hand side of (i).

\emph{The case $\xi>\frac12$.} By Lemma~\ref{lem:Mstructure}(ii) and \eqref{eq:Zgain}, the terms on the right-hand side of \eqref{eq:EEJ} other than the force of the fluid are bounded by a sum of terms of the forms $|\pa\sfH_{J_1}||\pa\sfH_{J_2}|$, $|\sfH_{J_3}||\pa\sfH_{J_1}||\pa\sfH_{J_2}|$, $\frac1v|\sfH_{J_1}||\pa\sfH_{J''}|$. Using the assumption for the factors whose multi-index has length at most $\frac N2+1$, we see that every term is bounded by $C\delta_*\{\frac1v|\pa\sfH_{J''}|+\frac1{v^2}|\sfH_{J''}|\}$ with $|J''|\le N$.

\emph{(ii) Splitting of the terms.} Let $\phi$ be one of the components of $\sfH_J$ in the standard coordinates. If we substitute into the right-hand side of \eqref{eq:BoxX} the expression for $\Box_G\phi$ examined in (i), the quantity inside the absolute value on the left-hand side of \eqref{eq:MerrX} becomes the sum of the following terms. (A) The terms arising from the commutator, that is, the terms on the right-hand side of \eqref{eq:BoxX} other than $\sX\Box_G\phi$ (excluding the force of the fluid). (B) The terms obtained by applying $\sX$ to $\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu\sfH_{J_2}$. (C) The terms obtained by applying $\sX$ to $\cL^{J'}\cQ$. For (B) we use \eqref{eq:XHdd}, and for (C) we use \eqref{eq:dX} and Lemma~\ref{lem:MXstructure}(i).

We first summarize the sizes of the factors to which $\sX$ is applied and whose multi-index has length at most $\frac N2+3$. From $\sX=\sum_Zc_ZZ$ and \eqref{eq:Xminus} we get $|\sX\sfH_{J'}|\le C\delta_*$, and $|\sX\sfH_{J'}|_-\le C\xi\delta_*$ for $\xi\le\frac12$. The quantity $T=\sX\pa\sfH_{J'}$ (which is $T_\mu{}^{\alpha\beta}$ of Lemma~\ref{lem:MXstructure}(i)) satisfies estimates of the same form as those for $\pa\sfH_{J'}$:
\begin{equation}\label{eq:Tlow}
|T_v|+\sum_A|T_A|+\sum_{(b,c)\ne(v,v)}|T_u{}^{bc}|\le C\frac{\delta_*}v,\qquad|T|\le C\frac{\delta_*}v\xi^{-1/8}\qquad(\xi\le\tfrac12).
\end{equation}
Indeed, by \eqref{eq:XLie}, $T$ is a linear combination of components of $\pa\sfH_{J''}$ with $|J''|\le|J'|+1$. Among these components, only $(\pa_u\sfH_{J''})^{vv}$ can become larger than $C\delta_*/v$, and when it gets mixed into other components, it carries, by \eqref{eq:Msize}, a coefficient of the order of $\xi$. For $\xi>\frac12$ we have $|T|\le C\delta_*/v$.

\emph{(A).} By $\eta^{\mu\nu}\pa_\mu\pa_\nu\Kc_\lambda^\alpha=-4\delta^\alpha_\lambda$, the term containing $\pa_\mu\pa_\nu\Kc_\lambda^\alpha$, multiplied by $v^{-1}$, is the sum of $-\frac4v\pa_\lambda\phi$ and a term which is at most $C\frac{\delta_*}v|\pa\phi|$. When $\phi$ runs over the sixteen components $\sfH_J^{\alpha\beta}$, the absolute values of the former add up to at most $\frac{16}v|\pa\sfH_J|$, since $\sum_{\alpha,\beta}|\pa_\lambda\sfH_J^{\alpha\beta}|\le4|\pa\sfH_J|$ by the Schwarz inequality. This is the first term on the right-hand side of \eqref{eq:MerrX}. The term $\frac{b_\sX}v$ times $\Box_G\phi$ is estimated by (i), since $|b_\sX|\le4v$. The remaining terms are of the form $\sfK^{\mu\nu}\pa_\mu\pa_\nu\phi$ with $\sfK=\cL_S\sfH+2\sfH$ or $\sfK=v^{-1}(\cL_{\Kc_\lambda}\sfH+4x_\lambda\sfH)$. By \eqref{eq:lowpw} and \eqref{eq:Xminus} we have $|\sfK|\le C\delta_*$, and $|\sfK|_-\le C\xi\delta_*$ for $\xi\le\frac12$; hence, by \eqref{eq:KR}, these terms are at most $C\delta_*\cR[\phi]$.

\emph{(B).} Let $\xi\le\frac12$. If $|J_1|\le\frac N2$, then the sizes of $\sX\sfH_{J_1}$ stated above and \eqref{eq:XHdd} show that the terms in (B) are at most $C\delta_*\sum_{|J''|\le N}\cR[\sfH_{J''}]$. If $|J_1|>\frac N2$, then $|J_2|+1\le\frac N2+1$. By \eqref{eq:framegain}, \eqref{eq:hessframe}, \eqref{eq:Zgain} and \eqref{eq:lowpw}, we have $\cR[\sfH_{J''}]\le C\delta_*\xi^{-1/8}v^{-2}$ for $|J''|\le\frac N2+1$, so that the right-hand side of \eqref{eq:XHdd} is at most
\[
C\delta_*\sum_{\sfK\in\{\sfH_{J_1},\,\sX\sfH_{J_1}\}}\xi^{-1/8}\Bigl\{\frac1{uv}|\sfK|_-+\frac1{v^2}|\sfK|\Bigr\}\le C\delta_*\bigl\{[\sfH_{J_1}]_\sharp+[\sX\sfH_{J_1}]_\sharp\bigr\}.
\]
For $\xi>\frac12$ the same holds with the terms containing $|\cdot|_-$ omitted.

\emph{(C).} Let $\xi\le\frac12$. Since the components of $\eta$ are constant, $\sX$ falls on one of the factors $\sfH_{J''}$, $\pa\sfH_{J''}$ of the series of contracted products in the proof of Lemma~\ref{lem:Mstructure}. Since $T=\sX\pa\sfH_{J''}$ satisfies $T_\mu{}^{\mu\beta}=0$, the quantity $T_u{}^{ub}$ is bounded by a constant multiple of $|T_v|+\sum_A|T_A|$, in the same way as in \eqref{eq:gaugeframe}. Therefore the counting of boost weights in the proof of Lemma~\ref{lem:Mstructure} remains valid as it stands when one of the $\pa\sfH_{J''}$ is replaced by $T$ and $|\bar\pa\sfH_{J''}|$ by $|T_v|+\sum_A|T_A|$, and also when one of the $\sfH_{J''}$ is replaced by $\sX\sfH_{J''}$.

The terms in which $\sX$ falls on a factor whose multi-index has length at most $\frac N2$ satisfy, by \eqref{eq:Tlow} and the other bounds, the same estimate as in (i). A term in which $\sX$ falls on a factor whose multi-index has length exceeding $\frac N2$ is, if that factor is $\pa\sfH_{J''}$, at most
\[
C\delta_*\Bigl\{\frac1v|T|+\frac{\xi^{-1/8}}v\Bigl(|T_v|+\sum_A|T_A|\Bigr)\Bigr\}
\]
and, if it is $\sfH_{J''}$, at most $C\delta_*^2v^{-2}\xi^{-1/4}|\sX\sfH_{J''}|$. By \eqref{eq:dX}, both are bounded by $C\delta_*\{[\sfH_{J''}]_\sharp+[\sX\sfH_{J''}]_\sharp\}$. For $\xi>\frac12$ we obtain the same conclusion by bounding by the product of the sizes of the factors, without distinguishing the components.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:metric}}\label{subsec:mproof}
First we obtain pointwise estimates from the provisional bound \ref{it:M3}. Next we estimate the integrals of the factors without derivatives and, using Lemma~\ref{lem:Mnl}, bound the nonlinear terms by the product of $\delta_*$ and $\cE$. Finally, the energy inequality gives a bound stronger than the provisional one.
\begin{proof}[Proof of Proposition~\ref{prop:metric}]
As before, $C$ denotes a constant which depends only on $N$, $\mathsf a$, $C_\delta$, and $C(C_1)$ denotes a constant which depends on $C_1$ as well.

\emph{Preparation: pointwise estimates.} By \ref{it:M3}, condition \ref{it:Mpb} of Lemma~\ref{lem:Mpoint} holds with $t_1=0$ and $A=4C_1^2$. Conditions \ref{it:Mpa} and \ref{it:Mpc} are contained in \ref{it:M1} and \ref{it:M2}. Hence, if $\delta_1$ is small, depending on $C_1$, then \eqref{eq:pw1}, \eqref{eq:pw2} and \eqref{eq:pw3} hold with $C=C(C_1)$. Since $N\ge24$ gives $\frac N2+4\le N-8$, the assumptions of Lemma~\ref{lem:Mnl} hold with $A=C(C_1)$ at every point of $\cD_c$. Moreover, if we take $\delta_1$ still smaller, \eqref{eq:Mass} and the assumptions of Lemma~\ref{lem:Mhess} also hold.

Take $v_0\in\mathsf I$, and set $\omega=\omega_{v_0}$ and $\cE:=\cE_\omega(\cD_c)$. Since $\cD_c$ is bounded and $\sfH$ is smooth, $\cE$ is finite. We write $\norm f^2:=\int_{\cD_c}\omega|f|^2dx$. Condition \eqref{eq:M2} means that $\norm{\sfF_J}$ and $\norm{\sX\sfF_J}$ ($|J|\le N$) are at most 1.

\emph{Step 1: the factors without derivatives.} Let $f$ be $\sfH_J$ or $\sX\sfH_J$ ($|J|\le N$). We show that
\begin{equation}\label{eq:Hhigh}
\int_{\cD_c}\frac\omega{v^4}\xi^{-1/2}|f|^2dx+\int_{\cD_c\cap\{\xi\le1/2\}}\frac\omega{v^2u^2}\xi^{-1/4}|f|_-^2dx\le C(1+\cE).
\end{equation}
We use \eqref{eq:H1} (with $a=\frac12$) for the components of $f$ in the standard coordinates, and \eqref{eq:H2} (with $b=\frac14$) for $f^{uu}$, $f^{uA}$ (when $f=v^{-1}\Kc_\lambda\sfH_J$, we replace the weight by $v^{-2}\omega$ and apply them to $\Kc_\lambda\sfH_J$). By \eqref{eq:gaugeframe} and \eqref{eq:Xgauge}, $\pa_u(f^{uu})$ and $\pa_u(f^{uA})$ are bounded by $|\bar\pa f|$, $|\bar\pa\sfH_J|$, $\xi|\pa\sfH_J|$, so that the integrals containing $\pa_uf$ are at most $C\cE$. Since $\xi=\frac1v$ on $u=1$, \ref{it:M1} and \eqref{eq:Xminus} give $|f|\le C\delta(v)$ and $|f|_-\le C\delta(v)/v$ there (for $v<2$, where \eqref{eq:Xminus} does not apply, the second bound follows from the first). Hence, by Lemma~\ref{lem:weight}(ii), the terms coming from the values on $u=1$ are bounded by $C\int\omega\delta^2\frac{dv}v\le C$.

From \eqref{eq:Hhigh} and \eqref{eq:sharpint} we get $\norm{[\sfH_J]_\sharp}+\norm{[\sX\sfH_J]_\sharp}\le C(1+\cE)^{1/2}$ for $|J|\le N$.

\emph{Step 2: $\Box_G\sfH_J$ and the second derivatives.} By Lemma~\ref{lem:Mnl}(i) and Step 1, for $|J|\le N$,
\begin{equation}\label{eq:Merr}
\norm{\Box_G\sfH_J-\widetilde{\sfF}_J}\le C(C_1)\delta_*(1+\cE)^{1/2}.
\end{equation}
Since $\norm{\widetilde{\sfF}_J}\le C$, if $C(C_1)\delta_*\le1$, then we also have, by Lemma~\ref{lem:Mhess},
\begin{equation}\label{eq:Rhigh}
\norm{\Box_G\sfH_J}+\norm{\cR[\sfH_J]}\le C(1+\cE)^{1/2}\qquad(|J|\le N).
\end{equation}

\emph{Step 3: energy estimates.} First we estimate $\cE_Z:=\sum_{|J|\le N}\cB_\omega[\sfH_J;\cD_c]$. We use Lemma~\ref{lem:Menergy} with the weight $\omega$ for the components of $\sfH_J$ in the standard coordinates. By \ref{it:M1}, $\int_{\{u=1\}}\frac\omega v|\bar\pa\sfH_J|^2r^2dv\,d\omega_0\le C\int\omega\delta^2\frac{dv}v\le C$. By the Schwarz inequality, the last integral on the right-hand side of \eqref{eq:Menergy} is at most $\norm{\Box_G\sfH_J}\,\cE_Z^{1/2}$. Hence, by \eqref{eq:Merr} and $\cE_Z\le\cE$,
\[
\cE_Z\le C\bigl\{1+\cE_Z^{1/2}+C(C_1)\delta_*(1+\cE)\bigr\},\qquad\text{and therefore}\quad\cE_Z\le C\bigl\{1+C(C_1)\delta_*(1+\cE)\bigr\}.
\]

Next we use Lemma~\ref{lem:Menergy} with the weight $\omega$ for the components of $S\sfH_J$, and with the weight $v^{-2}\omega$ for the components of $\Kc_\lambda\sfH_J$. By \ref{it:M1} and $\Kc_\lambda=x_\lambda S-x^\mu\Omega_{\mu\lambda}$, we have $|\bar\pa\sX\sfH_J|\le C\delta(v)/v$ on $u=1$, so that the terms from $u=1$ are at most $C$. By Lemma~\ref{lem:Mnl}(ii), \eqref{eq:M2}, \eqref{eq:Rhigh} and Step 1,
\[
\norm{\Box_G\sX\sfH_J}\le C+16\,\cE_Z^{1/2}+C(C_1)\delta_*(1+\cE)^{1/2}.
\]
Here it is important that the coefficient of $\cE_Z^{1/2}$ does not depend on $C_1$. Hence
\[
\cE-\cE_Z\le C\bigl\{1+(1+\cE_Z^{1/2})(\cE-\cE_Z)^{1/2}+C(C_1)\delta_*(1+\cE)\bigr\}
\]
and, combining this with the estimate for $\cE_Z$, we obtain
\[
\cE\le C_*\bigl\{1+C(C_1)\delta_*(1+\cE)\bigr\}
\]
where $C_*\ge1$ depends only on $N$, $\mathsf a$, $C_\delta$.

\emph{Step 4: choice of the constants.} We set $C_1:=2\sqrt{C_*}$, and after that we take $\delta_1$ so small that $C_*C(C_1)\delta_1\le\frac14$. Then $\cE\le C_*+\frac14(1+\cE)$, so that $\cE\le\frac53C_*\le C_1^2$. Since $v_0$ is arbitrary, $\cN(c)\le C_1$.

\emph{Step 5: the other conclusions.} The bounds \eqref{eq:pw1}, \eqref{eq:pw2} and \eqref{eq:pw3} were shown in the preparation. The bound \eqref{eq:force0} follows from \eqref{eq:Hhigh}, \eqref{eq:Rhigh} and $\cE\le C_1^2$. The part of \eqref{eq:force1} concerning $|\sfH_J|_-$ follows from \eqref{eq:Hhigh}, since $\xi^{-2}v^{-4}=u^{-2}v^{-2}$. For $f:=\Omega_{ij}(\sfH_J^{uu})=(\cL_{\Omega_{ij}}\sfH_J)^{uu}$ we use \eqref{eq:H2} with $b=0$. On $u=1$, \ref{it:M1} gives $|f|\le\delta(v)/v$, so that the term coming from the values on $u=1$ is at most $C$. By \eqref{eq:gaugeframe} and \eqref{eq:hessframe} for $\cL_{\Omega_{ij}}\sfH_J$, for $\xi\le\frac12$,
\[
|\pa_uf|\le C|\bar\pa\cL_{\Omega_{ij}}\sfH_J|\le Cv\Bigl\{\sum_A|\pa^2_{vA}\sfH_J|+|\nabla\!\!\!\!/^2\sfH_J|\Bigr\}+C|\pa\sfH_J|\le Cv\,\cR[\sfH_J].
\]
Hence $\int_{\cD_c\cap\{\xi\le1/2\}}\frac\omega{v^2}|\pa_uf|^2dx\le C\norm{\cR[\sfH_J]}^2$, and \eqref{eq:force1} follows from \eqref{eq:Rhigh}.
\end{proof}

\begin{remark}\label{rem:mstability}
In vacuum, Proposition~\ref{prop:metric} corresponds to the part inside the light cone of the proofs of the stability of flat spacetime which use wave coordinates \cite{LR05,LR10}. The differences are the following. Here the size of the values on the light cone is $\delta(v)$ on each scale of $v$, and for the $\delta$ of \eqref{eq:delta} it is allowed to become as large as the order of $\eps_1$ where $v$ is close to $\bar c$. The constants do not change however large $\bar c$ is taken. This is needed in order to take for $\bar c$, later, a number which grows without bound as $|\cc|$ approaches 0.
\end{remark}

\section{Estimates for the fluid in the nearly flat range}\label{sec:fluid}

In this section we estimate the fluid under the estimates for the metric of the preceding section, and use the result to derive the assumption \ref{it:M2} of Proposition~\ref{prop:metric}. The equations of a radiation fluid do not change when the metric is multiplied by a positive function. We therefore map the inside of the light cone $\{u=1\}$ to a bounded region by an inversion centered at $x=0$. In the image, the fluid expanding inside the light cone is close to a fluid at rest with constant density. We estimate the deviation from it separately in the region away from the light cone (Section~\ref{subsec:finner}) and near the light cone (Sections~\ref{subsec:fouter} and \ref{subsec:fouterest}), and obtain Proposition~\ref{prop:fluid}. Finally we estimate the force which the fluid exerts on the metric (Section~\ref{subsec:fforce}), and combine the results of the two sections into one proposition (Section~\ref{subsec:inside}).

\subsection{Inverted coordinates and the unknowns of the fluid}\label{subsec:fsetup}
In addition to the notation of Section~\ref{sec:metric}, we use the following notation.
\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{84mm}>{\raggedright\arraybackslash}p{32mm}@{}}\toprule
Symbol & Meaning & Definition\\\midrule
$\hg$, $\hf$, $\hu$ & the metric, the number $f=(4\pi\rho)^{1/4}$ representing the density of the fluid, and the velocity of the fluid, changed by the positive function $\Omega$ & \eqref{eq:hatg}\\
$\hat e$, $\varsigma$ & the value of $\hf$ for the expanding comparison fluid, which is a constant, and the logarithm of the ratio of $\hf$ to this value & \eqref{eq:vsig}\\
$\check x$, $\tau$ & the inverted coordinates and their time. $\tau$ tends to 0 as $u\to\infty$ & \eqref{eq:inv}\\
$\bU$ & the unknown representing the deviation of the fluid. Its components are chosen differently away from the light cone and near the light cone & \eqref{eq:Uin}, \eqref{eq:Uout}\\
$\sfp$, $\sfs$, $\sfz$ & components of the velocity near the light cone. $\sfz$ is not included in the unknown and is determined from the normalization & \eqref{eq:Uout}, \eqref{eq:Nrm}\\
$a$, $b$, $\epsilon$ & the coordinates $a=\log u$, $b=\log v$ used near the light cone, and the small ratio $\epsilon=u/r$ & this subsection, Section~\ref{subsec:fouter}\\
$|\cdot|_{(k)}$, $|\cdot|_{(k)*}$ & the size of the derivatives up to order $k$, and the same size with the derivatives of order $k+1$ added, where rotations near the light cone carry a factor $\xi$ & \eqref{eq:Uk}, \eqref{eq:Ustar}\\
$h$, $\sfM$, $\sfL$ & the collections of deviations of the metric appearing in the equations of the fluid. $h$ is used away from the light cone; $\sfM$, and $\sfL$ which includes derivatives, are used near the light cone & Section~\ref{subsec:finner}, \eqref{eq:mdef}, \eqref{eq:Llist}\\
$\fd$ & the derivative in the direction of the velocity of the fluid near the light cone & \eqref{eq:flowvec}\\
$\sfA^b$, $\sfA^a$, $\sfA^A$, $\sfB$ & the coefficients and the right-hand side when the equations of the fluid are written in symmetric hyperbolic form & \eqref{eq:fsys}\\\bottomrule
\end{tabular}
\end{center}

\emph{The equations of the fluid.} Let $q=\frac2{\sqrt3}f^2\mathsf u_\mu dx^\mu$ with $f>0$, where $\mathsf u$ is a future-directed vector field with $g(\mathsf u,\mathsf u)=-1$. The equations of the fluid $\nabla^\mu T_{\mu\nu}=0$, which are contained in \eqref{II:eq:ricq}, can be written as
\begin{equation}\label{eq:fl0}
3\,\mathsf u^\mu\pa_\mu\log f+\nabla_\mu\mathsf u^\mu=0,\qquad\mathsf u^\mu\nabla_\mu\mathsf u_\nu+(\delta_\nu^\mu+\mathsf u_\nu\mathsf u^\mu)\pa_\mu\log f=0.
\end{equation}
For a positive function $\Omega$ (unrelated to the rotation vector fields $\Omega_{ij}$), \eqref{eq:fl0} does not change when $(g,f,\mathsf u_\mu)$ is replaced by $(\Omega^2g,\Omega^{-1}f,\Omega\,\mathsf u_\mu)$. We therefore set, on $\cD_c$,
\begin{equation}\label{eq:hatg}
\hg:=\Omega^2g,\qquad\Omega:=|\det g|^{-1/4}(uv)^{-1},\qquad\hf:=\Omega^{-1}f,\qquad\hu_\mu:=\Omega\,\mathsf u_\mu.
\end{equation}
By \eqref{eq:Hdef},
\begin{equation}\label{eq:hatginv}
\hg^{\mu\nu}=(uv)^2G^{\mu\nu}=(uv)^2(\eta^{\mu\nu}+\sfH^{\mu\nu})
\end{equation}
and the inverse matrix of $\hg$ can be written as an affine expression in $\sfH$. Taking a positive constant $\hat e$, we set
\begin{equation}\label{eq:vsig}
\varsigma:=\log\frac{\hf}{\hat e}.
\end{equation}
From Section~\ref{sec:start} on, we take for $\hat e$ the constant in \eqref{eq:ehat}, which represents the size of the expanding fluid. The pair $(\varsigma,\hu)$ satisfies, with respect to $\hg$, the equations of the same form as \eqref{eq:fl0},
\begin{equation}\label{eq:fl1}
3\,\hu^\mu\pa_\mu\varsigma+\hn_\mu\hu^\mu=0,\qquad\hu^\mu\hn_\mu\hu_\nu+\pa_\nu\varsigma+\hu_\nu\hu^\mu\pa_\mu\varsigma=0,\qquad\hg^{\mu\nu}\hu_\mu\hu_\nu=-1
\end{equation}
(indices are raised and lowered with $\hg$).

\emph{Inverted coordinates.} In the region $uv>0$, $t>0$ we set
\begin{equation}\label{eq:inv}
\check x^0:=-\frac t{uv},\qquad\check x^i:=\frac{x^i}{uv},\qquad\tau:=-\check x^0=\frac t{uv},\qquad\check r:=\sqrt{\textstyle\sum(\check x^i)^2}=\frac r{uv}.
\end{equation}
Then $\check u:=\check x^0-\check r=-u^{-1}$, $\check v:=\check x^0+\check r=-v^{-1}$, $(uv)^{-2}\eta=-(d\check x^0)^2+\sum(d\check x^i)^2$, and $d^4\check x=(uv)^{-4}dx$. Writing $\check\pa_\mu:=\pa/\pa\check x^\mu$, we have, by $u^2\pa_u=\pa_{\check u}$, $v^2\pa_v=\pa_{\check v}$ and \eqref{eq:Knull},
\begin{equation}\label{eq:invK}
\check\pa_0=-\Kc_0,\qquad\check\pa_i=\Kc_i.
\end{equation}
In other words, the fields $\Kc_\lambda$, which were used for the highest order of derivatives in the preceding section, are the translations in the inverted coordinates. With respect to $\eta$, the function $\tau$ decreases toward the future. On $\cD_c$ we have $0<\tau\le1$. The value of $\tau^{-1}$ lies between $u$ and $v$. When $\sfH=0$, the pair $\varsigma=0$, $\hu=-d\check x^0$ is a solution of \eqref{eq:fl1}. This is the comparison fluid.

\emph{Quantities representing the deviation.} Let $0<\theta_{\rm f}\le\frac14$. This number separates the region near the light cone from the region away from it; it will be chosen small later, depending only on $N$. In the region $\xi\ge\frac12\theta_{\rm f}$, using the components in the inverted coordinates, we set
\begin{equation}\label{eq:Uin}
\bU:=\bigl(\varsigma,\ \hu(\check\pa_0)+1,\ \hu(\check\pa_1),\hu(\check\pa_2),\hu(\check\pa_3)\bigr)
\end{equation}
(this is unrelated to the coefficient $U$ of the frame along the null geodesics). In the region $\xi\le\theta_{\rm f}$ we use the coordinates $a:=\log u$, $b:=\log v$, $\omega_0\in\Sph^2$ (this $a$ is different from the exponent $\mathsf a$), and, with $E_A$ an orthonormal frame of the unit sphere with respect to the standard metric, we set
\begin{equation}\label{eq:Uout}
\sfp:=\hu(\pa_{\check u})=u^2\hu(\pa_u),\qquad\sfs_A:=\hu(uv\,e_A),\qquad e_A=\frac1rE_A,\qquad\bU:=\bigl(\varsigma,\ \sfp+\tfrac12,\ \sfs\bigr).
\end{equation}
Here $\sfs=\sfs_AE^A$ is a one-form on $\Sph^2$. The remaining component $\hu(\pa_{\check v})=v^2\hu(\pa_v)$ is determined by the third equation of \eqref{eq:fl1} (the equation is quadratic, so that a root has to be chosen; this is explained in Section~\ref{subsec:fouter}). This component can become large as $\xi\to0$ even if $\sfH$ is small, so we do not include it in the unknown. In both regions $\bU=0$ for the comparison fluid. For $\frac12\theta_{\rm f}\le\xi\le\theta_{\rm f}$, if $|\sfH|$ and $|\bU|$ are small and $\hu(\pa_{\check v})$ is the root close to $-\frac12$, the two versions of $\bU$ are mapped into each other by smooth transformations which depend smoothly on $\xi$, $\omega_0$, $\sfH$ (if the $\bU$ of \eqref{eq:Uin} is small, the condition on the root is satisfied automatically). In particular, the $\bU$ of \eqref{eq:Uout} is a linear expression in the $\bU$ of \eqref{eq:Uin}, with coefficients which are determined by $\omega_0$ only. Indeed, writing $\omega_0^i$ for the components of $\omega_0$, we have $\sfp+\frac12=\frac12\{(\hu(\check\pa_0)+1)-\sum_i\omega_0^i\,\hu(\check\pa_i)\}$, and since $uv\,e_A=\check r^{-1}E_A$ is a unit vector tangent to the sphere, $\sfs_A$ is a linear combination of the $\hu(\check\pa_i)$ with coefficients determined by $\omega_0$ only. Therefore no derivative of $\sfH$ appears when estimates are transferred in this direction.

\emph{The size of the derivatives.} For an integer $k\ge0$ we set
\begin{equation}\label{eq:Uk}
\begin{aligned}
|F|_{(k)}&:=\sum_{|K|\le k}\tau^{|K|}|\check\pa^KF|&&(\xi\ge\tfrac12\theta_{\rm f}),\\
|F|_{(k)}&:=\sum_{|I|\le k}|\sfD^IF|,\qquad\sfD^I:=\pa_a^{i}\pa_b^{j}\Omega^{L},\quad|I|=i+j+|L|&&(\xi\le\theta_{\rm f}).
\end{aligned}
\end{equation}
Here $K$ is a multi-index with respect to $\check x$, $\Omega^L$ is a product of $|L|$ of the fields $\Omega_{ij}$ (which act on tensors on $\Sph^2$ by Lie derivatives), and $\pa_a=u\pa_u$, $\pa_b=v\pa_v$ are the derivatives in the coordinates $(a,b,\omega_0)$. For $\xi\le\theta_{\rm f}$, the fields $\pa_a,\pa_b,\Omega_{ij}$ and the fields $S,\Omega_{ij},\Omega_{0i}$ can be written as linear combinations of each other with coefficients which are smooth functions of $\xi$ and $\omega_0$. For $\frac12\theta_{\rm f}\le\xi\le\theta_{\rm f}$, the two definitions give the same size up to constant factors depending on $\theta_{\rm f}$ and $k$. We also use the quantity obtained by adding the derivatives of order $k+1$, where, for the rotations in $\xi\le\theta_{\rm f}$, only those multiplied by $\xi$ are added:
\begin{equation}\label{eq:Ustar}
\begin{aligned}
|F|_{(k)*}&:=|F|_{(k)}+\sum_{|I|\le k}\Bigl\{|\pa_a\sfD^IF|+|\pa_b\sfD^IF|+\xi\sum_{i<j}|\Omega_{ij}\sfD^IF|\Bigr\}&&(\xi\le\theta_{\rm f}),\\
|F|_{(k)*}&:=|F|_{(k+1)}&&(\xi>\theta_{\rm f}).
\end{aligned}
\end{equation}

\emph{The proposition on the fluid.} We continue to use $N$, $\mathsf a$, $C_\delta$, $\mathsf I$, $\delta$, $\delta_*$ and the conditions \ref{it:dsize1}, \ref{it:dsize2}, \ref{it:dsize3} of Section~\ref{subsec:mscale}.

\begin{proposition}\label{prop:fluid}
There is a $\theta_N\in(0,\frac14]$, depending only on $N$, such that the following holds. Let $0<\theta_{\rm f}\le\theta_N$. For every $C_2\ge1$ there are $\delta_2>0$ and $C_3\ge1$ (depending only on $N$, $\mathsf a$, $C_\delta$, $\theta_{\rm f}$, $C_2$) with the following property. Let $c\ge32$, $\mathsf I\supset[1,c]$, $\delta_*\le\delta_2$, and let $g$, $q$ be a smooth solution of \eqref{II:eq:ricq} on $\cD_c$. Suppose that \eqref{eq:wavegauge} holds, that $\sfH^{uu}=\sfH^{uA}=0$ at $u=1$, that \eqref{eq:pw1} and \eqref{eq:pw2} with $C=C_2$, \eqref{eq:force0}, \eqref{eq:force1} hold, and that
\begin{equation}\label{eq:F1}
|\bU|_{(N+1)}\le\delta_*\qquad(\text{on }\cD_{32}\text{ and on }\cD_c\cap\{u=1\})
\end{equation}
holds. Then \eqref{eq:Uinlow} of Lemma~\ref{lem:fin} holds in the part $\xi\ge\frac12\theta_{\rm f}$ of $\cD_c$, and \eqref{eq:Uoutlow} of Lemma~\ref{lem:foutlow} holds in the part $\xi\le\theta_{\rm f}$, with $A_1$, $A_2$ replaced by $C_3$, and in the latter part the quantity $\sfa$ of \eqref{eq:flowc} is positive. In particular, on $\cD_c$,
\begin{equation}\label{eq:Ulow}
|\bU|_{(N-8)}\le C_3\,\delta_*.
\end{equation}
Moreover, for all $v_0\in\mathsf I$,
\begin{equation}\label{eq:Uhigh}
\int_{\cD_c}\omega_{v_0}\,|\bU|_{(N)*}^2\,d^4\check x\le C_3.
\end{equation}
\end{proposition}
Among the assumptions, \eqref{eq:F1} on $\cD_{32}$, a region of fixed size, is obtained in Section~\ref{sec:start} from the fact that the solution near the vertex of the light cone is close to a fluid expanding in flat spacetime (Proposition~\ref{prop:start}). In \eqref{eq:Uhigh} we use $d^4\check x=(uv)^{-4}dx$ rather than the volume $dx$ with respect to $x$, in order to allow $\bU$ not to approach 0 at the future end $\check x\to0$.

The reason why, in \eqref{eq:Uhigh}, the highest-order derivatives with respect to rotations near the light cone carry the factor $\xi$ is as follows. Among the forces which change the velocity $\sfs$ of the fluid in the rotational directions there is $\xi^{-1}\Omega_{ij}\sfH^{uu}$. In its first derivatives, $\sfH^{uu}$ has an extra smallness of the order of $\xi$. By \eqref{eq:force0} and \eqref{eq:force1}, this force can be estimated together with its derivatives of order at most $N$. However, these two bounds do not control the quantity obtained by applying $N+1$ rotations to this force, since it contains the product of $\xi^{-1}$ and the result of applying $N+2$ rotations to $\sfH^{uu}$. If one of the $N+1$ derivatives is $\pa_a$ or $\xi\Omega_{ij}$, the quantity can be estimated by \eqref{eq:force0}, \eqref{eq:force1} and \eqref{eq:gaugeframe} (Lemma~\ref{lem:Lbounds}(ii)). The derivatives of $\bU$ with respect to $\pa_b$ are then estimated by means of the equations of the fluid themselves (see \eqref{eq:UbN}). For this reason, at the highest order, we estimate the rotations of $\bU$ only with the factor $\xi$. This is why only $S$ and $\Kc_\lambda$ were used for the highest order of derivatives in the preceding section.

\subsection{The region away from the light cone}\label{subsec:finner}
In the inverted coordinates, the equations of the fluid are symmetric hyperbolic equations whose coefficients are close to constants. Since the far future corresponds to $\tau\to0$, we estimate with powers of $\tau$ as weights. In Section~\ref{sec:global}, a hypersurface on which $t$ is constant appears as one more part of the boundary of the region. In order to treat this as well, we state the result for the part $t\ge t_1$, with $t_1\ge0$. In this section it is used with $t_1=0$. We set
\begin{equation}\label{eq:Din}
\cD^{\rm in}:=\cD_c\cap\bigl\{\xi\ge\tfrac12\theta_{\rm f},\ t\ge t_1\bigr\}.
\end{equation}
Since $\xi=\check v/\check u$, the condition $\xi\ge\frac12\theta_{\rm f}$ reads, in the inverted coordinates,
\[
\check r\le y_1\tau,\qquad y_1:=\frac{1-\frac12\theta_{\rm f}}{1+\frac12\theta_{\rm f}}\ge\frac79.
\]
In this region the ratios of $u$, $v$, $t$, $\tau^{-1}$ are bounded from above and below by constants determined by $\theta_{\rm f}$. The sound speed in the fluid is $\frac1{\sqrt3}<y_1$, so that nothing enters through the lateral boundary $\check r=y_1\tau$. Therefore the fluid in this region can be estimated independently of the exterior region.

We write $\eta^{\mu\nu}+h^{\mu\nu}$ for the components of $\hg^{\mu\nu}$ in the inverted coordinates. By \eqref{eq:hatginv},
\[
h^{\mu\nu}=R_\alpha{}^\mu R_\beta{}^\nu\,\sfH^{\alpha\beta},\qquad R_\alpha{}^\mu:=uv\,\pa_\alpha\check x^\mu
\]
where $R_\alpha{}^\mu$ are homogeneous functions of $x$ of degree 0, smooth in $uv>0$. On $\cD^{\rm in}$, the fields $t\pa_\mu$, $\tau\check\pa_\mu$, $Z$ can be written as linear combinations of each other with coefficients which are smooth homogeneous functions of degree 0. We denote by $\check\pa^k$ all the partial derivatives of order $k$.

\begin{lemma}\label{lem:fin}
For $0<\theta_{\rm f}\le\frac14$ and $A\ge1$ there are $\delta_2>0$ and $A_1\ge1$ (depending only on $N$, $\mathsf a$, $C_\delta$, $\theta_{\rm f}$, $A$) such that the following holds. Let $t_1\ge0$, $c\ge\max\{32,4t_1\}$, $\mathsf I\supset[\max\{1,\frac12\theta_{\rm f}t_1\},c]$, $\delta_*\le\delta_2$. Suppose that a smooth $\sfH$ on $\cD^{\rm in}$ and a smooth solution $(\varsigma,\hu)$ of \eqref{eq:fl1} satisfy the following two conditions.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{it:fina} (The metric.) For $v_0\in\mathsf I$ with $2t_1\le v_0\le c$,
\begin{equation}\label{eq:hin}
\sum_{k\le N-3}\tau^k|\check\pa^kh|\le A\,\delta(\tau^{-1}),\qquad\sum_{k\le N+2}\int_{\cD^{\rm in}}\omega_{v_0}\,\tau^{2k-4}|\check\pa^kh|^2d^4\check x\le A.
\end{equation}
\item\label{it:finb} (The initial values.) At the points of $\cD^{\rm in}$ where $u=1$, or $\varpi\le\max\{32,4t_1\}$, or $t\le2t_1$,
\begin{equation}\label{eq:finstart}
|\bU|\le A\,\delta_*,\qquad\tau^k|\check\pa^k\bU|\le A\,\delta(\tau^{-1})\quad(1\le k\le N+1).
\end{equation}
\end{enumerate}
Then, on the whole of $\cD^{\rm in}$,
\begin{equation}\label{eq:Uinlow}
|\bU|\le A_1\delta_*,\qquad\tau^k|\check\pa^k\bU|\le A_1\,\delta(\tau^{-1})\quad(1\le k\le N-3)
\end{equation}
and, for $v_0\in\mathsf I$ with $2t_1\le v_0\le c$,
\begin{equation}\label{eq:Uinhigh}
\sum_{2\le k\le N+1}\int_{\cD^{\rm in}}\omega_{v_0}\,\tau^{2k-4}|\check\pa^k\bU|^2d^4\check x+\int_{\cD^{\rm in}}\omega_{v_0}\,|\bU|_{(N+1)}^2d^4\check x\le A_1.
\end{equation}
\end{lemma}
When $t_1=0$, \ref{it:fina} follows, after changing constants, from \eqref{eq:pw1} and from \eqref{eq:force0} on $\cD^{\rm in}$. This is because $d^4\check x=(uv)^{-4}dx$, and on $\cD^{\rm in}$ the quantity $\cR[\,\cdot\,]$ of \eqref{eq:Rdef} bounds the size of all the second derivatives up to a constant factor depending on $\theta_{\rm f}$. Moreover, when $t_1=0$, \ref{it:finb} follows from \eqref{eq:F1}. Indeed, at the points of $\cD^{\rm in}$ where $u=1$ or $\varpi\le32$, $v$ is bounded by a constant depending on $\theta_{\rm f}$, so that $\delta_*\le C\delta(\tau^{-1})$ by Lemma~\ref{lem:weight}(iv).
\begin{proof}
In this proof, $C$ denotes a constant depending only on $N,\mathsf a,C_\delta,\theta_{\rm f}$, and we write $C(A)$ for one which depends also on $A$. At the points of $\cD^{\rm in}$, $\tau^{-1}$ lies between $\max\{1,\frac12\theta_{\rm f}t_1\}$ and $c$, and hence belongs to $\mathsf I$. Let $v_0\in\mathsf I$ with $2t_1\le v_0\le c$, and set $\widetilde\omega:=\omega_{v_0}(\tau^{-1})$. This differs from $\omega_{v_0}(v)$ only by a constant factor. By Lemma~\ref{lem:weight}(ii), $\widetilde\omega\,\delta(\tau^{-1})^2\le1$ and $\int\widetilde\omega\,\delta(\tau^{-1})^2\frac{d\tau}\tau\le16$.

\emph{Step 1: the differentiated equations and the energy current.} We use the components in the inverted coordinates. For a multi-index $K$ with $|K|=k\ge1$, we set $\varsigma_K:=\check\pa^K\varsigma$, $\hu_{K,\nu}:=\check\pa^K\hu_\nu$. Differentiating the first two equations of \eqref{eq:fl1}, we obtain
\begin{equation}\label{eq:flK}
3\hu^\mu\check\pa_\mu\varsigma_K+\hg^{\mu\nu}\check\pa_\mu\hu_{K,\nu}=\mathsf f_K,\qquad\hu^\mu\check\pa_\mu\hu_{K,\nu}+\check\pa_\nu\varsigma_K+\hu_\nu\hu^\mu\check\pa_\mu\varsigma_K=\mathsf f_{K,\nu}.
\end{equation}
Here $\mathsf f_K$, $\mathsf f_{K,\nu}$ are linear combinations, with coefficients which are smooth functions of $(h,\bU)$, of products of the following two types, where $k_0+\dots+k_m=k+1$, $k_j\ge1$: (I) products of two or more derivatives $\check\pa^{k_j}$ of $h$ or $\bU$ in which every $k_j$ is at most $k$; (II) $\check\pa^{k+1}h$.

The tensor $\sfk^{\alpha\beta}:=\hg^{\alpha\beta}+2\hu^\alpha\hu^\beta$ is positive definite. We set
\begin{equation}\label{eq:JK}
\cJ_K^\mu:=\hu^\mu\bigl(3\varsigma_K^2+\sfk^{\alpha\beta}\hu_{K,\alpha}\hu_{K,\beta}\bigr)+2\varsigma_K(\hg^{\mu\nu}+\hu^\mu\hu^\nu)\hu_{K,\nu}.
\end{equation}
If we add the product of the second equation of \eqref{eq:flK} with $\sfk^{\alpha\beta}\hu_{K,\alpha}$, the product of the first equation with $\varsigma_K$, and the product of the second equation with $\varsigma_K\hu^\nu$, then the products containing derivatives of $\varsigma_K$ and $\hu_K$ combine into half of the divergence of $\cJ_K$, up to terms in which the coefficients are differentiated (we use $\hu^\nu(\check\pa_\nu\varsigma_K+\hu_\nu\hu^\mu\check\pa_\mu\varsigma_K)=0$ and $\sfk^{\alpha\beta}(\delta_\beta^\mu+\hu_\beta\hu^\mu)=\hg^{\alpha\mu}+\hu^\alpha\hu^\mu$). Hence
\begin{equation}\label{eq:divJK}
\bigl|\check\pa_\mu\cJ_K^\mu\bigr|\le C\Bigl(|\mathsf f_K|+\sum_\nu|\mathsf f_{K,\nu}|\Bigr)|\bU_K|+C(|\check\pa h|+|\check\pa\bU|)|\bU_K|^2,\qquad\bU_K:=(\varsigma_K,\hu_{K,\cdot}).
\end{equation}

Let $|\chi_\perp|$ denote the length of the part of a covector $\chi$ orthogonal to $\hu$. Then $\cJ_K(\chi)$ is a positive definite quadratic form in $\bU_K$ when $|\chi_\perp|<\sqrt3\,\hu^\mu\chi_\mu$. If $|h|$, $|\bU|$ are small, this holds for $\chi=-d\tau$, $dt$, $d\varpi$, $d\check u$. Indeed, when $\sfH=0$, these are the differentials of functions which increase toward the future, and they are timelike or null, so that $|\chi_\perp|\le\hu^\mu\chi_\mu$ if also $\bU=0$. Since $y_1>\frac1{\sqrt3}$, it also holds for the outward covector $\chi=d(\check r-y_1\tau)$ of the lateral boundary.

\emph{Step 2: the weighted estimate.} Let $2\le k\le N+1$ and set $\mathsf w_k:=\widetilde\omega\,\tau^{2k-3}$. Since $|\tau\,d\widetilde\omega/d\tau|\le\frac14\widetilde\omega$ by Lemma~\ref{lem:weight}(i), we have $d\mathsf w_k=m\,\widetilde\omega\,\tau^{2k-4}d\tau$ with $m\ge2k-3-\frac14\ge\frac34$. Hence $\cJ_K(d\mathsf w_k)\le-c_0\widetilde\omega\,\tau^{2k-4}|\bU_K|^2$ ($c_0>0$ is a numerical constant). When $\check\pa_\mu(\mathsf w_k\cJ_K^\mu)$ is integrated over $\cD^{\rm in}$, the terms from the lateral boundary $\check r=y_1\tau$ and from the hypersurface $\varpi=c$ are nonnegative. The terms from $u=1$ and $t=t_1$ are bounded by \eqref{eq:finstart}. Indeed, $\mathsf w_k|\bU_K|^2\le A^2\,\widetilde\omega\,\delta(\tau^{-1})^2\tau^{-3}\le A^2\tau^{-3}$; on $u=1$ we have $\tau\ge C^{-1}$, and the area in the inverted coordinates of the part of the hypersurface $t=t_1$ contained in $\cD^{\rm in}$ is at most $C\,t_1^{-3}$. Therefore, if $\tau(|\check\pa h|+|\check\pa\bU|)$ is small compared with $c_0$, then
\begin{equation}\label{eq:AK}
\mathsf e_k:=\sum_{|K|=k}\int_{\cD^{\rm in}}\widetilde\omega\,\tau^{2k-4}|\bU_K|^2d^4\check x\le C(A)+C\sum_{|K|=k}\int_{\cD^{\rm in}}\widetilde\omega\,\tau^{2k-2}\Bigl(|\mathsf f_K|^2+\sum_\nu|\mathsf f_{K,\nu}|^2\Bigr)d^4\check x.
\end{equation}

\emph{Step 3: estimate of the right-hand side.} Assume that \eqref{eq:Uinlow} holds with $A_1$ replaced by $2A_1$ (the provisional bounds). We take $\delta_*$ small depending on $A$ and $A_1$. By \eqref{eq:hin}, the contribution of the terms (II) to \eqref{eq:AK} is at most $C(A)$. In a product of type (I), at most one factor has $k_j>\frac{k+1}2$, and since $\frac{N+2}2\le N-3$, the other factors are at most $C(A,A_1)\,\delta(\tau^{-1})\,\tau^{-k_j}$ by \eqref{eq:hin} and the provisional bounds. When there is a factor with $k_j\ge2$, we keep one with the largest $k_j$ and estimate the others pointwise; then the contribution is at most $C(A,A_1)\delta_*^2\bigl(1+\sum_{2\le j\le k}\mathsf e_j\bigr)$. When all the factors are $\check\pa\bU$, $\check\pa h$, there are two or more factors, so that, by the pointwise estimates and $\int\widetilde\omega\,\delta(\tau^{-1})^2\frac{d\tau}\tau\le16$, the contribution is at most $C(A,A_1)\delta_*^2$. Therefore, if $\delta_*$ is small, $\sum_{2\le k\le N+1}\mathsf e_k\le C(A)$. This constant does not depend on $A_1$.

\emph{Step 4: pointwise estimates.} At the points with $t\le2t_1$ we have \eqref{eq:finstart}. Take a point $x_0$ of $\cD^{\rm in}$ with $t>2t_1$, and let $v_0$ be the value of $v$ there. The cone with vertex $x_0$ used in the proof of Lemma~\ref{lem:Msob} extends, near the light cone, in the direction in which $\xi$ increases, and, away from it, lies in the region $\xi\ge\frac18$, and on it $t\ge\frac35t_0>t_1$ ($t_0$ is the value of $t$ at $x_0$). Hence this cone is contained in $\cD^{\rm in}$. On it $\widetilde\omega\ge C^{-1}\delta(v_0)^{-2}$ (Lemma~\ref{lem:weight}(iii)). Therefore, applying \eqref{eq:sob}, with this cone as the domain of integration, to $\check\pa^k\bU$, and noting that on $\cD^{\rm in}$ the quantity $u_0v_0^3$ is of the order of $\tau^{-4}$ and $dx$ is of the order of $\tau^{-8}d^4\check x$, we obtain from Step 3
\[
\tau^k|\check\pa^k\bU|\le C(A)\,\delta(\tau^{-1})\qquad(2\le k\le N-2).
\]

For $k=1$ and $k=0$, we go back to the past from the point $(\check x^0,\check x^i)$ keeping $\check x^i$ fixed. Then $\tau$ increases, $u$, $t$, $\varpi$ decrease, and $\check r\le y_1\tau$ is preserved, so that we arrive, staying within $\cD^{\rm in}$, at a point where $u=1$ or $t=2t_1$. Let $\tau_0$ be the value of $\tau$ there. By \ref{it:dsize2}, $\delta(\tau'^{-1})\le(\tau'/\tau)^{\mathsf a}\delta(\tau^{-1})$ ($\tau\le\tau'\le\tau_0$), so that, by \eqref{eq:finstart} and the estimate for $k=2$,
\[
|\check\pa\bU|\le A\frac{\delta(\tau_0^{-1})}{\tau_0}+C(A)\int_\tau^{\tau_0}\delta(\tau'^{-1})\frac{d\tau'}{\tau'^2}\le C(A)\frac{\delta(\tau^{-1})}\tau.
\]
From this and \ref{it:dsize1},
\[
|\bU|\le A\,\delta_*+C(A)\int_\tau^{\tau_0}\delta(\tau'^{-1})\frac{d\tau'}{\tau'}\le C(A)\,\delta_*.
\]
Taking $A_1$ larger than $A$ and these constants $C(A)$, we have obtained bounds stronger than the provisional ones.

\emph{Step 5: continuity.} Consider the set of all $c'$ with $\max\{32,4t_1\}\le c'\le c$ such that the provisional bounds hold on $\cD^{\rm in}\cap\{\varpi\le c'\}$. By \eqref{eq:finstart}, $c'=\max\{32,4t_1\}$ belongs to this set. Steps 1 to 4 remain valid with $c$ replaced by $c'$, so that for $c'$ in the set the bounds with $A_1$ itself hold. Since the solution is smooth, the set of such $c'$ is open and closed in $[\max\{32,4t_1\},c]$. Hence $c'=c$ also belongs to it, and we obtain \eqref{eq:Uinlow} and the bound for the first term of \eqref{eq:Uinhigh}. In the second term of \eqref{eq:Uinhigh}, the part with derivatives of order $k\ge2$ is bounded by the first term since $\tau\le1$. The part with $k\le1$ follows from $|\bU|+\tau|\check\pa\bU|\le C(A)\delta_*$ and the fact that, by \ref{it:dsize3},
\[
\int_{\cD^{\rm in}}\widetilde\omega\,\delta_*^2\,d^4\check x\le C\delta_*^2\int\widetilde\omega\,\tau^3d\tau\le C\delta_*^2\int_{\mathsf I}\omega_{v_0}(v)\frac{dv}{v^2}\le C.
\]
\end{proof}

\subsection{The equations near the light cone}\label{subsec:fouter}
In this subsection we rewrite the equations of the fluid, in the region $\xi\le\theta_{\rm f}$, as symmetric hyperbolic equations whose coefficients are smooth up to and including $\xi=0$ and whose coefficient of $\pa_b$ is positive definite (Lemma~\ref{lem:fsys}). The main point is to eliminate, by means of the normalization, the component of the velocity which can become large near the light cone.

The coordinates are $(a,b,\omega_0)$, with $a=\log u$, $b=\log v$, $\xi=e^{a-b}$. We set $\epsilon:=\frac ur=\frac{2\xi}{1-\xi}$. The components of $\sfH$ are those with respect to the frame $(du,dv,e^A)$; we regard $\sfH^{uA}$, $\sfH^{vA}$ as vector fields on $\Sph^2$ and $\sfH^{AB}$ as a tensor field of rank 2 on $\Sph^2$ (they are viewed as components with respect to the frame $E_A$). In this section, $\nabla\!\!\!\!/$ denotes the covariant derivative with respect to the standard metric of the unit sphere. We set
\begin{equation}\label{eq:mdef}
\begin{gathered}
\sfm^{uu}:=\xi^{-1}\sfH^{uu},\qquad\sfm^{uA}:=\xi^{-1}\sfH^{uA},\qquad\sfM:=\bigl(\sfm^{uu},\sfm^{uA},\sfH^{uv},\sfH^{vv},\sfH^{vA},\sfH^{AB}\bigr),\\
G^{uv}=-2+\sfH^{uv},\qquad G^{AB}=\delta^{AB}+\sfH^{AB}.
\end{gathered}
\end{equation}
If \eqref{eq:pw1} and \eqref{eq:pw2} hold, then $|\sfM|\le C\delta(v)$.

\emph{The normalization.} Set $\sfz:=\xi\,\hu(\pa_{\check v})$. By $d\check u=u^{-2}du$, $d\check v=v^{-2}dv$ and \eqref{eq:hatginv}, the third equation of \eqref{eq:fl1} multiplied by $\xi$ is
\begin{equation}\label{eq:Nrm}
\begin{gathered}
\xi+\cP=0,\\
\cP:=\sfm^{uu}\sfp^2+2G^{uv}\sfp\sfz+\xi\bigl\{\sfH^{vv}\sfz^2+2\sfm^{uA}\sfp\,\sfs_A+2\sfH^{vA}\sfz\,\sfs_A+G^{AB}\sfs_A\sfs_B\bigr\}.
\end{gathered}
\end{equation}
At $\xi=0$, $\sfM=0$, $\sfp=-\frac12$, $\sfs=0$, $\sfz=0$, the derivative of the left-hand side with respect to $\sfz$ is $2G^{uv}\sfp=2\ne0$. Hence, by the implicit function theorem, in the range where $\xi$, $|\sfM|$, $|\bU|$ are small, the root $\sfz$ close to 0 is a smooth function of $(\xi,\sfM,\bU)$; since it is 0 when $\xi=\sfm^{uu}=0$, it has the form
\begin{equation}\label{eq:zsmall}
\sfz=\xi\sfz_1+\sfm^{uu}\sfz_2,\qquad\sfz_1,\sfz_2\text{ smooth functions of }(\xi,\sfM,\bU).
\end{equation}
Since $\xi^{-1}\sfm^{uu}$ need not be bounded as $\xi\to0$, neither need the quantity $\hu(\pa_{\check v})=\xi^{-1}\sfz$, but only $\sfz$ appears in the formulas below. Setting
\begin{equation}\label{eq:flowc}
\begin{gathered}
\sfa:=G^{uv}\sfp+\xi(\sfH^{vv}\sfz+\sfH^{vA}\sfs_A),\qquad\sfy:=\sfm^{uu}\sfp+G^{uv}\sfz+\xi\sfm^{uA}\sfs_A,\\
\sfy^A:=\sfm^{uA}\sfp+\sfH^{vA}\sfz+G^{AB}\sfs_B
\end{gathered}
\end{equation}
we can write the velocity vector of the fluid as
\begin{equation}\label{eq:flowvec}
\frac1v\hu^\mu\pa_\mu=\sfa\,\pa_b+\sfy\,\pa_a+\epsilon\,\sfy^A\nabla\!\!\!\!/_A=:\fd.
\end{equation}
Here $\sfa,\sfy,\sfy^A$ are smooth functions of $(\xi,\sfM,\bU)$, and $\sfa=1$, $\sfy=\xi$, $\sfy^A=0$ when $\sfM=0$, $\bU=0$. By \eqref{eq:zsmall}, $\sfy$ also has the form $\xi\sfy_1+\sfm^{uu}\sfy_2$. In other words, where $\xi$ and $\sfm^{uu}$ are small, the world lines of the fluid particles hardly move in $u$ and $\omega_0$: along them, $|da/db|\le C(\xi+|\sfm^{uu}|)$ and $|d\omega_0/db|\le C\xi$.

\emph{The choice of the root.} Since \eqref{eq:Nrm} is a quadratic equation in $\sfz$, there can be two roots. The quantity $\sfa$ is half the derivative of the left-hand side of \eqref{eq:Nrm} with respect to $\sfz$, so that for either root
\begin{equation}\label{eq:rootdisc}
\sfa^2=(G^{uv}\sfp+\xi\sfH^{vA}\sfs_A)^2-\xi\sfH^{vv}\bigl\{\xi+\sfm^{uu}\sfp^2+2\xi\sfm^{uA}\sfp\,\sfs_A+\xi G^{AB}\sfs_A\sfs_B\bigr\}.
\end{equation}
If $\xi$, $|\sfM|$, $|\bU|$ are small, the right-hand side is at least $\frac12$, so that $\sfa\ne0$. The root close to 0 is the one with $\sfa>0$.

Therefore, in order to know that the $\sfz$ of an actual solution is the root close to 0, it suffices to check that $\sfa>0$. Since $\sfa$ is continuous, we have $\sfa>0$ at every point which can be joined, by a curve within the range where $\xi$, $|\sfM|$, $|\bU|$ are small, to a point where $\sfa>0$. Where $\xi$ is close to $\theta_{\rm f}$, Lemma~\ref{lem:fin} shows that $\hu(\pa_{\check v})$ is close to $-\frac12$ and $\sfz$ is close to $-\frac12\xi$, so that $\sfa>0$. In the next subsection we join every point to such a point by a path along which $v$ decreases with $u$ and $\omega_0$ fixed.

\emph{The equations.} We write the first two equations of \eqref{eq:fl1} in these coordinates. The first equation multiplied by $v^{-1}$, the $\pa_a$ component of the second equation multiplied by $u/v$, and its $E_A$ component multiplied by $u/r$ are, in this order,
\begin{equation}\label{eq:fout}
\begin{aligned}
0&=3\fd\varsigma+\pa_b\sfa+\pa_a\sfy+\epsilon\nabla\!\!\!\!/_A\sfy^A+\epsilon\sfa-(3+\epsilon)\sfy-\tfrac12\fd\log|\det G|,\\
0&=\fd\sfp+\sfp\,\fd\varsigma+\xi\pa_a\varsigma+\tfrac12\sfN_a,\\
0&=\fd\sfs_A+\sfs_A\fd\varsigma+\epsilon\nabla\!\!\!\!/_A\varsigma+\bigl\{\tfrac12\epsilon\sfa-(1+\tfrac12\epsilon)\sfy\bigr\}\sfs_A+\tfrac12\sfN_A.
\end{aligned}
\end{equation}
Here
\begin{equation}\label{eq:Nforce}
\begin{aligned}
\sfN_a:={}&(\pa_a\sfm^{uu}-\sfm^{uu})\sfp^2+2(\pa_a\sfH^{uv})\sfp\sfz+\xi(\pa_a\sfH^{vv}+2\sfH^{vv})\sfz^2+2\xi\bigl(\pa_a\sfm^{uA}+(1+\tfrac12\epsilon)\sfm^{uA}\bigr)\sfp\,\sfs_A\\
&+2\xi\bigl(\pa_a\sfH^{vA}+(2+\tfrac12\epsilon)\sfH^{vA}\bigr)\sfz\,\sfs_A+\xi\bigl(\pa_a\sfH^{AB}+(2+\epsilon)G^{AB}\bigr)\sfs_A\sfs_B,\\
\sfN_A:={}&\frac2{1-\xi}\bigl\{(\nabla\!\!\!\!/_A\sfm^{uu})\sfp^2+2(\nabla\!\!\!\!/_A\sfH^{uv})\sfp\sfz\bigr\}\\
&+\epsilon\bigl\{(\nabla\!\!\!\!/_A\sfH^{vv})\sfz^2+2(\nabla\!\!\!\!/_A\sfm^{uB})\sfp\,\sfs_B+2(\nabla\!\!\!\!/_A\sfH^{vB})\sfz\,\sfs_B+(\nabla\!\!\!\!/_A\sfH^{BC})\sfs_B\sfs_C\bigr\}.
\end{aligned}
\end{equation}
This is obtained as follows. Since $\pa_{\check u}=u\,\pa_a$, $\pa_{\check v}=v\,\pa_b$, the coordinate components of $\hu$ are
\[
\hu(\pa_a)=\frac{\sfp}u,\qquad\hu(\pa_b)=\frac{\sfz}u,\qquad\hu(E_A)=\frac r{uv}\,\sfs_A.
\]
Moreover, $2\pa_b\log r=2+\epsilon$, $2\pa_a\log r=-\epsilon$, and by \eqref{eq:flowvec} $\fd\log u=\sfy$, $\fd\log v=\sfa$.
\begin{itemize}[nosep]
\item The first equation is the divergence $\hn_\mu\hu^\mu$ written by means of the volume element $\frac12|\det g|^{-1/2}(uv)^{-3}r^2\,da\,db\,d\omega_0$ of $\hg$. Here $|\det G|=|\det g|$, $v^{-1}\pa_b(v\sfa)=\pa_b\sfa+\sfa$, $v^{-1}\pa_a(v\sfy)=\pa_a\sfy$.
\item In the second and third equations we use $\hu^\mu\hn_\mu\hu_\nu=\hu^\mu\pa_\mu\hu_\nu+\frac12(\pa_\nu\hg^{\alpha\beta})\hu_\alpha\hu_\beta$ (for the coordinate components). Since $\hg^{\alpha\beta}\hu_\alpha\hu_\beta=\xi^{-1}\cP$ with $\cP$ of \eqref{eq:Nrm}, the term containing derivatives of the metric is the derivative of $\xi^{-1}\cP$ taken with the coordinate components of $\hu$ fixed.
\item In the $\pa_a$ component, $u\,\fd(\sfp/u)=\fd\sfp-\sfp\sfy$, and the term containing derivatives of the metric is $\frac12(\pa_a\cP-\cP)$. In this differentiation the coordinate components of $\hu$ are fixed, so that $\pa_a\sfp=\sfp$, $\pa_a\sfz=\sfz$, $\pa_a\sfs_A=(1+\frac12\epsilon)\sfs_A$. The quantity $\sfN_a$ is $\pa_a\cP-\cP$ minus $2\sfp\sfy$.
\item In the $E_A$ components, $\fd\log\frac r{uv}=\frac12\epsilon\sfa-(1+\frac12\epsilon)\sfy$. The connection terms which appear when the coordinate derivatives are replaced by $\nabla\!\!\!\!/$ cancel between those from $\hu^\mu\pa_\mu\hu_\nu$ and those from the term containing derivatives of the metric. The term containing derivatives of the metric is $\frac12\epsilon\,\xi^{-1}\nabla\!\!\!\!/_A\cP$ with $\sfp,\sfz,\sfs$ fixed, and by $\epsilon/\xi=2/(1-\xi)$ it is equal to $\frac12\sfN_A$.
\end{itemize}
The $\pa_b$ component of the second equation of \eqref{eq:fl1} is not written down. Since the left-hand side of this equation is orthogonal to $\hu$, this component follows from the others where $\sfa\ne0$. The formulas \eqref{eq:fout} and \eqref{eq:Nforce} were also compared with the original covariant formulas by computer (Appendix~\ref{app:check}).

\begin{lemma}\label{lem:fsys}
There is a numerical constant $\eps_\flat>0$ such that, in the range $\xi+|\sfM|+|\bU|\le\eps_\flat$, $\sfa>0$, \eqref{eq:fout} is equivalent to equations of the following form:
\begin{equation}\label{eq:fsys}
\sfA^b\pa_b\bU+\sfA^a\pa_a\bU+\epsilon\,\sfA^A\nabla\!\!\!\!/_A\bU=\sfB.
\end{equation}
Here $\sfA^b,\sfA^a,\sfA^A$ are symmetric matrices whose entries are smooth functions of $(\xi,\sfM,\bU)$, the matrix $\sfA^b$ is positive definite, and $\sfA^a=\xi\sfA_1+\sfm^{uu}\sfA_2$ ($\sfA_1,\sfA_2$ are also smooth functions). At $\sfM=0$, $\bU=0$, $\xi=0$, the quadratic form of $\sfA^b$ is $\langle\dot\bU,\sfA^b\dot\bU\rangle=3\dot\varsigma^2-4\dot\varsigma\dot\sfp+4\dot\sfp^2+|\dot\sfs|^2$, where $\dot\bU=(\dot\varsigma,\dot\sfp,\dot\sfs)$ denotes an arbitrary vector. If we set
\begin{equation}\label{eq:Llist}
\sfL:=\bigl(\sfM,\ \pa_b\sfH,\ \nabla\!\!\!\!/\sfH,\ \pa_a\sfH,\ \xi^{-1}\pa_a\sfH^{uu},\ \xi^{-1}\pa_a\sfH^{uA},\ \nabla\!\!\!\!/\sfm^{uu}\bigr)
\end{equation}
(here $\pa_b\sfH$ and so on stand for the list of the derivatives of all the components with respect to the frame), then $\sfB$ is a smooth function of $(\xi,\bU,\sfL)$ of the form $\sfB=\xi\sfB_1\bU+\sfB_2\sfL$ ($\sfB_1,\sfB_2$ are smooth functions of $(\xi,\bU,\sfL)$).
\end{lemma}
\begin{proof}
\emph{Step 1: the inner product of variations of the velocity.} With $\xi$ and $\sfM$ fixed, we differentiate with respect to $(\sfp,\sfs)$ in the direction $(\dot\sfp,\dot\sfs)$, and write $\dot\sfz,\dot\sfa,\dot\sfy,\dot\sfy^A$ for the derivatives of $\sfz,\sfa,\sfy,\sfy^A$ and $\psi$ for the derivative of the covector $\hu$. The derivative of \eqref{eq:Nrm} is
\begin{equation}\label{eq:zdot}
\sfy\,\dot\sfp+\sfa\,\dot\sfz+\xi\,\sfy^A\dot\sfs_A=0
\end{equation}
and this expresses that $\psi$ is orthogonal to $\hu$. The components of the vector $\hg^{\mu\nu}\psi_\nu$, multiplied by $v^{-1}$, are $(\dot\sfa,\dot\sfy,\epsilon\dot\sfy^A)$. We regard the inner product $\hg^{\mu\nu}\psi_\mu\psi'_\nu$ of $\psi$, $\psi'$, corresponding to two directions $(\dot\sfp,\dot\sfs)$, $(\dot\sfp',\dot\sfs')$, as a bilinear form in $(\dot\sfp,\dot\sfs)$, $(\dot\sfp',\dot\sfs')$ and denote it by $\sfQ$. Then
\begin{equation}\label{eq:Qform}
\begin{aligned}
\xi\,\sfQ={}&\sfm^{uu}\dot\sfp\dot\sfp'+G^{uv}(\dot\sfz\dot\sfp'+\dot\sfp\dot\sfz')\\
&+\xi\bigl\{\sfm^{uA}(\dot\sfs_A\dot\sfp'+\dot\sfp\dot\sfs'_A)+\sfH^{vv}\dot\sfz\dot\sfz'+\sfH^{vA}(\dot\sfs_A\dot\sfz'+\dot\sfz\dot\sfs'_A)+G^{AB}\dot\sfs_A\dot\sfs_B'\bigr\}.
\end{aligned}
\end{equation}

We show that $\sfQ$ is a smooth function of $(\xi,\sfM,\bU)$ up to and including $\xi=0$. By \eqref{eq:zdot}, $\dot\sfz=-\sfa^{-1}\sfy\dot\sfp+O(\xi)$, so that the value of the right-hand side of \eqref{eq:Qform} at $\xi=0$ is $\dot\sfp\dot\sfp'$ multiplied by
\[
\sfa^{-1}(\sfm^{uu}\sfa-2G^{uv}\sfy)=-\sfa^{-1}G^{uv}(\sfm^{uu}\sfp+2G^{uv}\sfz)=-\sfa^{-1}G^{uv}\sfp^{-1}(\sfm^{uu}\sfp^2+2G^{uv}\sfp\sfz)
\]
which is 0 by \eqref{eq:Nrm}. Hence the right-hand side is divisible by $\xi$. At $\sfM=0$, $\bU=0$ we have $\sfz=-\frac\xi2$, $\sfa=1$, $\sfy=\xi$, $\dot\sfz=-\xi\dot\sfp$, so that $\sfQ=4\dot\sfp\dot\sfp'+\dot\sfs\cdot\dot\sfs'$, which is positive definite.

\emph{Step 2: the derivative terms take a symmetric form.} In the derivative terms of the first equation of \eqref{eq:fout}, the derivatives of $\sfa,\sfy,\sfy^A$ are sums of the parts coming from the derivatives of $(\sfp,\sfs)$ and the parts coming from the derivatives of $\xi$ and $\sfM$. We add the first equation multiplied by $\dot\varsigma$ and the inner product with respect to $\sfQ$ of the right-hand sides of the second and third equations, listed together, with $(\dot\sfp,\dot\sfs)$. The inner product of the covector $\pa_\nu\varsigma+\hu_\nu\hu^\mu\pa_\mu\varsigma$, which is orthogonal to $\hu$, with $\psi$ is $\hg^{\mu\nu}\psi_\nu\pa_\mu\varsigma$, and hence, multiplied by $v^{-1}$, it is $\dot\sfa\pa_b\varsigma+\dot\sfy\pa_a\varsigma+\epsilon\dot\sfy^A\nabla\!\!\!\!/_A\varsigma$. Therefore, writing $\dot\bU=(\dot\varsigma,\dot\sfp,\dot\sfs)$, the matrices of the derivative terms are the symmetric matrices given by
\begin{equation}\label{eq:Amat}
\begin{gathered}
\langle\dot\bU,\sfA^b\dot\bU\rangle=\sfa(3\dot\varsigma^2+\sfQ)+2\dot\varsigma\dot\sfa,\qquad\langle\dot\bU,\sfA^a\dot\bU\rangle=\sfy(3\dot\varsigma^2+\sfQ)+2\dot\varsigma\dot\sfy,\\
\langle\dot\bU,\sfA^A\dot\bU\rangle=\sfy^A(3\dot\varsigma^2+\sfQ)+2\dot\varsigma\dot\sfy^A.
\end{gathered}
\end{equation}
At $\sfM=0$, $\bU=0$, $\xi=0$ we have $\dot\sfa=-2\dot\sfp$, so that $\sfA^b$ is as stated and is positive definite ($3\cdot4>2^2$). The quantity $\sfy$ has the form $\xi\sfy_1+\sfm^{uu}\sfy_2$, and by \eqref{eq:zdot} and the formula for $\sfy$, so does $\dot\sfy$; hence $\sfA^a$ has the stated form.

\emph{Step 3: the remaining terms.} The quantity $\sfB$ is the remaining terms multiplied by $-1$. The derivatives of $\sfH$ which appear when $\sfa,\sfy,\sfy^A$ are differentiated with respect to $\xi$ and $\sfM$, and those which appear in \eqref{eq:Nforce} and in $\fd\log|\det G|$, are sums of components of $\sfL$ multiplied by smooth functions of $(\xi,\bU,\sfM)$. Indeed, $\pa_a\sfm^{uu}=\xi^{-1}\pa_a\sfH^{uu}-\sfm^{uu}$; $\pa_b\sfm^{uu}$, $\pa_b\sfm^{uA}$ appear only in $\pa_b\sfa$, where they are multiplied by $\xi$; and $\nabla\!\!\!\!/\sfm^{uA}$ is multiplied by $\epsilon$. When $\sfL=0$, $\sfB$ is a smooth function of $(\xi,\bU)$, which is 0 at $\bU=0$ (because $\sfH=0$, $\bU=0$ is a solution) and is also 0 at $\xi=0$ (when $\sfM=0$, the terms in \eqref{eq:fout} which do not contain derivatives have a factor $\xi$, $\epsilon$ or $\sfy$, and $\pa_a\sfy$ and $\pa_b\sfa$, differentiated with $\bU$ fixed, also have a factor $\xi$). Hence $\sfB$ has the stated form.
\end{proof}

\emph{Estimates for the quantities of the metric.} We bound the size of $\sfL$ and its derivatives, which appear in the next subsection, by the quantities estimated in the preceding section. For $\xi\le\theta_{\rm f}$ we set
\begin{equation}\label{eq:Lambdadef}
\begin{aligned}
\Lambda&:=\sum_{|I|\le N}\Bigl\{|\sfD^I\sfL|+|\pa_a\sfD^I\sfL|+\xi\sum_{i<j}|\Omega_{ij}\sfD^I\sfL|+|\pa_b\sfD^I\sfH|\Bigr\},\\
\Lambda_0&:=\sum_{|J|\le N}\Bigl\{|\sfH_J|+v|\bar\pa\sfH_J|+u|\pa\sfH_J|+v^2\cR[\sfH_J]+\xi^{-1}|\sfH_J|_-+\xi^{-1}\sum_{i<j}|\Omega_{ij}(\sfH_J^{uu})|\Bigr\}.
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:Lbounds}
Suppose that $\sfH$ satisfies \eqref{eq:wavegauge} near a point with $\xi\le\theta_{\rm f}$. Then the following hold at that point. The constant $C$ depends only on $N$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $|I|\le N+1$, $\sfD^I(\sfH^{uu})$ is a linear combination of $\sfH_J^{uu}$, $\xi\sfH_J^{uA}$, $\xi^2\sfH_J^{bc}$ ($|J|\le|I|$) with coefficients which are smooth functions of $(\xi,\omega_0)$, and
\begin{equation}\label{eq:DIH}
|\sfD^I(\sfH^{uu})|+|\sfD^I(\sfH^{uA})|\le C\sum_{|J|\le|I|}\bigl\{|\sfH_J|_-+\xi|\sfH_J|\bigr\}.
\end{equation}
For the other components, $\sfD^I$ is a similar linear combination of components of $\sfH_J$ ($|J|\le|I|$).
\item $\Lambda\le C\Lambda_0$.
\item Let $A\ge1$. If \eqref{eq:pw1}, \eqref{eq:pw2} hold at that point with $C=A$, then $|\sfL|_{(N-5)}\le CA\,\delta(v)$.
\end{enumerate}
\end{lemma}
Squaring the inequality in (ii), multiplying by $\omega/v^4$ and integrating, we obtain, when \eqref{eq:force0} and \eqref{eq:force1} hold,
\begin{equation}\label{eq:Lhigh}
\int_{\cD_c\cap\{\xi\le\theta_{\rm f}\}}\frac\omega{v^4}\Lambda^2dx\le C\,C_2\qquad(\omega=\omega_{v_0},\ v_0\in\mathsf I).
\end{equation}
\begin{proof}
\emph{(i)} The fields $\pa_a,\pa_b,\Omega_{ij}$ are linear combinations of the fields $Z$ with coefficients which are smooth functions of $(\xi,\omega_0)$. When $\cL_Z$ acts on the elements $du,dv,e^A$ of the frame, $du$ becomes a linear combination of $du$ and $\xi e^A$, $e^A$ a linear combination of $e^B,du,\xi dv$, and $dv$ a linear combination of $dv,e^A$ (the coefficients are smooth functions of $(\xi,\omega_0)$; for example, $\cL_{\Omega_{0i}}du=-\omega^idu-\frac ur\sum_Ae_A^ie^A$). It suffices to repeat this.

\emph{(ii) The terms with one derivative fewer.} We first examine $\sfD^I\sfL$, $|I|\le N$. By (i), $\sfD^I$ of $\pa_b\sfH$, $\nabla\!\!\!\!/\sfH$, $\pa_a\sfH$, and of $\sfH^{uv},\sfH^{vv},\sfH^{vA},\sfH^{AB}$ in $\sfM$, is bounded by sums of $|\sfH_J|$, $v|\bar\pa\sfH_J|$, $u|\pa\sfH_J|$. By \eqref{eq:DIH}, $\sfD^I$ of $\sfm^{uu}$, $\sfm^{uA}$ is bounded by sums of $\xi^{-1}|\sfH_J|_-+|\sfH_J|$. By \eqref{eq:gaugeframe}, $\xi^{-1}\pa_a\sfH^{uu}=v\pa_u\sfH^{uu}$, $\xi^{-1}\pa_a\sfH^{uA}=v\pa_u\sfH^{uA}$ are linear combinations, with coefficients which are smooth functions of $\xi$, of components of $\pa_b\sfH$, $\nabla\!\!\!\!/\sfH$, $\sfH$, so that they reduce to these cases. As for $\nabla\!\!\!\!/\sfm^{uu}$, by the form of $\sfD^I(\sfH^{uu})$ in (i), it is bounded by sums of $\xi^{-1}|\Omega_{ij}(\sfH_J^{uu})|$, $v|\bar\pa\sfH_J|$, $\xi^{-1}|\sfH_J|_-$, $|\sfH_J|$.

\emph{(ii) The terms with one derivative more.} We let $\pa_a$ or $\xi\Omega_{ij}$ act once more. Writing $\phi$ for a component of $\sfH_J$, we have, by the definition \eqref{eq:Rdef} of $\cR[\,\cdot\,]$ and \eqref{eq:hessframe},
\begin{gather*}
|\pa_a\pa_b\phi|+|\pa_a\nabla\!\!\!\!/\phi|+|\pa_a\pa_a\phi|+\xi|\Omega_{ij}\pa_b\phi|+\xi|\Omega_{ij}\nabla\!\!\!\!/\phi|+\xi|\Omega_{ij}\pa_a\phi|\\
\le C\bigl\{v^2\cR[\phi]+v|\bar\pa\phi|+u|\pa\phi|\bigr\}
\end{gather*}
(for example, $|\pa_a\nabla\!\!\!\!/\phi|\le C\{ur|\pa^2_{uA}\phi|+v|\bar\pa\phi|\}$ and $ur\le\xi v^2$). Hence the parts $\pa_b\sfH$, $\nabla\!\!\!\!/\sfH$, $\pa_a\sfH$, $\sfH$ are bounded by $\Lambda_0$. As stated above, $\xi^{-1}\pa_a\sfH^{uu}$, $\xi^{-1}\pa_a\sfH^{uA}$ reduce to the parts $\pa_b\sfH$, $\nabla\!\!\!\!/\sfH$, $\sfH$. For $\sfm^{uu}$ and $\sfm^{uA}$, the bound follows from $\pa_a\sfm^{uu}=\xi^{-1}\pa_a\sfH^{uu}-\sfm^{uu}$, $\xi\Omega_{ij}\sfm^{uu}=\Omega_{ij}\sfH^{uu}$ and the like. For $\nabla\!\!\!\!/\sfm^{uu}$ we have
\[
\pa_a\nabla\!\!\!\!/\sfm^{uu}=\nabla\!\!\!\!/(\xi^{-1}\pa_a\sfH^{uu})-\nabla\!\!\!\!/\sfm^{uu},\qquad\xi\Omega_{ij}\nabla\!\!\!\!/\sfm^{uu}=\Omega_{ij}\nabla\!\!\!\!/\sfH^{uu}.
\]
The first term on the right-hand side of the first formula is a derivative with respect to $\nabla\!\!\!\!/$ of components of $\pa_b\sfH,\nabla\!\!\!\!/\sfH,\sfH$, so that, together with the right-hand side of the second formula, it is bounded by sums of the form $C\{v^2(|\pa^2_{vA}\phi|+|\nabla\!\!\!\!/^2\phi|)+v|\bar\pa\phi|+|\phi|\}$ (these two kinds of second derivatives appear in $\cR[\phi]$ without a factor $\xi$; moreover, $\nabla\!\!\!\!/^2\phi$ here refers to the sphere of radius $r$, as in \eqref{eq:Rdef}). Finally, $|\pa_b\sfD^I\sfH|\le C\sum_J\{v|\bar\pa\sfH_J|+|\sfH_J|\}$.

\emph{(iii)} Let $|I|\le N-5$. By the second inequality of \eqref{eq:pw2} and (i), $\sfD^I$ of $\sfm^{uu}$, $\sfm^{uA}$, $\nabla\!\!\!\!/\sfm^{uu}$ is at most $CA\,\delta(v)$. For $\pa_b\sfH$, $\nabla\!\!\!\!/\sfH$ we use the first inequality of \eqref{eq:pw2}, and for $\pa_a\sfH$ the bound $u|\pa\sfH_J|\le A\,\delta(v)\,u(uv)^{-1/2}\le A\,\delta(v)$, which follows from the second inequality of \eqref{eq:pw1}. As in (ii), $\xi^{-1}\pa_a\sfH^{uu}$, $\xi^{-1}\pa_a\sfH^{uA}$ reduce to the parts $\pa_b\sfH$, $\nabla\!\!\!\!/\sfH$, $\sfH$.
\end{proof}

\subsection{Estimates near the light cone}\label{subsec:fouterest}
In this subsection we estimate $\bU$ near the light cone by using the equations obtained by differentiating \eqref{eq:fsys}. First we bound the right-hand sides of the differentiated equations pointwise (Lemmas~\ref{lem:fRlow}, \ref{lem:fRhigh}). Next we estimate the derivatives of order at most $N-8$ pointwise (Lemma~\ref{lem:foutlow}), and finally we estimate integrals of the derivatives up to order $N+1$ (Lemma~\ref{lem:fouthigh}). In what follows $\theta_{\rm f}$ is at most half of the number $\eps_\flat$ of Lemma~\ref{lem:fsys}. Where $|\sfM|+|\bU|$ is small and $\sfa>0$, \eqref{eq:fsys} holds.

\emph{The right-hand sides of the differentiated equations.} The operators $\sfD^I$ commute with $\pa_a$, $\pa_b$, $\nabla\!\!\!\!/$. We write $\bU_I:=\sfD^I\bU$. Solving \eqref{eq:fsys} for $\pa_b\bU$, we obtain, by Lemma~\ref{lem:fsys}, an equation of the form
\begin{equation}\label{eq:Ubsolved}
\pa_b\bU=\xi\,\sfR_1\bU+\sfR_2\sfL+(\xi\,\sfR_3+\sfm^{uu}\sfR_4)\,\pa_a\bU+\xi\,\sfR_5\nabla\!\!\!\!/\,\bU.
\end{equation}
Here $\sfR_1,\dots,\sfR_5$ are smooth functions of $(\xi,\bU,\sfL)$. It is essential in what follows that the derivative $\pa_b\bU$ along the light cone can be written solely in terms of quantities which have as a factor either $\xi$ or a deviation of the metric.

\begin{lemma}\label{lem:fRlow}
For $A,A'\ge1$ there is a $\delta_2>0$ (depending only on $N$, $A$, $A'$) such that the following holds. Suppose that $\bU$ satisfies \eqref{eq:fsys} near a point with $\xi\le\theta_{\rm f}$, and that $\delta(v)\le\delta_*\le\delta_2$. Suppose that at this point
\begin{equation}\label{eq:fRlowhyp}
|\sfL|_{(N-5)}\le A\,\delta(v),\qquad|\bU|_{(N-8)}\le A'\delta_*,\qquad|\pa_b\bU|_{(N-9)}\le A'\{\delta(v)+\delta_*\xi\}.
\end{equation}
Then, for $|I|\le N-5$, $\bU_I$ satisfies
\begin{equation}\label{eq:fsysI}
\begin{gathered}
\sfA^b\pa_b\bU_I+\sfA^a\pa_a\bU_I+\epsilon\sfA^A\nabla\!\!\!\!/_A\bU_I=\sfB_I,\\
|\sfB_I|\le C(A)\,\delta(v)+\bigl\{C\,\xi+C(A,A')\,\delta(v)\bigr\}|\bU|_{(N-5)}.
\end{gathered}
\end{equation}
Moreover,
\begin{equation}\label{eq:fcoef}
|\sfA^a|\le C\xi+C(A)\,\delta(v),\qquad|\pa_b\sfA^b|+|\pa_a\sfA^a|+|\nabla\!\!\!\!/_A(\epsilon\sfA^A)|\le C\xi+C(A,A')\,\delta(v).
\end{equation}
The constant $C$ depends only on $N$, and not on $A$ or $A'$.
\end{lemma}
\begin{proof}
In a product, at most one factor has order greater than $\frac{N-5}2+1$, and since $\frac{N-5}2+1\le N-9$ by $N\ge24$, the other factors are bounded by \eqref{eq:fRlowhyp}. Since we take $\delta_*$ small depending on $A$ and $A'$, we may assume that $C(A,A')\delta_*\le1$.

First, differentiating \eqref{eq:Ubsolved}, we obtain, for $|I'|\le N-6$,
\begin{equation}\label{eq:UbI}
|\pa_b\bU_{I'}|\le C(A)\,\delta(v)+\bigl\{C\,\xi+C(A)\,\delta(v)\bigr\}|\bU|_{(|I'|+1)}.
\end{equation}
The constants on the right-hand side do not depend on $A'$.

The bound \eqref{eq:fcoef} follows from $\sfA^a=\xi\sfA_1+\sfm^{uu}\sfA_2$, $\pa_b\xi=-\xi$, $\pa_a\xi=\xi$ and \eqref{eq:fRlowhyp}.

The term $\sfB_I$ consists of $\sfD^I\sfB$ and the commutators of $\sfD^I$ with the coefficients. We estimate them in turn.
\begin{enumerate}[label=(\arabic*),nosep]
\item $\sfD^I\sfB$: since $\sfB=\xi\sfB_1\bU+\sfB_2\sfL$, it is at most $C(A)\delta(v)+\{C\xi+C(A)\delta(v)\}|\bU|_{(N-5)}$.
\item $\sfD^{I'}\sfA^b\,\pa_b\bU_{I''}$ ($|I'|\ge1$, $|I'|+|I''|\le|I|$): when $\pa_b\bU_{I''}$ is of high order, we use $|\sfD^{I'}\sfA^b|\le C$ and \eqref{eq:UbI}. When $\sfA^b$ is of high order, we divide the terms of $\sfD^{I'}\sfA^b$ into those which have a derivative of $\bU$ as a factor and those which do not. Since the factors of low order may be assumed to be at most 1, the sum of the former is at most $C|\bU|_{(|I'|)}$, and the sum of the latter is at most $C\{\xi+|\sfM|_{(|I'|)}\}$. For the former we use the third inequality of \eqref{eq:fRlowhyp} and bound them by $\{C\xi+C(A,A')\delta(v)\}|\bU|_{(N-5)}$. For the latter we use \eqref{eq:UbI} and bound them by $C(A)\delta(v)+C\xi|\bU|_{(N-5)}$.
\item $\sfD^{I'}\sfA^a\,\pa_a\bU_{I''}$: since $\sfA^a=\xi\sfA_1+\sfm^{uu}\sfA_2$, whichever factor is of high order, it is bounded by the same upper bound as in (1).
\item $\sfD^{I'}(\epsilon\sfA^A)\,\nabla\!\!\!\!/_A\bU_{I''}$: the derivatives of $\epsilon$ are at most $C\xi$, so that this is the same as (3).
\end{enumerate}
Adding these, we obtain the second inequality of \eqref{eq:fsysI}. For the latter terms in (2) we used \eqref{eq:UbI} rather than the third inequality of \eqref{eq:fRlowhyp} so that the constant in the terms not multiplied by $|\bU|$ does not depend on $A'$.
\end{proof}

Next we examine the highest order. We denote by $\cV$ the collection of all $\bU_I$, $\pa_a\bU_I$, $\xi\Omega_{ij}\bU_I$ ($|I|\le N$, $i<j$).
\begin{lemma}\label{lem:fRhigh}
For $A\ge1$ there is a $\delta_2>0$ (depending only on $N$, $A$) such that the following holds. Suppose that $\bU$ satisfies \eqref{eq:fsys} near a point with $\xi\le\theta_{\rm f}$, that $\delta(v)\le\delta_*\le\delta_2$, and that \eqref{eq:fRlowhyp} holds at this point with $A'=A$. Setting, for $W\in\cV$,
\begin{equation}\label{eq:fsysV}
\sfB_W:=\sfA^b\pa_bW+\sfA^a\pa_aW+\epsilon\sfA^A\nabla\!\!\!\!/_AW
\end{equation}
we have
\begin{equation}\label{eq:BWest}
\bigl|\sfB_W+\iota_W\sfA^bW\bigr|\le C\,\mathsf s_W+\bigl\{C\,\theta_{\rm f}+C(A)\,\delta_*\bigr\}\sum_{W'\in\cV}|W'|+C\Lambda.
\end{equation}
Here $\iota_W$ is 1 when $W=\xi\Omega_{ij}\bU_I$ and 0 otherwise, and $\mathsf s_W$ is $\sum_{i<j}|\xi\Omega_{ij}\bU_I|$ when $W=\pa_a\bU_I$ and 0 otherwise. Moreover, for $|I|\le N$,
\begin{equation}\label{eq:UbN}
|\pa_b\bU_I|\le C\sum_{W'\in\cV}|W'|+C\Lambda.
\end{equation}
The constant $C$ depends only on $N$, and not on $A$.
\end{lemma}
\begin{proof}
In a product, at most one factor has order greater than $\frac N2+2$, and since $\frac N2+2\le N-9$ by $N\ge24$, the other factors are bounded by \eqref{eq:fRlowhyp}. We may assume that $C(A)\delta_*\le1$. The bound \eqref{eq:UbN} is obtained by differentiating \eqref{eq:Ubsolved}.

Let $W=\sfP_W\bU$ with $\sfP_W\in\{\sfD^I,\ \pa_a\sfD^I,\ \xi\Omega_{ij}\sfD^I\}$, and let $\sfP_W$ act on \eqref{eq:fsys}. Since $\pa_b\xi=-\xi$, we have $\sfP_W\pa_b\bU=\pa_bW+W$ when $W=\xi\Omega_{ij}\bU_I$. This gives the term with $\iota_W$. For the same reason $\sfP_W\pa_a\bU=\pa_aW-W$, but since $|\sfA^a|\le C\theta_{\rm f}+C(A)\delta_*$, this difference is absorbed in the second term on the right-hand side of \eqref{eq:BWest}. We estimate the remaining terms in turn.
\begin{enumerate}[label=(\arabic*),nosep]
\item $\sfP_W\sfB$: by $\sfB=\xi\sfB_1\bU+\sfB_2\sfL$, the terms whose factor of highest order is $\bU$ are multiplied by $C\theta_{\rm f}+C(A)\delta_*$, and those where it is $\sfL$ are bounded by $C\Lambda$.
\item The derivatives of $\sfA^b\pa_b\bU$ in which $\sfA^b$ is differentiated at least once: when the factor of highest order is $\sfM$ or $\bU$ inside $\sfA^b$, it is multiplied by a $\pa_b\bU$ of low order, so that the term is at most $C(A)\delta_*\{\sum_{W'}|W'|+\Lambda\}$. Otherwise, the derivatives of $\sfA^b$ are at most $C\theta_{\rm f}+C(A)\delta_*$, and the remaining factor is of the form $\pa_b\bU_{I'}$ ($|I'|\le N$), so that it is bounded by \eqref{eq:UbN}.
\item The derivatives of $\sfA^a\pa_a\bU$ in which $\sfA^a$ is differentiated at least once: the low-order derivatives of $\sfA^a=\xi\sfA_1+\sfm^{uu}\sfA_2$ are at most $C\theta_{\rm f}+C(A)\delta_*$, and the remaining factor $\pa_a\bU_{I'}$ ($|I'|\le N$) is an element of $\cV$. When the factor of highest order is inside $\sfA^a$, it is multiplied by a $\pa_a\bU$ of low order.
\item The derivatives of $\epsilon\sfA^A\nabla\!\!\!\!/_A\bU$ in which $\epsilon\sfA^A$ is differentiated at least once: the derivatives of $\epsilon$ are at most $C\xi$. When the factor of highest order is inside $\sfA^A$, it is multiplied by $\epsilon$ and a $\nabla\!\!\!\!/\,\bU$ of low order. The other cases are divided according to the form of $\sfP_W$.
\begin{itemize}[nosep]
\item When $\sfP_W=\sfD^I$: the remaining factor is of order at most $N$, including $\nabla\!\!\!\!/$, so that the term is bounded by $C\theta_{\rm f}|\bU|_{(N)}$.
\item When $\sfP_W=\pa_a\sfD^I$ and only $\pa_a$ hits $\epsilon\sfA^A$: by $|\pa_a(\epsilon\sfA^A)|\le C\xi$, the term is bounded by $C\,\mathsf s_W$ (since $\sfs$ is a one-form, the difference between the covariant derivative and the Lie derivative also gives a term bounded by $C\xi|\bU_I|$; it is contained in the second term on the right-hand side of \eqref{eq:BWest}).
\item When $\sfP_W=\xi\Omega_{ij}\sfD^I$ and only $\Omega_{ij}$ hits $\sfA^A$: since $\sfA^A$ for $\sfM=0$, $\bU=0$ is invariant under rotations, we have $|\Omega_{ij}\sfA^A|\le C(A)\delta_*$, and the term is bounded by $C(A)\delta_*\,\xi|\nabla\!\!\!\!/\,\bU_I|$.
\item In the other cases, $\epsilon\nabla\!\!\!\!/$ and the remaining derivatives are bounded by elements of $\cV$ multiplied by $C\theta_{\rm f}+C(A)\delta_*$.
\end{itemize}
\end{enumerate}
This proves \eqref{eq:BWest}.
\end{proof}

\emph{Estimates at low order.} In the next two lemmas we state the results for the part $v\ge\frac12v_1$, so that they can be used in Section~\ref{sec:global} as well. In this section they are used with $v_1=1$. Since $v\ge4$ when $u\ge1$, $\xi\le\frac14$, there is no point with $v\le v_1$ when $v_1=1$.
\begin{lemma}\label{lem:foutlow}
There is a $\theta_N\in(0,\frac14]$, depending only on $N$, such that the following holds. For $0<\theta_{\rm f}\le\theta_N$ and $A\ge1$ there are $\delta_2>0$ and $A_2\ge1$ (depending only on $N$, $\mathsf a$, $C_\delta$, $\theta_{\rm f}$, $A$) with the following property. Let $v_1\ge1$, $c\ge\max\{32,v_1\}$, and set
\[
\cD^{\rm out}:=\cD_c\cap\bigl\{\xi\le\theta_{\rm f},\ v\ge\tfrac12v_1\bigr\}.
\]
Let $\mathsf I\supset[\max\{1,\frac12v_1\},c]$, $\delta_*\le\delta_2$. Suppose that, for a smooth $\sfH$ on $\cD^{\rm out}$ and a smooth solution $(\varsigma,\hu)$ of \eqref{eq:fl1}, $\sfH^{uu}=0$ at $u=1$ and the following two conditions hold.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{it:fouta} $|\sfL|_{(N-5)}\le A\,\delta(v)$ on $\cD^{\rm out}$.
\item\label{it:foutb} At the points of $\cD^{\rm out}$ where $u=1$, or $\xi\ge\frac12\theta_{\rm f}$, or $v\le v_1$, we have $|\bU|_{(N-5)}\le A\,\delta_*$. Where $\xi\ge\frac12\theta_{\rm f}$ or $v\le v_1$, the quantity $\sfa$ of \eqref{eq:flowc} is positive.
\end{enumerate}
Then, on the whole of $\cD^{\rm out}$, $\sfa>0$ and
\begin{equation}\label{eq:Uoutlow}
|\bU|_{(N-8)}\le A_2\,\delta_*,\qquad|\pa_b\bU|_{(N-9)}\le A_2\bigl\{\delta(v)+\delta_*\xi\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{The provisional bounds.} We will later take $A_2$ large depending on $A$ and so on, and after that $\delta_*$ small depending also on $A_2$. By the provisional bounds we mean \eqref{eq:Uoutlow} with $A_2$ replaced by $2A_2$ and with strict inequalities. Let $c'\le c$ and set $\cD':=\cD^{\rm out}\cap\{\varpi\le c'\}$. It suffices to prove the following statement: \emph{if the provisional bounds hold on $\cD'$, then $\sfa>0$ and \eqref{eq:Uoutlow} with $A_2$ itself hold on $\cD'$.}

Indeed, it follows from this statement that the provisional bounds hold on the whole of $\cD^{\rm out}$. Suppose that there is a point where they do not hold. The set of such points is closed in the compact set $\cD^{\rm out}$, so that $\varpi$ attains its minimum on it at some point $x_*$. If $x_*$ is a limit of points of $\cD^{\rm out}$ with $\varpi<\varpi(x_*)$, then \eqref{eq:Uoutlow} holds at $x_*$ by the statement and continuity, which is a contradiction. Otherwise, $\varpi$ has a local minimum at $x_*$ in $\cD^{\rm out}$. Since $\varpi$ decreases when $v$ is decreased with $u$ and $\omega_0$ fixed, we then have $\xi=\theta_{\rm f}$ or $v=\frac12v_1$ at $x_*$. There \eqref{eq:Uoutlow} holds by \ref{it:foutb} and the argument at the end of Step 3 below, which is again a contradiction. Using the statement with $c'=c$, we then obtain the conclusion of the lemma. In what follows we assume that the provisional bounds hold on $\cD'$.

\emph{Proof that $\sfa>0$.} If we decrease $v$ from a point of $\cD'$ with $u$ and $\omega_0$ fixed, we arrive, staying within $\cD'$, at a point where $\xi\ge\frac12\theta_{\rm f}$ or $v\le v_1$. There $\sfa>0$. Since $\theta_{\rm f}$ and $\delta_*$ are small, the provisional bounds and \ref{it:fouta} show that at the points on the way the right-hand side of \eqref{eq:rootdisc} is at least $\frac12$, and hence $\sfa$ does not vanish. Therefore $\sfa>0$ on the whole of $\cD'$, and \eqref{eq:fsys} holds. At the points of $\cD'$ the assumptions of Lemma~\ref{lem:fRlow} hold with $A'=2A_2$.

\emph{Step 1: a weighted identity.} Take $a_0\ge0$ and set $\chi(a):=e^{-|a-a_0|}$, $\mathsf w:=\chi(a)e^{\gamma\xi}$. Here $\gamma\ge1$ is a constant depending only on $N$, to be chosen later. For $|I|\le N-5$, taking the inner product of \eqref{eq:fsysI} with $2\mathsf w\bU_I$, we obtain
\begin{equation}\label{eq:foutid}
\pa_b\bigl(\mathsf w\ip{\bU_I}{\sfA^b\bU_I}\bigr)+\pa_a\bigl(\mathsf w\ip{\bU_I}{\sfA^a\bU_I}\bigr)+\nabla\!\!\!\!/_A\bigl(\mathsf w\,\epsilon\ip{\bU_I}{\sfA^A\bU_I}\bigr)=2\mathsf w\ip{\bU_I}{\sfB_I}+\mathsf r_I.
\end{equation}
Here $\mathsf r_I$ consists of the derivatives of the weight and of the coefficients. By $\pa_b\mathsf w=-\gamma\xi\mathsf w$, the term $-\gamma\xi\mathsf w\ip{\bU_I}{\sfA^b\bU_I}$ appears in $\mathsf r_I$. By $|\pa_a\mathsf w|\le(1+\gamma\xi)\mathsf w$ and \eqref{eq:fcoef}, the remaining terms of $\mathsf r_I$ are at most
\[
\bigl\{C\xi+C(A,A_2)\delta(v)+C\gamma\xi\bigl(\theta_{\rm f}+C(A)\delta_*\bigr)\bigr\}\,\mathsf w\,|\bU_I|^2.
\]
By the estimate for $\sfB_I$ in \eqref{eq:fsysI}, $C\xi\,\mathsf w|\bU|_{(N-5)}^2$ also appears in $2\mathsf w\ip{\bU_I}{\sfB_I}$. If we take $\gamma$ large depending on $N$, then $\theta_{\rm f}$ small depending on $N$, and $\delta_*$ small depending on $A$, $A_2$, then, after summing over $|I|\le N-5$, all the terms with the coefficient $\xi$ are absorbed in the sum of the negative terms $-\gamma\xi\mathsf w\ip{\bU_I}{\sfA^b\bU_I}$. Therefore the sum over $|I|\le N-5$ of the right-hand sides of \eqref{eq:foutid} is at most
\begin{equation}\label{eq:foutrhs}
C(A)\,\delta(v)\,\mathsf w\,|\bU|_{(N-5)}+C(A,A_2)\,\delta(v)\,\mathsf w\,|\bU|_{(N-5)}^2.
\end{equation}

\emph{Step 2: integration in $b$.} We write $\mathsf e(b):=\sum_{|I|\le N-5}\int\mathsf w\ip{\bU_I}{\sfA^b\bU_I}\,da\,d\omega_0$ for the integral over the intersection of $\cD'$ with a hypersurface on which $b$ is constant. We integrate \eqref{eq:foutid} over the part of $\cD'$ where $b$ is at most a given value. The boundary of $\cD'$ consists of $\varpi=c'$, $\xi=\theta_{\rm f}$ ($a=b-L$, $L:=\log\frac1{\theta_{\rm f}}$), $a=0$, $v=\frac12v_1$.
\begin{itemize}[nosep]
\item The term from $\varpi=c'$ is nonnegative on the left-hand side. Indeed, $\pa_b\varpi=v+\frac1{16}\sqrt{uv}$, $\pa_a\varpi=\frac1{16}\sqrt{uv}$, and $\sfA^a$ is small, so that $\pa_b\varpi\,\sfA^b+\pa_a\varpi\,\sfA^a$ is positive definite.
\item On $\xi=\theta_{\rm f}$ and $v=\frac12v_1$ we have $|\bU_I|\le A\delta_*$ by \ref{it:foutb}.
\item On $a=0$ we have $|\bU_I|\le A\delta_*$, and, by $\sfm^{uu}=0$, $|\sfA^a|\le C\xi=Ce^{-b}$.
\end{itemize}
From $\int\chi\,da\le2$ and $\int\delta(e^b)\,db\le C_\delta\delta_*$, which follows from \ref{it:dsize1},
\[
\sup_b\mathsf e(b)\le C(A)\delta_*^2+C(A)\,\delta_*\sup_b\mathsf e(b)^{1/2}+C(A,A_2)\,\delta_*\sup_b\mathsf e(b).
\]
If $\delta_*$ is taken small depending on $A$, $A_2$, we obtain $\sup\mathsf e\le C(A)\delta_*^2$. This constant depends neither on $a_0$ nor on $A_2$.

\emph{Step 3: pointwise estimates.} At the points of \ref{it:foutb} we have $|\bU|_{(N-8)}\le A\delta_*$. At the other points $(a_0,b_0,\omega_0)\in\cD'$ we have $\xi<\frac12\theta_{\rm f}$, $v>v_1$. If we move from such a point in the direction $(1,-1)$ in the coordinates $(a,b)$, then $a$ increases and $\varpi$ decreases ($\pa_a\varpi-\pa_b\varpi=-v$). There is a margin of at least $\log2$ both before $b-a$ reaches $L$ and before $b$ reaches $\log\frac{v_1}2$. Hence there is a cone contained in $\cD'$ whose axis is this direction and whose size and opening are determined by $N$ alone. If we take for $a_0$ in the weight of Step 2 the value of $a$ at this point, then $\chi\ge C^{-1}$ on the cone. Therefore, by the Sobolev inequality in four dimensions and Step 2, $|\bU|_{(N-8)}\le C(A)\delta_*$.

As for $|\pa_b\bU|_{(N-9)}$, at every point of $\cD'$ it is at most $C(A)\{\delta(v)+\delta_*\xi\}$ by \eqref{eq:UbI}. If $A_2$ is taken larger than these constants $C(A)$ and $A$, then \eqref{eq:Uoutlow} holds on $\cD'$. At the points where $\xi\ge\frac12\theta_{\rm f}$ or $v\le v_1$, \eqref{eq:Uoutlow} follows from \ref{it:foutb}, \ref{it:fouta} and \eqref{eq:UbI} alone, without using the provisional bounds. Indeed, $\sfa>0$ there by \ref{it:foutb}, so that \eqref{eq:fsys} holds, and what is used in the proof of \eqref{eq:UbI} is only that the low-order derivatives of $\bU$ and $\sfL$ are small.
\end{proof}

\emph{Estimates at the highest order.}
\begin{lemma}\label{lem:fouthigh}
If $\theta_N$ and $\delta_2$ of Lemma~\ref{lem:foutlow} are chosen smaller (each depending on the same numbers as in Lemma~\ref{lem:foutlow}), then the following holds. Under the assumptions of Lemma~\ref{lem:foutlow}, let $v_0\in\mathsf I$, $v_0\le c$, $\omega=\omega_{v_0}$, and suppose in addition that the following two conditions hold.
\begin{enumerate}[label=(\alph*),nosep]\setcounter{enumi}{2}
\item\label{it:foutc} At the points of $\cD^{\rm out}$ where $u=1$ or $v\le v_1$, we have $|\bU|_{(N+1)}\le A\,\delta_*$.
\item\label{it:foutd} $\displaystyle\int_{\cD^{\rm out}}\frac\omega{v^4}\Lambda^2dx\le A$,\quad$\displaystyle\int_{\cD^{\rm out}\cap\{\xi\ge\theta_{\rm f}/2\}}\omega\,|\bU|_{(N+1)}^2d^4\check x\le A$.
\end{enumerate}
Then $\displaystyle\int_{\cD^{\rm out}}\omega\,|\bU|_{(N)*}^2d^4\check x\le C(A)$. Here $C(A)$ depends only on $N$, $\mathsf a$, $C_\delta$, $\theta_{\rm f}$, $A$.
\end{lemma}
\begin{proof}
In this proof, $C$ denotes a constant not depending on $A$, and $C(A)$ one which depends also on $A$.

\emph{Step 1: the choice of $\theta'$.} Since $d^4\check x=(uv)^{-4}dx=\frac12r^2(uv)^{-3}da\,db\,d\omega_0$, if we set $\mathsf w:=\omega(v)\,\xi\,u^{-4}$, then on $\cD^{\rm out}$ the measure $\omega\,d^4\check x$ is bounded from above and below by constant multiples of $\mathsf w\,da\,db\,d\omega_0$. By the second inequality of \ref{it:foutd}, there is a $\theta'\in[\frac12\theta_{\rm f},\theta_{\rm f}]$ (which may depend on $v_0$) such that $\int_{\{\xi=\theta'\}\cap\cD^{\rm out}}\mathsf w|\bU|^2_{(N+1)}da\,d\omega_0\le C(A)$. In what follows we work in $\cD'':=\cD^{\rm out}\cap\{\xi\le\theta'\}$. The estimate in the remaining region is contained in \ref{it:foutd}.

\emph{Step 2: the differentiated equations.} By the conclusion of Lemma~\ref{lem:foutlow} and \ref{it:fouta}, the assumptions of Lemma~\ref{lem:fRhigh} hold at all points of $\cD''$ with $A$ replaced by $\max\{A,A_2\}$. Let $W\in\cV$. We take the inner product of \eqref{eq:fsysV} with $2\mathsf wW$ and integrate over $\cD''$ with respect to $da\,db\,d\omega_0$.

\emph{Step 3: the terms from the derivatives of the weight and of the coefficients.} By Lemma~\ref{lem:weight}(i), $\pa_b(\omega\xi)=(v\omega'-\omega)\xi\le-\frac34\omega\xi$, so that the derivative of the weight with respect to $b$ produces $\frac34\int\mathsf w\ip W{\sfA^bW}$ on the left-hand side with a favorable sign. The term with $\iota_W$ in \eqref{eq:BWest} also has a favorable sign. By \eqref{eq:fcoef}, the term from $\pa_a\mathsf w=-3\mathsf w$ and the terms from the derivatives of the coefficients are at most $\{C\theta_{\rm f}+C(A)\delta_*\}\int\mathsf w|W|^2$.

\emph{Step 4: the boundary terms.}
\begin{itemize}[nosep]
\item The term from $\varpi=c$ has a favorable sign, as in Step 2 of the proof of Lemma~\ref{lem:foutlow}. The term from $\xi=\theta'$ is at most $C(A)$ by Step 1.
\item On $a=0$ we have $|\sfA^a|\le C\xi$ by $\sfm^{uu}=0$, and $\xi=v^{-1}$; by \ref{it:foutc} and \ref{it:dsize3},
\[
\int_{a=0}\omega\,\xi^2|W|^2db\,d\omega_0\le C(A)\delta_*^2\int_{\mathsf I}\omega\,\frac{dv}{v^2}\le C(A).
\]
\item If there is a point with $v=\frac12v_1$ in $\cD^{\rm out}$, then $v_1\ge8$ and $[\frac12v_1,v_1]\subset\mathsf I$. By \ref{it:foutc} and Lemma~\ref{lem:weight}(i), (v), the term from this hypersurface is at most
\[
C(A)\delta_*^2\,\omega(\tfrac12v_1)\int\xi\,u^{-4}da\le C(A)\delta_*^2\,\omega(v_1)\,v_1^{-1}\le C(A).
\]
\end{itemize}

\emph{Step 5: conclusion.} Since $\mathsf w\,da\,db\,d\omega_0\le C\frac\omega{v^4}dx$, the terms from $C\Lambda$ in \eqref{eq:BWest} are bounded by the first inequality of \ref{it:foutd}. Therefore, with a constant $c_0>0$ depending only on $N$, for each $W$,
\[
c_0\int_{\cD''}\mathsf w|W|^2\le C(A)+C\int_{\cD''}\mathsf w\,\mathsf s_W^2+\bigl\{C\theta_{\rm f}+C(A)\delta_*\bigr\}\int_{\cD''}\mathsf w\sum_{W'\in\cV}|W'|^2
\]
(the integrals are with respect to $da\,db\,d\omega_0$). The quantity $\mathsf s_W$ is nonzero only when $W=\pa_a\bU_I$, and contains only $\xi\Omega_{ij}\bU_I$; hence it can be absorbed if we add the inequalities for $W=\xi\Omega_{ij}\bU_I$ multiplied by a large constant depending only on $N$. If we take $\theta_{\rm f}$ small depending on $N$, and $\delta_*$ small depending on $A$ and so on, the last term on the right-hand side can also be absorbed, and we obtain $\sum_{W\in\cV}\int_{\cD''}\mathsf w|W|^2\le C(A)$. By \eqref{eq:UbN}, $|\pa_b\bU_I|$, $|I|\le N$, is bounded by elements of $\cV$ and $\Lambda$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fluid}]
In this proof, $C$ denotes a constant which depends also on $C_2$. As stated after Lemma~\ref{lem:fin}, the assumptions of Lemma~\ref{lem:fin} hold, with $t_1=0$, $A=C$, by \eqref{eq:pw1}, \eqref{eq:force0}, \eqref{eq:F1}. Hence we obtain \eqref{eq:Uinlow} and \eqref{eq:Uinhigh} on $\cD_c\cap\{\xi\ge\frac12\theta_{\rm f}\}$.

Next we use Lemma~\ref{lem:foutlow} and Lemma~\ref{lem:fouthigh} with $v_1=1$. The condition \ref{it:fouta} is Lemma~\ref{lem:Lbounds}(iii). For \ref{it:foutb}, we use \eqref{eq:F1} at $u=1$ and \eqref{eq:Uinlow} where $\xi\ge\frac12\theta_{\rm f}$. In the latter region the two definitions of $\bU$ are mapped into each other by a smooth transformation, and $\sfa$ is close to 1 and hence positive. The condition \ref{it:foutc} is \eqref{eq:F1}, and \ref{it:foutd} consists of \eqref{eq:Lhigh} and \eqref{eq:Uinhigh}. In this way we obtain, on $\cD_c\cap\{\xi\le\theta_{\rm f}\}$, \eqref{eq:Uoutlow} and the estimate of the integral of $|\bU|_{(N)*}^2$ for $v_0\le c$. The integral over the part $\xi\ge\theta_{\rm f}$ is bounded by \eqref{eq:Uinhigh}. Since $v\le c$ on $\cD_c$, \eqref{eq:Uhigh} for $v_0\in\mathsf I$ with $v_0>c$ follows from the case $v_0=c$ by Lemma~\ref{lem:weight}(vi). Combining these gives the conclusion of the proposition.
\end{proof}

\subsection{The force which the fluid exerts on the metric}\label{subsec:fforce}
From the estimates for the fluid we derive estimates for $\sfF$ of \eqref{eq:Fdef}. The first three statements of the next lemma are estimates at a single point.

\begin{lemma}\label{lem:Fform}
Let $0<\theta_{\rm f}\le\theta_N$ and $A\ge1$. In (ii), (iii) and (iv), let $\delta_*$ be small depending on $A$. The constant $C$ depends only on $N$, $\theta_{\rm f}$, $A$.
\begin{enumerate}[label=(\roman*),nosep]
\item On $\cD_c$,
\begin{equation}\label{eq:Fform}
\sfF^{\alpha\beta}=\frac43|\det g|^{-1/2}\hf^4(uv)^{-2}\bigl\{4(G\hu)^\alpha(G\hu)^\beta+(uv)^{-2}G^{\alpha\beta}\bigr\},\qquad(G\hu)^\alpha:=G^{\alpha\mu}\hu_\mu.
\end{equation}
\item Let $0\le k\le N+1$. Suppose that at a point of $\cD_c$
\begin{equation}\label{eq:Flowhyp}
\begin{cases}
|\sfM|+|\bU|\le A\delta_*,\ \ |\sfM|_{(k)}+|\bU|_{(k)}\le A,\ \ \sfa>0&(\text{when }\xi\le\theta_{\rm f}),\\
|h|+|\bU|\le A\delta_*,\ \ |h|_{(k)}+|\bU|_{(k)}\le A&(\text{when }\xi>\theta_{\rm f}).
\end{cases}
\end{equation}
Then, for $|J|\le k$, $|\sfF_J|\le C\,\hat e^4u^{-6}v^{-2}$, and, for $\xi\le\frac12$, the components other than $(v,v)$ are at most $C\,\hat e^4u^{-5}v^{-3}$.
\item If, at a point of $\cD_c$, \eqref{eq:Flowhyp} holds with $k=\lfloor\frac N2\rfloor+2$, then, for $|J|\le N$,
\begin{equation}\label{eq:Ftop}
|\sfF_J|+\sum_\sX|\sX\sfF_J|\le\begin{cases}
C\,\hat e^4u^{-6}v^{-2}\bigl\{1+|\bU|_{(N)*}+\Lambda\bigr\}&(\xi\le\theta_{\rm f}),\\
C\,\hat e^4\tau^8\bigl\{1+|\bU|_{(N+1)}+|h|_{(N+1)}\bigr\}&(\xi>\theta_{\rm f})
\end{cases}.
\end{equation}
\item Let $\cD\subset\cD_c$ be a measurable set on which $v\in\mathsf I$, let $v_0\in\mathsf I$ and $\omega=\omega_{v_0}$. If the assumption of (iii) holds on $\cD$ and
\begin{equation}\label{eq:Finthyp}
\int_{\cD\cap\{\xi\le\theta_{\rm f}\}}\Bigl\{\omega\,|\bU|_{(N)*}^2d^4\check x+\frac\omega{v^4}\Lambda^2dx\Bigr\}+\int_{\cD\cap\{\xi>\theta_{\rm f}\}}\omega\,\bigl\{|\bU|_{(N+1)}^2+\tau^{-4}|h|_{(N+1)}^2\bigr\}d^4\check x\le A
\end{equation}
then
\begin{equation}\label{eq:Fhigh}
\sum_{|J|\le N}\int_{\cD}\omega\Bigl\{|\sfF_J|^2+|S\sfF_J|^2+v^{-2}\sum_\lambda|\Kc_\lambda\sfF_J|^2\Bigr\}dx\le C\,\hat e^8\,\delta_*^{-2}
\end{equation}
(here $C$ depends also on $\mathsf a$ and $C_\delta$).
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} From $f=\Omega\hf$, $\mathsf u_\mu=\Omega^{-1}\hu_\mu$ we have $q_\mu=\frac2{\sqrt3}\Omega\hf^2\hu_\mu$, $g(q,q)=-\frac43\Omega^4\hf^4$. Substitute $g^{\alpha\beta}=|\det g|^{-1/2}G^{\alpha\beta}$, $\Omega^2=|\det g|^{-1/2}(uv)^{-2}$ into $\sfF^{\alpha\beta}=2|\det g|(2q^\alpha q^\beta-\frac12g(q,q)g^{\alpha\beta})$.

\emph{The form of the components of $\sfF$.} For $\xi>\theta_{\rm f}$ we have $\hu_\mu=(uv)^{-1}R_\mu{}^\nu\hu(\check\pa_\nu)$, so that $\sfF^{\alpha\beta}$ is the product of $\hat e^4\tau^8$, a homogeneous function of $x$ of degree 0, and a smooth function of $(h,\bU)$.

For $\xi\le\theta_{\rm f}$, by \eqref{eq:flowvec},
\begin{equation}\label{eq:Gu}
(G\hu)^v=u^{-2}\sfa,\qquad(G\hu)^u=u^{-2}\xi\sfy,\qquad(G\hu)^A=u^{-2}\xi\sfy^A.
\end{equation}
Setting $\Phi:=\frac43|\det g|^{-1/2}\hf^4u^{-6}v^{-2}$, the components of \eqref{eq:Fform} are
\begin{equation}\label{eq:Fcomp}
\begin{gathered}
\sfF^{vv}=\Phi\{4\sfa^2+\xi^2\sfH^{vv}\},\quad\sfF^{uv}=\Phi\{4\xi\sfa\sfy+\xi^2G^{uv}\},\quad\sfF^{vA}=\Phi\{4\xi\sfa\sfy^A+\xi^2\sfH^{vA}\},\\
\sfF^{uu}=\Phi\{4\xi^2\sfy^2+\xi^2\sfH^{uu}\},\quad\sfF^{uA}=\Phi\{4\xi^2\sfy\sfy^A+\xi^2\sfH^{uA}\},\quad\sfF^{AB}=\Phi\{4\xi^2\sfy^A\sfy^B+\xi^2G^{AB}\}.
\end{gathered}
\end{equation}

\emph{(ii)} For $\xi>\theta_{\rm f}$ the fields $Z$ are linear combinations of $\tau\check\pa_\mu$ with coefficients which are smooth homogeneous functions of degree 0. Since $\tau^8$, $u^{-6}v^{-2}$, $u^{-5}v^{-3}$ differ from each other only by constant factors depending on $\theta_{\rm f}$, the statement follows.

For $\xi\le\theta_{\rm f}$, the factors multiplying $\Phi$ in \eqref{eq:Fcomp} are smooth functions of $(\xi,\sfM,\bU)$, and in the components other than $(v,v)$ they have $\xi$ as a factor. This form is preserved when $\cL_Z$ acts, because, by the way the elements of the frame mix, described in (i) of the proof of Lemma~\ref{lem:Lbounds}, a factor $\xi$ appears whenever the $(v,v)$ component is mixed into the other components. Hence the statement follows.

\emph{(iii)} In a product of derivatives of order up to $N+1$, at most one factor has order greater than $\frac N2+2$. For $\xi>\theta_{\rm f}$, $\sX$ is also a linear combination of $\tau\check\pa_\mu$ with bounded coefficients, so that the statement follows. For $\xi\le\theta_{\rm f}$, by \eqref{eq:Knull}, $\sX$ is a linear combination of $\pa_a,\pa_b,\xi\nabla\!\!\!\!/$ with bounded smooth coefficients. In \eqref{eq:Fcomp}, $\sfm^{uu}$, $\sfm^{uA}$ always appear in the form of a product with $\xi$ (also when they appear through $\sfz$: inside $\sfa$ there is a factor $\xi$, and $\sfy,\sfy^A$ are multiplied by $\xi$ in \eqref{eq:Fcomp}). By $\xi\,\pa_b\sfm^{uu}=\pa_b\sfH^{uu}+\sfH^{uu}$ and the like, there is no need to estimate the derivatives of $\sfm^{uu}$, $\sfm^{uA}$ with respect to $\pa_b$ by themselves, and the quantities $|\pa_b\sfD^I\sfH|$ contained in $\Lambda$ of \eqref{eq:Lambdadef} suffice. Hence the statement follows.

\emph{(iv)} For $\xi\le\theta_{\rm f}$ we have $\omega\,(u^{-6}v^{-2})^2dx=\omega\,u^{-8}d^4\check x=\frac\omega{v^4}u^{-12}dx$, so that the contribution from the part of the right-hand side of \eqref{eq:Ftop} other than 1 is at most $C\hat e^8$ by \eqref{eq:Finthyp}. By \ref{it:dsize3}, the contribution from 1 is at most
\[
C\hat e^8\int\omega\,u^{-12}v^{-2}du\,dv\le C\hat e^8\int_{\mathsf I}\omega\,\frac{dv}{v^2}\le C\hat e^8\delta_*^{-2}.
\]
For $\xi>\theta_{\rm f}$, since $dx=(uv)^4d^4\check x$ and $(uv)^4\le C\tau^{-8}$, we have $\omega\,\tau^{16}dx\le C\omega\,\tau^8d^4\check x$; hence the contribution from the part other than 1 is at most $C\hat e^8$ in the same way, and the contribution from 1 is, by $\tau\le Cv^{-1}$ and $dx=\frac12r^2du\,dv\,d\omega_0$, at most $C\hat e^8\int\omega\,\tau^{16}dx\le C\hat e^8\int_{\mathsf I}\omega\,v^{-13}dv\le C\hat e^8\delta_*^{-2}$. Since $\delta_*\le1$, we obtain \eqref{eq:Fhigh}.
\end{proof}

\subsection{Estimates in the whole interior of the light cone}\label{subsec:inside}
We now combine the results of the two sections. In the next proposition, assumptions are made only on the values on the light cone $\{u=1\}$ and on the values on $\cD_{32}$ near the vertex. Among the assumptions of Proposition~\ref{prop:metric}, \ref{it:M2} on the force of the fluid and the provisional bounds \ref{it:M3} are removed by a continuity argument in $c$.

\begin{proposition}\label{prop:inside}
Let $N\ge24$, $0<\mathsf a\le\frac1{16}$, $C_\delta\ge1$, $0<\theta_{\rm f}\le\theta_N$. Then there are $\delta_3>0$ and $C_1$, $C_2$, $C_3$, $C_5\ge1$, depending only on $N$, $\mathsf a$, $C_\delta$ and $\theta_{\rm f}$, such that the following holds. Let $\mathsf I=[1,\bar c]$, $\bar c\ge32$, let $\delta$ satisfy \ref{it:dsize1}, \ref{it:dsize2}, \ref{it:dsize3}, and let $\delta_*\le\delta_3$, $0<\hat e^4\le\delta_*/C_5$. Let $32\le c\le\bar c$, and suppose that a smooth solution $g$, $q$ of \eqref{II:eq:ricq} on $\cD_c$ satisfies \eqref{eq:wavegauge}, \ref{it:M1}, \eqref{eq:F1} and the following condition.
\begin{equation}\label{eq:B1}
\begin{gathered}
\text{$\cN(32)\le C_1$, and \ref{it:M2} holds on $\cD_{32}$}\\
\text{with $1$ on the right-hand side of \eqref{eq:M2} replaced by $\tfrac12$}\\
\text{and with $\delta_*$ on the right-hand side of \eqref{eq:M2pt} replaced by $\tfrac12\delta_*$.}
\end{gathered}
\end{equation}
Then \ref{it:M2} holds on $\cD_c$, $\cN(c)\le C_1$, and the conclusions \eqref{eq:pw1}, \eqref{eq:pw2}, \eqref{eq:pw3}, \eqref{eq:force0}, \eqref{eq:force1} of Proposition~\ref{prop:metric} and the conclusions \eqref{eq:Uinlow}, \eqref{eq:Uoutlow}, \eqref{eq:Ulow}, \eqref{eq:Uhigh} of Proposition~\ref{prop:fluid} hold, together with $\sfa>0$ in the part $\xi\le\theta_{\rm f}$ of $\cD_c$. The constants $C_1$ and $C_2$ do not depend on $\theta_{\rm f}$.
\end{proposition}
\begin{proof}
\emph{The choice of the constants.} Let $C_1$, $C_2$ be the constants of Proposition~\ref{prop:metric}, and $C_3$ the constant of Proposition~\ref{prop:fluid} for this $C_2$. We check that the assumptions of Lemma~\ref{lem:Fform} hold when the conclusions of these propositions hold. The condition \eqref{eq:Flowhyp} holds with $k=N-8$ by \eqref{eq:Ulow} and Lemma~\ref{lem:Lbounds}(iii) (by \eqref{eq:hin} in the region away from the light cone); the inequality $\sfa>0$ in it is also part of the conclusion of Proposition~\ref{prop:fluid}. Since $N\ge24$, we have $\lfloor\frac N2\rfloor+2\le N-8$. The condition \eqref{eq:Finthyp} follows from \eqref{eq:Uhigh}, \eqref{eq:Lhigh}, \eqref{eq:hin}. Here the integral estimate in \eqref{eq:hin} is stated for $v_0\le c$, but since $v\le c$ on $\cD_c$, Lemma~\ref{lem:weight}(vi) shows that it also holds for $v_0>c$ with the right-hand side multiplied by 4. The number $A$ here is determined by $C_2$, $C_3$ and so on. Let $C_4\ge1$ be the constant of Lemma~\ref{lem:Fform} for this $A$, and set $C_5:=4C_4$. Finally, we take $\delta_3$ small so that Proposition~\ref{prop:metric}, Proposition~\ref{prop:fluid} and Lemma~\ref{lem:Fform} can be used.

\emph{The continuity argument.} Consider the set of those $32\le c'\le c$ for which $\cN(c')\le2C_1$ and \ref{it:M2} hold on $\cD_{c'}$. Since $\cD_{c'}$ grows with $c'$, this set is an interval, and by \eqref{eq:B1} it contains 32. Since the solution is smooth, it is closed in $[32,c]$.

Suppose that $c'$ belongs to this set. By Proposition~\ref{prop:metric}, $\cN(c')\le C_1$ and the other conclusions hold on $\cD_{c'}$. From this and \eqref{eq:F1}, the assumptions of Proposition~\ref{prop:fluid} hold. Hence, by Lemma~\ref{lem:Fform}(iv), the left-hand side of \eqref{eq:M2} is at most $C_4\hat e^8\delta_*^{-2}\le C_4C_5^{-2}\le\frac1{16}$. As for the pointwise bounds, by Lemma~\ref{lem:Fform}(ii), $C_4\hat e^4\le\frac14\delta_*$ and $u^{-5}v^{-3}\le u^{-1/2}v^{-5/2}$, \eqref{eq:M2pt} holds with the right-hand side multiplied by $\frac14$.

The quantity $\cN(c'')$ and the supremum over $v_0\in\mathsf I$ of the left-hand side of \eqref{eq:M2} are continuous in $c''\in[32,c]$, because $\omega_{v_0}$ is continuous in $v_0$ and $\mathsf I=[1,\bar c]$ is compact. Moreover, $\sfF_J$ is continuous on the compact set $\cD_c$. Therefore $c''\le c$ slightly larger than $c'$ also belongs to the set. Hence the set is the whole of $[32,c]$. What was said above for $c'=c$ is the conclusion of the proposition.
\end{proof}
In this proposition it is assumed that there is a solution on $\cD_c$. The existence of the solution is shown in Section~\ref{sec:conclusion}, from the estimates of this proposition and the local existence theorem.

\section{The data on the light cone and coordinates satisfying the wave equation}\label{sec:start}

From this section through Section~\ref{sec:global} we assume that $\hat\cc(\sd')<0$. The unit of length is $K_1\ell$ of \eqref{eq:unit}, and $u_1=3$, $u_\sharp=2$, $\zeta=(3-u)/r$, $X=\log(K_1\ell\,r)$. We denote by $C$ constants which depend only on numbers fixed before $K_1$, and by $C(K_1,r_0)$ constants which depend only on numbers fixed before $\eps_0$ (including $K_1$ and $\theta,r_0,R_4,R_\sharp$; see Section~\ref{subsec:constorder}). When we say that $\eps_0$ is small depending on $K_1$ and $r_0$, we mean that it is small depending on these numbers.

Proposition~\ref{prop:inside} is an estimate, in the interior of the light cone, for solutions close to flat spacetime. In order to use it, one needs coordinates $x^\mu$ satisfying the wave equation $\Box_gx^\mu=0$, and in these coordinates the assumptions \ref{it:M1}, \eqref{eq:F1}, \eqref{eq:B1} on the values on the light cone and on the solution near the vertex have to hold. In this section we construct such coordinates in $M$. We prescribe the values of $x^\mu$ on the light cone $C_0$ in $M$, and solve the linear wave equation inside $C_0$. The derivatives in the directions transversal to $C_0$ are determined from ordinary differential equations along the generators of $C_0$. Therefore the above assumptions follow solely from the estimates of Section~\ref{sec:near} on the solution near $C_0$ (Proposition~\ref{prop:start}).

\subsection{The light cone and the choice of coordinates}\label{subsec:startcoord}
\emph{The light cone $C_0$.} Let $o_1$ be the point on the central line with $u=1$, determined in Section~\ref{subsec:nearsum}. Let $C_0$ be the union of all the null geodesics emanating from $o_1$ to the future (including $o_1$); we call these null geodesics the \emph{generators} of $C_0$. The set $\cZ$ of Lemma~\ref{lem:nearpast} consists of all the points with $\frac34\le u\le\frac32$, $X\le\log r_0+3$ (including the part on the central line). For $X\le\log r_0+3$, $C_0$ is the hypersurface $\{u=1\}$ in $\cZ$, and beyond that it is the hypersurface $\{u=1\}$ in $\iota(\cR_\sharp)$ (Proposition~\ref{prop:rect}). Since $\iota(\cR_\sharp)$ is the region $\hat X\ge\log r_0$ and $X-1\le\hat X\le X$, the two parts overlap. Since $l=\pa_r$ on $C_0$, $r$ is an affine parameter of the generators, and the generators continue up to $r\to\infty$. In what follows we write simply $r_{\rm c}$, $\nu_{\rm c}$ for the values $r_{\rm c}(1)$, $\nu_{\rm c}(1)$ at $o_1$. We denote by $\gamma_\omega(r)$ the point, on the generator emanating from $o_1$ in the direction $\omega\in\Sph^2$, at which the value of $r$ is $r$ ($\gamma_\omega(r_{\rm c})=o_1$).

\emph{The number $V$.} The function $R_{\rm b}$ of Lemma~\ref{lem:bgflat}(iii) is the area radius on the hypersurface $\{u=1\}$ of the spherically symmetric solution $\cU_-$, regarded as a function of $r$. On $C_0$ we set $v:=1+2R_{\rm b}(r)$. Since $R_{\rm b}(r_{\rm c})=0$, $R_{\rm b}'>0$ and $|R_{\rm b}(r)-r|\le CK_1^{-1}$, $v$ increases strictly from 1 to $\infty$ along the generators. Setting
\begin{equation}\label{eq:Vnew}
V:=\frac14\Bigl\{1+2R_{\rm b}\Bigl(\frac{16\,r_0}{K_1\ell}\Bigr)\Bigr\}
\end{equation}
we have $v=4V$ on $C_0$ at $X=\log r_0+\log16$. As $\eps_0\to0$, $\ell\to0$ uniformly in $\sd'$, so that $V\to\infty$. Since $e^3>20$, if $\eps_0$ is small, then
\begin{equation}\label{eq:Vrange}
X\le\log r_0+3\quad(\text{on the part of }C_0\text{ with }v\le\tfrac92V),\qquad\frac{K_1\ell\,r}{r_0}\le16\,\frac rV\quad(\text{on }C_0).
\end{equation}

\begin{lemma}\label{lem:coneachronal}\label{lem:Enear}
$C_0$ is equal to the boundary of the causal future $J^+(o_1)$ of $o_1$. In particular, the points of $C_0$ cannot be reached from $o_1$ by a timelike curve. Moreover, the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item Near each point of $C_0$ other than $o_1$, $(u,r,\omega)$ are coordinates of $M$, $C_0$ is equal to $\{u=1\}$ and $J^+(o_1)$ to $\{u\ge1\}$. Near $o_1$, in normal coordinates $z$ of $g$ at $o_1$, $J^+(o_1)$ is equal to $\{z^0\ge|(z^1,z^2,z^3)|\}$.
\item Every inextendible causal curve followed into the past from a point of $J^+(o_1)$ meets $C_0$.
\item A causal curve followed into the past does not return to $J^+(o_1)$ after leaving $J^+(o_1)$. If a causal curve is followed into the past from a point of $C_0$, then the part of it contained in $J^+(o_1)$ runs along a generator of $C_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(1) The generators do not intersect each other or themselves except at $o_1$.} Let $w:=\gamma_\omega(r)=\gamma_{\omega'}(r')$, $r'\le r$. Both for points of $\cZ$ and for points of $\iota(\cR_\sharp)$, the values of $u,r,\omega$ are uniquely determined. Hence, if both representations of $w$ are in the range $X\le\log r_0+3$, or both are in the range $\hat X\ge\log r_0$, then $r=r'$, and $\omega=\omega'$ if $w\ne o_1$. The remaining case is that $\gamma_\omega(r)$ is in the range $X>\log r_0+3$ and $\gamma_{\omega'}(r')$ is in the range $\hat X<\log r_0$. Then $w$ is a point of $\cZ$ with $u(w)=1$, $r(w)=r'$, $X\le\log r_0+1$. Let $a$ be the point of $\gamma_\omega$ with $X=\log r_0+2$. Then $a\in\cZ$, $u(a)=1$, $r(a)>r'$. If we follow $\gamma_\omega$ into the past from $w$, we reach $a$. By Lemma~\ref{lem:nearpast}, until it reaches $a$ this curve lies in $\cZ$, and $u$ does not increase on it. Since $u(w)=u(a)=1$, $u$ is constant. A causal curve in $\cZ$ on which $u$ is constant runs along a generator of the light cone $\{u=\text{constant}\}$, so that $r$ does not increase toward the past. This contradicts $r(a)>r'=r(w)$.

\emph{(2) Equality with the boundary.} Since $M$ is globally hyperbolic, $J^+(o_1)$ is a closed set, and its interior is the set $I^+(o_1)$ of all points reached from $o_1$ by future-directed timelike curves. The points of $J^+(o_1)$ which do not belong to $I^+(o_1)$ lie on null geodesics emanating from $o_1$ (\cite[Sections 4.5, 6.6]{HawkingEllis}, \cite[Chapters 10, 14]{ONeill}). Hence the boundary $\pa J^+(o_1)$ of $J^+(o_1)$ is contained in $C_0$. The point $o_1$ belongs to $\pa J^+(o_1)$. The boundary of a causal future, if it is nonempty, is a closed set of $M$ and a three-dimensional topological submanifold \cite[Section 6.3]{HawkingEllis}. On the other hand, as $r\to\infty$, $\gamma_\omega(r)$ leaves every compact set of $M$ (Lemma~\ref{lem:farclosed}); hence, by (1), $C_0$ is also a closed set and is a submanifold homeomorphic to $\R^3$. By the invariance of domain, $\pa J^+(o_1)$ is an open set of $C_0$. Since $C_0$ is connected, $\pa J^+(o_1)=C_0$.

\emph{(3) Proof of (i).} Let $p\in C_0$, $p\ne o_1$. Near $p$, $(u,r,\omega)$ are coordinates, and by (1) and (2), $C_0$ is equal to $\{u=1\}$ in a small neighborhood $W$ of $p$. We take $W$ such that $W\setminus C_0$ splits into the two connected parts $\{u>1\}$ and $\{u<1\}$. Since $\pa J^+(o_1)=C_0$, each part is either contained in $J^+(o_1)$ or disjoint from $J^+(o_1)$. The points with $u>1$ lie on null geodesics emanating from points of the central line later than $o_1$, and therefore belong to $J^+(o_1)$. If the part $u<1$ were also contained in $J^+(o_1)$, then $p$ would be an interior point of $J^+(o_1)$, contradicting $p\in\pa J^+(o_1)$. Near $o_1$ the argument is the same, since $C_0$ is equal to $\{z^0=|(z^1,z^2,z^3)|\}$ and the points with $z^0>|(z^1,z^2,z^3)|$ belong to $I^+(o_1)$.

\emph{(4) Proof of (ii) and (iii).} Since $\Sigma$ is a Cauchy hypersurface of $M$ and $o_1$ is on its future side, $J^+(o_1)$ does not meet $\Sigma$. An inextendible causal curve followed into the past reaches $\Sigma$, so that one starting from a point of $J^+(o_1)$ passes on the way through the boundary $C_0$ of $J^+(o_1)$. The first statement of (iii) follows from the fact that $J^+(o_1)$ contains the causal future of each of its points. Let $p\in C_0$, and suppose that a point $p'$ on a causal curve followed into the past from $p$ belongs to $J^+(o_1)$. If $p'\notin C_0$, then $p'\in I^+(o_1)$, and hence $p\in I^+(o_1)$, contradicting $p\in\pa J^+(o_1)$. Therefore $p'\in C_0$. A causal curve contained in $C_0$ runs along a generator of the null hypersurface $C_0$.
\end{proof}
In what follows we set $E:=J^+(o_1)$. By Lemma~\ref{lem:coneachronal}, $E$ is a closed set with boundary $C_0$. If $K\subset E$ is compact, then, since $M$ is globally hyperbolic, the intersection $J^-(K)\cap E$ with the causal past of $K$ is also compact. We say that a function on $E$ is \emph{smooth up to $C_0$} if, for every $k$, near each point of $E$ (including points near the vertex $o_1$), it is the restriction to $E$ of a function of class $C^k$ on an open set of $M$. Since $E$ is the closure of its interior, the derivatives of all orders of such a function are determined at every point of $E$. Hence, by Whitney's extension theorem \cite{Whitney}, the function is also the restriction to $E$ of a single function of class $C^\infty$ on $M$.

\emph{The values of the coordinates on $C_0$.} On $C_0$, we assign to the point $\gamma_\omega(r)$
\begin{equation}\label{eq:xonC}
x^0=1+R_{\rm b}(r),\qquad x^i=R_{\rm b}(r)\,\omega^i.
\end{equation}
Then $x^0-|(x^1,x^2,x^3)|=1$, $x^0+|(x^1,x^2,x^3)|=v$. The reason for using $R_{\rm b}(r)$ instead of $r$ is that with this value the functions are, near the vertex, restrictions of smooth functions on $M$. Let us check this. Let $z=(z^0,\dots,z^3)$ be the normal coordinates of $g$ constructed with the orthonormal frame $\mathfrak e_{(0)},\dots,\mathfrak e_{(3)}$ at $o_1$ of \eqref{eq:conestart}; then $\gamma_\omega(r)$ is the point $z=\frac{r-r_{\rm c}}{\nu_{\rm c}}(1,\omega)$. Since $\sfR(s):=R_{\rm b}(r_{\rm c}+\nu_{\rm c}s)$ is smooth for $s\ge0$ and $\sfR(0)=0$, the function $\sfR(s)/s$ is smooth. If we extend it smoothly to $s<0$, then
\begin{equation}\label{eq:xvertex}
X_0(z):=(1,0,0,0)+\frac{\sfR(z^0)}{z^0}\,z
\end{equation}
is a smooth function near $o_1$ with values in $\R^4$, which takes the values \eqref{eq:xonC} on $C_0$.

The next lemma determines a solution on the whole of $E$ from the values on $C_0$. We do not restrict the right-hand side $\mathsf f$ to be 0, because the lemma is also used when the coordinates are changed in Section~\ref{sec:newcoord}.

\begin{lemma}\label{lem:charwave}
Let $\mathsf f$ be a function on $E$ which is smooth up to $C_0$. Let $\phi_0$ be a function on $C_0$ which near $o_1$ is the restriction of a smooth function on $M$, and elsewhere is a smooth function of $(r,\omega)$. Then there is exactly one function $\phi$ on $E$, smooth up to $C_0$, satisfying
\begin{equation}\label{eq:charwave}
\Box_g\phi=\mathsf f,\qquad\phi|_{C_0}=\phi_0.
\end{equation}
Moreover, let $K\subset E$ be a compact set, and let $\phi'$ be a function on a neighborhood in $E$ of $J^-(K)\cap E$ whose first derivatives are continuous up to $C_0$ and which is of class $C^2$ off $C_0$. If $\phi'$ satisfies \eqref{eq:charwave} there, then $\phi'=\phi$ on $K$.
\end{lemma}
\begin{proof}
\emph{(1) Uniqueness.} Let $K$ and a neighborhood of $J^-(K)\cap E$ be as in the latter statement, and suppose that a function $\psi$ on this neighborhood has the same regularity as $\phi'$ of the latter statement and satisfies $\Box_g\psi=0$, $\psi|_{C_0}=0$. If we show that $\psi=0$ on $K$, then the uniqueness and the latter statement follow. Let $p\in K$, let $h$ be a smooth function supported in a small neighborhood of $p$, and let $\eta$ be the solution of $\Box_g\eta=h$ which vanishes outside the causal past of the support of $h$. If the support of $h$ is small, the intersection of the support of $\eta$ with $E$ is compact and is contained in the domain of definition of $\psi$. Hence, by Gauss' theorem (since $\psi$ and its first derivatives are continuous up to $C_0$, we may apply it on regions which approximate $E$ from the inside, with a small neighborhood of the vertex $o_1$ removed, and pass to the limit; the area of the boundary near the vertex tends to 0),
\[
\int_E\psi\,h=\int_E(\psi\,\Box_g\eta-\eta\,\Box_g\psi)=\int_{C_0}(\psi\nabla^\mu\eta-\eta\nabla^\mu\psi)\,dS_\mu.
\]
Since $C_0$ is a null hypersurface, its normal is tangent to the generators. Therefore the only derivatives of $\psi$ appearing on the right-hand side are those along the generators. Since $\psi=0$ on $C_0$, the right-hand side is 0. As $h$ is arbitrary, $\psi(p)=0$.

\emph{(2) An approximate solution near the vertex.} Let $j_0\ge6$ be an arbitrary integer. We extend $\mathsf f$ to a smooth function on $M$. Using the normal coordinates $z$ at $o_1$, we set $\Gamma:=\eta_{\mu\nu}z^\mu z^\nu$. Near $o_1$, $C_0$ is $\{\Gamma=0,\ z^0\ge0\}$. In normal coordinates, $\nabla\Gamma=2z^\mu\pa_\mu$, $g^{-1}(d\Gamma,d\Gamma)=4\Gamma$, and $\Box_g\Gamma-8$ vanishes at $z=0$ together with its first derivatives. Let $X_0$ be a smooth function which is equal to $\phi_0$ on $C_0$. For $j\ge1$, let $X_j$ be the smooth solution of the equation
\[
4j\,z^\mu\pa_\mu X_j+\{j\,\Box_g\Gamma+4j(j-1)\}X_j=\mathsf f_j-\Box_gX_{j-1},\qquad\mathsf f_1:=\mathsf f,\quad\mathsf f_j:=0\ (j\ge2).
\]
Since $a:=\frac14\Box_g\Gamma-2$ is 0 at $z=0$, it is given by
\begin{equation}\label{eq:Xjsol}
X_j(z)=\frac1{4j}\int_0^1s^j\exp\Bigl(-\int_s^1a(s'z)\frac{ds'}{s'}\Bigr)(\mathsf f_j-\Box_gX_{j-1})(sz)\,ds.
\end{equation}
Since $\Box_g(\Gamma^jX_j)=\Gamma^j\Box_gX_j+\Gamma^{j-1}\{4j\,z^\mu\pa_\mu X_j+j(\Box_g\Gamma)X_j+4j(j-1)X_j\}$, we have
\begin{equation}\label{eq:Xsum}
\Box_g\sum_{j=0}^{j_0}\Gamma^jX_j=\mathsf f+\Gamma^{j_0}\,\Box_gX_{j_0}.
\end{equation}
The sum on the left-hand side is equal to $\phi_0$ on $C_0$, and the difference between the left-hand side of \eqref{eq:Xsum} and $\mathsf f$ vanishes on $C_0$ together with its derivatives of order at most $j_0-1$.

\emph{(3) An approximate solution along $C_0$.} Near points of $C_0$ other than $o_1$, $(u,r,\omega)$ are coordinates. Since $\nabla u=-\pa_r$, we have $g^{-1}(du,du)=g^{-1}(du,d\omega)=0$, $g^{-1}(du,dr)=-1$, and we can write
\[
\Box_g\phi=-2\,\pa_r\pa_u\phi+(\Box_gu)\,\pa_u\phi+P\phi.
\]
Here $P$ is a second-order differential operator with smooth coefficients containing only derivatives in the directions of $r$ and $\omega$. Hence, differentiating $\Box_g\phi=\mathsf f$ $j$ times with respect to $u$ and setting $u=1$, we obtain a first-order linear ordinary differential equation along the generators for $\phi_{j+1}:=\pa_u^{j+1}\phi|_{u=1}$, whose coefficients and right-hand side are determined by $g$, $\mathsf f$ and $\phi_0,\dots,\phi_j$. We take $r_{\rm c}<r_1<r_2$ such that the part $r\le r_2$ of $C_0$ is contained in the domain of definition of the sum of (2). We take for the values of $\phi_1,\dots,\phi_{j_0}$ at $r=r_1$ the values of the derivatives of the sum of (2), and solve these equations successively for $r\ge r_1$. By \eqref{eq:Xsum}, the sum of (2) also satisfies the same equations, so that for $r_1\le r\le r_2$ the functions $\phi_1,\dots,\phi_{j_0}$ are equal to the derivatives of the sum of (2). Therefore, there the difference between $\sum_{j\le j_0}\frac1{j!}(u-1)^j\phi_j(r,\omega)$ and the sum of (2) is the product of $(u-1)^{j_0+1}$ and a smooth function. Let $\phi_{\rm app}$ be the function obtained by gluing these two, by means of a partition of unity, in the range $r_1\le r\le r_2$. Then $\phi_{\rm app}$ is a smooth function on some neighborhood $\cW_0$ of $C_0$, it is equal to $\phi_0$ on $C_0$, and $\Box_g\phi_{\rm app}-\mathsf f$ vanishes on $C_0$ together with its derivatives of order at most $j_0-1$.

\emph{(4) The remaining part.} Let $K\subset E$ be a compact set. Since $J^-(K)\cap E$ is compact, there is a compactly supported smooth function $\chi_2$ on $M$ which is 1 near $J^-(K)\cap E$. Since $C_0$ is a closed set, the intersection of $C_0$ with the support of $\chi_2$ is compact, and there is a smooth function $\chi_1$ with compact support contained in $\cW_0$ which is 1 near this intersection. Setting
\[
F:=\chi_2\bigl\{\mathsf f-\Box_g(\chi_1\phi_{\rm app})\bigr\}\ (\text{on }E),\qquad F:=0\ (\text{outside }E),
\]
we see by (3) that $F$ is a function of class $C^{j_0-1}$ on $M$ with compact support. Since $M$ is globally hyperbolic, there is a solution $y$ of $\Box_gy=F$ which vanishes outside the causal future of the support of $F$, and it is of class $C^{j_0-4}$ (by the energy estimates, its derivatives of order at most $j_0$ are square integrable on the compact parts of the hypersurfaces of a foliation of $M$ by spacelike Cauchy hypersurfaces, and the Sobolev inequality in three dimensions loses at most two derivatives). Since the support of $F$ is contained in $E=J^+(o_1)$, $y$ is 0 outside $E$, and, being continuous, it is also 0 on $C_0$. Hence $\phi_K:=\chi_1\phi_{\rm app}+y$ satisfies \eqref{eq:charwave} near $J^-(K)\cap E$ and is of class $C^{j_0-4}$ up to $C_0$.

By (1), $\phi_K$ on $K$ does not depend on $j_0$ or on the functions chosen, and does not change when $K$ is enlarged. Since $K$ is arbitrary, this determines a function $\phi$ on $E$, which satisfies \eqref{eq:charwave}. Since $j_0$ is also arbitrary, $\phi$ is smooth up to $C_0$.
\end{proof}

Let $x^0,x^1,x^2,x^3$ be the functions obtained by using Lemma~\ref{lem:charwave} with $\mathsf f=0$ for the four values in \eqref{eq:xonC}, and set $x=(x^0,\dots,x^3)$. That is, $x$ is defined on $E$, is smooth up to $C_0$, satisfies $\Box_gx^\mu=0$, and takes the values \eqref{eq:xonC} on $C_0$.

\subsection{Estimates near the vertex}\label{subsec:startvertex}
We show that near the vertex $x$ is close to the coordinates $\tilde x$ of Proposition~\ref{prop:nearsum}(i). The functions $\tilde x$ are coordinates on the range corresponding to $\{u_{\rm c}\ge\frac13,\ v_{\rm c}\le45\}$, with $\tilde x^0=\frac12(u_{\rm c}+v_{\rm c})$, $|(\tilde x^1,\tilde x^2,\tilde x^3)|=\frac12(v_{\rm c}-u_{\rm c})$. Let $E_0$ be the part of this range which belongs to $E=J^+(o_1)$ and has $v_{\rm c}\le43$. Where the label $u$ is defined, belonging to $E$ is the same as $u\ge1$. We set $k_1:=2N_++20=164$.

\begin{lemma}\label{lem:vertex}
If $K_1$ is large and $\eps_0$ is small depending on $K_1$ and $r_0$, then on $E_0$ the derivatives of order at most $k_1$, with respect to the coordinates $\tilde x$, of $x-\tilde x$ are at most $CK_1^{-1}+C(K_1,r_0)\,\hat\eps$.
\end{lemma}
\begin{proof}
In this proof we take $\tilde x$ as coordinates. We say that a function is \emph{small up to order $k$} if the absolute values of its derivatives of order at most $k$ are at most $CK_1^{-1}+C(K_1,r_0)\,\hat\eps$. By Proposition~\ref{prop:nearsum}(i), the components of $g-\eta$ are small up to order $N_1-4$, and $\mathfrak e_{(\mu)}-\pa_{\tilde x^\mu}$ at $o_1$, $\nu_{\rm c}-1$, and $\tilde x(o_1)-(1,0,0,0)$ are also small. Set $j_0:=k_1+6=170$. Since $N_1\ge676$, we have $N_1-8-2j_0\ge j_0$.

\emph{(1) A region which is not left when one goes into the past.} Let $E_1$ be the part of the range of the coordinates $\tilde x$ which belongs to $E$ and has $v_{\rm c}+\frac1{100}\tilde x^0\le44$. Since $\tilde x^0\le v_{\rm c}$, we have $E_0\subset E_1$. On $E_1$ we have $u_{\rm c}\ge\frac12$. Indeed, the differences between $u_{\rm c}$ and $u^{\rm b}$ and between $u^{\rm b}$ and $u$ are small (proof of Proposition~\ref{prop:nearsum}(i), and (2) of Section~\ref{subsec:start2}), so at a point with $u_{\rm c}<\frac12$ the function $\bar u$ in the proof of Lemma~\ref{lem:nearpast}(ii) equals $\frac{23}{32}$, while it equals 1 at $o_1$. A causal curve followed into the past from such a point stays in $\iota_{\cX}(\hat\cX)$ until it reaches $\sj(\cS)$ (Lemma~\ref{lem:embed}), and $\bar u$ does not increase toward the past, so the curve does not pass through $o_1$ until then. It does not pass through $o_1$ after that either, by Lemma~\ref{lem:nearpast}(iii). Hence such a point does not belong to $E=J^+(o_1)$. Therefore $E_1$ stays away from the boundary of the range of the coordinates $\tilde x$ and is compact. Moreover, the differential of $v_{\rm c}+\frac1{100}\tilde x^0$ is timelike, and this function decreases toward the past (on the central line we consider the one-sided derivatives in each direction). Hence a causal curve followed into the past from a point of $E_1$ can leave $E_1$ only through the boundary $C_0$ of $E$. After reaching $C_0$, as long as it is contained in $E$, this curve runs along a generator of $C_0$ in the direction of decreasing $r$ (Lemma~\ref{lem:coneachronal}(iii)), and therefore lies in $E_1$. Consequently $J^-(E_1)\cap E=E_1$.

\emph{(2) The series near the vertex.} In the coordinates $\tilde x$, the set $\{u_{\rm c}\ge\frac12,\ v_{\rm c}\le44\}$ is the intersection of two solid cones, hence convex. It contains $o_1$ and $E_1$, and it stays away from the boundary of the range of the coordinates. By the geodesic equation, on a convex neighborhood of the corresponding set of initial velocities, the exponential map at $o_1$ differs from a translation by a map which is small up to order $N_1-6$. Hence it is one-to-one there, and its image contains a neighborhood of the above set. We take the normal coordinates $z$ at $o_1$ on this image. Their range is a convex set containing 0, and the difference between $z$ and $\tilde x-\tilde x(o_1)$ is small up to order $N_1-6$. By (1), the part of a generator of $C_0$ up to a point of $E_1$ lies in $E_1$, so that, near $E_1$, $C_0$ is $\{\Gamma=0,\ z^0\ge0\}$. By Lemma~\ref{lem:bgflat}(iii), $\sfR(s)-s$ is small up to every order for $0\le s\le44$, and it is 0 at $s=0$, so that $\sfR(s)/s-1$ is also small. We extend $\sfR(s)/s$ to $s<0$ in such a way that this remains true up to order $N_1$. Hence the difference between $X_0$ of \eqref{eq:xvertex} and $\tilde x$ is small up to order $N_1-6$. Since $\Box_g\tilde x$ and $\Box_g\Gamma-8$ are also small, $\Box_gX_0$ is small up to order $N_1-8$, and from \eqref{eq:Xjsol} with $\mathsf f=0$ we see successively that $X_j$ is small up to order $N_1-6-2j$ ($j\ge1$). Since $N_1-8-2j_0\ge j_0$, the right-hand side of \eqref{eq:Xsum} is small up to order $j_0$.

\emph{(3) The remaining part.} Let $\chi_2$ be a smooth function which is 1 near $E_1$ and whose support is contained in the range where $z$ is defined, and set $F:=-\chi_2\Gamma^{j_0}\Box_gX_{j_0}$ on $E$ and $F:=0$ outside $E$. Then $F$ is of class $C^{j_0-1}$. Let $y$ be the solution of $\Box_gy=F$ which is 0 outside $E$. By (1) and the latter part of Lemma~\ref{lem:charwave} (with $K=E_1$), on $E_1$
\[
x=\sum_{j=0}^{j_0}\Gamma^jX_j+y.
\]
We estimate $y$. We extend $y$ on $E_1$ by 0 on $\{v_{\rm c}+\frac1{100}\tilde x^0\le44\}$ minus $E_1$. By Lemma~\ref{lem:coneachronal}(i), $y$ is 0 on the side $u<1$ near $C_0$, so that the extended function satisfies the wave equation whose right-hand side is $F$ extended in the same way (where $y=0$, the metric may be extended in any way, keeping it close to $\eta$). The cross-sections of this set on which $\tilde x^0$ is constant are balls. By (1), the energy flux through the hypersurface $\{v_{\rm c}+\frac1{100}\tilde x^0=44\}$ formed by their boundaries has a favorable sign. Hence, by the energy estimate for the derivatives of $y$ of order at most $j_0-2$, the $L^2$ norms of these derivatives on the cross-sections are small. Since the cross-sections through points of $E_0$ are balls of radius at least $\frac12$, the constants in the Sobolev inequality are uniform, and $y$ is small up to order $j_0-4$ on $E_0$. Since $k_1\le j_0-4$, $k_1\le N_1-6-2j_0$, the statement follows.
\end{proof}

\subsection{Estimates along the light cone}\label{subsec:startcone}
In this subsection we consider the part $r\ge10$, $X\le\log r_0+3$ of $C_0$. By \eqref{eq:Vrange}, this part contains the part $10\le r$, $v\le\frac92V$. At the points of $E$ near $C_0$ we use the coordinates $(u,r,\omega)$ and the frame $l,n,m,\bar m$ of Section~\ref{subsec:nu}. We write $\pa_u$ for the derivative with respect to $u$ with $r$ and $\omega$ fixed. The operators $\pa_u$, $\mathsf L=r\pa_r$ and the rotations commute with each other (except for rotations among themselves). For a function $\phi$, let $|\phi|_k$ be the sum of the absolute values of the derivatives of $\phi$ of order at most $k$ by $\pa_u$, $\mathsf L$ and the rotations; on $C_0$, the derivatives containing $\pa_u$ are taken to be the values from the side of $E$. We measure sizes by the following two functions:
\begin{equation}\label{eq:e12}
e_1(r):=CK_1^{-1}r^{-1}+C(K_1,r_0)\,\hat\eps\Bigl(\frac rV\Bigr)^{2\varkappa},\qquad e_2(r):=CK_1^{-1}r^{-1/2}+C(K_1,r_0)\,\hat\eps\Bigl(\frac rV\Bigr)^{2\varkappa}.
\end{equation}
The constants $C$ and $C(K_1,r_0)$ may differ at each occurrence. Accordingly, we also write $e_1$, $e_2$ for constant multiples of $e_1$, $e_2$. The first term represents the difference between the spherically symmetric solution $\cU_-$ and flat spacetime, and the second term the effect of the perturbation of the initial data. If $K_1$ is large, then $V\ge8r_0/(K_1\ell)$ by \eqref{eq:Vnew}, and hence $\frac rV\le C$ in the part considered here, so that $e_1$ and $e_2$ are arbitrarily small if $K_1$ is taken large and then $\eps_0$ small.

By Proposition~\ref{prop:nearsum}(ii) and \eqref{eq:Vrange}, the differences of the frame quantities and the connection coefficients from their flat values are as follows ($k\le N_1-4$). For $\varrho_0,\mu_0,\beta,p_0,p_+,p_-$, since $p(w)=0$,
\begin{equation}\label{eq:framee1}
|w-w_\flat|_k\le e_1(r)\qquad(w=\varrho_0,\mu_0,\beta,p_0,p_+,p_-).
\end{equation}
For $U$ and $p_1$, since $p(w)=1-\varkappa$,
\begin{equation}\label{eq:Uover}
\frac1r\bigl(|U+\tfrac12|_k+|p_1|_k\bigr)\le CK_1^{-1}r^{-2}+C(K_1,r_0)\,\hat\eps\Bigl(\frac rV\Bigr)^{2\varkappa}r^{-\varkappa}.
\end{equation}

We compare the set $x$ of coordinate functions with its value in flat spacetime. Set
\begin{equation}\label{eq:yPsi}
x_\flat:=(u+r,\ r\,\omega),\qquad\Psi_\flat:=(\tfrac12,-\tfrac12\omega),\qquad y:=x-x_\flat,\qquad\Psi:=n(x),\qquad\psi:=\Psi-\Psi_\flat.
\end{equation}
In the frame obtained by substituting the flat values \eqref{eq:flatw} for the frame quantities, $n(x_\flat)=\Psi_\flat$.

\begin{lemma}\label{lem:framewave}
For a function $\phi$,
\begin{equation}\label{eq:framewave}
\begin{aligned}
r^2\,\Box_g\phi={}&-2(\mathsf L-1)(r\,n\phi)+2\varrho_0\,r\,n\phi-2\mu_0\,\mathsf L\phi\\
&+2\bigl\{(r\,m)(r\,\bar m)\phi+(\beta-p_0)(r\,\bar m)\phi\bigr\}.
\end{aligned}
\end{equation}
Here $(r\,m)$ is the differential operator on the right-hand side of \eqref{II:eq:frame}, and $(r\,\bar m)\phi$, on which it acts, is treated as a quantity of spin weight $-1$. Hence, if $\Box_g\phi=0$, then
\begin{equation}\label{eq:Psieq}
\mathsf L(n\phi)=\varrho_0\,n\phi-\frac{\mu_0}r\,\mathsf L\phi+\frac1r\bigl\{(r\,m)(r\,\bar m)\phi+(\beta-p_0)(r\,\bar m)\phi\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
From $g^{-1}=-l\otimes n-n\otimes l+m\otimes\bar m+\bar m\otimes m$ we have $\Box_g\phi=-2\nabla^2\phi(l,n)+2\nabla^2\phi(m,\bar m)$. Since $\nabla_ln=0$, we have $r^2\nabla^2\phi(l,n)=r^2l(n\phi)=(\mathsf L-1)(r\,n\phi)$. By \eqref{eq:conncoef},
\[
r\,\nabla_m\bar m=\mu_0\,l-\varrho_0\,n-r\,g(\bar m,\nabla_mm)\,\bar m
\]
(since $l=-\nabla u$, $\nabla l$ is symmetric, and $\varrho_0$ is real). By $(r\,m)r=p_0r$, we have $r^2m(\bar m\phi)=(r\,m)(r\,\bar m\phi)-p_0(r\,\bar m\phi)$, and the part of $g(\bar m,\nabla_mm)$ determined by the connection of the standard sphere is contained in $\eth$. It suffices to combine these.
\end{proof}
The identity \eqref{eq:framewave} was also checked by computer (Appendix~\ref{app:check}). Equation \eqref{eq:Psieq} is an ordinary differential equation along the generators which determines the derivative $n\phi$ transversal to $C_0$ from the values of $\phi$ on $C_0$. Since $\varrho_0$ is close to $-1$, the effect of the initial value of $n\phi$ decreases as $r$ increases. The quantities $U$, $p_1$, which can become large as $\zeta\to0$, do not appear in \eqref{eq:Psieq}. They do appear in the formula expressing $\pa_u\phi$ by $n\phi$, but there it suffices that they are small compared with $r$, since $\phi=x^\mu$ is of the size of $r$. For this reason the derivatives $l(x)$, $m(x)$, $n(x)$ of $x$ with respect to the frame are all close to the flat ones, as in the next lemma.

\begin{lemma}\label{lem:conebound}
If $K_1$ is large and $\eps_0$ is small depending on $K_1$ and $r_0$, then on the part $r\ge10$, $X\le\log r_0+3$ of $C_0$, for $k\le N_++9$,
\begin{equation}\label{eq:conebound}
|y|_k\le r\,e_1(r),\qquad|\psi|_k\le e_2(r).
\end{equation}
\end{lemma}
\begin{proof}
We write $T$ for the derivatives along $C_0$ ($\mathsf L$ and the rotations). We have $k_1=2N_++20$. By induction on $j$, we show that, for $0\le j\le N_++9$,
\begin{equation}\label{eq:indj}
\begin{aligned}
|T^I\pa_u^jy|&\le r\,e_1(r)&&(|I|\le k_1-2j),\\
|T^I\pa_u^j\psi|&\le e_2(r)&&(|I|\le k_1-2j-2).
\end{aligned}
\end{equation}
If $k\le N_++9$ and $j+|I|\le k$, then $|I|\le k_1-2j-2$, so that the statement follows from this.

\emph{(1) The values at $r=10$.} By Lemma~\ref{lem:vertex}, $x-\tilde x$, together with its derivatives of order up to $k_1$, is at most $CK_1^{-1}+C(K_1,r_0)\,\hat\eps$. By Proposition~\ref{prop:nearsum}(iii), $\tilde x-x_\flat$ in $\frac34\le u\le\frac32$, $5\le r\le15$ is also of the same size. By \eqref{eq:framee1} and \eqref{eq:Uover}, the difference between $n$ and the $n$ in which the flat values are substituted for the frame quantities is also of the same size there. If we take $\eps_0$ small so that the terms $C(K_1,r_0)\,\hat\eps$ appearing here are at most $K_1^{-1}$, then these are at most $CK_1^{-1}$, and hence \eqref{eq:indj} holds at $r=10$ for all $j$.

\emph{(2) The estimate of $y$ for $j=0$.} On $C_0$ we have $y=(R_{\rm b}(r)-r)(1,\omega)$, so that, by Lemma~\ref{lem:bgflat}(iii), $|T^Iy|\le CK_1^{-1}\le r\,e_1(r)$.

\emph{(3) From the estimates of $\pa_u^jy$ to those of $\pa_u^j\psi$.} We use \eqref{eq:Psieq} for $\phi=x^\mu$ and subtract the equation with the flat values substituted for the frame quantities (which is satisfied by $x_\flat$, $\Psi_\flat$). Then
\begin{gather*}
\mathsf L\psi=\varrho_0\psi+\mathsf s,\\
\mathsf s:=(\varrho_0+1)\Psi_\flat-\frac1r\bigl\{\mu_0\mathsf Lx+\tfrac12\mathsf Lx_\flat\bigr\}+\frac1r\bigl\{(r\,m)(r\,\bar m)x-\eth\bar\eth x_\flat+(\beta-p_0)(r\,\bar m)x\bigr\}.
\end{gather*}
The only derivatives of $y$ contained in $\mathsf s$ are derivatives by $T$ of order at most 2. By $|x_\flat|_k\le Cr$ and \eqref{eq:framee1}, and using the part of \eqref{eq:indj} concerning $y$ up to $j$, we have $|T^I\pa_u^j\mathsf s|\le e_1(r)$. When $T^I\pa_u^j$ is applied to $\varrho_0\psi$, we get the sum of $\varrho_0\,T^I\pa_u^j\psi$ and products of derivatives of $\varrho_0+1$ (which are at most $e_1(r)$) with low-order derivatives of $\psi$. Hence, from the estimates of $\psi$ with at most $j-1$ derivatives $\pa_u$,
\[
\bigl|\mathsf L(T^I\pa_u^j\psi)-\varrho_0\,T^I\pa_u^j\psi\bigr|\le e_1(r)+e_1(r)\sum_{|I'|<|I|}|T^{I'}\pa_u^j\psi|.
\]
Since $|\varrho_0+1|\le e_1(r)\le\frac14$, integrating from $r=10$, by induction on $|I|$, we obtain
\[
|T^I\pa_u^j\psi|(r)\le\Bigl(\frac{10}r\Bigr)^{3/4}|T^I\pa_u^j\psi|(10)+C\int_{10}^r\Bigl(\frac{r'}r\Bigr)^{3/4}e_1(r')\frac{dr'}{r'}\le e_2(r).
\]

\emph{(4) From the estimates of $\pa_u^j\psi$ to those of $\pa_u^{j+1}y$.} By \eqref{II:eq:frame}, $\pa_ux=\Psi-\frac1r(U\mathsf L+\bar p_1\eth+p_1\bar\eth)x$. Substituting the flat values gives $\pa_ux_\flat=\Psi_\flat+\frac1{2r}\mathsf Lx_\flat$, so that
\[
\pa_uy=\psi-\frac1r\bigl\{(U+\tfrac12)\mathsf L+\bar p_1\eth+p_1\bar\eth\bigr\}x_\flat-\frac1r\bigl\{U\mathsf L+\bar p_1\eth+p_1\bar\eth\bigr\}y.
\]
We apply $T^I\pa_u^j$ to this ($|I|\le k_1-2j-2$). The first term is at most $e_2(r)\le r\,e_1(r)$. The second term is at most $r\,e_1(r)$ by $|x_\flat|_k\le Cr$ and \eqref{eq:Uover}. As for the third term, since $\frac1r(|U|_k+|p_1|_k)\le C$ by \eqref{eq:Uover}, it is at most $r\,e_1(r)$ by the part of \eqref{eq:indj} concerning $y$ up to $j$. This is \eqref{eq:indj} for $\pa_u^{j+1}y$.
\end{proof}

\subsection{The metric and the fluid in the coordinates $x$}\label{subsec:startM1}
We write the null coordinates determined by $x$ as
\[
r_x:=|(x^1,x^2,x^3)|,\qquad u_x:=x^0-r_x,\qquad v_x:=x^0+r_x,\qquad\omega_x:=\frac{(x^1,x^2,x^3)}{r_x}.
\]
When the $u,v,\omega,r$ of Section~\ref{sec:metric} are used with $x$ regarded as the standard coordinates, they denote these. In order to distinguish them from the label $u$ of the light cone and from $r$, $\omega$ on it, in this section we attach the subscript $x$. By \eqref{eq:xonC}, $u_x=1$, $v_x=v$, $\omega_x=\omega$ on $C_0$.

\begin{lemma}\label{lem:changex}
If $K_1$ is large and $\eps_0$ is small depending on $K_1$ and $r_0$, then the following hold on the part $r\ge10$, $X\le\log r_0+3$ of $C_0$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $k\le N_++8$, we have $|u_x-u|_k\le e_2(r)$, $|\omega_x-\omega|_k+|\log v_x-\log(2r)|_k\le Cr^{-1}+e_2(r)$, $|v_x/(u+2r)-1|_k\le e_1(r)$.
\item For the components $g^{\alpha\beta}$ in the standard coordinates $x$, we have $|g^{\alpha\beta}-\eta^{\alpha\beta}|_k\le e_2(r)$ for $k\le N_++8$.
\item The vector fields $Z\in\{S,\Omega_{ij},\Omega_{0i}\}$ of Section~\ref{subsec:msetup} are linear combinations of $\pa_u,\mathsf L$ and the rotations, whose coefficients $a$ satisfy $|a|_{N_++7}\le C$. Conversely, $\pa_u,\mathsf L$ and the rotations are linear combinations of the fields $Z$, whose coefficients satisfy the same estimate. In particular, the differential of $x$ is invertible.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) From $x=x_\flat+y$ and $|y|_k\le r\,e_1(r)$, the quantities $r_x/r-1$, $\omega_x-\omega$, $v_x/(u+2r)-1$ are at most $e_1(r)$ in the sense of $|\cdot|_k$, and the estimates of $\omega_x$ and $v_x$ follow. Set $D:=u_x-u$. Since $n(r_x)=\sum_i\omega_x^in(x^i)$,
\[
n(u_x)=\Psi^0-\sum_i\omega_x^i\Psi^i=1+\psi^0-\tfrac14|\omega_x-\omega|^2-\sum_i\omega_x^i\psi^i
\]
and $|n(u_x)-1|_k\le e_2(r)$. By \eqref{II:eq:frame} and $\mathsf Lu=\eth u=0$,
\[
\pa_uD=\{n(u_x)-1\}-\frac1r\bigl(U\mathsf L+\bar p_1\eth+p_1\bar\eth\bigr)D.
\]
Since $D=0$ on $C_0$, its derivatives along $C_0$ are also 0. By \eqref{eq:Uover}, $\frac1r(|U|_k+|p_1|_k)\le C$, so that, by induction on the number of derivatives $\pa_u$, we obtain $|D|_k\le e_2(r)$.

(ii) We have $g^{\alpha\beta}=-l(x^\alpha)n(x^\beta)-n(x^\alpha)l(x^\beta)+m(x^\alpha)\bar m(x^\beta)+\bar m(x^\alpha)m(x^\beta)$. By \eqref{eq:conebound} and \eqref{eq:framee1}, $l(x)=\frac1r\mathsf Lx$ and $m(x)=\frac1r(p_0\mathsf L+p_+\eth+p_-\bar\eth)x$ differ by at most $e_1(r)$ from the expressions with the flat values substituted, and for $n(x)$ the difference is $\psi$. The expression with the flat values substituted is $\eta^{\alpha\beta}$, so that the statement follows.

(iii) In the coordinates $(u_x,\log v_x,\omega_x)$, the coefficients of $S$, $\Omega_{ij}$, $\Omega_{0i}$ are smooth functions of $u_x$, $v_x^{-1}$, $\omega_x$ ($S(u_x)=u_x$, $S(\log v_x)=1$, $\Omega_{0i}u_x=-u_x\omega_x^i$, $\Omega_{0i}\log v_x=\omega_x^i$, $\Omega_{0i}\omega_x^j=\frac{x^0}{r_x}(\delta^{ij}-\omega_x^i\omega_x^j)$ and so on). By the proof of (i), the differential of the transformation from $(u,\log r,\omega)$ to $(u_x,\log v_x,\omega_x)$ differs by at most $e_2(r)$ from that of the transformation to $(u,\log(u+2r),\omega)$. At $u=1$ the matrix of the latter differs from the identity matrix only in the row of $\log(u+2r)$, by $\frac1{1+2r}(1,-1,0,0)$. Hence, for $r\ge10$, the matrix of the former differs from the identity matrix by at most $\frac12$, and its entries are bounded in the sense of $|\cdot|_{N_++7}$. Hence the same is true of the inverse matrix. The converse statement is due to the fact that $\pa_{u_x}$, $v_x\pa_{v_x}$, $\pa_{\omega_x}$ are, near $C_0$, linear combinations of the fields $Z$ with bounded coefficients.
\end{proof}

\subsection{The assumptions are satisfied}\label{subsec:startprop}
We regard $x=(x^0,\dots,x^3)$ as coordinates and use the notation of Sections~\ref{sec:metric} and \ref{sec:fluid}. In the expressions taken from those sections, such as $\{u=1\}$, $\cD_c$, $\sfH(du,du)$ and $e^A$, the symbols $u,v,r,\omega$ denote $u_x,v_x,r_x,\omega_x$ (Section~\ref{subsec:startM1}). We attach the subscript $x$ only where these have to be distinguished from the label $u$ of the light cone and from $r$, $\omega$ on it. We use Proposition~\ref{prop:inside} with $N_+$ as the order of derivatives, with $\bar c=4V$, and with
\[
\kappa_1=K_1^{-1/2},\qquad\eps_1=C(K_1,r_0)\,\hat\eps,\qquad\delta(v)=\kappa_1v^{-\mathsf a}+\eps_1\Bigl(\frac v{4V}\Bigr)^{\mathsf a}.
\]
Then $\delta_*=\kappa_1+\eps_1$. Here $C(K_1,r_0)$ is a constant independent of $\sd'$, which is determined in the proof of the next proposition, and $\eps_0$ is taken small so that $\eps_1\le\kappa_1$.

\begin{proposition}\label{prop:start}
If $K_1$ is large and $\eps_0$ is small depending on $K_1$ and $r_0$, then the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item $x$ is a diffeomorphism of $E_0$ onto its image in $\{x\in\R^4:u\ge1\}$, and the image contains $\cD_{32}$. $x$ maps $C_0$ one-to-one onto $\{u=1\}$, and the differential of $x$ is invertible at every point of $C_0$ with $v\le\frac92V$.
\item \ref{it:M1} holds for $u=1$, $1\le v\le4V$.
\item \eqref{eq:F1} holds on $\cD_{32}$ and on $\{u=1,\ v\le4V\}$. It holds whether the angle separating the regions is taken to be $\theta_{\rm f}$ or $\frac12\theta_{\rm f}$.
\item For the constants $C_1$, $C_5$ of Proposition~\ref{prop:inside}, \eqref{eq:B1} holds and $\hat e^4\le\delta_*/C_5$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Proof of (i).} In the proof of Lemma~\ref{lem:vertex}, $x$ was written on $E_0$ as the sum $\sum_j\Gamma^jX_j+y$. This sum is defined on the whole of the set $\{u_{\rm c}\ge\frac12,\ v_{\rm c}\le43\}$, which contains $E_0$ and is convex in the coordinates $\tilde x$. On this set the difference between the sum and $\tilde x$ is small, including its first derivatives (outside $E$ we have $y=0$). Integrating the derivatives of this difference along line segments, we see that the sum is one-to-one on this set, and its differential is invertible. Hence $x$ is a diffeomorphism of $E_0$ onto its image. On $C_0$ we have $u_x=1$. If we decrease $\tilde x^0$ from a point of $E_0$ not belonging to $C_0$, keeping $(\tilde x^1,\tilde x^2,\tilde x^3)$ fixed, we reach $C_0$ while staying within $E_0$. On this line the derivative of $x^0$ with respect to $\tilde x^0$ is close to 1 and those of $x^1,x^2,x^3$ are close to 0, so that $u_x=x^0-r_x$ increases strictly with $\tilde x^0$, also where the line passes through a point with $r_x=0$. Hence $u_x>1$ at the original point. That is, $x(E_0)\subset\{u\ge1\}$, and a point $p\in E_0$ with $x(p)\in\{u=1\}$ belongs to $C_0$.

We show that the image contains $\cD_{32}$. The set $\cD_{32}\cap\{u>1\}$ is connected and meets $x(E_0)$. Since $E_0$ is compact, $x(E_0)$ is a closed set. If $p\in E_0$, $x(p)\in\cD_{32}\cap\{u>1\}$, then $p\notin C_0$, and $v_{\rm c}(p)<43$ since $v_x(p)\le32$. Hence $p$ is an interior point of $E_0$, and $x(E_0)$ contains a neighborhood of $x(p)$. Therefore the intersection of $\cD_{32}\cap\{u>1\}$ and $x(E_0)$ is open and closed in $\cD_{32}\cap\{u>1\}$, and is equal to the whole of it. It remains to take the closure.

The statement on $C_0$ follows from the fact that $R_{\rm b}$ increases strictly from 0 to $\infty$, and from \eqref{eq:xonC}. The invertibility of the differential follows, for $r\le10$, from the statement on $E_0$, and, for $r\ge10$, $v\le\frac92V$, from \eqref{eq:Vrange} and Lemma~\ref{lem:changex}(iii).

\emph{Proof of (ii).} First we consider the part $r\ge10$, $v\le\frac92V$ of $C_0$. The quantity $\sfH^{\alpha\beta}=\sqrt{|\det g|}\,g^{\alpha\beta}-\eta^{\alpha\beta}$ is a smooth function of $g^{\alpha\beta}$ which is 0 when $g=\eta$. Hence, by Lemma~\ref{lem:changex}(ii), (iii), for $|J|\le N_++4$,
\begin{equation}\label{eq:Hcone}
|Z^J\sfH|\le e_2(r).
\end{equation}
The same holds for $\sfH_J=\cL^J\sfH$. By \eqref{eq:Zgain}, $|\bar\pa\sfH_J|\le v^{-1}e_2(r)$ for $|J|\le N_++3$.

Next we examine $\sfH(du,du)$ and $\sfH(du,e^A)$. Since $C_0=\{u_x=1\}$ is a null hypersurface, $\sfH(du,du)=0$ on $C_0$. By \eqref{eq:xonC}, the tangent vector $l$ of the generators of $C_0$ is $R_{\rm b}'(r)(1,\omega)$ in the coordinates $x$. The vector obtained by raising $du_x$ with $g$ is parallel to it, so that $\sfH(du,e^A)=\sqrt{|\det g|}\,g^{-1}(du,e^A)=0$ on $C_0$. The $u$ component of \eqref{eq:wavegauge} has the form $\pa_u\sfH^{uu}=\frac1r\mathsf q$, where $\mathsf q$ is a linear combination, with bounded coefficients, of components of $\sfH$ acted on by $v\pa_v$, $\Omega_{ij}$ or constants. From the $e^A$ components in coordinates on the sphere, $\pa_u\sfH^{uA}$ also has the same form. The coefficients are smooth functions of $u,v^{-1},\omega$. Differentiating these repeatedly by $\pa_u$, $v\pa_v$, $\Omega$ and using \eqref{eq:Hcone}, we see that, for $i\ge1$, $i+j+|L|\le N_++2$, on $C_0$
\begin{equation}\label{eq:Hbad}
|\pa_u^i(v\pa_v)^j\Omega^L\sfH^{uu}|+\sum_A|\pa_u^i(v\pa_v)^j\Omega^L\sfH^{uA}|\le v^{-1}e_2(r).
\end{equation}
For $i=0$ the left-hand side is 0.

From this we derive estimates of $\sfH_J(du,du)$ and $\sfH_J(du,e^A)$. For a symmetric tensor field $\sfK^{\alpha\beta}$ of rank 2,
\[
(\cL_Z\sfK)(du,du)=Z(\sfK(du,du))-2\,\sfK(d(Zu),du)
\]
and a formula of the same form holds for $(\cL_Z\sfK)(du,e^A)$. The function $Zu$ is one of $u$, $0$, $-u\omega^i$, and $d\omega^i=\frac1r\sum_Ac^i_Ae^A$ ($c^i_A$ are smooth functions of $\omega$). The $dv$ component of $\cL_Ze^A$ appears only when $Z=\Omega_{0i}$, and its coefficient is at most a constant multiple of $\frac ur$. Hence $(\cL_Z\sfK)^{uu}$ and $(\cL_Z\sfK)^{uA}$ are linear combinations, with bounded coefficients, of $Z\sfK^{uu}$, $Z\sfK^{uA}$, $\sfK^{uu}$, $\sfK^{uB}$, and products of $\frac1r$ with the other components of $\sfK$. Repeating this and using \eqref{eq:Hcone} and \eqref{eq:Hbad}, we obtain, for $|J|\le N_++1$,
\[
|\sfH_J(du,du)|+\sum_A|\sfH_J(du,e^A)|\le v^{-1}e_2(r).
\]

Since $1\le\frac v{2r}\le2$, $\mathsf a\le\frac1{16}$, $\mathsf a\le2\varkappa$, we have, for $v\le4V$,
\[
e_2(r)\le CK_1^{-1}v^{-\mathsf a}+C(K_1,r_0)\,\hat\eps\Bigl(\frac v{4V}\Bigr)^{\mathsf a}.
\]
If $K_1$ is large, then $CK_1^{-1}\le K_1^{-1/2}=\kappa_1$, and if the constant $C(K_1,r_0)$ in $\eps_1$ is taken large, the right-hand side is at most $\delta(v)$. This proves \ref{it:M1} for $r\ge10$. The part $r\le10$ is contained in $E_0$, and there, by Lemma~\ref{lem:vertex} and Proposition~\ref{prop:nearsum}(i), the derivatives of order at most $N_++4$ of the components of $\sfH$ in the coordinates $x$ are at most $CK_1^{-1}+C(K_1,r_0)\,\hat\eps$. Since $v$ is bounded there, the three estimates of \ref{it:M1} hold in the same way. The equalities $\sfH(du,du)=\sfH(du,e^A)=0$ hold for the same reason as above.

\emph{Proof of (iii), the part $r\ge10$ of $C_0$.} By \eqref{eq:hatg}, \eqref{eq:vsig}, \eqref{eq:Uout},
\[
\varsigma=\log\frac{|\det g|^{1/4}u_xv_xf}{\hat e},\qquad\sfp=|\det g|^{-1/4}\,\frac{u_x}{v_x}\,\mathsf u(\pa_{u_x}),\qquad\sfs_A=|\det g|^{-1/4}\,\mathsf u(e_A).
\]
Here $\mathsf u$ denotes the one-form $\mathsf u_\mu dx^\mu$. We write $e_3$ for a quantity which is at most $CK_1^{-1}+C(K_1,r_0)\,\hat\eps(r/V)^{2\varkappa}$ in the sense of $|\cdot|_k$ for $k\le N_++5$. The function $e_2(r)$ is also an instance of $e_3$. From \eqref{eq:qcomp} and $f^4=-\frac34g(q,q)$ we have $f^4=\frac32r^{-2}\zeta^2(x_nx_l-|x_m|^2)$. When the values of \eqref{eq:xflat} are substituted, $\frac32r^{-2}\zeta^2x_{n,\flat}x_{l,\flat}=\{\hat e/(u(u+2r))\}^4$, so that, by \eqref{eq:nearx} and Lemma~\ref{lem:changex}(i), $u_xv_xf/\hat e=1+e_3$, and $\varsigma=e_3$. Moreover, from $\mathsf u=\frac{\sqrt3}2f^{-2}q$,
\begin{equation}\label{eq:ulnm}
\mathsf u(n)=-\frac{u+2r}{2u}(1+e_3),\qquad\mathsf u(l)=-\frac u{u+2r}(1+e_3),\qquad\mathsf u(m)=e_3.
\end{equation}

From the proof of Lemma~\ref{lem:changex}(ii), written in components in the coordinates $x$, the differences between $l$, $n$, $m$ and $2\pa_{v_x}$, $\pa_{u_x}$, $r^{-1}\mathfrak e_0$ are at most $e_2(r)$. Hence, when $\pa_{u_x}$ and $e_A$ are written as linear combinations of $l,n,m,\bar m$, the differences between the coefficients and their values in the flat case are also at most $e_2(r)$. Since $|\mathsf u(n)|_k\le Cr$, the error in the coefficient of $n$ produces an error of the order of $r\,e_2(r)$ in $\mathsf u(\pa_{u_x})$, but since $\sfp$ carries the factor $u_x/v_x$, we have $\sfp=-\frac12+e_3$. For the coefficient of $n$ in $e_A$ a better estimate is needed. It is equal to $-g(e_A,l)=e_A(u)=e_A(u-u_x)$, and by Lemma~\ref{lem:changex}(i) and \eqref{eq:Zgain} it is at most $r^{-1}e_2(r)$. Hence $\sfs_A=e_3$.

Where $\xi\ge\frac14\theta_{\rm f}$, that is, in the part $v\le4/\theta_{\rm f}$ of $C_0$, estimates of the components in \eqref{eq:Uin} are also needed. For this it suffices to estimate, in addition, the difference between $\hu(\pa_{\check v})=|\det g|^{-1/4}\frac{v_x}{u_x}\mathsf u(\pa_{v_x})$ and its flat value $-\frac12$. Since $\pa_{v_x}$ is the sum of $\frac12l$ and a linear combination of $l,n,m,\bar m$ whose coefficients are at most $e_2(r)$, this difference is at most $e_3+Cr\,v_x\,e_2(r)$. Since $r$ and $v_x$ are at most $4/\theta_{\rm f}$, this is at most $C(\theta_{\rm f})\,e_3$.

The fields $\pa_a=u\pa_u$, $\pa_b=v\pa_v$, $\Omega_{ij}$ are, near $C_0$, linear combinations of the fields $Z$ with bounded coefficients, and hence, by Lemma~\ref{lem:changex}(iii), linear combinations of $\pa_u,\mathsf L$ and the rotations with bounded coefficients. In the part $v\le4/\theta_{\rm f}$, the two definitions in \eqref{eq:Uk} of the size of the derivatives are the same up to a constant factor depending only on $\theta_{\rm f}$ and the order. From the above, noting that $\frac rV\le C$, for $v\le4V$
\[
|\bU|_{(N_++1)}\le C(\theta_{\rm f})\,K_1^{-1}+C(K_1,r_0)\,\hat\eps.
\]
Since $\theta_{\rm f}$ is fixed before $K_1$, the right-hand side is at most $\kappa_1+\eps_1=\delta_*$ if $K_1$ and the constant $C(K_1,r_0)$ in $\eps_1$ are large.

\emph{Proof of (iii), the remaining part.} On $\cD_{32}$ and on the part $r\le10$ of $C_0$, by Lemma~\ref{lem:vertex} and Proposition~\ref{prop:nearsum}(i), $x-\tilde x$, $g-\eta$, $\hat e^{-1}(\bw-\bw_\flat)$, together with their derivatives of order at most $N_++4$, are at most $CK_1^{-1}+C(K_1,r_0)\,\hat\eps$. Since $\frac1u+\frac1v=\frac{2x^0}{(x^0)^2-r_x^2}$ is smooth in $u\ge\frac12$, we may take for $\bw_\flat$ the expression \eqref{eq:wflat} written in the coordinates $x$. When $g=\eta$, $\bw=\bw_\flat$, we have $\varsigma=0$, $\hu=-d\check x^0$, $\bU=0$. Since $\bU$ is a smooth function of $g$, $\hat e^{-1}\bw$, $x$, and $v$ is bounded in this part, we obtain $|\bU|_{(N_++1)}\le\delta_*$ in the same way as above.

\emph{Proof of (iv).} Let $v\le32$. From $\delta(v_0)\ge\kappa_1v_0^{-\mathsf a}$ and $\mathsf a\le\frac1{16}$, for all $1\le v_0\le4V$,
\[
\omega_{v_0}(v)\le\delta(v_0)^{-2}\Bigl(\frac v{v_0}\Bigr)^{1/4}\le\kappa_1^{-2}v_0^{2\mathsf a}\Bigl(\frac v{v_0}\Bigr)^{1/4}\le C\kappa_1^{-2}.
\]
By the same estimates as at the end of the proof of (iii),
\[
\cN(32)\le C\kappa_1^{-1}\bigl\{CK_1^{-1}+C(K_1,r_0)\,\hat\eps\bigr\}\le CK_1^{-1/2}+C(K_1,r_0)\,\hat\eps
\]
and this is at most $C_1$ if $K_1$ is large and then $\eps_0$ is small. Since $\sfF$ is quadratic in $q$, it is, on $\cD_{32}$, together with its derivatives of order at most $N_++1$, at most $C\hat e^4\le CK_1^{-6}$. Therefore the integral on the left-hand side of \eqref{eq:M2} is at most $C\kappa_1^{-2}K_1^{-12}\le\frac12$. Moreover, since $u,v\le32$ and $\delta_*\ge K_1^{-1/2}$, the pointwise values satisfy $CK_1^{-6}\le\frac12\delta_*u^{-1}v^{-2}$ and $CK_1^{-6}\le\frac12\delta_*u^{-1/2}v^{-5/2}$. That is, \eqref{eq:B1} holds. The inequality $\hat e^4=e_0^4K_1^{-6}\le K_1^{-1/2}/C_5\le\delta_*/C_5$ also holds if $K_1$ is large.
\end{proof}

\section{Existence of the solution inside the light cone}\label{sec:conclusion}

In this section we use the estimates of Proposition~\ref{prop:inside} to study the solution inside $C_0$ on the whole of the range $\varpi\le4V$. We identify a part of $E=J^+(o_1)$ with $\cD_c$ by means of the coordinates $x$, and increase $c$ from 32 to $4V$. Since the constants in the estimates of Proposition~\ref{prop:inside} do not depend on $c$, the increase of $c$ does not stop on the way. In Section~\ref{subsec:psiext} we prove two lemmas for extending an embedding of $\cD_c$ into $M$, and in Section~\ref{subsec:existence} we use them to carry out this argument.

\subsection{Extending the embedding}\label{subsec:psiext}
We say that a function or a map on $\cD_c$ is smooth if it is the restriction of a smooth function or map defined on a neighborhood of $\cD_c$ in $\R^4$ (this includes the vertex $(1,0,0,0)$, the boundary and the corners). Since the lemmas of this subsection are also used in Section~\ref{sec:global} for other coordinates, we state them for a general set of coordinates. Let $32<c_*\le\infty$, and let $y:E\to\R^4$ be a map, smooth up to $C_0$, with $y(o_1)=(1,0,0,0)$, $y(C_0)\subset\{u=1\}$, satisfying the following.
\begin{equation}\label{eq:ycond}
\begin{gathered}
\text{$y$ maps $C_0\cap\{v\circ y<c_*\}$ one-to-one onto $\{u=1,\ v<c_*\}$, and}\\
\text{the differential of $y$ is invertible at every point of $C_0\cap\{v\circ y<c_*\}$.}
\end{gathered}
\end{equation}
By Proposition~\ref{prop:start}(i), $y=x$ satisfies this condition with $c_*=\frac92V$. The next lemma says that $y$ maps $E$, near $C_0$, to the side $\{u\ge1\}$.

\begin{lemma}\label{lem:ylocal}
Let $p\in C_0$, $v(y(p))<c_*$. There is a neighborhood of $p$ in $E$ which is mapped diffeomorphically by $y$ onto a neighborhood of $y(p)$ in $\{u\ge1\}$. The only points of this neighborhood mapped into $\{u=1\}$ are the points of $C_0$.
\end{lemma}
\begin{proof}
If $y$ is extended smoothly to a neighborhood of $p$, it becomes a diffeomorphism of a small neighborhood $W$ of $p$ onto a small ball $B$ centered at $y(p)$. By the invariance of domain, $y$ maps open subsets of $C_0\cap\{v\circ y<c_*\}$ to open subsets of $\{u=1\}$, so that, if $B$ is taken small, $y(C_0\cap W)=\{u=1\}\cap B$. The set $B$ with $\{u=1\}$ removed splits into the two connected parts $\{u>1\}$ and $\{u<1\}$. Since the boundary of $E$ is $C_0$, $y(E\cap W)$ is equal to $B\cap\{u\ge1\}$ or $B\cap\{u\le1\}$ (Lemma~\ref{lem:coneachronal}(i)). The set $C_0\cap\{v\circ y<c_*\}$ is connected, and which of the two occurs does not change when $p$ is moved in it. At $p=o_1$, the differential of $y$ maps the future light cone to the tangent cone of $\{u=1\}$ at its vertex, and hence maps the convex hull of the former cone to the convex hull of the latter; therefore the first of the two cases occurs.
\end{proof}

\begin{lemma}\label{lem:psiext}
Let $32\le c<c_*$, and let $\Psi:\cD_c\to M$ be a smooth embedding satisfying
\begin{equation}\label{eq:psicond}
\Psi(\cD_c)\subset E,\qquad\Psi(\cD_c\cap\{u=1\})\subset C_0,\qquad y\circ\Psi=\mathrm{id}.
\end{equation}
Suppose that on $\cD_c$ the components of the metrics $\Psi^*g$ and $\eta$ differ by at most $\frac1{100}$, that $d\varpi$ is timelike with respect to $\Psi^*g$, and that $x^0$ and $\varpi$ increase toward the future (at the center $r=0$, this is required also for the limits of $d\varpi$ obtained by approaching from any direction). Then the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item Every inextendible causal curve followed into the past in $M$ from a point of $\Psi(\cD_c)$ reaches $C_0$. Until it does, it runs within $\Psi(\cD_c)$, with $x^0$ and $\varpi$ decreasing.
\item $\Psi(\{\varpi<c\})$ is an open set of $E$.
\item $\Psi$ is the only smooth embedding $\cD_c\to M$ satisfying \eqref{eq:psicond}.
\item There is a $c'\in(c,c_*)$ such that $\Psi$ extends to a smooth embedding of $\cD_{c'}$ into $M$ satisfying \eqref{eq:psicond} (with $c$ replaced by $c'$).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) While the curve is in $\Psi(\cD_c)$, $x^0$ and $\varpi$ decrease strictly toward the past. Since $y\circ\Psi=\mathrm{id}$, $y$ is a local diffeomorphism near points of the image of $\{\varpi=c,\ u>1\}$, and by continuity $\varpi\circ y$ decreases strictly toward the past also where it slightly exceeds $c$. Hence from a point of the image of $\{\varpi=c,\ u>1\}$ the curve enters the side $\varpi<c$. Since $\cD_c\cap\{u>1,\ \varpi<c\}$ is an open set of $\R^4$, the curve does not leave $\Psi(\cD_c)$ immediately from the image of a point of it. Therefore, if the curve leaves $\Psi(\cD_c)$, it does so from a point of the image of $\{u=1\}$, that is, from a point of $C_0$. Since $M$ is globally hyperbolic, a past-inextendible causal curve cannot remain in the compact set $\Psi(\cD_c)$. Hence the curve reaches $C_0$.

(ii) Let $\varpi(a)<c$. If $u(a)>1$, then $a$ is an interior point of $\cD_c$, so that the image of a neighborhood of $a$ is a neighborhood of $\Psi(a)$ in $M$. If $u(a)=1$, then $v(a)\le\varpi(a)<c_*$, so that near $a$ the map $\Psi$ is equal to the inverse of $y$ on the neighborhood of Lemma~\ref{lem:ylocal} (with $p=\Psi(a)$). Hence the image of a neighborhood of $a$ is a neighborhood of $\Psi(a)$ in $E$.

(iii) Let $\Psi'$ be another smooth embedding satisfying \eqref{eq:psicond}. On $\cD_c\cap\{u=1\}$, by \eqref{eq:ycond}, both $\Psi$ and $\Psi'$ are equal to the inverse of $y$ on $C_0$. Suppose that $\Psi(a)=\Psi'(a)$. Since $y\circ\Psi=\mathrm{id}$, the differential of $y$ is invertible at $\Psi(a)$, and $y$ is one-to-one near $\Psi(a)$. Hence $\Psi=\Psi'$ near $a$. That is, the set of points where $\Psi$ and $\Psi'$ agree is nonempty and open and closed in $\cD_c$. Since $\cD_c$ is connected, $\Psi=\Psi'$.

(iv) The set $\cK:=\Psi(\cD_c)$ is compact, and $y$ is one-to-one on $\cK$. Each point $\Psi(a)$ of $\cK$ has a neighborhood in $E$ which is mapped diffeomorphically by $y$ onto an open set of $\{u\ge1\}$. Indeed, if $u(a)>1$, then $\Psi(a)\notin C_0$ since $y(\Psi(a))=a$, so that $\Psi(a)$ is an interior point of $E$, and we use the inverse function theorem. If $u(a)=1$, then $v(a)\le c<c_*$, and we use Lemma~\ref{lem:ylocal}. A continuous map which is one-to-one on a compact set and one-to-one near each of its points is one-to-one on some neighborhood of the set. Hence there is a neighborhood $\cO$ of $\cK$ in $E$ such that $y$ is a diffeomorphism of $\cO$ onto an open set of $\{u\ge1\}$, and the only points of $\cO$ mapped into $\{u=1\}$ are the points of $C_0$. Since $y(\cO)$ contains the compact set $\cD_c$, it also contains $\cD_{c'}$ if $c'>c$ is close to $c$. It suffices to extend $\Psi$ to $\cD_{c'}$ by the inverse of $y$ on $\cO$.
\end{proof}

The next lemma takes an embedding which is defined up to, but not including, the boundary $\{\varpi=c\}$, and extends it to this boundary. The mere fact that the solution is smooth up to the boundary does not show that the image of the boundary lies in $M$. We use, through Lemma~\ref{lem:glue}, that $M$ is the maximal development.

\begin{lemma}\label{lem:psiclose}
Let $32<c<c_*$, and let $\Psi:\{u\ge1,\ \varpi<c\}\to M$ be a map such that, for every $c'\in[32,c)$, its restriction to $\cD_{c'}$ satisfies the assumptions of Lemma~\ref{lem:psiext}. Assume the following three conditions on $\{u\ge1,\ \varpi<c\}$.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{it:psi1} The derivatives of order at most 8 of the components of $\Psi^*g$ and $\Psi^*q$ are bounded, and $f$ is bounded below by a positive constant.
\item\label{it:psi2} The derivatives of all orders of the functions $(\Box_gy^\mu)\circ\Psi$ are bounded.
\item\label{it:psi3} $d\varpi$ is uniformly timelike with respect to $\Psi^*g$. That is, $g^{-1}(d\varpi,d\varpi)$ is at most a negative constant.
\end{enumerate}
Then $\Psi$ extends to a smooth embedding of $\cD_c$ into $M$ satisfying \eqref{eq:psicond}, and the extended $\Psi$ also satisfies the assumptions of Lemma~\ref{lem:psiext}.
\end{lemma}
\begin{proof}
We write $g$, $q$, $\bw$ for $\Psi^*g$, $\Psi^*q$, $\Psi^*\bw$.

\emph{(1) The solution extends smoothly to the whole of $\cD_c$.} Set $\mathsf f^\mu:=\Box_gy^\mu$. In the coordinates $y$ we have $g^{\alpha\beta}\Gamma^\mu_{\alpha\beta}=-\mathsf f^\mu$, so that the only term of $\Ric_{\mu\nu}$ containing second derivatives of $g$ is $-\frac12g^{\alpha\beta}\pa_\alpha\pa_\beta g_{\mu\nu}$, and in addition there appear terms containing derivatives of $\mathsf f$ of order at most 1. Hence, by \eqref{II:eq:ricq}, $(g,\pa g,q)$ satisfies a quasilinear symmetric hyperbolic system. Its coefficients are smooth functions of $(g,\pa g,q)$, $\mathsf f$, $\pa\mathsf f$. Near $\{u=1,\ v\le c\}$, by $c<c_*$ and \eqref{eq:ycond}, $y$ are coordinates which are smooth up to $C_0$. Hence the derivatives of all orders of $g$, $q$ (including those in the directions transversal to $C_0$) are bounded on $\{u=1,\ v\le c\}$. By \ref{it:psi3}, the hypersurfaces $\{\varpi=s\}$ are uniformly spacelike (these hypersurfaces are not smooth at $r=0$, but they are Lipschitz continuous, so that the divergence theorem can be used). We show by induction on $k$ that the derivatives of order at most $k$ of $(g,\pa g,q)$ are square integrable on $\{u\ge1,\ \varpi<c\}$. For $k=7$ this follows from \ref{it:psi1}. Suppose that it holds for some $k\ge7$. Since $\{u\ge1,\ \varpi<c\}$ is a bounded region with Lipschitz continuous boundary, the four-dimensional Sobolev inequality shows that the derivatives of order at most $k-3$ are bounded. We differentiate the system $k+1$ times. By the assumption of Lemma~\ref{lem:psiext}, the components of $g$ and $\eta$ differ by at most $\frac1{100}$, so that the inverse matrix of $g$ is also bounded. Hence, by \ref{it:psi1} and \ref{it:psi2}, the terms other than the principal part are products, with bounded coefficients, of derivatives of $(g,\pa g,q)$ of orders between 1 and $k+1$, and the orders in each product add up to at most $k+2$. If a derivative of order $k+1$ occurs in a product, there is at most one other factor, and it is of order 1 and hence bounded. If none occurs, at most one factor has order greater than $k-3$, because $2(k-2)>k+2$. Hence these terms are bounded by the sum of a constant multiple of the size of the derivatives of order $k+1$ and a square integrable function. We integrate the energy estimate for the derivatives of order $k+1$ in $\varpi$, starting from $\varpi=32$. Since the flux from $\{u=1\}$ is finite, Gronwall's inequality shows that the energies on the hypersurfaces $\{\varpi=s\}$, $32\le s<c$, are bounded. Hence the derivatives of order $k+1$ are also square integrable. Thus the derivatives of all orders are square integrable, and, by the Sobolev inequality, they are bounded. Therefore $g$, $q$, $\bw$ extend smoothly to the whole of $\cD_c$ and satisfy \eqref{II:eq:ricq}. We denote the extensions by the same letters. The condition \ref{it:psi3} holds also on $\cD_c$.

\emph{(2) The solution around a point of the boundary.} Let $x_*\in\cD_c$, $\varpi(x_*)=c$, $u(x_*)>1$. In a neighborhood of $x_*$, let $\bar g$, $\bar\bw$ be smooth extensions of $g$ and $\bw$ to the side $\{\varpi>c\}$. We consider the reduced equations \eqref{eq:reduced} with $(\bar g,\bar\bw)$ as the reference (Lemma~\ref{lem:gauge}). For small $h>0$, we solve these equations with, as initial values, the values of $(\bar g,\bar\bw)$ and the first derivatives of $\bar g$ on the hyperplane $P_h:=\{x^0=x^0(x_*)-h\}$. Since the derivatives of all orders of the initial values and the coefficients are bounded independently of $h$, the local existence theorem shows that there is a solution $(g^h,\bw^h)$ on a neighborhood of $x_*$ independent of $h$, and that its derivatives of order at most 2 are also bounded independently of $h$. In $\{\varpi<c\}$, $(\bar g,\bar\bw)$ is a solution of \eqref{eq:EE} and also a solution of these reduced equations. Hence the constraint equations and the gauge condition $\cG=0$ hold on $P_h\cap\{\varpi<c\}$, and, by Lemma~\ref{lem:gauge}, $(g^h,\bw^h)$ is a solution of \eqref{eq:EE} in the interior of the domain of dependence of $P_h\cap\{\varpi<c\}$ with respect to $g^h$. Let $D$ be this interior (the domain of dependence consists of a part on the future side and a part on the past side of $P_h$).

By \ref{it:psi3}, if we move from $x_*$ in a past-directed causal direction with respect to $g$, decreasing $x^0$, then in every direction $\varpi$ decreases at a rate at least a positive constant times the rate of decrease of $x^0$ (when $r(x_*)=0$, we consider the one-sided derivatives in each direction). The difference between $g^h$ and $\bar g$ approaches 0, as $h\to0$, within a distance of the order of $h$ from $x_*$. Hence, if $h$ is small, every causal curve followed into the past from $x_*$ with respect to $g^h$ meets $P_h$ in a certain compact part of $P_h\cap\{\varpi<c\}$. If $h'>0$ is taken small depending on $h$, the same holds for the point $x_{**}:=x_*+(h',0,0,0)$. Let $D_+$ be the part with $x^0\ge x^0(x_*)-h$ of the causal past of $x_{**}$ with respect to $g^h$, and $A$ its part on $P_h$. Then $A$ and $D_+$ are compact sets contained in $D$, and $D_+$ contains a neighborhood of $x_*$.

\emph{(3) Extending $\Psi$ to a neighborhood of a point of the boundary.} We check the assumptions of Lemma~\ref{lem:glue} for $D$, $(g^h,\bw^h)$, $A$, $D_+$ and $\iota_0:=\Psi$ (\eqref{eq:EE} and this lemma do not change when the unit of length is changed). The assumption (a) of Lemma~\ref{lem:glue} follows from the fact that $x^0$ decreases strictly toward the past in $D$. As for the assumption (b), the fact that $\Psi$ preserves the metric and the one-form near $A$ is due to $A\subset\{\varpi<c\}$, where, by the uniqueness of solutions of the reduced equations, $(g^h,\bw^h)=(\bar g,\bar\bw)$ near $P_h$. We show that $\Psi(A)$ is acausal in $M$. A causal curve followed into the past from a point of $\Psi(A)$ runs, by Lemma~\ref{lem:psiext}(i) (take $c'<c$ with $A\subset\cD_{c'}$), with $x^0$ decreasing until it reaches $C_0$, so that it does not return to $\Psi(A)$. After reaching $C_0$, by Lemma~\ref{lem:coneachronal}(iii), it either runs in $C_0$ or leaves $E$ and does not return to $E$. Since $A\subset\{u>1\}$, $\Psi(A)$ is contained in $E$ and does not meet $C_0$. Hence the curve does not return to $\Psi(A)$.

By Lemma~\ref{lem:glue}, there is a map $\iota$ from a neighborhood of $D_+$ into $M$, preserving the metric and the one-form, which is equal to $\Psi$ near $A$. A causal curve followed into the past with respect to $\bar g$ from a point of $D_+\cap\{\varpi<c\}$ reaches $P_h$ while staying within $\{\varpi<c\}$, since $\varpi$ decreases. Hence, by the uniqueness of solutions of the reduced equations, $(g^h,\bw^h)=(\bar g,\bar\bw)$ on $D_+\cap\{\varpi<c\}$. A point of this set is joined to a point of $A$, within this set, by a line along which $x^0$ decreases with $(x^1,x^2,x^3)$ fixed. Along this line, $\iota$ and $\Psi$ are both local diffeomorphisms preserving the same metric and are equal near $A$, so that they are equal on the whole line. That is, $\iota$ extends $\Psi$ smoothly, near $x_*$, up to $\{\varpi=c\}$.

\emph{(4) Extending $\Psi$ to a neighborhood of a corner.} Let $x_*\in\cD_c$, $\varpi(x_*)=c$, $u(x_*)=1$. Since $v(x_*)\le c<c_*$, by \eqref{eq:ycond} there is a $p\in C_0$ with $y(p)=x_*$. Let $\Psi_*$ be the inverse of $y$ on the neighborhood of $p$ of Lemma~\ref{lem:ylocal}, and let $B$ be a small ball centered at $x_*$. The set $B\cap\{u\ge1,\ \varpi<c\}$ is connected, and $\Psi=\Psi_*$ on its part with $u=1$. Hence, in the same way as in the proof of Lemma~\ref{lem:psiext}(iii), $\Psi=\Psi_*$ on the whole of $B\cap\{u\ge1,\ \varpi<c\}$, and $\Psi_*$ extends $\Psi$ smoothly near $x_*$.

\emph{(5) Conclusion.} The values of the extensions in (3) and (4) are limits from $\{\varpi<c\}$ and are therefore uniquely determined, so that $\Psi$ extends to a smooth map on $\cD_c$. Since $E$ and $C_0$ are closed sets and $y$ is continuous on $E$, the extended $\Psi$ also satisfies \eqref{eq:psicond}. In particular, $\Psi$ is one-to-one and its differential is invertible. Since $\cD_c$ is compact, $\Psi$ is an embedding. The other assumptions of Lemma~\ref{lem:psiext} follow from continuity and \ref{it:psi3}.
\end{proof}

\subsection{The solution in the range $\varpi\le4V$}\label{subsec:existence}
\begin{proposition}\label{prop:existence}
If $K_1$ is large and $\eps_0$ is small depending on $K_1$ and $r_0$, then there is exactly one smooth embedding $\Psi_1:\cD_{4V}\to M$ satisfying
\[
\Psi_1(\cD_{4V})\subset E,\qquad\Psi_1(\cD_{4V}\cap\{u=1\})\subset C_0,\qquad x\circ\Psi_1=\mathrm{id}.
\]
For $\Psi_1^*g$, $\Psi_1^*q$ on $\cD_{4V}$, the assumptions and the conclusions of Proposition~\ref{prop:inside} hold with $N_+$ as the order of derivatives, $c=\bar c=4V$, and
\[
\delta(v)=\kappa_1v^{-\mathsf a}+\eps_1\Bigl(\frac v{4V}\Bigr)^{\mathsf a},\qquad\kappa_1=K_1^{-1/2},\qquad\eps_1=C(K_1,r_0)\,\hat\eps.
\]
The angle separating the regions may be taken to be either $\theta_{\rm f}$ or $\frac12\theta_{\rm f}$. Every inextendible causal curve followed into the past in $M$ from a point of $\Psi_1(\cD_{4V})$ reaches $C_0$, and until it does, it stays within $\Psi_1(\cD_{4V})$. The set $\Psi_1(\{\varpi<4V\})$ is an open set of $E=J^+(o_1)$.
\end{proposition}
\begin{proof}
Let $\mathcal I_0$ be the set of those $32\le c\le4V$ for which there is a smooth embedding $\Psi_c:\cD_c\to M$ satisfying \eqref{eq:psicond} with $y=x$. If $c\in\mathcal I_0$, then $[32,c]\subset\mathcal I_0$, as one sees by taking restrictions.

\emph{(1) Estimates for $c\in\mathcal I_0$.} Let $c\in\mathcal I_0$, and consider $\Psi_c^*g$, $\Psi_c^*q$ on $\cD_c$. They are a smooth solution of \eqref{II:eq:ricq}, and they satisfy \eqref{eq:wavegauge} since $\Box_gx^\mu=0$. On $\cD_{32}$, $\Psi_c$ is equal to the inverse of the restriction of $x$ to $E_0$ (Proposition~\ref{prop:start}(i)), since both maps satisfy \eqref{eq:psicond} and the proof of Lemma~\ref{lem:psiext}(iii) uses only \eqref{eq:ycond} and \eqref{eq:psicond}. Near $\{u=1\}$, as in the proof of Lemma~\ref{lem:psiext}(ii), $\Psi_c$ is equal to the inverse of $x$ on the neighborhoods of Lemma~\ref{lem:ylocal}. Hence, by Proposition~\ref{prop:start}, the other assumptions of Proposition~\ref{prop:inside} also hold, with $N_+$ as $N$. Hence the conclusions of Proposition~\ref{prop:inside} hold, with constants which do not depend on $c$. In particular, $|\sfH|\le C\delta_*$, $|\sfH^{uu}|\le C\xi\delta_*$ (\eqref{eq:pw1}, \eqref{eq:pw2}). As in the proof of Lemma~\ref{lem:Menergy}, $\varpi_u=\frac1{16}\xi^{-1/2}$, $1\le\varpi_v\le2$, $\eta^{-1}(d\varpi,d\varpi)\le-\frac14\xi^{-1/2}$, so that, if $\delta_*$ is small,
\begin{equation}\label{eq:varpitime}
|g_{\alpha\beta}-\eta_{\alpha\beta}|\le\tfrac1{100},\qquad g^{-1}(d\varpi,d\varpi)\le-\tfrac1{16}\,\xi^{-1/2}\le-\tfrac1{16}
\end{equation}
and $x^0$ and $\varpi$ increase toward the future. We have $\delta_*\le2\kappa_1=2K_1^{-1/2}$, and this condition on $\delta_*$ depends only on constants which are determined before $K_1$, so that it is satisfied if $K_1$ is taken large. Therefore $\Psi_c$ satisfies the assumptions of Lemma~\ref{lem:psiext} with $y=x$, $c_*=\frac92V$.

\emph{(2) $32\in\mathcal I_0$.} This follows from Proposition~\ref{prop:start}(i). The map $\Psi_{32}$ is the inverse of the restriction of $x$ to $E_0$, restricted to $\cD_{32}$.

\emph{(3) $\mathcal I_0$ is open in $[32,4V]$.} Let $c\in\mathcal I_0$, $c<4V$. By (1) and Lemma~\ref{lem:psiext}(iv), every $c'>c$ sufficiently close to $c$ belongs to $\mathcal I_0$.

\emph{(4) $\mathcal I_0$ is closed.} Let $c_j\in\mathcal I_0$ increase and converge to $c$. By Lemma~\ref{lem:psiext}(iii), the maps $\Psi_{c_j}$ determine one map $\Psi$ on $\{u\ge1,\ \varpi<c\}$. We check that it satisfies the assumptions of Lemma~\ref{lem:psiclose}. The constants in the estimates of (1) do not depend on $c_j$. Since $\{u\ge1,\ \varpi<c\}$ is bounded, \eqref{eq:pw1}, \eqref{eq:Zgain}, \eqref{eq:Ulow} show that the derivatives of order at most 8 of the components of $g$ and of $\bU$ are bounded. The same holds for the components of $\mathsf u$. Indeed, near the light cone, one component of the velocity is not contained in $\bU$; since $\sfa>0$ (Proposition~\ref{prop:inside}), it is given by the root \eqref{eq:zsmall}, and we have $\xi\ge\frac1c$. Since $f=|\det g|^{-1/4}(uv)^{-1}\hat e\,e^\varsigma$, $f$ is bounded below by a positive constant, and the derivatives of order at most 8 of $q=\frac2{\sqrt3}f^2\mathsf u$ are also bounded. This is \ref{it:psi1}. The condition \ref{it:psi2} holds since $\Box_gx^\mu=0$, and \ref{it:psi3} follows from \eqref{eq:varpitime}. Hence $c\in\mathcal I_0$ by Lemma~\ref{lem:psiclose}.

By (2) to (4), $\mathcal I_0=[32,4V]$. It suffices to set $\Psi_1:=\Psi_{4V}$. The uniqueness and the last two statements follow from (iii), (i) and (ii) of Lemma~\ref{lem:psiext}, respectively.
\end{proof}

\section{Coordinates adapted to infinity}\label{sec:newcoord}

In this section and the next, for $\sd'\in\hat\cO$ with $\hat\cc(\sd')<0$, we study the interior of the light cone $C_0$ up to future null infinity and into the distant future. In this section we construct new coordinates $x'$ for this purpose and prove the necessary estimates on $C_0$ and in the range $\frac12V\le v\le2V$, which is studied simultaneously in the two coordinate systems $x$ and $x'$. In the next section we prove the estimates in the whole region $v\ge\frac12V$, and Theorem~\ref{thm:global}.

\subsection{Why new coordinates are needed}\label{subsec:globresult}
In Section~\ref{sec:conclusion} we studied the interior of $C_0$ in the range $\varpi\le4V$, using the coordinates $x$. One cannot let $V\to\infty$ while keeping the coordinates $x$. The estimates of Proposition~\ref{prop:inside} hold because the number $\delta(v)$, which measures the size of the deviation of the metric at each scale of $v$, has a small sum over the scales. The first term of $\delta(v)=\kappa_1v^{-\mathsf a}+\eps_1(v/4V)^{\mathsf a}$ in Proposition~\ref{prop:existence} represents the difference between $\cU_-$ and flat spacetime near the vertex. The second term represents the fact that the deviation of the metric is of the order of $\hat\eps$ at $v\sim V$. In the coordinates $x$, this deviation need not approach zero as $v\to\infty$. This is because the shape of the spherical cross-sections of $C_0$ may deviate at infinity from the standard sphere by an amount of the order of $\hat\eps$.

Therefore, in $v\ge\frac12V$ we use other coordinates $x'$, adapted to the shape of $C_0$ at infinity. In the coordinates $x'$, the deviation of the metric approaches zero along $C_0$ at the rate of a negative power of $v$, and its sum over the scales is small all the way up to $v\to\infty$. We construct $x'$ in the following order. We study the limit of the shape of $C_0$ at infinity (Section~\ref{subsec:coneinf}). Adapting to it, we prescribe the values on $C_0$ and solve the wave equation (Section~\ref{subsec:newx}). We estimate the difference between $x'$ and an approximation constructed directly from $x$ (Section~\ref{subsec:ybound}). Finally, we collect what plays the role of the initial conditions for the estimates of the next section (Sections~\ref{subsec:layer} and~\ref{subsec:conevalues}).

\subsection{The number $\eps_2$, and estimates where $v$ is of the order of $V$}\label{subsec:stageone}
The unit of length is $K_1\ell$, as in Section~\ref{sec:start}. Also, $u$ and $r$ of Section~\ref{sec:far} now denote the quantities divided by $K_1\ell$. We have $u_1=3$, $u_\sharp=2$, $\zeta=(3-u)/r$, $X=\log(K_1\ell\,r)$ and $\sft=-\log\{K_1\ell(3-u)\}$, and $u\le2$ on $\iota(\cR_\sharp)$. Here $C_0$, $E$ and the set of functions $x$ are those of Section~\ref{subsec:startcoord}, and $V$ is the number in \eqref{eq:Vnew}. The cone $C_0$ is the hypersurface $\{u=1\}$ and extends up to $r\to\infty$. On $C_0$ we have $v=1+2R_{\rm b}(r)$, and $v=4V$ occurs at $X=\log r_0+\log16$. Hence, in $v\ge\frac18V$,
\begin{equation}\label{eq:rV}
(K_1\ell\,r)^{-1}\le C(r_0)\frac Vv.
\end{equation}
We set
\[
\eps_2:=C(K_1,r_0)\bigl(\hat\eps+V^{-\mathsf a'}\bigr).
\]
Here $\mathsf a'=\frac18\alpha$ is the exponent in \ref{it:const1} of Section~\ref{subsec:constorder}. As $\eps_0\to0$, we have $\eps_2\to0$ uniformly in $\sd'$. We have $V^{-\mathsf a'}\le\eps_2$. The constant $C(K_1,r_0)$ in $\eps_2$ depends only on numbers fixed before $\eps_0$ in the list of Section~\ref{subsec:constorder}. We enlarge it when necessary, but only finitely many times. Quantities of the form $C(K_1,r_0)\hat\eps$ or $C(K_1,r_0)V^{-\mathsf a'}$ may be taken to be at most $\eps_2$. We denote by $C$ constants which depend only on numbers fixed before $K_1$. As before, $\delta_*$ is a fixed number which is made small by taking $K_1$ large.

By means of the embedding $\Psi_1$ of Proposition~\ref{prop:existence}, we identify $\cD_{4V}$ with its image.

\begin{corollary}\label{cor:stageone}
The following holds on $\cD_{4V}\cap\{v\ge\frac18V\}$. The estimates for the components are considered in $\xi\le\frac12$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $|J|\le N_+-4$,
\begin{equation}\label{eq:one1}
\begin{gathered}
|\sfH_J|+v|\bar\pa\sfH_J|+(uv)^{1/2}|\pa\sfH_J|\le C\eps_2,\qquad|\sfH_J^{uu}|+|\sfH_J^{uA}|\le C\xi\eps_2,\\
v\bigl\{|(\pa_u\sfH_J)^{uu}|+|(\pa_u\sfH_J)^{uv}|+|(\pa_u\sfH_J)^{uA}|\bigr\}\le C\eps_2.
\end{gathered}
\end{equation}
\item For $|J|\le N_+-8$,
\begin{equation}\label{eq:one2}
v|(\pa_u\sfH_J)^{bc}|\le C\delta_*\ \ ((b,c)\ne(v,v)),\qquad v|\pa_u\sfH_J|\le C\delta_*\xi^{-1/8}.
\end{equation}
\item For $|J|\le N_+$,
\begin{equation}\label{eq:one3}
\int_{\cD_{4V}\cap\{v\ge V/8\}}v^{-2}|\pa\sfH_J|^2dx\le C\eps_2^2.
\end{equation}
\item For the fluid, $|\bU|_{(N_+-8)}\le C\delta_*$. Moreover, in $\xi\ge\frac14\theta_{\rm f}$,
\begin{equation}\label{eq:one4}
\tau^k|\check\pa^k\bU|\le C\eps_2\qquad(1\le k\le N_+-3).
\end{equation}
\end{enumerate}
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:existence}, the conclusions of Proposition~\ref{prop:inside} hold with $N_+$ as the order of differentiation and with $c=4V$. Since $\mathsf a'\le\mathsf a$, we have $\delta(v)\le C(c')(\kappa_1V^{-\mathsf a}+\eps_1)\le\eps_2$ for $v\ge c'V$ (here $c'$ is a number depending only on $\theta_{\rm f}$). In (i), the first line follows from \eqref{eq:pw1} and \eqref{eq:pw2}, and the next line from the formula \eqref{eq:gaugeframe}, which expresses the derivative $\pa_u$ through the derivatives $\bar\pa$. Statement (ii) is \eqref{eq:pw3}. Statement (iii) follows from $\cN(4V)\le C_1$ with $v_0=V$, because $\omega_V(v)\ge\frac15\delta(V)^{-2}$ for $\frac18V\le v\le4V$ by Lemma~\ref{lem:weight}(iii). The first half of (iv) is \eqref{eq:Ulow}. The second half follows from \eqref{eq:Uinlow}, used with $\theta_{\rm f}$ replaced by $\frac12\theta_{\rm f}$, because $\tau^{-1}\ge u\ge\frac1{32}\theta_{\rm f}V$ for $\xi\ge\frac14\theta_{\rm f}$ and $v\ge\frac18V$.
\end{proof}

\subsection{The shape of $C_0$ at future null infinity}\label{subsec:coneinf}
In this subsection we show that the quantities on $C_0$ converge as $r\to\infty$, and that their limits satisfy the same relations as those of a light cone in flat spacetime. In this section we denote by $T$ any one of the derivatives along $C_0$ ($\mathsf L=r\pa_r$ and the rotations $\mathcal R_i$), and by $T^I$ products of them. For $v\ge\frac18V$ we set
\begin{equation}\label{eq:etadec}
\eta_\infty(v):=\eps_2\Bigl(\frac Vv\Bigr)^{2\mathsf a'}.
\end{equation}
Note that $2\mathsf a'=\frac14\alpha$.

First we show that the derivatives of all orders are bounded up to $r\to\infty$. This is used only to assert that the coordinates $x'$ are smooth.
\begin{lemma}\label{lem:farsmooth}
For $Z$ of Proposition~\ref{prop:rect}, the derivatives $\mathsf Z^\beta Z$ of all orders are bounded on $\cR_\sharp$ (the bound may depend on $\beta$ and $\sd'$).
\end{lemma}
\begin{proof}
We denote by $C_m$ constants depending on $m$ and $\sd'$. Consider \eqref{eq:rectnorm} on $\cR_\sharp$, with the range of the sum replaced by $|\beta|\le m$, and denote it by $\mathsf M_m$. As in the proof of \eqref{eq:rectsob}, if $\mathsf M_m<\infty$, then the derivatives of order at most $m-3$ are bounded. Hence it suffices to show by induction on $m$ that $\mathsf M_m<\infty$. The case $m=N_1-3$ was shown in the proof of Proposition~\ref{prop:rect}. Let $m\ge N_1-2$ and suppose that $\mathsf M_{m-1}<\infty$.

\emph{(1) It suffices to consider the region where $\hat X$ is large.} Let $X_1\ge X_0+1$ be a large number. The range $X_0\le\hat X\le X_1$ is compact, so the derivatives of every order are bounded there. In $\sft_0\le\sft\le\sft_0+1$, the components of $Z$ are products of the weights in \eqref{eq:rectab}, \eqref{eq:recth} and the differences of the values of two spherically symmetric solutions. These differences are functions of $u$ and $\frac1r$ which are smooth up to and including $\frac1r=0$, and those multiplied by a positive power of $r$ vanish at $\frac1r=0$ (see (1) of the proof of (i) and (ii) of Proposition~\ref{prop:rect}). Hence the derivatives of every order are bounded, and the derivatives of $a$ are at most $C_mr^{-1/2}$. Therefore we estimate the derivatives with $|\beta|=m$ in the range $\hat X\ge X_1$, $\sft+X<\sigma'$. For $\sft_1\in[\sft_0,\sft_\sharp]$ we set
\[
A(\sft_1):=\sum_{|\beta|=m}\Bigl\{\sup_{\sft\le\sft_1}\norm{\mathsf Z^\beta a(\sft,\cdot)}_{L^2(d\hat X\,d\mu)}^2+\sup_{\hat X}\norm{\mathsf Z^\beta b(\cdot,\hat X)}_{L^2(\sft\le\sft_1)}^2+\sup_{\hat X}\norm{\mathsf Z^\beta h(\cdot,\hat X)}^2_{L^2(\sft\le\sft_1)}\Bigr\}.
\]

\emph{(2) Terms containing derivatives of order $m$.} We carry out Steps~1 to~4 of the proof of Lemma~\ref{lem:rect} for $|\beta|=m$ (in Step~4 we integrate over the whole of $\sft_0\le\sft\le\sft_1$, without the function $\chi$). In each term obtained by applying $\mathsf Z^\beta$ to a product, at most one factor carries derivatives of order $m$. When there is such a factor $W$, the other factors carry at most one derivative (they carry one only in the terms coming from the commutators with the coefficients), and they are bounded.

In the energies of Steps~1 and~4, each term is multiplied by one more derivative of order $m$, namely $a^\beta$, $b^\beta$ or $Y^\beta$. Every term multiplied by $b^\beta$ or $Y^\beta$ carries the factor $r^{-\alpha/4}$, and a term multiplied by $a^\beta$ which does not carry it has a derivative of a component of $a$ among its factors (see \eqref{eq:rectFa}, \eqref{eq:rectFb} and \eqref{eq:rectfluid2}). We separate $a^\beta$, $b^\beta$ or $Y^\beta$ from the rest by $2|cd|\le|c|^2+|d|^2$, keeping the factor $r^{-\alpha/4}$, if there is one, in both squares. In Step~3 we use the Cauchy--Schwarz inequality in $\hat X$ in the same way. Then, apart from the terms treated in (3), all contributions together are at most $C_m$ plus $C_m$ times the sum of the following three integrals. They are taken over the part $\sft\le\sft_1$ with respect to $d\sft\,d\hat X\,d\mu$.
\begin{itemize}[nosep]
\item The integral of $|W|^2$, where $W$ is a derivative of order $m$ of a component of $a$. It is at most $\int_{\sft_0}^{\sft_1}A\,d\sft$.
\item The integral of $r^{-\alpha/4}|W|^2$, where $W$ is a derivative of order $m$ of a component of $b$ or $h$. Since $X\ge\hat X$, the factor $r^{-\alpha/4}$ is at most a constant multiple of $e^{-\alpha\hat X/4}$, so this integral is at most $C_m\int_{X_1}^\infty e^{-\alpha\hat X/4}d\hat X\,A(\sft_1)$.
\item The integral of $|\mathsf Z^{\beta'}a_k|^2|W|^2$, where $|\beta'|\le1$ and $W$ is a derivative of order $m$ of a component of $b$ or $h$ (from the second form in \eqref{eq:rectFa} and from the commutators with the coefficients). It is at most $\int_{X_1}^\infty\sum_{|\beta'|\le1}\sup_{\sft,\,SO(3)}|\mathsf Z^{\beta'}a_k|^2d\hat X\,A(\sft_1)$. Here the integral in $\hat X$ approaches zero as $X_1\to\infty$, because summing the second formula of \eqref{eq:rectsob} over finitely many intervals $I$ shows that the integral over $X_0\le\hat X<\infty$ is finite.
\end{itemize}
The first $C_m$ comes from the terms without a factor $W$. In such a term all factors carry derivatives of order at most $m-1$, and at most one of them carries derivatives of order greater than $m-4$. Hence, by $\mathsf M_{m-1}<\infty$ and \eqref{eq:rectsob}, the integrals of the corresponding squares are finite (note that the length of $[\sft_0,\sft_\sharp]$ is finite).

\emph{(3) The other terms, which carry no negative power of $r$.} The contribution of $a_0$ in the equation for the component $\varrho_2$ in Proposition~\ref{prop:rectform}(b) is bounded, by the Cauchy--Schwarz inequality in $\hat X$, by a constant multiple of the first of the three integrals in (2). The term $\varrho_1'$ in the equation for the component $p_0$ and the term $\gamma_+'$ in the equation for the component $U$ are bounded once the components $\varrho_1$ and $\gamma_+$ have been estimated first. For the fluid components, by \eqref{eq:rectfluid2}, all terms arising from commutators also carry $r^{-\alpha/4}$. The terms from $\sft=\sft_1$ and from $\sft+X=\sigma'$ have a good sign, as before. The terms from $\sft=\sft_0$ and from $\hat X=X_1$ are, by (1), at most a constant $C_m(X_1)$ depending on $m$, $\sd'$ and $X_1$.

\emph{(4) Conclusion.} If $X_1$ is taken large depending on $m$ and $\sd'$, then
\[
A(\sft_1)\le C_m(X_1)+C_m\int_{\sft_0}^{\sft_1}A(\sft)\,d\sft+\tfrac12A(\sft_1).
\]
Since $\sigma'<\infty$, $A$ is finite, and by Gronwall's inequality $A$ is bounded by a constant which does not depend on $\sigma'$. Letting $\sigma'\to\infty$, we obtain $\mathsf M_m<\infty$.
\end{proof}

For a quantity $w$ on $C_0$, we write $w_\flat$ for its value on a light cone in flat spacetime (Lemma~\ref{lem:bgflat}(ii)).

\begin{lemma}\label{lem:coneinf}
For $w\in\{p_+,p_-,p_0,\beta,\mu_0\}$ there is a smooth quantity $w^\infty$ on $\Sph^2$ such that, for $|I|\le N_1-7$, on the part $v\ge\frac18V$ of $C_0$,
\begin{equation}\label{eq:wlim}
|T^I(w-w^\infty)|\le\eta_\infty(v),\qquad|T^I(w^\infty-w_\flat)|\le\eps_2.
\end{equation}
Here $p_0^\infty$ is $-1$ times the limit of $\varrho_1$. Moreover, in the same range,
\begin{equation}\label{eq:wlim2}
|T^I(\varrho_0+1)|+|T^I\varrho_2|+|T^I\psi_2|\le\eta_\infty(v),\qquad|T^I\mu_{-2}|\le\eps_2.
\end{equation}
\end{lemma}
\begin{proof}
\emph{(1) Convergence on the part contained in $\iota(\cR_\sharp)$.} The part of $C_0$ where $v$ is approximately $\frac14V$ or larger is contained in $\iota(\cR_\sharp)$. Indeed, $\iota(\cR_\sharp)$ is the range $\hat X\ge\log r_0$, and on $C_0$ we have $\sfd=2K_1\ell$ in the original unit of length, so that $X-\hat X=(2K_1\ell/\sfd_0)^\alpha$ is as small as we like if $\eps_0$ is small. We denote by $'$ the difference from the value for $\cU[z_0]$ (which in the present unit is equal to $\cU_-$). By Proposition~\ref{prop:rectform}(b) and Proposition~\ref{prop:rect}(ii), the derivatives by $\pa_X$ of $\varrho_1',\beta',\mu_0',p_\pm'$, including their derivatives of order at most $N_1-7$, are at most $C(r_0)\hat\eps\,(K_1\ell r)^{-\alpha/4}$. Hence these quantities converge as $r\to\infty$, and their differences from the limits are of the same size. The quantity $p_0'$ converges to the limit of $-\varrho_1'$ at the same rate, by $\pa_Xp_0'+p_0'=-\varrho_1'+O(\hat\eps(K_1\ell r)^{-\alpha/4})$. By Lemma~\ref{lem:bgflat}(ii), the difference between the value for $\cU_-$ and the flat value is at most $Cr^{-1}\le CV^{-1}(V/v)$. Since $2\mathsf a'=\frac14\alpha$, \eqref{eq:wlim} follows from \eqref{eq:rV}.

\emph{(2) The remaining part.} On the remaining part of $v\ge\frac18V$ we have $v\le\frac12V$, and therefore $\eta_\infty(v)\ge\eps_2$. The weight exponents $p(w)$ (\eqref{II:eq:pexp}) of the quantities in (1) are zero, so by Proposition~\ref{prop:cone3}(i) the difference between $w$ and $w_\flat$ is at most $C(K_1,r_0)(\hat\eps+V^{-1})$. Together with the latter formula in \eqref{eq:wlim}, this gives the first formula.

\emph{(3) Smoothness of $w^\infty$.} By Lemma~\ref{lem:farsmooth}, the first estimate in (1) holds for derivatives of every order, with the constant replaced by one depending on $\sd'$ and the order. Hence $w$ converges uniformly on $\Sph^2$, together with its derivatives of all orders.

\emph{(4) Proof of \eqref{eq:wlim2}.} For $\cU_-$, the quantities $1+\varrho_0$ and $\psi_2$ are $O(r^{-1})$, and $\varrho_2$ and $\mu_{-2}$ are zero. On $\iota(\cR_\sharp)$, the weights in \eqref{eq:rectab} and \eqref{eq:recth} and Proposition~\ref{prop:rect}(ii) show that $\varrho_0',\varrho_2',\psi_2'$ are at most $C(r_0)\hat\eps\,(K_1\ell r)^{-\alpha}$, and that $\mu_{-2}'$ is at most $C(r_0)\hat\eps$. On the remaining part we argue as in (2).
\end{proof}

Using these limits, we define a complex vector field of spin weight 1 (which is multiplied by $e^{i\varphi}$ when the frame $(e_1,e_2)$ is rotated by an angle $\varphi$) and a metric on the sphere by
\[
\mathbf D:=p_+^\infty\eth+p_-^\infty\bar\eth,\qquad\gamma_\infty^{-1}:=\mathbf D\otimes\bar{\mathbf D}+\bar{\mathbf D}\otimes\mathbf D.
\]
Then $\gamma_\infty$ is a smooth metric on $\Sph^2$, and $\mathbf D$ is its null frame. By \eqref{II:eq:frame}, $m-p_0l=r^{-1}(p_+\eth+p_-\bar\eth)$ is tangent to the spheres of constant $r$ in $C_0$, so $\gamma_\infty$ is the limit of $r^{-2}$ times the metrics of these spheres. We write $\gamma_\circ$ for the standard metric.

\begin{lemma}\label{lem:uniform}
There are a smooth positive function $\lambda_\infty$ on $\Sph^2$ and a smooth diffeomorphism $\Upsilon_\infty:\Sph^2\to\Sph^2$ such that $\gamma_\infty=\lambda_\infty^2\,\Upsilon_\infty^*\gamma_\circ$, and such that the derivatives of $\lambda_\infty-1$ and $\Upsilon_\infty-\mathrm{id}$ (viewed through the components in $\R^3$) of order at most $N_1-12$ with respect to the rotations are at most $\eps_2$.
\end{lemma}
\begin{proof}
It is well known that every metric on the sphere is conformal to the standard metric. Here we give a proof which includes estimates. Let $k\ge3$, and let $\mathfrak V$ be the space of all vector fields of class $H^{k+1}$ which are orthogonal in the $L^2$ sense to all conformal Killing vector fields of $\gamma_\circ$. For small $\kappa\in H^k$ and $\mathsf Y\in\mathfrak V$, let $\exp\mathsf Y$ be the map which sends a point $\omega$ to the point at time 1 on the geodesic with initial velocity $\mathsf Y(\omega)$, and set $\mathsf G(\kappa,\mathsf Y):=(1+\kappa)^2(\exp\mathsf Y)^*\gamma_\circ$. Since $\gamma_\circ$ is smooth, $\mathsf G$ is a continuously differentiable map from a neighborhood of zero in $H^k\times\mathfrak V$ to the space of symmetric 2-tensor fields of class $H^k$. Its derivative at zero is $(\kappa,\mathsf Y)\mapsto2\kappa\gamma_\circ+\cL_{\mathsf Y}\gamma_\circ$. The operator which takes the trace-free part of $\cL_{\mathsf Y}\gamma_\circ$ is elliptic; its kernel consists of the conformal Killing vector fields, and its cokernel of all symmetric tensor fields with vanishing trace and divergence; on $\Sph^2$ the only such tensor field is zero (it corresponds to a holomorphic quadratic differential). Hence the derivative is an isomorphism, and by the inverse function theorem $\gamma_\infty$ can be written in the form $\mathsf G(\kappa,\mathsf Y)$, with $\norm\kappa_{H^k}+\norm{\mathsf Y}_{H^{k+1}}\le C\norm{\gamma_\infty-\gamma_\circ}_{H^k}$. We set $\lambda_\infty:=1+\kappa$ and $\Upsilon_\infty:=\exp\mathsf Y$. Taking $k=N_1-9$ and using \eqref{eq:wlim} and the Sobolev inequality, we obtain the estimates. Since $\exp\mathsf Y$ is close to the identity map in the $C^1$ sense, it is a diffeomorphism. Since it is a conformal map between smooth metrics, it is smooth, and so is $\kappa$.
\end{proof}

Consider the function on $\Sph^2$ with values in $\R^4$
\[
\mathbf k(\omega):=\lambda_\infty(\omega)\,(1,\ \Upsilon_\infty(\omega)).
\]
Then $\eta(\mathbf k,\mathbf k)=0$. The metric of the light cone $\{s\,\mathbf k(\omega):s>0\}$ in flat spacetime is $s^2\lambda_\infty^2\Upsilon_\infty^*\gamma_\circ=s^2\gamma_\infty$, and therefore $\eta(\mathbf D\mathbf k,\mathbf D\mathbf k)=0$ and $\eta(\mathbf D\mathbf k,\bar{\mathbf D}\mathbf k)=1$. We set
\begin{equation}\label{eq:flatframe}
\mathbf m:=p_0^\infty\mathbf k+\mathbf D\mathbf k
\end{equation}
and let $\mathbf n$ be the function with values in $\R^4$ such that $\eta(\mathbf n,\mathbf k)=-1$ and $\eta(\mathbf n,\mathbf m)=\eta(\mathbf n,\mathbf n)=0$. Then $(\mathbf k,\mathbf n,\mathbf m,\bar{\mathbf m})$ is a null frame with respect to $\eta$.

The next lemma states that the vector $\mathbf n$, which is transversal to $C_0$, can be expressed solely through the limits of quantities along $C_0$, by the same formula as for a light cone in flat spacetime. This is why we construct the coordinates $x'$ from $\mathbf k(\omega)$. As $r\to\infty$, the right-hand side of the equation for the derivative of $x'$ in the direction $n$ approaches the one for a flat light cone, and the deviation from flat spacetime decreases at the rate of a negative power of $r$ (Lemma~\ref{lem:conetang}).

\begin{lemma}\label{lem:flatlim}
In the same sense as the right-hand side of \eqref{eq:Psieq},
\begin{equation}\label{eq:nflat}
\mathbf n=\mathbf D\bar{\mathbf m}+\beta^\infty\,\bar{\mathbf m}-\mu_0^\infty\,\mathbf k.
\end{equation}
Here $\mathbf D$ acts on $\bar{\mathbf m}$ as on a quantity of spin weight $-1$.
\end{lemma}
\begin{proof}
On an open set of $\Sph^2$, we choose one complex vector field defining $\eth$ and regard the quantities with spin weight as ordinary functions. We write $\hat\beta$ for $r\,g(\bar m,\nabla_mm)$, including the part determined by the connection of the standard sphere, and $\hat\beta^\infty$ for its limit. Written in this way, the sum of the first two terms on the right-hand side of \eqref{eq:nflat} is $\mathbf D\bar{\mathbf m}+\hat\beta^\infty\bar{\mathbf m}$, where $\mathbf D$ denotes the componentwise derivative. We derive three equations satisfied by $\hat\beta^\infty$ and $\mu_0^\infty$, and compare them with the same equations for a light cone in flat spacetime.

\emph{(1) The equations satisfied by the limits.} From $r\nabla_m\bar m=\mu_0l-\varrho_0n-\hat\beta\bar m$ in the proof of Lemma~\ref{lem:framewave} we obtain
\[
r\,[m,\bar m]=(\mu_0-\bar\mu_0)\,l-\hat\beta\,\bar m+\bar{\hat\beta}\,m.
\]
We apply this to functions of $\omega$ alone and to $r$, and let $r\to\infty$. Since $\mathsf Lp_\pm,\mathsf Lp_0\to0$ by \eqref{eq:wlim}, we obtain
\begin{gather}
[\mathbf D,\bar{\mathbf D}]=-(\hat\beta^\infty-p_0^\infty)\bar{\mathbf D}+(\bar{\hat\beta}{}^\infty-\bar p_0^\infty)\mathbf D,\label{eq:lim1}\\
\mathbf D\bar p_0^\infty-\bar{\mathbf D}p_0^\infty=\mu_0^\infty-\bar\mu_0^\infty-\hat\beta^\infty\bar p_0^\infty+\bar{\hat\beta}{}^\infty p_0^\infty.\label{eq:lim2}
\end{gather}
Next, we express the component $g(\bar m,\Riem(m,\bar m)m)$ of the curvature tensor through $\nabla_mm$, $\nabla_{\bar m}m$ and $\nabla_{[m,\bar m]}m$. From $\nabla_lm=0$ and $r\nabla_mm=\hat\beta m+\bar\mu_{-2}l-\varrho_2n$ we obtain
\[
r^2g(\bar m,\Riem(m,\bar m)m)=-(r\,m)\bar{\hat\beta}-(r\,\bar m)\hat\beta+p_0\bar{\hat\beta}+\bar p_0\hat\beta-\varrho_0(\mu_0+\bar\mu_0)-2|\hat\beta|^2+O(|\varrho_2||\mu_{-2}|).
\]
The left-hand side is a linear combination of $\psi_2$, $\bar\psi_2$ and $r^2$ times components of the Ricci curvature, and by \eqref{II:eq:ricq} and \eqref{eq:qcomp} the latter are $O(\zeta^2)$. Hence, letting $r\to\infty$, we obtain from \eqref{eq:wlim2}
\begin{equation}\label{eq:lim3}
\mu_0^\infty+\bar\mu_0^\infty=\mathbf D\bar{\hat\beta}{}^\infty+\bar{\mathbf D}\hat\beta^\infty-p_0^\infty\bar{\hat\beta}{}^\infty-\bar p_0^\infty\hat\beta^\infty+2|\hat\beta^\infty|^2.
\end{equation}

\emph{(2) The light cone in flat spacetime.} On the light cone $\{s\,\mathbf k(\omega)\}$ in flat spacetime, we use $s$ in place of $r$ and set $l=\mathbf k$, $m=\mathbf m$, $n=\mathbf n$. These do not depend on $s$ and are parallel along $l$. We set $\hat\beta^\flat:=\eta(\bar{\mathbf m},\mathbf D\mathbf m)$ and $\mu_0^\flat:=\eta(\bar{\mathbf m},\mathbf D\mathbf n)$. The field $(s\,m)$ acts as $\mathbf D$ on functions which are homogeneous of degree zero in $s$, the curvature is zero, $\varrho_0=-1$ and $\varrho_2=0$. Hence, by the same computation as in (1), \eqref{eq:lim1}, \eqref{eq:lim2} and \eqref{eq:lim3} hold with $\hat\beta^\infty,\mu_0^\infty$ replaced by $\hat\beta^\flat,\mu_0^\flat$, and the formula for $\nabla_m\bar m$ becomes
\begin{equation}\label{eq:lim4}
\mathbf D\bar{\mathbf m}=\mu_0^\flat\,\mathbf k+\mathbf n-\hat\beta^\flat\,\bar{\mathbf m}.
\end{equation}

\emph{(3) Comparison.} Since $\mathbf D$ and $\bar{\mathbf D}$ are linearly independent, \eqref{eq:lim1} gives $\hat\beta^\infty=\hat\beta^\flat$. Then \eqref{eq:lim2} and \eqref{eq:lim3} give $\mu_0^\infty=\mu_0^\flat$, and \eqref{eq:lim4} becomes the asserted formula.
\end{proof}

\subsection{Construction of the coordinates $x'$}\label{subsec:newx}
We construct $x'$ so that on $C_0$ it equals $x$ for $v\le\frac18V$ and $(1,0)+R_{\rm b}(r)\mathbf k(\omega)$ for $v\ge\frac14V$. First we construct an approximation $x_\Phi=x+\Phi(x)$ from $x$ by an explicit formula.

Let $\chi_0,\chi_1,\chi_2:\R\to[0,1]$ be smooth nondecreasing functions such that $\chi_0$ is 0 below $\frac18$ and 1 above $\frac14$, $\chi_1$ is 0 below $\frac14$ and 1 above $\frac34$, and $\chi_2$ is 0 below $\frac14$ and 1 above $\frac38$. The function $\chi_0$ is used to switch on the correction by $\lambda_\infty$ and $\Upsilon_\infty$ while $v$ goes from $\frac18V$ to $\frac14V$. The function $\chi_1$ serves to restrict the correction to a neighborhood of the light cone, so that it is smooth also near the central line, and $\chi_2$ serves to make $\Box_gx'=0$ in $v\ge\frac38V$. We set
\[
\lambda_V(v,\omega):=1+\chi_0\Bigl(\frac vV\Bigr)(\lambda_\infty(\omega)-1),\qquad
\Upsilon_V(v,\omega):=\frac{\omega+\chi_0(v/V)(\Upsilon_\infty(\omega)-\omega)}{|\omega+\chi_0(v/V)(\Upsilon_\infty(\omega)-\omega)|}
\]
and take the smooth function on $\{u\ge1\}\subset\R^4$ with values in $\R^4$
\begin{equation}\label{eq:Phidef}
\Phi(x):=\chi_1\Bigl(\frac r{t-1}\Bigr)\Bigl((\lambda_V-1)(t-1),\ r(\lambda_V\Upsilon_V-\omega)\Bigr),\qquad x_\Phi:=x+\Phi(x)
\end{equation}
(note that $\Phi=0$ for $v\le\frac18V$). Where $\Phi\ne0$, we have $v\ge\frac18V$ and $r\ge\frac14(t-1)$, so $r$ and $t$ are of the order of $v$. The derivatives of order $k$ of $t-1$, $r$ and $v$ with respect to $x$ are at most $Cv^{1-k}$. Hence, by Lemma~\ref{lem:uniform}, for $k\le3$ and $|J|\le N_+$,
\begin{equation}\label{eq:Phisize}
|\pa^kZ^J\Phi|\le C\eps_2\,v^{1-k}.
\end{equation}
In $r\ge\frac34(t-1)$ we have $x_\Phi=(1+\lambda_V(t-1),\ \lambda_Vr\,\Upsilon_V)$, and therefore
\begin{equation}\label{eq:Psiuv}
x_\Phi^0-|(x_\Phi^1,x_\Phi^2,x_\Phi^3)|=1+\lambda_V(u-1),\qquad x_\Phi^0+|(x_\Phi^1,x_\Phi^2,x_\Phi^3)|=1+\lambda_V(v-1).
\end{equation}
If moreover $v\ge\frac14V$, then $\lambda_V=\lambda_\infty$ and $\Upsilon_V=\Upsilon_\infty$ are functions of $\omega$ alone, so that for fixed $\omega$, $\Phi$ is an affine function of $u,v$, and
\begin{equation}\label{eq:Philin}
\pa_u\pa_u\Phi=\pa_u\pa_v\Phi=\pa_v\pa_v\Phi=0\qquad(v\ge\tfrac14V,\ r\ge\tfrac34(t-1)).
\end{equation}
If $\xi\le\frac17$, then $r\ge\frac34(t-1)$.

\begin{lemma}\label{lem:Phi}
On $\cD_{4V}$, set $\sff:=\Box_G\Phi$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $|J|\le N_+-4$ we have $|Z^J\sff|\le C\eps_2v^{-1}$, and on $u=1$ the same holds for $|J|\le N_+$.
\item In $v\ge\frac14V$, $\xi\le\frac17$, we have $|\pa_uZ^J\sff|\le C\eps_2v^{-2}$ for $|J|\le N_+-8$.
\end{enumerate}
\end{lemma}
\begin{proof}
As in the proof of Lemma~\ref{lem:Mstructure}(i), $Z^J\sff$ is a linear combination with constant coefficients of $\Box_\eta Z^{J'}\Phi$ ($|J'|\le|J|$) and $\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu Z^{J_2}\Phi$ ($|J_1|+|J_2|\le|J|$).

Statement (i) follows from \eqref{eq:Phisize} and \eqref{eq:one1}, and on $u=1$ from \eqref{eq:Hcone}.

(ii) The terms in which $\pa_u$ falls on $Z^{J_2}\Phi$, and $\pa_u\Box_\eta Z^{J'}\Phi$, are at most $C\eps_2v^{-2}$ by \eqref{eq:Phisize}. The remaining terms are $(\pa_u\sfH_{J_1})^{\mu\nu}\pa_\mu\pa_\nu Z^{J_2}\Phi$. When these are decomposed into frame components, the terms containing $(\pa_u\sfH_{J_1})^{bc}$, $(b,c)\ne(v,v)$, are at most $C\delta_*v^{-1}\cdot\eps_2v^{-1}$ by \eqref{eq:one2}. The $(v,v)$ component can be large where $\xi$ is small, so we show that the factor multiplying it is smaller by a factor of $\xi$, namely that
\[
|(\pa^2Z^{J_2}\Phi)(\pa_v,\pa_v)|\le C\xi\eps_2v^{-1}.
\]
Then, by the latter formula in \eqref{eq:one2}, this term is also at most $C\delta_*\eps_2v^{-2}$. Since the components of $Z$ are affine functions, the covariant 2-tensor $T_J:=\pa^2Z^J\Phi$ equals $\cL^J\pa^2\Phi$, and
\[
(\cL_ZT_J)(\pa_v,\pa_v)=Z\bigl(T_J(\pa_v,\pa_v)\bigr)-2\,T_J([Z,\pa_v],\pa_v).
\]
A computation shows that $[S,\pa_v]=-\pa_v$, $[\Omega_{ij},\pa_v]=0$, and
\[
[\Omega_{0i},\pa_v]=-\omega^i\pa_v+\frac u{2r}\bigl(\pa_i-\omega^i\omega^j\pa_j\bigr).
\]
Hence the components of $[Z,\pa_v]$ tangent to the sphere carry a factor $\xi$. Since $T_0(\pa_v,\pa_v)=0$ by \eqref{eq:Philin}, induction on $|J|$ shows that $T_J(\pa_v,\pa_v)$ is a sum of products of $\xi$, smooth functions of $(\xi,\omega)$, and derivatives by $Z$ of the frame components of $\pa^2\Phi$. The assertion follows from \eqref{eq:Phisize}.
\end{proof}

We define a function $\mathsf f'$ on $E$ with values in $\R^4$ by $\mathsf f':=(1-\chi_2(v/V))\Box_gx_\Phi$ on $\cD_{4V}$ and by zero outside it. Since $\Box_gx=0$, we have $\Box_gx_\Phi=|\det g|^{-1/2}\sff$. The support of $\mathsf f'$ is contained in the compact part $\{\frac18V\le v\le\frac38V\}$ of $\cD_{4V}$, where $\varpi\le\frac98v<4V$. By Proposition~\ref{prop:existence}, $\Psi_1(\{\varpi<4V\})$ is an open subset of $J^+(o_1)$, so $\mathsf f'$ is smooth on $E$ up to $C_0$. We use $\chi_2$ for the following reason: in $\frac18V\le v\le\frac14V$, $\pa_v\pa_v\Phi$ need not vanish, and the term in which it is multiplied by $\pa_u\sfH^{vv}$ could make the second derivatives of $x'$ large near $C_0$. We therefore remove this part in advance from the right-hand side of the equation for the difference between $x'$ and $x_\Phi$.

\begin{lemma}\label{lem:newx}
There is a unique function $x'$ on $E$ with values in $\R^4$, smooth up to $C_0$ (including the vertex $o_1$), which satisfies
\begin{equation}\label{eq:newx}
\Box_gx'=\mathsf f',\qquad x'=(1,0)+R_{\rm b}(r)\,\lambda_V(v,\omega)\,\bigl(1,\Upsilon_V(v,\omega)\bigr)\ \ \text{on }C_0.
\end{equation}
On $\cD_{4V}$, $y:=x'-x_\Phi$ satisfies
\begin{equation}\label{eq:ywave}
\Box_Gy=-\chi_2\Bigl(\frac vV\Bigr)\sff,\qquad y=0\ \ (u=1),\qquad y=0\ \ (\varpi\le\tfrac14V).
\end{equation}
\end{lemma}
\begin{proof}
On the part $v\le\frac18V$ of $C_0$, the values prescribed on $C_0$ are equal to \eqref{eq:xonC}. Hence these values are the restriction of a smooth function on $M$ near the vertex, and elsewhere a smooth function of $(r,\omega)$. The first half follows from Lemma~\ref{lem:charwave}. On $C_0$ we have $t-1=r=R_{\rm b}$ in the coordinates $x$, so $x_\Phi$ also takes the value in \eqref{eq:newx}. Hence the first two formulas of \eqref{eq:ywave} hold. The function $\varpi$ decreases along causal curves followed into the past, and $v\le\frac14V$ on $\{\varpi\le\frac14V\}$, so the right-hand side vanishes there. Hence $y=0$ there.
\end{proof}
In particular, $x'=(1,0)+R_{\rm b}(r)\mathbf k(\omega)$ on the part $v\ge\frac14V$ of $C_0$, and $\Box_gx'=0$ in $v\ge\frac38V$ and outside $\cD_{4V}$.

\subsection{Estimates of the difference between $x'$ and $x_\Phi$}\label{subsec:ybound}
\begin{lemma}\label{lem:ybound}
On $\cD_{4V}$, for $|J|\le N+4$,
\begin{equation}\label{eq:ybound}
|Z^Jy|\le C\eps_2u,\qquad|\pa Z^Jy|\le C\eps_2,\qquad|\bar\pa Z^Jy|\le C\eps_2\xi,\qquad|\pa\pa Z^Jy|\le C\eps_2v^{-1}.
\end{equation}
\end{lemma}
We prove this in the following four steps. The order of the derivatives which can be estimated decreases from step to step. Here $N=24$, $N_+=72$ and $N+4=28$.
\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{50mm}l>{\raggedright\arraybackslash}p{58mm}@{}}\toprule
Step & Quantities estimated & Order & Tool\\\midrule
Step 1 & $T^I\pa_u^jy$ on $u=1$ & $|I|+2j\le74$ & ordinary differential equations along $C_0$\\
Step 2 & weighted integrals of $\pa Z^Jy$ & $|J|\le36$ & energy inequality\\
 & pointwise values of $\pa Z^Jy$, $Z^Jy$ & $|J|\le33$ & Lemma~\ref{lem:Msob}\\
Step 3 & $\pa_uZ^Jy$, $Z^Jy$ & $|J|\le31$ & integration along the integral curves of $L'$\\
 & $\bar\pa Z^Jy$ & $|J|\le30$ & \eqref{eq:Zgain}\\
Step 4 & $\pa\pa Z^Jy$ & $|J|\le28$ & the equation of Step 3 differentiated in $u$\\\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Since $\varpi\le\frac98v$, $y$ vanishes for $v\le\frac29V$. Hence it suffices to consider the range $\frac15V\le v\le4V$.

\emph{Step 1: the values on $C_0$.} Let $T$ denote $v\pa_v$ and $\Omega_{ij}$. On $u=1$ we have $T^Iy=0$. We show by induction on $j$ that if $|I|+2j\le74$, then $|T^I\pa_u^jy|\le C\eps_2$ on $u=1$. Suppose this has been shown up to $j$, and let $|I|+2(j+1)\le74$. We write \eqref{eq:ywave} in the coordinates $(u,v,\omega)$, apply $T^I\pa_u^j$, and take the values at $u=1$. Since $|I|+j\le72$, the derivatives falling on $\sfH$ and $\sff$ are of order at most 72. By \eqref{eq:Hcone} and \eqref{eq:Hbad}, the derivatives of $\sfH$ by $T$ and $\pa_u$ are at most $C\eps_2$, and $\pa_u^i\sfH^{uu}$ ($i\ge1$), including its derivatives by $T$, is at most $C\eps_2v^{-1}$. We sort the terms by the number of derivatives $\pa_u$ falling on $y$.
\begin{itemize}[nosep]
\item Since $\sfH^{uu}=\sfH^{uA}=0$ on $u=1$, no term with $j+2$ derivatives $\pa_u$ appears.
\item The terms with $j+1$ derivatives $\pa_u$ are those multiplied by $4\pa_v$ and by $\frac2r$, and those multiplied by $\sfH^{uv}\pa_v$, $\pa_u\sfH^{uu}$, $\frac1r\sfH^{AB}$ and the like.
\item A term with at most $j$ derivatives $\pa_u$ either has at least one $T$ falling on $y$, or carries $\pa_u^i\sfH^{uu}$ ($i\ge2$), or carries $\frac1r$ or a derivative of it. In every case it has a factor $v^{-1}$, so by the induction hypothesis it is at most $C\eps_2v^{-1}$.
\item The right-hand side is at most $C\eps_2v^{-1}$ by Lemma~\ref{lem:Phi}(i).
\end{itemize}
On $u=1$ the commutator of $v\pa_v$ with $4\pa_v+\frac2r$ is $-(4\pa_v+\frac2r)-4(v-1)^{-2}$. The former term can be rewritten by using the equation for smaller $|I|$. The latter term is contained in the first term on the right-hand side below, because $v^{-1}\le C\eps_2$. The term $\sfH^{uv}\pa_vT^I\pa_u^{j+1}y$ is kept on the left-hand side together with $4\pa_vT^I\pa_u^{j+1}y$; since $|\sfH^{uv}|\le C\eps_2$, the combined coefficient is close to 4. Therefore
\[
\bigl|\pa_v(r\,T^I\pa_u^{j+1}y)\bigr|\le C\eps_2v^{-1}\sum_{|I'|\le|I|}|r\,T^{I'}\pa_u^{j+1}y|+C\eps_2
\]
and since $y=0$ for $v\le\frac29V$, integrating up to $v\le4V$ we obtain $|T^I\pa_u^{j+1}y|\le C\eps_2$. In particular, for $|J|\le36$, we have $|Z^Jy|\le C\eps_2$ and $|\bar\pa Z^Jy|\le C\eps_2v^{-1}$ on $u=1$.

\emph{Step 2: energy.} Let $|J|\le36$. By the proof of Lemma~\ref{lem:Mstructure}(i), $\Box_GZ^Jy$ is a linear combination of $Z^{J'}(\chi_2\sff)$ ($|J'|\le|J|$) and $\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu Z^{J_2}y$ ($|J_1|+|J_2|\le|J|$, $|J_2|<|J|$). By \eqref{eq:one1}, \eqref{eq:Zgain}, \eqref{eq:hessframe} and the commutation of $\pa$ with $Z$, the latter satisfy
\begin{equation}\label{eq:ycomm}
\bigl|\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu Z^{J_2}y\bigr|\le C\eps_2v^{-1}\sum_{|J'|\le|J_2|+1}|\pa Z^{J'}y|.
\end{equation}
Indeed, the components $\sfH^{uu}_{J_1},\sfH^{uA}_{J_1}$, which multiply $\pa_u\pa_u$ and $\pa^2_{uA}$, are at most $C\xi\eps_2$, and the other second derivatives carry a factor $v^{-1}$. We apply Lemma~\ref{lem:Menergy} with $c=4V$, $\cD=\cD_{4V}$, $\omega=\omega_{v_0}$ and $v_0=V$, and multiply both sides by $\delta(V)^2$. In $\frac15V\le v\le4V$, $\delta(V)^2\omega_{v_0}$ is bounded above and below by positive constants (Lemma~\ref{lem:weight}(iii)). By Step 1, the terms from the initial hypersurface are at most $C\eps_2^2$. Hence
\[
\sfE_y:=\sum_{|J|\le36}\int_{\cD_{4V}}v^{-2}\bigl\{\xi^{-7/8}|\bar\pa Z^Jy|^2+|\pa Z^Jy|^2\bigr\}dx\le C\eps_2^2+C\eps_2\,\sfE_y+C\,\sfE_y^{1/2}\Bigl(\int_{V/5\le v\le4V}\eps_2^2v^{-2}dx\Bigr)^{1/2}
\]
and we obtain $\sfE_y\le C\eps_2^2V^2$. By Lemma~\ref{lem:Msob}, for $|J|\le33$,
\begin{equation}\label{eq:ysob}
|\pa Z^Jy|\le C\eps_2\Bigl(\frac Vu\Bigr)^{1/2},\qquad|Z^Jy|\le C\eps_2+\int_1^uC\eps_2\Bigl(\frac V{u'}\Bigr)^{1/2}du'\le C\eps_2(uV)^{1/2}
\end{equation}
(in the latter formula we integrated from $u=1$ with $v$ and $\omega$ fixed). In $\xi\ge\frac12$, $u$ is of the order of $V$, so from this and \eqref{eq:Zgain} all the formulas of \eqref{eq:ybound} follow for $|J|\le31$. In what follows, let $\xi\le\frac12$.

\emph{Step 3: $\pa_uZ^Jy$.} Let $|J|\le31$ and set $\phi:=Z^Jy$, $\psi_J:=r\pa_u\phi$. The formula \eqref{eq:Lprime}, which is a rewriting of $\Box_G\phi$, holds for every function $\phi$. On its right-hand side, the terms $\pa_v\phi$, $r\Delta\!\!\!\!/\,\phi$ and the terms containing $\sfH$ but not $\pa_u\phi$ are at most $C\eps_2$ by \eqref{eq:ysob}, and the terms containing $\sfH$ and $\pa_u\phi$ are at most $C\eps_2v^{-1}|\psi_J|$. By Lemma~\ref{lem:Phi}(i) and \eqref{eq:ycomm}, $r\,\Box_G\phi$ is at most $C\eps_2+C\eps_2v^{-1}\sum_{|J'|\le31}|\psi_{J'}|$. Hence, for $L'$ in \eqref{eq:Lprimedef},
\[
|L'\psi_J|\le C\eps_2v^{-1}\sum_{|J'|\le31}|\psi_{J'}|+C\eps_2.
\]
The coefficients of $L'$ satisfy $|\lambda|+\sum|\lambda^A|\le C\xi\eps_2$, and $\lambda=0$ on $u=1$. Hence, when an integral curve of $L'$ is followed in the direction of decreasing $v$, $u$ hardly changes, the curve does not cross $u=1$, and it reaches either a point with $\xi=\frac12$ or a point with $v=\frac29V$. In the former case, $|\psi_J|\le C\eps_2V$ by \eqref{eq:ysob}. In the latter case, $\psi_J=0$, since $y$ vanishes for $v\le\frac29V$. Integrating along the integral curves, we obtain $|\psi_J|\le C\eps_2V$, that is, $|\pa_uZ^Jy|\le C\eps_2$, on the whole of $\xi\le\frac12$. Integrating from $u=1$, we then obtain $|Z^Jy|\le C\eps_2u$. By \eqref{eq:Zgain}, $|\bar\pa Z^Jy|\le C\eps_2\xi$ for $|J|\le30$.

\emph{Step 4: second derivatives.} Those second derivatives in which at least one of the two derivatives is $\bar\pa$ are at most $C\eps_2v^{-1}$ by \eqref{eq:Zgain} and Step 3. Let $|J|\le28$ and set $\vartheta_J:=\pa_u\psi_J$; it suffices to show that $|\vartheta_J|\le C\eps_2$ (here $\pa_u$ is the derivative with $v$ and $\omega$ fixed). We set $\Theta:=\sum_{|J|\le28}|\vartheta_J|$. We differentiate \eqref{eq:Lprime} in $u$. Note that $\pa_ue_A=e_A\pa_u+\frac1{2r}e_A$.

\emph{[a] The estimates used.} By \eqref{eq:one1} and \eqref{eq:one2},
\begin{equation}\label{eq:Hudu}
\begin{gathered}
|\pa_u\sfH^{uu}_{J_1}|+|\pa_u\sfH^{uv}_{J_1}|+|\pa_u\sfH^{uA}_{J_1}|\le C\eps_2v^{-1},\\
|\pa_u\sfH^{vA}_{J_1}|+|\pa_u\sfH^{AB}_{J_1}|\le C\delta_*v^{-1},\qquad|\pa_u\sfH^{vv}_{J_1}|\le C\delta_*\xi^{-1/8}v^{-1}
\end{gathered}
\end{equation}
and by Step 3, for $|J_2|\le28$,
\begin{equation}\label{eq:ysecond}
r|\pa_v\pa_vZ^{J_2}y|+r|\pa^2_{vA}Z^{J_2}y|\le C\eps_2\xi,\qquad r|\pa_u\pa_vZ^{J_2}y|+r|\pa^2_{uA}Z^{J_2}y|+r|\pa^2_{AB}Z^{J_2}y|\le C\eps_2.
\end{equation}

\emph{[b] The terms not containing $\Box_G\phi$.} The terms in which the coefficients on the left-hand side are differentiated are at most $C\eps_2v^{-1}(\Theta+\eps_2)$, because $|\pa_v\psi_J|+|e_A\psi_J|\le C\eps_2$. Among the terms in which the right-hand side is differentiated, those not containing $\Box_G\phi$ are at most $C\eps_2v^{-1}+C\eps_2v^{-1}\Theta$, by [a] and the fact that $\pa_u\bar\pa\bar\pa\phi$ is at most $C\eps_2v^{-2}$. For example, $r(\pa_u\sfH^{vv})\pa_v\pa_v\phi$ is at most $C\delta_*\xi^{-1/8}v^{-1}\cdot\eps_2\xi$.

\emph{[c] $\pa_u(r\,\Box_G\phi)$.} The term $\pa_uZ^{J'}(\chi_2\sff)$ is at most $C\eps_2v^{-2}$, by Lemma~\ref{lem:Phi}(ii) in $\xi\le\frac17$, and by Lemma~\ref{lem:Phi}(i) and \eqref{eq:Zgain} in $\xi\ge\frac17$ (for $\xi\le\frac12$, $Z^J\{\chi_2(v/V)\}$ is a smooth function of $v/V$, $\xi$ and $\omega$, so that its derivative by $\pa_u$ is at most $Cv^{-1}$). Next, consider the terms obtained by differentiating $\sfH_{J_1}^{\mu\nu}\pa_\mu\pa_\nu\phi_2$, where $\phi_2:=Z^{J_2}y$, $|J_2|<|J|$. The terms in which $\pa_u$ falls on $\sfH_{J_1}$, multiplied by $r$, are at most $C\eps_2v^{-1}(1+\Theta)$ by [a] ($\pa_u\sfH^{uu}_{J_1}$ is multiplied by $r\pa_u\pa_u\phi_2=\vartheta_{J_2}+\frac12\pa_u\phi_2$). In the terms in which $\pa_u$ falls on $\phi_2$, third derivatives appear. We rewrite them as second derivatives of functions to which $Z$ has been applied. Since $2u\pa_u=S-\omega^i\Omega_{0i}$, and $\omega^i$ is constant in the direction of $\pa_u$,
\[
2u\,\pa_u^3\phi_2=\pa_u^2(S\phi_2)-\omega^i\pa_u^2(\Omega_{0i}\phi_2)-4\pa_u^2\phi_2.
\]
Hence $r|\sfH_{J_1}^{uu}\pa_u^3\phi_2|\le C\eps_2v^{-1}(\Theta+\eps_2)$. The terms $\pa_u^2\pa_v\phi_2$, $\pa_u\pa^2_{uA}\phi_2$, and the term $\frac1r\pa_u^2\phi_2$ contained in $\pa_u\pa^2_{AB}\phi_2$, are also at most $Cv^{-1}\sum_{|J'|\le28}|\pa_u^2Z^{J'}y|+C\eps_2v^{-2}$, and their coefficients are at most $C\eps_2$. The remaining third derivatives contain at least two $\bar\pa$, and are at most $C\eps_2v^{-2}$.

\emph{[d] Integration.} It follows from the above that $|L'\vartheta_J|\le C\eps_2v^{-1}\Theta+C\eps_2v^{-1}$. On $\xi=\frac12$, $|\vartheta_J|\le C\eps_2$ because $r|\pa\pa\phi|\le C\eps_2$. Since the range of $v$ is contained in $[\frac15V,4V]$, integrating along the same integral curves as in Step 3, we obtain $\Theta\le C\eps_2$.
\end{proof}

\subsection{The range studied in both coordinate systems}\label{subsec:layer}
We regard the values of $x'$ at the points of $\cD_{4V}$ as points of $\R^4$, and we denote by $u',v',\omega',\xi',Z',\pa',\sfH',\bU'$ and so on the quantities $u,v,\omega,\xi,Z,\pa,\sfH,\bU$ and so on defined from $x'$ by the same formulas as in Sections~\ref{sec:metric} and~\ref{sec:fluid}. We set $\sfH'_J:=\cL_{Z'}^J\sfH'$. The quantities defined from $x$ carry no $'$.

\begin{lemma}\label{lem:xprime}
\begin{enumerate}[label=(\roman*),nosep]
\item On $\cD_{4V}$, for $|J|\le N+4$,
\begin{gather*}
|Z^J(x'-x)|\le C\eps_2v,\qquad|\pa Z^J(x'-x)|\le C\eps_2,\qquad|\pa\pa Z^J(x'-x)|\le C\eps_2v^{-1},\\
\text{in }\xi\le\tfrac12:\quad|Z^J(u'-u)|\le C\eps_2u,\qquad|Z^J(v'-v)|\le C\eps_2v,\qquad|Z^J(\omega'-\omega)|\le C\eps_2.
\end{gather*}
Here $|u'-u|\le C\eps_2u$ and $|v'-v|\le C\eps_2v$ hold for all $\xi$. The fields $Z'$ are linear combinations of the fields $Z$ whose coefficients are functions $c$ satisfying $|Z^Jc|\le C$ for $|J|\le N+3$. The converse is also true.
\item $x'$ is a diffeomorphism from $\cD_{4V}$ onto its image in $\{u\ge1\}\subset\R^4$, and it maps $\{u=1\}$ into $\{u=1\}$. The image contains $\{u\ge1,\ v\le3V\}$. At points with $v'\ge\frac25V$ we have $\Box_gx'=0$.
\item We denote by $e^b$ the forms $du,dv,e^A$ and by $e_b$ the vectors $\pa_u,\pa_v,e_A$, and set $M^b{}_c:=e'^b(e_c)$. In $v\ge\frac14V$, $\xi\le\frac17$, for $|J|\le N+3$,
\begin{gather*}
|Z^J(M^b{}_c-\delta^b_c)|\le C\eps_2,\qquad|Z^J\pa_uM^b{}_c|\le C\eps_2v^{-1},\\
|Z^JM^u{}_v|+|Z^JM^A{}_v|+|Z^JM^u{}_A|\le C\eps_2\xi.
\end{gather*}
\end{enumerate}
\end{lemma}
\begin{proof}
We have $x'-x=\Phi+y$. For $v\le\frac18V$, $\Phi=0$ and $y=0$, so $x'=x$.

(i) The first three formulas follow from \eqref{eq:Phisize} and Lemma~\ref{lem:ybound}. We prove the remaining formulas. In $r\le\frac34(t-1)$, $u$ is at least a constant multiple of $v$, so they follow from the first formulas (since $u,v,\omega$ are not smooth at $r=0$, the formulas with derivatives are stated only in the range $\xi\le\frac12$, where $r\ge\frac14v$). In $r\ge\frac34(t-1)$, by \eqref{eq:Psiuv}, the value of $u$ at $x_\Phi$ is $u+(\lambda_V-1)(u-1)$. Since $x'=x_\Phi+y$, the difference between $u'$ and this value is, including its derivatives by $Z^J$, at most $C\eps_2u$, because $|Z^Jy|\le C\eps_2u$. The same applies to $v$ and $\omega$. The last assertion is obtained as in the proof of Lemma~\ref{lem:changex}(iii), from the fact that in $\xi\le\frac12$ the difference between the Jacobian matrix of the transformation from the coordinates $(\log u,\log v,\omega)$ to $(\log u',\log v',\omega')$ and the identity matrix is, including its derivatives by $Z^J$, at most $C\eps_2$. In $\xi\ge\frac13$ we use the coordinates $\log t$, $x^i/t$.

(ii) The set $\cD_{4V}$ is determined by $1\le u\le v$ and $\varpi\le4V$, and $\varpi$ increases both in $u$ and in $v$. Hence two points of $\cD_{4V}$ can be joined within $\cD_{4V}$, by changing $u$, $v$ and $\omega$ one at a time, by a curve whose length is at most a constant times their distance. Since $|\pa(x'-x)|\le C\eps_2$, $x'$ is injective and its derivative is invertible. On $u=1$ we have $u'=1$ by \eqref{eq:newx}. For $u>1$ we have $u'>1$. Indeed, $x'=x$ for $v\le\frac18V$, while for $v\ge\frac18V$, $\xi\ge\frac12$ we have $u\ge\frac1{16}V$ and $|u'-u|\le C\eps_2u$. In $\xi\le\frac12$, we have $\pa_u(u'-u)=O(\eps_2)$ by (i), so it suffices to integrate from $u=1$.

We prove the assertion on the image. On the part $\varpi=4V$ of the boundary of $\cD_{4V}$, we have $v\ge\frac{32}9V$ by $\varpi\le\frac98v$, and therefore $v'>3V$. Hence the intersection of the image with $\{u\ge1,\ v\le3V\}$ is open and closed in the latter. That it is open near points with $u=1$ follows by the argument of the proof of Lemma~\ref{lem:ylocal}, because $x'$ is a local diffeomorphism that maps $\{u=1\}$ into $\{u=1\}$ and $\{u>1\}$ into $\{u>1\}$. Since $x'=x$ for $v\le\frac18V$, this intersection is nonempty, and hence it equals $\{u\ge1,\ v\le3V\}$. The last assertion holds because $v\ge\frac38V$ if $v'\ge\frac25V$, and $\mathsf f'=0$ there.

(iii) $M$ is a smooth function of $\pa x'$, $\omega$, $\omega'$ and $r'/r$ (the orthonormal frame $E_A$ of $\Sph^2$ is chosen smoothly locally, and the same one is used for $\omega$ and $\omega'$). Since $\pa_u\omega=0$ and $|Z^J\pa_u\omega'|\le C\eps_2v^{-1}$, the first two formulas follow from (i). We prove the remaining ones. By (i) and \eqref{eq:Zgain}, $M^u{}_v=\pa_v(u'-u)$ and $M^u{}_A=e_A(u'-u)$ are at most $v^{-1}\cdot C\eps_2u$. The quantities $M^A{}_v$ are the components of $r'\pa_v\omega'$. The value of $\omega$ at $x_\Phi$ is $\Upsilon_\infty(\omega)$, which is constant in the direction of $\pa_v$. Since $|Z^Jy|\le C\eps_2u$, $\omega'-\Upsilon_\infty(\omega)$ is at most $C\eps_2\xi$. Hence $|r'\pa_v\omega'|\le C\eps_2\xi$. The same applies to the derivatives by $Z^J$.
\end{proof}

Let $\cWl$ be the set of all points of $\cD_{4V}$ where $\frac25V\le v'\le3V$. Here the estimates in the coordinates $x'$ follow from the estimates in the coordinates $x$ (Corollary~\ref{cor:stageone}) and the estimates of the difference between $x$ and $x'$. In the next section they are used as the initial values for the estimates in the range $v'\ge\frac12V$.

\begin{lemma}\label{lem:layer}
The following holds on $\cWl$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $|J|\le N+2$, we have $|\sfH'_J|\le C\eps_2$, $|\bar\pa'\sfH'_J|\le C\eps_2v'^{-1}$ and $|\pa'\sfH'_J|\le C\eps_2(u'v')^{-1/2}$. In $\xi'\le\frac12$,
\begin{equation}\label{eq:layerbad}
v'|(\pa_{u'}\sfH'_J)^{bc}|\le C\delta_*\ \ ((b,c)\ne(v,v)),\qquad v'|\pa_{u'}\sfH'_J|\le C\delta_*\xi'^{-1/8}
\end{equation}
(the components are taken with respect to the frame for $x'$).
\item Let $|J|\le N$ and let $\phi$ be any one of $\sfH'_J$, $S'\sfH'_J$ and $v'^{-1}\Kc'_\lambda\sfH'_J$ (the factor $v'^{-1}$ is applied outside the derivative). Then
\begin{equation}\label{eq:layerL2}
\int_{\cWl}v'^{-2}\bigl\{\xi'^{-7/8}|\bar\pa'\phi|^2+|\pa'\phi|^2\bigr\}dx'\le C\eps_2^2.
\end{equation}
\item We have $|\bU'|_{(N+2)}\le C\delta_*$, and in $\xi'\ge\frac12\theta_{\rm f}$, $\tau'^k|\check\pa'^k\bU'|\le C\eps_2$ for $1\le k\le N+2$. In $\xi'\le\theta_{\rm f}$, the quantity $\sfa'$, obtained by constructing $\sfa$ of \eqref{eq:flowc} from $x'$, is positive.
\end{enumerate}
\end{lemma}
\begin{proof}
Set $w:=x'-x$. From the transformation formula for the components of the metric,
\begin{equation}\label{eq:Hprime}
\eta^{\alpha\beta}+\sfH'^{\alpha\beta}=\Bigl|\det\frac{\pa x'}{\pa x}\Bigr|^{-1}\frac{\pa x'^\alpha}{\pa x^\mu}\frac{\pa x'^\beta}{\pa x^\nu}\bigl(\eta^{\mu\nu}+\sfH^{\mu\nu}\bigr).
\end{equation}
Hence the components of $\sfH'$ are smooth functions of the components of $\sfH$ and $\pa w$ which vanish when $\sfH=0$ and $\pa w=0$. On $\cWl$, $v$ and $v'$ are of the order of $V$.

\emph{The first three formulas of (i).} They follow from \eqref{eq:one1} and Lemma~\ref{lem:xprime}(i). The derivative $\pa'\sfH'_J$ is bounded in terms of $\pa Z^{J'}\sfH$ and of $\pa\pa Z^{J'}w$, which is at most $C\eps_2v^{-1}$. To see this, we first interchange $\pa'$ with the fields $Z'$ (the commutators are linear combinations of the $\pa'$ with constant coefficients), and only then express $\pa'$ and $Z'$ through $\pa$ and $Z$. In this way the coefficients of Lemma~\ref{lem:xprime}(i) are differentiated only by the fields $Z$.

\emph{The formula \eqref{eq:layerbad} in (i).} In $\xi\ge\frac17$ it is clear from the third formula of (i), so let $\xi\le\frac17$. Consider the following two conditions on a function $F$ on $\cWl$.
\begin{enumerate}[label=(\alph*),nosep]
\item $|Z^JF|\le C\eps_2$ for $|J|\le N+3$, and $|Z^J\pa_uF|\le C\delta_*v^{-1}$ for $|J|\le N+2$.
\item The same as (a), with the latter formula of (a) replaced by $|Z^J\pa_uF|\le C\delta_*\xi^{-1/8}v^{-1}$.
\end{enumerate}
Since $\eps_2\le\delta_*$ and $\pa_u\xi=v^{-1}$, sums and products of functions satisfying (a), products of functions satisfying (a) with smooth functions of $(\xi,\omega)$, and products of functions satisfying (b) with $\xi$ satisfy (a). Also for functions satisfying (b), sums, products, and products with smooth functions of $(\xi,\omega)$ satisfy (b). Since $[Z,\pa_u]$ is a linear combination of $\pa_u$ and $e_A$ whose coefficients are smooth functions of $(\xi,\omega)$, we obtain the same conditions if $Z^J\pa_uF$ in them is replaced by $\pa_uZ^JF$.

When $\cL_Z$ acts on the elements of the frame, $du$ produces a linear combination of $du$ and $\xi e^A$, $e^A$ produces a linear combination of $e^B$, $du$ and $\xi dv$, and $dv$ produces a linear combination of $dv$ and $e^A$ (the coefficients are smooth functions of $(\xi,\omega)$). In other words, whenever the $(v,v)$ component is mixed into the other components, a factor $\xi$ appears. Hence, by \eqref{eq:one1} and \eqref{eq:one2}, $\sfH^{bc}$ satisfies (a) if $(b,c)\ne(v,v)$, and (b) if $(b,c)=(v,v)$. By Lemma~\ref{lem:xprime}, $M^b{}_c-\delta^b_c$ satisfies (a), and so does the quantity obtained by subtracting 1 from the reciprocal of the determinant in \eqref{eq:Hprime}. From \eqref{eq:Hprime},
\[
\sfH'(e'^b,e'^c)=\Bigl|\det\frac{\pa x'}{\pa x}\Bigr|^{-1}\sum_{b_1,c_1}M^b{}_{b_1}M^c{}_{c_1}\bigl(\eta^{-1}+\sfH\bigr)(e^{b_1},e^{c_1})-\eta^{-1}(e^b,e^c).
\]
When $(b,c)\ne(v,v)$, $\sfH^{vv}$ is multiplied by $M^b{}_vM^c{}_v$, which by Lemma~\ref{lem:xprime}(iii) is at most $C\eps_2\xi$, including its derivatives by $Z^J$ with $|J|\le N+3$. Hence $\sfH'(e'^b,e'^c)$ satisfies (a) if $(b,c)\ne(v,v)$, and (b) if $(b,c)=(v,v)$.

Finally we replace the derivatives by those with respect to $x'$. The derivative $\pa_{u'}$ is a linear combination of $\pa_u$, $\pa_v$ and $e_A$ with coefficients which are bounded together with their derivatives by $Z^J$, and $Z'$ is a similar linear combination of the fields $Z$. Hence, for $|J|\le N+2$, $|Z'^J\pa_{u'}F|$ is at most a constant multiple of the sum of $|Z^{J'}\pa_uF|$ ($|J'|\le N+2$) and $v^{-1}|Z^{J'}F|$ ($|J'|\le N+3$). The components of $\sfH'_J=\cL_{Z'}^J\sfH'$ are linear combinations of $Z'^{J'}(\sfH'(e'^{b_1},e'^{c_1}))$, and a factor $\xi'$ appears whenever the $(v,v)$ component is mixed into the other components; thus we obtain \eqref{eq:layerbad}.

\emph{(ii).} Since $|\pa'\phi|$ is at most a constant multiple of the sum of $|\pa Z^{J'}\sfH|$, $|J'|\le N+1$, and $C\eps_2v^{-1}$, the bound for $\int v'^{-2}|\pa'\phi|^2dx'$ follows from \eqref{eq:one3}. Moreover, $|\bar\pa'\phi|\le C\eps_2v^{-1}$ by (i), and $\int_{\cWl}v'^{-4}\xi'^{-7/8}dx'\le C$.

\emph{The estimate of $\bU'$ in $\xi'\le\theta_{\rm f}$ in (iii).} By Lemma~\ref{lem:xprime}(i), the ratio of $\xi'$ to $\xi$ is $1+O(\eps_2)$, so $\xi\le2\theta_{\rm f}$. The quantity $\bU$ defined by \eqref{eq:Uout} is estimated in $\xi\le\theta_{\rm f}$ by Corollary~\ref{cor:stageone}(iv). In $\theta_{\rm f}\le\xi\le2\theta_{\rm f}$, the $\bU$ defined by \eqref{eq:Uout} can be written as an affine function of the $\bU$ defined by \eqref{eq:Uin}, with coefficients which are smooth functions of $\omega$; hence it is also estimated by Corollary~\ref{cor:stageone}(iv). By \eqref{eq:vsig}, $\varsigma'-\varsigma=\frac14\log\frac{|\det g'|}{|\det g|}+\log\frac{u'v'}{uv}$ (where $g'$ denotes the matrix of components with respect to $x'$), and by Lemma~\ref{lem:xprime}(i) this is, including its derivatives by $Z^J$, at most $C\eps_2$. By \eqref{eq:hatg} and \eqref{eq:Uout},
\[
\mathsf u(\pa_u)=|\det g|^{1/4}\xi^{-1}\sfp,\qquad\mathsf u(\pa_v)=|\det g|^{1/4}\sfz,\qquad\mathsf u(e_A)=|\det g|^{1/4}\sfs_A,\qquad\sfz=\xi\,\hu(\pa_{\check v})
\]
and $\sfz$ is bounded. When the frame $\pa_{u'},e'_A$ for $x'$ is written as a linear combination of $\pa_u,\pa_v,e_A$, the coefficients differ from the entries of the identity matrix by at most $C\eps_2$. The quantity $\mathsf u(\pa_u)$ carries a factor $\xi^{-1}$, but the coefficient of $\pa_u$ in $e'_A$ is $e'_A(u)=e'_A(u-u')$, which by Lemma~\ref{lem:xprime}(i) and \eqref{eq:Zgain} is at most $C\eps_2\xi$. Hence $\sfp'-\sfp$ and $\sfs'-\sfs$ are at most $C\eps_2$. The same holds for the derivatives by $Z^J$, and therefore $|\bU'|_{(N+2)}\le C|\bU|_{(N+2)}+C\eps_2\le C\delta_*$.

\emph{The estimate of $\bU'$ in $\xi'\ge\frac12\theta_{\rm f}$ in (iii).} We have $\xi\ge\frac14\theta_{\rm f}$. Here $\bU'$ is a smooth function of the $\bU$ defined by \eqref{eq:Uin}, $\sfH$, $\pa w$, $w/t$ and $x^i/t$, which equals $\bU$ when $w=0$ and $\pa w=0$. Hence $\bU'-\bU$ is, including its derivatives by $t\pa$, at most $C\eps_2$ (here $t\pa$ is a linear combination of the fields $Z$ whose coefficients are smooth functions of $x^i/t$). The assertion follows from $|\bU|\le C\delta_*$ and \eqref{eq:one4}.

\emph{The sign of $\sfa'$ in (iii).} By \eqref{eq:flowvec}, $\sfa=v^{-2}\hu^\mu\pa_\mu v$. The vector $\hu'^\mu$ constructed from $x'$ is a positive function times $\hu^\mu$, so the sign of $\sfa'$ is equal to the sign of
\[
\frac1v\,\hu^\mu\pa_\mu v'=\sfa\,\pa_bv'+\sfy\,\pa_av'+\epsilon\,\sfy^A\nabla\!\!\!\!/_Av'.
\]
In $\xi\le2\theta_{\rm f}$, $\sfa$ is close to 1. Indeed, in $\xi\le\theta_{\rm f}$ we have $\sfa>0$ (Proposition~\ref{prop:existence} and Lemma~\ref{lem:foutlow}), so $\sfa$ is equal to the smooth function of $(\xi,\sfM,\bU)$ mentioned after \eqref{eq:flowc}, which is 1 when $\sfM=0$ and $\bU=0$. In $\theta_{\rm f}\le\xi\le2\theta_{\rm f}$ we have $\sfa=\hu^\mu\check\pa_\mu\check v$, and $\hu^\mu\check\pa_\mu$ is close to $\check\pa_0$ by \eqref{eq:Uinlow}. By Lemma~\ref{lem:xprime}(i), $\pa_bv'-v$, $\pa_av'$ and $\nabla\!\!\!\!/v'$ are at most $C\eps_2v$, so the expression above is positive.
\end{proof}

\subsection{Estimates on $C_0$ in the coordinates $x'$}\label{subsec:conevalues}
For the estimates of the next section we need, as initial values, not only the values on $\cWl$ but also the values on the whole of $C_0$ up to infinity. We set
\begin{equation}\label{eq:deltaprime}
\delta'(v):=\eps_2\Bigl(\frac Vv\Bigr)^{\mathsf a'}\qquad(v\ge\tfrac25V).
\end{equation}
In this subsection we show that on $C_0$, $\sfH'$ and its derivatives decay at the rate $\delta'(v')$ (Lemma~\ref{lem:conevalues}). Since $\int_{2V/5}^\infty\delta'\frac{dv}v\le C\eps_2$, the sum over the scales is small all the way up to $v'\to\infty$. The proof proceeds in the following order: estimates which do not concern the rate of decay, the decay of the derivatives along $C_0$, and the decay of the derivatives transversal to $C_0$.

Near $C_0$ we use the coordinates $(u,r,\omega)$. As in Lemma~\ref{lem:conebound}, $|\cdot|_k$ is the sum of the absolute values of the derivatives of order at most $k$ by $\pa_u$ (with $r,\omega$ fixed), $\mathsf L$ and the rotations. As in Section~\ref{subsec:coneinf}, $T$ denotes any one of $\mathsf L$ and the rotations. On the part $v\ge\frac18V$ of $C_0$,
\begin{equation}\label{eq:framesmall}
|w-w_\flat|_{N_+}\le C\eps_2\quad(p(w)=0),\qquad\tfrac1r\bigl(|U-U_\flat|_{N_+}+|p_1|_{N_+}\bigr)\le C\eps_2.
\end{equation}
Here $w$ runs over the frame coefficients, the connection coefficients and the components of the Weyl curvature, $p(w)$ is the weight exponent in \eqref{II:eq:pexp}, and the quantities with $p(w)=0$ are those which do not become large even as $\zeta\to0$. Indeed, outside $\iota(\cR_\sharp)$ this follows from \eqref{eq:nearw} and Lemma~\ref{lem:bgflat}(ii). On $\iota(\cR_\sharp)$ it follows from Proposition~\ref{prop:rect}(ii) and Lemma~\ref{lem:bgflat}(ii), because by the weights in \eqref{eq:recth} the difference from the value $U_{\rm b}$ for $\cU[z_0]$ satisfies $\frac1r|U-U_{\rm b}|\le C\hat\eps\,r^{-1}(K_1\ell r)^\alpha\zeta^{\alpha-1}\le C(K_1,r_0)\hat\eps V^{-\alpha}$.

\begin{lemma}\label{lem:conecrude}
Let $x_\flat$ and $\Psi_\flat$ be those of \eqref{eq:yPsi}. The following holds on the part $v\ge\frac18V$ of $C_0$.
\begin{enumerate}[label=(\roman*),nosep]
\item The following two estimates hold.
\begin{equation}\label{eq:crude}
\begin{aligned}
|T^I\pa_u^j(x'-x_\flat)|&\le C\eps_2r&&(|I|+2j\le N_+),\\
|T^I\pa_u^j(n(x')-\Psi_\flat)|&\le C\eps_2&&(|I|+2j\le N_+-2).
\end{aligned}
\end{equation}
\item For $k\le N+8$,
\begin{equation}\label{eq:crudechange}
|u'-u|_k+|\omega'-\omega|_k+\Bigl|\frac{v'}{u+2r}-1\Bigr|_k+|g^{-1}(dx'^\alpha,dx'^\beta)-\eta^{\alpha\beta}|_k\le C\eps_2
\end{equation}
and $Z'$ on the one hand and $\pa_u,\mathsf L$ and the rotations on the other can each be written as linear combinations of the other with coefficients which are bounded in the sense of $|\cdot|_{N+7}$. In particular, $x'$ is a coordinate system near $C_0$, and $|\sfH'_J|\le C\eps_2$ for $|J|\le N+7$.
\item On the part $v'\ge\frac25V$ of $C_0$, we have $\sfH'(du',du')=\sfH'(du',e'^A)=0$, and $|\sfH_J'^{uu}|+\sum_A|\sfH_J'^{uA}|\le C\eps_2v'^{-1}$ for $|J|\le N+5$. Moreover, $|\bU'|_{(N+5)}\le C\delta_*$ and $\sfa'>0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The proof of Lemma~\ref{lem:conebound}, with $e_1$ and $e_2$ replaced by $\eps_2$, applies. We describe the differences. Since $x'=x$ for $v\le\frac18V$, the assertions hold for the values at $v=\frac18V$ by Lemma~\ref{lem:conebound} with $N_+$ as the order of differentiation. By \eqref{eq:newx}, Lemma~\ref{lem:bgflat}(iii) and Lemma~\ref{lem:uniform}, $x'-x_\flat$ on $C_0$ is, including its derivatives by $T^I$, at most $C\eps_2r$. Since $\Box_gx'=\mathsf f'$, the term $-\frac r2\mathsf f'$ is added to the right-hand side of the equation \eqref{eq:Psieq} for $n(x')$. By Lemma~\ref{lem:Phi}(i), this term is, including its derivatives with $|I|+2j\le N_+$, at most $C\eps_2$. The differences of the frame quantities are estimated by \eqref{eq:framesmall}. Since $\int^r(r'/r)^{3/4}\eps_2\frac{dr'}{r'}\le C\eps_2$, the induction on $j$ proceeds as before.

(ii) This follows from (i) as in the proof of Lemma~\ref{lem:changex}.

(iii) For $v'\ge\frac25V$ we have $v\ge\frac38V$, and therefore $\Box_gx'=0$. Moreover, since $x'=(1,0)+R_{\rm b}(r)\mathbf k(\omega)$ on $C_0$, the generators of $C_0$ are, in the coordinates $x'$, straight lines on which $u'=1$ and $\omega'$ is constant. Hence the first two assertions follow from the argument in the proof of Proposition~\ref{prop:start}(ii), up to \eqref{eq:Hbad} and the estimates of $\sfH_J(du,du)$ and $\sfH_J(du,e^A)$ derived immediately after it, with $e_2$ replaced by $\eps_2$. The estimate of $\bU'$ follows from the computation in the proof of Proposition~\ref{prop:start}(iii), with $e_2$ replaced by $\eps_2$ and $e_3$ by $CK_1^{-1}+C\eps_2$ (for $x_n,x_l,x_m$ we use Proposition~\ref{prop:rect}(ii) and Lemma~\ref{lem:bgflat}(ii) on $\iota(\cR_\sharp)$). Here $K_1^{-1}\le\delta_*$ and $\eps_2\le\delta_*$. The sign of $\sfa'$ is equal to the sign of $\mathsf u^\mu\pa_\mu v'=-\mathsf u(n)\,l(v')-\mathsf u(l)\,n(v')+\mathsf u(\bar m)\,m(v')+\mathsf u(m)\,\bar m(v')$. We have $-\mathsf u(n)\ge\frac r{2u}$, and by the same estimates as in (i), $l(v')$ is close to 2. The other three terms are smaller than 1, so this is positive.
\end{proof}

Next we study the decay of the derivatives along $C_0$. We defined the values of $x'$ on $C_0$ using $\mathbf k(\omega)$ rather than $\omega$ in order that the next lemma hold. The derivatives of $x'$ along $C_0$ approach $\mathbf k$ and $\mathbf m$. By Lemma~\ref{lem:flatlim}, the right-hand side of the equation for $n(x')$ approaches $-n(x')+\mathbf n$, so $n(x')$ approaches $\mathbf n$. Since $(\mathbf k,\mathbf n,\mathbf m,\bar{\mathbf m})$ is a null frame with respect to $\eta$, the components of the metric in the coordinates $x'$ approach those of $\eta$. In the coordinates $x$, $\sfH$ may approach a nonzero limit as $v\to\infty$.

\begin{lemma}\label{lem:conetang}
On the part $v\ge\frac38V$ of $C_0$, we have $|T^I\sfH'|\le C\eta_\infty(v)$ for $|I|\le N_+-4$ (here $\sfH'$ is regarded as the array of its components in the coordinates $x'$).
\end{lemma}
\begin{proof}
From $x'=(1,0)+R_{\rm b}\mathbf k$ we have
\[
l(x')=R_{\rm b}'\,\mathbf k,\qquad m(x')=p_0R_{\rm b}'\,\mathbf k+\frac{R_{\rm b}}r(p_+\eth+p_-\bar\eth)\mathbf k.
\]
By Lemma~\ref{lem:bgflat}(iii), \eqref{eq:wlim} and \eqref{eq:flatframe}, the differences between these and $\mathbf k$, $\mathbf m$ are, including their derivatives by $T^I$, at most $C\eta_\infty(v)$. Set $\nu:=n(x')-\mathbf n$. From $\Box_gx'=0$ and \eqref{eq:Psieq},
\[
\mathsf L\nu=\varrho_0\nu+(\varrho_0+1)\mathbf n+\Bigl\{-\mathbf n-\frac{\mu_0}r\mathsf Lx'+\frac1r\bigl((r\,m)(r\,\bar m)x'+(\beta-p_0)(r\,\bar m)x'\bigr)\Bigr\}.
\]
Since $(r\,m)r=p_0r$, the third term inside the braces is $(r\,m)F+\beta F$, where we write $F$ for $\bar m(x')$. Hence the expression inside the braces approaches $-\mathbf n-\mu_0^\infty\mathbf k+\mathbf D\bar{\mathbf m}+\beta^\infty\bar{\mathbf m}$ as $r\to\infty$, and by Lemma~\ref{lem:flatlim} this is zero. The rate of approach is known from \eqref{eq:wlim} and \eqref{eq:wlim2}, so that, including the derivatives by $T^I$,
\[
\mathsf L\nu=\varrho_0\nu+O(\eta_\infty(v)).
\]
At $v=\frac38V$ we have $|T^I\nu|\le C\eps_2$ by \eqref{eq:crude} and $|T^I(\mathbf n-\Psi_\flat)|\le C\eps_2$. Since $\varrho_0\le-\frac34$ and $2\mathsf a'<\frac34$, integrating we obtain $|T^I\nu|\le C\eta_\infty(v)$. By the formula in the proof of Lemma~\ref{lem:changex}(ii), $g^{-1}(dx'^\alpha,dx'^\beta)-\eta^{\alpha\beta}$ is, including its derivatives by $T^I$, at most $C\eta_\infty(v)$, and the assertion follows.
\end{proof}

This argument does not apply to the derivative transversal to $C_0$. Instead, we integrate along $C_0$ the equation for the derivative transversal to the light cone (Lemma~\ref{lem:Mtrans}).

\begin{lemma}\label{lem:conetrans}
On the part $v'\ge\frac25V$ of $C_0$, for $|J|\le N+1$,
\begin{equation}\label{eq:transdecay}
|\pa_{u'}\sfH'_J|\le C\delta_*V^{-7/8}\Bigl(\frac V{v'}\Bigr)^{3/4}.
\end{equation}
\end{lemma}
\begin{proof}
Let $P_1$ and $P_2$ be the quantities defined before Lemma~\ref{lem:Mtrans}, constructed from the coordinates $x'$ with $k=N+1$. We apply Lemma~\ref{lem:Mtrans}(i) at the points of $C_0$ with $k=N+1$ and $\delta=C\eps_2$. We check the assumptions. Since $\Box_gx'=0$ for $v'\ge\frac25V$, $\sfH'$ satisfies \eqref{eq:wavegauge} and \eqref{eq:EEH}. The assumptions on $\sfH'_J$ follow from Lemma~\ref{lem:conecrude}(ii) and~(iii) (on $C_0$ we have $\xi'=v'^{-1}$). By Lemma~\ref{lem:conecrude}(iii), the assumptions of Lemma~\ref{lem:Fform}(ii) hold with $k=N+1$, so the force of the fluid satisfies $|\sfF'_J|\le C\hat e^4v'^{-2}$, and the components other than $(v,v)$ are at most $C\hat e^4v'^{-3}$. Since $\hat e=e_0K_1^{-3/2}$, we have $C\hat e^4\le\delta_*$. On $C_0$ we have $\sfH'^{uu}=\sfH'^{uA}=0$, so $L'$ in \eqref{eq:Lprimedef} is equal to $\pa_{v'}$. Hence, by Lemma~\ref{lem:Mtrans}(i),
\begin{align*}
|\pa_{v'}P_1|&\le\frac{C\eps_2}{v'}\Bigl\{1+P_1+\frac{P_2+P_2^2}{v'}\Bigr\}+C\delta_*v'^{-3/2},\\
|\pa_{v'}P_2|&\le\frac{C\eps_2}{v'}\Bigl\{1+P_2+\frac{P_2^2}{v'}\Bigr\}+\frac C{v'}P_1^2+\frac{C\delta_*}{v'}.
\end{align*}
At $v'=\frac25V$ we have $P_1\le C\delta_*$ and $P_2\le C\delta_*V^{1/8}$ by Lemma~\ref{lem:layer}(i). Let $C'$ be a number sufficiently larger than these constants and the constant in the fluid terms, and suppose that
\[
P_1\le C'\delta_*\Bigl(\frac{v'}V\Bigr)^{1/32},\qquad P_2\le C'\delta_*V^{1/8}\Bigl(\frac{v'}V\Bigr)^{1/4}
\]
holds from $\frac25V$ up to $v'$. Integrating the two formulas above, and using that $\eps_2$ is small compared with $\delta_*$, that $V$ is large and that $\delta_*$ is small, we obtain the estimates with $C'$ replaced by $\frac12C'$. Hence they hold in the whole of $v'\ge\frac25V$. Since $|\pa_{u'}\sfH'_J|\le Cv'^{-1}P_2$, we obtain \eqref{eq:transdecay}.
\end{proof}

\begin{lemma}\label{lem:conevalues}
Near each point of the part $v'\ge\frac25V$ of $C_0$, $x'$ is a coordinate system with values in $\{u'\ge1\}$, smooth up to $C_0$. On this part of $C_0$ we have $\sfH'(du',du')=\sfH'(du',e'^A)=0$, and for $|J|\le N+1$,
\begin{gather}
|\sfH'_J|\le\delta'(v'),\qquad|\bar\pa'\sfH'_J|\le\frac{\delta'(v')}{v'},\qquad|\sfH'_J(du',du')|+\sum_A|\sfH'_J(du',e'^A)|\le\frac{\delta'(v')}{v'},\label{eq:M1prime}\\
|\bU'|_{(N+1)}\le C\delta_*,\qquad\sfa'>0.\label{eq:F1prime}
\end{gather}
\end{lemma}
\begin{proof}
\emph{(1) Coordinates, the components involving $u'$, and the fluid.} These follow from Lemma~\ref{lem:conecrude}.

\emph{(2) $|\sfH'_J|$.} We show by induction on $|J|$ that for $|J|\le N+2$,
\begin{equation}\label{eq:conedecay}
|\sfH'_J|\le C\eps_2\Bigl(\frac V{v'}\Bigr)^{2\mathsf a'}.
\end{equation}
On $u'=1$, $Z'^J$ is a linear combination with bounded coefficients of $\pa_{u'}^jT'^I$ ($T'$ being $v'\pa_{v'}$ and $\Omega'_{ij}$) with $j+|I|\le|J|$. The terms with $j=0$ are at most $C\eta_\infty(v)$ by Lemma~\ref{lem:conetang}, because on $C_0$, $T'$ is a linear combination of $T$ with coefficients which are bounded together with their derivatives by $T^I$. The terms with $j\ge1$ can be rewritten as linear combinations with bounded coefficients of $\pa_{u'}\sfH'_{J'}$ ($|J'|<|J|$) and of $\sfH'_{J''}$ of order lower than $|J|$. The former are bounded by the right-hand side of \eqref{eq:conedecay} by Lemma~\ref{lem:conetrans}, $V^{-7/8}\le\eps_2$ and $2\mathsf a'<\frac34$, and the latter by the induction hypothesis.

\emph{(3) $|\bar\pa'\sfH'_J|$.} For $|J|\le N+1$, by \eqref{eq:Zgain} and \eqref{eq:conedecay}, $|\bar\pa'\sfH'_J|\le C\eps_2v'^{-1}(V/v')^{2\mathsf a'}$.

\emph{(4) The last formula of \eqref{eq:M1prime}.} Since $\sfH'^{uu}=\sfH'^{uA}=0$ on $u'=1$, it follows from \eqref{eq:wavegauge}, as in the part of the proof of Proposition~\ref{prop:start}(ii) concerning \eqref{eq:Hbad}, that the left-hand side is at most a constant multiple of the product of $v'^{-1}$ and the sum of $|\sfH'_{J'}|$ over $|J'|\le N+2$. We estimate this by \eqref{eq:conedecay}.

Since $(V/v')^{2\mathsf a'}\le C(V/v')^{\mathsf a'}$ for $v'\ge\frac25V$, we obtain \eqref{eq:M1prime} after enlarging the constant in $\eps_2$ (the functions $x'$, $\lambda_\infty$, $\Upsilon_\infty$ and those used for the cutoffs are constructed without using $\eps_2$, so they are not changed by this).
\end{proof}

\begin{corollary}\label{cor:layer}
On the part of $\cWl$ where $v'\ge\frac12V$ and $\xi'\le\frac12$, we have $|\sfH_J'^{uu}|+\sum_A|\sfH_J'^{uA}|\le C\eps_2\xi'$ for $|J|\le N+1$.
\end{corollary}
\begin{proof}
We fix $v'$ and $\omega'$ and integrate in $u'$ from $1$. By Lemma~\ref{lem:xprime}(ii), the path of integration is contained in $\cWl$. By \eqref{eq:gaugeframe} and Lemma~\ref{lem:layer}(i), $|(\pa_{u'}\sfH'_J)^{uu}|+|(\pa_{u'}\sfH'_J)^{uA}|\le C|\bar\pa'\sfH'_J|\le C\eps_2v'^{-1}$, and the value at $u'=1$ is at most $C\eps_2v'^{-1}$ by \eqref{eq:M1prime}.
\end{proof}

\section{The exterior and the distant future when the solution turns around to expansion}\label{sec:global}

In this section, using the coordinates $x'$ of Section~\ref{sec:newcoord}, we study the interior of the light cone $C_0$ up to future null infinity and into the infinite future, and prove Theorem~\ref{thm:global}. As in the preceding section, $\hat\cc(\sd')<0$ and the unit of length is $K_1\ell$. First we estimate the metric and the fluid in the range $t\ge\frac12V$ (Sections~\ref{subsec:outsetup} to~\ref{subsec:outproof}), and show that the whole of $J^+(o_1)$ is covered by the coordinates $x'$ (Section~\ref{subsec:globexist}). Next we study the causal curves in $J^+(o_1)$ (Section~\ref{subsec:globgeo}), cover the remaining part of $J^+(\Sigma)$ by the solution of Section~\ref{sec:far} (Section~\ref{subsec:globdecomp}), and prove the theorem (Sections~\ref{subsec:globproof} and~\ref{subsec:scrifut}). Finally, we collect what can be said from the data on the ball $B_*$ alone (Section~\ref{subsec:innerball}).

Up to and including Section~\ref{subsec:globgeo} we use only the coordinates $x'$. We therefore omit the $'$ on the quantities constructed from $x'$ and write $x,t,u,v,\xi,\sfH,\bU$ and so on; in the later subsections we do the same inside $J^+(o_1)$.

\subsection{The range where the coordinates $x'$ are used, and estimates there}\label{subsec:outsetup}
For $2V\le c<\infty$ we set
\begin{equation}\label{eq:Dprime}
\cD'_c:=\{x\in\R^4:\ u\ge1,\ t\ge\tfrac12V,\ \varpi(x)\le c\}=\cD_c\cap\{t\ge\tfrac12V\}.
\end{equation}
For $u\ge1$ we have $t\le v\le2t$, and $v\le\varpi$. Hence $v\ge\frac12V$ on $\cD'_c$, and the part where $t\le V$ or $\varpi\le2V$ is contained in $\{v\le2V\}$.

In this range we use the lemmas of Sections~\ref{sec:metric} and~\ref{sec:fluid}. The order of differentiation is $N$, the weight exponent is $\mathsf a'$, and the interval and the function in conditions~\ref{it:dsize1} to~\ref{it:dsize3} are
\[
\mathsf I:=\bigl[\tfrac18\theta_{\rm f}V,\ \infty\bigr),\qquad\delta(v):=\delta'(v)=\eps_2\Bigl(\frac Vv\Bigr)^{\mathsf a'}
\]
(we have extended $\delta'$ of \eqref{eq:deltaprime} to $\mathsf I$ by the same formula). Here $\delta_*$ is the same number as the one used in Sections~\ref{sec:start} and~\ref{sec:conclusion} (with $\kappa_1=K_1^{-1/2}$, we have $\kappa_1\le\delta_*\le2\kappa_1$).

\begin{lemma}\label{lem:outweight}
Suppose that $V^{-\mathsf a'}\le\eps_2\le(\frac18\theta_{\rm f})^{\mathsf a'}\delta_*$. Then $\delta'$ satisfies \ref{it:dsize1}, \ref{it:dsize2} and~\ref{it:dsize3} on $\mathsf I$. The constant $C_\delta$ there depends only on $\mathsf a'$ and $\theta_{\rm f}$. Moreover, if $v_0\in\mathsf I$, then $\omega_{v_0}(v)\le C\eps_2^{-2}$ for $v\in\mathsf I$, $v\le3V$, and
\begin{equation}\label{eq:epsV}
\int_{\mathsf I}\omega_{v_0}\,\frac{dv}{v^2}\le C\eps_2^{-2}V^{-1}\le C.
\end{equation}
Here $C$ also depends only on $\mathsf a'$ and $\theta_{\rm f}$.
\end{lemma}
\begin{proof}
On $\mathsf I$ we have $\delta'\le(8/\theta_{\rm f})^{\mathsf a'}\eps_2\le\delta_*$, and $\int_{\mathsf I}\delta'\frac{dv}v=\frac1{\mathsf a'}(8/\theta_{\rm f})^{\mathsf a'}\eps_2\le\frac1{\mathsf a'}\delta_*$; hence \ref{it:dsize1} holds. From $\delta'(v)=\delta'(v_0)(v_0/v)^{\mathsf a'}$, \ref{it:dsize2} holds. Hence, by Lemma~\ref{lem:weight}(ii), $\omega_{v_0}\le\delta'^{-2}=\eps_2^{-2}(v/V)^{2\mathsf a'}$, from which the estimate for $v\le3V$ and the first inequality of \eqref{eq:epsV} follow. Since $\eps_2^{-2}V^{-1}\le V^{2\mathsf a'-1}\le1$ by $\eps_2\ge V^{-\mathsf a'}$, the second inequality and \ref{it:dsize3} also hold.
\end{proof}

In this section $C$ denotes constants depending only on $N$, $\mathsf a'$ and $\theta_{\rm f}$. We assume that $V$ satisfies $\theta_{\rm f}V\ge8$ and $V\ge32$. Since $V^{-\mathsf a'}\le\delta_*$, this holds if $\delta_*$ is small.

\begin{proposition}\label{prop:outside}
There are $\delta_5>0$ and $C_6\ge1$ (independent of $K_1$, $V$, $\eps_2$, $c$ and the solution) such that the following holds. Let $\delta_*\le\delta_5$, $V^{-\mathsf a'}\le\eps_2\le(\frac18\theta_{\rm f})^{\mathsf a'}\delta_*$ and $\hat e^4\le\delta_*/C_6$. Let $2V\le c<\infty$, and suppose that a smooth solution $g$, $q$ of \eqref{II:eq:ricq} on $\cD'_c$ satisfies \eqref{eq:wavegauge} and the following two conditions.
\begin{enumerate}[label=(O\arabic*),nosep]
\item\label{it:O1} (The values on $C_0$) On $u=1$, $\sfH^{uu}=\sfH^{uA}=0$, and \eqref{eq:M1prime} and \eqref{eq:F1prime} of Lemma~\ref{lem:conevalues} hold.
\item\label{it:O2} (The range studied in both coordinate systems) On $\cD'_c\cap\{v\le2V\}$, the estimates of (i), (ii) and~(iii) of Lemma~\ref{lem:layer} and of Corollary~\ref{cor:layer} hold.
\end{enumerate}
Then the following holds on $\cD'_c$.
\begin{align}
&|\sfH_J|\le C_6\delta'(v),&&|\pa\sfH_J|\le C_6\delta'(v)(uv)^{-1/2}&&(|J|\le N-3),\label{eq:opw1}\\
&v|\bar\pa\sfH_J|\le C_6\delta'(v),&&|\sfH_J^{uu}|+|\sfH_J^{uA}|\le C_6\xi\delta'(v)&&(|J|\le N-4),\label{eq:opw2}\\
&v|(\pa_u\sfH_J)^{bc}|\le C_6\delta_*\ \ ((b,c)\ne(v,v)),&&v|\pa_u\sfH_J|\le C_6\delta_*\xi^{-1/8}&&(|J|\le N-8),\label{eq:opw3}\\
&|\bU|_{(N-8)}\le C_6\delta_*,&&\tau^k|\check\pa^k\bU|\le C_6\delta'(\tau^{-1})&&(1\le k\le N-3).\label{eq:oU}
\end{align}
The estimates for the frame components are asserted in $\xi\le\frac12$, and the second formula of \eqref{eq:oU} in $\xi\ge\frac12\theta_{\rm f}$.
\end{proposition}
Compared with Proposition~\ref{prop:inside}, the only new feature is that the range has, besides $u=1$ and $\varpi=c$, a boundary at $t=\frac12V$. Near it, the solution has already been estimated by \ref{it:O2}. In the proof we use the lemmas of Sections~\ref{sec:metric} and~\ref{sec:fluid} on $\cD'_c$. We estimate the metric and the fluid separately, each under provisional bounds for the other (Sections~\ref{subsec:outmetric} and~\ref{subsec:outfluid}), and combine the two by continuity in $c$ (Section~\ref{subsec:outproof}).

\subsection{Estimates of the metric}\label{subsec:outmetric}
Using $\cE_\omega$ of \eqref{eq:Nc}, we set
\[
\cN'(c)^2:=\sup_{V\le v_0\le c}\cE_{\omega_{v_0}}(\cD'_c).
\]

\begin{lemma}\label{lem:outmetric}
There are $\delta_6>0$ and $C_7,C_8\ge1$ (independent of $K_1$, $V$, $\eps_2$, $c$ and the solution) such that the following holds. Let $\delta_*\le\delta_6$, and suppose that all the assumptions of Proposition~\ref{prop:outside} other than those on $\delta_5$ and $\hat e$ hold, together with the following two conditions.
\begin{enumerate}[label=(O\arabic*),nosep]
\setcounter{enumi}{2}
\item\label{it:O3} (The force of the fluid) For all $V\le v_0\le c$,
\begin{equation}\label{eq:oM2}
\sum_{|J|\le N}\int_{\cD'_c}\omega_{v_0}\Bigl\{|\sfF_J|^2+|S\sfF_J|^2+v^{-2}\sum_\lambda|\Kc_\lambda\sfF_J|^2\Bigr\}dx\le1
\end{equation}
and \eqref{eq:M2pt} holds for $|J|\le N-8$, $\xi\le\frac12$.
\item\label{it:O4} (Provisional bounds) $\cN'(c)\le2C_7$.
\end{enumerate}
Then $\cN'(c)\le C_7$, and \eqref{eq:opw1}, \eqref{eq:opw2} and \eqref{eq:opw3} hold with $C_6$ replaced by $C_8$. Furthermore, for all $V\le v_0\le c$, \eqref{eq:force0} and \eqref{eq:force1} hold with $\cD_c$ replaced by $\cD'_c$ and $C_2$ by $C_8$. Moreover, $\cN'(2V)\le C_7$.
\end{lemma}
\begin{proof}
We denote by $C(C_7)$ constants which depend also on $C_7$. Take $V\le v_0\le c$ and set $\omega:=\omega_{v_0}$, $\norm\phi^2:=\int_{\cD'_c}\omega|\phi|^2dx$ and $\cE:=\cE_\omega(\cD'_c)$. In what follows, $\phi$ denotes any one of $\sfH_J$, $S\sfH_J$, $v^{-1}\Kc_\lambda\sfH_J$ for $|J|\le N$. The factor $v^{-1}$ is always applied outside the derivative. For example, when $\phi=v^{-1}\Kc_\lambda\sfH_J$, the symbols $\pa\phi$, $\Box_G\phi$ and $\cB_\omega[\phi;\cD]$ stand for $v^{-1}\pa(\Kc_\lambda\sfH_J)$, $v^{-1}\Box_G(\Kc_\lambda\sfH_J)$ and $\cB_{v^{-2}\omega}[\Kc_\lambda\sfH_J;\cD]$.

\emph{(1) Pointwise estimates.} We use Lemma~\ref{lem:Mpoint} with $t_1=\frac12V$. Of its assumptions, \ref{it:Mpa} follows from \ref{it:O1}, \ref{it:Mpb} from \ref{it:O4}, and \ref{it:Mpc} from \ref{it:O3}. Assumption \ref{it:Mpd} is an estimate in $v\le2V$ and follows from \ref{it:O2} (there $\eps_2\le2\delta'(v)$). Hence \eqref{eq:opw1}, \eqref{eq:opw2} and \eqref{eq:opw3} hold with $C_6$ replaced by $C(C_7)$. Since $\delta'\le\delta_*$, if $\delta_6$ is taken small depending on $C_7$, then \eqref{eq:Mass} and the assumptions of Lemmas~\ref{lem:Mhess} and~\ref{lem:Mnl} hold on $\cD'_c$.

\emph{(2) Integrals near the boundary.} For the part $\{v\le2V\}$,
\begin{equation}\label{eq:strip}
\int_{\cD'_c\cap\{v\le2V\}}\omega\Bigl\{\frac1{v^2}\bigl(\xi^{-7/8}|\bar\pa\phi|^2+|\pa\phi|^2\bigr)+\frac1{v^4}\xi^{-1/2}|\phi|^2\Bigr\}dx+\int_{\cD'_c\cap\{v\le2V,\,\xi\le1/2\}}\frac\omega{v^2u^2}\xi^{-1/4}|\phi|_-^2dx\le C.
\end{equation}
Indeed, the terms containing derivatives of $\phi$ are handled by the estimate \eqref{eq:layerL2} for the integrals of their squares and by $\omega\le C\eps_2^{-2}$ (the pointwise estimate $|\pa\phi|\le C\eps_2(uv)^{-1/2}$ alone would leave a quantity of the size of $\log V$). As for the other terms, Lemma~\ref{lem:layer}(i), Corollary~\ref{cor:layer}, \eqref{eq:XLie} and \eqref{eq:Xminus} give $|\phi|\le C\eps_2$ and $|\phi|_-\le C\eps_2\xi$, and $\int_{\cD'_c\cap\{v\le2V\}}v^{-4}\xi^{-1/2}dx\le C$. Since $v\le2V$ on $\cD'_{2V}$, we have in particular $\cN'(2V)\le C$.

\emph{(3) The cutoff function and the energy inequality.} Let $\chi_3:\R\to[0,1]$ be a smooth nondecreasing function which is 0 below $\frac12$ and 1 above 1, and set $\chi:=\chi_3(t/V)$. The support of $d\chi$ is contained in $\{\frac12V\le t\le V\}$, and $|\pa\chi|\le Cv^{-1}$, $|\pa\pa\chi|\le Cv^{-2}$. We regard $\chi\phi$, set equal to zero for $t\le\frac12V$, as a smooth function on $\cD_c$ (when $\phi=v^{-1}\Kc_\lambda\sfH_J$, this refers to $\chi\Kc_\lambda\sfH_J$, since $v^{-1}$ is applied outside the derivatives). We have
\[
\Box_G(\chi\phi)=\chi\,\Box_G\phi+2G^{\alpha\beta}\pa_\alpha\chi\,\pa_\beta\phi+\phi\,G^{\alpha\beta}\pa_\alpha\pa_\beta\chi.
\]
The last two terms are nonzero only in $v\le2V$, and are at most $C(v^{-1}|\pa\phi|+v^{-2}|\phi|)$. We apply Lemma~\ref{lem:Menergy} with $\cD=\cD'_c$ to the functions obtained by multiplying the components of $\phi$ in the standard coordinates by $\chi$ (the weight is $\omega$, and $v^{-2}\omega$ when $\phi=v^{-1}\Kc_\lambda\sfH_J$). By \eqref{eq:strip}, the contribution of the terms containing derivatives of $\chi$ is at most $C$, and the part of $\cB_\omega[\phi;\cD'_c]$ where $\chi\ne1$ is also at most $C$. The term from $u=1$ is also at most $C\int\omega\,\delta'^2\frac{dv}v\le C$, because $|\bar\pa\phi|+v^{-1}|\phi|\le C\delta'(v)v^{-1}$ by \ref{it:O1} and \eqref{eq:XLie}. Hence
\[
\cB_\omega[\phi;\cD'_c]\le C\Bigl\{1+\norm{\Box_G\phi}\bigl(1+\cB_\omega[\phi;\cD'_c]\bigr)^{1/2}\Bigr\},\qquad\text{that is,}
\]
\begin{equation}\label{eq:oenergy}
\cB_\omega[\phi;\cD'_c]\le C\bigl\{1+\norm{\Box_G\phi}^2\bigr\}.
\end{equation}

\emph{(4) Hardy-type inequalities.} We apply \eqref{eq:H1} of Lemma~\ref{lem:Mhardy} (with $a=\frac12$) to the components of $\chi\phi$ in the standard coordinates, and \eqref{eq:H2} (with $b=\frac14$) to $\chi\phi^{uu}$ and $\chi\phi^{uA}$. By \eqref{eq:gaugeframe} and \eqref{eq:Xgauge}, $\pa_u(\phi^{uu})$ and $\pa_u(\phi^{uA})$ are bounded in terms of the derivatives $\bar\pa$ and of $\xi|\pa\sfH_J|$. The terms containing $\pa_u\chi$ are at most $C$ by \eqref{eq:strip}. On $u=1$, we have $|\phi|\le C\delta'(v)$ and $|\phi|_-\le C\delta'(v)v^{-1}$ by \ref{it:O1} and \eqref{eq:Xminus}. Hence
\begin{equation}\label{eq:oHhigh}
\int_{\cD'_c}\frac\omega{v^4}\xi^{-1/2}|\phi|^2dx+\int_{\cD'_c\cap\{\xi\le1/2\}}\frac\omega{v^2u^2}\xi^{-1/4}|\phi|_-^2dx\le C(1+\cE).
\end{equation}
From this and \eqref{eq:sharpint}, $\norm{[\phi]_\sharp}^2\le C(1+\cE)$.

\emph{(5) $\Box_G\phi$.} By Lemma~\ref{lem:Mnl}(i) and \ref{it:O3},
\begin{equation}\label{eq:oBox1}
\norm{\Box_G\sfH_J}\le C+C(C_7)\delta_*(1+\cE)^{1/2}\qquad(|J|\le N).
\end{equation}
If $C(C_7)\delta_*\le1$, then $\norm{\cR[\sfH_J]}\le C(1+\cE)^{1/2}$ by Lemma~\ref{lem:Mhess}. Then, by Lemma~\ref{lem:Mnl}(ii) and \ref{it:O3}, for $\sX=S$ and $\sX=v^{-1}\Kc_\lambda$,
\begin{equation}\label{eq:oBox2}
\norm{\Box_G\sX\sfH_J}\le C+16\,\cB_\omega[\sfH_J;\cD'_c]^{1/2}+C(C_7)\delta_*(1+\cE)^{1/2}\qquad(|J|\le N).
\end{equation}

\emph{(6) Conclusion.} Applying \eqref{eq:oenergy} to $\phi=\sfH_J$ and substituting \eqref{eq:oBox1}, we obtain $\sum_{|J|\le N}\cB_\omega[\sfH_J;\cD'_c]\le C\{1+C(C_7)\delta_*(1+\cE)\}$. Next, applying it to $\phi=\sX\sfH_J$, substituting \eqref{eq:oBox2} and the estimate just obtained, and adding everything, we obtain
\[
\cE\le C\bigl\{1+C(C_7)\delta_*(1+\cE)\bigr\}.
\]
Let $C_*$ be the larger of the first constant $C$ in this inequality and the upper bound for $\cN'(2V)^2$ at the end of (2) (both may be enlarged, so we assume $C_*\ge1$), and set $C_7^2:=4C_*$. After that, we take $\delta_6$ so small that $C_*C(C_7)\delta_6\le\frac14$. Since $\cE$ is finite by \ref{it:O4}, we have $\cE\le\frac43(C_*+\frac14)\le C_7^2$. As $v_0$ is arbitrary, $\cN'(c)\le C_7$.

\emph{(7) \eqref{eq:force0} and \eqref{eq:force1}.} The estimate \eqref{eq:force0} and the part of \eqref{eq:force1} involving $|\sfH_J|_-$ follow from \eqref{eq:oHhigh} and the estimate of $\cR[\sfH_J]$ in (5) (note that $v^{-2}u^{-2}=v^{-4}\xi^{-2}$). For $\phi_1:=\Omega_{ij}(\sfH_J^{uu})=(\cL_{\Omega_{ij}}\sfH_J)^{uu}$, we apply \eqref{eq:H2} to $\chi\phi_1$, with the weight $\omega$ and $b=0$. On $u=1$ we have $|\phi_1|\le\delta'(v)v^{-1}$ by \ref{it:O1}. In $v\le2V$ we have $|\phi_1|\le C\eps_2\xi$ by Corollary~\ref{cor:layer}, so the contribution of $\phi_1$ there and of the terms containing $\pa_u\chi$ is at most $C$. From \eqref{eq:gaugeframe} for $\cL_{\Omega_{ij}}\sfH_J$,
\[
|\pa_u\phi_1|\le C|\bar\pa\cL_{\Omega_{ij}}\sfH_J|\le Cv\Bigl\{\sum_A|\pa^2_{vA}\sfH_J|+|\nabla\!\!\!\!/^2\sfH_J|\Bigr\}+C|\pa\sfH_J|\le Cv\,\cR[\sfH_J]
\]
and therefore $\int_{\cD'_c\cap\{\xi\le1/2\}}\omega v^{-2}|\pa_u\phi_1|^2dx\le C\norm{\cR[\sfH_J]}^2\le C(1+\cE)$. Since $\cE\le C_7^2$, the assertions follow if $C_8$ is taken large depending on $C_7$.
\end{proof}

\subsection{Estimates of the fluid}\label{subsec:outfluid}
\begin{lemma}\label{lem:outfluid}
For every $C_8\ge1$ there are $\delta_7>0$ and $C_9\ge1$ (independent of $K_1$, $V$, $\eps_2$, $c$ and the solution) such that the following holds. Let $\delta_*\le\delta_7$, and suppose that all the assumptions of Proposition~\ref{prop:outside} other than those on $\delta_5$ and $\hat e$ hold. Suppose further that \eqref{eq:opw1} and \eqref{eq:opw2} hold with $C_6$ replaced by $C_8$, and that for all $V\le v_0\le c$, \eqref{eq:force0} and \eqref{eq:force1} hold with $\cD_c$ replaced by $\cD'_c$ and $C_2$ by $C_8$. Then \eqref{eq:oU} holds with $C_6$ replaced by $C_9$. Moreover, for all $V\le v_0\le c$,
\begin{equation}\label{eq:oForce}
\sum_{|J|\le N}\int_{\cD'_c}\omega_{v_0}\Bigl\{|\sfF_J|^2+|S\sfF_J|^2+v^{-2}\sum_\lambda|\Kc_\lambda\sfF_J|^2\Bigr\}dx\le C_9\,\hat e^8\delta_*^{-2}
\end{equation}
and for $|J|\le N-8$, $\xi\le\frac12$, we have $|\sfF_J|\le C_9\hat e^4u^{-6}v^{-2}$, and the components other than $(v,v)$ are at most $C_9\hat e^4u^{-5}v^{-3}$.
\end{lemma}
\begin{proof}
In this proof $C$ denotes constants which depend also on $C_8$. Take $V\le v_0\le c$ and set $\omega:=\omega_{v_0}$.

\emph{(1) The range away from the light cone.} We use Lemma~\ref{lem:fin} on $\cD'_c\cap\{\xi\ge\frac12\theta_{\rm f}\}$ with $t_1=\frac12V$. Assumption \ref{it:fina} follows from \eqref{eq:opw1} and \eqref{eq:force0} for the same reason as stated immediately after Lemma~\ref{lem:fin} (in $\xi\ge\frac12\theta_{\rm f}$, $u$, $v$ and $\tau^{-1}$ are comparable to one another up to constant factors). We check assumption \ref{it:finb}. For $t\ge\frac12V$, $\xi\ge\frac12\theta_{\rm f}$ we have $u\ge\frac14\theta_{\rm f}V>1$, so there are no points with $u=1$. At points where $\varpi\le2V$ or $t\le V$, we have $v\le2V$, and hence \eqref{eq:finstart} holds by Lemma~\ref{lem:layer}(iii) in \ref{it:O2} (since $\tau^{-1}\le v\le2V$, we have $\eps_2\le2\delta'(\tau^{-1})$). Hence \eqref{eq:Uinlow} and \eqref{eq:Uinhigh} hold in this range. From the former, the second formula of \eqref{eq:oU} follows.

\emph{(2) Low orders near the light cone.} We use Lemma~\ref{lem:foutlow} with $v_1=2V$. Its range $\{\xi\le\theta_{\rm f},\ v\ge V,\ \varpi\le c\}$ is contained in $\cD'_c$, because $t=\frac12(u+v)>\frac12V$. Assumption \ref{it:fouta} follows from \eqref{eq:opw1}, \eqref{eq:opw2} and Lemma~\ref{lem:Lbounds}(iii). Assumption \ref{it:foutb} follows from \ref{it:O1} on $u=1$, from \eqref{eq:Uinlow} of (1) in $\xi\ge\frac12\theta_{\rm f}$ (where, as in the proof of Proposition~\ref{prop:fluid}, the two definitions of $\bU$ are mapped into each other by a smooth transformation, and $\sfa$ is close to 1 and hence positive), and, in $v\le2V$, from Lemma~\ref{lem:layer}(iii) in \ref{it:O2}. Therefore $\sfa>0$ and \eqref{eq:Uoutlow} hold in this range. The part $v\le V$ is estimated in \ref{it:O2}, so together with (1) we obtain the first formula of \eqref{eq:oU}.

\emph{(3) The top order near the light cone.} We use Lemma~\ref{lem:fouthigh} in the same range. Assumption \ref{it:foutc} follows from \ref{it:O1} and \ref{it:O2}. Assumption \ref{it:foutd} follows from Lemma~\ref{lem:Lbounds}(ii), \eqref{eq:force0}, \eqref{eq:force1} and \eqref{eq:Uinhigh} of (1). Hence $\int_{\{\xi\le\theta_{\rm f},\,V\le v,\,\varpi\le c\}}\omega\,|\bU|_{(N)*}^2d^4\check x\le C$. In the part $v\le V$ we have $|\bU|_{(N)*}\le C$ by \ref{it:O2}, so by the estimate $\omega\le C\eps_2^{-2}$ preceding \eqref{eq:epsV} and by $d^4\check x=(uv)^{-4}dx$, the integral there is at most
\[
C\eps_2^{-2}\int_{\{t\ge V/2,\,v\le V\}}u^{-4}v^{-2}du\,dv\le C\eps_2^{-2}V^{-1}\le C.
\]

\emph{(4) The force of the fluid.} By \eqref{eq:opw1}, \eqref{eq:opw2}, \eqref{eq:oU} and (2), \eqref{eq:Flowhyp} holds on the whole of $\cD'_c$ with $k=N-8$. Hence the pointwise estimates follow from Lemma~\ref{lem:Fform}(ii). Since $\lfloor\frac N2\rfloor+2\le N-8$, Lemma~\ref{lem:Fform}(iv) can be used with $\cD=\cD'_c$. Its assumption \eqref{eq:Finthyp} follows, for the part $\xi\le\theta_{\rm f}$, from (3) and Lemma~\ref{lem:Lbounds}(ii), and, for the part $\xi>\theta_{\rm f}$, from \eqref{eq:Uinhigh} of (1) and the assumption \eqref{eq:hin} of Lemma~\ref{lem:fin}. Then \eqref{eq:Fhigh} is \eqref{eq:oForce}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:outside}}\label{subsec:outproof}
\begin{proof}
Let $\delta_6$, $C_7$, $C_8$ be the constants of Lemma~\ref{lem:outmetric}, let $\delta_7$, $C_9$ be the constants of Lemma~\ref{lem:outfluid} for this $C_8$, and set $\delta_5:=\min\{\delta_6,\delta_7\}$. Let $C_6\ge\max\{C_8,C_9\}$, and take it as large as needed below. Let $\mathcal I_2$ be the set of all $2V\le c'\le c$ for which the conditions \ref{it:O3} and \ref{it:O4} of Lemma~\ref{lem:outmetric} (with $c'$ in place of $c$) hold on $\cD'_{c'}$.

\emph{$2V\in\mathcal I_2$.} Condition \ref{it:O4} is the last assertion of Lemma~\ref{lem:outmetric} (it was shown in (2) of its proof from \ref{it:O1} and \ref{it:O2} alone). Since $v\le2V$ on $\cD'_{2V}$, \eqref{eq:Flowhyp} holds with $k=N+1$ by \ref{it:O2}. Hence, by Lemma~\ref{lem:Fform}(ii), for $|J|\le N+1$ we have $|\sfF_J|\le C\hat e^4u^{-6}v^{-2}$, and in $\xi\le\frac12$ the components other than $(v,v)$ are at most $C\hat e^4u^{-5}v^{-3}$. Since $\hat e^4\le\delta_*/C_6$, \eqref{eq:M2pt} holds if $C_6$ is large. Moreover, by \eqref{eq:XLie} and \eqref{eq:epsV}, the left-hand side of \eqref{eq:oM2} is at most $C\hat e^8\int\omega_{v_0}u^{-12}v^{-2}du\,dv\le C\hat e^8\le1$.

\emph{$\mathcal I_2$ is open in $[2V,c]$.} Let $c'\in\mathcal I_2$. By Lemma~\ref{lem:outmetric}, $\cN'(c')\le C_7$, and by Lemma~\ref{lem:outfluid} and $\hat e^4\le\delta_*/C_6$, if $C_6$ is large, then the two estimates in \ref{it:O3} hold with the right-hand sides multiplied by $\frac14$. Since $g$ and $q$ are smooth on $\cD'_c$ and $v_0$ ranges over the bounded closed interval $[V,c']$, the left-hand sides in \ref{it:O3} and \ref{it:O4} vary continuously in $c'$. Hence numbers slightly larger than $c'$ also belong to $\mathcal I_2$.

Since $\mathcal I_2$ is also closed in $[2V,c]$, it is equal to $[2V,c]$. Applying Lemmas~\ref{lem:outmetric} and~\ref{lem:outfluid} to $c$, we obtain the assertions.
\end{proof}

\subsection{The solution on the whole of $J^+(o_1)$}\label{subsec:globexist}
The metric and the fluid are $g$, $q$ of \eqref{eq:unit}, $C_0$ and $E=J^+(o_1)$ are those of Section~\ref{subsec:startcoord}, and $x$ is the set of functions of Lemma~\ref{lem:newx} (written $x'$ in the preceding section). The next proposition states that $x$ is a coordinate system which identifies the whole of $J^+(o_1)$ with $\{u\ge1\}\subset\R^4$.

\begin{proposition}\label{prop:globexist}
If $K_1$ is large and $\eps_0$ is small depending on $K_1$ and $r_0$, then there is a unique smooth embedding $\Psi:\{u\ge1\}\to M$ (smooth up to and including the vertex $(1,0,0,0)$ and the boundary of $\{u\ge1\}\subset\R^4$) satisfying
\[
\Psi(\{u=1\})=C_0,\qquad x\circ\Psi=\mathrm{id},\qquad\Psi(\{u\ge1\})=J^+(o_1).
\]
Moreover, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item For all $2V\le c<\infty$, $\Psi^*g$ and $\Psi^*q$ on $\cD'_c$ satisfy the assumptions and conclusions of Proposition~\ref{prop:outside}.
\item On the whole of $\{u\ge1\}$,
\begin{equation}\label{eq:globclose}
|g_{\alpha\beta}-\eta_{\alpha\beta}|\le C\delta_*,\qquad g^{-1}(d\varpi,d\varpi)\le-\tfrac1{16}\,\xi^{-1/2}
\end{equation}
and $t$ and $\varpi$ increase toward the future (since $\varpi$ is not differentiable at $\vec x=0$, $d\varpi$ there stands, as in Lemma~\ref{lem:psiext}, for its limits from all directions).
\item For every $a\in\{u\ge1\}$ there is a point $b$ with $u(b)=1$ and $v(b)\ge\frac12v(a)$ such that $\Psi(a)\in J^+(\Psi(b))$.
\end{enumerate}
\end{proposition}
\begin{proof}
We use the lemmas of Section~\ref{subsec:psiext} with $y=x$ and $c_*=\infty$. The order of the proof is the same as in the proof of Proposition~\ref{prop:existence}. In this proof, to distinguish them, we write $\mathring x$, $\mathring u,\mathring v,\mathring\xi$ for the coordinates of Section~\ref{sec:start} and the $u,v,\xi$ constructed from them. On $C_0$ we have $\mathring v=1+2R_{\rm b}(r)$.

\emph{(1) $x$ on $C_0$.} We check the condition \eqref{eq:ycond}. From $R_{\rm b}(r_{\rm c})=0$ and \eqref{eq:newx}, we have $x(o_1)=(1,0,0,0)$ and $x(C_0)\subset\{u=1\}$, and on $C_0$
\begin{equation}\label{eq:vring}
v=1+\lambda_V\,(\mathring v-1),\qquad|v-\mathring v|\le C\eps_2\mathring v.
\end{equation}
The part $\mathring v\le\frac72V$ of $C_0$ is contained in $\Psi_1(\cD_{4V})$, so by Lemma~\ref{lem:xprime}(ii), $x$ is one-to-one there, and the derivative of $x$ is invertible. On the part $\mathring v\ge\frac14V$, $\lambda_V=\lambda_\infty$ and $\Upsilon_V=\Upsilon_\infty$ are functions of $\omega$ alone, $\Upsilon_\infty$ is a diffeomorphism of the sphere (Lemma~\ref{lem:uniform}), and $R_{\rm b}'>0$; hence $x$ is one-to-one on this part of $C_0$. That the derivative of $x$ is invertible here follows from Lemma~\ref{lem:conecrude}(ii). At a point with $\mathring v<\frac14V$ and a point with $\mathring v>\frac72V$, the values of $v$ differ by \eqref{eq:vring}. Hence $x$ is one-to-one on the whole of $C_0$. Since $v\to\infty$ as $\mathring v\to\infty$, $x$ is an injective proper continuous map from $C_0$, which is homeomorphic to $\R^3$, to $\{u=1\}$, which is homeomorphic to $\R^3$, and by invariance of domain it is surjective.

\emph{(2) The part $v\le3V$.} By Lemma~\ref{lem:xprime}(ii), $x$ is a diffeomorphism from $\Psi_1(\cD_{4V})$ onto a set containing $\{u\ge1,\ v\le3V\}$. Let $\Theta$ be its inverse restricted to $\{u\ge1,\ v\le3V\}$. Then $\Theta$ maps $\{u=1,\ v\le3V\}$ into $C_0$. Indeed, let $u(a)=1$, $v(a)\le3V$; by (1) there is $p\in C_0$ with $x(p)=a$, and since $\mathring v(p)\le\frac72V$ by \eqref{eq:vring}, we have $p\in\Psi_1(\cD_{4V})$, that is, $\Theta(a)=p$.

We prove \eqref{eq:globclose} in this range. By Proposition~\ref{prop:existence}, in the coordinates $\mathring x$, the components of $g-\eta$ are at most $C\delta_*$, and $|g^{-1}(d\mathring u,d\mathring u)|\le C\mathring\xi\delta_*$ (\eqref{eq:pw1}, \eqref{eq:pw2}). By Lemma~\ref{lem:xprime}(i) and \eqref{eq:nullZ}, the first derivatives of $x-\mathring x$ are at most $C\eps_2$, and in $\mathring\xi\le\frac12$ the derivatives of $u-\mathring u$ in the directions $\pa_{\mathring v}$, $\mathring e_A$ along the light cone are at most $C\eps_2\mathring\xi$. Since $\eps_2\le\delta_*$, also in the coordinates $x$ the components of $g-\eta$ are at most $C\delta_*$, and $|g^{-1}(du,du)|\le C\xi\delta_*$ in $\xi\le\frac12$. Since $\varpi_u=\frac1{16}\xi^{-1/2}$, $1\le\varpi_v\le2$ and $\eta^{-1}(d\varpi,d\varpi)\le-\frac14\xi^{-1/2}$, if $\delta_*$ is small, then the second formula of \eqref{eq:globclose} holds, and $t$ and $\varpi$ increase toward the future. Therefore, for $32\le c\le3V$, the restriction of $\Theta$ to $\cD_c$ satisfies \eqref{eq:psicond} and the assumptions of Lemma~\ref{lem:psiext}.

In $\{\frac12V\le v\le3V\}$, \eqref{eq:wavegauge} and the estimates of conditions \ref{it:O1} and \ref{it:O2} hold for $\Theta^*g$, $\Theta^*q$. Here \eqref{eq:wavegauge} follows from $\Box_gx=0$ in $v\ge\frac25V$ (Lemma~\ref{lem:xprime}(ii)), \ref{it:O1} from Lemma~\ref{lem:conevalues}, and \ref{it:O2} from Lemma~\ref{lem:layer} and Corollary~\ref{cor:layer}.

\emph{(3) Estimates uniform in $c$.} Let $\mathcal I_1$ be the set of all $c\ge3V$ for which there is a smooth embedding $\Psi_c:\cD_c\to M$ satisfying \eqref{eq:psicond} with $y=x$. Since $\cD_{3V}\subset\{v\le3V\}$, we have $3V\in\mathcal I_1$ by (2).

Let $c\in\mathcal I_1$. By Lemma~\ref{lem:psiext}(iii), $\Psi_c$ is equal to $\Theta$ on $\cD_{3V}$. Since $v\le\varpi\le\frac98v$, $\cD_{3V}$ contains $\{u\ge1,\ v\le2V\}$, and hence also the part $t\le\frac12V$ of $\cD_c$. Hence $\Psi_c^*g$ and $\Psi_c^*q$ on $\cD'_c$ satisfy \ref{it:O2} by (2), and \ref{it:O1} by Lemma~\ref{lem:conevalues}. Since the support of $\mathsf f'$ in \eqref{eq:newx} is contained in $\{v\le\frac25V\}$, we have $\Box_gx=0$ on $\cD'_c$, and \eqref{eq:wavegauge} also holds. We have $\hat e^4=e_0^4K_1^{-6}$ and $\delta_*\ge K_1^{-1/2}$, so $\delta_*\le\delta_5$ and $\hat e^4\le\delta_*/C_6$ if $K_1$ is large, and $\eps_2\le(\frac18\theta_{\rm f})^{\mathsf a'}\delta_*$ if $\eps_0$ is small. Therefore Proposition~\ref{prop:outside} applies, and its constants do not depend on $c$. In particular, on $\cD'_c$ we have $|\sfH|\le C\delta_*$, and $|\sfH^{uu}|\le C\xi\delta_*$ in $\xi\le\frac12$, so \eqref{eq:globclose} holds by the same computation as in (2). Combined with (2), \eqref{eq:globclose} holds on the whole of $\cD_c$ with constants independent of $c$. Hence $\Psi_c$ satisfies the assumptions of Lemma~\ref{lem:psiext}.

\emph{(4) Proof that $\mathcal I_1=[3V,\infty)$.} If $c\in\mathcal I_1$, then by Lemma~\ref{lem:psiext}(iv), numbers $c'>c$ close to $c$ also belong to $\mathcal I_1$. Next, let $c_j\in\mathcal I_1$ increase and converge to $c<\infty$. By Lemma~\ref{lem:psiext}(iii), the maps $\Psi_{c_j}$ define a single map on $\{u\ge1,\ \varpi<c\}$. We check that it satisfies the assumptions of Lemma~\ref{lem:psiclose}. In $t\le\frac12V$ this map is equal to $\Theta$, which is a smooth map on a compact set. In $t\ge\frac12V$ the constants in the estimates of (3) do not depend on $c_j$ and the range is bounded, so by \eqref{eq:opw1}, \eqref{eq:Zgain} and \eqref{eq:oU}, the derivatives of order at most 8 of the components of $g$ and of $\bU$ are bounded. Since $f=|\det g|^{-1/4}(uv)^{-1}\hat e\,e^\varsigma$ and $q=\frac2{\sqrt3}f^2\mathsf u$, $f$ is at least a positive constant, and, as in the proof of Proposition~\ref{prop:existence}, the derivatives of order at most 8 of the components of $q$ are also bounded (near the light cone, $\sfa>0$ holds by \ref{it:O2} and the proof of Lemma~\ref{lem:outfluid}). This is \ref{it:psi1}. Since $\Box_gx^\mu$ is zero in $v\ge\frac25V$ and is a smooth function on a compact set in $v\le\frac25V$, \ref{it:psi2} holds. Condition \ref{it:psi3} follows from \eqref{eq:globclose}. Therefore $c\in\mathcal I_1$.

Since $\mathcal I_1$ is open and also closed in $[3V,\infty)$, it is equal to $[3V,\infty)$. By Lemma~\ref{lem:psiext}(iii), the maps $\Psi_c$ define a single map $\Psi:\{u\ge1\}\to M$, and since $x\circ\Psi=\mathrm{id}$, $\Psi$ is a smooth embedding. We have $\Psi(\{u=1\})\subset C_0$, and by (1), $x$ maps $C_0$ one-to-one onto $\{u=1\}$; hence $\Psi(\{u=1\})=C_0$. The uniqueness of $\Psi$ also follows from Lemma~\ref{lem:psiext}(iii). Statement (ii) was shown in (3). Statement (i) was shown in (3) for $c\ge3V$, and for $2V\le c\le3V$ the assumptions hold by (2), so it follows from Proposition~\ref{prop:outside}.

\emph{(5) Proof of (iii).} Set $\eps:=C_\flat\delta_*$ and $W:=\pa_u+\eps\pa_v$. If the constant $C_\flat$ is large depending on the constants in \eqref{eq:globclose}, then
\[
g(W,W)=g_{uu}+2\eps g_{uv}+\eps^2g_{vv}\le C\delta_*-\eps+C\eps\delta_*+C\eps^2\delta_*<0
\]
so $W$ is a future-directed timelike vector. From $a$, keeping $\omega$ constant (if $a$ is a point with $r=0$, we choose $\omega$ arbitrarily), we proceed in the direction of $-W$ to the point $b$ where $u=1$. Since $r=\frac12(v-u)$ increases along this segment, the segment is contained in $\{u\ge1\}$. Hence $\Psi(a)\in J^+(\Psi(b))$, and $v(b)=v(a)-\eps\,(u(a)-1)\ge(1-\eps)v(a)\ge\frac12v(a)$.

\emph{(6) The image is equal to $J^+(o_1)$.} We have $\Psi(\{u\ge1\})\subset E=J^+(o_1)$. By Lemma~\ref{lem:psiext}(ii), $\Psi(\{u\ge1\})$ is an open subset of $E$, and $E$ is connected, so it suffices to show that $\Psi(\{u\ge1\})$ is a closed subset of $E$. Let $a_k\in\{u\ge1\}$ and $\Psi(a_k)\to p\in E$. If $t(a_k)$ is bounded, then $a_k$ has a convergent subsequence, and $p\in\Psi(\{u\ge1\})$. Suppose otherwise, and pass to a subsequence with $t(a_k)\to\infty$. Let $b_k$ be the point of (iii) for $a_k$; then $v(b_k)\to\infty$. Take $p^+\in I^+(p)$. For large $k$ we have $\Psi(a_k)\in J^-(p^+)$, so $\Psi(b_k)$ belongs to the compact set $J^+(\Sigma)\cap J^-(p^+)$, and has a convergent subsequence. However, $\Psi(b_k)$ is a point of $C_0$ at which $r$ tends to infinity, so for large $k$ it belongs to $\iota(\cR_\sharp)$. This contradicts Lemma~\ref{lem:farclosed}.
\end{proof}

\subsection{Causal curves in $J^+(o_1)$}\label{subsec:globgeo}
In what follows we identify $\{u\ge1\}$ with $J^+(o_1)$ by means of $\Psi$.

\begin{lemma}\label{lem:globgeo}
\begin{enumerate}[label=(\roman*),nosep]
\item On the part $t\ge\frac12V$ of a future-directed causal curve in $J^+(o_1)$, $\log u$ does not decrease by more than $C\eps_2$. That is, for a point $p_1$ on this part and a later point $p_2$, $\log u(p_2)\ge\log u(p_1)-C\eps_2$.
\item Let $\gamma$ be a future-inextendible causal geodesic which enters $J^+(o_1)$, let $\lambda$ be an affine parameter, and let $\dot\gamma=d\gamma/d\lambda$ be the future-directed tangent vector. Set $\mathsf e:=-g(\dot\gamma,\pa_t)$. After entering $J^+(o_1)$, $\gamma$ remains in $J^+(o_1)$, and $t\to\infty$ along it. On the part $t\ge\frac12V$, we have $\mathsf e>0$, $C^{-1}\mathsf e\le\frac{dt}{d\lambda}\le C\mathsf e$ and, for almost every $\lambda$, $\frac{du}{d\lambda}\le C\mathsf e$, and the variation of $\log\mathsf e$ is at most $C\eps_2$. Here $C$ does not depend on $\gamma$. In particular, $\gamma$ is future complete.
\end{enumerate}
\end{lemma}
\begin{proof}
We work in $t\ge\frac12V$.

\emph{(1) The derivative of the metric with respect to $t$.} Let $G_{\alpha\beta}$ be the inverse matrix of $G^{\alpha\beta}$; then $|\det g|=|\det G^{\alpha\beta}|$ and $g_{\alpha\beta}=|\det g|^{1/2}G_{\alpha\beta}$, and therefore
\begin{equation}\label{eq:dtg}
\pa_tg_{\mu\nu}=|\det g|^{1/2}\Bigl\{-G_{\mu\alpha}G_{\nu\beta}\,\pa_t\sfH^{\alpha\beta}+\tfrac12G_{\mu\nu}\,G_{\alpha\beta}\,\pa_t\sfH^{\alpha\beta}\Bigr\}.
\end{equation}
Let $\xi\le\frac12$, and consider the components with respect to the frame $\pa_u,\pa_v,e_A$. By \eqref{eq:opw1} and \eqref{eq:opw2}, $|\sfH|\le C\delta'(v)$ and $|\sfH^{uu}|+|\sfH^{uA}|\le C\xi\delta'(v)$, so the components of $g-\eta$ are at most $C\delta'(v)$, and $|G_{vv}|+|G_{vA}|$ and $|g_{vv}|+|g_{vA}|$ are at most $C\xi\delta'(v)$ (the terms of $G_{vv}$ and $G_{vA}$ which are linear in $\sfH$ are constant multiples of $\sfH^{uu}$ and $\sfH^{uA}$, respectively, and the terms of second and higher order also contain $\sfH^{uu}$ or $\sfH^{uA}$ as a factor). By \eqref{eq:gaugeframe}, $|(\pa_t\sfH)^{uu}|+|(\pa_t\sfH)^{uA}|\le C|\bar\pa\sfH|\le C\delta'(v)v^{-1}$; since $|\pa_t\sfH|\le C\delta'(v)(uv)^{-1/2}$ and $\xi(uv)^{-1/2}\le v^{-1}$, we obtain from \eqref{eq:dtg}
\begin{equation}\label{eq:dtgcomp}
|(\pa_tg)_{vv}|+\sum_A|(\pa_tg)_{vA}|\le C\frac{\delta'(v)}v,\qquad|\pa_tg|\le C\frac{\delta'(v)}{(uv)^{1/2}}.
\end{equation}
In $\xi\ge\frac12$ we have $|\pa_tg|\le C\delta'(v)v^{-1}$.

\emph{(2) The components of causal vectors.} Take a future-directed causal vector $w=w^u\pa_u+w^v\pa_v+w^Ae_A$ and set $\mathsf e(w):=-g(w,\pa_t)$. Since $|g-\eta|\le C\delta_*$, $\mathsf e(w)$ is positive, and $w^t=\frac12(w^u+w^v)$, $|w|$ and $\mathsf e(w)$ are comparable to one another up to constant factors. In $\xi\le\frac12$, writing $g(w,w)\le0$ in frame components, we have
\begin{equation}\label{eq:shell}
\sum_A|w^A|^2\le w^uw^v+C\xi\delta'\mathsf e(w)^2+C\delta'\Bigl(|w^u|\,\mathsf e(w)+\sum_A|w^A|^2\Bigr).
\end{equation}
If $w^u<0$, then $w^v\ge2w^t$, so $|w^u|\le C\xi\delta'\mathsf e(w)$ by \eqref{eq:shell}. Therefore we always have
\begin{equation}\label{eq:shell2}
w^u\ge-C\xi\delta'\mathsf e(w),\qquad|w^u|\le w^u+C\xi\delta'\mathsf e(w),\qquad\sum_A|w^A|^2\le C\bigl\{|w^u|\,\mathsf e(w)+\xi\delta'\mathsf e(w)^2\bigr\}.
\end{equation}
The first two formulas hold also in $\xi\ge\frac12$. Indeed, $\eta(w,w)\le C\delta'|w|^2$ by $g(w,w)\le0$, so if $w^u<0$, then $|w^u|\,w^v\le C\delta'|w|^2$ and $w^v\ge2w^t$.

\emph{(3) Proof of (i).} We take $t$ as the parameter of the curve. The function $u$ is not differentiable at $r=0$, but it is Lipschitz continuous, so it suffices to estimate the derivative almost everywhere. By \eqref{eq:shell2}, $\frac{d\log u}{dt}\ge-C\delta'(v)v^{-1}$. Since $t\le v$ and $\delta'$ is a decreasing function, (i) follows from $\int_{V/2}^\infty\delta'(t)\frac{dt}t\le C\eps_2$.

\emph{(4) Proof of (ii).} A curve which has entered $J^+(o_1)$ remains in $J^+(o_1)$ thereafter. The function $t$ increases toward the future, and $\{u\ge1,\ t\le T_1\}$ is compact for every $T_1$. Since $M$ is globally hyperbolic, a future-inextendible causal curve cannot remain in a compact set \cite[Section 6.4]{HawkingEllis}. Hence $t\to\infty$.

We estimate the variation of $\log\mathsf e$. From the geodesic equation, $\frac{d\mathsf e}{d\lambda}=-\frac12(\pa_tg_{\mu\nu})\dot\gamma^\mu\dot\gamma^\nu$. Using \eqref{eq:dtgcomp} and \eqref{eq:shell2} with $w=\dot\gamma$,
\begin{equation}\label{eq:dedl}
\Bigl|\frac{d\mathsf e}{d\lambda}\Bigr|\le C\frac{\delta'}v\,\mathsf e^2+C\frac{\delta'}{(uv)^{1/2}}\Bigl(|\dot\gamma^u|\,\mathsf e+\sum_A|\dot\gamma^A|^2\Bigr)\le C\frac{\delta'}v\,\mathsf e^2+C\frac{\delta'}{(uv)^{1/2}}\,|\dot\gamma^u|\,\mathsf e
\end{equation}
(on the part $\xi\ge\frac12$, since $|\pa_tg|\le C\delta'(v)v^{-1}$, the first term on the right-hand side alone suffices as a bound). The first term is at most $C\delta'(t)t^{-1}\frac{dt}{d\lambda}\,\mathsf e$ by $\mathsf e\le C\frac{dt}{d\lambda}$ and $v\ge t$, and can be integrated after division by $\mathsf e$. In the second term, all we know is that the size of $|\dot\gamma^u|$ is essentially $\frac{du}{d\lambda}$, and the coefficient decays only at the rate $\delta'v^{-1/2}$ in $v$. We therefore rewrite it in terms of the derivative of a function of $u$ along the geodesic, integrate by parts, and use that the coefficient decreases with $t$. Set $F(t):=\delta'(t)\,t^{-1/2}$; then $\delta'(v)v^{-1/2}\le F(t)$. From the second formula of \eqref{eq:shell2} and $F(t)\,u^{-1/2}\xi\le\delta'(t)t^{-1}$, we get
\[
\Bigl|\frac{d\log\mathsf e}{d\lambda}\Bigr|\le C\frac{\delta'(t)}t\,\frac{dt}{d\lambda}+C\,F(t)\,\frac{d(u^{1/2})}{d\lambda}.
\]
On the part $\xi\ge\frac12$ the second term on the right-hand side may be negative, but by the first formula of \eqref{eq:shell2} it is at least $-C\delta'(t)t^{-1}\frac{dt}{d\lambda}$, so the inequality holds there as well if the constant in the first term is enlarged. The function $F$ is decreasing, and $|F'|\le CF/t$. Since $u\le t$, integrating the second term by parts in $\lambda$ gives
\[
\int F\,\frac{d(u^{1/2})}{d\lambda}\,d\lambda\le\sup\bigl(F\,u^{1/2}\bigr)+C\int\frac Ft\,u^{1/2}\,\frac{dt}{d\lambda}\,d\lambda\le C\eps_2+C\int_{V/2}^\infty\delta'(t)\,\frac{dt}t\le C\eps_2.
\]
Hence the variation of $\log\mathsf e$ is at most $C\eps_2$. Since $\frac{dt}{d\lambda}\le C\mathsf e$ is bounded and $t\to\infty$, we have $\lambda\to\infty$, and $\gamma$ is future complete. Finally, $\frac{du}{d\lambda}\le|\dot\gamma^u|\le C\mathsf e$.
\end{proof}

\subsection{Decomposition of the whole of $J^+(\Sigma)$}\label{subsec:globdecomp}
From here to the end of this section, $C$ denotes constants which may depend, besides $N$, $\mathsf a'$ and $\theta_{\rm f}$, on the numbers $K_1,\theta,r_0,R_4,R_\sharp$ of Section~\ref{subsec:constorder}, but not on $\sd'$ or on the numbers introduced below. We cover the part of $J^+(\Sigma)$ which does not lie in $J^+(o_1)$ by means of Lemma~\ref{lem:fardecomp}. Here $\cA_1$, $\cA_2$, $\cA_3$, $\cA_4$ are the ranges defined in Section~\ref{subsec:fardecomp}. When $\hat\cc(\sd')<0$, the upper bound of the labels, in the unit $K_1\ell$, is $u_{\rm e}=\frac54$, and $\sfd_{\rm e}=3-u_{\rm e}=\frac74$.

\begin{lemma}\label{lem:globdecomp}
If $\eps_0$ is small, then
\[
J^+(\Sigma)=\cA_1\cup\iota(\cA_2)\cup\iota(\cA_3)\cup\iota(\cA_4)\cup\cE\cup J^+(o_1)
\]
and $\cA_1$, $\iota(\cA_2)$, $\iota(\cA_3)$ are compact.
\end{lemma}
\begin{proof}
The right-hand side is contained in $J^+(\Sigma)$. We use Lemma~\ref{lem:fardecomp} with $\cF=J^+(o_1)$ and $c_{\rm e}=\frac1{14}$. We check its assumptions. Assumption \ref{it:F1} is clear, and since $\hat\cc(\sd')<0$, there is no condition in \ref{it:F3}. We prove \ref{it:F2}. Since $(1+c_{\rm e})\,\sfd_{\rm e}=\frac{15}8$, it suffices to show that $\iota(p)\in J^+(o_1)$ for every point $p$ of one of $\cA_2$, $\cA_3$, $\cA_4$ with $u(p)\ge\frac98$.
\begin{itemize}[nosep]
\item The case $p\in\cA_3$. The point $\iota(p)$ belongs to the set $\cZ$ of Lemma~\ref{lem:nearpast}, and its coordinates there satisfy $X\le\log r_0+2$, $u\ge\frac98$. Since $o_1=\iota_{\cX}(\mathfrak c(1))$, we have $\iota(p)\in J^+(o_1)$ by Lemma~\ref{lem:nearpast}(iv) (with $u_0=1$).
\item The case $p\in\cA_2$. The map $\iota$ of Lemma~\ref{lem:startregion} is the restriction of $\iota_{\cX}$ of Lemma~\ref{lem:embed}. As shown in (2) of Section~\ref{subsec:start2}, the difference between the label $u$ of the light cone at $\iota(p)$ and the label $u(p)$ in $\cU[z_0]$ is at most $\frac1{16}$ if $\eps_0$ is small, and similarly for the value of $r$. On $\cA_2$ we have $r\le\frac13r_0$ in the unit of length of $M$ (Lemma~\ref{lem:startregion}), so $\iota(p)\in\cZ$, and its coordinates there satisfy $X\le\log r_0+2$, $u>1$. Hence $\iota(p)\in J^+(o_1)$ for the same reason as in the preceding case.
\item The case $p\in\cA_4$. If $X(p)\le\log r_0+2$, then $p\in\cA_3$ (Proposition~\ref{prop:rect}(iii)). If $X(p)>\log r_0+2$, follow the outgoing ray through $p$ into the past up to the point where $X=\log r_0+2$; then $u$ does not change, and the point reached belongs to $\cA_3$. Hence in either case $\iota(p)\in J^+(o_1)$.\qedhere
\end{itemize}
\end{proof}

\subsection{Proof of (i) and (ii) of Theorem~\ref{thm:global}}\label{subsec:globproof}
\begin{proof}[Proof of Theorem~\ref{thm:global}(i)]
We prove this on each part in Lemma~\ref{lem:globdecomp}. On the compact parts $\cA_1$, $\iota(\cA_2)$, $\iota(\cA_3)$, both the density and the curvature are bounded. On $\iota(\cA_4)\cup\cE$ this follows from Lemma~\ref{lem:farbounded}. On $J^+(o_1)$ we use the coordinates $x$ of Proposition~\ref{prop:globexist}. The set $\{u\ge1,\ t\le\frac12V\}$ is compact. Let $t\ge\frac12V$. By \eqref{eq:hatg} and \eqref{eq:vsig},
\[
4\pi\rho=f^4,\qquad f=|\det g|^{-1/4}(uv)^{-1}\hat e\,e^\varsigma
\]
and $\varsigma$ is bounded by \eqref{eq:oU}, so the density is bounded. From \eqref{eq:opw1} and \eqref{eq:Zgain},
\[
|\pa\sfH|\le C\delta'(uv)^{-1/2},\qquad|\pa\pa\sfH|\le\frac Cu\sum_{|J|\le1}|\pa\sfH_J|\le C\delta'(uv)^{-1/2}
\]
and the components of the metric and of its inverse are smooth functions of $\sfH$; hence the components of the curvature tensor in the coordinates $x$ are bounded. The scalar quantities are polynomials in the components of the curvature tensor and of the inverse metric, and are therefore bounded.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:global}(ii)]
Let $\gamma$ be a future-inextendible causal geodesic in $J^+(\Sigma)$. If $\gamma$ enters $J^+(o_1)$, then $\gamma$ is future complete by Lemma~\ref{lem:globgeo}(ii). Suppose that it does not. Since $M$ is globally hyperbolic, $\gamma$ eventually leaves the compact set $\cA_1\cup\iota(\cA_2)\cup\iota(\cA_3)$ for good \cite[Section 6.4]{HawkingEllis}, and from then on it is contained in $\iota(\cA_4)\cup\cE$ by Lemma~\ref{lem:globdecomp}. Hence $\gamma$ is future complete by Lemma~\ref{lem:fargeo}(ii).
\end{proof}

\begin{corollary}\label{cor:notrapped}
Under the assumptions of Theorem~\ref{thm:global}, there is no closed trapped surface in $J^+(\Sigma)$. The same holds if the condition on the expansions in the two directions is weakened from negative to at most 0.
\end{corollary}
\begin{proof}
The Cauchy hypersurface $\Sigma$ of $M$ is noncompact, and $\Ric(k,k)\ge0$ for null vectors $k$. If there were a closed trapped surface in $J^+(\Sigma)$, then by the proof of Penrose's singularity theorem \cite[Section 8.2]{HawkingEllis}, some of the future-directed, future-inextendible null geodesics emanating from that surface would not be future complete. This contradicts Theorem~\ref{thm:global}(ii).

The same theorem holds when the expansions are at most 0. The condition on the expansions is used in the proof of this theorem only to show that every future-directed null geodesic orthogonal to the surface, if it is future complete, has a point conjugate to the surface within a certain fixed affine length. Since the density is positive everywhere, $\Ric(k,k)>0$ for null vectors $k\ne0$. Therefore, by the Raychaudhuri equation, an expansion which is at most 0 on the surface becomes negative a short way along the geodesics, uniformly over the points of the surface, and the conclusion on conjugate points is unchanged.
\end{proof}

\subsection{Completeness of future null infinity}\label{subsec:scrifut}
In this subsection we prove Theorem~\ref{thm:global}(iii). Let $\cB_0\subset\Sigma$ be a domain whose closure $\bar\cB_0$ is compact. By Theorem~\ref{thm:global}(ii), the generators of $\pa J^+(\cB_0)$ are all future complete, so $\cB_0$ satisfies the condition of Definition~\ref{I:def:scri}. Take $\Lambda>0$. For $L>0$ we set
\[
\cB:=\{|x|<L\}\subset\Sigma,\qquad S_L:=\pa\cB=\{|x|=L\}\subset\Sigma
\]
and show that if $L$ is large depending on $\cB_0$ and $\Lambda$, then this $\cB$ has the property stated in the definition.

The idea is as follows. The set $H^+(\cB)$ is part of the ingoing null hypersurface emanating from $S_L$. If $L$ is large, this hypersurface passes through the far region and continues up to places in $J^+(o_1)$ where $u$ is large (Lemmas~\ref{lem:YL} and~\ref{lem:HBgen}). On the other hand, inside $J^+(o_1)$, $\pa J^+(\cB_0)$ lies only where $u$ is smaller than a number determined by $\cB_0$ alone (Lemma~\ref{lem:late}). Once we know that along the generators of $H^+(\cB)$, $u$ does not increase faster than a certain fixed rate per unit affine length (Lemma~\ref{lem:dudl}), the length after their intersection with $\pa J^+(\cB_0)$ can be made arbitrarily large.

We keep $K_1\ell$ as the unit of length (changing the unit only multiplies affine lengths by a constant). Also $u_3$ and $\sfd_0$ denote the quantities divided by $K_1\ell$. We fix $\sd'$ and $\cB_0$, and denote by $C'$ constants depending on $\sd'$ and $\cB_0$ which depend neither on $L$ nor on the number $u_*$ appearing below.

\begin{lemma}\label{lem:late}
\begin{enumerate}[label=(\roman*),nosep]
\item For every $p\in J^+(\Sigma)$, we have $p\in I^-(\Psi(\mathsf T,0))$ if $\mathsf T$ is large.
\item There is a number $u_{**}\ge2V$ such that $\Psi(\{u\ge u_{**}\})\subset I^+(\cB_0)$. Consequently, $\pa J^+(\cB_0)\cap J^+(o_1)\subset\Psi(\{u<u_{**}\})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) First let $p=\Psi(a)\in J^+(o_1)$. Let $a=(t,\vec x)$, take $\mathsf T>t+2|\vec x|$, and take the segment joining $a$ and $(\mathsf T,0)$. By \eqref{eq:globclose}, it is a future-directed timelike curve. Since $t-|\vec x|$ is, on the segment, at least the smaller of its values at the two ends, the segment is contained in $\{u\ge1\}$. Hence the assertion holds.

Let $p\notin J^+(o_1)$. If we show that $J^+(p)$ contains a point of $J^+(o_1)$, we are reduced to the preceding case. Take a future-inextendible timelike geodesic $\gamma$ emanating from $p$. Suppose that $\gamma$ does not enter $J^+(o_1)$; then, as we saw in the proof of Theorem~\ref{thm:global}(ii), $\gamma$ is eventually contained in $\iota(\cA_4)\cup\cE$, and $r\to\infty$ along it (Lemma~\ref{lem:fargeo}(i)). Take a point $p'$ of $\gamma$ such that $r(p')$ is large, and follow an ingoing null curve from $p'$ into the future.

When $p'\in\cE$, we take the ingoing radial null geodesic. The solution on $\cE$ is equal to a part of the development of $\sd_{\rm r}$. By Lemma~\ref{lem:bounds}(iv) and~(v), this null geodesic emanates from a point of $\Sigma$ whose radius is at least $R(p')$; letting $b$ be that radius, we have $R\ge be^{-C}$ along it, and in the development of $\sd_{\rm r}$ it continues until $t\to0$. On the other hand, on $\cE$, $t$ is at most a certain number smaller than 0 (Lemma~\ref{lem:bounds}(iii)). Hence the null geodesic leaves $\cE$ through a point where $u=2u_3$. Since $r$ is large there, that point belongs to $\iota(\cR_\sharp)$. From a point of $\iota(\cR_\sharp)$ we take the integral curve of $n$. We have $n(u)=1$, $n(\log r)=U/r$, and $|U|/r$ is bounded by Proposition~\ref{prop:rect}(ii); hence $r$ remains large, and the curve reaches a point where $u=1$, that is, a point of $C_0$. This is a point of $J^+(o_1)$.

(ii) Since $(\mathsf T,0)$ traces a timelike curve, $I^-(\Psi(\mathsf T,0))$ is an open set which grows with $\mathsf T$. By (i) and the compactness of $\bar\cB_0$, there is $\mathsf T_0\ge1$ such that $\bar\cB_0\subset I^-(\Psi(\mathsf T_0,0))$. Set $u_{**}:=\max\{4\mathsf T_0,2V\}$. We show that
\begin{equation}\label{eq:ustar}
\Psi(\{u\ge u_{**}\})\subset I^+(\Psi(\mathsf T_0,0))\subset I^+(\cB_0).
\end{equation}
Let $u(a)\ge u_{**}$. If $\xi(a)<\frac12$, then from $a$ we follow into the past, until $\xi=\frac12$, the integral curve of the vector field
\begin{equation}\label{eq:Wfield}
W:=\pa_v+C_{10}\,\xi\,\delta'(v)\,\pa_u.
\end{equation}
As we saw in (1) of the proof of Lemma~\ref{lem:globgeo}, $g(\pa_v,\pa_v)\le C\xi\delta'(v)$ and $g(\pa_u,\pa_v)$ is close to $-\frac12$, so if the constant $C_{10}$ is taken large, then $W$ is a future-directed timelike vector. Since $W(\log u)=C_{10}\,\delta'(v)\,v^{-1}$, $u$ does not become smaller than $(1-C\eps_2)$ times its initial value, and $u\ge\frac34u_{**}$. Let $b=(t(b),\vec b)$ be the point reached (if $\xi(a)\ge\frac12$, then $a$ itself). Then $|\vec b|=\frac12(v(b)-u(b))\le\frac12u(b)$, and $\mathsf T_0\le\frac13u(b)$, so
\[
t(b)-\mathsf T_0\ge u(b)-\mathsf T_0\ge\tfrac23u(b)\ge\tfrac43|\vec b|.
\]
Hence the segment joining $(\mathsf T_0,0)$ and $b$ is, for the same reason as in (i), a future-directed timelike curve contained in $\{u\ge1\}$. This proves \eqref{eq:ustar}. Since $\pa J^+(\cB_0)$ does not intersect the open set $I^+(\cB_0)$, the last assertion follows.
\end{proof}

In the next lemma we use the coordinates $(u,r,\omega)$ of Section~\ref{sec:far} before entering $J^+(o_1)$, and after entering it the $(u,v,\omega)$ constructed from the coordinates $x$. On $C_0$, both functions $u$ are equal to 1.

\begin{lemma}[The ingoing null hypersurface from $S_L$]\label{lem:YL}
Let $u_*\ge2V$. If $L$ is large depending on $u_*$, then the ingoing null geodesics orthogonal to $S_L$ extend up to where $u=2u_*$, and their portions up to there form a smooth null hypersurface $\underline{\mathcal C}_L$. The hypersurface $\underline{\mathcal C}_L$ has the following form.
\begin{enumerate}[label=(\alph*),nosep]
\item In $\cE$, it is the hypersurface formed by the ingoing radial null geodesics emanating from $S_L$.
\item On the part $3u_3\le u\le1$ of $\iota(\cR_\sharp)$, it is a graph $r=e^{\psi(u,\omega)}$. For $u\le2u_3$, $\psi$ does not depend on $\omega$.
\item On $\{1\le u\le2u_*\}$, it is a graph $v=e^{\psi'(u,\omega)}$.
\end{enumerate}
On $\underline{\mathcal C}_L$, the values of $r$ in (a) and (b) and of $v$ in (c) are at least $L/C'$, and the derivatives on the sphere satisfy $|\nabla\!\!\!\!/\psi|\le C\hat\eps+C'L^{-1}$ and $|\nabla\!\!\!\!/\psi'|\le C\eps_2+C'u_*L^{-1}$.
\end{lemma}
\begin{proof}
\emph{(1) $\cE$ and the part $u\le1$ of $\iota(\cR_\sharp)$.} If $L$ is large, then $S_L\subset\cE$. In $\cE$ the solution is spherically symmetric, and by Lemma~\ref{lem:bounds}(iv), $R\ge Le^{-C}$ along the ingoing null geodesics from $S_L$. Hence, in $3u_3\le u\le2u_3$, $\underline{\mathcal C}_L$ is a graph on which $r$ is a function of $u$ alone.

We extend it beyond $u=3u_3$. On $\iota(\cR_\sharp)$, set $F:=\log r-\psi(u,\omega)$. From $g^{-1}=-l\otimes n-n\otimes l+m\otimes\bar m+\bar m\otimes m$ and $r\,l(F)=1$, the condition that $\{F=0\}$ be null is the same as $r\,n(F)=|r\,m(F)|^2$. Written by means of \eqref{II:eq:frame}, this reads
\begin{equation}\label{eq:HJ1}
\pa_u\psi=\frac1r\Bigl\{U-(\bar p_1\eth+p_1\bar\eth)\psi-\bigl|p_0-(p_+\eth+p_-\bar\eth)\psi\bigr|^2\Bigr\},\qquad r=e^\psi.
\end{equation}
This is a first-order partial differential equation $\pa_u\psi=\cH(u,\psi,\omega,\nabla\!\!\!\!/\psi)$. By Proposition~\ref{prop:rect}(ii), when $|\nabla\!\!\!\!/\psi|\le1$, $\cH$ and its derivatives of order at most 2 with respect to $(\psi,\omega,\nabla\!\!\!\!/\psi)$ are at most
\[
k(u):=C\hat\eps\,\sfd^{\alpha-1}+C'e^{-\psi}
\]
(in the terms carrying $\hat\eps$, $\sfd$ and $du$ are measured in the unit of length of $M$). Since $\sfd^{\alpha-1}$ is integrable in the range $3u_3\le u\le1$, we have $\int k\,du\le C\hat\eps+C'L^{-1}$ as long as $e^{-\psi}\le C'L^{-1}$. The right-hand sides of the characteristic equations
\[
\dot\omega=-\cH_{\nabla\!\!\!\!/\psi},\qquad(\nabla\!\!\!\!/\psi)\dot{\ }=\cH_\omega+\cH_\psi\nabla\!\!\!\!/\psi,\qquad\dot\psi=\cH-\cH_{\nabla\!\!\!\!/\psi}\cdot\nabla\!\!\!\!/\psi
\]
and their first derivatives are at most $Ck(u)$. Hence, for the characteristics starting from $\nabla\!\!\!\!/\psi=0$, $\psi=$ const., the correspondence between the initial and the later values of $\omega$ is a diffeomorphism of the sphere which is within $C\int k\,du$ of the identity map in the $C^1$ sense, and the derivative of $\nabla\!\!\!\!/\psi$ with respect to the initial value of $\omega$ is also at most $C\int k\,du$. Therefore a smooth solution $\psi$ exists up to $u\le1$, and the variation of $\psi$ and the derivatives of $\psi$ on the sphere of order 1 and 2 are at most $C\hat\eps+C'L^{-1}$.

\emph{(2) Passing through $C_0$.} On the part of $C_0$ where $v$ is large, $x=(1,0)+R_{\rm b}(r)\lambda_\infty(\omega)(1,\Upsilon_\infty(\omega))$ (\eqref{eq:newx}). Hence the intersection of $\underline{\mathcal C}_L$ with $C_0$ can be written in the coordinates $x$ as $v=e^{\psi'(1,\cdot)}$,
\[
\psi'\bigl(1,\Upsilon_\infty(\omega)\bigr)=\log\bigl\{1+2R_{\rm b}(e^{\psi(1,\omega)})\,\lambda_\infty(\omega)\bigr\}.
\]
By Lemma~\ref{lem:uniform}, $|\nabla\!\!\!\!/\psi'(1,\cdot)|\le C\eps_2+C'L^{-1}$. Moreover, by Lemma~\ref{lem:bgflat}(iii), the derivatives of order 1 and 2 of $\log\{1+2R_{\rm b}(e^s)\lambda_\infty(\omega)\}$ with respect to $(s,\omega)$ are bounded for large $s$. Hence, by (1), the second derivatives of $\psi'(1,\cdot)$ on the sphere are at most $C$.

\emph{(3) The part $u\ge1$.} Set $F:=\log v-\psi'(u,\omega)$; then $G^{\alpha\beta}\pa_\alpha F\pa_\beta F=0$, after multiplication of both sides by $\frac v4$, becomes
\begin{equation}\label{eq:HJ2}
\begin{aligned}
\Bigl(1-\tfrac12\sfH^{uv}+\frac v{2|\vec x|}\sfH^{uA}\nabla\!\!\!\!/_A\psi'\Bigr)\pa_u\psi'+\tfrac14v\,\sfH^{uu}(\pa_u\psi')^2\qquad&\\
=-\frac{\sfH^{vv}}{4v}+\frac1{2|\vec x|}\sfH^{vA}\nabla\!\!\!\!/_A\psi'-\frac v{4|\vec x|^2}G^{AB}\nabla\!\!\!\!/_A\psi'\nabla\!\!\!\!/_B\psi'&.
\end{aligned}
\end{equation}
In $1\le u\le2u_*$, $v\ge L/C'$, we have $v|\sfH^{uu}|\le Cu_*\delta'(v)$ by \eqref{eq:opw1} and \eqref{eq:opw2}. Therefore, if $L$ is large depending on $u_*$, then \eqref{eq:HJ2} can be solved for $\pa_u\psi'$ in the form $\pa_u\psi'=\cH'(u,\psi',\omega,\nabla\!\!\!\!/\psi')$ (we take the root close to 0), and when $|\nabla\!\!\!\!/\psi'|\le1$,
\begin{equation}\label{eq:HJbound}
|\cH'|\le\frac Cv\bigl(\delta'(v)+|\nabla\!\!\!\!/\psi'|\bigr).
\end{equation}
Since $v\pa_v$ and the rotations are linear combinations of the fields $Z$ with bounded coefficients by \eqref{eq:nullZ}, the derivatives of $\cH'$ of order at most 2 with respect to $(\psi',\omega,\nabla\!\!\!\!/\psi')$ are also at most $Cv^{-1}$. The initial value of $\nabla\!\!\!\!/\psi'$ at $u=1$ need not be zero, but by (2) its derivatives on the sphere are at most $C$. Since $\int_1^{2u_*}Cv^{-1}du\le C'u_*L^{-1}$, the correspondence between the initial and the later values of $\omega$ on the characteristics is therefore again a diffeomorphism close to the identity map in the $C^1$ sense. Hence, as in (1), a smooth solution $\psi'$ exists for $1\le u\le2u_*$, and the variations of $\psi'$ and $\nabla\!\!\!\!/\psi'$ are at most $C'u_*L^{-1}$.

A null hypersurface is determined by a spacelike sphere contained in it and the direction of the null normal there. For both the graph of (1) and the graph of (3), the null normal on $C_0$ is the one along which $u$ increases, that is, the one not tangent to $C_0$ (we have $-g^{-1}(dF,du)=l(F)>0$ for the former, and $-G^{u\beta}\pa_\beta F>0$ by \eqref{eq:HJbound} for the latter). Hence the two graphs form, near $C_0$, a single smooth null hypersurface, which consists of ingoing null geodesics orthogonal to $S_L$.
\end{proof}

\begin{lemma}[The generators of $H^+(\cB)$]\label{lem:HBgen}
Let $u_*\ge2V$, and let $L$ be large depending on $u_*$. Those points of $\underline{\mathcal C}_L$ which do not belong to $\Sigma$ and have $u<u_*$ belong to $H^+(\cB)$. Every generator of $H^+(\cB)$ is an ingoing null geodesic orthogonal to $S_L$, and runs within $\underline{\mathcal C}_L$ up to a point where $u=u_*$.
\end{lemma}
\begin{proof}
\emph{(1) The outer side of $\underline{\mathcal C}_L$.} In $J^+(\Sigma)$ with $\Psi(\{u>2u_*\})$ removed, let $\cG_L$ be the set of all points which lie on $\underline{\mathcal C}_L$ or outside it. That is, it consists of the points of $\cE$ such that the ingoing radial null geodesic through them emanates from a point of $\Sigma$ with $|x|\ge L$, the points of the part $3u_3\le u\le1$ of $\iota(\cR_\sharp)$ with $\log r\ge\psi$, and the points of $\{1\le u\le2u_*\}$ with $\log v\ge\psi'$. These descriptions agree where two of them apply. Indeed, on $\cE\cap\iota(\cR_\sharp)$ the solution is spherically symmetric, and for fixed $u$ the radius of the starting point on $\Sigma$ increases with $r$; on $C_0$, $v$ increases with $r$ for fixed $\omega$. Since $\iota(\cR_\sharp\cap\{u\le1\})\cup\cE$ and $J^+(o_1)$ are closed subsets of $M$ (Lemma~\ref{lem:farclosed}), $\cG_L$ is also closed. The points of $\cG_L$ which belong neither to $\underline{\mathcal C}_L$ nor to $\{u=2u_*\}$ are interior points of $\cG_L$ in $J^+(\Sigma)$ (for the points of $C_0$, see Lemma~\ref{lem:coneachronal}(i)).

Near $\underline{\mathcal C}_L$, let $F$ be the function in the proof of Lemma~\ref{lem:YL} (in $\cE$, the radius of the point of $\Sigma$ from which the ingoing null geodesic through the given point emanates, minus $L$). On $\underline{\mathcal C}_L$, $dF$ is nonzero, and the gradient of $F$ is null and tangent to $\underline{\mathcal C}_L$. There is a future-directed causal vector along which $F$ increases: in $\cE$ and $\iota(\cR_\sharp)$ it is $l$, and in $\{u\ge1\}$, by \eqref{eq:HJbound}, it is $W$ of \eqref{eq:Wfield}. Hence, on $\underline{\mathcal C}_L$, $-\nabla F$ is a future-directed null vector, and $w(F)>0$ for all future-directed timelike vectors $w$. Therefore, when a future-directed timelike curve passes through a point of $\underline{\mathcal C}_L$ with $u<2u_*$, it does not belong to $\cG_L$ immediately before, and it passes through interior points of $\cG_L$ immediately afterwards.

\emph{(2) The first assertion.} Let $q\in\underline{\mathcal C}_L$, $q\notin\Sigma$, $u(q)<u_*$. Since $q$ lies on a null geodesic emanating from a point of $S_L=\pa\cB$, we have $q\in J^+(\Sigma\setminus\cB)$. We assume that $q\in I^+(\Sigma\setminus\cB)$ and derive a contradiction. Take a future-directed timelike curve $\mathfrak w$ from a point of $\Sigma\setminus\cB=\Sigma\cap\{|x|\ge L\}$ to $q$. On the portion of $\mathfrak w$ which has entered $J^+(o_1)$, we have $u<2u_*$. Indeed, on the portion $t\ge\frac12V$, $u\le(1+C\eps_2)\,u(q)$ by Lemma~\ref{lem:globgeo}(i), and on the portion $t<\frac12V$, $u\le t<u_*$. Immediately after its start, $\mathfrak w$ passes through interior points of $\cG_L$ (when the starting point is a point of $S_L$, this follows from (1)). Until $\mathfrak w$ then reaches a point of $\underline{\mathcal C}_L$ for the first time, the points of $\mathfrak w$ continue to belong to $\cG_L$. Since $\mathfrak w$ reaches $q\in\underline{\mathcal C}_L$, it reaches $\underline{\mathcal C}_L$ from the side of $\cG_L$, which contradicts (1). Hence $q\notin I^+(\Sigma\setminus\cB)$. Since $J^+(\Sigma\setminus\cB)$ is closed and its interior is $I^+(\Sigma\setminus\cB)$, we have $q\in\pa J^+(\Sigma\setminus\cB)$, and $q\in H^+(\cB)$ by \eqref{eq:Hplus}.

\emph{(3) The second assertion.} Take a generator of $H^+(\cB)$. It is a null geodesic emanating from a point $p$ of $S_L$, and it is contained in $\pa J^+(\Sigma\setminus\cB)$, so it does not enter $I^+(\Sigma\setminus\cB)$. If it were not orthogonal to $S_L$ at $p$, the points of it beyond $p$ would belong to $I^+(S_L)$ \cite[Chapter 10]{ONeill}, so this does not happen. Suppose that it is orthogonal to $S_L$ and outgoing. Let $p'$ be a point of it near $p$, and let $q$ be the point from which the ingoing radial null geodesic through $p'$ emanates from $\Sigma$; then $q$ belongs to $\{|x|>L\}$. The point $p'$ can be reached by a radial timelike curve from a point of $\Sigma$ which lies between $p$ and $q$ and has the same angular coordinates; hence $p'\in I^+(\Sigma\setminus\cB)$, which does not happen either. Therefore the generator is an ingoing null geodesic orthogonal to $S_L$. This geodesic runs within $\underline{\mathcal C}_L$. Its tangent vector is a positive multiple of $-\nabla F$, so $u$ increases along it (for $u\le1$ we have $-g^{-1}(dF,du)=l(F)>0$, and for $u\ge1$ we have $-G^{u\beta}\pa_\beta F>0$ by \eqref{eq:HJbound}). Hence, by the first assertion, the part with $u<u_*$ is contained in $\pa J^+(\Sigma\setminus\cB)$. Since a generator is extended as long as it is contained in the boundary, it continues up to a point where $u=u_*$.
\end{proof}

\begin{lemma}[The rate of increase of $u$]\label{lem:dudl}
There is a constant $C_{11}$, independent of $L$ and $u_*$, such that the following holds. Let $u_*\ge2V$, and let $L$ be large depending on $u_*$. On the part $1\le u\le u_*$ of the geodesics forming $\underline{\mathcal C}_L$,
\begin{equation}\label{eq:dudl}
0<\frac{du}{d\lambda}\le C_{11}.
\end{equation}
Here $\lambda$ is the affine parameter for the tangent vector $\mathsf k$ which satisfies $g(\mathsf k,n_\Sigma)=-1$ at the starting point on $\Sigma$ ($n_\Sigma$ is the future-directed unit normal of $\Sigma$).
\end{lemma}
\begin{proof}
\emph{(1) Inside $\cE$.} By Lemma~\ref{lem:inray}(i) and~(iv), $-\mathsf k(R)$ is at least $0.72$ and at most $C$ in $\cE$. Consider a point with $u=3u_3$. Since $\mathsf k$ is an ingoing radial null vector and $n(u)=1$, we have $\mathsf k=\mathsf k(u)\,n$. We have $1-\frac{2M}R=g^{-1}(dR,dR)=-2\,l(R)\,n(R)$, and $l(R)\to1$ as $r\to\infty$; hence, if $L$ is large, $-n(R)$ is at least a positive constant. Therefore $\mathsf k(u)=\mathsf k(R)/n(R)\le C$.

\emph{(2) The part $3u_3\le u\le1$ of $\iota(\cR_\sharp)$.} Writing $\mathsf k=a\,l+b\,n+\bar c\,m+c\,\bar m$, we have $b=\mathsf k(u)$. Since $\mathsf k$ is a positive function times $-\nabla F$,
\[
\frac ab=\frac{n(F)}{l(F)}=|r\,m(F)|^2=\bigl|p_0-(p_+\eth+p_-\bar\eth)\psi\bigr|^2\le1.
\]
Set $\mathsf e:=a+b\le2b$; then $|d\log\mathsf e/d\lambda|\le C'b=C'\frac{du}{d\lambda}$ by \eqref{eq:loge}, so the variation of $\log\mathsf e$ in $3u_3\le u\le1$ is at most $C'$. Hence also at $u=1$, $\mathsf k(u)\le\mathsf e\le C'$.

\emph{(3) On $C_0$.} On $C_0$ only, we write $\bar u$ for the label of Section~\ref{sec:far}, to distinguish it from $u=t-|\vec x|$ constructed from the coordinates $x$. Both functions are equal to 1 on $C_0$ and larger than 1 in the interior of $J^+(o_1)$, and their derivatives in a direction transversal to $C_0$ are nonzero. Hence there is a positive function $h_0$ such that $du=h_0\,d\bar u$ on $C_0$. Since $l=-\nabla\bar u$, for $v=t+|\vec x|$ we have
\[
h_0\,l(v)=-g^{-1}(du,dv)=|\det g|^{-1/2}(2-\sfH^{uv}).
\]
Since $l(v)=2R_{\rm b}'(r)\lambda_\infty(\omega)$ is close to 2 if $r$ is large, $h_0\le2$. Hence, on $C_0$, $\mathsf k(u)=h_0\,\mathsf k(\bar u)\le C'$.

\emph{(4) The part $u\ge1$.} The vector $\mathsf k^\alpha$ is a positive function times $-G^{\alpha\beta}\pa_\beta F$. By \eqref{eq:HJbound},
\[
-G^{u\beta}\pa_\beta F=\frac2v\bigl\{1+O(\delta'+|\nabla\!\!\!\!/\psi'|)\bigr\},\qquad
|G^{v\beta}\pa_\beta F|+\sum_A|G^{A\beta}\pa_\beta F|\le\frac Cv\bigl(\delta'+|\nabla\!\!\!\!/\psi'|\bigr).
\]
Therefore $\mathsf k(u)=\frac{du}{d\lambda}>0$, and it is comparable to $\mathsf e:=-g(\mathsf k,\pa_t)$ up to constant factors. On $\underline{\mathcal C}_L$ we have $v\ge L/C'$, hence $t\ge\frac12V$, and by Lemma~\ref{lem:globgeo}(ii) the variation of $\log\mathsf e$ is at most $C\eps_2$. Together with (3), \eqref{eq:dudl} follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global}(iii)]
Let $u_{**}$ be the number of Lemma~\ref{lem:late}(ii) and $C_{11}$ the constant of Lemma~\ref{lem:dudl}, and set $u_*:=2u_{**}+C_{11}\Lambda$. Take $L$ large depending on $u_*$ and $\cB_0$. We may assume that $\bar\cB_0\subset\cB$.

Let $\gamma$ be a generator of $H^+(\cB)$. By Lemma~\ref{lem:HBgen}, $\gamma$ runs from $S_L$ within $\underline{\mathcal C}_L$ up to a point where $u=u_*$. The initial point of $\gamma$ does not belong to $J^+(\bar\cB_0)$, whereas the point where $u=u_*$ belongs to $I^+(\cB_0)$ by Lemma~\ref{lem:late}(ii). Hence every $\gamma$ intersects $\pa J^+(\cB_0)$. Let $p$ be the intersection (by Lemma~\ref{lem:onepoint}, there is only one intersection point). On the part of $\gamma$ after the point where $u=u_*$, $u\ge(1-C\eps_2)u_*\ge u_{**}$ by Lemma~\ref{lem:globgeo}(i). Hence, by Lemma~\ref{lem:late}(ii), $p$ lies before that point, and it is either a point before the entry into $J^+(o_1)$ or a point with $u<u_{**}$. In either case, $\gamma$ passes, after $p$, through the part $u_{**}\le u\le u_*$. By \eqref{eq:dudl}, the affine length of this part is
\[
\int_{u_{**}}^{u_*}\Bigl(\frac{du}{d\lambda}\Bigr)^{-1}du\ge\frac{u_*-u_{**}}{C_{11}}\ge\Lambda.
\]
Since $\cB_0$ and $\Lambda$ are arbitrary, future null infinity is complete in the sense of Definition~\ref{I:def:scri}.
\end{proof}

\subsection{What can be said from the data on the ball $B_*$ alone}\label{subsec:innerball}
So far we have considered initial data on the whole space. In this subsection we collect what can be said from the data on $B_*$ alone. Here $B_1$ is the closed ball in $\Sigma$ where $y\le0.23$, which is contained in the interior of $B_*$ (Section~\ref{subsec:result}). The solution on its future domain of dependence $D^+(B_1)$ is determined by the data on $B_*$ alone. Lengths are measured in the unit of length of $M$; only the quantities on $J^+(o_1)$ taken from the preceding subsections in the case $\cc<0$ are kept in the unit $K_1\ell$ used there.

\begin{corollary}\label{cor:innerball}
We reduce $\eps_0$ by a certain constant factor. Let $\sd\in\cO(m,\eps_0)$, and let $M$ be the maximal development of initial data which are equal to $\sd$ on $B_*$. The data outside $B_*$ are arbitrary, as described in Section~\ref{subsec:M}.
\begin{enumerate}[label=(\roman*),nosep]
\item If $\cc(\sd)\ne0$, then the closure in $M$ of $D^+(B_1)\setminus J^+(B_{\rm e})$ is compact. Consequently, if a causal curve which is future-inextendible in $M$ stays in $D^+(B_1)$, then it is eventually contained in $J^+(B_{\rm e})$.
\item If $\cc(\sd)<0$, then $D^+(B_1)$ is compact. Consequently, no causal curve which is future-inextendible in $M$ stays in $D^+(B_1)$.
\item If $\cc(\sd)=0$, then there is a timelike curve in $D^+(B_1)$ which is future-inextendible in $M$ and has finite length, and along which the density of the fluid is bounded. The whole of the world line of the fluid particle of Proposition~\ref{prop:critical}, along which the density becomes infinite, is contained in the causal past of this curve.
\end{enumerate}
\end{corollary}
Statement (i) means that if singularities form in $D^+(B_1)$, then, whatever their form, they all lie in the future of $B_{\rm e}$. The curve of (iii) represents an observer who reaches the edge of $M$ within finite proper time while staying away from where the density becomes infinite. In the development of $\sd_{\rm r}$, this corresponds to an observer who reaches the light cone emanating from the singularity (\ref{it:ext} of Theorem~\ref{thm:reference}).
\begin{proof}
\emph{(1) Reduction to initial data on the whole space.} If $\eps_0$ is reduced by the factor $C_E$ of Lemma~\ref{lem:extend}(i), then $\sd$ is the restriction to $B_*$ of some $\sd'\in\hat\cO$. Let $M'$ be the maximal development of $\sd'$. The future domain of dependence of $B_1$, together with the metric and the fluid, is determined by the data near $B_1$ alone, so the one in $M$ and the one in $M'$ correspond by a diffeomorphism which preserves the metric and the fluid (it is obtained from Lemma~\ref{lem:glue} in the same way as for $\cE$ in Section~\ref{subsec:farconst}). Since $D^+(B_1)$ is closed both in $M$ and in $M'$ (Lemma~\ref{lem:dod}\ref{it:dod4}), compactness of the closure of a subset of it, and the existence of a future endpoint of a curve in it, mean the same in $M$ and in $M'$. By Lemma~\ref{lem:Jn}(iv), $B_{\rm e}$ (when $\cc(\sd)\ne0$) and the particle world line of Proposition~\ref{prop:critical} (when $\cc(\sd)=0$) are contained in $D^+(B_1)$. Their points can be reached from points of $B_1$ by causal curves, so causal curves joining these points to points of $D^+(B_1)$ are also contained in $D^+(B_1)$ (Lemma~\ref{lem:dod}\ref{it:dod2}). Hence it suffices to prove (i), (ii) and~(iii) in $M'$. In what follows we write $M$ for $M'$, and use the notation of the preceding sections.

\emph{(2) Points in the far region do not belong to $D^+(B_1)$.} First, $J^+(\cE)\cap D^+(B_1)=\emptyset$. Indeed, let $p\in J^+(\cE)$; then there is an inextendible causal curve which goes from $p$ into the past through a point of $\cE$. By Lemma~\ref{lem:cE}(i), this curve intersects the Cauchy hypersurface $\Sigma$ at a point with $|x|>R_3$, and at no other point. Since $B_1\subset\{|x|<R_3\}$, the curve does not intersect $B_1$, and $p\notin D^+(B_1)$.

Next, if $X_*\ge\log r_0+2$ is large, then the image of every point of $\cA_4$ with $X\ge X_*$ belongs to $J^+(\cE)$, and hence does not belong to $D^+(B_1)$. Let $p$ be such a point. If $u(p)\le2u_3$, then $\iota(p)\in\cE$. If $u(p)>2u_3$, we follow the integral curve of $-n$ into the past from $p$ up to the point where $u=2u_3$. We have $n(u)=1$ and $n(X)=U/r$, and by Proposition~\ref{prop:rect}(ii), $|U|/r\le C\{r^{-1}+\hat\eps\,\sfd^{\alpha-1}\}$. The length of the range over which $\sfd$ moves during this is at most $\sfd_0$, so if $X_*$ is large and $\eps_0$ is small, then the variation of $X$ is at most 1. Hence the curve runs within $\iota(\cR_\sharp)$, and the point reached belongs to $\cE$. That is, $\iota(p)\in J^+(\cE)$. Note also that $\{p\in\cA_4:X(p)\le X_*\}$ is compact.

\emph{(3) Proof of (i) and (ii).} Let $\cc(\sd)>0$. By Lemma~\ref{lem:corefuture}, Lemma~\ref{lem:fardecomp} can be used with $\cF=J^+(B_{\rm e})$. Combined with (2), this gives
\[
D^+(B_1)\setminus J^+(B_{\rm e})\subset\cA_1\cup\iota(\cA_2)\cup\iota(\cA_3)\cup\iota\bigl(\{p\in\cA_4:X(p)\le X_*\}\bigr).
\]
The right-hand side is compact, so the first assertion of (i) holds.

Let $\cc(\sd)<0$. Let $a\in\{u\ge1\}$, $\Psi(a)\in D^+(B_1)$, and let $b$ be the point of Proposition~\ref{prop:globexist}(iii). Suppose that $v(a)$ is larger than a certain constant; then, since $v(b)\ge\frac12v(a)$, $\Psi(b)$ is a point of $C_0$ with $X\ge X_*$, and since $u=1<u_{\rm e}$, it is the image of a point of $\cA_4$. By (2), $\Psi(b)\in J^+(\cE)$, hence $\Psi(a)\in J^+(\cE)$, and $\Psi(a)\notin D^+(B_1)$. Therefore $v(a)$ is bounded, and $D^+(B_1)\cap J^+(o_1)$ is contained in a certain compact set. From this, Lemma~\ref{lem:globdecomp} and (2), $D^+(B_1)$ is a closed set contained in a compact set, and hence compact. Consequently, the first assertion of (i) also holds when $\cc(\sd)<0$.

Since $M$ is globally hyperbolic, a future-inextendible causal curve cannot remain in a compact set \cite[Section 6.4]{HawkingEllis}. A curve which has once entered $J^+(B_{\rm e})$ remains contained in it thereafter. Hence the remaining assertions of (i) and (ii) follow.

\emph{(4) The curve of (iii).} Let $\cc(\sd)=0$. The number $u_\sharp<0$ of Section~\ref{sec:near} can be taken arbitrarily close to 0, and then the solutions $(g',\bw')$ and the maps $\iota$ agree on the common parts, and the constants in the estimates do not change (Lemma~\ref{lem:usharp}). Hence the solution and $\iota$ are defined on the whole of $\{\sigma\ge\sigma_0,\ X\le\log r_0+3\}\times\Sph^2$, and the estimates of Proposition~\ref{prop:cone3} hold there. The vector $l+n$ is future-directed and timelike. Let $X_{\rm s}$ be a number, and let $\gamma_0$ be the image under $\iota$ of the integral curve of $l+n$ emanating from a point with $\sigma=\sigma_0$, $X=X_{\rm s}$. Let $\lambda$ be its parameter; then by \eqref{II:eq:frame},
\[
r\,\frac{d\sigma}{d\lambda}=\frac1\zeta+U+1,\qquad r\,\frac{dX}{d\lambda}=1+U.
\]
Since $|U|\le C(1+\zeta^{\varkappa-1})$ by Proposition~\ref{prop:cone3}(i), and $1+\zeta U\ge\frac12$ by Proposition~\ref{prop:structure}(ii),
\[
\Bigl|\frac{dX}{d\sigma}\Bigr|\le C\zeta^\varkappa=Ce^{-\varkappa\sigma},\qquad0<\frac{d\lambda}{d\sigma}\le2r\zeta=2re^{-\sigma}.
\]
Hence there is a constant $C_X$, independent of $X_{\rm s}$, such that $|X-X_{\rm s}|\le C_X$ along the curve. If $X_{\rm s}\le\log r_0-C_X$, then the curve continues up to $\sigma\to\infty$, and since $g(l+n,l+n)=-2$, its length is finite. By \eqref{eq:qdef} and \eqref{eq:qcomp}, the density of the fluid is
\[
4\pi\rho=f^4=-\tfrac34g(q,q)=\tfrac32\,r^{-2}\zeta^2\bigl(x_nx_l-|x_m|^2\bigr)
\]
and since $x_n,x_l,x_m$ are bounded and $r\ge e^{X_{\rm s}-C_X}$, it is bounded on $\gamma_0$.

\emph{(5) $\gamma_0\subset D^+(B_1)$.} Take an inextendible causal curve which goes into the past from a point of $\gamma_0$. By Lemma~\ref{lem:conepast}(ii), the curve runs within the image of $\iota$ until it reaches a point $p_1$ of the image of the hypersurface $\{\sigma=\sigma_0\}$. By Proposition~\ref{prop:structure}(ii), $X-\frac1\varkappa\zeta^\varkappa$ decreases toward the past, and $\theta^\varkappa/\varkappa\le\frac14$; hence $X\le X_{\rm s}+C_X+1$ at $p_1$. By Lemma~\ref{lem:startcoord} and Lemma~\ref{lem:overlap}(i), $p_1$ is also the image under $\iota_{\cX}$ of a point $p_2\in\hat\cX$ of $\cU[0]$, and the values of $\zeta$ and $r$ of $p_2$ in $\cU[0]$ have ratios close to 1 to the values $\theta$ and $e^{X(p_1)}$ of $p_1$. In particular, $p_2\in\cX$ by Lemma~\ref{lem:hatX}(i). Since $\cU[0]$ is self-similar, $s+\frac12X$ is bounded where $\zeta$ is of the order of $\theta$. Hence, if $X_{\rm s}$ is taken sufficiently negative, the value of $s$ at $p_2$ is larger by at least 1 than the constant $C$ of Lemma~\ref{lem:hatX}(ii). By this lemma, Lemma~\ref{lem:cauchy}(iii) and Lemma~\ref{lem:embed}, the curve followed into the past from $p_1$ reaches $\sj(\cS)$ at a point $\sj(q_0)$ with $s\ge1$, $q_0\in\cS$. The part $s\ge1$ of $\cS$ is contained in the hypersurface $\{y=0.213\}$ and does not intersect $\Sigma$. Hence, by Lemma~\ref{lem:tube}(iii), the curve reaches $\Sigma$ at a point with $y\le0.22$, that is, a point of $B_1$. This shows that $\gamma_0\subset D^+(B_1)$.

\emph{(6) $\gamma_0$ is future-inextendible.} Along $\gamma_0$, $\sfd=\zeta r$ approaches 0. Hence, if the natural number $i$ of Section~\ref{subsec:fardecomp} is large, there is a point on $\gamma_0$ with $\sfd=\sfd_{\rm e}$, and it is the image of a point of $\cA_3$. By the condition \ref{it:F2} of Lemma~\ref{lem:corefuture}, this point belongs to the chronological future of every point of $J_i(\{0\}\times\{|\by|\le\delta_0\})$. For every $i$, the particle world line of Proposition~\ref{prop:critical} passes through $J_i(\{0\}\times\bar B)$ at a point with $|\by|\le C(\frac34)^i\eps_0\le\delta_0$. As $i\to\infty$, the density at this point becomes infinite, so every given point of the world line lies before it if $i$ is large. Therefore the whole world line is contained in the causal past of $\gamma_0$.

Suppose that $\gamma_0$ converges to a point $p$ of $M$. Then the particle world line is contained in the compact set $J^+(\Sigma)\cap J^-(p)$. Since the particle world line is a causal curve which is future-inextendible in $M$, this does not happen \cite[Section 6.4]{HawkingEllis}. Hence $\gamma_0$ is future-inextendible in $M$.
\end{proof}

\part*{Part IV. The corresponding singularity}
\addcontentsline{toc}{part}{Part IV. The corresponding singularity}
\section{Future null infinity and visibility from it}\label{sec:visible}

In this part we prove the main theorem (Theorem~\ref{thm:corrmain}) and Theorem~\ref{thm:particlemain}. As a preparation for this, in the present section we define what it means to be ``visible from infinity'' and show the following three facts. First, the future of a ball bounded by a closed trapped surface is not visible from any future null infinity (Section~\ref{subsec:hide}). The reason is that a null geodesic can form a part of the boundary of this future only for a bounded affine length, because, unless it ends earlier, it reaches a focal point and leaves the boundary from there on, whereas a null geodesic that reaches infinity has infinite affine length. Second, the maximal development of initial data $\sd'\in\hat\cO$ on the whole space does have a future null infinity (Section~\ref{subsec:scriexist}). This is because the quantities estimated in Section~\ref{sec:far} extend continuously up to $1/r=0$ when $1/r$ is used as a coordinate. Third, if $\hat\cc(\sd')=0$, all points to the future of $\Sigma$ are visible from this future null infinity (Section~\ref{subsec:allvis}). Indeed, down to arbitrarily small lengths the solution is close to the self-similar solution, as measured in units of the shrinking length. Hence from any point one can travel to infinity along a path close to the outgoing null geodesics of the self-similar solution.

\emph{The spacetime under consideration.} As in Section~\ref{subsec:M}, let $\sd\in\cO$, and let $M$ be the maximal development of initial data that are equal to $\sd$ on $B_*$. The data outside $B_*$ are arbitrary. In this part we denote by $\Sigma$ the three-dimensional manifold on which the initial data are given (the $\Sigma'$ of Section~\ref{subsec:M}). The maximal development of $\sd'\in\hat\cO$ is the special case in which $\sd=\sd'|_{B_*}$ and $\Sigma=\R^3$, and in Sections~\ref{subsec:scriexist}, \ref{subsec:allvis} and \ref{subsec:particle} we consider only this case. The meaning of causal curves is as in Section~\ref{subsec:M}. Unless otherwise stated, $J^+(A)$, $I^+(A)$, $D^+(A)$ and so on are taken in $M$.

\subsection{The definition of future null infinity}\label{subsec:scridef}
\begin{definition}\label{def:scri}
A nonempty set $\Scri$ satisfying the following conditions is called a \emph{future null infinity} of $M$.
\begin{enumerate}[label=(\alph*),nosep]
\item $\tilde M=M\cup\Scri$ is a smooth manifold with boundary (Hausdorff and covered by countably many coordinate neighborhoods), $\Scri$ is its boundary, and $M$ is its interior. There are a locally Lipschitz continuous Lorentzian metric $\tg$ and a smooth function $\Omega\ge0$ on $\tilde M$ such that $\Omega>0$ and $\tg=\Omega^2g_M$ on $M$, and $\Omega=0$ and $d\Omega\ne0$ on $\Scri$.
\item On $\Scri$ we have $\tg^{-1}(d\Omega,d\Omega)=0$, and $d\Omega(v)\le0$ for every future-directed causal vector $v$ (the time orientation is that of $M$, extended continuously).
\item The integral curves on $\Scri$ of $\nu:=\tg^{-1}(d\Omega,\cdot)$ are called the \emph{generators} of $\Scri$. For every compact set $\cK\subset\Sigma$ and every generator, the generator, followed to the past, eventually does not belong to the closure of $J^+(\cK)$ in $\tilde M$.
\end{enumerate}
\end{definition}
Conditions (a) and (b) express that $\Scri$ is a null boundary that appears when $M$ is conformally rescaled, and that $M$ lies to its past. Since $d\Omega(\nu)=0$ on $\Scri$, the vector $\nu$ is tangent to $\Scri$. Since $\nu$ is locally Lipschitz continuous, there is exactly one generator through each point of $\Scri$. Condition (c) expresses that the early parts of the generators are not reached by the influence of any compact part of $\Sigma$. When $\Sigma$ is asymptotically flat, this corresponds to the fact that the generators, followed to the past, start from spatial infinity. \emph{We do not assume that $\Scri$ is future complete.} Nor do we assume that $\tg$ is smooth up to $\Scri$. The fewer the assumptions, the more objects qualify as a future null infinity, and hence the stronger is the statement ``not visible from any future null infinity''.

\begin{definition}\label{def:visible}
We say that $z\in M$ is \emph{visible} from a future null infinity $\Scri$ if there is a future-directed causal curve in $\tilde M$ from $z$ to a point of $\Scri$.
\end{definition}

\begin{lemma}\label{lem:scribasic}
Let $\Scri$ be a future null infinity of $M$. Once a future-directed causal curve in $\tilde M$ reaches a point of $\Scri$, it remains in $\Scri$ from then on and proceeds toward the future along one generator. In particular, a causal curve in $\tilde M$ joining two points of $M$ is contained in $M$.
\end{lemma}
\begin{proof}
Let $p\in\Scri$, and consider a small compact neighborhood $\cQ$ of $p$. We measure sizes by means of a fixed smooth Riemannian metric. Let $T$ be a smooth future-directed timelike vector field on $\cQ$. On $\Scri$, $\nu$ is a nonzero null vector satisfying $\tg(\nu,v)=d\Omega(v)\le0$ for all future-directed causal vectors $v$, and hence it is future-directed. Thus there is $c>0$ such that $\tg(\nu,T)\le-c$ on $\cQ$, provided that $\cQ$ is small. The function $\tg^{-1}(d\Omega,d\Omega)=\tg(\nu,\nu)$ is Lipschitz continuous and vanishes on $\Scri$, and $d\Omega\ne0$, so it is at most $C\Omega$ on $\cQ$. Setting $\nu':=\nu+C_1\Omega T$, we obtain from $\tg(T,T)<0$ that
\[
\tg(\nu',\nu')\le(C-2cC_1)\,\Omega.
\]
If $C_1$ is taken large, $\nu'$ is a future-directed null or timelike vector on $\cQ$. Hence $\tg(\nu',v)\le0$ for every future-directed causal vector $v$ at a point of $\cQ$, that is,
\begin{equation}\label{eq:dOmega}
d\Omega(v)\le-C_1\Omega\,\tg(T,v)\le C\,\Omega\,|v|.
\end{equation}
Suppose that a future-directed causal curve reaches a point of $\Scri$. On the part immediately after that, \eqref{eq:dOmega} and Gronwall's inequality show that $\Omega=0$ persists. Hence the curve remains on $\Scri$. Its tangent vector $v$ satisfies $\tg(\nu,v)=d\Omega(v)=0$ almost everywhere. Since $\nu$ is null and $v$ is causal, $v$ is a positive multiple of $\nu$.
\end{proof}

\subsection{The future of a ball bounded by a trapped surface is not visible from any infinity}\label{subsec:hide}
\begin{lemma}\label{lem:hide}
Let $A\subset J^+(\Sigma)$ be a compact set. Assume that every future-directed causal curve in $M$ which starts at a point of $A$ and does not meet $I^+(A)$ is, after a change of parameter, a null geodesic whose affine parameter ranges over a bounded set. Then, for every future null infinity $\Scri$ of $M$, the closure of $J^+(A)$ in $\tilde M$ does not meet $\Scri$. In particular, no point of $J^+(A)$ is visible from $\Scri$.
\end{lemma}
\begin{proof}
The outline of the proof is as follows. Suppose that the closure of $J^+(A)$ contains a point $p$ of $\Scri$. Let $p_1$ be the pastmost point belonging to the closure on the generator through $p$. Then a causal curve from $A$ that does not pass through $I^+(A)$ reaches $p_1$. By assumption, it is a null geodesic whose affine parameter ranges over a bounded set. On the other hand, this range is infinite for a curve that reaches infinity, which is a contradiction.

We fix a complete Riemannian metric on $\tilde M$ and measure lengths and sizes with it. Set $\cK:=\Sigma\cap J^-(A)$. Since $M$ is globally hyperbolic, $\cK$ is compact and $J^+(A)$ is a closed subset of $M$. Since $A\subset J^+(\Sigma)$, we have $J^+(A)\subset J^+(\cK)$. Let $F$ be the closure of $J^+(A)$ in $\tilde M$. Then $F\cap M=J^+(A)$. Suppose that $F\cap\Scri$ contains a point $p$.

\emph{(1) The choice of the point $p_1$.} Let $\varsigma$ be the generator through $p$. By Definition~\ref{def:scri}(c), $\varsigma$, followed to the past, eventually does not belong to $F$. Since $F$ is closed, the part of $\varsigma$ consisting of $p$ and the points to its past contains a pastmost point belonging to $F$, which we denote by $p_1$. No point of $\varsigma$ to the past of $p_1$ belongs to $F$.

\emph{(2) A curve from $A$ to $p_1$.} Take a sequence $q_k\to p_1$ of points of $J^+(A)$. We represent a future-directed causal curve in $M$ from a point of $A$ to $q_k$ by $\varphi_k:[0,L_k]\to M$, going from $q_k$ toward the past and parametrized by length. Thus $\varphi_k(0)=q_k$ and $\varphi_k(L_k)\in A$. By the Arzel\`a--Ascoli theorem, after passing to a subsequence, $L_k\to L\in[0,\infty]$, and $\varphi_k$ converges, uniformly on bounded intervals, to a Lipschitz continuous curve $\varphi$. The curve $\varphi$ is defined on $[0,L]$ if $L<\infty$ and on $[0,\infty)$ if $L=\infty$, and $\varphi(0)=p_1$. The past-directed causal vectors together with 0 form, at each point, a closed convex cone that depends continuously on the point. Hence the tangent vector of $\varphi$ belongs to this cone almost everywhere. Moreover, near each point of $\tilde M$ there is a smooth function which changes along causal curves at a rate of at least a positive constant per unit length. This property of the $\varphi_k$ is preserved in the limit, so the size of the tangent vector of $\varphi$ is, on compact sets, at least a positive constant almost everywhere. Therefore $\varphi$ is a past-directed causal curve. All its points belong to $F$.

If $h>0$, then $\varphi(h)\in M$. Indeed, suppose that $\varphi(h)\in\Scri$. By Lemma~\ref{lem:scribasic}, the curve going toward the future from $\varphi(h)$ to $p_1$ runs along the generator $\varsigma$. Hence $\varphi(h)$ is a point of $\varsigma$ to the past of $p_1$ which belongs to $F$. This contradicts the choice of $p_1$.

We have $L<\infty$. Indeed, suppose that $L=\infty$, and fix $h_0>0$. The part $h\ge h_0$ of $\varphi$ is a past-directed causal curve in $M$. If it converged to a point of $M$, the length of the part near that point would be bounded by the difference of the values of the function mentioned above and hence finite, but the length is infinite, so this does not happen. Therefore the part $h\ge h_0$ of $\varphi$ is past-inextendible. On the other hand, it is contained in $J^+(A)\cap J^-(\varphi(h_0))$. Since $M$ is globally hyperbolic, this set is compact and cannot contain an inextendible causal curve. This is a contradiction.

Therefore $\varphi(L)=\lim\varphi_k(L_k)\in A$. Since $\varphi(0)=p_1$ is not a point of $M$, we have $L>0$. Traversed backwards, $\varphi$ is a future-directed causal curve of finite length which starts at a point of $A$, passes through $M$, and reaches $p_1$.

\emph{(3) If $0<h\le L$, then $\varphi(h)\notin I^+(A)$.} Suppose that $\varphi(h_0)\in I^+(A)$ with $0<h_0\le L$. Let $T$ be a smooth future-directed timelike vector field on a neighborhood of $\varphi([0,h_0])$, and let $\Phi_\tau$ be its flow. On $\Scri$ we have $d\Omega(T)=\tg(\nu,T)<0$, so if $\tau<0$ is close to 0, then $\Phi_\tau$ maps the points of $\varphi([0,h_0])$ to points of $M$. For small $\eps>0$ and a large constant $K_2$, we set
\[
\varphi^\eps(h):=\Phi_{-\eps e^{K_2h}}(\varphi(h)),\qquad0\le h\le h_0.
\]
With $a:=\eps e^{K_2h}$, the tangent vector is $(\Phi_{-a})_*\varphi'(h)-aK_2T$. Since $\tg$ is locally Lipschitz continuous and $\varphi'(h)$ is causal, the square of $(\Phi_{-a})_*\varphi'(h)$ with respect to $\tg$ is at most $Ca$. Since $\varphi'(h)$ is past-directed and its size is at least a positive constant, we have $\tg(T,(\Phi_{-a})_*\varphi'(h))\ge c$. Hence the square of the tangent vector with respect to $\tg$ is at most
\[
Ca-2aK_2c+a^2K_2^2\tg(T,T)<(C-2K_2c)\,a
\]
and if $K_2$ is taken large, then for all small $\eps$ the curve $\varphi^\eps$ is a past-directed timelike curve ($\varphi^\eps$ is merely Lipschitz continuous, but since the square of its tangent vector with respect to $\tg$ is uniformly negative, replacing it by a fine polygonal line gives a piecewise smooth timelike curve). As $\eps\to0$, $\varphi^\eps(h_0)\to\varphi(h_0)$, and $I^+(A)$ is an open subset of $M$, so $\varphi^\eps(h_0)\in I^+(A)$ if $\eps$ is small. Therefore $y_\eps:=\varphi^\eps(0)=\Phi_{-\eps}(p_1)\in I^+(A)$. We fix this $\eps$.

From $y_\eps$ one can proceed to $p_1$ in a timelike way along an integral curve of $T$. Let $p_2$ be a point of $\varsigma$ slightly to the past of $p_1$. We shift the end point of this curve to $p_2$ as follows. Near $p_1$ we take coordinates one of whose components is $\Omega$, and to each point near the end of the curve we add $\chi$ times the coordinate difference $p_2-p_1$. Here $\chi$ is a smooth function which equals 1 at the end point and 0 slightly before it. Since $\Omega=0$ both at $p_1$ and at $p_2$, the values of $\Omega$ along the curve do not change. Hence, if $p_2$ is sufficiently close to $p_1$, we obtain a timelike curve from $y_\eps$ to $p_2$ which is contained in $M$ except for $p_2$. The points on it other than $p_2$ belong to $J^+(A)$, so $p_2\in F$. This contradicts the choice of $p_1$.

\emph{(4) The affine parameter.} By (2), (3) and the assumption, the part $0<h\le L$ of $\varphi$ is a null geodesic of $g_M$, and its affine parameter ranges over a bounded set. Since $\tg=\Omega^2g_M$ is smooth on $M$, after a change of parameter it is also a null geodesic of $\tg$. Let $\tilde\lambda$ be the affine parameter with respect to $\tg$ and $\tilde k$ the corresponding tangent vector. Since $\tg$ is locally Lipschitz continuous, the Christoffel symbols of $\tg$ are bounded near $p_1$, and the geodesic equation gives $|\frac d{dh}\log|\tilde k||\le C$. Hence $|\tilde k|$ is bounded above and below by positive constants as $h\to0$. Since $\Omega$ is smooth and $\Omega(p_1)=0$, we have $\Omega(\varphi(h))\le Ch$. The affine parameter with respect to $g_M$ advances $\Omega^{-2}$ times as fast as $\tilde\lambda$, so the size of the set over which it ranges is
\[
\int_0^L\frac{|\varphi'(h)|}{\Omega(\varphi(h))^2\,|\tilde k|}\,dh\ \ge\ c\int_0^{L}\frac{dh}{h^2}=\infty.
\]
This is a contradiction. Hence $F\cap\Scri=\emptyset$.

Finally, suppose that $z\in J^+(A)$ is visible from $\Scri$, and take a curve from $z$ to a point of $\Scri$. The part of the curve before the point at which it first reaches $\Scri$ is contained in $M$, and therefore in $J^+(A)$. Hence that point belongs to $F\cap\Scri$, which is a contradiction.
\end{proof}

\begin{corollary}\label{cor:hide}
Let $\Scri$ be a future null infinity of $M$.
\begin{enumerate}[label=(\roman*),nosep]
\item Let $\cc(\sd)>0$, and let $B_+$ be the ball of Theorem~\ref{thm:exit}(iii) whose boundary is the closed trapped surface $\pa B_+$. No point of $J^+(B_+)$ is visible from $\Scri$.
\item Let $\Pi\subset J^+(\Sigma)$ be a closed trapped surface. No point of $J^+(\Pi)$ is visible from $\Scri$.
\end{enumerate}
\end{corollary}
\begin{proof}
It suffices to verify the assumption of Lemma~\ref{lem:hide} for $A=B_+$ and $A=\Pi$. Both are compact and contained in $J^+(\Sigma)$ (for $B_+=\iota(\cC_+)$, this follows from Lemma~\ref{lem:Cset} and Lemma~\ref{lem:stab}(iii)).

(ii) A future-directed causal curve which starts at a point of $\Pi$ and does not meet $I^+(\Pi)$ is a null geodesic orthogonal to $\Pi$ which does not pass beyond a focal point of $\Pi$ \cite[Section~4.5]{HawkingEllis}. Since $\Pi$ is compact, the expansions in both of the two null directions are at most a negative constant $-c$ (the initial tangent vector is chosen so that its inner product with a fixed timelike vector field near $\Pi$ is $-1$). By \eqref{II:eq:ricw}, $\Ric(k,k)\ge0$ for null vectors $k$, so the Raychaudhuri equation shows that a geodesic which continues up to affine length $2/c$ has a focal point within that length \cite[Section~4.4]{HawkingEllis}. Hence the affine length of this curve is at most $2/c$, also when the geodesic ends earlier.

(i) Take a future-directed causal curve which starts at a point of $B_+$ and does not meet $I^+(B_+)$. Since $B_+$ is an acausal, piecewise smooth spacelike hypersurface (Theorem~\ref{thm:exit}(iii)), it is locally the graph of a Lipschitz continuous function whose slope is uniformly less steep than that of light. If the initial point is not on the boundary $\pa B_+$, then the points of the curve immediately after the initial point lie strictly to the future of this graph and therefore belong to $I^+(B_+)$. This contradicts the choice of the curve. Hence the initial point lies on $\pa B_+$. Now $\pa B_+$ is a smooth closed trapped surface (Theorem~\ref{thm:exit}(iii)), and the curve does not meet $I^+(\pa B_+)$ either, so the proof of (ii) shows that the curve is a null geodesic of bounded affine length.
\end{proof}

\subsection{The maximal development of data on the whole space has a future null infinity}\label{subsec:scriexist}
In this subsection let $\sd'\in\hat\cO$, and let $M$ be its maximal development. The sign of $\cc:=\hat\cc(\sd')$ is arbitrary. We use the notation of Section~\ref{sec:near} and Section~\ref{sec:far}. We have $\sfd=u_1-u$, with $u_1=0$ if $\cc\ge0$ and $u_1=3K_1\ell$ if $\cc<0$. When $\cc=0$, $u_\sharp<0$ can be taken arbitrarily close to 0. By $C_\sharp$ we denote constants which may depend on $\sd'$ and $u_\sharp$.

\emph{Coordinates near infinity.} Let $u_{-\infty}\in[-\infty,2u_3)$ be the infimum of the labels of the outgoing rays of $\cE$. By Proposition~\ref{prop:rect}(iii), the coordinates $(u,r,\omega)$ of $\iota(\cR_\sharp)$ and of $\cE$ agree on the overlap, and together they form a single coordinate system on $\iota(\cR_\sharp)\cup\cE$. If the smooth positive function $\mathsf r(u)$ is taken sufficiently large, then
\[
W:=\{(u,r,\omega):\ u_{-\infty}<u<u_\sharp,\ r>\mathsf r(u),\ \omega\in\Sph^2\}
\]
is an open subset of $M$ contained in $\iota(\cR_\sharp)\cup\cE$. Taking $(u,\Omega,\omega)$, with $\Omega:=1/r$, as coordinates on $W$, and adding to $W$ the set of all points with $\Omega=0$,
\[
\Scri_\sharp:=\{u_{-\infty}<u<u_\sharp\}\times\Sph^2
\]
we find that $W\cup\Scri_\sharp=\{0\le\Omega<1/\mathsf r(u)\}$ is a smooth manifold with boundary.

\emph{The frame.} Setting $\tg:=\Omega^2g_M$, $\tilde l:=\Omega^{-2}l$, $\tilde n:=n$ and $\tilde m:=\Omega^{-1}m$ on $W$, we see that $\tilde l$, $\tilde n$, $\tilde m$ form a null frame of $\tg$ ($\tg(\tilde l,\tilde n)=-1$, $\tg(\tilde m,\bar{\tilde m})=1$, and the other inner products vanish). In the coordinates $(u,\Omega,\omega)$ we have $r\pa_r=-\Omega\pa_\Omega$, so \eqref{eq:rectframe} gives
\begin{equation}\label{eq:frameinf}
\tilde l=-\pa_\Omega,\qquad\tilde n=\pa_u-\Omega^2U\,\pa_\Omega+\Omega\,(\bar p_1\eth+p_1\bar\eth),\qquad\tilde m=-\Omega p_0\,\pa_\Omega+p_+\eth+p_-\bar\eth.
\end{equation}
Since $\tg^{-1}=-\tilde l\otimes\tilde n-\tilde n\otimes\tilde l+\tilde m\otimes\bar{\tilde m}+\bar{\tilde m}\otimes\tilde m$, in order to show that $\tg$ extends up to $\Scri_\sharp$ as a locally Lipschitz continuous Lorentzian metric, it suffices to show that the coefficients in \eqref{eq:frameinf} extend as locally Lipschitz continuous functions and that $|p_+|^2-|p_-|^2$ is bounded from below by a positive number.

The weighted estimates alone (Proposition~\ref{prop:rect}) show only that $\psi_0$ decays at the rate $r^{-2\alpha}$, and they do not allow us to conclude that the coefficients are differentiable up to $\Omega=0$. We therefore prove faster decay in the following order. In the equation for $\psi_0$ in the direction of the label $u$, the right-hand side decays, apart from a bounded multiple of $\psi_0$ itself, at the rate $r^{-1-\alpha}$. Since $\psi_0=0$ for $u\le2u_3$, integrating in $u$ shows that $\psi_0$ itself decays at this rate. Inserting this into the equations along the rays, we find that $\varrho_0+1$ and $\varrho_2$ decay at the rate $r^{-1}$, and that the derivatives of the coefficients with respect to $\Omega$ are bounded.

\begin{lemma}\label{lem:infdecay}
On $\cR_\sharp$, for all $\mathsf Z^\beta$ with $|\beta|\le3$, we have
\begin{equation}\label{eq:psi0decay}
|\mathsf Z^\beta\psi_0|\le C_\sharp\,r^{-1-\alpha},\qquad|\mathsf Z^\beta(\varrho_0+1)|+|\mathsf Z^\beta\varrho_2|\le C_\sharp\,r^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Since $\sfd\ge\sfd_\sharp$, the quantity $\zeta=\sfd/r$ is bounded above and below by constant multiples of $r^{-1}$.

\emph{(1) The sizes that we use.} By Proposition~\ref{prop:rect}(ii) and conditions \ref{it:S1} and \ref{it:S2}, the following holds, including the derivatives by $\mathsf Z^\beta$ with $|\beta|\le N_1-6$. The quantities $\psi_0$, $\varrho_0+1$, $\varrho_2$ are at most $C_\sharp r^{-2\alpha}$, and $\psi_1,\psi_2$ are at most $C_\sharp r^{-\alpha}$. The quantities $\varrho_1,\beta,\mu_0,p_0,p_\pm$, $x_n,x_l,x_m$ and $\varphi_{ab}$ are at most $C_\sharp$. As stated after \eqref{eq:normcurv}, $\varphi_{lm}$ is a smooth function of these quantities, so it is also at most $C_\sharp$. The quantities $U,\gamma_\pm,p_1$ are at most $C_\sharp r$.

\emph{(2) $\psi_0$.} Multiplying the Bianchi identity for $j=0$ (\eqref{eq:bianchi}, \eqref{eq:bianchiW}) by $\zeta$, we obtain
\begin{multline*}
\bigl\{\pa_\sft+\zeta U\pa_X+\zeta(\bar p_1\eth+p_1\bar\eth)\bigr\}\psi_0=\zeta(2U+2\gamma_++2\gamma_--\mu_0)\psi_0+\zeta(p_0\pa_X+p_+\eth+p_-\bar\eth)\psi_1\\
-\zeta(2p_0+5\varrho_1+\beta)\psi_1+3\zeta\varrho_2\psi_2+\zeta^3(\varphi_{ml}x_m-2\varphi_{lm}x_m-\varphi_{mm}x_l).
\end{multline*}
The coefficient of the first term on the right-hand side, and the coefficients of $\pa_X$, $\eth$, $\bar\eth$ on the left-hand side, are bounded, including their derivatives by $\mathsf Z^\beta$, and the remaining terms on the right-hand side are at most $C_\sharp r^{-1-\alpha}$. From a point $q\in\cR_\sharp$, we follow the characteristic curve of the differential operator on the left-hand side in the direction of decreasing $\sft$. The range over which $\sft$ varies in $\cR_\sharp$ is bounded, so the change in $X$ is bounded as well. Hence, if $X(q)$ is larger than $X_0$ by more than a certain constant, the curve passes through $\cR_\sharp$ to the region $u\le2u_3$, and meanwhile $r$ is bounded above and below by constant multiples of $r(q)$. Since $\psi_0=0$ for $u\le2u_3$ (Proposition~\ref{prop:rect}(i)), Gronwall's inequality gives $|\psi_0|\le C_\sharp r^{-1-\alpha}$. When $X(q)$ is not large, $r(q)$ is bounded, and the claim is obvious. Applying $\mathsf Z^\beta$ to the equation and repeating the same argument for the resulting system for $|\beta|\le3$, we obtain the first inequality of \eqref{eq:psi0decay}.

\emph{(3) $\varrho_0+1$ and $\varrho_2$.} Set $\mathsf E_0:=r(\varrho_0+1)$ and $\mathsf E_2:=r\varrho_2$. From the equations along the rays (the first two equations of \eqref{eq:transport}) we obtain
\[
\pa_X\mathsf E_0=(\varrho_0+1)\mathsf E_0+\bar\varrho_2\mathsf E_2+r\zeta^4x_l^2,\qquad\pa_X\mathsf E_2=2(\varrho_0+1)\mathsf E_2+r\psi_0.
\]
The coefficients $\varrho_0+1$ and $\varrho_2$ are at most $C_\sharp r^{-2\alpha}$, and, by (2), $r\zeta^4x_l^2$ and $r\psi_0$ are at most $C_\sharp r^{-\alpha}$; all of them are integrable in $X$. Hence $\mathsf E_0$ and $\mathsf E_2$ are bounded. The same holds for the derivatives by $\mathsf Z^\beta$ with $|\beta|\le3$.
\end{proof}

\begin{lemma}\label{lem:infcoef}
The quantities $p_+$, $p_-$, $\Omega p_0$, $\Omega p_1$, $\Omega^2U$ extend, in the coordinates $(u,\Omega,\omega)$, to locally Lipschitz continuous functions on $W\cup\Scri_\sharp$. On $\Scri_\sharp$ we have $\Omega p_0=\Omega^2U=0$, and near each point of $\Scri_\sharp$ we have $|p_+|^2-|p_-|^2\ge\frac12$.
\end{lemma}
\begin{proof}
\emph{(1) The part in $\cE$.} The solution is spherically symmetric, $p_0=p_-=p_1=0$, and $p_+=r/R$. As stated in the paragraph of Section~\ref{subsec:farconst} on the labels of the rays in the development of $\sd_{\rm r}$, $p_+$ and $U$ are smooth functions of $u$ and $1/r$, up to and including $1/r=0$, and $p_+=1$ at $1/r=0$. Hence the claim holds.

\emph{(2) The part in $\iota(\cR_\sharp)$.} By (1) of the proof of Lemma~\ref{lem:infdecay}, the five quantities and their derivatives by $\pa_u=\sfd^{-1}\pa_\sft$ and by rotations are bounded. The operator $\pa_\Omega$ at fixed $u,\omega$ is equal to $-r\pa_X$. From the equations along the rays (the last five equations of \eqref{eq:transport}) and from $\mathsf E_0=r(\varrho_0+1)$, $\mathsf E_2=r\varrho_2$ in the proof of Lemma~\ref{lem:infdecay}, we obtain
\begin{equation}\label{eq:dframeinf}
\begin{gathered}
\pa_\Omega p_+=-(\mathsf E_0p_++\mathsf E_2\bar p_-),\qquad\pa_\Omega p_-=-(\mathsf E_0p_-+\mathsf E_2\bar p_+),\\
\pa_\Omega(\Omega p_0)=2p_0-(\varrho_0+1)p_0-\varrho_2\bar p_0+\varrho_1,\qquad\pa_\Omega(\Omega p_1)=-(\bar\varrho_1p_-+\varrho_1\bar p_+),\\
\pa_\Omega(\Omega^2U)=\Omega\,(2U+\gamma_+-\bar\varrho_1p_0-\varrho_1\bar p_0).
\end{gathered}
\end{equation}
All the right-hand sides are bounded. Hence the five quantities extend to locally Lipschitz continuous functions up to and including $\Omega=0$. Since $p_0$ and $\Omega U$ are bounded, $\Omega p_0$ and $\Omega^2U$ vanish at $\Omega=0$. We have $|p_+-1|+|p_-|\le C(\hat\eps+\zeta)$, and $\zeta\to0$ near $\Scri_\sharp$, so if $\hat\eps$ is small, then $|p_+|^2-|p_-|^2\ge\frac12$ there.
\end{proof}

\begin{proposition}\label{prop:scri}
Let $\sd'\in\hat\cO$, and let $M$ be its maximal development. Then $\Scri_\sharp$ is a future null infinity of $M$. When $\hat\cc(\sd')=0$, the union $\Scri_0:=\{u_{-\infty}<u<0\}\times\Sph^2$ obtained as $u_\sharp$ approaches 0 is also a future null infinity of $M$.
\end{proposition}
\begin{proof}
We give the proof for $\Scri_\sharp$. When $\hat\cc(\sd')=0$, the coordinates for different $u_\sharp$ agree on the overlap (Proposition~\ref{prop:rect}(iv)). The space $M\cup\Scri_0$ is the increasing union of the spaces $M\cup\Scri_\sharp$ for a sequence of $u_\sharp$ tending to 0, and any two points belong to one of these; hence $M\cup\Scri_0$ is also Hausdorff and covered by countably many coordinate neighborhoods. The remaining conditions of Definition~\ref{def:scri}, except for (c), are local, so the same proof applies to $\Scri_0$. As the proof below shows, (c) concerns only the part whose labels are smaller than a number $u_{\cK}<2u_3$ determined by the given compact set. This part is contained in every $\Scri_\sharp$, so (c) holds for $\Scri_0$ as well.

\emph{(a).} $\tilde M:=M\cup\Scri_\sharp$ is obtained by gluing $M$ and $W\cup\Scri_\sharp$ along $W$. The space $\tilde M$ is Hausdorff. Otherwise there would be a sequence of points of $W$ which converges in $M$ and along which $r\to\infty$, contradicting Lemma~\ref{lem:farclosed}. Moreover, $\tilde M$ is the union of two open sets each covered by countably many coordinate neighborhoods, so it is covered by countably many coordinate neighborhoods. We extend $\Omega=1/r$ to a positive smooth function on $M$ without changing it near $\Scri_\sharp$, and set $\tg:=\Omega^2g_M$. By \eqref{eq:frameinf} and Lemma~\ref{lem:infcoef}, $\tg$ extends up to $\Scri_\sharp$ as a locally Lipschitz continuous Lorentzian metric.

\emph{(b).} From \eqref{eq:frameinf} we have $\tilde l(\Omega)=-1$, $\tilde n(\Omega)=-\Omega^2U$ and $\tilde m(\Omega)=-\Omega p_0$. By Lemma~\ref{lem:infcoef}, the latter two vanish on $\Scri_\sharp$, and $\tg^{-1}(d\Omega,d\Omega)=2\Omega^2(|p_0|^2-U)$ also vanishes on $\Scri_\sharp$. A future-directed causal vector can be written as $a\tilde l+b\tilde n+\bar c\,\tilde m+c\,\bar{\tilde m}$ with $a,b\ge0$, so $d\Omega(v)=-a\le0$ on $\Scri_\sharp$.

\emph{(c).} On $\Scri_\sharp$ we have $\nu=\tilde n=\pa_u+\Omega(\bar p_1\eth+p_1\bar\eth)|_{\Omega=0}$. The angular components are bounded for $u\ge2u_3$ and vanish for $u\le2u_3$. Hence, along every generator followed to the past, $u$ decreases at a constant rate and $u\to u_{-\infty}$. Let $\cK\subset\Sigma$ be a compact set, and let $\cK\subset\{|x|\le R_{\cK}\}$ with $R_{\cK}>R_4$. If $u_{\cK}$ denotes the label of the outgoing rays emanating from the sphere $|x|=R_{\cK}+1$ of $\Sigma$, then $u_{\cK}>u_{-\infty}$. The labels decrease outward, and the label of the outgoing rays emanating from the sphere $|x|=R_4$ is less than $-2\sfd_0$ (condition~\ref{it:R4} and Lemma~\ref{lem:cE}(iii)), so that $u_{\cK}<-2\sfd_0<2u_3$. Hence the points of $W$ with $u<u_{\cK}$ belong to $\cE$, and a causal curve followed to the past from such a point reaches $\Sigma$ at a point with $|x|\ge R_{\cK}+1$. Since $\Sigma$ is a Cauchy hypersurface and meets a causal curve only once, the point from which the curve was followed does not belong to $J^+(\cK)$. Since $\{u<u_{\cK}\}$ is an open subset of $W\cup\Scri_\sharp$, the points of $\Scri_\sharp$ with $u<u_{\cK}$ do not belong to the closure of $J^+(\cK)$.
\end{proof}
When $\hat\cc(\sd')\ge0$, we do not establish whether this infinity is future complete (for $\sd_{\rm r}$, it is not complete in the sense of Definition~\ref{I:def:scri}; see \ref{it:scri} of Theorem~\ref{thm:reference}). When $\hat\cc(\sd')<0$, $\Scri_\sharp$ represents only the part of infinity whose labels are smaller than $u_\sharp$. Nevertheless, $M$ has a complete future null infinity in the sense of Definition~\ref{I:def:scri}, which is a condition on $M$ alone and does not need a boundary beyond $u_\sharp$ (Theorem~\ref{thm:global}(iii)).

The light rays of Lemma~\ref{lem:escape}, which reach future null infinity in the sense of Section~\ref{subsec:farresult}, have end points on $\Scri_\sharp$. Indeed, by the proof of that lemma, such a ray is contained, from some point on, in the part $2u_3\le u\le u_{\rm e}<u_\sharp$ of $\iota(\cR_\sharp)$, and $r\to\infty$ along it (when $\hat\cc(\sd')=0$, both $u_{\rm e}$ and $u_\sharp$ are chosen depending on $i$, as in Section~\ref{subsec:fardecomp}). By \eqref{eq:frameinf} and Lemma~\ref{lem:infcoef}, the derivatives of the function $u-\Omega$ along $\tilde l$, $\tilde n$, $\tilde m$ are 1, 1, 0 on $\Scri_\sharp$. Hence, near the compact part $2u_3\le u\le u_{\rm e}$ of $\Scri_\sharp$, this function increases along future-directed causal curves at a rate of at least a positive constant per unit length. Since it is bounded, the ray has finite length there and converges to a point of $\Scri_\sharp$. Thus the points from which these rays emanate (Theorem~\ref{thm:far}(ii), Corollary~\ref{cor:largevis}) are visible from $\Scri_\sharp$ in the sense of Definition~\ref{def:visible} as well.

\subsection{When \texorpdfstring{$\hat\cc=0$}{c=0}, all points are visible from infinity}\label{subsec:allvis}
In this subsection let $\sd'\in\hat\cO$ with $\hat\cc(\sd')=0$. The comparison solution is $\cU[0]$, that is, the self-similar solution, and for every natural number $i$ there is the $J_i$ of Lemma~\ref{lem:Jn}. Since the regions and labels of Section~\ref{subsec:fardecomp} depend on $i$, we write them as $\cA^i_1$, $\cA^i_2$, $\cA^i_3$, $\cA^i_4$, $u^i_{\rm e}$. As $i\to\infty$, $u^i_{\rm e}\to0$. The maps $\iota$ for different $i$ agree on the common parts of their domains (Lemma~\ref{lem:usharp} and its proof, Proposition~\ref{prop:rect}(iv)). We construct a curve from a point $z$ to the future of $\Sigma$ to future null infinity. In every case, starting from $z$, we proceed along a curve slightly slower than the radial outgoing light of the self-similar solution, and once we enter the region $\iota(\cR_\sharp)\cup\cE$ extending to infinity, we follow an outgoing ray.

\begin{lemma}[Curves leaving the vicinity of the center]\label{lem:slowout}
If $z\in\cA^i_1$, then either $z\in\sj(\cS)$, or there is a future-directed timelike curve from $z$ to a point of $\sj(\cS)\cap\cA^{i+2}_1$.
\end{lemma}
\begin{proof}
\emph{(1) The curve to follow.} In the coordinates $(s,\by)$ of the self-similar solution, we consider, away from $\by=0$,
\[
\frac{d\by}{ds}=\bfa+(1-\kappa_3)\,\mathsf n,\qquad\kappa_3:=\frac1{2S}.
\]
Here $\mathsf n$ is the unit vector with respect to $\gamma$ pointing radially outward. From a point at the center we choose one direction and proceed. By \eqref{eq:causal}, the solution curves are future-directed timelike curves of the self-similar solution. Since $\bfa$ points outward, the curve proceeds outward by at least $1-\kappa_3$, measured in length with respect to $\gamma$, while $s$ advances by 1. Since $S$ is at least 1 plus the length with respect to $\gamma$ from the center to $|\by|=Y$ (see the place in Section~\ref{sec:renorm} where $S$ is fixed) and $(1-\kappa_3)(S-\frac12)\ge S-1$, the curve, started at any point with $|\by|\le Y$, reaches $|\by|=Y$ by the time $s$ has advanced by $S-\frac12$. By Lemma~\ref{lem:early} and the bound $\norm{u_k}_{\jj}\le C(\frac34)^k\eps_0$ of Proposition~\ref{prop:critical}, $g_M$ pulled back by $j_-$ and by all $J_k$ is equal, in units of the shrinking length, to the metric of the self-similar solution up to an error of at most $C\eps_0$. Hence, if $\eps_0$ is small, the images of the curve under $j_-$ and $J_k$ are timelike curves in $M$.

\emph{(2) Reaching $\sj(\cS)$.} We may assume that $z\notin\sj(\cS)$. The point $z$ belongs to the image of $j_-$ or to the image of $J_k$ for some $k\le i$ (to its part $0\le s\le S$ if $k=i$). We follow the curve of (1) from $z$. In the image of $J_k$, once the curve reaches the hypersurface $J_{k+1}(\{0\}\times\bar B)$ near $s=S$ (Lemma~\ref{lem:Jn}(iii)), we switch there to the curve of (1) in the coordinates of $J_{k+1}$ (if $z$ lies on this hypersurface or to its future from the outset, we use the coordinates of $J_{k+1}$ from the outset; by the proof of Lemma~\ref{lem:coreexit}, $z$ belongs to the image of $J_{k+1}$, with $s\le1+C\eta$ there, and with $s\le C\eta$ if $k=i$). In the image of $j_-$ we proceed in the same way with the hypersurface $J_0(\{0\}\times\bar B)$ and the coordinates of $J_0$. At the points of $\cA^{i+2}_1$ not belonging to $\sj(\cS)$ we have $|\by|<Y$ (see the proof of Lemma~\ref{lem:coreexit}). Hence, if the curve did not meet $\sj(\cS)\cap\cA^{i+2}_1$, then, by (1), it would leave $\cA^{i+2}_1$ before a second switch (before the first switch, if the coordinates of $J_{i+1}$ are used from the outset). At the point of exit, the coordinates in use would be those of $j_-$ or of some $J_{k'}$ with $k'\le i+1$, so this point would not belong to $J_{i+2}(\{S\}\times\bar B)$ (Lemma~\ref{lem:Jn}(iii)). By Lemma~\ref{lem:coreexit}, it would then belong to $\sj(\cS)$, which is a contradiction. Therefore the curve meets $\sj(\cS)\cap\cA^{i+2}_1$.
\end{proof}

\begin{proposition}\label{prop:allvisible}
Let $\hat\cc(\sd')=0$. All points of $J^+(\Sigma)$ are visible from the future null infinity $\Scri_0$. In particular, there is no closed trapped surface at all in $J^+(\Sigma)$.
\end{proposition}
\begin{proof}
The second statement follows from the first and Corollary~\ref{cor:hide}(ii). We prove the first. Let $z\in J^+(\Sigma)$.

\emph{(1) The location of $z$.} Let $q_i$ be the point at which the world line of the fluid particle of Proposition~\ref{prop:critical} passes through $J_i(\{0\}\times\bar B)$. By Proposition~\ref{prop:critical}(ii), $q_i\in J_i(\{0\}\times\{|\by|\le\delta_0\})$, so Lemma~\ref{lem:corefuture} and Lemma~\ref{lem:fardecomp} can be used with $\cF=I^+(q_i)$. There are only finitely many $i$ with $z\in I^+(q_i)$. Otherwise the compact set $J^+(\Sigma)\cap J^-(z)$ would contain infinitely many $q_i$, but the density at $q_i$ tends to infinity as $i\to\infty$. Hence, if $i$ is large, $z\in\cA^i_1\cup\iota(\cA^i_2)\cup\iota(\cA^i_3)\cup\iota(\cA^i_4)\cup\cE$.

\emph{(2) The case $z\in\iota(\cA^i_4)\cup\cE$.} The curve along which $u,\omega$ are constant and $r$ increases is a null geodesic, and it continues to all large $r$ (in $\cE$, by Lemma~\ref{lem:cE}(ii)). In $\tilde M=M\cup\Scri_0$, it reaches the point $(u(z),\omega(z))$ of $\Scri_0$. Hence $z$ is visible from $\Scri_0$.

\emph{(3) The case $z\in\iota(\cA^i_3)$.} If $r$ is increased with $u,\omega$ constant, one passes through $\cT$ and reaches a point with $X=\log r_0+2$. Since $-u\le\frac52|u_3|<\sfd_0$, that point belongs to $\iota(\cA^i_4)$ (Proposition~\ref{prop:rect}(i), (iii)), and we are reduced to (2).

\emph{(4) The case $z=\iota(p)$, $p\in\cA^i_2$.} First, let $\zeta(p)\le\frac78\theta$. By Lemma~\ref{lem:startregion}(ii), $z$ is also the image of a point $p'$ of $\cT$ with $X\le\log r_0+1$. If $u(p')\le2u_3$, then $z\in\cE$ (Proposition~\ref{prop:cone3}(iii)), and if $u(p')\ge2u_3$, then $z\in\iota(\cA^{i'}_3)$ for large $i'$ with $u^{i'}_{\rm e}\ge u(p')$. Hence we are reduced to (2) or (3).

Let $\zeta(p)>\frac78\theta$. Let $l$ and $n$ be the radial outgoing and ingoing null vectors of the frame of $\cU[0]$, and, within $\cU[0]$, follow the integral curve of $l+\kappa_2n$ from $p$ toward the future until $\zeta=\frac78\theta$. Here $\kappa_2>0$ is a small number chosen depending only on $\theta$. On $\cA^i_2$, $\zeta$ lies in a bounded range, and $U$, being a function of $\zeta$ alone, is bounded. Hence, if $\kappa_2$ is small, along the curve $r$ increases at a rate of at least $\frac12$ and $u$ increases at the rate $\kappa_2$. As long as $\zeta\ge\frac78\theta$, we have $r\le|u(p)|/(\frac78\theta)$, so the increase of $u$ is at most $\frac{16\kappa_2}{7\theta}|u(p)|$. If $\kappa_2$ is taken small, this is at most $\frac14|u(p)|$, and the curve reaches a point with $\zeta=\frac78\theta$ and $u\le\frac34u(p)<0$. If $i'\ge i$ is chosen so that $u^{i'}_{\rm e}>\frac34u(p)$, the curve is contained in $\cA^{i'}_2$.

We show that the image of this curve under $\iota$ is a timelike curve of $M$. The square with respect to $g_{\rm b}$ of $r$ times the tangent vector $l+\kappa_2n$ is $-2\kappa_2r^2$. In the self-similar solution, $re^{2s}$ is a function of $\zeta$ alone, so, measured in units of the shrinking length $e^{-2s}$, this is at most a negative constant depending only on $\theta$, and the components in the coordinates $(s,\by)$ are bounded. The map $\iota$ on $\cA_2$ is the restriction of the $\iota_{\cX}$ of Lemma~\ref{lem:embed} (Lemma~\ref{lem:startregion}), so by Lemma~\ref{lem:cauchy}(ii) the difference between $\iota^*g_M$ and $g_{\rm b}$ is, in units of the shrinking length, at most the product of $\hat\eps$ and a constant independent of $\sd'$ and $i'$. Hence, if $\eps_0$ is small, the curve is timelike with respect to $\iota^*g_M$ as well. At the point reached we have $\zeta=\frac78\theta$, so we are reduced to the first case.

\emph{(5) The case $z\in\cA^i_1$.} By Lemma~\ref{lem:slowout}, proceeding from $z$ toward the future, we reach a point $\sj(q_0)$, $q_0\in\cS$, of $\sj(\cS)$ (if $z\in\sj(\cS)$, we take $z$ to be this point). Since this point belongs to $\cA^{i+2}_1$, we have $\zeta(q_0)\ge2\theta$ and $\frac52u_3<u(q_0)<0$ (by (3) of the proof of Lemma~\ref{lem:fardecomp}), and hence $q_0\in\cA^{i'}_2$ if $i'$ is large. Since $\iota=\sj$ on $\cS$ (Lemma~\ref{lem:startregion}(i)), we are reduced to (4).
\end{proof}

\section{The corresponding singularity}\label{sec:corr}

In this section we define the singularity corresponding to the naked singularity of the reference solution and prove the main theorem. First we define the sequence of shrinking balls and the curves that reach the corresponding singularity, and establish their basic properties (Section~\ref{subsec:corrdef}). Next we show that, when $\cc(\sd)=0$, the chronological pasts of all these curves are equal, that is, the corresponding singularity is a single point (Section~\ref{subsec:onepoint}). Measured in units of the shrinking length, the flow of the self-similar solution spreads apart in every direction at a rate bounded from below by a positive constant. Hence, as one goes back to the past, the separation from a point on one curve to the past of another curve shrinks by at least a fixed factor with each step of the procedure. If $\cc(\sd)=0$, there is no limit to the number of steps, so this separation is zero. The main theorem follows from this and the results of the preceding sections (Section~\ref{subsec:corrproof}). Finally, we show that the distinction between the three cases, and the corresponding singularity when $\hat\cc=0$, do not depend on the choice of the balls (Section~\ref{subsec:corrrem}), and that the same conclusions are obtained by comparing, without using the sequence of balls, the fluid particles starting from the same point of $\Sigma$ (Section~\ref{subsec:particle}).

Let $\sd\in\cO$, $M$ and $\Sigma$ be as described at the beginning of Section~\ref{sec:visible}. Unless otherwise stated, the data outside $B_*$ are arbitrary.

\subsection{The shrinking balls and the definition of the corresponding singularity}\label{subsec:corrdef}
Developments of different initial data are different spacetimes, so the positions of singularities cannot be compared directly point by point. We therefore use the sequence of shrinking balls of Section~\ref{sec:renorm} to state precisely the definition explained in Section~\ref{subsec:corrintro}.

\emph{The sequence of balls.} Let $u_0:=\sfI(\sd)$, $u_{i+1}:=\sfR u_i$ be the sequence of Section~\ref{sec:renorm}. Here $u_i$ is the deviation from the self-similar solution when the development from $\sd$ is viewed at the place where $s$ has advanced by $iS$, the length is magnified by the factor $e^{2iS}$, and the solution is expressed in coordinates chosen by a fixed rule. If $\cc(\sd)\ne0$, we end the procedure at the smallest $i=n_{\rm e}(\sd)$ for which the size $|\sfz(u_i)|$ of the growing mode exceeds $\frac12\eta$. If $\cc(\sd)=0$, the procedure continues forever (Proposition~\ref{prop:c}). In what follows, $i$ runs over the range $0\le i\le n_{\rm e}(\sd)$ if $\cc(\sd)\ne0$, and over $i\ge0$ if $\cc(\sd)=0$. By $C$ we denote constants independent of $\sd$, $M$, $i$, $\eta$, $\eps_0$. We take $\eta$ in advance as small as is needed in this section (\ref{it:const1} of Section~\ref{subsec:constorder}). The function $\cc$ does not depend on the choice of $\eta$ (Proposition~\ref{prop:c}(v)).

\emph{The position in $M$.} Let $g_i$ be the metric of the solution whose value at $s=0$ is $u_i$. The $J_i$ of Lemma~\ref{lem:Jn} is a smooth embedding of a neighborhood of $[0,S+1]\times\bar B$ into $M$, with $J_i^*g_M=e^{-4iS}g_i$, and on $\{s=0\}$
\begin{equation}\label{eq:corrstep}
J_{i+1}=J_i\circ\theta_S\circ\Psi_{\alpha_i}.
\end{equation}
Here $\Psi_{\alpha_i}$ is a map for choosing the coordinates anew, and it is equal to the identity map for $|\by|\ge0.21$. The differences of $g_i$ and of the one-form of the fluid from those of the self-similar solution, and the difference between $\Psi_{\alpha_i}$ and the identity map, are at most $C\norm{u_i}_{\jj}$, including derivatives of order at most 2 (\eqref{eq:stepbd}). Moreover,
\begin{equation}\label{eq:corrsmall}
\norm{u_i}_{\jj}\le C\eta,\qquad\text{and if }\cc(\sd)=0,\quad\norm{u_i}_{\jj}\le C(\tfrac34)^i\eps_0
\end{equation}
(Proposition~\ref{prop:c}(iii), (iv)). The set $\sfS_i=J_i(\{0\}\times\bar B)$ is a compact acausal set contained in $D^+(B_*)$. When $0.21\le y_1\le0.215$, a causal curve followed to the past from a point of $J_i([0,S+1]\times\{|\by|\le y_1\})$ proceeds within this set, with $s$ decreasing, until it reaches $\sfS_i$ (Lemma~\ref{lem:Jn}(iv)).

\emph{Properties of the self-similar solution.} In the coordinates $(s,\by)$, the metric of the self-similar solution is $-ds^2+|d\by-\bfa\,ds|_\gamma^2$ multiplied by a positive function (\eqref{eq:conf}). Fluid particles move according to $d\by/ds=\bfa$, and future-directed causal curves satisfy $|d\by/ds-\bfa|_\gamma\le1$. Here $\bfa$ is a vector field pointing radially outward, and $a=|\bfa|_\gamma$ is positive for $0<y\le0.2455$; within this range, $a<1$ for $y<\Yc$ and $a>1$ for $y>\Yc$ (Proposition~\ref{prop:profile}(i)). Moreover, for $|\by|\le0.215$, $\bfa$ spreads apart in every direction at a rate of at least $\mu_0=0.398$ (\eqref{eq:mu0}).

\begin{definition}\label{def:balls}
We set $\mathfrak B_i:=J_i(\{0\}\times\{|\by|\le0.205\})$.
\end{definition}
The number $0.205$ is slightly larger than $\Yc=0.2021\ldots$. The set $\{y<\Yc\}$ is the inside of the past light cone of the point of the self-similar solution at which the density becomes infinite, so $\mathfrak B_i$, viewed with the length magnified by the factor $e^{2iS}$, is a ball slightly larger than this inside. The small ball $B_{\rm e}$ in the case $\cc(\sd)\ne0$ is $J_n(\{0\}\times\{|\by|\le r_{1/2}\})$ with $n=n_{\rm e}(\sd)$, and $|r_{1/2}-\Yc|\le C\eta$ (Theorem~\ref{thm:exit}(iv)).

\begin{lemma}\label{lem:balls}
If $\eta$ and $\eps_0$ are small, the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item $\mathfrak B_i$ is the image of a closed ball of $\R^3$ under a smooth embedding, and it is spacelike and acausal. We have $\mathfrak B_0\subset D^+(B_*)$ and $\mathfrak B_{i+1}\subset D^+(\mathfrak B_i)$, and if $\cc(\sd)\ne0$, then $B_{\rm e}\subset\mathfrak B_{n_{\rm e}(\sd)}$. Consequently,
\begin{equation}\label{eq:nested}
D^+(B_*)\supset D^+(\mathfrak B_0)\supset D^+(\mathfrak B_1)\supset\cdots
\end{equation}
and, if $\cc(\sd)\ne0$, all sets in this sequence contain $D^+(B_{\rm e})$.
\item The square root of the area of the boundary of $\mathfrak B_i$ lies between $C^{-1}e^{-2iS}$ and $Ce^{-2iS}$.
\item A future-directed causal curve from a point of $\sfS_i$ to a point of $\mathfrak B_{i+1}$ is contained in $J_i([0,S+1]\times\{|\by|\le0.206\})$. On the whole of this set, the density of the fluid lies between $C^{-1}e^{4iS}$ and $Ce^{4iS}$. The length (proper time) of this curve is at most $Ce^{-2iS}$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $\mathfrak B_i\subset\sfS_i$, and $J_i$ is an embedding, so $\mathfrak B_i$ is the image of a closed ball under a smooth embedding and is acausal. The metric induced by $g_i$ on $\{s=0\}$ is close to a positive function times $\gamma$, and hence it is positive definite. Thus $\mathfrak B_i$ is spacelike. When $\cc(\sd)\ne0$, we consider $\mathfrak B_{i+1}$ in the range $i+1\le n_{\rm e}(\sd)$.

By \eqref{eq:corrstep}, in the coordinates of $J_i$, $\mathfrak B_{i+1}$ is $\theta_S\circ\Psi_{\alpha_i}(\{0\}\times\{|\by|\le0.205\})$, and on it $|s-S|\le C\eta$ and $|\by|\le0.205+C\eta$. For $0.204\le y\le0.21$, $a$ is at least a constant larger than 1. Hence, if $\eta$ is small, along a future-directed causal curve of $g_i$, $|\by|$ increases in this range at a rate, with respect to $s$, of at least a positive constant. When we follow a causal curve to the past from a point of $\mathfrak B_{i+1}$, $|\by|$ keeps decreasing as long as it is at least $0.204$, and once it becomes smaller than $0.204$, it remains smaller than $0.204$. Since $S\ge1$, if $\eta$ is small, the curve reaches $\sfS_i$ at a point with $|\by|<0.205$, that is, at a point of $\mathfrak B_i$. Therefore $\mathfrak B_{i+1}\subset D^+(\mathfrak B_i)$. Since $\sfS_0\subset D^+(B_*)$, we have $\mathfrak B_0\subset D^+(B_*)$. Since $r_{1/2}<0.205$, we have $B_{\rm e}\subset\mathfrak B_{n_{\rm e}(\sd)}$. The relation \eqref{eq:nested} follows from Lemma~\ref{lem:dod}\ref{it:dod1}.

If a curve from a point of $\sfS_i$ to a point of $\mathfrak B_{i+1}$ is followed to the past from its end point, then, as we saw above, it reaches $\sfS_i$ passing through $J_i([0,S+1]\times\{|\by|\le0.206\})$. Since $\sfS_i$ is acausal, the point reached is the initial point. This gives the first part of (iii). The differences of $g_i$ and of the one-form of the fluid from those of the self-similar solution are small, so, measured with $g_i$, the density on the set in (iii) and the area of the boundary of $\mathfrak B_i$ are bounded above and below by positive constants, and the length of causal curves along which the difference of the values of $s$ is at most $S+1$ is bounded. Lengths measured with $g_M$ are $e^{-2iS}$ times these lengths, and the density is $e^{4iS}$ times as large. This gives (ii) and the second part of (iii).
\end{proof}

\begin{definition}\label{def:corr}
Let $\varphi$ be a future-inextendible causal curve in $M$. We say that $\varphi$ \emph{reaches the corresponding singularity}, that is, the singularity corresponding to the naked singularity of the reference solution, if the following holds.
\begin{enumerate}[label=(\alph*),nosep]
\item When $\cc(\sd)\ne0$: from some point on, $\varphi$ is contained in $D^+(B_{\rm e})$.
\item When $\cc(\sd)=0$: for every $i\ge0$, $\varphi$ is contained, from some point on, in $D^+(\mathfrak B_i)$.
\end{enumerate}
When there is no such $\varphi$, we say that \emph{there is no corresponding singularity}.
\end{definition}
By \eqref{eq:nested}, in both cases this condition is the same as ``for every ball obtained by the above procedure (including $B_{\rm e}$ when $\cc(\sd)\ne0$), $\varphi$ is contained, from some point on, in the region determined by the data on that ball alone''. This condition expresses that the point which would be the destination of $\varphi$ is not in $M$. The reason for this (the density becomes infinite, the solution loses its smoothness, and so on) is not determined by this condition alone. When $\cc(\sd)=0$, we show in Lemma~\ref{lem:cross} that the length of $\varphi$ from any of its points up to its end is finite and that the density becomes infinite along $\varphi$. We do not establish what the reason is when $\cc(\sd)>0$ (Section~\ref{subsec:limits}), but we show below that $\varphi$ is hidden whatever the reason may be.

When $\cc(\sd)=0$, we require the condition for all $i$ because the condition for a single ball would also admit curves that reach the light cone emanating from the corresponding singularity. For example, in the development of $\sd_{\rm r}$, a curve along which the area radius $R$ is fixed at a small positive number and $t\to0$ stays in $D^+(\mathfrak B_0)$, by the expression for $D^+(\mathfrak B_0)$ in the proof of Lemma~\ref{lem:refpoint}, but it does not satisfy $(t,R)\to(0,0)$.

\begin{definition}\label{def:naked}
We say that the corresponding singularity is \emph{naked} if $M$ has a future null infinity $\Scri$ and there is a curve reaching the corresponding singularity all of whose points are visible from $\Scri$. We say that the corresponding singularity is \emph{hidden} if, for every future null infinity $\Scri$ of $M$ and every curve reaching the corresponding singularity, the curve has a point beyond which none of its points is visible from $\Scri$.
\end{definition}
If a point of a curve is visible from $\Scri$, then all earlier points are also visible from $\Scri$. Hence the corresponding singularity is hidden if and only if it is not naked. The case in which no curve reaches the corresponding singularity, and the case in which $M$ has no future null infinity, are also formally included in ``hidden''. When $\cc(\sd)<0$ we show that there is no corresponding singularity at all, so we distinguish this case by writing ``there is no corresponding singularity''.

\begin{lemma}\label{lem:refpoint}
Let $M$ be the maximal development of $\sd_{\rm r}$, and represent $J^+(\Sigma)$ by the range $\{R\ge0,\ \tS(R)\le t<0\}$ of the coordinates $(t,R)$ and the angles (\ref{it:refb} of Section~\ref{subsec:fardata}). A future-inextendible causal curve in $M$ reaches the corresponding singularity in the sense of Definition~\ref{def:corr} if and only if $(t,R)\to(0,0)$ along it.
\end{lemma}
\begin{proof}
We have $\cc(\sd_*)=0$, and for every $i$, $u_i=0$, $\alpha_i=0$, and $g_i$ is the metric of the self-similar solution. Since $R_\sharp$ is large, the solution is equal to the self-similar solution in the range $t\ge-1$ (\ref{it:refc} of Section~\ref{subsec:fardata}). Hence $\mathfrak B_i=\{t=-e^{-iS},\ R\le0.205\,e^{-2iS}\}$. Let $R=R_{(i)}(t)$ be the ingoing radial null geodesic emanating from its boundary. The radial velocity of a causal curve lies between the velocities of ingoing and outgoing light, so $D^+(\mathfrak B_i)=\{-e^{-iS}\le t<0,\ R\le R_{(i)}(t)\}$. The map $(t,R)\mapsto(ct,c^2R)$, $c>0$, takes null geodesics of the self-similar solution to null geodesics, so $R_{(i)}(t)=e^{-2iS}R_{(0)}(e^{iS}t)$.

We show that $R_{(0)}$ extends to a positive continuous function on $[-1,0]$. Since $0.205>\Yc$, $y=R/t^2$ keeps increasing along this null geodesic, and $y\ge0.21$ after $s$ has advanced by a finite amount. Beyond that, $\tau=1/y$ approaches 0 exponentially fast in $s$, and from $\log R=-2s-\log\tau$ we obtain
\[
\frac{d\log R}{ds}=-2+c_-,\qquad|c_--2|\le C\tau
\]
(Lemma~\ref{lem:cmp}, \eqref{eq:outrays}). The right-hand side is integrable, so $R_{(0)}$ converges to a positive number as $t\to0$, that is, as $s\to\infty$.

Hence there is $C$ such that $R_{(i)}\le Ce^{-2iS}$, and $R_{(i)}$ is bounded from below by a positive number on $[-e^{-iS},0]$. By the former inequality, $(t,R)\to(0,0)$ along a curve which, for every $i$, is contained in $D^+(\mathfrak B_i)$ from some point on. By the latter property, $D^+(\mathfrak B_i)$ contains a neighborhood of $(0,0)$ in $\{t<0,\ R\ge0\}$, so the converse follows.
\end{proof}

\subsection{When \texorpdfstring{$\cc(\sd)=0$}{c=0}, the corresponding singularity is a single point}\label{subsec:onepoint}
\begin{lemma}\label{lem:cross}
Let $\cc(\sd)=0$, and let $\varphi:[0,b)\to M$ be a future-directed curve reaching the corresponding singularity with $\varphi(0)\in J^+(\Sigma)$. Then there is $i_0$ such that, for every $i\ge i_0$, $\varphi$ meets $\mathfrak B_i$ at exactly one point $\varphi(h_i)$, with $h_i<h_{i+1}$ and $h_i\to b$. On $\varphi([h_i,h_{i+1}])$ the density is at least $C^{-1}e^{4iS}$, and the length of this part is at most $Ce^{-2iS}$. In particular, the density becomes infinite along $\varphi$, and the length up to its end is finite. If $\varphi(0)\in\Sigma$, one can take $i_0=0$.
\end{lemma}
\begin{proof}
If $\varphi(0)\in D^+(\mathfrak B_i)$, then $J^-(\varphi(0))$ contains a point of $\mathfrak B_i$, and by Lemma~\ref{lem:balls}(iii) the density there is at least $C^{-1}e^{4iS}$. Since $\Sigma$ is a Cauchy hypersurface, $J^+(\Sigma)\cap J^-(\varphi(0))$ is compact, and the density is bounded on it. Hence there are only finitely many such $i$, and there is $i_0$ such that $\varphi(0)\notin D^+(\mathfrak B_i)$ for $i\ge i_0$. If $\varphi(0)\in\Sigma$, this is the case for all $i$, since $\mathfrak B_i\subset J^+(\Sigma)\setminus\Sigma$ and $\Sigma$ is acausal. By Lemma~\ref{lem:dod}\ref{it:dod3}, if $i\ge i_0$, then $\varphi$ meets $\mathfrak B_i$ at exactly one point $\varphi(h_i)$. Since $\varphi(h_{i+1})\in\mathfrak B_{i+1}\subset D^+(\mathfrak B_i)$, applying the same property to $\varphi|_{[0,h_{i+1}]}$ gives $h_i\le h_{i+1}$. In the coordinates of $J_i$, $\mathfrak B_i$ lies at $s=0$ and $\mathfrak B_{i+1}$ lies near $s=S$, and they are disjoint, so $h_i<h_{i+1}$. The statements about the part $[h_i,h_{i+1}]$ follow from Lemma~\ref{lem:balls}(iii). If $h_i$ converged to a number smaller than $b$, the density would be unbounded there, contradicting the continuity of $\varphi$. Hence $h_i\to b$.
\end{proof}

Let $\cc(\sd)=0$, and let $\mathsf o$ be the world line of the fluid particle of Proposition~\ref{prop:critical}. If $q_i=J_i(0,\mathsf b_i)$ is the point at which $\mathsf o$ passes through $\sfS_i$, then $|\mathsf b_i|\le C(\frac34)^i\eps_0$ (Proposition~\ref{prop:critical}(ii)). Since $\eps_0$ is small, $q_i\in\mathfrak B_i$. The density at $q_i$ tends to infinity as $i\to\infty$, so every point of $\mathsf o$ lies to the past of some $q_k$. If $k>i$, then $q_k\in D^+(\mathfrak B_i)$ by \eqref{eq:nested}, so Lemma~\ref{lem:dod}\ref{it:dod2} shows that the part of $\mathsf o$ beyond $q_i$ is contained in $D^+(\mathfrak B_i)$. Hence $\mathsf o$ reaches the corresponding singularity.

The next lemma says the following. For every causal curve reaching a point $p$ and every point $\bar p$ near $p$, there is a causal curve reaching $\bar p$ such that, when the two curves are followed to the past from $\sfS_{i+1}$ to $\sfS_i$, the separation between them, measured in units of the shrinking length, shrinks by at least a fixed factor. For the world lines of the two fluid particles through $p$ and $\bar p$ the same holds. The idea is as follows. We copy the curve reaching $p$ to a neighboring place, keeping the speed and the direction relative to the flow, and thereby construct a curve reaching $\bar p$. The change in the separation between the two curves is determined by the spreading of the flow $\bfa$, and by \eqref{eq:mu0} it is at least $\mu_0$ times the separation. We denote by $\mathrm{dist}_i$ the distance, with respect to the metric $\gamma$, between the values of the coordinate $\by$ of $J_i$ at two points of $\sfS_i$ (the infimum of the lengths of curves in $\bar B$).

\begin{lemma}\label{lem:contract}
There is $\rho_*>0$, determined by the self-similar solution alone, such that, if $\eps_0$ is small, the following holds for all $\sd\in\cO$ with $\cc(\sd)=0$ and all $i\ge0$. Let $p\in\mathfrak B_{i+1}$, $\bar p\in\sfS_{i+1}$ and $D:=\mathrm{dist}_{i+1}(p,\bar p)\le\rho_*$.
\begin{enumerate}[label=(\roman*),nosep]
\item For every $q\in\sfS_i\cap J^-(p)$, there is $\bar q\in\sfS_i\cap J^-(\bar p)$ with $\mathrm{dist}_i(q,\bar q)\le e^{-\mu_0S/2}D$.
\item If $q$ and $\bar q$ are the points at which the world lines of the fluid particles through $p$ and $\bar p$, respectively, meet $\sfS_i$, then $\mathrm{dist}_i(q,\bar q)\le e^{-\mu_0S/2}D$.
\end{enumerate}
\end{lemma}
\begin{proof}
We take $\rho_*$ small, depending only on the self-similar solution, so that the following two properties hold. First, $2\rho_*$ is smaller than the distance, with respect to $\gamma$, between the two spheres $\{|\by|=0.206\}$ and $\{|\by|=0.215\}$. Second, there is only one shortest geodesic of $\gamma$ joining a point of $\{|\by|\le0.206\}$ to a point whose distance from it with respect to $\gamma$ is at most $2\rho_*$, and this geodesic depends smoothly on both end points.

Set $\epsilon_i:=C(\frac34)^i\eps_0$. In the coordinates of $J_i$, $g_i$ can be written as the product of a positive function and $-\mathsf N^2ds^2+|d\by-\bb\,ds|_{\gamma'}^2$. Here $\mathsf N$ is a positive function, $\bb$ and $\gamma'$ are a vector field and a Riemannian metric depending on $s$, and $\mathsf N-1$, $\bb-\bfa$, $\gamma'-\gamma$ are at most a constant multiple of $\epsilon_i$, including derivatives of order at most 2. Hence, if $\eps_0$ is small, the above two properties of $\rho_*$, with $2\rho_*$ replaced by $\frac32\rho_*$, also hold for $\gamma'(s)$, for all $i$ and $s$. Future-directed causal curves satisfy $|d\by/ds-\bb|_{\gamma'}\le\mathsf N$.

Let $(s_1,\by_1)$ and $(\bar s_1,\bar\by_1)$ be the coordinates of $p$ and $\bar p$. From \eqref{eq:corrstep} and the estimate of the difference between $\Psi_{\alpha_i}$ and the identity map, we have $|s_1-S|\le C\epsilon_i$, $|s_1-\bar s_1|\le C\epsilon_iD$, and the distance between $\by_1$ and $\bar\by_1$ is at most $(1+C\epsilon_i)D$.

\emph{The copied curve in (i).} By Lemma~\ref{lem:balls}(iii), a causal curve from $q$ to $p$ lies in the part $|\by|\le0.206$ of the image of $J_i$. We write it as $\by(s)$, $0\le s\le s_1$. Set $s_2:=\min(s_1,\bar s_1)$. For $s_2\le s\le\bar s_1$, let $\bar\by(s)$ be the solution of $d\bar\by/ds=\bb$ with $\bar\by(\bar s_1)=\bar\by_1$ (if $\bar s_1\le s_1$, we set $\bar\by(s_2)=\bar\by_1$). The distance between $\by(s_2)$ and $\bar\by(s_2)$ is at most $(1+C\epsilon_i)D$.

For $s\le s_2$, let $\bar\by(s)$ be the solution of
\[
\frac{d\bar\by}{ds}=\bb(s,\bar\by)+\frac{\mathsf N(s,\bar\by)}{\mathsf N(s,\by(s))}\,P_s\Bigl(\frac{d\by}{ds}-\bb(s,\by(s))\Bigr).
\]
Here $P_s$ is the parallel transport along the shortest geodesic of the metric $\gamma'(s)$ from $\by(s)$ to $\bar\by(s)$. The right-hand side is smooth in $\bar\by$ and measurable and bounded in $s$, so there is a unique absolutely continuous solution as long as the distance between the two points is at most $\frac32\rho_*$. Parallel transport does not change lengths, so $|d\bar\by/ds-\bb(s,\bar\by)|_{\gamma'}\le\mathsf N(s,\bar\by)$, and $\bar\by(s)$ represents a future-directed causal curve reaching $\bar p$.

\emph{The change of the separation in (i).} Let $D(s)$ be the distance between $\by(s)$ and $\bar\by(s)$ with respect to $\gamma'(s)$. If $D(s)=0$ for some $s$, then $\bar\by=\by$ for smaller $s$ by the uniqueness of solutions, and the statement is obvious. In what follows let $D(s)>0$. The shortest geodesic is contained in $\{|\by|\le0.215\}$. Let $T$ be its unit tangent vector pointing from $\by(s)$ to $\bar\by(s)$, let $\nabla'$ be the covariant derivative of $\gamma'(s)$, and set $w:=d\by/ds-\bb(s,\by(s))$. Parallel transport preserves the inner product with $T$, so the first variation formula for length gives, almost everywhere,
\[
\frac{dD}{ds}=\int\gamma'(\nabla'_T\bb,T)+\frac12\int(\pa_s\gamma')(T,T)+\Bigl(\frac{\mathsf N(s,\bar\by)}{\mathsf N(s,\by)}-1\Bigr)\gamma'(w,T).
\]
Here the integrals are along the geodesic, and the last inner product is taken at the point $\by(s)$.
\begin{itemize}[nosep]
\item By \eqref{eq:mu0}, the first term is at least $(\mu_0-C\epsilon_i)D$.
\item Since $\gamma$ does not depend on $s$, we have $|\pa_s\gamma'|\le C\epsilon_i$, and the size of the second term is at most $C\epsilon_iD$.
\item The first derivatives of $\mathsf N-1$ are at most $C\epsilon_i$, and $|w|_{\gamma'}\le\mathsf N$, so the size of the third term is also at most $C\epsilon_iD$.
\end{itemize}
Hence
\[
\frac{dD}{ds}\ge(\mu_0-C\epsilon_i)D.
\]
Therefore $D(s)$ decreases as $s$ decreases, and $\bar\by(s)$ is defined down to $s=0$. Setting $\bar q:=J_i(0,\bar\by(0))$, we have, if $\eps_0$ is small,
\[
\mathrm{dist}_i(q,\bar q)\le(1+C\epsilon_i)\,e^{-(\mu_0-C\epsilon_i)s_2}(1+C\epsilon_i)D\le e^{-\mu_0S/2}D.
\]

(ii) World lines of fluid particles satisfy $d\by/ds=\bb_{\rm f}$ for a vector field $\bb_{\rm f}$ whose difference from $\bfa$, including derivatives of order at most 1, is at most $C\epsilon_i$. Hence the claim follows from the above computation with the term involving $w$ removed.
\end{proof}

\begin{proposition}\label{prop:onepoint}
Let $\cc(\sd)=0$. The chronological past $I^-(\varphi)$ of a curve $\varphi$ reaching the corresponding singularity (the union of the chronological pasts of the points of $\varphi$) is always equal to $I^-(\mathsf o)$. Conversely, if a future-inextendible causal curve $\varphi$ satisfies $I^-(\varphi)=I^-(\mathsf o)$, then $\varphi$ reaches the corresponding singularity.
\end{proposition}
It is standard to represent an end point of a spacetime, at a place where the smooth solution ends, by the chronological past of the curves going to it \cite[Section~6.8]{HawkingEllis}. This proposition says that, when $\cc(\sd)=0$, the corresponding singularity is, in this sense, the single point $I^-(\mathsf o)$. By Lemma~\ref{lem:refpoint}, for $\sd_{\rm r}$ it is $(t,R)=(0,0)$.
\begin{proof}
Set $\cP:=I^-(\mathsf o)$. First we show that $I^-(\varphi)=\cP$ for $\varphi$ reaching the corresponding singularity. Removing an initial part of $\varphi$, we may assume that $\varphi(0)\in J^+(\Sigma)$. We use the $i_0$ and $h_i$ of Lemma~\ref{lem:cross} and write $\varphi(h_i)=J_i(0,\by_i)$. Then $|\by_i|\le0.205$.

\emph{(1) $\cP$ is contained in $I^-(\varphi)$.} Let $\delta_0$ be the number in \eqref{eq:infuture}. Since $\eps_0$ is small, $|\mathsf b_i|\le\delta_0$ and $\sfS_{i+1}\subset J_i(\{|s-S|\le\frac14\}\times\bar B)$. By \eqref{eq:infuture}, $\varphi(h_{i+1})\in I^+(q_i)$ if $i\ge i_0$. Every point of $\mathsf o$ lies to the past of some $q_i$, so $\cP\subset I^-(\varphi)$.

\emph{(2) $\cP$ contains a ball of radius approximately $\Yc$.} We fix $\delta>0$ so that $\Yc+\delta<0.205$ and the distance with respect to $\gamma$ between the spheres $\{y=\Yc-\delta\}$ and $\{y=\Yc+\delta\}$ is at most $\rho_*$. We show that, if $\eps_0$ is small, then $J_i(0,\by)\in\cP$ for all $i\ge0$ and $|\by|\le\Yc-\delta$. In the self-similar solution, $a$ is at most a constant smaller than 1 for $|\by|\le\Yc-\delta$. Hence a curve which moves radially inward at a speed slightly slower than light reaches $|\by|\le\frac12\delta_0$ before $s$ has advanced by a fixed amount, and can be continued so as to stay in $|\by|\le\frac12\delta_0$ thereafter. If $\eps_0$ is small, the same can be done passing successively through the images of $J_i$, $J_{i+1}$, \dots. The number of images passed through is at most a number determined by $\delta$ and $S$ alone, so $\eps_0$ can be chosen independently of $i$. Hence there is a timelike curve from $J_i(0,\by)$ to a point of $J_k(\{0\}\times\{|\by|\le\delta_0\})$ for some $k>i$. By \eqref{eq:infuture}, $q_{k+1}\in\sfS_{k+1}$ lies in the chronological future of that point.

\emph{(3) $\varphi$ stays in a ball of radius approximately $\Yc$.} That is, $|\by_i|<\Yc+\delta$ if $i\ge i_0$. In the self-similar solution, $a$ is at least a constant larger than 1 for $\Yc+\delta\le y\le0.21$, so, if $\eps_0$ is small, along a future-directed causal curve $|\by|$ increases in this range at a rate, with respect to $s$, of at least a positive constant. The change in $|\by|$ caused by $\Psi_{\alpha_i}$ is at most $C\eps_0$. Hence, if $|\by_i|\ge\Yc+\delta$ for some $i\ge i_0$, then $|\by_i|>0.205$ before $i$ has increased by a fixed number, which contradicts $\varphi(h_i)\in\mathfrak B_i$.

\emph{(4) $I^-(\varphi)$ is contained in $\cP$.} Let $\bar\cP$ be the closure of $\cP$. The causal past of a point of $\bar\cP$ is contained in $\bar\cP$, and the chronological past of a point of $\bar\cP$ is contained in $\cP$. Let $d_i$ be the distance, with respect to $\mathrm{dist}_i$, from $\varphi(h_i)$ to $\bar\cP\cap\sfS_i$. By (2) and (3), $d_i\le\rho_*$ if $i\ge i_0$. Let $\bar p\in\bar\cP\cap\sfS_{i+1}$ be a point closest to $\varphi(h_{i+1})$. Applying Lemma~\ref{lem:contract}(i) with $p=\varphi(h_{i+1})$ and $q=\varphi(h_i)$, we obtain a point of $\sfS_i\cap J^-(\bar p)\subset\bar\cP$ whose distance from $\varphi(h_i)$ is at most $e^{-\mu_0S/2}d_{i+1}$. Hence $d_i\le e^{-\mu_0S/2}d_{i+1}$. Iterating this, we get $d_i\le e^{-k\mu_0S/2}\rho_*$ for all $k\ge0$, so $d_i=0$. Since $\bar\cP\cap\sfS_i$ is a closed set, $\varphi(h_i)\in\bar\cP$, and $I^-(\varphi(h_i))\subset\cP$. Since $h_i\to b$, we conclude that $I^-(\varphi)\subset\cP$.

\emph{(5) The converse.} Let $\varphi$ be a future-inextendible causal curve with $I^-(\varphi)=\cP$, and let $i\ge0$. Since $q_i\in\cP=I^-(\varphi)$, the points of $\varphi$ from some point on lie in the chronological future of $q_i$. Let $z$ be such a point, and take a sequence of points $z_k$ of $I^-(z)\cap I^+(q_i)$ converging to $z$. Since $z_k\in I^-(\varphi)=\cP$, $z_k$ lies to the past of some point of $\mathsf o$ beyond $q_i$. That point belongs to $D^+(\mathfrak B_i)$. Hence $z_k$ lies on a causal curve from the point $q_i$ of $\mathfrak B_i$ to a point of $D^+(\mathfrak B_i)$, and $z_k\in D^+(\mathfrak B_i)$ by Lemma~\ref{lem:dod}\ref{it:dod2}. Since $D^+(\mathfrak B_i)$ is closed (Lemma~\ref{lem:dod}\ref{it:dod4}), $z\in D^+(\mathfrak B_i)$.
\end{proof}

\subsection{Proof of the main theorem}\label{subsec:corrproof}
We first collect those parts of the main theorem that can be derived from the data on $B_*$ alone.

\begin{theorem}[What can be derived from the data on $B_*$ alone]\label{thm:corr}
Take $\eta$ and $\eps_0$ small. Let $\sd\in\cO$, and let $M$ be the maximal development of initial data equal to $\sd$ on $B_*$. The data outside $B_*$ are arbitrary.
\begin{enumerate}[label=(\roman*),nosep]
\item If $\cc(\sd)=0$, there are curves reaching the corresponding singularity, and their chronological pasts are all equal. Along each of them the density of the fluid becomes infinite, and the length from any point of the curve to its end is finite.
\item If $\cc(\sd)<0$, there is no corresponding singularity.
\item If $\cc(\sd)>0$, every curve reaching the corresponding singularity is contained, from some point on, in the future $J^+(B_+)$ of the ball $B_+$ whose boundary is the closed trapped surface $\pa B_+$. No point of $J^+(B_+)$ is visible from any future null infinity of $M$. Consequently, the corresponding singularity is hidden.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) That there is a curve $\mathsf o$ reaching the corresponding singularity was shown after Lemma~\ref{lem:cross}. The remaining statements follow from Lemma~\ref{lem:cross} and Proposition~\ref{prop:onepoint}.

(ii) By Theorem~\ref{thm:exit}(ii), no future-inextendible causal curve stays in $D^+(B_{\rm e})$.

(iii) The first part follows from Theorem~\ref{thm:exit}(iii). The second part is Corollary~\ref{cor:hide}(i).
\end{proof}

\begin{proof}[\textup{Proof of (1) to (4) of Theorem~\ref{thm:corrmain}}]
Let $\sd'\in\hat\cO$, and set $\sd:=\sd'|_{B_*}$. Since $\hat\cc(\sd')=\cc(\sd)$, Theorem~\ref{thm:corr} can be used.

(1) Let $\hat\cc(\sd')=0$. That the corresponding singularity is a single point, and the statements about the density and the length, are Theorem~\ref{thm:corr}(i). That all points of $J^+(\Sigma)$ are visible from the future null infinity $\Scri_0$ follows from Proposition~\ref{prop:scri} and Proposition~\ref{prop:allvisible}. The part of $\mathsf o$ from $\Sigma$ onward is a curve reaching the corresponding singularity, all of whose points are visible from $\Scri_0$, so the corresponding singularity is naked.

(2) The first part follows from Theorem~\ref{thm:corr}(ii), and the second from Theorem~\ref{thm:global}.

(3) Let $\hat\cc(\sd')>0$. That the corresponding singularity is hidden is Theorem~\ref{thm:corr}(iii). That $M$ has a future null infinity follows from Proposition~\ref{prop:scri}. The Cauchy hypersurface $\Sigma=\R^3$ of $M$ is not compact, $\Ric(k,k)\ge0$ for null vectors $k$, and $\pa B_+$ is a closed trapped surface. Hence, by the proof of Penrose's singularity theorem \cite[Section~8.2]{HawkingEllis}, among the future-directed, future-inextendible null geodesics orthogonal to $\pa B_+$ there is one that is not future complete. It is contained in $J^+(B_+)$.

(4) By (1), (2) and (3), the corresponding singularity is naked if and only if $\hat\cc(\sd')=0$. The remaining statements are Lemma~\ref{lem:extend}(iii).
\end{proof}

Parts (ii) and (iii) of Theorem~\ref{thm:corr} do not depend on the data outside $B_*$. Hence the statement on measure zero holds even without any condition outside $B_*$. Here $\tilde\cO$ is the set of all smooth initial data on $\R^3$ whose restrictions to $B_*$ belong to $\cO$ (Section~\ref{subsec:result}).

\begin{corollary}\label{cor:nofar}
Let $\mathfrak X$ be the separable Fr\'echet space of all pairs $(b,k)$ of smooth symmetric tensors on $\R^3$, with the topology of uniform convergence of the derivatives of all orders on every compact set, and set
\[
\mathfrak Z:=\bigl\{x\in\mathfrak X:\ x|_{B_*}\in\cO,\ \cc(x|_{B_*})=0\bigr\}.
\]
Then the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item Those initial data belonging to $\tilde\cO$ in whose maximal developments the corresponding singularity is naked all belong to $\mathfrak Z$.
\item $\mathfrak Z$ has measure zero in $\mathfrak X$, and it meets every line in the direction of $\hat\se$ in at most one point.
\item Take any $\sd'_1\in\tilde\cO$ and $R\ge R_3$, and let $\mathfrak X_1$ be the set of all elements of $\mathfrak X$ that are equal to $\sd'_1$ at every point with $|x|\ge R$. Then $\tilde\cO\cap\mathfrak X_1$ is a nonempty open set of $\mathfrak X_1$, and $\mathfrak Z\cap\mathfrak X_1$ has measure zero in $\mathfrak X_1$.
\item Let $x$ be a random variable with values in $\mathfrak X$, and let $r$ be a real random variable independent of $x$ which takes any single value with probability 0. Then the probability that $x+r\hat\se\in\mathfrak Z$ is 0.
\item $\tilde\cO$ does not have measure zero in $\mathfrak X$.
\end{enumerate}
\end{corollary}
Statement (5) of Theorem~\ref{thm:corrmain} is (i), (ii) and (iii) of this corollary. Taken together, (i), (ii) and (v) say that, although $\tilde\cO$ does not have measure zero, the set of all those of its data for which the corresponding singularity is naked is contained in a set of measure zero. The set $\tilde\cO$ is not an open set of $\mathfrak X$. Indeed, we require the energy density to be larger than the magnitude of the momentum density at all points far away, so arbitrarily close to any element of $\tilde\cO$ there are pairs that violate this somewhere far away. It is (iii) that states both openness and measure zero within one and the same space. As an example of (iv), if we take $x$ with values in the $\hat\cO$ with $\eps_0$ replaced by one half of it, and $r$ independent of $x$ and uniformly distributed on a short interval containing 0, then $x+r\hat\se$ always belongs to $\hat\cO$, and the probability that its corresponding singularity is naked is 0.
\begin{proof}
(i) Let $\sd'\in\tilde\cO$, and set $\sd:=\sd'|_{B_*}$. If $\cc(\sd)\ne0$, then by (ii) and (iii) of Theorem~\ref{thm:corr} there is no corresponding singularity or it is hidden, so it is not naked.

(ii) The restriction map $x\mapsto x|_{B_*}$ is continuous, $\cO$ is an open set, and $\{\cc=0\}$ is closed in $\cO$, so $\mathfrak Z$ is a Borel set. On $B_*$, $\hat\se$ is equal to $\se$. If both $x$ and $x+r\hat\se$ belong to $\mathfrak Z$, then Proposition~\ref{prop:c}(ii) gives $0=\cc(x|_{B_*}+r\se)=\cc(x|_{B_*})+r=r$. Hence every line in the direction of $\hat\se$ meets $\mathfrak Z$ in at most one point, and by Lemma~\ref{lem:line}, $\mathfrak Z$ has measure zero.

(iii) $\mathfrak X_1$ is the translate by $\sd'_1$ of the separable Fr\'echet space of all pairs that vanish for $|x|\ge R$. That an element of it belongs to $\tilde\cO$ is the same as saying that, on the compact set $\{|x|\le R\}$, the metric is positive definite and $E>|\bj|$, and that the restriction to $B_*$ belongs to $\cO$. This defines an open set of $\mathfrak X_1$, and $\sd'_1$ belongs to it. The support of $\hat\se$ is contained in $\{|x|<R_3\}$, so the second part follows from Lemma~\ref{lem:line} in the same way as (ii).

(iv) By (ii), for each value of $x$ there is at most one value of $r$ with $x+r\hat\se\in\mathfrak Z$, and the probability that $r$ takes that value is 0. Since $\mathfrak Z$ is a Borel set, Fubini's theorem shows that the probability that $x+r\hat\se\in\mathfrak Z$ is 0.

(v) is Lemma~\ref{lem:notnull} below.
\end{proof}
In the proofs of (i), (ii) and (iv) we used only (ii) and (iii) of Theorem~\ref{thm:corr}, the fact that one can move in the direction of $\hat\se$, and the continuity of the restriction to $B_*$. Therefore the same holds if, instead of $\mathfrak X$, we take a separable Fr\'echet space of smooth pairs that contains $\hat\se$ and in which convergence implies convergence in $\mathfrak X$, and consider only the initial data obtained by adding pairs belonging to it to $\sd_{\rm r}$. An example that preserves asymptotic flatness is the space of all smooth pairs $(b,k)$ such that, for every multi-index $\beta$, both $|x|^{1+|\beta|}\pa^\beta b$ and $|x|^{2+|\beta|}\pa^\beta k$ tend to 0 as $|x|\to\infty$, with the topology defined by the suprema over $\R^3$ of $(1+|x|)^{1+|\beta|}|\pa^\beta b|$ and $(1+|x|)^{2+|\beta|}|\pa^\beta k|$ for all $\beta$.

\begin{lemma}\label{lem:notnull}
$\tilde\cO$ does not have measure zero in $\mathfrak X$.
\end{lemma}
\begin{proof}
\emph{(1) What is to be shown.} $\tilde\cO$ is the intersection of countably many open sets, so it is a Borel set. Let $\mu$ be a Borel probability measure on $\mathfrak X$ with compact support $\cK$. It suffices to show that there is $z\in\mathfrak X$ with $\mu(\tilde\cO+z)>0$. We take one $w_0\in\cK$. We construct spherically symmetric initial data $\sd_0\in\tilde\cO$ and a neighborhood $U\subset\mathfrak X$ of $w_0$ such that
\begin{equation}\label{eq:notnull}
\sd_0+(w-w_0)\in\tilde\cO\qquad\text{if }\ w\in U\cap\cK.
\end{equation}
Then $\mu(\tilde\cO+(w_0-\sd_0))\ge\mu(U)>0$.

\emph{(2) The pair in the far region.} Since $\cK$ is compact, there is a continuous function $\Lambda\ge1$ of $|x|$ alone such that, for all $w\in\cK$, the magnitudes of the components of $w-w_0$ and of their derivatives of order at most 2 are at most $\Lambda$ at each point. Let $\epsilon>0$ be a small number, and let $\psi$ be a smooth positive function of $|x|$ alone such that the magnitudes of $\psi$ and of its derivatives of order at most 2 are at most $\epsilon\Lambda^{-1/2}$ at each point. For the pair whose metric and second fundamental form are both $\psi^{-2}|dx|^2$, we have
\[
\bj=0,\qquad16\pi E=6+4\psi\Delta\psi-6|\nabla\psi|^2
\]
(the derivatives on the right-hand side are those with respect to the flat metric $|dx|^2$). If $w-w_0$ is added to this pair, the size of the added part, measured with the metric $\psi^{-2}|dx|^2$, is at most $C\epsilon^2$, including covariant derivatives of order at most 2. Hence, if $\epsilon$ is taken small and fixed, then for $|x|\ge R_2+1$ and all $w\in\cK$, the metric is positive definite and $E>|\bj|$ even after the addition.

\emph{(3) Connecting the vicinity of $B_*$ with the far region.} We construct spherically symmetric initial data $\sd_0$ which are equal to $\sd_{\rm r}$ near $B_*$ and to the pair of (2) for $|x|\ge R_2+1$. We represent a spherically symmetric pair by functions of the length $l$ measured from the center, with metric $dl^2+\varrho^2d\Omega^2$ and second fundamental form $k_1dl^2+k_2\varrho^2d\Omega^2$ ($\varrho$ is the area radius, and the correspondence between $l$ and $|x|$ can be chosen freely). If we set $\nu_\pm:=\varrho'\pm\varrho k_2$ and denote by $j$ the radial component of $\bj$ (with a suitable sign), the constraint equations become
\[
4\pi\varrho(E\pm j)=\frac{1-\nu_+\nu_-}{2\varrho}\pm k_1\nu_\pm-\nu_\pm'.
\]
The condition $E>|\bj|$ is the same as the positivity of both right-hand sides. For each value of $\varrho,\nu_+,\nu_-$, this is a system of linear inequalities for $(k_1,\nu_+',\nu_-')$, so the set of all values satisfying it is convex. Hence one can pass smoothly between two values satisfying the condition while keeping the condition satisfied. In the direction of increasing $l$, we join the following three parts in order.
\begin{itemize}[nosep]
\item In $\sd_{\rm r}$ near the boundary of $B_*$, we have $\nu_\pm>0$ and $0<\nu_+\nu_-<1$. This is because $\varrho$ increases outward, and $1-\nu_+\nu_-$ is twice the mass inside the sphere divided by $\varrho$ and lies between 0 and 1 (\ref{it:trap} of Theorem~\ref{thm:reference}). We then move $(k_1,\nu_+',\nu_-')$ to $(0,0,-\mathsf n)$ with a large number $\mathsf n$, and decrease $\nu_-$ to a negative value within a short interval of $l$. Meanwhile $\varrho$ and $\nu_+$ hardly change, and $\nu_+\nu_-<1$, so both right-hand sides are positive.
\item Here we keep $\nu_+>0>\nu_-$. For any prescribed smooth change of $\nu_\pm$ that preserves these signs, both right-hand sides are positive if $k_1$ is taken large enough depending on that change. Since $\varrho'=\frac12(\nu_++\nu_-)$, $\varrho$ increases as long as we keep $\nu_+>|\nu_-|$. For the pair of (2), $k_1=k_2=1$ and $\varrho=|x|/\psi$, and $\psi$ and its derivatives are small, so $\nu_+>0>\nu_-$ for $|x|\ge R_2+1$, and the value of $\varrho$ at $|x|=R_2+1$ is larger than the value at the edge of $B_*$. We therefore increase $\varrho$ and then, in a short final interval, change $\nu_\pm$, so that $\varrho$ and $\nu_\pm$ take the values at the inner end of the third part below, which are close to those of the pair of (2) at $|x|=R_2+1$ (since $\varrho$ hardly changes in the final interval, its value can also be matched by choosing where this interval begins).
\item The part leading to the pair of (2) is constructed first, going inward from $|x|=R_2+1$. For the pair of (2) we have $\nu_+>0>\nu_-$ there, so if $k_1$ is taken large, $(k_1,0,0)$ also satisfies the condition. Using convexity once more, we move $(k_1,\nu_+',\nu_-')$, within a short interval of $l$, from the values of the pair of (2) to this $(k_1,0,0)$. In this interval $\varrho$ and $\nu_\pm$ hardly change.
\end{itemize}

\emph{(4) The neighborhood $U$.} The conditions that the metric is positive definite and $E>|\bj|$ for $|x|\le R_2+1$, and that the restriction to $B_*$ belongs to $\cO$, are open conditions on derivatives of finitely many orders on compact sets, and $\sd_0$ satisfies them. Hence there is a neighborhood $U$ of $w_0$ such that, if $w\in U$, then $\sd_0+(w-w_0)$ satisfies them as well. For $|x|\ge R_2+1$ we use (2), and therefore \eqref{eq:notnull} holds.
\end{proof}

\subsection{Independence of the choices made in the definition}\label{subsec:corrrem}
The balls $\mathfrak B_i$ and $B_{\rm e}$ of Definition~\ref{def:corr} depend on the numbers $S$, $\eta$, $0.205$ and on the choice of the coordinates, so they are not uniquely determined. Even if these are changed in such a way that the conditions of Section~\ref{sec:renorm} and Section~\ref{sec:exit} are satisfied, and $0.205$ is replaced by another number larger than $\Yc$ and smaller than $0.21$, Theorem~\ref{thm:corr} still holds, with the same proof (the numbers $0.204$ and $0.206$ used in the proofs are also replaced, by numbers in the same range slightly smaller and slightly larger than the number taken in place of $0.205$; $\eta$ is taken small depending on $S$, the choice of the coordinates and these numbers, and $R_\sharp$ and $\eps_0$ are taken accordingly). In this subsection we show, in addition, that the distinction between the three cases, and the corresponding singularity when $\hat\cc=0$, are determined in terms that do not use the balls.

\begin{corollary}\label{cor:intrinsic}
Let $\sd'\in\hat\cO$, and let $M$ be its maximal development.
\begin{enumerate}[label=(\roman*),nosep]
\item $\hat\cc(\sd')>0$ if and only if there is a closed trapped surface in $J^+(\Sigma)$.
\item $\hat\cc(\sd')=0$ if and only if there is no closed trapped surface in $J^+(\Sigma)$ and the density of the fluid is unbounded on $J^+(\Sigma)$.
\item $\hat\cc(\sd')<0$ if and only if there is no closed trapped surface in $J^+(\Sigma)$ and the density of the fluid is bounded on $J^+(\Sigma)$.
\end{enumerate}
\end{corollary}
\begin{proof}
If $\hat\cc(\sd')>0$, then $\pa B_+$ is a closed trapped surface in $J^+(\Sigma)$. If $\hat\cc(\sd')=0$, then there is no closed trapped surface by Proposition~\ref{prop:allvisible}, and the density becomes infinite along $\mathsf o$. If $\hat\cc(\sd')<0$, then there is no closed trapped surface by Corollary~\ref{cor:notrapped}, and the density is bounded by Theorem~\ref{thm:global}(i). The three cases are mutually exclusive, so the converses follow as well.
\end{proof}

When $\hat\cc(\sd')=0$, not only the distinction between the three cases but the corresponding singularity itself is determined independently of the choice of the balls.

\begin{proposition}\label{prop:canonical}
Let $\sd'\in\hat\cO$ with $\hat\cc(\sd')=0$, and let $M$ be its maximal development.
\begin{enumerate}[label=(\roman*),nosep]
\item Let $\varphi$ be a future-inextendible causal curve in $J^+(\Sigma)$. Then at least one of the following holds: $I^-(\mathsf o)\subset I^-(\varphi)$, or $\varphi$ goes off to infinity. Here, going off to infinity means that, for a suitable choice of $u_\sharp<0$ depending on $\varphi$, the curve $\varphi$ is contained, from some point on, in the region $\iota(\cR_\sharp)\cup\cE$ of Section~\ref{sec:far}, and along it $u$ approaches a finite value and $r\to\infty$. In this case the density is bounded along $\varphi$, and if $\varphi$ is a geodesic, it is future complete. In particular, if the density is unbounded along $\varphi$, or if $\varphi$ is a geodesic that is not future complete, then $I^-(\mathsf o)\subset I^-(\varphi)$.
\item $I^-(\mathsf o)$ is equal to the intersection of $I^-(\varphi)$ over all future-inextendible causal curves $\varphi$ in $J^+(\Sigma)$ along which the density is unbounded.
\item A future-inextendible causal curve $\varphi$ reaches the corresponding singularity if and only if $I^-(\varphi)=I^-(\mathsf o)$.
\end{enumerate}
In particular, the set of all curves reaching the corresponding singularity does not depend on the numbers $S$, $\eta$, $0.205$ or on the choice of the coordinates.
\end{proposition}
Statement (i) expresses that the corresponding singularity is the first singularity. That is, to the future of $\Sigma$, every future-inextendible causal curve, including those that are not geodesics, either goes off to infinity, or reaches the corresponding singularity, or ends at a place reached by the influence of the corresponding singularity. Ending at a place reached by the influence means that $I^-(\varphi)$ contains $I^-(\mathsf o)$ and is larger than it. In this case, $\varphi$ enters the chronological future of every point of $\mathsf o$. The curves of Corollary~\ref{cor:innerball}(iii), which end after a finite length with the density remaining bounded, are also of this type.
\begin{proof}
Statement (iii) is Proposition~\ref{prop:onepoint}. We prove (i). If $\varphi$ meets $I^+(q_i)$ for every $i$, then $q_i\in I^-(\varphi)$ for every $i$, and every point of $\mathsf o$ lies to the past of some $q_i$, so $I^-(\mathsf o)\subset I^-(\varphi)$.

Suppose that for some $i\ge0$, $\varphi$ does not meet $I^+(q_i)$. Using Lemma~\ref{lem:corefuture} and Lemma~\ref{lem:fardecomp} with $\cF=I^+(q_i)$, we see that $\varphi$ is contained in the set $\cA$ there (the conditions on $\eps_0$ do not depend on $i$). Since $M$ is globally hyperbolic, $\varphi$ leaves the compact set $\cA_1\cup\iota(\cA_2)\cup\iota(\cA_3)$ from some point on, and is contained in $\iota(\cA_4)\cup\cE$. Hence, by Lemma~\ref{lem:fargeo}(i), $\varphi$ goes off to infinity.

Suppose that $\varphi$, which goes off to infinity, is contained in $\iota(\cR_\sharp)\cup\cE$ from a point $p$ on. By Lemma~\ref{lem:farbounded}, the density is bounded from $p$ on. The part before $p$ is contained in the compact set $J^+(\Sigma)\cap J^-(p)$, so the density is bounded there as well. If $\varphi$ is a geodesic, it is future complete by Lemma~\ref{lem:fargeo}(ii).

The density is unbounded along the part of $\mathsf o$ from $\Sigma$ onward, so (ii) follows from (i).

We prove the last statement. By Corollary~\ref{cor:intrinsic}(ii), $\hat\cc(\sd')=0$ can be expressed in terms that do not use the balls, so it is the same for every choice. Hence, for every choice, (b) of Definition~\ref{def:corr} is used, and this proposition holds. By (ii), $I^-(\mathsf o)$ is also determined in terms that do not use the balls, so it is the same for every choice. The statement follows from this and (iii). Here $R_\sharp$ and $\eps_0$ are taken so that the preceding results hold for all of the choices being compared.
\end{proof}

To summarize, the following are independent of the choices.
\begin{itemize}[nosep]
\item The distinction between the three cases does not depend on the choices. In particular, the set of all initial data $\sd'\in\hat\cO$ for which the corresponding singularity is naked can be described as ``the set of all initial data for which there is no closed trapped surface in $J^+(\Sigma)$ and, moreover, the density is unbounded on $J^+(\Sigma)$''.
\item When $\hat\cc(\sd')=0$, the set of all curves reaching the corresponding singularity does not depend on the choices. Since $\mathsf o$ is the only world line of a fluid particle among them (Theorem~\ref{thm:particle}(i)), $\mathsf o$ and the point at which it passes through $\Sigma$ do not depend on the choices either.
\item When $\hat\cc(\sd')>0$, we have not proved that the set of all curves reaching the corresponding singularity is independent of the choices. What is independent of the choices is the conclusion that they are all hidden.
\end{itemize}
The other things that we have not proved are summarized in Section~\ref{subsec:limits}.

\subsection{Comparison along the same fluid particle}\label{subsec:particle}
Another natural way to compare the developments of different initial data is to compare the fluid particles starting from the same point of $\Sigma=\R^3$. We denote by $\norm{\cdot}_{C^m(B_*)}$ the difference of initial data on $B_*$ measured in the $C^m$ norm (\eqref{eq:Cm}).

\begin{theorem}\label{thm:particle}
Let $Q\ge1$. Take $m$ and $R_\sharp$ large, and take $\eta$ and $\eps_0$ small depending also on $Q$. Let $\sd'_0,\sd'\in\hat\cO$ with $\hat\cc(\sd'_0)=0$ and $\hat\cc(\sd')\ne0$, and assume that
\begin{equation}\label{eq:transversal}
\norm{\sd'-\sd'_0}_{C^m(B_*)}\le Q\,|\hat\cc(\sd')|.
\end{equation}
\begin{enumerate}[label=(\roman*),nosep]
\item In the maximal development of $\sd'_0$, there is exactly one fluid particle that reaches the corresponding singularity. If $x_*$ denotes the point at which it passes through $\Sigma$, then $x_*\in B_*$. Along the world line of this particle, the density becomes infinite within a finite proper time. All points of the world line to the future of $\Sigma$ are visible from the future null infinity $\Scri_0$.
\item If $\hat\cc(\sd')>0$, then in the maximal development of $\sd'$, the fluid particle starting from the same point $x_*$ passes through the ball $B_+$ whose boundary is the closed trapped surface $\pa B_+$. No point of its world line beyond that is visible from any future null infinity.
\item If $\hat\cc(\sd')<0$, then in the maximal development of $\sd'$, the density is bounded along the world line of the fluid particle starting from the same point $x_*$, and there is no singularity at all in $J^+(\Sigma)$.
\end{enumerate}
\end{theorem}
\emph{The meaning of the condition \eqref{eq:transversal}.} The number $|\hat\cc(\sd')|$ is the amount by which $\sd'$ has to be moved in the direction of $\hat\se$ to reach the borderline set $\{\hat\cc=0\}$ (Lemma~\ref{lem:extend}(ii)). The condition says that the deviation from $\sd'_0$ to $\sd'$ is at most $Q$ times this amount, that is, it excludes deviations that run almost along the borderline set. It is also needed in order to give a meaning to the phrase ``the same point of $\Sigma=\R^3$''. Indeed, pulling back the initial data by a change of coordinates of $\R^3$ does not change the maximal development, but then the same point of $\R^3$ corresponds to a different particle.

\emph{The data to compare with.} If we take $\sd'$ with $\hat\cc(\sd')\ne0$ from the $\hat\cO$ with $\eps_0$ divided by a constant, then $\sd'_0:=\sd'-\hat\cc(\sd')\hat\se$ belongs to the original $\hat\cO$ and satisfies the assumptions of the theorem with $Q=\norm{\hat\se}_{C^m(B_*)}+1$. That is, for every such $\sd'$ there are data $\sd'_0$ to compare with, obtained by tuning only one number.

\emph{Relation to Theorem~\ref{thm:particlemain}.} Theorem~\ref{thm:particlemain} is the case of this $Q$. Indeed, if $\sd'=\sd'_0+r\hat\se$, then $\hat\cc(\sd')=r$, and the size of the deviation is $|r|\,\norm{\hat\se}_{C^m(B_*)}$. The pair $\hat\se$ is determined by the self-similar solution and $R_3$ alone (Section~\ref{subsec:fardata}), and does not depend on $m$, $\eta$, $R_\sharp$, $\eps_0$. The conditions on $m$ do not depend on $Q$. Hence $m$, $Q$, $\eta$, $R_\sharp$, $\eps_0$ can be chosen in this order.

\emph{The spherically symmetric case.} If $\sd'_0$ is spherically symmetric (for example when $\sd'_0=\sd_{\rm r}$), then $x_*=0$. Indeed, by Lemma~\ref{lem:Jsym}, $O(3)$ acts on the maximal development of $\sd'_0$ preserving $\Sigma$, the metric and the fluid, and it preserves all the $\mathfrak B_i$. Hence this action takes a world line of a fluid particle reaching the corresponding singularity to a world line with the same property. Since there is only one such particle, $x_*$ is fixed by all elements of $O(3)$. If $\sd'$ is also spherically symmetric with respect to the same rotations (for example when $\sd'=\sd'_0+r\hat\se$), then what we compare are the fluid particles at the centers of symmetry.

\begin{proof}
Let $\sd_0,\sd$ be the restrictions of $\sd'_0,\sd'$ to $B_*$, and set $c:=\hat\cc(\sd')=\cc(\sd)$ and $n:=n_{\rm e}(\sd)$. We denote the objects constructed from $\sd$ by the same symbols $u_i,J_i,\sfS_i$, and so on, as before, and those constructed from $\sd_0$ by $u_i^0,J_i^0,\sfS_i^0$, and so on. In this proof, $C$ denotes constants independent also of $Q$, of the $\sfK$ below, of $\eta$ and of $\eps_0$, and $C(\sfK)$ denotes constants depending only on $Q$ and $\sfK$.

\emph{(1) Proof of (i) and (iii).} $\mathsf o$ is the world line of a fluid particle that reaches the corresponding singularity. Apart from the uniqueness, (i) follows from Theorem~\ref{thm:corr}(i) and Proposition~\ref{prop:allvisible}. Let $J_i^0(0,\by_i)$ and $J_i^0(0,\bar\by_i)$ be the points at which the world lines of two particles reaching the corresponding singularity pass through $\sfS_i^0$. These world lines enter $D^+(\mathfrak B_0)\subset D^+(B_*)$, so they pass through $\Sigma$ at points of $B_*$, and by Lemma~\ref{lem:cross}, $|\by_i|,|\bar\by_i|\le0.205$ for all $i\ge0$. We fix $\delta>0$ so that the distance with respect to $\gamma$ between two points of $\{|\by|\le\delta\}$ is at most $\rho_*$. In the self-similar solution, $a$ is at least a positive constant for $\delta\le y\le0.21$, so, if $\eps_0$ is small and there is an $i$ with $|\by_i|\ge\delta$, then $|\by_i|>0.205$ before $i$ has increased by a fixed number, which is a contradiction. Hence $|\by_i|,|\bar\by_i|<\delta$ for all $i\ge0$. By Lemma~\ref{lem:contract}(ii), the distance between the two points is multiplied by at most $e^{-\mu_0S/2}$ each time $i$ decreases by 1, so it is 0 for all $i$, and the two world lines coincide. Statement (iii) follows from Theorem~\ref{thm:global}.

In what follows we let $c>0$ and prove (ii). Let $J_i^0(0,\by_i^0)$ be the point at which $\mathsf o$ passes through $\sfS_i^0$. Then $|\by_i^0|\le C(\frac34)^i\eps_0$.

\emph{(2) The difference between the two sequences.} Set $w_i:=u_i-u_i^0$ for $i\le n$. We take the constant $\sfK$ of Lemma~\ref{lem:cone} large depending on $Q$, and take $\eta$ small depending on $\sfK$, so that this lemma can be applied to $u_i$ and $u_i^0$ for $i\le n$. If we set $\sd_1:=\sd-c\,\se$, then $\cc(\sd_1)=0$. Since $|c|\le C\eps_0$, $\sd_1$ belongs to the $\cO$ with $\eps_0$ replaced by a constant multiple of it. We take $\eps_0$ so small that Proposition~\ref{prop:c} also holds for this larger $\cO$ (the values of $\cc$ on the original $\cO$ do not change, for the same reason as in the proof of (v) of that proposition). Set $v:=\sfI(\sd_1)-\sfI(\sd_0)$. The sequences constructed from $\sd_1$ and from $\sd_0$ both remain small forever. If $v\ne0$ satisfied the condition \eqref{eq:conecond}, then by Lemma~\ref{lem:cone}(a) the growing mode of the difference would at least double at each step, which contradicts this. Hence either $v$ is 0, or it does not satisfy \eqref{eq:conecond}. Therefore, by Lemma~\ref{lem:initial}(i),
\[
|\sfz(v)|\le\sfK^{-1}\norm{v_{\rm s}}_{\jj-1}\le C\sfK^{-1}\norm{\sd_1-\sd_0}_{C^m(B_*)}\le C\sfK^{-1}(Q+C)\,|c|.
\]
Moreover, $\sfz(\sfI(\sd)-\sfI(\sd_1))=(1+O(\eps_0))\,c$ (Lemma~\ref{lem:initial}(i), (ii)). If $\sfK$ is taken large compared with $Q$ and $\eps_0$ small, then $\sfz(w_0)$ has the same sign as $c$, $\frac12|c|\le|\sfz(w_0)|\le2|c|$, and $\norm{w_0}_{\jj-1}\le C\norm{\sd-\sd_0}_{C^m(B_*)}\le CQ|c|\le2CQ|\sfz(w_0)|$. Hence, for the part $(w_0)_{\rm s}$ of $w_0$ obtained by removing the growing mode, we have
\[
\norm{(w_0)_{\rm s}}_{\jj-1}\le\norm{w_0}_{\jj-1}+C|\sfz(w_0)|\le(2CQ+C)|\sfz(w_0)|\le\sfK|\sfz(w_0)|
\]
and $w_0$ satisfies \eqref{eq:conecond}. Using Lemma~\ref{lem:cone}(a) repeatedly, we see that, if $\eta$ is small depending on $\sfK$, then for $i<n$
\begin{equation}\label{eq:wgrow}
|\sfz(w_{i+1})|\ge\tfrac12e^{\lambda_1S}|\sfz(w_i)|,\qquad\norm{w_i}_{\jj-1}\le(\sfK+C)|\sfz(w_i)|.
\end{equation}
The second inequality also holds for $i=n$. Moreover, $|\sfz(w_n)|\le|\sfz(u_n)|+|\sfz(u_n^0)|\le2e^{\lambda_1S}\eta$.

\emph{(3) The position of the particle.} Let $\mathsf o'$ be the world line of the fluid particle starting from $x_*$ in the maximal development of $\sd'$, and let $J_i(0,\by_i)$ be the point at which $\mathsf o'$ passes through $\sfS_i$. Set $D_i:=|\by_i-\by_i^0|$. We show that there is $A$, depending only on $Q$ and $\sfK$, such that for $i\le n$
\begin{equation}\label{eq:Dgrow}
D_i\le A\,|\sfz(w_i)|.
\end{equation}
When $|\by|$ is small, we write $J_{i+1}(0,F_i(\by))$ for the point at which the world line of the fluid particle starting from $J_i(0,\by)$ passes through $\sfS_{i+1}$. Let $F_i^0$ be the same map for $J_i^0$. In the self-similar solution, $\bfa(\by)=(1+O(|\by|^2))\by$, so the derivative at 0 of the maps corresponding to these is multiplication by $e^S$. Hence, if $r_1>0$ is taken small and fixed, and then $\eta$ is taken small, we have, for $|\by|,|\by'|\le r_1$,
\[
|F_i(\by)-F_i(\by')|\le e^{\frac32S}|\by-\by'|,\qquad|F_i(\by)-F_i^0(\by)|\le C(\sfK)\,|\sfz(w_i)|.
\]
The second inequality follows from the fact that the difference on $0\le s\le S+1$ of the solutions emanating from $u_i$ and $u_i^0$, and $\alpha_i-\alpha_i^0$, are at most $C\norm{w_i}_{\jj-1}$ (\eqref{eq:stepbd}), together with \eqref{eq:wgrow}. Since $\by_{i+1}=F_i(\by_i)$ and $\by_{i+1}^0=F_i^0(\by_i^0)$, if $|\by_i|\le r_1$, then
\[
D_{i+1}\le e^{\frac32S}D_i+C(\sfK)|\sfz(w_i)|.
\]
As for the part from $B_*$ to the hypersurface $s=0$, since the solution and the new choice of coordinates depend on the initial data in a Lipschitz continuous way (Lemma~\ref{lem:early}, Lemma~\ref{lem:initial}(i)), we have $D_0\le C\norm{\sd-\sd_0}_{C^m(B_*)}\le2CQ|\sfz(w_0)|$. By \eqref{eq:wgrow}, $|\sfz(w_i)|\le2e^{-\lambda_1S}|\sfz(w_{i+1})|$, and $\lambda_1>5.6$ and $S\ge1$ give $2e^{(\frac32-\lambda_1)S}<\frac12$ and $2e^{-\lambda_1S}<\frac12$. Hence, if we set $A:=\max(2CQ,\,C(\sfK))$, then \eqref{eq:Dgrow} holds for $i+1$ whenever it holds for $i$. Meanwhile $|\by_i|\le C\eps_0+2Ae^{\lambda_1S}\eta$, so $|\by_i|\le r_1$ if $\eta$ and $\eps_0$ are small. In particular, if we take $\eps_0\le\eta$,
\begin{equation}\label{eq:yn}
|\by_n|\le A'\eta.
\end{equation}
Here $A'$ depends only on $Q$ and $\sfK$.

\emph{(4) Reaching $B_+$.} We use the symbols $z_{\rm e}$, $\Theta$, the coordinates $(\us,\uy)$ of $\cU[z_{\rm e}]$, $\uz=z_{\rm e}e^{\lambda_1\us}$, and $(t',R)$ of Section~\ref{subsec:compfuture}. We have $C^{-1}\eta\le z_{\rm e}\le C\eta$ (\eqref{II:eq:arange}). Through the $\iota$ of Lemma~\ref{lem:stab}, the solution on $M$ from the central part of $\sfS_n$ to $B_+$ is arbitrarily close to $\cU[z_{\rm e}]$ if $\eps_0$ is taken small depending on $\eta$. We therefore first examine the world lines of fluid particles in $\cU[z_{\rm e}]$.

Let $s_+$ be the time at which $\uz$ reaches the number $z_+$ of Proposition~\ref{prop:family}. Then $e^{s_+}=(z_+/z_{\rm e})^{1/\lambda_1}\le C\eta^{-1/\lambda_1}$. A particle at the center stays at the center. When $0\le\uz\le z_+$ and $0<\uy\le r_1$, if $r_1$ has been taken small, we have along the world line
\[
\frac{d\log\uy}{d\us}=2+\frac{V(\uz,\uy)}{\uy\,H(\uz,\uy)}=1+O(\uz+\uy^2)\le\frac32+C\uz
\]
($V$ is an odd function of $\uy$, $H$ is an even function of $\uy$, both are smooth for $0<\uz\le z_+$, and their differences from the values for the self-similar solution are at most $C\uz$, including derivatives with respect to $\uy$; \eqref{II:eq:Uexp}, Proposition~\ref{prop:family}(i)). The map $\Theta$ commutes with the action of $O(3)$ and is close to the identity map (Lemma~\ref{lem:slice}(i)), so by \eqref{eq:yn}, the point at which $\mathsf o'$ passes through $\sfS_n$ corresponds, in the coordinates of $\cU[z_{\rm e}]$, to a point $\Theta(0,\by_n)$ with $|\us|\le C\eta$ and $\uy\le2A'\eta$. Since $\int\uz\,d\us\le z_+/\lambda_1$, the world line of the fluid particle starting from this point in $\cU[z_{\rm e}]$ reaches, at the time $s_+$, a point with
\[
\uy\le CA'\eta\,e^{\frac32s_+}\le CA'\eta^{1-\frac3{2\lambda_1}}.
\]
Since $\frac3{2\lambda_1}<0.27$, if $\eta$ is taken small depending on $Q$ and $\sfK$, the right-hand side is at most $r_1$ and at most $\frac14R_{\rm e}(0)$ ($R_{\rm e}(0)\ge0.02$ is that of Proposition~\ref{prop:family}(iv)). The time $s_+$ is $t'=0$ in the rescaled coordinates $(t',R)$, and there $R=\uy$. Hence, if $\eps_0$ is small depending on $\eta$, $\mathsf o'$ passes through a point of $\iota(\{t'=0,\ R\le\frac12R_{\rm e}(0)\})$. The lateral boundary $\cW$ of the region $\cC$ lies where $R\ge0.17$ at $t'=0$ (Lemma~\ref{lem:region}(i)), so this set is contained in $B_+=\iota(\cC_+)$ (the definition of $\cC_+$ in Section~\ref{subsec:compfuture}). The points of the world line beyond that belong to $J^+(B_+)$, so (ii) follows from Corollary~\ref{cor:hide}(i).
\end{proof}

By Theorem~\ref{thm:particle}, on the line $\sd'_0+r\hat\se$, the same particle reaches a singularity visible from infinity only when $r=0$. We do not establish whether, when $r>0$, the particle reaches a singularity within a finite proper time after passing through $B_+$.

\appendix
\section{Rigorous computer-assisted computations: the self-similar solution and its spherically symmetric perturbations}\label{I:app:computer}

In this appendix we prove Proposition~\ref{I:prop:profile} on the self-similar solution and Proposition~\ref{I:prop:family} on the family of solutions used for the approximation in the far region, and we check the numerical inequalities used in Section~\ref{I:sec:linear}. The computations are divided into the seven checks of Table~\ref{tab:checks}.

\begin{table}[!htb]
\centering\small
\caption{What is checked in this appendix, and the main places where the results are used.}\label{tab:checks}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{90mm}>{\raggedright\arraybackslash}p{52mm}@{}}
\toprule
Check & What is checked & Where it is used\\
\midrule
1 & existence of the self-similar solution, the values of $H(0)$ and $\Ys$, and the sign of $G$ up to the vicinity of $\Ys$ & Proposition~\ref{I:prop:profile}(i), (ii), Proposition~\ref{prop:large}\\
2 & inequalities for real $y$ near the center & Proposition~\ref{I:prop:profile}(ii), (iii), (v), \eqref{eq:a0a1}\\
3 & inequalities on a path in the complex plane & \eqref{eq:pathineq} and \eqref{eq:endratio} of Proposition~\ref{prop:large}\\
4 & coefficients of the eigenvalue equations at the sonic point & \eqref{eq:sonicexp}\\
5 & the number of growing modes & Proposition~\ref{prop:spectrum}\\
6 & extension of the self-similar solution to $y=\infty$ & Proposition~\ref{I:prop:profile}(ii) through (v)\\
7 & the family of solutions used for the approximation in the far region & Proposition~\ref{I:prop:family}, Proposition~\ref{I:prop:profile}(v)\\
\bottomrule
\end{tabular}
\end{table}

In Section~\ref{subsec:arith} we state the premises of the computations and how the errors are bounded. Sections~\ref{subsec:recur} through \ref{subsec:compprof} give the formulas for the coefficients of the power series, the upper bounds for the remainders of the series, and the ranges in which the series are used. In the subsections after these we describe the contents and results of the seven checks in turn, and finally we prove the two propositions.

The programs are \texttt{selfsimilar/prove.cpp} of the programs accompanying this paper (the main program, which checks all the inequalities of the seven checks in turn) and the components that it includes. We ran them separately with two kinds of compiler (g++ 11.4 with optimization \texttt{-O2} and clang++ 14 with optimization \texttt{-O1}), and checked that all inequalities hold with both and that the output numbers, except the computing time, all agree to the last digit displayed.

In this appendix, $N$ denotes the degree at which series are truncated (at the sonic point, some of the series are truncated at degree $N+1$; see Section~\ref{subsec:tail}). It is different from the $N$ that denotes the order of differentiation in the main text.

\subsection{Premises of the computations and methods of bounding errors}\label{subsec:arith}
The part of this subsection preceding ``How errors are counted in this appendix'' is common to the three computational appendices of this paper (Appendices~\ref{I:app:computer}, \ref{app:computer}, and \ref{app:confscri}).

\emph{How inequalities are checked.} All numerical inequalities have been checked with the rounding errors and truncation errors bounded from above. Lower bounds are stated rounded down, and upper bounds rounded up; the bounds that we state as results of the computations follow, to the last digit, from the values computed by the programs before they are rounded for display. The decimal numbers in the outputs of the programs, on the other hand, are rounded to the digits displayed. Hence a number displayed there is not necessarily an upper or a lower bound itself, unless the first lines of the output say that bounds are rounded outward. The inequalities used in the proofs are tested inside the programs, with the values before this rounding or with an allowance for it, and if there is one that does not hold, the program reports it or stops there. A few inequalities are not tested in this way, because they can be seen from the numbers in the outputs; among them are the positivity of the upper bounds $\kappa$ and $\kappa_k$ for the growth rates on the subintervals (Check~6 of Appendix~\ref{app:computer} and Lemma~\ref{lem:csnum}(iv)). Some of the numbers stated in the lemmas and tables are sharper than those used in these tests; they were obtained by comparison with the computed upper and lower bounds. For a few inequalities, such as those on the overlaps of the disks, the program prints nothing when they hold.

\emph{Representation of numbers.} A quantity appearing in the computations is represented by a pair consisting of an approximate value and an upper bound for its difference from the true value, and at every stage of the computation the truncation and rounding errors are added to the upper bound for the difference. (In some places, for example in the programs written in Python that carry out estimates in double precision, we compute with upper and lower bounds themselves, or with intervals, instead of such pairs. There the rounding errors are covered by slightly increasing the computed upper bounds and, where it is needed, slightly decreasing the lower bounds.) In many places we regard a quantity as a function of several variables ranging over $[-1,1]$, and represent it by a pair consisting of a polynomial in these variables of at most a fixed degree and an upper bound $\varepsilon\ge0$ for the error (the method known as Taylor models). The variables represent, as needed, the uncertainty of an initial value, the position of a point, $\lambda$, and so on. The difference between the true value and the value of the polynomial is at most $\varepsilon$ on the whole range of the variables. The range of values of the polynomial is enclosed by means of the constant term and the sum of the absolute values of the remaining coefficients. The coefficients are double precision numbers, numbers of about 32 digits each formed by a pair of double precision numbers \cite{JMP}, numbers of about 100 digits, or complex numbers whose real and imaginary parts are numbers of one of the first two kinds.

\emph{Premises.} The computations assume the following four things.
\begin{enumerate}[label=(\arabic*),nosep]
\item The results of the four arithmetic operations, of square roots, and of the instruction that computes a product and a sum with a single rounding are rounded to the nearest representable number, as prescribed by the standard for floating-point arithmetic (IEEE 754).
\item The compiler does not on its own combine a multiplication and an addition into a single instruction (we specify \texttt{-ffp-contract=off} at compilation).
\item The relative errors of the standard mathematical functions of the programming language (powers, exponential function, trigonometric functions, and so on) are at most the values assumed in the programs.
\item The four arithmetic operations of the library used for the computations with about 100 digits (\texttt{cpp\_bin\_float} of Boost), its absolute values and comparisons, and its conversions between these numbers and decimal or double precision numbers are correct up to the rounding errors assumed in the programs.
\end{enumerate}
In order to examine the effect of possible bugs in the compilers, we ran every C++ program used for the numerical computations of the proofs separately with g++ 11.4 with optimization \texttt{-O2} and with clang++ 14 with optimization \texttt{-O1}, and compared the results. We do not use optimization \texttt{-O2} of clang++ 14 because with it a component for products of small matrices, used in the computations of Appendix~\ref{app:computer}, produced wrong values (this can be reproduced with \texttt{nonspherical\_modes/tst2.cpp}).

\emph{How errors are counted in this appendix.} In this appendix we use polynomials of total degree at most 8 in two variables $a,b\in[-1,1]$. The variables $a$ and $b$ represent, as needed, the uncertainty of an initial value, the position of a point, $\lambda$, $p$, $\nu$, and so on.
\begin{itemize}[nosep]
\item In a product, the terms of total degree exceeding 8 are bounded by the sum of the absolute values of their coefficients, which is added to $\varepsilon$.
\item The rounding errors in the computation of the coefficients are also added to $\varepsilon$. The relative error of one arithmetic operation is counted as $2^{-53}$ when the coefficients are double precision numbers, as $2^{-100}$ when they are numbers of about 32 digits, and as $2^{-51}$ when they are complex numbers (with real and imaginary parts in double precision). The actual errors are at most $2^{-102}$ for numbers of about 32 digits and, for complex numbers, at most about $3\cdot2^{-53}$ for each of sums, products, and divisions by a real number, so that these values are on the safe side (division by a complex number is used only to produce an approximate value of a reciprocal, whose error is checked afterwards). The upper bounds for numbers of about 32 digits are obtained as follows. Note that $2^{-102}$ is 16 times $(2^{-53})^2$. Sums follow the same procedure as Algorithm 6 of \cite{JMP}, so that by Theorem 3.1 there the error is at most about 3 times $(2^{-53})^2$. The procedures for products and quotients differ from those of \cite{JMP}, but adding up the rounding errors of the individual steps shows that the errors are at most about 9 times $(2^{-53})^2$ for products ($1+2+3+3$, from the four roundings whose errors are of this order) and about 6 times $(2^{-53})^2$ for quotients ($3+3$, from the first remainder and from the final sum). We note that all the theorems of \cite{JMP} have been verified in \cite{MullerRideau} with a proof assistant. Errors found in some of the original proofs, among them the proof of a bound for products, have been corrected there; they do not affect the validity of the algorithms. The rounding of very small numbers is covered by adding $10^{-300}$. In the computation of the upper bound $\varepsilon$ itself, the results are multiplied by $1+10^{-12}$, so that the bound does not become too small.
\item For the reciprocal and the square root of a quantity $F$, we first construct an approximate polynomial $\mathsf q$ and obtain the error from upper bounds for $F\mathsf q-1$ and $\mathsf q^2-F$.
\item When a range of $y$ or of another variable is divided into subintervals, adjacent subintervals are made to overlap by about $10^{-15}$ (for $\lambda$, by about $10^{-13}$), so that rounding errors create no gaps.
\end{itemize}
On the disks of Table~\ref{tab:discs} centered at real points (including $0$ and $\Ys$), the coefficients of the series of the self-similar solution are computed with numbers of about 32 digits, and the resulting series are converted to double precision for use in the other computations. The coefficients of the other series, including those of the self-similar solution on the disks centered at complex points and in Check~6, are computed in double precision. Decimal numbers such as $0.0318$ stand, precisely, for the double precision numbers nearest to them. Premise (3) concerns \texttt{pow} and \texttt{hypot}, which are used in the computation of the error bounds; we assumed that their relative errors are at most $5\times10^{-15}$ (they are usually about $2\times10^{-16}$). Numbers of about 100 digits are not used. If an infinity or a not-a-number appears during the computation, the program stops there.

\subsection{Recurrence relations for the series}\label{subsec:recur}
We write $[\,\cdot\,]_j$ for the coefficient of degree $j$ of a power series. Coefficients with negative index are taken to be 0. We also set $\mathsf k:=yH+\frac23V$. By \eqref{eq:Mbar} we have $\bar M/y=yH^3\mathsf k$.

\emph{Self-similar solution, center.} Let $z=y^2$, and set $V=y\hat V$, $P=y\hat P$, $\varphi=y\hat\varphi$, $\mathsf k=y\hat{\mathsf k}$, and $G=1+z\mathsf g_{\rm c}$. Then $H,\hat V,\hat P,\hat\varphi,\hat{\mathsf k},\mathsf g_{\rm c},Q$ are power series in $z$. Starting from $H_0=H(0)$ and $\hat V_0=-H(0)$, for $j=0,1,2,\dots$ in this order we set
\begin{equation}\label{eq:reccen}
\begin{gathered}
\hat P_j=2H_j+\hat V_j,\qquad\hat{\mathsf k}_j=H_j+\tfrac23\hat V_j,\qquad Q_j=3H_j+2\hat V_j-\tfrac23[H^3]_j,\\
(\mathsf g_{\rm c})_j=\bigl[\hat V^2-2H^3\hat{\mathsf k}-3\hat P^2\bigr]_j,\qquad\hat\varphi_j=[\hat PQ]_j-[\mathsf g_{\rm c}\hat\varphi]_{j-1},\\
2(j+1)H_{j+1}=[\hat\varphi H]_j,\qquad(2j+5)\hat V_{j+1}=-3\bigl\{H_{j+1}+[\hat P\hat\varphi]_j\bigr\}.
\end{gathered}
\end{equation}
These are obtained by comparing the coefficients in \eqref{I:eq:pfun}, \eqref{eq:Mbar}, and \eqref{eq:prof}.

\emph{Self-similar solution, ordinary points.} Let $y_0\ne0$ be a point (possibly complex) with $G(y_0)\ne0$, and let $h=y-y_0$. The coefficients of $\varrho:=1/y$ are $\varrho_0=1/y_0$ and $\varrho_j=-\varrho_{j-1}/y_0$. Starting from $H_0,V_0$, we obtain $G_j$, $P_j$, $Q_j$ from the relations \eqref{I:eq:pfun} and \eqref{eq:Mbar}, and set
\begin{equation}\label{eq:recreg}
G_0\varphi_j=[PQ]_j-\sum_{i=1}^jG_i\varphi_{j-i},\quad(j+1)H_{j+1}=[\varphi H]_j,\quad(j+1)V_{j+1}=-3H_j-2[V\varrho]_j-3[P\varphi]_j.
\end{equation}

\emph{Self-similar solution, sonic point.} Let $h=y-\Ys$, and take $H_0=H(\Ys)$ as a parameter. From $Q=0$ and $G=0$ we obtain
\[
V_0=v_{\rm s}\Ys,\qquad\Ys^{-2}=3(2H_0+v_{\rm s})^2-v_{\rm s}^2+2H_0^3\bigl(H_0+\tfrac23v_{\rm s}\bigr),\qquad v_{\rm s}:=\tfrac13H_0^3-\tfrac32H_0.
\]
The coefficients $H_{j+1}$, $V_{j+1}$ are determined by the last two equations of \eqref{eq:recreg}, and $\varphi_j$ is determined by the equation obtained by dividing the first equation of \eqref{eq:prof} by $h$,
\begin{equation}\label{eq:recson}
\sum_{i=0}^jG_{i+1}\varphi_{j-i}=\sum_{i=0}^jP_iQ_{j+1-i}.
\end{equation}
For $j=0$ this reads $G_1\varphi_0=P_0Q_1$, where $G_1$ and $Q_1$ are affine functions of $\varphi_0$ (we denote the coefficients of $\varphi_0$ in them by $\gamma_G$ and $\gamma_Q$, respectively), so that $\varphi_0$ is a root of a quadratic equation. We take the root of larger absolute value. In what follows, the solutions for which $H(\Ys)$ lies in some range are always those obtained with this choice of the root. For $j\ge1$, the coefficients of $\varphi_j$ in $G_{j+1}$ and $Q_{j+1}$ are $\gamma_G/(j+1)$ and $\gamma_Q/(j+1)$, so that \eqref{eq:recson} is of first degree in $\varphi_j$, and the coefficient of $\varphi_j$ is
\begin{equation}\label{eq:psicoef}
G_1+\frac{\gamma}{j+1},\qquad\gamma:=\varphi_0\gamma_G-P_0\gamma_Q.
\end{equation}
That this is nonzero for all $j\ge1$ is checked, for $j\le N$, when $\varphi_j$ is computed, and for $j>N$ by means of $|\gamma|<(N+2)|G_1|$. Hence the coefficients are uniquely determined one after another.

\emph{Eigenvalue equations \eqref{eq:mode}, center.} Set $\zeta=y\hat\zeta$ and $C_\omega=y\hat C_\omega$. Then $\omega,\hat\zeta,\hat C_\omega,C_\zeta$ are power series in $z=y^2$. Starting from $[\omega]_0=1$, we set
\begin{equation}\label{eq:recc}
\begin{gathered}
(2j+3)[\hat\zeta]_j=-3\bigl\{[H\omega]_j+[\hat\varphi\hat\zeta]_{j-1}\bigr\},\\
2(j+1)[\omega]_{j+1}=[\hat C_\omega\omega]_j+[C_\zeta\hat\zeta]_j-2\sum_{i=0}^{j-1}(\mathsf g_{\rm c})_i\,(j-i)[\omega]_{j-i}.
\end{gathered}
\end{equation}

\emph{Eigenvalue equations \eqref{eq:mode}, sonic point and ordinary points.} Here $\omega$ and $\zeta$ are power series in $h$. At both kinds of points we have $(j+1)[\zeta]_{j+1}=-3[H\omega]_j-[S\zeta]_j$. At the sonic point, starting from $[\omega]_0=-(C_\zeta)_0$ and $[\zeta]_0=(C_\omega)_0$, for $j\ge1$ we have
\begin{equation}\label{eq:recs}
\bigl(jG_1-(C_\omega)_0\bigr)[\omega]_j=\sum_{i=1}^j(C_\omega)_i[\omega]_{j-i}+\sum_{i=0}^j(C_\zeta)_i[\zeta]_{j-i}-\sum_{i=1}^{j-1}G_{i+1}(j-i)[\omega]_{j-i}.
\end{equation}
At an ordinary point, for $j\ge0$,
\begin{equation}\label{eq:recr}
(j+1)G_0[\omega]_{j+1}=[C_\omega\omega]_j+[C_\zeta\zeta]_j-\sum_{i=1}^jG_i(j-i+1)[\omega]_{j-i+1}.
\end{equation}

\emph{Solutions independent of $X$, \eqref{eq:state}.} Let $\eta=\eta_0+h$, and set $\psi:=w'/w$ and $\chi:=v'$. We compute the coefficients of $A,\mathsf n,\mathsf L,\sG^2,\mathsf D$ in turn, and set
\begin{equation}\label{eq:recfam}
\begin{gathered}
\mathsf D_0\psi_j=-p[wA]_j-\frac p3\mathsf L_j-\sum_{i=1}^j\mathsf D_i\psi_{j-i},\qquad\mathsf D_0\chi_j=[A\mathsf L]_j+p^2[\sG^2w]_j-\sum_{i=1}^j\mathsf D_i\chi_{j-i},\\
(j+1)w_{j+1}=[\psi w]_j,\qquad(j+1)v_{j+1}=\chi_j.
\end{gathered}
\end{equation}

\subsection{Upper bounds for the remainders of the series}\label{subsec:tail}
We describe how to bound the size of the remaining part of a truncated series. The idea is summarized in Lemma~\ref{lem:tail}, and the formulas that follow it write out the $\Psi$ of the lemma concretely for each recurrence relation.

We split a power series $\mathsf a$ into the part up to degree $N_{\mathsf a}$ and the remainder. We fix $r>0$, set $|\mathsf a|:=\sum_{j\le N_{\mathsf a}}|\mathsf a_j|r^j$, and denote by $\tau_{\mathsf a}$ an upper bound for the sum $\sum_{j>N_{\mathsf a}}|\mathsf a_j|r^j$ of the remainder. For two series $\mathsf a,\mathsf b$, if we set
\[
\mathsf T_k(\mathsf a,\mathsf b):=\sum_{i\le N_{\mathsf a},\ l\le N_{\mathsf b},\ i+l\ge k}|\mathsf a_i||\mathsf b_l|r^{i+l}+|\mathsf a|\,\tau_{\mathsf b}+\tau_{\mathsf a}\,|\mathsf b|+\tau_{\mathsf a}\tau_{\mathsf b}
\]
then $\sum_{j\ge k}|[\mathsf a\mathsf b]_j|r^j\le\mathsf T_k(\mathsf a,\mathsf b)$. We also write $\lceil\mathsf a\rceil:=|\mathsf a_{N_{\mathsf a}}|r^{N_{\mathsf a}}+\tau_{\mathsf a}$.

Let $\tau=(\tau_{\mathsf a})_{\mathsf a}$ be a tuple of upper bounds for the remainders of the unknown series. Taking the absolute values of both sides of the recurrence relations in the part beyond the truncation degree, multiplying by $r^j$, and adding, we obtain new upper bounds for the same remainders. We denote the tuple of these by $\Psi(\tau)$; it is a polynomial in $\tau$ with nonnegative coefficients. The condition which we impose on $\tau$ is $\tau\ge\Psi(\tau)$. What we use is the following.

\begin{lemma}\label{lem:tail}
If a tuple $\hat\tau$ of nonnegative numbers satisfies $\Psi(\hat\tau)\le\hat\tau$, then the series converge for $|h|\le r$ (at the center, for $|z|\le r$), and the sums of the remainders are at most the corresponding components of $\hat\tau$.
\end{lemma}
\begin{proof}
Take an arbitrary $J$ larger than the truncation degree. We fix the coefficients up to the truncation degree and regard those beyond it, up to degree $J$ (up to degree $J+1$ for those which are determined by the recurrence relations as coefficients of degree $j+1$), as unknowns. Consider the map which assigns to the unknowns, as their new values, the values obtained by inserting them into the right-hand sides of the recurrence relations (for the series of the self-similar solution at the sonic point, we use \eqref{eq:recson} in the form $G_1\varphi_j=[PQ_s]_j-[G_s\varphi]_j$, $Q_s:=Q/h$, $G_s:=G/h-G_1$). Since $\Psi$ is monotone, the inequality $\Psi(\hat\tau)\le\hat\tau$ implies that this continuous map sends into itself the set of all tuples of unknowns for which the sum of the absolute values multiplied by $r^j$ is at most $\hat\tau$. Since this is a compact convex set in a finite-dimensional space, Brouwer's fixed point theorem shows that it contains a solution of the recurrence relations. The solution of the recurrence relations is unique, so it consists of the coefficients of the series. Since $J$ is arbitrary, the statement follows.
\end{proof}
We find $\hat\tau$ by applying $\Psi$ repeatedly, starting from a very small positive number and enlarging the result slightly each time, and finally we check that $\Psi(\hat\tau)<\hat\tau$. When a series is used with a smaller radius $r'<r$, we use the fact that, $m$ being the lowest degree of the remainder, the sum of the remainder is at most $(r'/r)^m\hat\tau$.

We now write down the inequalities in order. Here $\mathring{\mathsf a}$ denotes the series obtained from $\mathsf a$ by removing the constant term. The upper bounds for the remainders of $H^2,H^3$ are obtained from that of $H$ and from $\mathsf T_k$ (where $k$ is the lowest degree of the remainder).

\emph{\eqref{eq:reccen}.} All series are truncated at degree $N$. With $\tau_{\hat P}=2\tau_H+\tau_{\hat V}$, $\tau_{\hat{\mathsf k}}=\tau_H+\frac23\tau_{\hat V}$, $\tau_Q=3\tau_H+2\tau_{\hat V}+\frac23\tau_{H^3}$, and $\tau_{\mathsf g_{\rm c}}=\mathsf T_{N+1}(\hat V,\hat V)+2\mathsf T_{N+1}(H^3,\hat{\mathsf k})+3\mathsf T_{N+1}(\hat P,\hat P)$, we require
\begin{gather*}
\tau_H\ge\frac r{2N+2}\mathsf T_N(\hat\varphi,H),\qquad\tau_{\hat V}\ge\frac3{2N+5}\bigl\{\tau_H+r\,\mathsf T_N(\hat P,\hat\varphi)\bigr\},\\
\tau_{\hat\varphi}\ge\mathsf T_{N+1}(\hat P,Q)+r\,\mathsf T_N(\mathsf g_{\rm c},\hat\varphi).
\end{gather*}

\emph{\eqref{eq:recreg}.} All series are truncated at degree $N$. With $m:=N+1$, $\theta:=r/|y_0|$, $\tau_\varrho=|\varrho_0|\theta^m/(1-\theta)$, $\tau_{V/y}=\mathsf T_m(V,\varrho)$, $\tau_{yH}=|y_0|\tau_H+r\lceil H\rceil$, $\tau_P=2\tau_{yH}+\tau_V$, $\tau_Q=3\tau_H+2\tau_{V/y}+\frac23\tau_{H^3}$, $\tau_{\mathsf k}=\tau_{yH}+\frac23\tau_V$, $\tau_{H^3\mathsf k}=\mathsf T_m(H^3,\mathsf k)$, $\tau_{\bar M/y}=|y_0|\tau_{H^3\mathsf k}+r\lceil H^3\mathsf k\rceil$, $\tau_{\Gb^2}=\mathsf T_m(V,V)+2\tau_{\bar M/y}$, and $\tau_G=\tau_{\Gb^2}+3\mathsf T_m(P,P)$, we require
\begin{gather*}
\tau_H\ge\frac r{N+1}\mathsf T_N(\varphi,H),\qquad\tau_V\ge\frac r{N+1}\bigl\{3\lceil H\rceil+2\lceil V/y\rceil+3\mathsf T_N(P,\varphi)\bigr\},\\
\tau_\varphi\ge\frac{\mathsf T_{N+1}(P,Q)+\mathsf T_{N+1}(\mathring G,\varphi)}{|G_0|}.
\end{gather*}

\emph{\eqref{eq:recson}.} The series $\varphi,G_s,Q_s$ are truncated at degree $N$ and the others at degree $N+1$. Let $m:=N+2$, obtain $\tau_{V/y},\dots,\tau_G$ by the same formulas as above, and, with $\tau_{G_s}=\tau_G/r$ and $\tau_{Q_s}=\tau_Q/r$, require
\begin{gather*}
\tau_H\ge\frac r{N+2}\mathsf T_{N+1}(\varphi,H),\qquad\tau_V\ge\frac r{N+2}\bigl\{3\lceil H\rceil+2\lceil V/y\rceil+3\mathsf T_{N+1}(P,\varphi)\bigr\},\\
\tau_\varphi\ge\frac{\mathsf T_{N+1}(P,Q_s)+\mathsf T_{N+1}(G_s,\varphi)}{|G_1|}.
\end{gather*}

\emph{\eqref{eq:recc}.} All series are truncated at degree $N$. The upper bounds for the remainders of the coefficient series are obtained from those of the series of the self-similar solution and from $\mathsf T_{N+1}$. We require
\[
\tau_{\hat\zeta}\ge\frac{3\{\mathsf T_{N+1}(H,\omega)+r\,\mathsf T_N(\hat\varphi,\hat\zeta)\}}{2N+5},\qquad\tau_\omega\ge\frac r{2N+2}\bigl\{\mathsf T_N(\hat C_\omega,\omega)+\mathsf T_N(C_\zeta,\hat\zeta)\bigr\}+r\,\mathsf T_N(\mathsf g_{\rm c},\omega).
\]

\emph{\eqref{eq:recs}, \eqref{eq:recr}.} All series are truncated at degree $N$. At both kinds of points we require $\tau_\zeta\ge\frac r{N+1}\{3\mathsf T_N(H,\omega)+\mathsf T_N(S,\zeta)\}$. At the sonic point we set $\mathsf d_N:=(N+1)|G_1|+\inf\Rea(C_\omega)_0$. When $\Rea(C_\omega)_0\ge0$, we have $(j-i)|G_1|\le|jG_1-(C_\omega)_0|$ for $j\ge i\ge1$, and therefore we require
\[
\tau_\omega\ge\frac{\mathsf T_{N+1}(\mathring C_\omega,\omega)+\mathsf T_{N+1}(C_\zeta,\zeta)}{\mathsf d_N}+\frac{\mathsf T_{N+1}(G_s,\omega)}{|G_1|}.
\]
At an ordinary point we require
\[
\tau_\omega\ge\frac1{|G_0|}\Bigl\{\frac r{N+1}\bigl(\mathsf T_N(C_\omega,\omega)+\mathsf T_N(C_\zeta,\zeta)\bigr)+\mathsf T_{N+1}(\mathring G,\omega)\Bigr\}.
\]

\emph{\eqref{eq:recfam}.} All series are truncated at degree $N$. As an upper bound for the remainder of $\eta\mathsf a$ we take $\tau_{\eta\mathsf a}=|\eta_0|\tau_{\mathsf a}+r\lceil\mathsf a\rceil$, and for $\eta^2\mathsf a$ and $\eta^3\mathsf a$ we repeat this. With $\tau_A=\tau_{\eta w}+p\tau_v$, $\tau_{\mathsf n}=\kappa\{\tau_{\eta w^4}+\frac43p\,\mathsf T_{N+1}(w^3,v)\}$, $\tau_{\mathsf L}=\mathsf T_{N+1}(v,w)+p(3\tau_{\eta^2\mathsf n}+\frac\kappa3\tau_{\eta^3w^4})$, $\tau_{\sG^2}=\mathsf T_{N+1}(v,v)+2\tau_{\eta^3\mathsf n}$, and $\tau_{\mathsf D}=\mathsf T_{N+1}(A,A)+\frac{p^2}3\tau_{\sG^2}$, we require
\begin{gather*}
\tau_w\ge\frac r{N+1}\mathsf T_N(\psi,w),\qquad\tau_v\ge\frac r{N+1}\lceil\chi\rceil,\\
\tau_\psi\ge\frac1{|\mathsf D_0|}\Bigl\{p\,\mathsf T_{N+1}(w,A)+\frac p3\tau_{\mathsf L}+\mathsf T_{N+1}(\mathring{\mathsf D},\psi)\Bigr\},\\
\tau_\chi\ge\frac1{|\mathsf D_0|}\bigl\{\mathsf T_{N+1}(A,\mathsf L)+p^2\,\mathsf T_{N+1}(\sG^2,w)+\mathsf T_{N+1}(\mathring{\mathsf D},\chi)\bigr\}.
\end{gather*}

\subsection{The disks used, and how they are connected}\label{subsec:compprof}
The disks in the $y$-plane on which series are used in this appendix are listed in Table~\ref{tab:discs}. The initial value of the series at the center is $H(0)$, that of the series at the sonic point is $H(\Ys)$, and the initial values of the series on each disk in between are the values, at the center of that disk, of the series on the neighboring disk.
\begin{table}[tb]
\centering\small
\caption{The disks in the $y$-plane on which series are used in this appendix. The variable of the series at the center is $z=y^2$. The column ``Truncation degree'' gives the $N$ of Section~\ref{subsec:tail} for the series of the self-similar solution. At the sonic point, the series of $\varphi,G_s,Q_s$ are truncated at degree $N=80$, and the others, including those of $H$ and $V$, at degree $N+1=81$. The series for \eqref{eq:mode} are truncated at degree 44 at the center, at degree 40 on the disks centered at real points, and at degree 60 at the sonic point ($|y-\Ys|\le0.024$).}\label{tab:discs}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{74mm}>{\raggedright\arraybackslash}p{50mm}c@{}}
\toprule
Center of the disk & Radius (extent of the disk) & Truncation degree\\
\midrule
$y=0$ & $|y^2|\le0.00046$ ($|y|\le0.0214$) & 60\\
sonic point $\Ys=0.070287\ldots$ & $0.026$ & 80\\
$0.0150,\ 0.0208,\ 0.0266$ (joined from the side of the center) & $0.0104$ & 50\\
$0.0550,\ 0.0508,\ 0.0462$ (joined from the side of the sonic point) & $0.0072,\ 0.0084,\ 0.0100$ & 50\\
$0.0410,\ 0.0358$ (joined from the side of the sonic point) & $0.0104$ & 50\\
$0.0190-0.0040i,\ 0.0250-0.0055i,\ 0.0312-0.0065i$ & $0.0100,\ 0.0104,\ 0.0104$ & 50\\
$0.0374-0.0075i,\ 0.0436-0.0085i,\ 0.0496-0.0095i$ & $0.0104,\ 0.0098,\ 0.0088$ & 50\\
\bottomrule
\end{tabular}
\end{table}

Of the eight disks centered at real points, three are on the side of the center and five on the side of the sonic point, and the ends of these two chains are compared at $y=0.0318$ (Check 1). For the six disks centered at complex points, the initial value of the first series is taken from the series at the center, and the disks are then joined in order.

That the series on the complex disks are analytic continuations of the solution on the real axis is verified as follows. The intersection of two adjacent disks is a convex set, and on it the two series coincide, since they are solutions of \eqref{eq:prof} taking the same value at the same point.
\begin{itemize}[nosep]
\item \emph{The first through fifth disks.} Each of them meets the real axis in an interval. The interval of the first disk overlaps the range $(0,0.0214)$ of the series at the center, and the intervals of adjacent disks also overlap each other (we check by computation that the length of each overlap is at least $10^{-4}$). Therefore the series on these disks are equal, on the real axis, to the real solution.
\item \emph{The fifth disk and the disk at the sonic point.} The interval of the fifth disk also overlaps the range of the disk at the sonic point. Hence these two series coincide on the intersection of the two disks.
\item \emph{The sixth disk and the disk at the sonic point.} The point $0.0480-0.0080i$ is contained in three disks: the fifth, the sixth, and that of the sonic point. Hence the three series coincide near this point, and the series on the sixth disk and the series at the sonic point coincide on the intersection of the two disks.
\end{itemize}

That $G\ne0$ in each disk (in the disk at the sonic point, that $G\ne0$ for $y\ne\Ys$) is shown in Check 1 and Check 3. Therefore a solution of the linear equations \eqref{eq:mode} on $0<y<\Ys$ which extends analytically to $y=0$ and to $y=\Ys$, such as the one in the proof of Proposition~\ref{prop:large}, also continues analytically along these disks in turn, and for the same reason as above the result is the same function as the continuation along the real axis.

\subsection{Check 1: existence of the self-similar solution, and the choice of the solution}\label{subsec:choice}
\emph{Existence.} We take the value $H(0)$ at the center and the value $H(\Ys)$ at the sonic point as unknowns, and determine them so that the solution computed from the side of the center and the solution computed from the side of the sonic point join at an intermediate point. Let $\alpha_0=5.96701710329563\ldots$ and $\alpha_{\rm s}=2.43948952393082\ldots$ be the approximate values obtained numerically (both are numbers of about 32 digits), and set
\begin{equation}\label{eq:H0range}
H(0)=\alpha_0+10^{-12}a,\qquad H(\Ys)=\alpha_{\rm s}+10^{-12}b,\qquad(a,b)\in[-1,1]^2.
\end{equation}
Starting from the series at the center and the series at the sonic point, we proceed successively through the disks at real points of Table~\ref{tab:discs} up to $y=0.0318$, and denote by $\mathsf F(a,b)\in\R^2$ the difference of the values of $(H,V)$ there from the two sides. The point $0.0318$ was chosen as a point lying inside both of the last disks on the two sides (those centered at $0.0266$ and at $0.0358$). Let $\mathsf Y$ be the $2\times2$ matrix (with double precision entries) formed from an approximate value of the inverse of the matrix of derivatives of $\mathsf F$ with respect to $(H(0),H(\Ys))$. By computation, the image of $[-1,1]^2$ under the map
\[
(a,b)\longmapsto(a,b)-10^{12}\,\mathsf Y\,\mathsf F(a,b)
\]
lies in $[-0.035,0.035]^2$. Since $\mathsf F$ is continuous, Brouwer's fixed point theorem shows that there is $(a,b)$ with $\mathsf Y\mathsf F(a,b)=0$. The matrix $\mathsf Y$ is nonsingular. Indeed, the size of the image shows that, as $(a,b)$ runs through the four vertices of the square, the four values of $\mathsf Y\mathsf F(a,b)$ lie in the four quadrants of the plane, one in each, so that the image of $\mathsf Y$ is not contained in a line. Hence $\mathsf F(a,b)=0$, and the values of $H$ and $V$ from the two sides agree at $y=0.0318$. Since $G\ne0$ at $y=0.0318$, the series of the two sides represent the same solution of \eqref{eq:prof}.

\emph{Values.} All the computations below, up to Check 7, are carried out for the whole range \eqref{eq:H0range}. The values obtained are as follows.
\[
\begin{gathered}
|H(0)-5.96701710329563|\le1.1\times10^{-12},\qquad|\Ys-0.07028790267967|\le10^{-13},\\
V(\Ys)=0.0829389\ldots,\qquad G'(\Ys)=-13.7015\ldots,\qquad\Bigl|\frac{H(0)^2}4-8.90132327775\Bigr|\le10^{-11}.
\end{gathered}
\]
Moreover, $|G-1|\le0.667$ on the disk at the center, $\bigl|\frac G{hG_1}-1\bigr|\le0.134$ for $y\ne\Ys$ on the disk at the sonic point ($h=y-\Ys$, $G_1<0$), and $|G/G_0-1|\le0.461$ on the eight disks centered at real points. Therefore, within these disks, $G=0$ only at $y=\Ys$, and we have $G>0$ for $0\le y<\Ys$ and $G<0$ for $\Ys<y\le\Ys+0.026$.

\emph{The solution used in this paper.} We have not shown that there is only one solution in the range \eqref{eq:H0range}. We therefore choose one as follows. In the computation of Appendix~\ref{app:confscri} (Section~\ref{subsec:csmethod}), the same method as above is used with about 100 digits, and it is checked that there is a solution for which $H(0)$ and $H(\Ys)$ lie, respectively, within $10^{-55}$ of two fixed numbers. The program determines these numbers by an iteration, and their first 60 digits are
\begin{gather*}
5.96701710329563024594044531137218146420111939492284824702346\ldots,\\
2.43948952393082244202083031057999388250960317665077425571350\ldots.
\end{gather*}
As the self-similar solution $(H,V)$ of this paper we choose one of the solutions in this range. These two numbers differ from $\alpha_0$ and $\alpha_{\rm s}$, respectively, by at most $2\times10^{-15}$ (compare them with the values of $\alpha_0$ and $\alpha_{\rm s}$ to 15 decimals in the line of the accompanying file \texttt{selfsimilar/prove\_output.txt} that begins with \texttt{H(0)=}), so $(H,V)$ lies in the range \eqref{eq:H0range}. The computations of this appendix are carried out for the whole range \eqref{eq:H0range}, so that all their results apply to this $(H,V)$. The computation of Check~6 in Appendix~\ref{app:computer} is carried out for all solutions within $10^{-36}$ of certain fixed numbers. This range contains the range of $10^{-55}$ above (this is checked in the computation of Appendix~\ref{app:confscri}), so its results also apply to this $(H,V)$.

\subsection{Check 2: inequalities for real $y$ near the center}\label{subsec:verified}
We divide $0\le y\le0.087$ into 1200 intervals, and on each of them we obtain the ranges of values using the series of Table~\ref{tab:discs}. The function $x(y)$ is enclosed from above and below using the range of the integrand of \eqref{eq:x}. For $d$ of \eqref{eq:cstar} and for $\fm/x$, at places where $y$ is small we use
\[
|d|\le\frac{\sup|(x')'|}{x'\,\min x'},\qquad\min\frac{d\fm}{dx}\le\frac\fm x\le\max\frac{d\fm}{dx}
\]
(the maximum and minimum are taken over $[0,y]$, and $(x')'$ is the derivative of $x'$ with respect to $y$), and on the intervals whose left end is larger than $0.004$ we take the intersection with the ranges obtained from the defining expressions. The results are as follows. For $0\le y\le0.087$,
\[
\Gb^2\ge0.5223,\quad1-\frac{2\bar M}y\ge0.5223,\quad\cQ=1-\frac{2\bar M}y-2yHV\ge0.505,\quad\frac{d\fm}{dx}\ge0.9999,\quad c_*\le5.255.
\]
Moreover, $G\ge0.0004$ for $0\le y\le0.0702$, $G\le-0.0014$ for $0.0704\le y\le0.087$, $V\ge0.0823$ for $0.0702\le y\le0.087$, and $\int_0^{0.087}\max(0,-2HV/\cQ)dy\le0.0431$. We note that the value of $d\fm/dx$ at $y=0$ is exactly 1 (from $V=-H(0)y+\cdots$ we obtain $\fm=x+O(x^3)$).

\subsection{Check 3: inequalities on a path in the complex plane}
On the six disks centered at complex points we have $|G/G_0-1|\le0.434$.

\emph{The first three segments.} Of the path in the proof of Proposition~\ref{prop:large}, each of the first three segments is divided into 160 intervals. On the first segment we use the series at the center for exactly those intervals on which the computed upper bound for $|y|$ over the whole interval is less than $0.0188$. For these intervals we first cancel the $1/y$ in the terms containing $S$, as follows, before computing. On the first segment, setting $y=y_1\tau$, $y_1:=0.027-0.0105i$, and $\mathsf s:=yS=2+3z\hat\varphi$, we have $\mathsf g=6y_1/G$ and $PS=\hat P\,\mathsf s$. The terms of the right-hand side of \eqref{eq:pathineq} that contain $S$ are $\Rea(\mathsf gPcS)$ in the first term, and, in the complex number inside the absolute value in the second term, $-\Rea(\mathsf gPcS)$ in the real part and $-\Ima(\mathsf gc^2S)$ in the imaginary part, where
\[
\Rea(\mathsf gPcS)=\Rea(\mathsf gc\,\hat P\,\mathsf s),\qquad\Ima(\mathsf gc^2S)=6\tau\,\Ima\Bigl\{y_1^2\Bigl(\hat\varphi+\frac{\mathsf s\,\hat P^2}G\Bigr)\Bigr\}.
\]
In the second formula we used $c^2=\frac13G+P^2$ and the fact that $y_1/y=1/\tau$ is real for $\tau>0$; at $\tau=0$ the left-hand sides are understood as limits, as in \eqref{eq:pathineq}. In the other parts we use the series on the six disks centered at complex points in Table~\ref{tab:discs} or on the disk at the sonic point.

\emph{The spiraling polygonal line.} Each time we advance by one edge, $y-\Ys$ is multiplied by $\mathsf r=0.95+0.08i$. We divide each edge into 6 intervals and examine the inequality on 83 edges, until $|y-\Ys|<0.0004$. The remaining infinitely many edges are examined all at once, at all points of the disk $|y-\Ys|\le0.0004$, letting $\tau\in[0,1]$ vary. Here $\mathsf g$ is computed from the series of $G/h$.

\emph{Results.} Everywhere in the region examined, $\Rea\Gb^2\ge0.483$. If the margin of the inequality is measured by the left-hand side of \eqref{eq:pathineq} minus the right-hand side, divided by $|\mathsf gH|$, then it is at least 0.32 on the first three segments and at least 3.5 on the spiraling polygonal line. The quantity $\min(\Rea(\mathsf gHc),-\Ima(\mathsf gHc))/|\mathsf gH|$ is at least 0.15. At the endpoint, the denominator on the left-hand side of \eqref{eq:endratio} is at least 45, and the left-hand side is at most 0.203.

\subsection{Check 4: coefficients at the sonic point}
Writing $C_\omega(\Ys)=c_1'+c_1''\lambda$, we have $|c_1'-1.23459|\le10^{-5}$, $|c_1''-6.23346|\le10^{-5}$, and $|G_1|\ge13.70$.

\subsection{Check 5: the number of growing modes}
We divide the four edges of the polygonal line in the proof of Proposition~\ref{prop:spectrum} into 339 segments of length at most 0.15. For each segment, using series with $\lambda$ as a variable, we compute $(\omega_c,\zeta_c)$ from the center and $(\omega_s,\zeta_s)$ from the sonic point, proceeding successively through the disks at real points of Table~\ref{tab:discs} up to $y=0.0318$, and obtain the range of values of $E(\lambda)$. On every segment we have $|E|\ge2.79$, and the range of values of $E$ on the segment is contained in one of the right, upper, left, and lower half-planes.

Following the segments in order, one starts from $E(0)>3$, passes through the half-planes right, upper, left, lower, left, upper, right, lower, left, upper, right in this order, and ends with $E(19)>0$ (this sequence is also tested by the program). At each passage to an adjacent half-plane, the direction in which the half-plane opens turns by a quarter of a full turn: 3 times in the positive direction and 7 times in the negative direction. Since $E$ is real and positive at both ends, the change of the argument of $E$ is exactly $-2\pi$.

Moreover, $E(5.6210)<0$ and $E(5.6213)>0$. The range of values at $\lambda=1$ is $0\pm3\times10^{-8}$, in agreement with Lemma~\ref{lem:Eeig}(c).

\subsection{Check 6: extension of the self-similar solution to $y=\infty$}
Setting $\tilde\eta:=1/y$, $\tilde w:=yH$, and $\tilde v:=V/y$, the functions $(\tilde w,\tilde v)(\tilde\eta)$ satisfy \eqref{eq:state} with $p=\frac12$ and $\kappa=1$. We obtain the values at $\tilde\eta=1/0.086$ from the series at the sonic point, and proceed to $\tilde\eta=0$ by means of \eqref{eq:recfam} ($p=\frac12$, $\kappa=1$, truncated at degree 30). The errors of the initial values are carried along as two variables $a,b$. For $0\le\tilde\eta\le1/0.086$ we have
\[
\mathsf D\ge0.845,\quad A\ge1.12,\quad1-\frac{2\bar M}y\ge0.566,\quad\tilde w\ge0.176,\quad\tilde v\ge1.98
\]
and at $\tilde\eta=0$ we have $\tilde w=0.3018850\pm10^{-6}$ and $\tilde v=2.252835\pm10^{-5}$. Since the series of the last step converges beyond $\tilde\eta=0$, the functions $yH$ and $V/y$ are analytic near $1/y=0$. The quantity $\mathsf D$ here equals $-G/(12y^2)$; hence $G<0$ for $y\ge0.086$. Moreover, $\cQ/(2y)\ge0.26$ for $2.478\le\tilde\eta\le1/0.086$.

Since $V_\infty=\tilde v(0)$, the relation with the variables of \eqref{eq:ssout} is $\eta=\tilde\eta/V_\infty$, $w=\tilde w$, $v=\tilde v/V_\infty$. The value $\eta=1.1$ corresponds to $\tilde\eta=1.1\,V_\infty>2.478$.

\subsection{Check 7: the family of solutions used for the approximation in the far region}
We obtain $U_{p,\nu}(\eta)$ from the values $w=w_\infty$ (the whole range of Check 6) and $v=1$ at $\eta=0$, by means of \eqref{eq:recfam}, in the direction of increasing $\eta$. The range of $(p,\nu)$ is divided into the following three parts.
\begin{enumerate}[label=(\alph*),nosep]
\item $p=\frac12$, $0\le\nu\le1$. We divide the range of $\nu$ into 40 intervals and proceed up to $\eta=1.1$. For $\nu=1$ the solution equals the self-similar solution.
\item $\nu=0$, $\frac16\le p\le0.24$. We divide the range of $p$ into 120 intervals and proceed up to an $\eta_{\rm e}$ fixed for each interval.
\item $\nu=0$, $0.24\le p\le\frac12$. We divide the range of $p$ into 60 intervals and proceed up to an $\eta_{\rm e}$ fixed for each interval.
\end{enumerate}
In (a) we take $\eta_{\rm e}=1.1$. For each interval, $p$ or $\nu$ is taken as one variable, and the inequalities are checked on its whole range. For $\cQ_{p,\nu}$ of \eqref{eq:polfun}, we check that $\cQ_{p,\nu}'>0$ at all places where $\cQ_{p,\nu}<0$ is not guaranteed, and that $\cQ_{p,\nu}>0$ at $\eta=\eta_{\rm e}$. Since $\cQ_{p,\nu}(0)=-w_\infty<0$, there is exactly one zero. The results are shown in Table~\ref{tab:family}.

\begin{table}[tb]
\centering\small
\caption{Results for the family of solutions independent of $X$. Here ``$v/\sG$'' is the velocity of the fluid, at $\eta=\eta_{\rm p}$, relative to observers moving orthogonally to the hypersurface on which $n(R)=0$.}\label{tab:family}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccc@{}}
\toprule
 & (a) $p=\frac12$, $0\le\nu\le1$ & (b) $\nu=0$, $\frac16\le p\le0.24$ & (c) $\nu=0$, $0.24\le p\le\frac12$\\
\midrule
lower bound for $\mathsf D$ & 0.166 & 0.0185 & 0.0375\\
lower bound for $A$ & 0.499 & 0.166 & 0.239\\
lower bound for $1-2\eta\mathsf n$ & 0.843 & 1 & 1\\
lower bound for $w$ & 0.220 & 0.181 & 0.198\\
lower bound for $v$ & 0.999 & 0.999 & 0.999\\
range of $\eta_{\rm p}$ & $[0.643,\,0.816]$ & $[1.878,\,3.749]$ & $[0.680,\,1.928]$\\
lower bound for $\cQ_{p,\nu}'(\eta_{\rm p})$ & 0.369 & 0.165 & 0.234\\
lower bound for $\cQ_{p,\nu}(\eta_{\rm e})$ & 0.115 & 0.026 & 0.025\\
range of $v/\sG$ & $[0.887,\,0.916]$ & $[0.669,\,0.778]$ & $[0.754,\,0.909]$\\
\bottomrule
\end{tabular}
\end{table}
On the interval containing $p=\frac16$ we have $3.63\le\eta_{\rm p}\le3.75$ and $0.669\le v/\sG\le0.680$.

\subsection{Proofs of Proposition~\ref{I:prop:profile} and Proposition~\ref{I:prop:family}}
\begin{proof}[Proof of Proposition~\ref{I:prop:profile}]
By Check 1, there is a real analytic solution on $[0,\Ys+0.026]$. There, from $H'=\varphi H$ and $H(0)>0$, we have $H>0$. By Check 6, this solution extends from $y=0.086$ to $y=\infty$, and there also $yH>0$. Part (i) follows from the form of the series at the center and the value of $H(0)$ in Check 1. Part (ii) follows from Check 1, Check 2, and Check 6. Part (iii) is due to Check 2 ($y\le0.087$) and Check 6 ($y\ge0.086$). Part (iv) is Check 6.

We show (v). The function $\cQ$ is positive for $y\le0.087$ by Check 2, and for $0.086\le y\le1/2.478$ by Check 6. For $y\ge1/2.478$ we have $\eta=1/(V_\infty y)\le1.1$ and $\cQ(y)=2V_\infty y\,\cQ_{1/2,1}(\eta)$. Hence, by Check 7 ($\nu=1$), there is exactly one zero, and $\cQ_{1/2,1}'>0$ there. If we denote the zero by $\eta_{\rm p}$, then $0.643\le\eta_{\rm p}\le0.816$ and the value of $V_\infty$ give $0.54<y_{\rm p}=1/(V_\infty\eta_{\rm p})<0.70$. The last inequality of (v) is due to Check 2.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:prop:family}]
It suffices to take the $\eta_{\rm e}$ of Check 7. The numerical values are given by the minima and maxima over the three columns of Table~\ref{tab:family}.
\end{proof}

\section{Rigorous computer-assisted computations: non-spherical perturbations and the two solutions departing from the self-similar solution}\label{app:computer}

In this appendix we describe the identities for the equations used in Section~\ref{sec:modes} (Section~\ref{subsec:formcheck}) and the computations used in the proofs of Proposition~\ref{prop:profile}, Proposition~\ref{prop:polcover}, Proposition~\ref{prop:axcover}, Proposition~\ref{prop:pol1cover}, and Proposition~\ref{prop:family}. The computations are divided into the six checks of Table~\ref{tab:checks2}.

\begin{table}[!htb]
\centering\small
\caption{The six checks of this appendix, and the main places where their results are used.}\label{tab:checks2}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{46mm}>{\raggedright\arraybackslash}p{45mm}>{\raggedright\arraybackslash}p{44mm}@{}}
\toprule
Check & What is checked & Where it is used & Program\\
\midrule
1 & values and inequalities for the self-similar solution & Proposition~\ref{prop:profile} & \texttt{dom.cpp}\\
2 & even perturbations of degree at least 2 & Proposition~\ref{prop:polcover} & \texttt{coverA.cpp}, \texttt{ucover.cpp}\\
3 & odd perturbations of degree at least 2 & Proposition~\ref{prop:axcover} & \texttt{xcover.cpp}\\
4 & even perturbations of degree 1 & Proposition~\ref{prop:pol1cover} & \texttt{cov1.cpp}\\
5 & absence of extra singular points in a region of the complex plane & Proposition~\ref{prop:profile}(i), Check 2 through Check 4 & \texttt{dom.cpp}\\
6 & the two spherically symmetric solutions departing from the self-similar solution & Proposition~\ref{prop:family} & \texttt{run1.sh}--\texttt{run3.sh}\\
\bottomrule
\end{tabular}
\end{table}

Among the programs accompanying this paper, those for Check 1 through Check 5 are in \texttt{nonspherical\_modes}, and those for Check 6 are in \texttt{departing\_solutions} (except \texttt{re\_dev.py}, whose folder is given where it is used). That all outputs of Check 1 through Check 5 are present, that they cover the required range of $(\lambda,L)$, and that all of them pass, was checked with \texttt{nonspherical\_modes/verify\_final.py}, which reads the outputs again and examines them (that the five rectangles of Check~4 cover the part $|\lambda|\le8$ is not examined there; it is seen directly from their corners). The premises of the computations, the methods of bounding errors, and the compilers used are as described in Section~\ref{subsec:arith}.

\subsection{Identities for the equations of non-spherical perturbations}\label{subsec:formcheck}
In Section~\ref{sec:modes} we write down the equations of non-spherical perturbations in concrete form for each degree and parity. That this form is correct, and the following properties of the constraint relations and the exponents, were checked by symbolic computation. All of these are exact computations that verify identities of rational functions without assigning particular values to $y$, $\lambda$, $L$, and so on, and they involve no rounding errors. The programs are in \texttt{formula\_checks/nonspherical\_equations/identities}. First, using \texttt{derive.py} (which derives the linearized Einstein equations and fluid equations from the metric) and \texttt{mysys.py} (which writes them as linear relations between the highest derivatives and the other unknowns; the programs of (1) and (2) below solve these relations for the highest derivatives and, in the even case, obtain the constraint relations), we derive the equations of the perturbations anew, independently of those in Section~\ref{sec:modes} (the relations \eqref{eq:bgrel} between the functions of the self-similar solution are taken from that section).
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{Equations of even perturbations} (\texttt{eqsym.py}). The equations \eqref{eq:polsys} and \eqref{eq:polcon} are equivalent to the equations derived anew. To find the coefficients of the linear combinations that occur in this comparison, the program divides, in the field of rational functions, by a determinant with the factor $\lambda-2U-5$. This factor cancels, and the identities with the resulting coefficients are checked for all unknowns. The pivots used in solving the equations derived anew for the highest derivatives, the determinant of the coefficients that relate the constraints of the two systems, and all denominators that remain after cancellation contain neither $\lambda$ nor $L$ (up to numerical factors, they are products of powers of $a$, $1\pm a$, $1-3a^2$, $H$, and $\mathsf N$). Hence the equivalence holds for all values of $\lambda$ and $L$, including $\lambda=2U+5$, at every point where $a\ne0$, $a^2\ne1$ and $3a^2\ne1$. In degree at least 2, the trace-free part of the angular components of the equations derived anew gives $\hg^{ab}h_{ab}=0$; this is also shown by the same computation. In degree 1 this part is absent; if $\hg^{ab}h_{ab}=0$ is imposed as a condition on the coordinates, the equivalence holds with $L=2$.
\item \emph{Equations of odd perturbations} (\texttt{axsym.py}). The equation \eqref{eq:axeq} is equivalent to the equations derived anew, and \eqref{eq:axmode} follows from it for all values of $\lambda$ and $L$.
\item \emph{Preservation of the constraint relations} (\texttt{consym.py}). The relations \eqref{eq:polcon} are preserved by \eqref{eq:polsys}.
\item \emph{For even perturbations of degree 1, the change of coordinates satisfies the equations} (\texttt{consym.py}). If $(\tau_0,\tau_1)$ satisfies \eqref{eq:tau}, then \eqref{eq:l1col} satisfies \eqref{eq:polsys} and \eqref{eq:polcon} with $L=2$.
\item \emph{Exponents at the center} (\texttt{censym.py}). For $l\ge2$ (not necessarily an integer), on the kernel of the constraint relations, the exponents of \eqref{eq:polsys} at the center are $l$, $l-1$, $-l-1$, and $-l-2$. (The exponents used in degree 1 are determined in Check 4.)
\item \emph{Exponents at the sonic point and at the light cone} (\texttt{expsym.py}). On the kernel of the constraint relations, the residue matrix has rank at most 1, and its trace is equal to the last exponent in \eqref{eq:exponents}. Hence the exponents are as in \eqref{eq:exponents}. (This computation eliminates three of the unknown functions by means of the constraint relations. Since these relations are independent by Lemma~\ref{lem:conrank}, the result holds by continuity also for the values of $\lambda$ and $L$ for which a denominator of the elimination vanishes.)
\item \emph{The formulas used by the programs} (\texttt{progsym.py}). The formulas by which the programs of Check 2 through Check 4 compute the coefficients agree, as identities, with the equations of this paper rewritten for the unknown functions used there. (The formulas are written down by executing the functions of the programs with symbols instead of numbers.)
\end{enumerate}

\subsection{Values of the self-similar solution, and the representation of numbers}\label{subsec:ssvalues}
\emph{Series of the self-similar solution.} For the power series of $H$ and $V$ we use, without change, the recurrence relations and the upper bounds for the remainders given in Section~\ref{subsec:recur} and Section~\ref{subsec:tail} (there are three kinds of series: around the center, around the sonic point, and around other points; series around complex points are also used). In the computations of Check 1 through Check 5, the initial values $H(0)$ and $H(\Ys)$ of the series around the center and around the sonic point are represented by the following intervals.
\[
|H(0)-5.96701710329563|\le1.2\times10^{-12},\qquad|H(\Ys)-2.439489523930822|\le1.2\times10^{-12}.
\]
Here the centers and the radius of the intervals stand, precisely, for the double precision numbers nearest to them (the same applies to the other decimal numbers used as input of these computations). Since these intervals contain the range \eqref{eq:H0range}, the results apply to the $(H,V)$ chosen in Section~\ref{subsec:choice}.

\emph{Representation of numbers.} The quantities appearing in the computations are mostly represented by one of the following three methods. Each is a pair consisting of an approximate value and an upper bound for its difference from the true value. (In addition, the polynomials of high degree in Check~6 have an error bound for each of their coefficients or, where the approximate solutions of the parts $t'\le0$ and $t'\ge0$ are compared at $t'=0$, one error bound for the whole polynomial; and in some places, as stated in Section~\ref{subsec:arith}, bounds themselves are used instead of such pairs.)
\begin{enumerate}[label=(\alph*),ref=(\alph*),nosep]
\item\label{it:numtm} The pairs of a polynomial and an error bound (Taylor models) described in Section~\ref{subsec:arith}. There are one or two variables, and the total degree is at most 2 in Checks~1 to~5 and at most 8 in Check 6. The coefficients are double precision numbers, numbers of about 32 digits \cite{JMP}, numbers of about 100 digits, or complex numbers whose real and imaginary parts are double precision numbers or numbers of about 32 digits. The variables are real numbers in $[-1,1]$, with one exception: when the self-similar solution is continued from disk to disk in the complex plane, the errors of $H$ and $V$ are represented by two complex variables of absolute value at most 1. The bounds hold for these as well, because all terms except the constant term enter the bounds only through the absolute values of their coefficients. The relative error of one arithmetic operation is counted as in Section~\ref{subsec:arith}; for the two kinds of numbers that do not occur there, it is counted as $8\times10^{-30}$ (complex numbers whose real and imaginary parts are numbers of about 32 digits) and as $10^{-99}$ (numbers of about 100 digits). The Taylor models are used in Check 1, Check 5, and Check 6, and also in Checks~2 to~4 to enclose the values of the self-similar solution on the paths.
\item\label{it:numaf} Pairs of a complex number $c+\sum_kl_k\eps_k$ and an error bound. Here the $\eps_k$ are real numbers of absolute value at most 1, which represent the position on the path, the value of $\lambda$, and the value of $L$. In products and reciprocals, the terms up to first degree in the $\eps_k$ are kept, and the terms of second and higher degree are put into the error. These are used in Check 2 through Check 4.
\item\label{it:numinf} Products of a number of type \ref{it:numaf} and a symbolic monomial $Z_0^{e_0}Z_1^{e_1}Z_2^{e_2}$. The $Z_k$ are arbitrary real numbers not less than 1, which express that $|\lambda|$ or $L$ is arbitrarily large. When two numbers with different powers are added, we bring them to the higher power, using only the fact that $1/Z_k$ is a number in $[0,1]$. If the powers of $Z_k$ differ by $d$ with $1\le d\le4$, we set $t=1/Z_k=\frac12(1+\eps)$, where $\eps$ is a further real number of absolute value at most $1$ (one for each $k$), and $m_d:=\max_{0\le s\le1}(s-s^d)$; since $t-m_d\le t^d\le t$, we replace $t^d$ by $\frac12(1-m_d)+\frac12\eps$ with the error bound $\frac12m_d$ (with $m_d$ rounded up). If they differ by more, we enclose the power of $1/Z_k$ in the disk of radius $\frac12$ centered at $\frac12$. The inequalities obtained in this way hold for all $Z_k\ge1$. These are used in those parts of Check 2 through Check 4 in which the range of $(\lambda,L)$ has no upper limit.
\end{enumerate}

\emph{Standard functions.} In Check 1 through Check 5, premise (3) of Section~\ref{subsec:arith} concerns \texttt{pow} and \texttt{hypot}, for whose relative errors we assumed the same bound as in Appendix~\ref{I:app:computer}, and also the exponential function, sine, and cosine, for whose relative errors we assumed the bound $2\times10^{-15}$. The latter are used, in Check 2 through Check 4, to compute the centers of the boxes which are given in terms of $\arg\lambda$ and logarithms, and upper bounds for the deviations of $\lambda$ and $L$ from affine functions on these boxes. (They are also used in the construction of the paths and of the quadratic forms, where their accuracy does not matter.) For \texttt{pow} there is one exception. In the upper bound $(r'/r)^m\hat\tau$ for the remainder of a series on a smaller disk (Section~\ref{subsec:tail}), the exact value of the power can be less than $2^{-1022}$, the smallest positive normal double precision number, and then \texttt{pow} may return $0$. In this case we assume only that the returned value is finite and nonnegative. This is sufficient. Indeed, the program adds $10^{-300}$ to the upper bound, and it stops unless $\hat\tau<10^7$, $r'\le r$, and $m\ge1$. If the power is less than $2^{-1022}$, then the exact value of the upper bound is less than $10^7\cdot2^{-1022}<10^{-300}$. In Check~6, premise (3) concerns powers, the exponential function (also in the form $e^x-1$), logarithms and, for one bound in \texttt{enc.cpp}, sine, cosine, and absolute values of complex numbers. The bounds into which these values enter all contain a factor of $1+10^{-12}$ or more, or a still larger margin, and we assumed that this covers the relative errors of these functions.

\subsection{Check 1: values and inequalities for the self-similar solution}
Starting from the series at the center and at the sonic point, we join power series of degree 56 centered at points of the real axis successively along the real axis. From these we then make power series of degree 50 centered at lattice points with spacing $0.0025$, joining them vertically. The lattice points are those of the rectangle $0\le\Rea y\le0.260$, $-0.080\le\Ima y\le0.020$, except for those with $\Rea y<0.004$ and those with $\Rea y<0.0345$ and $|\Ima y|\ge0.0262$; near the center and near the sonic point, we use the series at these two points instead. In Section~\ref{subsec:domain} we show that the disks of these series cover the part $\Ima y\le0$ of the set $\cD$ of Check 5, and that they all give the values of one and the same holomorphic function. Up to rounding errors, the radius of every disk whose center is neither $0$ nor $\Ys$ is at most $0.9$ times the distance from its center to the nearest of the four points $0$, $\Ys$, and $0.0215\pm0.0373i$. The last two are approximate positions of complex singular points of the self-similar solution near the center. They were found by a non-rigorous computation; a more accurate one, also non-rigorous, gives $0.0219\pm0.0367i$. These two points serve only as a guide for choosing the radii: that the series converge in the disks, and the upper bounds for their remainders, are verified by the method of Section~\ref{subsec:tail}, and do not depend on these positions.

Dividing the interval $0\le y\le0.215$ of the real axis into 4300 subintervals, we checked the following.
\begin{gather*}
a_x\ge0.9999,\qquad b_x\ge0.3980,\qquad\frac Py\ge5.47,\qquad\frac{2\bar M}y\le0.4777,\qquad\Gb\pm V\ge0.385,\\
\Gb^2-P^2\ge3.5\times10^{-4}\ (y\le\Yc-0.0002),\qquad\Gb^2-P^2\le-3.0\times10^{-4}\ (y\ge\Yc+0.0002).
\end{gather*}
Moreover, for $|y-\Yc|\le0.0004$, the quantity $(\Gb^2-P^2)/(y-\Yc)$ lies in $[-2.98931,-2.98840]$. Here $\Yc$ is enclosed by $|\Yc-0.202134682010|\le10^{-9}$ by means of $a(0.202134682010-10^{-9})<1<a(0.202134682010+10^{-9})$. At the outer end, $1.0142\le a(0.2149999997)\le1.0143$.

The values of $a_x$ at the sonic point and at the light cone are determined by the value of $H$. Since $aW=U+2$, the expression for $q$ in \eqref{eq:bgrel} can be written as $(1-3a^2)q=a(2U+3-\frac23\eta)$. At $y=\Yc$ we have $a=1$, hence $q=-U-\frac32+\frac13\eta$, and from $a_x=-1-2aq-2U$ we obtain
\begin{equation}\label{eq:axyc}
a_x(\Yc)=2-\tfrac23H(\Yc)^2.
\end{equation}
At $y=\Ys$ we have $3a^2=1$, so that $\eta=3U+\frac92$. Differentiating the expression for $q$ with respect to $x$, setting $y=\Ys$, and simplifying with \eqref{eq:bgrel}, we obtain $(a_x-1)^2=2U(U+1)$. By the bound $a_x\ge0.9999$ above, only one of the roots remains, and
\begin{equation}\label{eq:axys}
a_x(\Ys)=1+\sqrt{2U(\Ys)(U(\Ys)+1)},\qquad U(\Ys)=\tfrac13\bigl(H(\Ys)^2-\tfrac92\bigr).
\end{equation}
From $H(\Ys)=2.4394\ldots$ (Section~\ref{subsec:choice}) and from $0.98690\le H(\Yc)\le0.98691$, which is obtained from the series, we have
\begin{equation}\label{eq:axval}
2.1980\le a_x(\Ys)\le2.1981,\qquad1.3506\le a_x(\Yc)\le1.3507.
\end{equation}
We also checked that enclosing $a_x=-1-2aq-2U$ directly by means of the series yields values in the same ranges.

\emph{Proof of Proposition~\ref{prop:profile}.} Part (ii) follows from the lower bounds for $a_x$ and $b_x$. We show (i). For $0<y\le0.215$, we have $a>0$ from $P/y>0$. Since $a_x>0$, the function $a$ is strictly increasing on $[0,0.215]$, there is exactly one point there where $a=1/\sqrt3$ and exactly one where $a=1$, and $a'>0$ at these two points. In Check 5 we verify that for $0\le y\le0.2455$ the functions $(1-3a^2)\Gb^2$ and $(1-a^2)\Gb^2$ have no zeros other than simple zeros at $\Ys$ and $\Yc$, respectively; hence $a>1$ also for $0.215\le y\le0.2455$.

\subsection{A test using quadratic forms}\label{subsec:quad}
Check 2 through Check 4 use the same method. Let $Z$ be an unknown function with $n$ components, satisfying along a path a linear ordinary differential equation $Z'=FZ$ in a variable $\tau$ and a constraint relation $\mathsf RZ=0$.

\begin{lemma}\label{lem:quad}
Let $\mathcal M(\tau)$ be a continuous, piecewise smooth function with values in Hermitian matrices, let $\gamma(\tau)$ be a piecewise continuous real-valued function, and suppose that
\begin{equation}\label{eq:quadD}
\mathcal X:=F^*\mathcal M+\mathcal MF+\mathcal M'-2\gamma\mathcal M
\end{equation}
is positive definite on the kernel of $\mathsf R(\tau)$. Then, if $Z\ne0$, the quantity $Q:=\ip{\mathcal MZ}Z$ multiplied by $\exp(-2\int\gamma\,d\tau)$ is strictly increasing in $\tau$.
\end{lemma}
\begin{proof}
Differentiating, we obtain $\exp(-2\int\gamma\,d\tau)\ip{\mathcal XZ}Z>0$.
\end{proof}

The path consists of a polygonal line and the parts near its ends. We divide each segment of the polygonal line into subintervals. The spiral parts which lead to the end points $y_1+h_0$ described below are also divided, and each piece of them is replaced by its chord. We represent the position within a subinterval by $\tau\in[-1,1]$. The length of a subinterval is at most about $0.003$, and at most about $0.1$ times the distance from its initial point to the nearest singular point. When the test fails, we refine the subdivision in stages, reducing both of these bounds to about one half at each stage; the second one becomes $0.05$ times and $0.025$ times the distance (in Check 4, further $0.0125$ times). We fix the values of $\mathcal M$ at the ends of the subintervals and take it to be affine in between. The quantity $\gamma$ is a constant on each subinterval. These are determined by computations in ordinary precision. The validity of the test does not depend on how they were determined. The quantities determined by the self-similar solution (14 of them, such as $a$, $\frac1{1+a}$, $W$, $U$, $q$, $\eta$, $\mathsf N$, $\frac1{\mathsf N}$, $dx/d\tau$, and $\frac1{1-a}dx/d\tau$) are enclosed on each subinterval by a quadratic polynomial in $\tau$ and an error bound (another method is used on the parts of the paths which are shrunk when the range of $(\lambda,L)$ has no upper limit; it is described at the end of the paragraph ``Boxes'' of Check~2). Near the light cone and near the sonic point, the quantities $1-a^2$ and $1-3a^2$, respectively, are computed in forms in which the factors $y-\Yc$ and $y-\Ys$ have been taken out exactly. Near a singular point $y_1\in\{\Ys,\Yc\}$, the subintervals are represented using $y-y_1$ as the variable instead of $y$. The value of $y_1$ is known only up to an error (about $10^{-9}$ for $\Yc$, and less than $10^{-12}$ for $\Ys$), and the endpoint of the last subinterval represented in $y$ may differ by this error from the initial point of the next subinterval. To cover this mismatch, we add to the endpoint of the last subinterval represented in $y$ an error equal to the computed upper bound for the error of $y_1$, slightly enlarged so as to include the rounding errors.

We construct a basis of the kernel of $\mathsf R(\tau)$ by adding to a basis at the middle of the subinterval corrections determined by the constraint relations, and denote by $\mathsf G$ the matrix formed from these vectors. The entries of $\mathsf G^*\mathcal X\mathsf G$ are obtained by computations which keep the terms of first degree in $\tau$, $\lambda$, and $L$ (the numbers of type \ref{it:numaf} of Section~\ref{subsec:ssvalues}). Where the numbers of type \ref{it:numinf} are used, the entries of $F$ are brought to one and the same monomial $\Pi:=Z_0^{e_0}Z_1^{e_1}Z_2^{e_2}$ with $e_k\ge0$ (so that $\Pi\ge1$); we take $\gamma$ to be $\Pi$ times a constant and use $\Pi^{-1}\mathcal X$ in place of $\mathcal X$. (Each row of $\mathsf R(\tau)$ is also divided by a monomial in the $Z_k$, which does not change the kernel.) Unless $\Pi$ is the constant $1$, each entry of $\Pi^{-1}\mathcal M'$ is replaced by the disk centered at $0$ whose radius is an upper bound for the absolute value of the entry of $\mathcal M'$. We decompose the central value of $\mathsf G^*\mathcal X\mathsf G$ as $\mathsf L\mathsf L^*$, and check that
\begin{equation}\label{eq:accept}
\mathsf L^{-1}\,\mathsf G^*\mathcal X\mathsf G\,(\mathsf L^{-1})^*\ge0.005
\end{equation}
holds on the whole of the subinterval and on the whole of the box (the range of $(\lambda,L)$ described below). When this cannot be checked at once, we divide the subinterval into $2$ or $4$ equal parts (in Check 4, further into $8$) and check that it holds on all the parts. Here we use, in place of $\mathsf L^{-1}$, its approximate value computed in ordinary precision. This is enough, because if the left-hand side formed with this matrix is positive definite, then this matrix is invertible and $\mathsf G^*\mathcal X\mathsf G$ is positive definite. In particular, the columns of $\mathsf G$ are then linearly independent; since the computation of the corrections also confirms that the constraint relations are independent, these columns form a basis of the kernel. The left-hand side is the sum of a Hermitian matrix which is of first degree in the $\eps_k$ of \ref{it:numaf}, and an error. The smallest eigenvalue of the former is a concave function of the $\eps_k$, so that it suffices to examine the vertices of their range. The latter is bounded by the largest of the sums of the absolute values of the entries in one row.

\emph{The end at the center.} Let $y_0$ be a point on the path close to the center ($|y_0|\le1.7\times10^{-3}$, taken closer to the center the larger $|\lambda|$ is), and take it as the start of the path. Between the center and this point we set $y=y_0e^\tau$, $\tau\le0$. We multiply the components of the unknown function by powers of $|y|/|y_0|$, so that a solution regular at the center is at most a constant multiple of $|y|^{l-1}$. Taking $\mathcal M$ and $\gamma=\gamma_0$ to be constants, we enclose the coefficients over the whole of $|y|\le|y_0|$ in one range (powers of $|y_0|/|y|\ge1$ are treated like the powers of the $Z_k$ in \ref{it:numinf} of Section~\ref{subsec:ssvalues}, except that, for the even perturbations in the first row of Table~\ref{tab:boxes}, the number with the lower power is simply replaced by the disk centered at $0$ whose radius is an upper bound for its absolute value) and check that $\mathcal X>0$. If $\gamma_0<l-1$, then $e^{-2\gamma_0\tau}Q\to0$ as $\tau\to-\infty$; hence, for a nonzero solution regular at the center, $Q>0$ at the start of the path.

\emph{The end at a singular point.} Let $y_1\in\{\Ys,\Yc\}$. We end the path at a point $y_1+h_0$ near $y_1$ ($|h_0|\le4\times10^{-5}$; it is taken smaller when $|\lambda|$ or $L$ is large, and also when $|\lambda|<3$), and beyond it we take the spiral
\begin{equation}\label{eq:spiral}
y=y_1+h_0e^{-(1-i\varkappa)\tau},\qquad\tau\ge0
\end{equation}
(here $\varkappa$ is a real number fixed for each path; there is also a spiral part before $y_1+h_0$, and the $\varkappa$ there may differ from this value). Taking $\mathcal M$ and $\gamma=\gamma_0$ to be constants, we enclose the whole of $|y-y_1|\le|h_0|$ in one range and check that $\mathcal X>0$ and $\gamma_0>0$. For a bounded solution, $e^{-2\gamma_0\tau}Q\to0$ as $\tau\to\infty$; hence, for a solution regular at $y_1$, $Q\le0$ at $\tau=0$. A solution regular at $y_1$ is single-valued near $y_1$, so that the solution does not change however many times the spiral winds.

Therefore, for a nonzero solution regular at the center, Lemma~\ref{lem:quad} gives $Q>0$ at the end of the path starting from the center. For a solution regular at $y_1$, $Q\le0$ at the start of the path going toward $y_1$.

\subsection{Check 2: even perturbations of degree at least 2}
\emph{Unknown functions.} So that the coefficients do not become large when $\lambda$ or $L$ is large, we use, instead of $T$ in \eqref{eq:polsys},
\[
T+\frac{\varrho\,\mathsf Y}{L\mathsf N},\qquad\mathsf Y:=2aJ+\frac\lambda2K+\frac{3\lambda}4w-3a\lambda\sv,\qquad\varrho:=\frac{L|\mathsf N|}{\mathsf m^2},\qquad\mathsf m^2:=|\lambda|^2+L|\mathsf N|+1
\]
and balance the scales by dividing $K$ by $\min(1,\kappa_{\mathrm c}^2/\mathsf m^2)$, $J$ by $\kappa_{\mathrm c}$, and the above quantity by $\kappa_{\mathrm s}/\mathsf m^2$. Here
\[
\kappa_{\mathrm c}:=|\lambda|+\sqrt{L|\mathsf N||1-a^2|}+1,\qquad\kappa_{\mathrm s}:=|\lambda|+\sqrt{L|\mathsf N||1-3a^2|}+1.
\]
For $|\lambda|$, $L$, $|\mathsf N|$, and so on, we use approximate values at the center of the box and on the path. The scales of $K$, $J$, $T$ are constants on each subinterval, and at the ends of the subintervals we connect them by rewriting the same quadratic form in the neighboring scales. We take $\varrho$ to be of first degree in $\tau$ within a subinterval, and add to the equations the terms arising from its derivative. There are seven unknown functions and three constraint relations, and the kernel is 4-dimensional.

\emph{Paths.} A path consists of three parts: from the center to a point $\mathsf J$, from $\mathsf J$ to the sonic point, and from $\mathsf J$ to the light cone. We use 147 sets of paths, chosen according to various values of $\arg\lambda\in[0,\frac\pi2]$ and $|\lambda|/\sqrt L$. The point $\mathsf J$ lies in the lower half-plane. Let $Q_1$, $Q_{\mathrm s}$, $Q_{\mathrm c}$ be the values at $\mathsf J$ of the quadratic forms on the three parts, and $\mathcal M_1$, $\mathcal M_{\mathrm s}$, $\mathcal M_{\mathrm c}$ their matrices. We choose positive numbers $\theta_1$, $\theta_2$, and check that
\begin{equation}\label{eq:atJ}
\theta_1\mathcal M_{\mathrm s}+\theta_2\mathcal M_{\mathrm c}-\mathcal M_1>0\qquad(\text{on the kernel of }\mathsf R\text{ at }\mathsf J)
\end{equation}
on the whole box.

Suppose that $(\lambda,L)$ is a pair to be ruled out, and take a nonzero solution $Z$. As shown in Section~\ref{subsec:domain}, $Z$ extends as a single-valued holomorphic function to the set obtained by removing $0$ from a region containing the three parts of the path, so that the values on the three parts are all values of one and the same solution. By what was said at the end of Section~\ref{subsec:quad}, we have $Q_1(\mathsf J)>0$, $Q_{\mathrm s}(\mathsf J)\le0$, and $Q_{\mathrm c}(\mathsf J)\le0$, and \eqref{eq:atJ} gives $Q_1(\mathsf J)<\theta_1Q_{\mathrm s}(\mathsf J)+\theta_2Q_{\mathrm c}(\mathsf J)\le0$, which is a contradiction. Hence there is no pair to be ruled out in a box which has passed the test.

\emph{Boxes.} The property of being a pair to be ruled out is unchanged when $\lambda$ is replaced by $\bar\lambda$ (Section~\ref{subsec:pol2}); hence we examine only the range $\Ima\lambda\ge0$. We divide the range as in Table~\ref{tab:boxes}. The first row of the table is the part $\Rea\lambda=0$, $|\lambda|^2+L\le10^8$. The second through seventh rows cover the part $|\lambda|^2+L\ge10^8$. Indeed, if $|\lambda|/\sqrt L>158.12$, then $|\lambda|\ge9999.7$, so that the pair falls into the third or the fourth row. If $|\lambda|/\sqrt L<0.01005$, then $L\ge0.9998\times10^8$, so that it falls into one of the fifth, sixth, and seventh rows. In the ranges without an upper limit, we use the numbers of type \ref{it:numinf} of Section~\ref{subsec:ssvalues} and represent $(\lambda,L)$ as a product of a point of a box of finite size and powers of the $Z_k$. For example, in the second row we set $(\lambda,\sqrt L)=Z_0(\lambda',\sqrt{L'})$, $|\lambda'|^2+L'=10^8$, and the boxes are rectangles in $(\arg\lambda,\log(|\lambda|/\sqrt L))$. In the third and fourth rows we shrink the path near the center in proportion to $1/Z_1$. Here $Z_1$ is $|\lambda|/9999$ in the third row and $(|\lambda|/\sqrt L)/(10^4/\sqrt{4000})$ in the fourth row. In the fifth through seventh rows we shrink the paths near the sonic point and the light cone in proportion to $1/Z_1^2$. Here $Z_1^2$ is $L/(0.99\times10^8)$ in the fifth and sixth rows and $(L/|\lambda|^2)/(0.99\times10^4)$ in the seventh row. In the second row the path is not shrunk. The stretch between the shrunk part and the part which is not shrunk is treated with a single constant quadratic form, as follows. Near the center, let $y_{\mathrm a}$ be the end point of the part to be shrunk; then this stretch is $y=y_{\mathrm a}/r$, $1\le r\le Z_1$. We regard $r$ and $Z_1/r$ as two independent numbers not less than 1, represent them by two of the symbols of \ref{it:numinf}, and examine the whole stretch at once. We take the scales of the unknown functions and $\varrho$ to be products of powers of $r$ and $Z_1/r$ which agree with those of the neighboring parts at both ends, and add to the equations the terms arising from their derivatives. Near $y_1\in\{\Ys,\Yc\}$, let $y_1+h_{\mathrm a}$ be the starting point of the part to be shrunk; then this stretch is $y=y_1+h_{\mathrm a}/r^2$, $1\le r\le Z_1$, and we proceed in the same way. On the shrunk parts and on these stretches, the quantities determined by the self-similar solution must be enclosed for all $Z_1\ge1$ at once. Near the center, we enclose each of the functions $a/y$, $yW$, $U$, $q/y$, $\eta$, $y^2\mathsf N$, $1/(y^2\mathsf N)$ and $dx/dy$ in one disk for all $y$ with $|y|\le r_0$, where $r_0$ is the largest value of $|y|$ on the subinterval before the shrinking (for the stretch, $r_0=|y_{\mathrm a}|$). Near $y_1$, one of $1-a$ and $1-3a^2$ vanishes at $y_1$ (the former if $y_1=\Yc$, the latter if $y_1=\Ys$). We enclose in the same way, for all $y$ with $|y-y_1|\le r_0$, the quotient of this one by $y-y_1$, the other one, each of $a$, $1+a$, $W$, $U$, $q$, $\eta$, $\mathsf N$, $dx/dy$, and the reciprocals that are needed, where $r_0$ is the largest value of $|y-y_1|$ on the subinterval before the shrinking (for the stretch, $r_0=|h_{\mathrm a}|$). Since the shrinking only decreases $|y|$ and $|y-y_1|$, these disks are valid for every $Z_1\ge1$. The factors $y$ and $y-y_1$ themselves are represented by numbers of type \ref{it:numinf}, and the 14 quantities are computed from these factors and the disks.

\begin{table}[t]\centering\small
\caption{The ranges of $(\lambda,L)$ examined in Check 2 and Check 3, and the numbers of boxes which passed the test. In every row, the number of boxes which did not pass the test is 0. Here $\Rea\lambda\ge0$, $\Ima\lambda\ge0$, and $L\ge6$.}\label{tab:boxes}
\begin{tabular}{@{}clrr@{}}\toprule
Row & Range & \shortstack[r]{Even perturbations\\(Check 2)} & \shortstack[r]{Odd perturbations\\(Check 3)}\\\midrule
1 & $\Rea\lambda=0$, $|\lambda|^2+L\le10^8$ & 36\,022 & 10\,685\\
2 & $|\lambda|^2+L\ge10^8$, $0.01005\le|\lambda|/\sqrt L\le158.12$ & 8\,193 & 1\,568\\
3 & $|\lambda|\ge9999$, $L\le4000$ & 4\,988 & 1\,056\\
4 & $L\ge4000$, $|\lambda|\ge158.12\sqrt L$ & 23 & 16\\
5 & $L\ge0.99\times10^8$, $1\le|\lambda|\le100$ & 752 & 752\\
6 & $L\ge0.99\times10^8$, $|\lambda|\le1$ & 26 & 24\\
7 & $|\lambda|\ge100$, $|\lambda|/\sqrt L\le0.01005$ & 16 & 16\\\midrule
& Total & 50\,020 & 14\,117\\\bottomrule
\end{tabular}
\end{table}

When an initial box does not pass the test, we divide it into two and repeat. (The quadratic forms are chosen by computations in ordinary precision, so the numbers of boxes may differ slightly in another computing environment.) In every range, all boxes passed the test after finitely many steps. For the even perturbations in the first row, the exponent $\gamma_0$ at the end at the center was at most $-0.99$ (smaller than $l-1\ge1$), and $\gamma_0$ at the end at the singular point was at least $0.04$. In the second through seventh rows, we checked that $\gamma_0\le0$ at the end at the center and $\gamma_0>0$ at the end at the singular point.

\subsection{Check 3: odd perturbations of degree at least 2}
Set $\mathsf q_1:=\lambda-2$ and $\mathsf V_1:=L\mathsf N-4\eta(U+\frac43)$, and for a solution $\phi$ of \eqref{eq:axmode} set
\[
\mathsf P_1:=\mathsf q_1\phi+(1+a)\phi',\qquad\mathsf P_2:=\mathsf q_1\phi-(1-a)\phi',\qquad\mathsf P_0:=\mathsf P_1'.
\]
Then $Z:=(\mathsf P_0,\mathsf P_1,\mathsf P_2,\phi)$ satisfies the constraint relations
\[
(1-a)\mathsf P_0=(\mathsf q_1+a_x)\mathsf P_1+\mathsf V_1\phi,\qquad2\mathsf q_1\phi=(1-a)\mathsf P_1+(1+a)\mathsf P_2
\]
and the equations
\begin{gather*}
(1-a)\mathsf P_0'=(\mathsf q_1+2a_x)\mathsf P_0+\bigl(a_{xx}+\tfrac12\mathsf V_1\bigr)\mathsf P_1-\tfrac12\mathsf V_1\mathsf P_2+(\mathsf V_1)_x\phi,\qquad\mathsf P_1'=\mathsf P_0,\\
(1+a)\mathsf P_2'=-(\mathsf q_1+a_x)\mathsf P_2-\mathsf V_1\phi,\qquad\phi'=\tfrac12(\mathsf P_1-\mathsf P_2).
\end{gather*}
The kernel of the constraint relations is 2-dimensional (that this is so also at $\Yc$ uses $\mathsf V_1(\Yc)\ne0$ of Section~\ref{subsec:axial}). In the computation, we balance the scales by dividing $\mathsf P_0$, $\mathsf P_1$, $\mathsf P_2$, $\phi$ by $\mathsf m^2/\kappa_{\mathrm c}$, $1$, $\min(1,\kappa_{\mathrm c}^2/\mathsf m^2)$, $\kappa_{\mathrm c}/\mathsf m^2$, respectively ($\mathsf m$, $\kappa_{\mathrm c}$, and the way of connecting at the ends of the subintervals are the same as in Check 2). The exponents at $\Yc$ are $0$ and $(2-\lambda)/a_x(\Yc)-2$, and the real part of the latter is at most $-0.51$. Therefore $Z$ being bounded at $\Yc$ is equivalent to $\phi''$ being bounded near $\Yc$. The sonic point is not a singular point of these equations.

There is a single path, from the center to the light cone. We check that $\gamma_0\le0$ at the end at the center and $\gamma_0>0$ at the end at the light cone. For a nonzero solution regular at the center, $Q>0$ is preserved up to the end of the path, whereas for a solution regular at the light cone, $Q\le0$ at the end of the path; hence the only solution regular at both is 0. The range of $(\lambda,L)$ is divided in the same way as in Check 2, and the numbers of boxes are as in Table~\ref{tab:boxes}. The way of shrinking the paths in the third through seventh rows of the table is also the same as in Check 2 (there is no shrinking near the sonic point). The reason why $\lambda$ may be replaced by $\bar\lambda$ is also the same as in Check 2.

\subsection{Check 4: even perturbations of degree 1}
We use the equations for $\mathsf V$ of Section~\ref{subsec:pol1}. For $|\lambda|\le8$ we have $\mathsf V=(\sfC,J,\sv)$ (there is one constraint relation, and the kernel is 2-dimensional), and for $|\lambda|\ge8$ we have $\mathsf V=(w,\sv)$. For $|\lambda|\le8$ we balance the scales by dividing $\sfC$ and $J$ by $|\lambda|+1$ (the value at the center of the box). In the denominators of the equations there appear $q$ and $6W-4a\eta$ for $|\lambda|\le8$, and
\[
36(\lambda-2)(4-\lambda)+24a^2\eta U-24(U+2)\eta+16a^2\eta^2,\qquad(U+2)(1+a^2)+\tfrac23a^2\eta-2a^2-\lambda
\]
for $|\lambda|\ge8$. That these do not vanish on the path, except at the center, is also checked for each box. The exponents at the center are $0,-3$ for $|\lambda|\le8$ and $1,-3$ for $|\lambda|\ge8$ (this is shown in the next paragraph), and the exponents at the sonic point are $0$ and $(2-\lambda)/a_x(\Ys)-1$. We check that $\gamma_0<-0.5$ at the end at the center and $\gamma_0>0$ at the end at the sonic point. Hence $Q>0$ for every nonzero solution bounded at the center. There is a single path, from the center to the sonic point.

\emph{The exponents at the center.} By \eqref{eq:bgrel}, as $x\to0$ we have $a/x\to1$, $xW\to1$, $U\to-1$, and $q/x\to1-\frac23H(0)^2\ne0$. Inserting the expansions at $x=0$ into the equations for $\mathsf V$, we find that, up to terms which are $O(x)$ times the unknowns, they are $xw'=w$ and $x\sv'=-3\sv$ for $|\lambda|\ge8$, and
\[
x(2\sfC+J)'=-3(2\sfC+J),\qquad x\sv'=-3\sv,\qquad x\sfC'=2\sv-\frac{3(1-\lambda)}{3-2H(0)^2}\bigl\{2\sfC+J+(6-2\lambda)\sv\bigr\}
\]
for $|\lambda|\le8$. (For $|\lambda|\ge8$, the two denominators displayed above are equal at the center to $-12\{3(\lambda-2)(\lambda-4)+2H(0)^2\}$ and $1-\lambda$. The first one is not 0 either, because $|(\lambda-2)(\lambda-4)|\ge24>\frac23H(0)^2=23.7\ldots$.) For $|\lambda|\le8$, the remaining constraint relation, multiplied by a suitable function, becomes at $x=0$
\[
\bigl\{3(\lambda-2)(\lambda-4)+2H(0)^2\bigr\}(2\sfC+J)=2\bigl\{3(\lambda-2)(\lambda-4)+(4\lambda-10)H(0)^2\bigr\}\sv .
\]
The difference of the two expressions in braces is $4(\lambda-3)H(0)^2$, and at $\lambda=3$ the first one is $2H(0)^2-3\ne0$, so the two are not both 0. Hence the kernel of the constraint relation at $x=0$ is spanned by the vector with $2\sfC+J=\sv=0$, which has the exponent $0$, and one more vector, and the other exponent on the kernel is $-3$.

The whole of $\Rea\lambda\ge0$, $\Ima\lambda\ge0$ was covered by boxes as follows. For $|\lambda|\le8$, the boxes are rectangles in $(\Rea\lambda,\Ima\lambda)$, and they cover the parts of $[2,8]\times[0,8]$, $[0,2]\times[2,8]$, $[0.5,2]\times[0,2]$, $[0,0.5]\times[0.5,2]$, and $[0,0.5]\times[0,0.5]$ which lie in $|\lambda|\le8$ (boxes which do not meet $|\lambda|\le8$ are left out); the numbers of boxes are, in order, $1836$, $435$, $1300$, $556$, and $4631$. For $8\le|\lambda|\le1000$ there are 1379 boxes, which are rectangles in $(\arg\lambda,\log|\lambda|)$, and for $|\lambda|\ge1000$ there are 40 boxes, which are intervals of $\arg\lambda$. For $|\lambda|\ge1000$ we set $Z_1=|\lambda|/1000$, use the numbers of type \ref{it:numinf} of Section~\ref{subsec:ssvalues}, and shrink the path near the center in proportion to $1/Z_1$, in the same way as in the third row of the table of Check 2. The number of boxes which did not pass the test is 0. There are many boxes near $\lambda=0$ because there the difference of the two exponents $0$ and $(2-\lambda)/a_x(\Ys)-1$ at the sonic point is small ($0.09$ at $\lambda=0$), so that it is difficult to distinguish the solution regular at the sonic point from the solutions which are not.

\subsection{Check 5: absence of extra singular points in a region of the complex plane, and continuation along paths}\label{subsec:domain}
Let $\cD$ be the union of the following three rectangles.
\begin{gather*}
0\le\Rea y\le0.0045,\ |\Ima y|\le0.008;\qquad0.0045\le\Rea y\le0.0345,\ |\Ima y|\le0.0262;\\
0.0345\le\Rea y\le0.26,\ |\Ima y|\le0.08.
\end{gather*}
A function is said to be holomorphic on $\cD$ if it is holomorphic in a neighborhood of $\cD$, and similarly for the other sets below.

\emph{The paths lie in $\cD$.} For each of the 147 sets of paths, we checked that all segments of the polygonal lines, including the segment from the center to the first vertex, lie in $\cD$. (On a segment, $\Ima y$ is an affine function of $\Rea y$, so it suffices to examine the ends of the segment and its points with $\Rea y=0.0045$ and $\Rea y=0.0345$.) The spiral parts begin at a distance of at most $0.012$ from $\Ys$ and at most $0.047$ from $\Yc$, and the distance decreases along them; the disks with these radii around $\Ys$ and $\Yc$ lie in $\cD$. The parts of the paths obtained by shrinking, and the stretches joining them to the other parts, lie, up to rounding errors, on the segment from the center to the first vertex or in these two disks. Those near the center have nonnegative real part and absolute value less than $0.0045$, so that the rounding errors do not take them out of $\cD$. Hence all the paths used in Check 2 through Check 4 lie in $\cD$.

\emph{The disks give the values of one function.} The series of Check 1 at the lattice points were made by continuation from the real axis along vertical lines. The disk of each of these series contains the square of side $0.0025$ centered at the lattice point (for $\Ima y\le0$, the radii are at least $0.0053$), and these squares, together with the disks around the center and the sonic point, cover the part $\Ima y\le0$ of $\cD$. Following the vertical line through the common side of the squares of two horizontally adjacent lattice points from the real axis to this side, we see that the two series agree there. The disks around the center and the sonic point, whose centers lie on the real axis, are treated in the same way. Hence the series define one holomorphic function on the part $\Ima y\le0$ of $\cD$. Since the self-similar solution is real on the real axis, this function extends to $\cD$ in such a way that its values at $\bar y$ are the complex conjugates of those at $y$. Moreover, in every disk whose center lies in $\cD$, the series gives the values of this function at all points of $\cD$ belonging to the disk. Indeed, the range of $\Ima y$ in $\cD$ does not become narrower as $\Rea y$ increases, so such a point can be joined to the center of the disk by a horizontal and a vertical segment which lie in $\cD$ and in the disk.

\emph{Zeros of the denominators.} Since the values at $\bar y$ are the complex conjugates of those at $y$, it suffices to examine the part $\Ima y\le0$ of $\cD$. We covered it by 75\,484 rectangles with sides of length at most $0.0005$, and on each of them, using the series of Check 1, we checked the following.
\begin{gather*}
|H|\ge0.766,\qquad\Rea\Gb^2\ge0.183,\\
\bigl|(1-3a^2)\Gb^2\bigr|\ge0.112\ (\text{near }\Ys\text{, after division by }y-\Ys),\\
\bigl|(1-a^2)\Gb^2\bigr|\ge0.0177\ (\text{near }\Yc\text{, after division by }y-\Yc).
\end{gather*}
Since $\Rea\Gb^2>0$ on $\cD$, the function $\Gb$, being the square root with positive real part, is holomorphic on $\cD$. The denominators of the coefficients of \eqref{eq:polsys} and \eqref{eq:axmode} are products of powers of $y$, $H$, $\Gb$, $1-a^2$, and $1-3a^2$; hence the only singular points in $\cD$ are $0,\Ys,\Yc$ (the other denominators of the equations of Check 4 have been examined on the paths).

\emph{Solutions continued along the paths.} If we move the points of $\cD\setminus\{0\}$ horizontally to the line $\Rea y=0.1$, they do not leave $\cD\setminus\{0\}$, because the range of $\Ima y$ in $\cD$ does not become narrower as $\Rea y$ increases and is the same for all $\Rea y\ge0.0345$, and the point $0$ lies on the left edge of $\cD$. Hence $\cD\setminus\{0\}$ can be contracted within itself to a segment, and is simply connected; for the same reason, so is $\cD$. Therefore a solution of \eqref{eq:polsys} or \eqref{eq:axmode} on the segment $(0,\Yc]$ which is analytic at $\Ys$ and $\Yc$ extends to a single-valued holomorphic function on $\cD\setminus\{0\}$. All the paths used in Check 2 and Check 3 lie in $\cD$, so that continuation along any of these paths gives the values of this function.

The path from the center to the sonic point used in Check 4 lies in the range $\Rea y\le0.1$. The set obtained by removing $0$ from the part of $\cD$ with $\Rea y<\Yc$ is also simply connected, for the same reason; hence the same holds for solutions on the segment $(0,\Yc)$ which are analytic at $\Ys$. However, the denominators of the equations of Check 4 may vanish also at points of $\cD$ other than $0,\Ys,\Yc$ (non-rigorous computations indicate such a point at $y\approx0.0395-0.0270i$). For this reason, in Section~\ref{subsec:pol1}, where the result of Check 4 is used, it is not the unknown function of Check 4 but the original unknown function $Z_1$ that is continued along the path.

\subsection{Check 6: the two solutions departing from the self-similar solution}\label{subsec:chkF}
In this subsection, $\xi$ denotes not a vector field but the real variable defined below. The main programs are \texttt{enc.cpp} (which encloses the self-similar solution and the growing mode), \texttt{residU.cpp} (which computes upper bounds for the residual of the approximate solution), \texttt{grow.cpp} (which computes upper bounds for the rate of growth of the energy of the difference), and \texttt{cubic2.py} (which integrates the inequality for the energy of the difference); \texttt{st2gen.cpp}, \texttt{st2res.cpp}, \texttt{st2grow.cpp}, and \texttt{st2cub.py}, which do the same for the part $t'\ge0$; and \texttt{final.cpp}, \texttt{bar1.cpp}, \texttt{bar2.cpp}, and \texttt{st2fin.cpp}, which carry out the final tests. The programs \texttt{cubic2.py} and \texttt{st2cub.py} are written in Python; they mainly compute the four arithmetic operations, powers, square roots, exponentials, and logarithms of positive numbers in double precision, and cover the rounding errors by multiplying by $1+10^{-9}$. The decimal numbers that determine the approximate solution, the coordinates and the weights ($4.6$, $0.005$, $0.14$, and so on) stand, precisely, for the double precision numbers nearest to them.

\emph{Values of the self-similar solution.} First, the method of Section~\ref{subsec:choice}, in which $H(0)$ and $H(\Ys)$ are the unknowns, is used in computations with about 100 digits, and it is checked that there is a solution for which these two values lie, respectively, within $10^{-36}$ of two fixed numbers. The first 45 digits of these numbers are the same as those of the two numbers displayed in Section~\ref{subsec:choice}. The $(H,V)$ chosen in Section~\ref{subsec:choice} lies in this range. The computation below is carried out for all solutions in this range, so its results apply to $(H,V)$.

\emph{Unknown functions.} We use $\mathsf x:=y^2$, $\mathsf h:=\log H(z,y)$, $\mathsf u:=V(z,y)/y$, and $\mathsf m:=\bar M/y^3$ (where $\bar M:=\int_0^yH(z,y')^4y'^2dy'$). These are smooth functions of $\mathsf x$. Set $\theta:=1$ and
\[
\sfA:=2\theta+e^{-\mathsf h}\mathsf u,\qquad\Gamma^2=1+\mathsf x(\mathsf u^2-2\mathsf m).
\]
Then \eqref{I:eq:red} gives
\begin{equation}\label{eq:hum}
\begin{aligned}
\mathsf h_s&=-\theta-2\mathsf x\sfA\mathsf h_{\mathsf x}-e^{-\mathsf h}\bigl(\mathsf u+\tfrac23\mathsf x\mathsf u_{\mathsf x}\bigr),\\
\mathsf u_s&=-\sfA(\mathsf u+2\mathsf x\mathsf u_{\mathsf x})-e^{-\mathsf h}\bigl(2\Gamma^2\mathsf h_{\mathsf x}+\mathsf m+\tfrac13e^{4\mathsf h}\bigr),\\
\mathsf m_s&=\theta(2\mathsf m-2e^{4\mathsf h})-\tfrac43e^{3\mathsf h}\mathsf u.
\end{aligned}
\end{equation}
The third equation is obtained by substituting the constraint equation $3\mathsf m+2\mathsf x\mathsf m_{\mathsf x}=e^{4\mathsf h}$ into the equation for the time evolution of the mass. The true solution always satisfies the constraint equation by the definition of $\bar M$, and hence satisfies \eqref{eq:hum}. The approximate solution, on the other hand, need not satisfy the constraint equation. In the part $t'\ge0$, \eqref{eq:hum} with $\theta:=0$ holds if we use $R$ instead of $y$, $f$ instead of $H$, $t'$ instead of $s$, and $M/R^3$ instead of $\bar M/y^3$.

\emph{Approximate solution, the part $t'\le0$.} Let $z=\pm e^{\lambda_1s}$ (for $\cU[z_\pm]$, this $s$ differs from the $s$ of \eqref{II:eq:family} by the constant $\lambda_1^{-1}\log|z_\pm|$; this makes no difference, because the equations do not contain $s$ explicitly), and take as an approximation of $(H,\mathsf u,\mathsf m)$
\begin{equation}\label{eq:approx}
\hat{\mathsf v}(z,\mathsf x)=\mathsf v_0(\mathsf x)+z\,\mathsf v_1(\mathsf x)+\sum_{n=2}^{150}z^n\mathsf v_n(\mathsf x).
\end{equation}
Here $\mathsf v_0$ is the true self-similar solution, and $\mathsf v_1$ is the first-order perturbation determined by the true $(\omega_1,u_1)$. The $\mathsf v_n$ with $n\ge2$ are polynomials in $\mathsf x/(\mathsf x+0.005)$ of degree at most 150, obtained by computations with about 32 digits. In the computation, $\mathsf v_0$ and $\mathsf v_1$ are also replaced by polynomials (of degree at most 190), and upper bounds for the differences caused by the replacement are obtained on 24 disks in the complex plane from the upper bounds for the remainders of the series. In computations with about 100 digits, $\lambda_1$ is also enclosed in the range
\[
|\lambda_1-5.62110509765429511161640167172120140030367|\le2\times10^{-33}.
\]
Since $\mathsf v_0$ and $\mathsf v_1$ are exact solutions, the coefficients of $z^0$ and $z^1$ in the residual obtained by inserting $\hat{\mathsf v}$ into \eqref{eq:hum} are 0. Multiplying the residual by powers of $H$ to clear the denominators, we obtain a polynomial in $z$. When $\mathsf v_0$ and $\mathsf v_1$ are replaced by the polynomials mentioned above, and $\lambda_1$ by an approximate value, its coefficients become polynomials in $\mathsf x/(\mathsf x+0.005)$. We write these as linear combinations of Chebyshev polynomials whose variable is $\mathsf x/(\mathsf x+0.005)$, transformed by an affine map so that the two ends of the range $0\le\mathsf x\le0.28^2$ become $\pm1$; on this range the absolute values of the Chebyshev polynomials are at most 1. From the sums of the absolute values of the coefficients of order $z^2$ and higher of the polynomial obtained by the replacement (for the derivatives, each absolute value is first multiplied by an upper bound for the absolute value of the derivative of the corresponding Chebyshev polynomial), and from upper bounds for the change caused by the replacement, we obtain upper bounds for the residual and its derivatives up to third order in the form of constant multiples of $z^2$. In this computation the variable $z/8$ is used instead of $z$, so that the coefficients stay well inside the range of double precision numbers, and $10^{-300}$ is added to the error bound for every product of coefficients, which covers the rounding of very small numbers.

\emph{Energy of the difference.} Set $\mathsf X:=0.005$ and $\xi:=\mathsf x/\mathsf X$, and denote the differences between the true solution and the approximate solution by $\varpi:=\mathsf h-\hat{\mathsf h}$, $\nu:=\mathsf u-\hat{\mathsf u}$, and $\chi:=\mathsf m-\hat{\mathsf m}$. We write $\varpi_j:=\pa_\xi^j\varpi$ and so on, and set
\begin{equation}\label{eq:energy}
\begin{gathered}
\cE^2:=\sum_{j=0}^3\mathsf e^j\int\bigl\{3\Gamma^2\varpi_j^2+\mathsf X\xi\,\nu_j^2+\mathsf B\mathsf X\xi\,\chi_j^2\bigr\}\frac{\xi^{j+1/2}}{(1+\xi)^3}\,d\xi,\\
\mathsf B:=\frac{\mathsf b_0}{\hat H^5\sqrt{\mathsf x+6\times10^{-4}}},\qquad\mathsf e:=0.02,\quad\mathsf b_0:=0.14.
\end{gathered}
\end{equation}
The integral is taken over $0\le\mathsf x\le Y_1^2$. Here $\Gamma$ is the value for the true solution, and $\hat H$ the value for the approximate solution. We differentiate the difference of \eqref{eq:hum} for the true solution and for the approximate solution $j$ times with respect to $\xi$ and compute the $s$-derivative of $\cE^2$. The terms with the highest order of differentiation have coefficients of the true solution; taken together they form a total derivative, which gives the boundary term
\[
-2\,\mathsf e^j\,\frac{\xi^{j+3/2}}{(1+\xi)^3}\Bigl\{\sfA(3\Gamma^2\varpi_j^2+\mathsf X\xi\,\nu_j^2)+2e^{-\mathsf h}\Gamma^2\varpi_j\nu_j\Bigr\}.
\]
This is at most 0 if $\sfA>0$ and $3\sfA^2\mathsf x\ge e^{-2\mathsf h}\Gamma^2$ at the outer end. This condition expresses that at the outer end even the ingoing sound wave moves outward when viewed in the coordinate $y$, and it follows from the inequality for ingoing light, $2y+(V-\Gamma)/H>0$, checked below. We drop the boundary term and divide by 2. The sum of the remaining terms is then an upper bound for $\frac12\,d(\cE^2)/ds=\cE\,d\cE/ds$. We group these terms as follows.
\begin{enumerate}[label=(\arabic*),ref=(\arabic*),nosep]
\item\label{it:quadterm} Terms quadratic in the difference. The coefficients are determined by the approximate solution and its derivatives up to fourth order. These terms are expressed as a quadratic form of a $12\times12$ symmetric matrix, and an upper bound for its largest eigenvalue is obtained for each combination of one of 160 subintervals of $z$ and one of 312 subintervals of $\sqrt\xi$. We denote by $\kappa$ the maximum of these bounds over $\xi$.
\item\label{it:cubicterm} Terms of third and higher order in the difference. Including the remainder of the expansion of the exponential function of $\varpi$, they are bounded by a sum of 1781 monomials. Each integral is bounded, on each of 12 ranges of $\xi$, by estimating two of the factors in the $L^2$ norm and the other factors by their maxima. What we use are the following three inequalities. Let $g$ be a smooth function on $[0,\ell]$, and let $\alpha>-1$, $\beta>0$, and $|\gamma|\le\frac12$. Then
\begin{equation}\label{eq:hardy}
\begin{gathered}
\int_0^\ell g^2\xi^\alpha d\xi\le\frac8{(\alpha+1)^2}\Bigl(\int_0^\ell g'^2\xi^{\alpha+2}d\xi+\frac1{\ell^2}\int_0^\ell g^2\xi^{\alpha+2}d\xi\Bigr)+\frac2\ell\int_0^\ell g^2\xi^{\alpha+1}d\xi,\\
\sup_{[0,\ell]}\xi^\beta g^2\le\beta\int_0^\ell g^2\xi^{\beta-1}d\xi+2\Bigl(\int_0^\ell g^2\xi^{\beta-1}d\xi\Bigr)^{1/2}\Bigl(\int_0^\ell g'^2\xi^{\beta+1}d\xi\Bigr)^{1/2},\\
\sup_{[0,\ell]}|g|\le\Bigl(\frac1\ell\int_0^\ell g^2d\xi\Bigr)^{1/2}+\Bigl(\frac{\ell^{1-\gamma}}{1-\gamma}\int_0^\ell g'^2\xi^\gamma d\xi\Bigr)^{1/2}.
\end{gathered}
\end{equation}
The first follows by applying Hardy's inequality to $(1-\xi/\ell)g$. The second follows by differentiating $\xi^\beta g^2$ and integrating. The third follows from the fact that the minimum of $|g|$ is at most the first term of the right-hand side, together with the Cauchy--Schwarz inequality. On the ranges where $\xi$ is away from 0, we use upper and lower bounds for the weight and $\sup g^2\le|I|^{-1}\int_Ig^2+2(\int_Ig^2)^{1/2}(\int_Ig'^2)^{1/2}$. Since the matrix in \ref{it:quadterm} uses $3\hat\Gamma^2$ instead of $3\Gamma^2$ as the weight, the terms arising from this difference are also added here.
\item Terms containing the residual. These are bounded, by the Cauchy--Schwarz inequality, by the product of $\cE$ and the norm $\varrho$ of the residual.
\end{enumerate}
Thus \eqref{eq:Eineq} holds as long as the boundary term is at most 0, $\cE\le10^{-5}$, and the ratio of $\Gamma^2$ of the true solution to $\hat\Gamma^2$ of the approximate solution lies between $0.999$ and $1.001$ (at times when $\cE=0$, the left-hand side is the upper right derivative). More precisely, we obtain $\mathsf C\cE^2$ on the right-hand side in the form $\sum_{d\ge3}\mathsf C_d\cE^{d-1}$, into which we substitute the upper bound for $\cE$ valid where it is used. The time derivative of $\Gamma^2$ also appears in the derivative of $\cE$, and the residual enters there as well, but its contribution is at most $10^{-16}$ and is covered by adding $10^{-6}$ to $\kappa$. The condition on $\Gamma^2/\hat\Gamma^2$ is verified from the upper bound for $\cE$, for the range of $\cE$ used below (the deviation from $1$ is at most $1.1\times10^{-6}$).

The expansion of the expressions of \ref{it:quadterm} and \ref{it:cubicterm} is carried out by programs (\texttt{energy.py} and \texttt{energy2.py}) as exact computations with polynomials with rational coefficients, within which it is also checked that all terms of first order in the difference cancel and that the terms with the highest order of differentiation have the form written above. For the matrix of \ref{it:quadterm} we use an expression written separately by hand, and we checked at random points that the two agree.

\emph{Integration of the difference.} For $|z|\le0.1$ we have $\kappa\le9.552$ and $\varrho\le1.74\times10^{-16}z^2$. For $\mathsf b:=2\varrho_2/(2\lambda_1-\kappa)$, we check that the inequality $\kappa\mathsf b+\mathsf C\mathsf b^2z^2+\varrho_2<2\lambda_1\mathsf b$ in the proof of Proposition~\ref{prop:family} holds, and obtain $\cE\le\mathsf bz^2$. From there on we proceed by subintervals of $z$. Let $\cE_0$ be the upper bound for $\cE$ at the beginning of a subinterval, let $\Delta$ be its width in $s$, and set $\cE_1:=2(\cE_0+\varrho\Delta)e^{\kappa\Delta}$. If
\[
\cE_2:=(\cE_0+\varrho\Delta)\exp\Bigl\{\Bigl(\kappa+\sum_{d\ge3}\mathsf C_d\cE_1^{d-2}\Bigr)\Delta\Bigr\}<\cE_1<10^{-5}
\]
then $\cE$ is at most $\cE_2$ on the whole subinterval ($\kappa$ is positive on every subinterval). Indeed, as long as $\cE\le\cE_1$ and the condition on the sign of the boundary term holds, \eqref{eq:Eineq} gives $\cE\le\cE_2<\cE_1$. If $\cE\le\cE_2$, then the condition at the end holds as a strict inequality (\ref{it:endlight} below). Hence, by continuity, $\cE\le\cE_2$ on the whole subinterval. We also check that the condition on $\Gamma^2/\hat\Gamma^2$ holds when $\cE\le\cE_1$. On the side $z>0$, $\kappa$ is largest near $z=4.6$, where it is at most $25.4$. The results are as follows.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
& $\cE$ & $|\varpi|$ & $|\nu|$ & $|\chi|$\\\midrule
$z=4.6$ & $2.56\times10^{-11}$ & $1.33\times10^{-8}$ & $9.44\times10^{-7}$ & $1.49\times10^{-4}$\\
$z=-3$ & $1.90\times10^{-15}$ & $5.60\times10^{-13}$ & $7.02\times10^{-11}$ & $1.38\times10^{-9}$\\\bottomrule
\end{tabular}
\end{center}
The upper bound for $\cE$ bounds the maxima of $\varpi,\nu,\chi$ and of the first derivatives of $\varpi$ and $\nu\by$ with respect to $\by$. Near the center this is seen as follows. The first inequality of \eqref{eq:hardy}, used repeatedly, bounds the integrals of $\varpi^2$, $\varpi_1^2$, $\xi^2\varpi_2^2$, $\nu^2$, $\xi^{1/2}\nu_1^2$ and $\xi^{5/2}\nu_2^2$ by constant multiples of $\cE^2$ (for $\chi$, the same holds as for $\nu$). The third then bounds the maxima of $\varpi,\nu,\chi$, and the second those of $\sqrt\xi\,\varpi_1$ and $\xi\nu_1$. This is enough, because $\pa_{y_i}\varpi=2y_i\varpi_1/\mathsf X$ and $\pa_{y_i}(\nu y_k)=\nu\delta_{ik}+2y_iy_k\nu_1/\mathsf X$. The inequalities $H>0$ and $\Gamma^2>0$ are also preserved. As in Step 2 of the proof of Lemma~\ref{lem:local}, the functions $\log H$, $V\by/|\by|$ and $\mathsf m\by$ on a ball in $\R^3$ satisfy a quasilinear symmetric hyperbolic system. The first derivatives of $\mathsf m\by$ are bounded as well, by the constraint equation. No characteristic of this system enters the domain at the outer end. Therefore no boundary condition is needed, and the solution continues to exist smoothly as long as the unknown functions and their first derivatives are bounded and $\Gamma^2$ is bounded below by a positive number \cite{Majda}; that it is a solution of the original equations is seen as in Step 4 of the same proof. On the whole of $|z|\le|z_\pm|$, $0\le y\le Y_1$, the approximate solution satisfies $0.704\le\hat H\le10.68$ and $0.232\le\hat\Gamma^2\le2.07$. Proposition~\ref{prop:family}(i) follows from this and the upper bounds for the difference.

\emph{Approximate solution, the part $t'\ge0$.} We divide time into subintervals, and on each of them approximate $(H,\mathsf u,\mathsf m)$ by polynomials of degree 24 in time and degree 140 in the space variable. The space variable is $R^2/(R^2+0.005)$ transformed by an affine map so that at each time the two ends of the range under consideration become $\pm1$ (the outer end moves; the inner end is the center onward from $z=-3$ and moves onward from $z=4.6$). The outer end is placed at $R=0.279$ (up to a rounding error of less than $10^{-14}$) at $t'=0$ and, on each subinterval, is moved inward faster than the ingoing sound wave (it may be kept fixed where this wave is carried outward by the fluid). At the final time the outer end is at $R=0.1698$ for the continuation from $z=-3$ and at $R=0.0853$ for that from $z=4.6$ (rounded to four decimal places; computed from the last rows of the accompanying tables \texttt{rsm.txt} and \texttt{rsp.txt}). There are 221 subintervals onward from $z=-3$ and 241 onward from $z=4.6$. Onward from $z=4.6$, we take the inner end to be $R=R_{\mathrm e}(t')$. On each subinterval, the value of $R^2/(R^2+0.005)$ at the inner end is of first degree in $t'$, $R_{\mathrm e}$ is piecewise smooth, and $|R_{\mathrm e}(t')-0.025-0.05t'|\le1.3\times10^{-5}$ (the accompanying program \texttt{formula\_checks/\allowbreak nonspherical\_equations/\allowbreak re\_dev.py} verifies this on the whole of each subinterval, using the formula for the position of the end and the fact that $R_{\mathrm e}$ and $0.025+0.05t'$ are both increasing). The residuals, and the differences of the approximate solutions at the junctions of the subintervals, are bounded by the sums of the absolute values of the coefficients, as in the part $t'\le0$. The energy of the difference is that of \eqref{eq:energy}, with the same constants onward from $z=-3$, and with $\mathsf e=0.002$ and $\mathsf b_0=0.07$ onward from $z=4.6$ (making the constants smaller only makes $\cE$ smaller, so that the upper bound at the junction can be used as it is). In order for the boundary terms to be at most 0, it suffices that no characteristic enters the range under consideration through its ends. That is, at the outer end, the ingoing sound wave moves outward relative to the end and the end does not move outward; at the inner end $R=R_{\mathrm e}(t')$, the outgoing sound wave moves inward relative to the end and the end does not move inward (the characteristics for $\mathsf m$ are the lines on which $R$ is constant; they are tangent to an end that does not move). Onward from $z=-3$ the range begins at the center, where the boundary terms vanish because they contain the factor $\xi^{j+3/2}$. The direction in which the ends move is checked on each subinterval from the expression for the position of the end. We check that these inequalities for the sound waves (at the outer end, and onward from $z=4.6$ also at the inner end) hold for the approximate solution with a margin of at least $0.1$. We check from the upper bound for $\cE$ that the effect of the difference from the true solution on these inequalities is smaller than $10^{-4}$; hence they hold for the true solution as well. The integration in $t'$ is carried out by the same method as above, with each subinterval further divided into two (in total, 442 onward from $z=-3$ and 482 onward from $z=4.6$). In \ref{it:quadterm} there are 240 subintervals in the $\xi$ direction; in \ref{it:cubicterm} there are 1719 monomials, and from 3 to 12 ranges of $\xi$, depending on the time. Where the subinterval changes, the norm of the difference of the approximate solutions at the junction is added to the upper bound for $\cE$ (the weight $\mathsf B$ changes there together with $\hat H$; the relative changes of $\hat H$ and $\hat\Gamma^2$ are less than $10^{-10}$, so that the effect on $\cE$ is covered by the factor $1+10^{-9}$, and the condition on $\Gamma^2/\hat\Gamma^2$ remains satisfied). The results are $\cE\le3.74\times10^{-10}$ for $t'\le0.5002$ onward from $z=-3$, and $\cE\le2.07\times10^{-9}$ for $t'\le0.3451$ onward from $z=4.6$.

\emph{Final tests.} The values below are obtained by adding the upper bounds for the difference to the ranges of values of the approximate solution.
\begin{enumerate}[label=(\alph*),ref=(\alph*),nosep]
\item At $z=4.6$, $y=0.025$, we have $2M/R\ge1.068000458$, $V\le-0.571999$, and $\Gamma+V\le-0.062899$. At the center at $z=4.6$, $10.66414\le H\le10.66415$.
\item For $z=-3$, $0\le y\le Y_1$, we have $\pa_yV+2V/y\ge4.916$, $V/y\ge1.638$, and $2M/R\le0.32200$, and at the center $H=4.56128\ldots$.
\item\label{it:endlight} The speed of ingoing light at $y=Y_1$, as seen in the coordinates $(s,y)$ (here and below, speeds are counted positive in the outward direction), is at least $0.1008$ for $0\le z\le1$, at least $0.0506$ for $1\le z\le4.6$, and at least $0.1136$ for $-3\le z\le0$.
\item\label{it:endbar} The right-hand side of \eqref{eq:barrier} minus its left-hand side, divided by $|z|$, is, for $z<0$, at least $0.0016$ when $|z|\le0.1$, and for $z>0$, at least $0.0146$ when $z\le0.1$. For $|z|\ge0.1$, the difference itself is at least $1.6\times10^{-4}$ for $z<0$ and at least $1.4\times10^{-3}$ for $z>0$. Similarly, for the left-hand side of \eqref{eq:barrier2} minus its right-hand side: for $|z|\le0.1$ it is at least $0.0123$ times $|z|$ ($z<0$) and $0.0130$ times ($z>0$), and for $|z|\ge0.1$ it is at least $1.2\times10^{-3}$ ($z<0$) and $1.3\times10^{-3}$ ($z>0$). For $|z|\le0.1$ we argue as follows. Let $\hat F$ be the function $F$ formed from the approximate solution. Then $\hat F(0,\Yc)=F(0,\Yc)=0$. Hence, on each of the curves $y=\Yc+\vartheta|z|$ and $y=\Yc-\vartheta'|z|$, the value of $\hat F/|z|$ lies in the range of the derivative of $\hat F$ along the curve with respect to $|z|$. Since $\cE\le\mathsf bz^2$, we also have $|F-\hat F|/|z|\le10^{-14}$ on these curves. For the self-similar solution, $1.343\le\pa_yF(0,y)\le1.358$ for $|y-\Yc|\le0.002$.
\item\label{it:endexp} In the range $0\le t'\le T_-$ onward from $z=-3$ (where $T_-$ is the time at which the polygonal line $\rho_-$ below reaches the center) and for all $R$ from the center to the outer end, we have $0.2944\le f\le4.5615$, $\Gamma\ge0.8517$, $2M/R\le0.32201$, and $\pa_RV+2V/R\ge4.9143$. The slope of the polygonal line $\rho_-$ starting from $R=0.2121$ is larger than the speed of ingoing light on it by at least $5.0\times10^{-3}$, and $\rho_-$ reaches the center at some time $t'\le0.484192$. Its distance to the outer end is at least $0.0558$.
\item\label{it:endtrap} In the range $0\le t'\le T_+$ onward from $z=4.6$ (where $T_+$ is the time at which the polygonal line $\rho_+$ below reaches $R=R_{\mathrm e}(t')$) and for all $R$ from $R_{\mathrm e}(t')$ to the outer end, we have $0.7061\le f\le5.3982$, $\Gamma\ge0.3394$, and $2M/R\le1.4496$. The slope of the polygonal line $\rho_+$ starting from $R=0.2045$ is larger than the speed of ingoing light on it by at least $2.9\times10^{-3}$, and $\rho_+$ reaches $R=R_{\mathrm e}(t')$ at some time $t'\le0.316956$. Its distance to the outer end is at least $0.0618$. On $R=R_{\mathrm e}(t')$ we have $\Gamma+V\le-0.062898$, $V\le-0.571999$, and $R_{\mathrm e}'-f^{-1}(V+\Gamma)\ge0.06165$.
\end{enumerate}
Proposition~\ref{prop:family}(ii) follows from \ref{it:endbar}, (iii) from \ref{it:endexp}, and (iv) from \ref{it:endtrap}. Here the derivative of the function $R_{\mathrm e}$ used so far jumps at the junctions of the subintervals. As the function $R_{\mathrm e}$ of (iv) we therefore take the function obtained by extending it slightly beyond $[0,T_+]$, mollifying it and adding a small positive constant. This function is larger than the original one, so its graph and the region outside it lie in the range where the solution has been studied, and $T_+$ can only become smaller. Moreover, its derivative lies between nearby values of the derivative of the original function. Since $V$, $\Gamma$ and $f$ are continuous, the inequalities in \ref{it:endtrap} hold for this function as well after an arbitrarily small change of the constants, and the inequalities of (iv) follow.

The results of the computations were also checked by a different method (Appendix~\ref{app:check}).

\section{Computations for the equations near the light cone}\label{app:nearcone}

In this appendix we describe what was done by computer for writing out the equations and classifying the terms used in Section~\ref{sec:ray}, and for the formulas of the spherically symmetric solution used in Section~\ref{sec:bg}. All of these are exact computations with rational numbers, or with integers modulo the prime $2^{31}-1$, and there are no rounding errors. We use those programs accompanying this paper which are in the folder \texttt{near\_light\_cone}. Writing out the equations (Section~\ref{subsec:nceq}) and classifying the terms (Section~\ref{subsec:ncstruct}) are part of the proofs in Section~\ref{sec:ray}. The part on the formulas for the spherically symmetric solution (Section~\ref{subsec:ncbg}) is a verification, by another method, of the expressions derived in Section~\ref{sec:bg}.

\subsection{Writing out the equations}\label{subsec:nceq}
The program \texttt{nearcone.py} (which produces all the terms of the equations in coordinates along the null geodesics) substitutes the frame conditions of Section~\ref{subsec:nu} and the variables of \eqref{eq:conncoef}, \eqref{eq:qcomp}, \eqref{eq:normcurv} into the equations of Newman and Penrose \cite{NewmanPenrose} (the equations for the connection coefficients, the Bianchi identities, and the commutation relations of the directional derivatives), the second equation of \eqref{II:eq:ricq}, and the equation obtained by differentiating it covariantly, and produces by symbolic computation all the terms of \eqref{eq:transport}, \eqref{eq:bianchi}, \eqref{eq:Feq}.

The resulting equations were tested separately with \texttt{check\_nu.py} (which evaluates them for randomly chosen metrics). We take the functions corresponding to the connection coefficients $\varrho_0$, $\varrho_1$, $\varrho_2$, the $U$ of \eqref{II:eq:frame}, and the values of the remaining components of the frame at some value of $r$ to be polynomials of degree at most 3 with random coefficients, and determine the remaining components by integrating in $r$ so that the frame is parallel along $l$ (in place of $\eth$, $\bar\eth$ we use two randomly chosen vector fields and a connection chosen to match them). From these, the metric, the connection and the curvature are computed as Taylor coefficients, using only the definitions. We take $q$ to be a random polynomial as well. Since this metric does not satisfy \eqref{II:eq:ricq}, the check is divided into two parts. First, we compare the values at one point of both sides of all the equations in the form before \eqref{II:eq:ricq} is used, that is, with the components of the Ricci curvature left as they are. Second, we compare the components of $2q_\mu q_\nu-\frac12g(q,q)g_{\mu\nu}$ and their directional derivatives, computed from the definitions alone, with the values of the expressions which \texttt{nearcone.py} substitutes for the Ricci curvature (57 of them). In the first comparison, for each of three sets of random numbers, the two sides were equal in all but six equations (those for $\gamma_+$ and $\mu_0$, and the four which give \eqref{eq:bianchi} with $j=1,2$). In these six, the difference was exactly the term with the scalar curvature, or with one of its directional derivatives, which is omitted in \texttt{nearcone.py} (the output of \texttt{check\_nu.py} lists these differences; in the equations obtained by differentiating the fluid equations, \texttt{check\_nu.py} adds the term with the scalar curvature). These terms are omitted because the scalar curvature vanishes for a radiation fluid; for the randomly chosen metrics it does not vanish. The second comparison agreed completely for all three sets. These comparisons are a test of the program. The equations themselves were obtained by the exact substitution described above, and no statement about probability is used in the proofs.

The program \texttt{transport\_rhs.py} (which checks the right-hand sides of the equations for the derivatives along $l$) verifies that the right-hand sides of the 14 equations in \eqref{eq:transport} are equal, as polynomials, to the expressions produced by \texttt{nearcone.py}. The program \texttt{bianchi\_rhs.py} (which checks the right-hand sides of the Bianchi identities) verifies the same for the eight right-hand sides written in \eqref{eq:bianchiW}. The general form of the equations of Newman and Penrose used in \texttt{nearcone.py}, and the identities obtained by differentiating the fluid equations covariantly, were verified separately for randomly chosen metrics with \texttt{check\_np.py} and \texttt{check\_fluid.py}.

The correspondence between the symbols in the programs and those of this paper is as follows. A trailing \texttt{b} in a name denotes complex conjugation (the only exception is \texttt{fmb}, which denotes $\varphi_{m\bar m}$; its complex conjugate is \texttt{fmbb}).
\begin{center}\small
\begin{tabular}{@{}ll@{\qquad}ll@{\qquad}ll@{}}
\toprule
Program & This paper & Program & This paper & Program & This paper\\
\midrule
\texttt{rho} & $\varrho_0$ & \texttt{lam} & $\mu_{-2}$ & \texttt{chi} & $p_1$\\
\texttt{tau} & $\varrho_1$ & \texttt{g} & $\gamma_+$ & \texttt{x} & $x_n$\\
\texttt{sig} & $\varrho_2$ & \texttt{h} & $\gamma_-$ & \texttt{y} & $x_l$\\
\texttt{vp} & $\beta$ & \texttt{om} & $p_0$ & \texttt{w} & $x_m$\\
\texttt{mu} & $\mu_0$ & \texttt{xip} & $p_+$ & \texttt{fml}, \texttt{fmb}, etc. & $\varphi_{ml}$, $\varphi_{m\bar m}$, etc.\\
\texttt{nu} & $\mu_{-1}$ & \texttt{xim} & $p_-$ & $\nu$ in \texttt{structure.py} & $2\varkappa$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Classification of the terms}\label{subsec:ncstruct}
The program \texttt{structure.py} (which counts the powers of $\zeta$ in all the terms of the equations) verifies the statements (a), (b), (c) on the terms without derivatives in the proof of Proposition~\ref{prop:structure}. It substitutes $w=w_{\rm b}+w'$ into all the expressions produced by \texttt{nearcone.py} and expands them, and for each term it computes the power of $\zeta$ as an affine function of $\varkappa$, taking the size of $w'$ from \eqref{II:eq:pexp} and the sizes of the quantities of the spherically symmetric comparison solution as determined by \ref{it:S1} and \ref{it:S2} ($\gamma_+$, $\psi_2$ and the quantities to which $\mathsf L$ has been applied are $O(\zeta)$, and the others are $O(1)$). For every one of the 2308 terms in total (634 of them contain derivatives of $w'$ and were counted in the same way), the excess power compared with the allowed size was either identically 0 as an affine function of $\varkappa$, or at least $\varkappa$ on the whole of $0<\varkappa\le\frac18$ (the excess power minus $\varkappa$ is an affine function of $\varkappa$, so it suffices to see that it is at least 0 at both end points $\varkappa=0$, $\varkappa=\frac18$). Among the terms containing no derivatives of $w'$, those without excess power, both the linear ones and those of degree two or higher, were as stated in (a), (b), (c) of the proof of Proposition~\ref{prop:structure}, except that for (b) the components $\varphi_{lb}$ of $\nabla_lq$ have to be eliminated, as explained in the following. This program does not eliminate the components $\varphi_{lb}$ of $\nabla_lq$, counts them as quantities of size $O(1)$, and excludes them from the test of (b) concerning the order of the groups. The reason why (b) still holds after eliminating $\varphi_{lb}$ is the following. In the linear terms without a power of $\zeta$, $\varphi_{lb}$ appears only in the equations of the ninth and tenth groups (this can be read off from the list, equation by equation, in the output of this program; the output numbers the groups from 0, so that the ninth and tenth groups appear there as \texttt{group 8} and \texttt{group 9}; the components of $\varphi_{lb}$ are called \texttt{fll}, \texttt{fln}, \texttt{flm}, \texttt{flmb} in the output, and the only rows in which they appear are \texttt{F\_ml}, \texttt{F\_mb} of the ninth group and \texttt{F\_nl}, \texttt{F\_nn}, \texttt{F\_nm}, \texttt{F\_nb} of the tenth group). Moreover, at $\zeta=0$, $\varphi_{lb}$ is determined by the components of the eighth and ninth groups alone and does not depend on the components $\varphi_{nb}$ of the tenth group. This is verified by \texttt{fluid\_matrix.py} below.

In every term, this program counts the differences of $\psi_1,\psi_2,\psi_3$ as expressed by the components of the first form in \eqref{eq:pairs}. In the proof of Proposition~\ref{prop:structure}, among the terms containing no derivatives, the components of the second form were used only in the linear terms which the rows made from the second equation of \eqref{eq:bianchi} contain in their own unknowns. Among the terms containing no derivatives, the two ways of expression differ only in these linear terms. If these terms are expressed by the components of the first form, they are counted as terms multiplied by $\zeta^{1/2}$ for $\psi_1,\psi_2$ and by $\zeta^\varkappa$ for $\psi_3$, and if they are expressed by the components of the second form, they are diagonal linear terms without a power of $\zeta$. In either case (a), (b), (c) hold.

The program \texttt{fluid\_matrix.py} (which checks the matrices obtained by bringing the fluid equations into symmetric form) verifies the following, as identities, for the fluid part.
\begin{itemize}[nosep]
\item The determinant of the system of linear equations for the components $\varphi_{lb}$ of $\nabla_lq$ is $16x_n^4$. In these equations, all the coefficients of $\varphi_{nb}$ contain a positive power of $\zeta$.
\item The values $J(n)$, $J(l)$, $J(m)$ of the $J$ of \eqref{eq:fluidJ} start with the powers 0, 2, 1 of $\zeta$ (the coefficients of the derivatives in the directions of $l$, $n$, $\bar m$ are $-J(n)$, $-J(l)$, $J(m)$), and the quadratic form given by twice $-J(n)$ at $\zeta=0$, $x_m=0$ is \eqref{eq:Sform}.
\item The linear terms within the same group, for the eighth to the tenth groups, are as written in the proof of Proposition~\ref{prop:structure}.
\item The determinant of the symmetrized matrix for the part $(\varphi_{ml},\varphi_{mn})$ (using the quadratic form which is one half of \eqref{eq:Sform}) is $\frac{23}{64}x_n^2>0$.
\item \eqref{eq:fluidJ} is equal to \eqref{eq:Jpos}.
\end{itemize}
The program \texttt{fluid\_sym.py} (which checks the symmetrization of the fluid equations by actually carrying it out) multiplies \eqref{eq:Feq} by the vectors of Lemma~\ref{lem:fluidsym}, and verifies that the coefficients of the derivatives in the directions of $l$ and $n$ become Hermitian matrices, that the coefficient matrices of the derivatives in the directions of $m$ and $\bar m$ are adjoint to each other, and that the matrix of the coefficient in the direction of $l$ at $x_m=0$ is equal to the matrix of \eqref{eq:Sform}.

\subsection{Formulas for the spherically symmetric solution}\label{subsec:ncbg}
The program \texttt{background.py} (which checks the formulas for the spherically symmetric solution with exact power series) verifies the formulas of Lemma~\ref{lem:bglabel} and the formulas \eqref{eq:bgouterform} in the proof of Lemma~\ref{lem:bgouter}, except those for $U$. (It computes $U$ not from these formulas but as $U=n(r)$, which follows from \eqref{II:eq:frame}.) A solution of \eqref{eq:outer} which also satisfies the equation for the derivative of the mass with respect to time (the second equation of \eqref{eq:mt}) is determined as a power series in $\tau$ once $\sw,\sv$ at $\tau=0$ are given as power series in $z$ with positive constant terms (the value of $\sN$ at $\tau=0$ is determined by the second equation of \eqref{eq:mt}). We compute the power series up to degree 2 in $z$ and degree 9 in $\tau$ with rational coefficients (using $\frac72$ in place of $\lambda_1$; the formulas do not depend on the value of the exponent), form the quantities of \eqref{eq:udef}, \eqref{eq:elldef}, \eqref{eq:Lamouter}, \eqref{eq:bgform}, \eqref{eq:bgouterform} ($u$ is determined by giving its value at $\tau=0$ by \eqref{eq:udef} and $\pa_\tau u$ by $l(u)=0$, $n(u)=1$, and $r/R$ is determined by $l(r)=1$ and $r/R=1+O(\tau^2)$, which hold by \eqref{eq:elldef}), and verify, for three sets of random initial values, that $l(u)=0$, the equations for $\varrho_0$, $p_+$, $\gamma_+$ of \eqref{eq:transport}, and the two components of the second equation of \eqref{II:eq:ricq} hold exactly up to the degrees given below, and that the values at $\zeta=0$ are as in \ref{it:S2}. The degree in $z$ is 2. The degree in $\tau$ is 7 for $l(u)=0$ and the equations for $\varrho_0$ and $p_+$, 4 for the equation for $\gamma_+$, and 6 for the two components, which were multiplied by $3r^3\zeta$. In all cases the truncated series determine the equation up to that degree.

The relation \eqref{eq:aone} of Lemma~\ref{lem:aone} was verified with \texttt{ident\_a.py} (which checks the identity for the null geodesics in the exterior of the self-similar solution) as an identity of rational functions in $y$, $H$, $V$.

\providecommand{\Scri}{\mathcal I}
\providecommand{\gph}{\mathbf g}
\providecommand{\gcf}{\widehat{\mathbf g}}
\providecommand{\En}{\mathfrak E}
\section{The spherically symmetric solution that turns around to expansion continues smoothly up to future null infinity and future timelike infinity (computer-assisted proof)}\label{app:confscri}

In this appendix we prove, with the help of a computer, that the spherically symmetric solution $\cU_-=\cU[z_-]$, $z_-=-3$ (Section~\ref{subsec:usefamily}), which departs from the self-similar solution and turns around to expansion, continues smoothly through future null infinity and beyond the endpoint of the far future (timelike infinity) when the metric is viewed after multiplication by $f^2$.

\emph{Conclusion.} The metric of $\cU_-$ multiplied by $f^2$, the one-form of the fluid, and $f$ all extend smoothly through the whole of future null infinity and beyond its vertex $i^+$. On future null infinity $f=0$ and $df\ne0$, while at $i^+$ the function $f$ and its first derivatives vanish, but its second derivative does not. The part after time $-1$ is proved in Proposition~\ref{prop:confscri}, and the part before it in Proposition~\ref{prop:confscripast}. In Section~\ref{sec:bg} we use these two propositions, the fact that future null infinity is both future complete and past complete (Remark~\ref{rem:csbondi} and the paragraph following Proposition~\ref{prop:confscripast}), and the fact that the solution is smooth also when viewed in the coordinates used away from the center (Remark~\ref{rem:cspasttau}).

\emph{Outline of the proof.} The proof of the part after time $-1$ consists of the following five steps.
\begin{enumerate}[label=(\arabic*),nosep]
\item We construct a system of equations, consisting of evolution equations and constraint equations, in which no division occurs even where the density vanishes (Section~\ref{subsec:cseq}; a proof by hand, in which some of the identities are verified by symbolic computation). Smooth solutions of the original equations are solutions of this system, and the converse also holds where the density is positive.
\item Solutions of this system continue to exist smoothly as long as several quantities remain bounded (Section~\ref{subsec:csext}; a proof by hand).
\item We construct an explicit approximate solution (Section~\ref{subsec:csapprox}). The residual obtained by inserting the approximate solution into the system is bounded from above by computer.
\item We bound the rate of growth of the size of the difference between the true solution and the approximate solution by the largest eigenvalue of a symmetric matrix determined by the approximate solution, and we bound the pointwise values of the difference by the size of the difference (Sections~\ref{subsec:csdiff} through \ref{subsec:cssecond}; proofs by hand, except that the terms of the equations for the difference are expanded and counted by programs. The largest eigenvalue is bounded from above by computer).
\item Using the numbers from (3) and (4), we integrate in time and check that the difference remains smaller than the upper bound assumed at the start (Section~\ref{subsec:csnum}; by computer. The method of computation is described in Section~\ref{subsec:csmethod}). The solution then continues by (2), and the statements about the true solution follow from the inequalities checked for the approximate solution (Section~\ref{subsec:csproof}; a proof by hand).
\end{enumerate}
For the part before time $-1$ (Sections~\ref{subsec:cspast} and \ref{subsec:cspastproof}) we use the same approximate solution, except that the parts of it determined by the true self-similar solution and the true growing mode are replaced by polynomials that approximate them. Since it suffices to consider only a strip away from the center, the difference can be bounded merely by integrating along the world lines of the fluid particles and along the sound characteristics (the lines along which sound propagates).

Statements whose proofs use rigorous numerical computations are marked ``computer-assisted''. This mark is not used for identities that were verified, and expansions that were carried out, by symbolic computation; the programs used for them are listed in Section~\ref{subsec:csmethod} and, for the partial derivatives used for \eqref{eq:cspastK}, at the end of Section~\ref{subsec:cspastproof}. Those premises of the computations and methods of bounding errors that are shared with the other computational appendices are described in Section~\ref{subsec:arith}. The programs, input tables and outputs are in \texttt{comparison\_solution} of the programs accompanying this paper.

\emph{Notation.} In this appendix we denote the spacetime metric by $\gph$ and set $\gcf:=f^2\gph$. The letters defined in this appendix (the spherically symmetric functions $F,p,g,x,X,G,h,\nu,S,B,c,k$, the function $\ell$, the numbers $C_*$, $K$, the polynomials $P_l$, and so on) are unrelated to the same letters in other sections.

\subsection{What is to be shown}\label{subsec:csstate}
Lemma~\ref{lem:smallamp} shows that for every $Y'>0.087$ there is exactly one spherically symmetric solution satisfying \eqref{II:eq:Uexp} on $\{y\le Y'\}$ where $s$ is sufficiently close to $-\infty$. In Section~\ref{sec:family} we considered only the part $y\le0.28$; in this appendix we denote by $\cU[z_-]$ this solution (with $Y'$ taken large), regarded as a spherically symmetric solution of \eqref{I:eq:red} and continued in the direction of increasing time. Since the characteristics of \eqref{I:eq:red} are the world lines of the fluid particles and the sound characteristics, the solution at a point is determined only by the portion lying between the sound characteristics traced from that point into the past. The range of $\cU[z_-]$ is the range that is uniquely determined from this solution in this sense. In this appendix we continue the solution in the coordinates $(t,\vartheta)$, where $\vartheta$ is defined in \eqref{eq:csvartheta} below. That $R$ is strictly increasing in $\vartheta$ on the continued solution, so that $(t,R)$ can be used as coordinates, is shown in Lemma~\ref{lem:bgmono} from the results of this appendix.

\emph{Coordinates.} We use the coordinates $(t,R)$ of \eqref{I:eq:metric}. Since the four-velocity of the fluid is $\mathsf u=f\pa_t+V\pa_R$, the variable $t$ is the proper time, measured in $\gcf$, along the fluid particles. The equation $\nabla^\mu(f^2\bw_\mu)=0$ of \eqref{II:eq:potential} expresses that the volume of a collection of fluid particles (measured in $\gcf$ on the hypersurfaces orthogonal to the fluid) does not change in time. Hence
\begin{equation}\label{eq:csvartheta}
\vartheta(t,R):=\Bigl(3\int_0^R\frac{f^3R'^2}\Gamma\,dR'\Bigr)^{1/3}
\end{equation}
is constant along each fluid particle. We take $(t,\vartheta)$ as coordinates and set
\[
D:=\pa_t\big|_\vartheta=\pa_t\big|_R+\frac Vf\,\pa_R,\qquad x:=fR,\qquad X:=\frac x\vartheta,\qquad e:=X^2\pa_\vartheta=\frac\Gamma f\,\pa_R.
\]
Here $x$ is the area radius of the spheres in $\gcf$, and $D$ and $e$ are the unit vectors with respect to $\gcf$ in the direction of the fluid flow and in the radial direction orthogonal to it. Therefore
\begin{equation}\label{eq:csmetric}
\gcf=-dt^2+X^{-4}d\vartheta^2+X^2\vartheta^2d\Omega^2,\qquad\bw=-dt.
\end{equation}
Radial null geodesics are given by $d\vartheta/dt=\pm X^2$, and sound characteristics by $d\vartheta/dt=\pm X^2/\sqrt3$.

\emph{Unknowns.} Let $M$ be the mass \eqref{eq:MGamma} of the metric \eqref{I:eq:metric}, and set
\begin{equation}\label{eq:csvar}
\begin{gathered}
F:=f,\qquad p:=DF,\qquad g:=eF,\qquad G:=ex,\qquad h:=\frac{Dx}x,\\
\nu:=\frac F3-\frac M{x^3},\qquad S:=\frac1F\Bigl(eg-\frac Gx\,g+3hp\Bigr),\qquad B:=eh+\frac{3G}xh.
\end{gathered}
\end{equation}
We say that a collection $U=(F,p,g,X,G,h,\nu,S,B)$ of functions of $(t,\vartheta)$ is \emph{smooth at the center} if, when we write
\begin{equation}\label{eq:cssmooth}
\begin{gathered}
g=\vartheta g_1,\qquad X=1+\vartheta^2X_2,\qquad G=1+\vartheta^2G_2,\\
h=\vartheta^2h_2,\qquad\nu=\vartheta^2\nu_2,\qquad S=\vartheta^2S_2,\qquad B=\vartheta B_1
\end{gathered}
\end{equation}
the functions $F,p,g_1,X_2,G_2,h_2,\nu_2,S_2,B_1$ are smooth functions of $t$ and $\vartheta^2$ (including $\vartheta=0$). The $U$ of a smooth solution of \eqref{I:eq:red} is smooth at the center. Indeed, $f$, $V/R$, $M/R^3$ and $\Gamma$ are smooth functions of $t$ and $R^2$ with $f>0$, and $\Gamma=1$ at $R=0$, so that $\vartheta$ is the product of $R$ and a positive smooth function of $t$ and $R^2$. The values $X=G=1$ and $h=\nu=S=0$ at the center follow from the definitions and \eqref{eq:MGamma}.
The meaning of these quantities is as follows. Lengths, times and derivatives are all measured with the metric $\gcf$. The two in the last row are defined in Section~\ref{subsec:cseq}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Quantity & Meaning\\\midrule
$F$ & $f=(4\pi\rho)^{1/4}$; it vanishes at future null infinity\\
$p,\ g$ & derivatives of $F$ along the fluid and in the radial direction\\
$x$ & area radius of the spheres\\
$X$ & $x$ divided by $\vartheta$; $X^2$ is the radial speed of light in the coordinates $(t,\vartheta)$\\
$G$ & radial derivative of $x$\\
$h$ & relative rate at which $x$ increases as one moves along the fluid\\
$\nu$ & a quantity representing the mass $M$ inside the sphere\\
$S,\ B$ & quantities representing $eg$ (second radial derivative of $F$) and $eh$\\
$c,\ k$ & $c=G/x$, $k=(G^2-1)/x^2$\\\bottomrule
\end{tabular}
\end{center}

\begin{proposition}[computer-assisted]\label{prop:confscri}
Choose $\cU[z_-]$ so that $z=z_-$ at $t=-1$. Set $T_+:=-26077/65536=-0.39790\ldots$. There is a continuous, strictly decreasing polygonal line $\vartheta_b$ on $[-1,T_+]$ with $\vartheta_b(-1)=0.44470\ldots$ and $\vartheta_b(T_+)=0.0097\ldots$ (defined in Section~\ref{subsec:csapprox}) such that, setting
\[
\cK:=\{(t,\vartheta):\ -1\le t\le T_+,\ 0\le\vartheta\le\vartheta_b(t)\}
\]
we have the following.
\begin{enumerate}[label=(\roman*),nosep]
\item The $U$ of $\cU[z_-]$ on the hypersurface $t=-1$ is smooth at the center, and it extends smoothly from the center to the sphere $\vartheta=\vartheta_\infty$ on which $F=0$, and further beyond it to the whole range $\vartheta\le\vartheta_b(-1)$. Here $0.4443006<\vartheta_\infty<0.4443027$, and $F(-1,\vartheta)$ is positive for $\vartheta<\vartheta_\infty$ and vanishes at $\vartheta=\vartheta_\infty$.
\item There is exactly one solution $U$ on $\cK$, smooth at the center, of the system \eqref{eq:csE} below with the initial value $U(-1,\cdot)$ of (i). This $U$ also satisfies the constraint equations \eqref{eq:csC} below. On $\cK$ we have $X\ge0.62$ and $G\ge0.14$.
\item The ingoing radial null geodesic $\vartheta=\vartheta_\Scri(t)$ ($d\vartheta/dt=-X^2$) emanating from $(-1,\vartheta_\infty)$ lies in $\cK$ and reaches the center $\vartheta=0$ at time $T_*$. Here
\[
-0.401298<T_*<-0.401173<T_+.
\]
\item In the region inside this null geodesic, $\cK_0:=\{(t,\vartheta):-1\le t<T_*,\ 0\le\vartheta<\vartheta_\Scri(t)\}$, we have $F>0$, and here the pair $F^{-2}\gcf$ and $\bw=-dt$ is the metric and the one-form of $\cU[z_-]$. On the null geodesic $F=0$ and $p=g$, and $g<0$ for $t<T_*$. At the point $(T_*,0)$, $F$ and all its first derivatives vanish, and
\begin{equation}\label{eq:csiplus}
D^2F=-e^2F=-\lim_{\vartheta\to0}\frac g\vartheta>0,\qquad D(eF)=0.
\end{equation}
\end{enumerate}
\end{proposition}

In terms of the points $(t,\vartheta\omega)$ ($\omega\in\Sph^2$) of $\R\times\R^3$, the metric $\gcf$ of \eqref{eq:csmetric} is $-dt^2+X^2(d\vartheta^2+\vartheta^2d\Omega^2)+(X^{-4}-X^2)d\vartheta^2$, and $X^{-4}-X^2$ is the product of $\vartheta^2$ and a smooth function of $t$ and $\vartheta^2$; hence $\gcf$ is a smooth Lorentzian metric on $\cK$. Consequently $\gcf$, $\bw$ and $f$ of $\cU[z_-]$ extend smoothly through future null infinity
\[
\Scri=\{\vartheta=\vartheta_\Scri(t),\ -1\le t<T_*\}
\]
and beyond its vertex $i^+=(T_*,0)$. The point $i^+$ is the endpoint of the far future (timelike infinity). On $\Scri$ we have $f=0$ and $df\ne0$. At $i^+$ we have $f=0$ and $df=0$, and by \eqref{eq:csiplus} the second derivative of $f$ is $-D^2F(i^+)$ times $\gcf$ (a negative constant multiple).

\begin{remark}\label{rem:csbondi}
$\Scri$ is future complete. Indeed, in the metric $x^{-2}\gcf=(F/x)^2\gph$ the cross-sections of $\Scri$ are spheres of radius 1, and the gradient of $F/x$ on $\Scri$ is $x|g|(D-e)$ because $F=0$ and $p=g$. Hence $u_{\mathrm B}$ determined by $du_{\mathrm B}=dt/(x|g|)$ is the Bondi time on $\Scri$. As $t\to T_*$, both $x$ and $|g|$ are comparable to $\vartheta_\Scri(t)$ up to constant factors, hence also to $T_*-t$, so that $u_{\mathrm B}\to\infty$.
\end{remark}

\subsection{The equations satisfied by the unknowns}\label{subsec:cseq}
In this subsection we construct a system of equations for $U$ in which no division occurs even where $F=0$. Its relation to the original equations is given in (i) and (iii) of the following lemma. Part (ii) expresses that the constraint equations are preserved in time. Part (iv) consists of the formulas for differentiation along radial null geodesics, which are used to show that the set where $F=0$ is a null geodesic. We set
\[
c:=\frac Gx,\qquad k:=\frac{G^2-1}{x^2}.
\]

\begin{lemma}\label{lem:cseq}
\begin{enumerate}[label=(\roman*),nosep]
\item The $U$ of a smooth solution of \eqref{I:eq:red} ($f>0$, $\Gamma>0$) satisfies the system of equations
\begin{equation}\label{eq:csE}
\begin{aligned}
DF&=p,\qquad Dp=Fk+Fh^2+\tfrac43F^3-2F^2\nu+\tfrac13FS-cg+hp,\qquad Dg=FB,\\
DX&=hX,\qquad DG=xB,\qquad Dh=\tfrac13S+F\nu+h^2,\qquad D\nu=h\bigl(\tfrac43F-3\nu\bigr),\\
DS&=eB-cB+Q_S,\qquad Q_S:=3hS+3hk+3h^3+4hF^2-6hF\nu+3p\nu,\\
DB&=\tfrac13eS+cS+Q_B,\qquad Q_B:=\tfrac43Fg+g\nu+7hB-12ch^2
\end{aligned}
\end{equation}
and the constraint equations
\begin{equation}\label{eq:csC}
\begin{gathered}
eF=g,\qquad ep=FB-2hg,\qquad eg=FS+cg-3hp,\qquad ex=G,\\
eG=xS+xk-3x(h^2+F\nu),\qquad eh=B-3ch,\qquad e\nu=-3c\nu+\tfrac43g,\\
F\bigl\{F\bigl(k-h^2+\tfrac23F^2-2F\nu\bigr)-2(cg-hp)\bigr\}=p^2-g^2.
\end{gathered}
\end{equation}
Moreover, $[D,e]=2he$.
\item For a solution of \eqref{eq:csE} that is smooth at the center and has $X>0$, if \eqref{eq:csC} holds at time $t_0$ for $\vartheta\le\vartheta_0$, then it holds for $\vartheta\le\vartheta_0$ also afterwards, as long as the solution exists.
\item For $U$ (with $X>0$) smooth at the center and satisfying \eqref{eq:csE} and \eqref{eq:csC}, at the points where $F>0$ the metric $\gph:=F^{-2}\gcf$ and the one-form $\bw:=-dt$ ($\gcf$ being that of \eqref{eq:csmetric}) solve \eqref{eq:EE}, and the corresponding $f$ is $F$.
\item Set $L_\pm:=D\pm e$. For $U$ satisfying \eqref{eq:csE} and \eqref{eq:csC} we have
\begin{equation}\label{eq:csray}
\begin{gathered}
L_\pm F=p\pm g,\\
L_\pm(p\pm g)=-2h(p\pm g)+F\bigl(k+h^2+\tfrac43F^2-2F\nu+\tfrac43S\pm2B\bigr)
\end{gathered}
\end{equation}
and at points where $F=0$ and $p=g$ we have $L_-(g/x)=2h\,g/x$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) \emph{Rewriting the original equations.} Since $\pa_Rf=Fg/\Gamma$, the two equations of \eqref{I:eq:red} can be written as
\begin{equation}\label{eq:csDV}
p=DF=-\tfrac13\Bigl(\pa_RV+\frac{2V}R\Bigr),\qquad DV=-\frac{\Gamma g}F-\frac1F\Bigl(\frac M{R^2}+\frac{RF^4}3\Bigr)=-\frac{\Gamma g}F-\tfrac23xF^2+xF\nu.
\end{equation}
From $DR=V/F$, $eR=\Gamma/F$ and $x=FR$ we obtain
\[
V=x\Bigl(h-\frac pF\Bigr),\qquad\Gamma=G-\frac{xg}F,\qquad\pa_RV=-p-2Fh,\qquad M=x^3\Bigl(\frac F3-\nu\Bigr).
\]
Using these, we derive the equations of \eqref{eq:csE} and \eqref{eq:csC} in turn.

\emph{Equations following from the definitions and the commutation relation of the derivatives.} $DF=p$, $eF=g$ and $ex=G$ are definitions. Since $D\vartheta=0$ we have $DX=hX$, and since $e=X^2\pa_\vartheta$ we have $[D,e]=2he$. The equations for $eg$ and $eh$ are the definitions of $S$ and $B$. We have $DG=D(ex)=e(hx)+2hG=x(eh+3ch)=xB$.

\emph{Equations following from the first equation of \eqref{I:eq:red} (conservation of the fluid volume).} Since $V/R=Fh-p$, we have $R\pa_R(Fh-p)=\pa_RV-V/R=-3Fh$, that is, $e(Fh-p)=-3hF\Gamma/x$. Inserting the expressions for $eF$, $eh$ and $\Gamma$ gives $ep=FB-2hg$, and hence $Dg=e(DF)+2h\,eF=FB$.

\emph{Equations following from the mass equations.} By \eqref{eq:mt} we have $eM=x^2F\Gamma$ and $DM=-\frac13x^2FV$, and substituting $M=x^3(\frac F3-\nu)$ gives the equations for $e\nu$ and $D\nu$.

\emph{Equations following from $\Gamma^2=1+V^2-2M/R$.} Substituting the expressions for $V,\Gamma,M$ and multiplying by $F^2/x^2$ gives the last equation of \eqref{eq:csC}. Differentiating the expression for $\Gamma^2$ by $e$ and dividing by $2\Gamma$ gives $e\Gamma=-\frac VF(p+2Fh)-\frac23xF^2-xF\nu$, and from $G=\Gamma+Rg$ we obtain
\[
eG=xS+x\Bigl\{\frac{p^2-g^2}{F^2}+\frac{2(cg-hp)}F-2h^2-\tfrac23F^2-F\nu\Bigr\}.
\]
Using the last equation of \eqref{eq:csC}, we obtain the equation for $eG$.

\emph{Equations following from the second equation of \eqref{I:eq:red}.} Differentiating $V=x(h-p/F)$ by $D$, comparing with \eqref{eq:csDV}, and eliminating $p^2-g^2$ by means of the last equation of \eqref{eq:csC}, we get
\[
Dh-\frac{Dp}F=-k-\tfrac43F^2+3F\nu+\frac{cg-hp}F.
\]
Next we differentiate $eV=-\frac\Gamma F(p+2Fh)$ by $D$. Using $D(eV)=e(DV)+2h\,eV$ and $D\Gamma=-gV/F$, which is obtained by differentiating the expression for $\Gamma^2$ by $D$, dividing by $\Gamma$, and using the last equation of \eqref{eq:csC} once more, we get
\[
\frac{Dp}F+2Dh=S+k+3h^2+\tfrac43F^2-\frac{cg-hp}F.
\]
Solving these two equations gives the equations for $Dh$ and $Dp$.

\emph{The equations for $S$ and $B$.} We have $Dc=B-hc$. Differentiating $B=eh+3ch$ by $D$ and substituting the equations for $Dh$ and $e\nu$ into $D(eh)=e(Dh)+2h\,eh$, we obtain the equation for $DB$. Differentiating $FS=eg-cg+3hp$ by $D$, substituting $D(eg)=e(FB)+2h\,eg$ and the equations for $Dg$, $Dh$, $Dp$, and dividing by $F$, we obtain the equation for $DS$.

The equations of \eqref{eq:csE} and \eqref{eq:csC}, except for those that are definitions, and $[D,e]=2he$ were also verified by a symbolic computation program, as identities and not merely at particular points.

(ii) From $DX=hX$ in \eqref{eq:csE} and $e=X^2\pa_\vartheta$ we have $[D,e]=2he$. For $v=F,p,g,x,G,h,\nu$, let $\Phi_v$ be the right-hand side of the equation for $Dv$ in \eqref{eq:csE} (for $v=x$, of $Dx=hx$, which is $DX=hX$ multiplied by $\vartheta$), let $R_v$ be that of the equation for $ev$ in \eqref{eq:csC}, and set $\mathcal C_v:=ev-R_v$. Regarding $F,p,g,x,G,h,\nu,S,B,eS,eB$ as independent variables, the identity
\[
DR_v=\sum_w\frac{\pa\Phi_v}{\pa w}R_w+\frac{\pa\Phi_v}{\pa S}\,eS+\frac{\pa\Phi_v}{\pa B}\,eB+2hR_v
\]
holds (here $DR_v$ is computed using \eqref{eq:csE}, and $w$ runs over the above seven; this was checked by symbolic computation). Subtracting it from $D(ev)=e\Phi_v+2h\,ev$, we obtain
\begin{equation}\label{eq:csCprop}
D\mathcal C_v=\sum_w\frac{\pa\Phi_v}{\pa w}\,\mathcal C_w+2h\,\mathcal C_v.
\end{equation}
For each fixed $\vartheta>0$ this is a linear homogeneous system of ordinary differential equations for $\mathcal C_v$ with continuous coefficients, so $\mathcal C_v=0$ is preserved. If the difference of the two sides of the last equation of \eqref{eq:csC} is differentiated by $D$ using only \eqref{eq:csE}, the result is identically 0.

(iii) We express the Ricci curvature of $\gph=F^{-2}(-dt^2+X^{-4}d\vartheta^2+x^2d\Omega^2)$ through derivatives of $F,X$ up to second order and eliminate the derivatives by \eqref{eq:csE} and \eqref{eq:csC}. Then the differences of the two sides of the four components ($tt$, $t\vartheta$, $\vartheta\vartheta$, and the components tangent to the sphere) of \eqref{II:eq:ricw} vanish under the last equation of \eqref{eq:csC} (checked by symbolic computation; $\Gamma\ne0$ is not used). Since $\bw=-dt$ and $-\gph^{tt}=F^2$, we have $f=F$. Equation \eqref{II:eq:ricw} is the same as the first equation of \eqref{eq:EE}, and the third equation of \eqref{eq:EE} follows from the first one and the Bianchi identity.

(iv) The first formula is due to the definitions and $eF=g$. The others are obtained by substituting \eqref{eq:csE} and the equations of \eqref{eq:csC} other than the last one and simplifying (checked by symbolic computation). Since the last equation of \eqref{eq:csC} is not used and there is no division by $F$, they hold also where $F=0$.
\end{proof}

We also use the following equations, which follow from \eqref{eq:csE} and \eqref{eq:csC}.
\begin{equation}\label{eq:csderived}
\begin{gathered}
Dc=B-hc,\qquad Dk=2cB-2hk,\qquad\pa_\vartheta(x^3)=3\vartheta^2G,\\
\pa_\vartheta k=2X^{-2}c\,(S-3h^2-3F\nu),\qquad\pa_\vartheta\Bigl(\frac gx\Bigr)=X^{-2}\,\frac{FS-3hp}x,\\
\pa_\vartheta(x^3h)=x\vartheta^2B,\qquad\pa_\vartheta(x^3\nu)=\tfrac43x\vartheta^2g.
\end{gathered}
\end{equation}
Indeed, the equation for $h$ follows from $e(x^3h)=x^3(eh+3ch)=x^3B$ and $x^3X^{-2}=x\vartheta^2$. The others are similar. In \eqref{eq:csE} the derivative $e$ acts only on $S$ and $B$, and there is no division by $F$. Therefore \eqref{eq:csE} is meaningful where $F=0$ and also beyond.

\subsection{Continuation of solutions}\label{subsec:csext}
In this subsection we show the following two facts. (i) A solution of \eqref{eq:csE} smooth at the center exists, uniquely, for a short time. (ii) A solution continues to exist smoothly as long as several quantities remain bounded. The quantities required to be bounded in (ii) are only ones that can be bounded in terms of the size of the difference from the approximate solution. In Section~\ref{subsec:csproof} we insert the upper bounds for the difference obtained by computer into (ii) and continue the solution.

We write $S^{(j)}:=D^jS$ and $B^{(j)}:=D^jB$ for the quantities obtained by applying $D$ repeatedly.

\begin{lemma}\label{lem:csext}
Let $t_0<T$, and let $\vartheta_b$ be a continuous polygonal line on $[t_0,T]$ taking positive values.
\begin{enumerate}[label=(\roman*),nosep]
\item For initial values on the hypersurface $t=t_0$, $0\le\vartheta\le\vartheta_b(t_0)$, that are smooth at the center with $X>0$, as long as
\begin{equation}\label{eq:csoutflow}
-\vartheta_b'>\frac{X^2}{\sqrt3}
\end{equation}
holds on $\vartheta=\vartheta_b$ (at the break points, for both the left and the right slopes), there is a solution of \eqref{eq:csE} smooth at the center on $\{t_0\le t\le t_0+\eps,\ 0\le\vartheta\le\vartheta_b(t)\}$ (for $\eps>0$ sufficiently small), and it is unique.
\item Suppose that there is a solution $U$ on $\{t_0\le t<T,\ 0\le\vartheta\le\vartheta_b(t)\}$, smooth at the center and satisfying \eqref{eq:csE} and \eqref{eq:csC}, and that for some number $C_*$
\begin{equation}\label{eq:csapriori}
\begin{gathered}
C_*^{-1}\le X\le C_*,\qquad|F|,|p|,|G|\le C_*,\qquad|g|,|h|\le C_*\vartheta^{1/2},\qquad|S|,|B|\le C_*\vartheta^{-1/2},\\
\int_0^{\vartheta_b(t)}\bigl\{(DS)^2+(DB)^2\bigr\}\vartheta^2d\vartheta\le C_*,\qquad-\vartheta_b'\ge\frac{X^2}{\sqrt3}+C_*^{-1}\ \ (\vartheta=\vartheta_b)
\end{gathered}
\end{equation}
holds. Then $U$ extends up to $t=T$ as a solution smooth at the center. If $\vartheta_b$ is extended beyond $T$ as a polygonal line satisfying \eqref{eq:csoutflow}, then $U$ extends slightly beyond $T$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $\mathbf y\in\R^5$, $|\mathbf y|=\vartheta$, and set $\mathbf X:=X_2\mathbf y$, $\mathbf h:=h_2\mathbf y$, $\mathbf n:=\nu_2\mathbf y$, $\mathbf S:=S_2\mathbf y$. Then $X=1+\mathbf y\cdot\mathbf X$, $G=1+|\mathbf y|^2G_2$, $h=\mathbf y\cdot\mathbf h$, $\nu=\mathbf y\cdot\mathbf n$, $S=\mathbf y\cdot\mathbf S$, $k=X^{-2}G_2(1+G)$ and $cg=X^{-1}Gg_1$. The equations for $F$ and $p$ in \eqref{eq:csE} remain as they are, and the others become
\begin{align*}
Dg_1&=FB_1,\qquad D\mathbf X=X\mathbf h,\qquad DG_2=XB_1,\\
D\mathbf h&=\tfrac13\mathbf S+F\mathbf n+h\mathbf h,\qquad D\mathbf n=\bigl(\tfrac43F-3\nu\bigr)\mathbf h,\\
D\mathbf S&=X^2\nabla B_1+\frac{B_1}X\bigl\{3\mathbf X+3(\mathbf y\cdot\mathbf X)\mathbf X+(\mathbf y\cdot\mathbf X)^2\mathbf X-G_2\mathbf y\bigr\}\\
&\quad+3h\mathbf S+(3k+3h^2+4F^2-6F\nu)\mathbf h+3p\,\mathbf n,\\
DB_1&=\tfrac13X^2\dv\mathbf S+\frac1X\bigl\{G_2\,\mathbf y\cdot\mathbf S-\bigl(3+3\,\mathbf y\cdot\mathbf X+(\mathbf y\cdot\mathbf X)^2\bigr)\mathbf X\cdot\mathbf S\bigr\}\\
&\quad+\tfrac43Fg_1+g_1\nu+7hB_1-\frac{12G}X|\mathbf h|^2.
\end{align*}
Indeed, it suffices to use $eB-cB=X^2\vartheta\pa_\vartheta B_1+(X^2-G/X)B_1$, $\frac13eS+cS=\vartheta\{\frac13X^2(\vartheta\pa_\vartheta S_2+2S_2)+(G/X)S_2\}$, $\dv\mathbf S=\vartheta\pa_\vartheta S_2+5S_2$ and $X^3-1=3\vartheta^2X_2+3\vartheta^4X_2^2+\vartheta^6X_2^3$. In the range $X>0$ this system has coefficients that are smooth in $\mathbf y$ and the unknowns, and if the equation for $DB_1$ is multiplied by 3, one sees that it is a quasilinear symmetric hyperbolic system on $\R^5$. The characteristic speeds are $0$ and $X^2/\sqrt3$. Extending the initial values to smooth functions on all of $\R^5$ and using the theory of quasilinear symmetric hyperbolic systems \cite{Majda}, we obtain a smooth solution for a short time. By \eqref{eq:csoutflow}, the solution in $\{\vartheta\le\vartheta_b(t)\}$ is determined only by the initial values on $\{\vartheta\le\vartheta_b(t_0)\}$, independently of the way the initial values were extended. By uniqueness, the solution is invariant under rotations, and each unknown is expressed by a smooth function of $t$ and $\vartheta^2$, or by the product of such a function and $\mathbf y$. In other words, when we return to the original $U$, it is smooth at the center.

(ii) We show by induction on $m$ that the square integrals of the $D$-derivatives $S^{(m)},B^{(m)}$ are, for every $m$, uniformly bounded for $t<T$. From this it follows that the first derivative of $U$ with respect to $\vartheta$ is bounded up to and including the center, and then the standard continuation theorem applies.

Here $C$ denotes a constant determined only by $C_*$, $T-t_0$, the minimum and maximum of $\vartheta_b$, $U$ at $t=t_0$, and the number $m$ below; it may change from formula to formula (it does not depend on the time $t<T$). By $\|\cdot\|$ we denote the square-integral norm with respect to $\vartheta^2d\vartheta$ on $0<\vartheta<\vartheta_b(t)$. The norm of $\vartheta^{-1}$ is finite.

\emph{First bounds.} We have $|c|\le C\vartheta^{-1}$. Integrating the equation for $x^3\nu$ in \eqref{eq:csderived} from the center gives $|\nu|\le C\vartheta^{3/2}$, and integrating the equation for $k$ from a point with $\vartheta_b/2\le\vartheta\le\vartheta_b$ (where $|k|\le C$) gives $|k|\le C\vartheta^{-1/2}$.

\emph{Equations differentiated by $D$.} Differentiating the equations for $S$ and $B$ in \eqref{eq:csE} $j$ times by $D$ and using $[D,e]=2he$ and $Dc=B-hc$, we get
\begin{equation}\label{eq:csSj}
S^{(j+1)}=eB^{(j)}-cB^{(j)}+P_j,\qquad B^{(j+1)}=\tfrac13eS^{(j)}+cS^{(j)}+P'_j
\end{equation}
where $P_0=Q_S$, $P'_0=Q_B$, and
\begin{align*}
P_{j+1}&=DP_j+2h\bigl(S^{(j+1)}+cB^{(j)}-P_j\bigr)-(B-hc)B^{(j)},\\
P'_{j+1}&=DP'_j+2h\bigl(B^{(j+1)}-cS^{(j)}-P'_j\bigr)+(B-hc)S^{(j)}.
\end{align*}
Eliminating $D$ by means of \eqref{eq:csE} and \eqref{eq:csderived}, $P_j,P'_j$ become polynomials in $F,p,g,h,\nu,c,k$ and $S^{(l)},B^{(l)}$ ($l\le j$). If we count the degree of $F,h,\nu,c$ as 1, the degree of $p,g,k$ as 2, and the degree of $S^{(l)},B^{(l)}$ as $l+2$, then in every monomial of $P_j,P'_j$ the degrees add up to $j+3$. Moreover, every monomial satisfies
\begin{equation}\label{eq:cscount}
\bigl(\text{number of factors}\ g,h,\nu,S^{(l)},B^{(l)}\bigr)\ \ge\ \bigl(\text{number of factors}\ c\bigr)+1.
\end{equation}
Indeed, for $Q_S$ and $Q_B$ this is seen by inspection, and by \eqref{eq:csE} and \eqref{eq:csderived}, whichever of $F,p,g,h,\nu,c,k,S^{(l)},B^{(l)}$ is differentiated by $D$, the total degree of the resulting monomials increases by exactly 1, and the difference between the count on the left of \eqref{eq:cscount} and the number of factors $c$ does not decrease.

\emph{Radial integration.} From \eqref{eq:csSj} and $ex=G$ we have
\begin{equation}\label{eq:csrad}
\pa_\vartheta\bigl(x^3S^{(j)}\bigr)=3x\vartheta^2\bigl(B^{(j+1)}-P'_j\bigr),\qquad\pa_\vartheta\Bigl(\frac{B^{(j)}}x\Bigr)=\frac{S^{(j+1)}-P_j}{X^2x}.
\end{equation}
Integrating the first formula from the center, and the second from a point of $\vartheta_b/2\le\vartheta\le\vartheta_b$ at which $|B^{(j)}|\le C\|B^{(j)}\|$, we obtain the following two facts.
\begin{enumerate}[label=(\alph*),nosep]
\item If the norms of $S^{(j+1)},B^{(j+1)},P_j,P'_j,B^{(j)}$ are at most $C_1$, then $|S^{(j)}|,|B^{(j)}|\le CC_1\vartheta^{-1/2}$ (by the Cauchy--Schwarz inequality).
\item Let $\alpha\in\{-\frac12,\frac12,1\}$. If $|S^{(j+1)}|,|B^{(j+1)}|,|P_j|,|P'_j|\le C_1\vartheta^\alpha$ and $\|B^{(j)}\|\le C_1$, then $|S^{(j)}|\le CC_1\vartheta^{\alpha+1}$ and $|B^{(j)}|\le CC_1\vartheta^{\min(\alpha+1,1)}$.
\end{enumerate}

\emph{Growth of the square integrals.} Set $E_j^2:=\int_0^{\vartheta_b}\{\frac16(S^{(j)})^2+\frac12(B^{(j)})^2\}\vartheta^2d\vartheta$. From $X^2\vartheta^2=x^2$ and $\pa_\vartheta(x^2)=2c\vartheta^2$ we have
\begin{equation}\label{eq:csmain}
\int_0^{\vartheta_b}\bigl\{\tfrac13v(ew-cw)+w(\tfrac13ev+cv)\bigr\}\vartheta^2d\vartheta=\frac13\int_0^{\vartheta_b}\pa_\vartheta(x^2vw)\,d\vartheta=\frac13\,x^2vw\Big|_{\vartheta=\vartheta_b}.
\end{equation}
Since $\frac13X^2|vw|\le\frac{X^2}{\sqrt3}(\frac16v^2+\frac12w^2)$, the right-hand side of \eqref{eq:csmain}, together with the term $\vartheta_b'\vartheta_b^2(\frac16v^2+\frac12w^2)$ due to the motion of the endpoint, is at most 0 by \eqref{eq:csoutflow}. Therefore \eqref{eq:csSj} gives
\begin{equation}\label{eq:csEj}
\frac d{dt}E_j\le C\bigl(\|P_j\|+\|P'_j\|\bigr).
\end{equation}
(At times where $E_j=0$, and at the times that correspond to the break points of $\vartheta_b$, the left-hand side is understood as the upper right derivative. The same applies to the left-hand sides in Lemma~\ref{lem:csenergy}. Only the integrated inequalities are used.)

\emph{Boundedness of $E_2$.} By assumption $E_1\le C$. By the first bounds, every monomial of $P_1,P'_1$ is either the product of a bounded function and $S^{(1)}$ or $B^{(1)}$, or is at most $C\vartheta^{-1}$. Hence $\|P_1\|,\|P'_1\|\le C$, and by (a) $|S^{(1)}|,|B^{(1)}|\le C(1+E_2)\vartheta^{-1/2}$. Since $|Q_S|,|Q_B|\le C\vartheta^{-1/2}$, (b) gives $|S|,|B|\le C(1+E_2)\vartheta^{1/2}$. Every monomial of $P_2,P'_2$ is of one of the following four kinds: the product of a bounded function and $S^{(2)}$ or $B^{(2)}$; the product of a function that is at most $C\vartheta^{-1/2}$ and $S^{(1)}$ or $B^{(1)}$; a function that is at most $C\vartheta^{-1}$; the product of a function that is at most $C\vartheta^{-3/2}$ and $S$ or $B$. (There are finitely many monomials, so it suffices to check them one by one; this was also checked by a program.) Hence $\|P_2\|+\|P'_2\|\le C(1+E_2)$, and \eqref{eq:csEj} gives $E_2\le C$.

\emph{Boundedness of all $E_m$.} For $m\ge2$, let $(\ast)_m$ be the following statement: $E_m\le C$ and
\begin{gather*}
|S^{(m-1)}|,|B^{(m-1)}|\le C\vartheta^{-1/2},\qquad|S^{(m-2)}|,|B^{(m-2)}|\le C\vartheta^{1/2},\\
|S^{(l)}|,|B^{(l)}|\le C\vartheta\ (0\le l\le m-3),\qquad|g|,|h|,|\nu|\le C\vartheta,\qquad|k|\le C.
\end{gather*}
The statement $(\ast)_2$ follows from the above result and from integrating \eqref{eq:csderived} once more using $|S|,|B|\le C\vartheta^{1/2}$. We derive $(\ast)_{m+1}$ from $(\ast)_m$. Take a monomial of $P_{m+1},P'_{m+1}$ and let $a$ be the number of its factors $c$. The degrees add up to $m+4$.
\begin{itemize}[nosep]
\item If it contains $S^{(m+1)}$ or $B^{(m+1)}$ (degree $m+3$), the degrees of the remaining factors add up to 1, and by \eqref{eq:cscount} the remaining factor is not $c$. Hence the norm of this monomial is at most $CE_{m+1}$.
\item If it contains neither of these but contains $S^{(m)}$ or $B^{(m)}$ (degree $m+2$), the degrees of the remaining factors add up to 2, and if there is one factor $c$ there is also one factor $h$ or $\nu$. The product of the remaining factors is bounded, so the norm is at most $C$.
\item If it contains none of these but contains $S^{(m-1)}$ or $B^{(m-1)}$ (degree $m+1$), the degrees of the remaining factors add up to 3. The product of the remaining factors is at most $C\vartheta^{-1/2}$. Indeed, if the remaining factors include $S^{(l)}$ or $B^{(l)}$, then $l\le1$, and if $l=1$ this is the only remaining factor and it is at most $C\vartheta^{-1/2}$. If $l=0$, the remaining factors form the product of $S$ or $B$ (at most $C\vartheta^{1/2}$) and a factor of degree 1 (at most $C\vartheta^{-1}$). If there is no $S^{(l)}$ or $B^{(l)}$, the number of factors $g,h,\nu$ is at least the number of factors $c$, so the product is bounded. Hence the monomial is at most $C\vartheta^{-1}$.
\item If it contains none of them, the number $r$ of factors $S^{(m-2)}$ or $B^{(m-2)}$ (degree $m$) is at most 3 since $rm\le m+4$, and by \eqref{eq:cscount} the monomial is at most $C\vartheta^{-a+(a+1)-r/2}\le C\vartheta^{-1/2}$.
\end{itemize}
Hence $\|P_{m+1}\|+\|P'_{m+1}\|\le C(1+E_{m+1})$, and \eqref{eq:csEj} gives $E_{m+1}\le C$.

It remains to obtain the pointwise bounds. First, the norms of $P_m,P'_m$ are bounded. Indeed, for $m=2$ this was shown above. For $m\ge3$, since $(\ast)_m$ contains $(\ast)_{m-1}$, it suffices to replace $m$ by $m-1$ in the four cases above. Hence by (a) $|S^{(m)}|,|B^{(m)}|\le C\vartheta^{-1/2}$.

Next we examine the monomials of $P_{m-1},P'_{m-1}$ (in each of which the degrees add up to $m+2$). If a monomial contains $S^{(m-1)}$ or $B^{(m-1)}$, what remains is a single factor of degree 1 other than $c$, so the monomial is at most $C\vartheta^{-1/2}$. If not, the number of factors $S^{(m-2)}$, $B^{(m-2)}$ is at most 2, so, by the same count as in the fourth case above, the monomial is bounded. In the monomials of $P_{m-2},P'_{m-2}$ (in each of which the degrees add up to $m+1$) this number is at most 1, so every monomial is at most $C\vartheta^{1/2}$. Therefore, using (b) for $j=m-1$ and then $j=m-2$, we obtain $|S^{(m-1)}|,|B^{(m-1)}|\le C\vartheta^{1/2}$ and $|S^{(m-2)}|,|B^{(m-2)}|\le C\vartheta$. This proves $(\ast)_{m+1}$.

\emph{Conclusion of the proof.} For all $l$ we have $|S^{(l)}|,|B^{(l)}|\le C\vartheta$, and $|P_l|,|P'_l|\le C\vartheta$ by \eqref{eq:cscount}, so (b) gives $|S|\le C\vartheta^2$. Integrating \eqref{eq:csderived}, we get $|h|,|\nu|,|G-1|,|X-1|\le C\vartheta^2$ (for $G$, the bound of $k$ gives $|G^2-1|=x^2|k|\le C\vartheta^2$; where this right-hand side is at most $\frac12$, $G$ does not vanish, and since $G=1$ at the center, $G>0$ there and $|G-1|\le|G^2-1|$). From these and \eqref{eq:csC}, \eqref{eq:csderived}, \eqref{eq:csrad}, the derivatives with respect to $\vartheta$ of $g/x$, $B/x$, $k$, $F$, $p$ are bounded, and the derivatives with respect to $\vartheta$ of $X-1,h,\nu,S$ are at most $C\vartheta$. Hence the unknowns $F,p,g_1,G_2,B_1,\mathbf X,\mathbf h,\mathbf n,\mathbf S$ of the proof of (i) and their first derivatives with respect to $\mathbf y$ are uniformly bounded for $t<T$, and $X\ge C_*^{-1}$. Since the endpoint moves inward strictly faster than the speed of sound, the higher-order energy estimates for quasilinear symmetric hyperbolic systems hold as they are, the boundary terms being discarded. Therefore, by the standard continuation theorem \cite{Majda}, the solution extends smoothly beyond $t=T$.
\end{proof}

\subsection{The approximate solution}\label{subsec:csapprox}
In this subsection we define the approximate solution $\hat U$. In the part $t\le-1$ we use a power series in $z$, which represents the size of the deviation from the self-similar solution, and in the part $t\ge-1$ we use a power series in $t$ on each subinterval of time.

\emph{Coordinates used in the part $t\le-1$.} Set $s:=-\log(-t)$, $\chi:=\vartheta/(-t)$ and $z:=z_-e^{\lambda_1s}$. The time $t=-1$ corresponds to $z=z_-=-3$, and $t\to-\infty$ to $z\to0$. At $t=-1$ we have $\chi=\vartheta$. We consider the quantities obtained by dividing $F,h,\nu$ by $e^s$ and $p,g,S,B$ by $e^{2s}$ ($X$ and $G$ are left as they are). By \eqref{II:eq:family}, for $\cU[z_-]$ these are functions of $(z,\chi)$ only. For a quantity of the form $\phi=e^{as}\check\phi(z,\chi)$ we have
\begin{equation}\label{eq:csDss}
D\phi=e^{(a+1)s}(a+\lambda_1z\pa_z+\chi\pa_\chi)\check\phi.
\end{equation}
In the part $t\le-1$ we express the unknowns by these divided quantities and read $\chi$ for $\vartheta$. Since the two sides of \eqref{eq:csE} and \eqref{eq:csC} are of matching degrees, these equations hold in the same form if $D$ is read as $a+\lambda_1z\pa_z+\chi\pa_\chi$ ($a$ being the power of $e^s$ used in the division).

\emph{The self-similar solution and the growing mode.} As $z\to0$,
\begin{equation}\label{eq:csUexp}
U(z,\chi)=v_0(\chi)+z\,v_1(\chi)+O(z^2)
\end{equation}
(Section~\ref{subsec:csproof}). The functions $v_0$ and $v_1$ are determined from $H,V,\omega_1,u_1$ of \eqref{II:eq:Uexp} as follows. As in Section~\ref{subsec:sph}, the constant multiple of $(\omega_1,u_1)$ is fixed so that $\omega_1(0)=\sigma_1$. Here $\sigma_1$ is the double precision number closest to $0.1$. The relative difference between $0.1$ and $\sigma_1$ is $2^{-54}=5.5\ldots\times10^{-17}$, but the upper bounds below for the difference between $v_0$, $v_1$ and the approximating polynomials are much smaller than this, so we distinguish the two. Replacing $\omega_1(0)$ by another value amounts, by \eqref{II:eq:Ushift}, to changing the unit of length. Put $y=R/t^2$, denote the derivatives of $H(z,y)$ and $V(z,y)$ with respect to $y$ by primes, and let $m:=\int_0^yH^4y'^2dy'$ and $\Gamma^2=1+V^2-2m/y$. Then
\begin{equation}\label{eq:csv0}
\begin{gathered}
F=H,\qquad p=-\tfrac13\Bigl(V'+\frac{2V}y\Bigr),\qquad g=\frac{\Gamma H'}H,\qquad h=\frac1{3H}\Bigl(\frac Vy-V'\Bigr),\qquad X=\frac{yH}\chi,\\
G=\Gamma\Bigl(1+\frac{yH'}H\Bigr),\qquad\nu=\frac H3-\frac m{y^3H^3},\qquad e=\frac\Gamma H\,\pa_y,\qquad\chi^3-\frac{\lambda_1}3\,z\pa_z\bigl(\chi^3\bigr)=y^3\Bigl(2+\frac V{yH}\Bigr)\frac{H^3}\Gamma
\end{gathered}
\end{equation}
($S$ and $B$ are determined by \eqref{eq:csvar}; $z\pa_z$ in the last formula is the derivative with $y$ held fixed). The last formula follows from $\pa_y(\chi^3)=3H^3y^2/\Gamma$ and from the fact that $\vartheta$ is constant along each particle, that is, $\{\lambda_1z\pa_z+(2y+V/H)\pa_y\}\chi=\chi$. Expanding these to first order in $z$ and converting the expansion with $y$ held fixed into the expansion with $\chi$ held fixed yields $v_0$ and $v_1$.

\emph{The approximate solution for $t\le-1$.} Let $\chi_b:=0.445$ (more precisely, a machine number smaller than this by a relative amount of the order of $10^{-15}$), and for $-3\le z\le0$, $0\le\chi\le\chi_b$ set
\begin{equation}\label{eq:csapproxA}
\hat U(z,\chi):=v_0(\chi)+z\,v_1(\chi)+\sum_{n=2}^{72}z^n\hat v_n(\chi).
\end{equation}
Here $v_0$ and $v_1$ are the functions above, determined by the true self-similar solution and the true growing mode. The $\hat v_n$ are such that the nine functions $F,p,g_1,\ldots,B_1$ of \eqref{eq:cssmooth} are polynomials in $\chi^2$ of degree at most 110; they are determined by solving, in computations with about 32 digits, the linear equations obtained by inserting $U=\sum_nz^nv_n$ into \eqref{eq:csE} and comparing the coefficients of $z^n$. In the equation for $DS$, the coefficient $X^2-G/X$ of $B_1$, which arises from $eB-cB$, is here replaced by $-X\vartheta\pa_\vartheta X$, to which it is equal by the equation $ex=G$ of \eqref{eq:csC}.

\emph{The approximate solution for $t\ge-1$.} We divide $[-1,T_+]$ into 180 subintervals $[t_k,t_{k+1}]$ ($0\le k\le179$, $t_0=-1$, $t_{180}=T_+$). Every $t_k$ is an integer multiple of $2^{-16}$. We fix numbers $r_0\ge r_1\ge\cdots\ge r_{179}>0$, and for $t_k\le t\le t_{k+1}$, $0\le\vartheta\le\sqrt{r_k}$ we let $\hat U$ be such that the nine functions of \eqref{eq:cssmooth} are polynomials of degree at most 24 in $t$ and at most 70 in $\vartheta^2$. It is obtained by computing, with about 32 digits, the power series solution in $t$ of \eqref{eq:csE}, with the same replacement in the equation for $DS$, from the value at $t=t_k$. Let $\vartheta_b$ be the polygonal line with $\vartheta_b(t_k)=\sqrt{r_k}$ ($k\le179$) and $\vartheta_b(T_+)=\sqrt{r_{179}}-0.96\,(T_+-t_{179})$. The $r_k$ are chosen so that $\vartheta_b(-1)=0.44470\ldots$ and the endpoint moves inward at about $0.96$ times the speed of light. At the junctions of the subintervals $\hat U$ is slightly discontinuous.

In neither part does $\hat U$ satisfy \eqref{eq:csE} or \eqref{eq:csC} exactly. We call what is left over upon insertion the \emph{residual}, and bound it from above by rigorous computation. How the approximate solution was found is irrelevant to the proof.

\subsection{The equations satisfied by the difference, and the size of the difference}\label{subsec:csdiff}
In this subsection we write down the equations satisfied by the difference $W$ between the true solution and the approximate solution. Then we measure the size of the difference by a single number $\En$ determined by square integrals (\eqref{eq:csEB}, \eqref{eq:csEA}), and bound its rate of growth by the largest eigenvalue of a symmetric matrix $\cA$ (\eqref{eq:csA}) determined by the approximate solution (Lemma~\ref{lem:csenergy}).

\emph{The difference.} We compare the true solution $U$ (a solution of \eqref{eq:csE} and \eqref{eq:csC} which is smooth at the center) and the approximate solution $\hat U$ at the same point $(t,\vartheta)$. Quantities determined by the approximate solution are marked with a hat, as in $\hat x:=\vartheta\hat X$, $\hat e:=\hat X^2\pa_\vartheta$, $\hat c:=\hat G/\hat x$ and $\hat k:=(\hat G^2-1)/\hat x^2$. Set $w_F:=F-\hat F$, define $w_p,w_g,w_h,w_\nu,w_S,w_B$ in the same way, and set
\begin{equation}\label{eq:csW}
\begin{gathered}
\ell:=\log\frac X{\hat X},\qquad\gamma:=\frac{G-\hat G}{\hat x},\qquad v_S:=Dw_S,\qquad v_B:=Dw_B,\\
W:=(\vartheta w_F,\ \vartheta w_p,\ w_g,\ \ell,\ \gamma,\ w_h,\ w_\nu,\ w_S,\ w_B,\ v_S,\ v_B).
\end{gathered}
\end{equation}
We write $W_i$ for the $i$th component of $W$. We have $e=e^{2\ell}\hat e$, $c=e^{-\ell}(\hat c+\gamma)$ and $k=e^{-2\ell}(\hat k+2\hat c\gamma+\gamma^2)$. Setting
\begin{equation}\label{eq:csr}
r_S:=e^{2\ell}\hat e\hat B-c\hat B+Q_S(U)-D\hat S,\qquad r_B:=\tfrac13e^{2\ell}\hat e\hat S+c\hat S+Q_B(U)-D\hat B
\end{equation}
the equations for $S$, $B$ in \eqref{eq:csE} become
\begin{equation}\label{eq:csvS}
v_S=ew_B-cw_B+r_S,\qquad v_B=\tfrac13ew_S+cw_S+r_B.
\end{equation}
Differentiating these by $D$ and eliminating $ew_S$, $ew_B$ by means of $[D,e]=2he$, $Dc=B-hc$ and \eqref{eq:csvS}, we obtain the following equations for $DW$. Here $\Phi_v$ is the right-hand side of the equation for $Dv$ in \eqref{eq:csE}.
\begin{equation}\label{eq:csDW}
\begin{aligned}
&D(\vartheta w_F)=\vartheta(p-D\hat F),\qquad D(\vartheta w_p)=\vartheta(\Phi_p-D\hat p),\qquad Dw_g=FB-D\hat g,\\
&D\ell=h-D\log\hat X,\qquad D\gamma=e^\ell B-\frac{D\hat G}{\hat x}-\gamma\,D\log\hat X,\\
&Dw_h=\Phi_h-D\hat h,\qquad Dw_\nu=\Phi_\nu-D\hat\nu,\qquad Dw_S=v_S,\qquad Dw_B=v_B,\\
&Dv_S=ev_B-cv_B+\bigl\{2hv_S+(3hc-B)w_B-2hr_S+Dr_S\bigr\},\\
&Dv_B=\tfrac13ev_S+cv_S+\bigl\{2hv_B+(B-3hc)w_S-2hr_B+Dr_B\bigr\}.
\end{aligned}
\end{equation}
We rewrite $Dr_S$, $Dr_B$ as expressions containing no derivatives, using \eqref{eq:csE} and $DS=D\hat S+v_S$, $DB=D\hat B+v_B$, $D(e^{2\ell}\hat e\hat B)=e^{2\ell}\{2(D\ell)\hat e\hat B+D(\hat e\hat B)\}$, and so on. Consequently, what remains of the right-hand sides of \eqref{eq:csDW} after removing $ev_B-cv_B$ and $\frac13ev_S+cv_S$ is a smooth function of $W$ expressed only through $W$, $\vartheta$, and the approximate solution and its derivatives. We write its eleven components as $\cF_i(W)$ and decompose them as
\begin{equation}\label{eq:csF}
\cF_i(W)=\cF_i(0)+\sum_{j=1}^{11}\cM_{ij}W_j+\cN_i(W).
\end{equation}
Here $\cF(0)$ is the residual and $\cN$ consists of the terms of second and higher order in $W$. The $\cM_{ij}$ are determined by the approximate solution and are bounded up to and including the center (no negative powers of $\vartheta$ appear).

\emph{The size of the difference.} Using positive constants $p_1,\dots,p_9,\omega$, set $P_i:=p_i$ ($i\le9$), $P_{10}:=\omega/6$ and $P_{11}:=\omega/2$. For $t\ge-1$ let
\begin{equation}\label{eq:csEB}
\En(t)^2:=\int_0^{\vartheta_b(t)}\sum_{i=1}^{11}P_iW_i^2\,\vartheta^2d\vartheta.
\end{equation}
For $t\le-1$ we write $W_i=e^{a_is}\check W_i$ with $(a_1,\dots,a_{11})=(0,1,2,0,1,1,1,2,2,3,3)$ and let
\begin{equation}\label{eq:csEA}
\En(s)^2:=\int_0^{\chi_b}m(\chi)\sum_{i=1}^{11}P_i\check W_i^2\,\chi^2d\chi,\qquad m(\chi):=1-\frac\chi{0.44945}.
\end{equation}
The constants are chosen as follows, separately for $t\le-1$ and $t\ge-1$.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
& $p_1$ & $p_2$ & $p_3$ & $p_4$ & $p_5$\\\midrule
$t\le-1$ & $1$ & $1.1344\times10^{-2}$ & $4.4042\times10^{-4}$ & $6.7844$ & $4.1246\times10^{-2}$\\
$t\ge-1$ & $1$ & $8.673\times10^{-4}$ & $1.190\times10^{-5}$ & $1.499\times10^{2}$ & $2.777\times10^{-3}$\\\midrule
& $p_6$ & $p_7$ & $p_8$ & $p_9$ & $\omega$\\\midrule
$t\le-1$ & $1.4665\times10^{-1}$ & $5.8870\times10^{-2}$ & $1.5845\times10^{-4}$ & $2.5321\times10^{-4}$ & $4.1480\times10^{-6}$\\
$t\ge-1$ & $6.323\times10^{-1}$ & $1.836\times10^{-2}$ & $1.284\times10^{-4}$ & $5.234\times10^{-5}$ & $7.613\times10^{-7}$\\\bottomrule
\end{tabular}
\end{center}
They were chosen, by computations in ordinary precision, so as to make $\kappa$ below small. The proof does not depend on how they were chosen.

For $t\ge-1$ define the $11\times11$ symmetric matrix $\cA$ by
\begin{equation}\label{eq:csA}
\cA_{ij}:=\frac12\Bigl(\sqrt{\frac{P_i}{P_j}}\,\cM_{ij}+\sqrt{\frac{P_j}{P_i}}\,\cM_{ji}\Bigr)
\end{equation}
and for $t\le-1$ let it be this matrix with the diagonal entries $\frac32-a_i+\frac{\chi m'}{2m}$ and the $(10,11)$ and $(11,10)$ entries $-\frac{X^2m'}{2\sqrt3\,m}$ added.

\begin{lemma}\label{lem:csenergy}
\begin{enumerate}[label=(\roman*),nosep]
\item Let $t\ge-1$ and suppose that at time $t$ we have $-\vartheta_b'\ge X^2/\sqrt3$ ($\vartheta=\vartheta_b$). If $\kappa$ is an upper bound for the largest eigenvalue of $\cA$ on $0\le\vartheta\le\vartheta_b(t)$, then
\[
\frac{d\En}{dt}\le\kappa\,\En+\Bigl(\int_0^{\vartheta_b}\sum_iP_i\bigl(\cF_i(0)+\cN_i\bigr)^2\vartheta^2d\vartheta\Bigr)^{1/2}.
\]
\item Let $t\le-1$ and suppose that $\chi_b\ge X^2/\sqrt3$ ($\chi=\chi_b$). If $\kappa$ is an upper bound for the largest eigenvalue of $\cA$ on $0\le\chi\le\chi_b$, then
\[
\frac{d\En}{ds}\le\kappa\,\En+\Bigl(\int_0^{\chi_b}m\sum_iP_i\bigl(\cF_i(0)+\cN_i\bigr)^2\chi^2d\chi\Bigr)^{1/2}.
\]
Here $\cF_i(0)$ and $\cN_i$ are also expressed by the quantities divided by $e^{(a_i+1)s}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) We differentiate $\frac12\En^2$ with respect to $t$. By \eqref{eq:csmain}, the terms coming from $ev_B-cv_B$ and $\frac13ev_S+cv_S$ in \eqref{eq:csDW} are
\[
\frac\omega2\int_0^{\vartheta_b}\bigl\{\tfrac13v_S(ev_B-cv_B)+v_B(\tfrac13ev_S+cv_S)\bigr\}\vartheta^2d\vartheta=\frac\omega6\,X^2\vartheta^2v_Sv_B\Big|_{\vartheta=\vartheta_b}.
\]
The term due to the motion of the endpoint is $\frac12\vartheta_b'\vartheta_b^2\sum_iP_iW_i^2$. By $P_{10}v_S^2+P_{11}v_B^2\ge\frac\omega{\sqrt3}|v_Sv_B|$ and the assumption, the sum of these two is at most 0. What remains is $\int\sum_iP_iW_i\cF_i\vartheta^2d\vartheta$, and setting $Y_i:=\sqrt{P_i}W_i$, the term with $\cM$ is $\int\sum_{ij}\cA_{ij}Y_iY_j\vartheta^2d\vartheta\le\kappa\En^2$. To the terms with $\cF(0)$ and $\cN$ we apply the Cauchy--Schwarz inequality.

(ii) By \eqref{eq:csDss}, $\pa_s\check W_i=(\text{the right-hand side of \eqref{eq:csDW} divided by}\ e^{(a_i+1)s})-(a_i+\chi\pa_\chi)\check W_i$. Here $\pa_s$ is the derivative with $\chi$ held fixed. From $-a_i-\chi\pa_\chi$ we obtain, by integration by parts,
\[
\int_0^{\chi_b}m\Bigl(\frac32-a_i+\frac{\chi m'}{2m}\Bigr)P_i\check W_i^2\chi^2d\chi-\frac12\,m\chi^3P_i\check W_i^2\Big|_{\chi=\chi_b}.
\]
In place of \eqref{eq:csmain} there appears $\frac\omega6\int m\,\pa_\chi(X^2\chi^2\check v_S\check v_B)d\chi$, which upon integration by parts becomes the boundary term $\frac\omega6mX^2\chi^2\check v_S\check v_B$ and $-\frac\omega6\int m'X^2\chi^2\check v_S\check v_Bd\chi$. The sum of the boundary terms is at most 0 by $\chi_b\ge X^2/\sqrt3$. Since $\frac\omega6=\frac1{\sqrt3}\sqrt{P_{10}P_{11}}$, the last term corresponds to what was added to the $(10,11)$ and $(11,10)$ entries of $\cA$. The rest is the same as in (i).
\end{proof}

\subsection{Pointwise values of the difference}\label{subsec:cspoint}
In this subsection we bound the pointwise values of the difference by the size $\En$ of the difference (Lemma~\ref{lem:cspoint}). Since derivatives act only on $W_{10}$ and $W_{11}$, we integrate the constraint equations in the radial direction, as in \eqref{eq:csderived}.

We fix one time. For $t\ge-1$ let $b:=\vartheta_b(t)$ and $m_*:=1$; for $t\le-1$ we read $\chi$ for $\vartheta$ and let $b:=\chi_b$ and $m_*:=m(\chi_b)$. Let $\|\cdot\|$ be the square-integral norm with respect to $\vartheta^2d\vartheta$ on $0<\vartheta<b$. For the components of $W$ in \eqref{eq:csW} we have
\begin{equation}\label{eq:csNi}
\|W_i\|\le N_i:=\frac{\En}{\sqrt{m_*P_i}}\qquad(1\le i\le11).
\end{equation}

The approximate solution violates the constraint equations slightly. We define the functions $\zeta_F,\dots,\zeta_\nu$, which represent the size of the violation, by
\begin{equation}\label{eq:cszeta}
\begin{gathered}
\pa_\vartheta\hat F=\hat X^{-2}\hat g+\vartheta\zeta_F,\qquad\pa_\vartheta\hat p=\hat X^{-2}(\hat F\hat B-2\hat h\hat g)+\vartheta\zeta_p,\\
\pa_\vartheta\Bigl(\frac{\hat g}{\hat x}\Bigr)=\frac{\hat F\hat S-3\hat h\hat p}{\hat X^2\hat x}+\vartheta\zeta_g,\qquad\pa_\vartheta\hat k=2\hat X^{-2}\hat c(\hat S-3\hat h^2-3\hat F\hat\nu)+\vartheta\zeta_k,\\
\pa_\vartheta(\hat x^3)=3\vartheta^2(\hat G+\vartheta^2\zeta_x),\qquad\pa_\vartheta(\hat x^3\hat h)=\hat x\vartheta^2(\hat B-\vartheta\zeta_h),\qquad\pa_\vartheta(\hat x^3\hat\nu)=\tfrac43\hat x\vartheta^2(\hat g-\vartheta\zeta_\nu).
\end{gathered}
\end{equation}
For the true solution they all vanish, by \eqref{eq:csderived}, $eF=g$ and $ep=FB-2hg$. From computations we obtain the following upper and lower bounds on $0\le\vartheta\le b$.
\begin{equation}\label{eq:cshat}
\begin{gathered}
X_-\le X,\hat X\le X_+,\qquad\hat G\ge G_->0,\qquad|\zeta_*|\le Z_*\ \ (*=F,p,g,x,k,h,\nu),\\
|\hat F|\le F_0,\quad|\hat p|\le p_0,\quad|\hat g|\le g_0\vartheta,\quad|\hat c|\le c_0\vartheta^{-1},\quad|\hat k|\le k_0,\\
|\hat h|\le h_0\vartheta^2,\quad|\hat\nu|\le n_0\vartheta^2,\quad|\hat S|\le S_0\vartheta^2,\quad|\hat B|\le B_0\vartheta.
\end{gathered}
\end{equation}
Here $X_\pm$ are obtained by widening the range of $\hat X$ by a relative amount of $10^{-4}$. Only the inequality for the $X$ of the true solution does not come from the computation; it follows from the assumption $q_\ell b^{1/2}\le0.9\times10^{-4}$ of the next lemma (since $|\ell|\le0.9\times10^{-4}$, the ratio $X/\hat X=e^\ell$ lies between $1-10^{-4}$ and $1+10^{-4}$).

\begin{lemma}\label{lem:cspoint}
Suppose that there are positive numbers $q_F,q_p,q_g,q_\ell,q_\gamma,q_h$ such that on $0<\vartheta\le b$
\begin{equation}\label{eq:csassume}
|w_F|\le q_F,\quad|w_p|\le q_p,\quad|w_g|\le q_g\vartheta^{1/2},\quad|\ell|\le q_\ell\vartheta^{1/2},\quad|\gamma|\le q_\gamma\vartheta^{1/2},\quad|w_h|\le q_h\vartheta^{1/2}
\end{equation}
and that $q_\ell b^{1/2}\le0.9\times10^{-4}$ and $q_\gamma b^{3/2}X_+\le0.05\,G_-$. Then on $0<\vartheta\le b$
\begin{gather*}
|w_F|\le A_F,\qquad|w_p|\le A_p,\qquad|w_g|\le A_g\vartheta^{1/2},\qquad|\ell|\le A_\ell\vartheta^{1/2},\qquad|\gamma|\le A_\gamma\vartheta^{1/2},\\
|w_h|\le A_h\vartheta^{1/2},\qquad|w_\nu|\le A_\nu\vartheta^{1/2},\qquad|w_S|\le A_S\vartheta^{-1/2},\qquad|w_B|\le A_B\vartheta^{-1/2}.
\end{gather*}
Here $A_F,\dots,A_B$ are the constants given in the proof; they are determined by $N_i$ of \eqref{eq:csNi}, $\|r_S\|$, $\|r_B\|$, $Z_*$, $b$, and the numbers of \eqref{eq:cshat} and \eqref{eq:csassume}.
\end{lemma}
\begin{proof}
The proof consists of the following twelve steps. In (1) and (2) we bound $w_S,w_B$, in (3), (4) and (5) $\ell,w_h,w_\nu$, and in (6) the difference of $k$. The upper bounds for $\ell$ and $w_\nu$ obtained in (3) and (5) are constant multiples of $\vartheta^{-1/2}$, which is weak near the center. After bounding $\gamma,w_g,w_F,w_p$ in (7) through (10), we improve the upper bounds for $\ell$ and $w_\nu$ to constant multiples of $\vartheta^{1/2}$ in (11) and (12). We use the following facts repeatedly.
\begin{itemize}[nosep]
\item If $\phi$ is continuous, there is $\vartheta_1\in[b/2,b]$ with $|\phi(\vartheta_1)|\le\sqrt{24/7}\,b^{-3/2}\|\phi\|$ (because $\int_{b/2}^b\vartheta^2d\vartheta=7b^3/24$). Below, ``$\vartheta_1$ for $\phi$'' refers to this point. If $0<\vartheta\le b$, then $\min(\vartheta,\vartheta_1)\ge\vartheta/2$, so the range of integration between $\vartheta_1$ and $\vartheta$ is contained in $[\vartheta/2,b]$.
\item We have $\int_0^\vartheta\vartheta'^3|\phi|d\vartheta'\le(\vartheta^5/5)^{1/2}\|\phi\|$.
\item Since $|\ell|\le10^{-4}$ by assumption, the absolute values of $e^{\pm\ell}-1$, $e^{\pm2\ell}-1$ and $e^{-3\ell}-1$ are at most $1.001|\ell|$, $2.01|\ell|$ and $3.03|\ell|$, respectively, and $e^{-3\ell}\le1.01$.
\end{itemize}

(1) \emph{$w_S$.} From $e(x^3w_S)=x^3(ew_S+3cw_S)$ and \eqref{eq:csvS} we have $\pa_\vartheta(x^3w_S)=3x\vartheta^2(v_B-r_B)$. Integrating from the center, we get
\[
A_S:=\frac{3X_+}{\sqrt5\,X_-^3}\bigl(N_{11}+\|r_B\|\bigr).
\]

(2) \emph{$w_B$.} We have $\pa_\vartheta(w_B/x)=X^{-2}x^{-1}(v_S-r_S)$. We integrate from $\vartheta_1$ for $\phi=w_B$. From $\int_{\vartheta/2}^\infty\vartheta'^{-4}d\vartheta'=\frac83\vartheta^{-3}$ and $\vartheta^{3/2}\le b^{3/2}$ we get
\[
A_B:=X_+\Bigl\{\frac2{bX_-}\sqrt{\frac{24}7}\,N_9+\sqrt{\frac83}\,X_-^{-3}\bigl(N_{10}+\|r_S\|\bigr)\Bigr\}.
\]

(3) \emph{An upper bound for $\ell$ by a constant multiple of $\vartheta^{-1/2}$.} From $x^3-\hat x^3=3\int_0^\vartheta(\hat x\gamma-\vartheta'^2\zeta_x)\vartheta'^2d\vartheta'$ we get
\begin{align*}
|x^3-\hat x^3|&\le c_3\vartheta^{5/2},&c_3&:=\frac{3X_+N_5}{\sqrt5}+\frac{3Z_xb^{5/2}}5,\\
|\ell|&\le L_1\vartheta^{-1/2},&L_1&:=\frac{1.001}{X_-^3}\Bigl(\frac{X_+N_5}{\sqrt5}+\frac{Z_xb^{5/2}}5\Bigr).
\end{align*}

(4) \emph{$w_h$.} From $x^3w_h=\int_0^\vartheta\{xw_B+(x-\hat x)\hat B+\hat x\vartheta'\zeta_h\}\vartheta'^2d\vartheta'-(x^3-\hat x^3)\hat h$ we get
\[
A_h:=X_-^{-3}\Bigl\{\tfrac27X_+A_B+b\bigl(\tfrac29\cdot1.001\,X_+B_0L_1+c_3h_0\bigr)+\tfrac15X_+Z_hb^{3/2}\Bigr\}.
\]

(5) \emph{An upper bound for $w_\nu$ by a constant multiple of $\vartheta^{-1/2}$.} From $x^3w_\nu=\frac43\int_0^\vartheta\{xw_g+(x-\hat x)\hat g+\hat x\vartheta'\zeta_\nu\}\vartheta'^2d\vartheta'-(x^3-\hat x^3)\hat\nu$ we get $|w_\nu|\le A'_\nu\vartheta^{-1/2}$,
\[
A'_\nu:=X_-^{-3}\Bigl\{\tfrac43\Bigl(\frac{X_+N_3}{\sqrt5}+\tfrac29\cdot1.001\,X_+g_0L_1b^2+\tfrac15X_+Z_\nu b^{5/2}\Bigr)+c_3n_0b^2\Bigr\}.
\]

(6) \emph{The difference of $k$.} Set $w_k:=k-\hat k$. With $\Upsilon:=S-3h^2-3F\nu$, it follows from $X^{-2}c=e^{-3\ell}\hat X^{-2}(\hat c+\gamma)$ that
\[
\pa_\vartheta w_k=2\hat X^{-2}\bigl\{(e^{-3\ell}-1)\hat c\hat\Upsilon+e^{-3\ell}\gamma\hat\Upsilon+e^{-3\ell}(\hat c+\gamma)(\Upsilon-\hat\Upsilon)\bigr\}-\vartheta\zeta_k.
\]
The factors on the right-hand side are bounded as follows.
\begin{gather*}
|\hat\Upsilon|\le Y_0\vartheta^2,\quad Y_0:=S_0+3b^2h_0^2+3F_0n_0,\qquad|\hat c+\gamma|\le c_1\vartheta^{-1},\quad c_1:=c_0+q_\gamma b^{3/2},\\
\Upsilon-\hat\Upsilon=w_S-3(2\hat h+w_h)w_h-3(Fw_\nu+w_F\hat\nu).
\end{gather*}
Moreover, since $\vartheta w_F=W_1$, we have $\int_{\vartheta/2}^b|w_F|\vartheta'd\vartheta'\le\sqrt2\,\vartheta^{-1/2}N_1$. We integrate from $\vartheta_1$ for $\phi=\gamma$. At $\vartheta_1$, it follows from $w_k=e^{-2\ell}(\hat k+2\hat c\gamma+\gamma^2)-\hat k$ that
\[
|w_k(\vartheta_1)|\le k_1:=2.01\,L_1\sqrt{\frac2b}\,k_0+1.01\Bigl(\frac{4c_0}b+q_\gamma\sqrt b\Bigr)y_1,\qquad y_1:=\sqrt{\frac{24}7}\,b^{-3/2}N_5.
\]
Therefore $|w_k|\le A_k\vartheta^{-1/2}$, with $A_k:=\sqrt b\,(k_1+I_k)+I'_k$,
\begin{align*}
I_k&:=\frac2{X_-^2}\Bigl\{\tfrac23\cdot3.03\,L_1c_0Y_0b^{3/2}+1.01\,c_1\bigl(\tfrac{12}5h_0A_hb^{5/2}+3A_hq_hb\bigr)+\frac{1.01}{\sqrt3}Y_0N_5b^{3/2}\Bigr\}+\tfrac12Z_kb^2,\\
I'_k&:=\frac{2.02\,c_1}{X_-^2}\bigl\{2\sqrt2\,\bigl(A_S+3(F_0+q_F)A'_\nu\bigr)+3\sqrt2\,n_0N_1\bigr\}.
\end{align*}

(7) \emph{$\gamma$.} We have $(G-\hat G)(G+\hat G)=x^2k-\hat x^2\hat k=x^2w_k+(x^2-\hat x^2)\hat k$. By assumption $G\ge0.95\,\hat G$, hence $G+\hat G\ge1.9\,G_-$, so that
\[
A_\gamma:=\frac{X_+^2(A_k+2.01\,k_0L_1)}{1.9\,X_-G_-}.
\]

(8) \emph{$w_g$.} Set $\Theta:=FS-3hp$. From $\pa_\vartheta(g/x)=X^{-3}\vartheta^{-1}\Theta$ we get
\[
\pa_\vartheta\Bigl(\frac gx-\frac{\hat g}{\hat x}\Bigr)=\hat X^{-3}\vartheta^{-1}\bigl\{(e^{-3\ell}-1)\hat\Theta+e^{-3\ell}(\Theta-\hat\Theta)\bigr\}-\vartheta\zeta_g,\qquad\Theta-\hat\Theta=Fw_S+w_F\hat S-3(w_hp+\hat hw_p).
\]
Since $|\hat\Theta|\le T_0\vartheta^2$ with $T_0:=F_0S_0+3h_0p_0$, integrating from $\vartheta_1$ for $\phi=w_g$ gives
\begin{align*}
A_g&:=X_+\bigl\{\sqrt b\,(g'+I_g)+I'_g\bigr\}+1.01\,g_0L_1,\qquad g':=\frac{2.02}{X_-b}\Bigl(\sqrt{\frac{24}7}\,b^{-3/2}N_3+L_1\sqrt{\frac2b}\,g_0b\Bigr),\\
I_g&:=X_-^{-3}\bigl\{\tfrac23\cdot3.03\,L_1T_0b^{3/2}+6.06\,(p_0+q_p)A_h\sqrt b\bigr\}+\tfrac12Z_gb^2,\\
I'_g&:=1.01\,X_-^{-3}\bigl\{2\sqrt2\,(F_0+q_F)A_S+\sqrt2\,S_0N_1+3\sqrt2\,h_0N_2\bigr\}.
\end{align*}
Here $g'$ is an upper bound for $|g/x-\hat g/\hat x|$ at $\vartheta_1$.

(9) \emph{$w_F$.} Integrating the difference of $\pa_\vartheta F=X^{-2}g$ from $\vartheta_1$ for $\phi=\vartheta w_F$, we obtain
\[
A_F:=2\sqrt{\frac{24}7}\,b^{-5/2}N_1+\tfrac23X_-^{-2}(2.02\,L_1g_0+1.01\,A_g)b^{3/2}+\tfrac12Z_Fb^2.
\]

(10) \emph{$w_p$.} We integrate the difference of $\pa_\vartheta p=X^{-2}(FB-2hg)$ from $\vartheta_1$ for $\phi=\vartheta w_p$. With $T_1:=F_0B_0+2b^2h_0g_0$ we get
\begin{align*}
A_p&:=2\sqrt{\frac{24}7}\,b^{-5/2}N_2+\tfrac12Z_pb^2+X_-^{-2}\Bigl\{\tfrac23\cdot2.02\,L_1T_1b^{3/2}\\
&\qquad+1.01\Bigl(2(F_0+q_F)A_B\sqrt b+\tfrac12A_FB_0b^2+\tfrac47h_0A_gb^{7/2}+\tfrac45g_0A_hb^{5/2}+A_hq_gb^2\Bigr)\Bigr\}.
\end{align*}

(11) \emph{Improvement of the upper bound for $\ell$.} Inserting $|\gamma|\le A_\gamma\vartheta^{1/2}$ into the formula of (3), we get
\[
A_\ell:=\frac{1.001}{X_-^3}\Bigl(\tfrac29X_+A_\gamma b+\tfrac15Z_xb^{3/2}\Bigr).
\]

(12) \emph{Improvement of the upper bound for $w_\nu$.} Inserting $|w_g|\le A_g\vartheta^{1/2}$ into the formula of (5), we get
\[
A_\nu:=X_-^{-3}\Bigl\{\tfrac43\Bigl(\tfrac29X_+A_gb+\tfrac29\cdot1.001\,X_+g_0L_1b+\tfrac15X_+Z_\nu b^{3/2}\Bigr)+c_3n_0b\Bigr\}.\qedhere
\]
\end{proof}

The functions $r_S$, $r_B$ do not contain $v_S$, $v_B$. We bound $\|r_S\|$ and $\|r_B\|$ by the sum of the norm of the residual part (the value at $W=0$), the products of the maxima of the coefficients of the terms linear in $W_1,\dots,W_9$ with $N_1,\dots,N_9$, and the norm of the terms of second and higher order, bounded by the method of the next subsection. Each of the above constants $A_F,\dots,A_B$ is a sum of positive or negative powers of $b$ with positive coefficients, and is therefore a convex function of $\log b$. Hence its maximum as $b=\vartheta_b(t)$ varies within a subinterval is its value at one of the two ends of the subinterval, and in the computation we take the larger of the values at the two ends.

\subsection{Terms of second and higher order in the difference, and the places where the approximate solution is switched}\label{subsec:cssecond}
In this subsection we describe the remaining procedures needed in order to use Lemma~\ref{lem:csenergy} and Lemma~\ref{lem:cspoint}, namely, the method of bounding $\cN_i$ of \eqref{eq:csF} and the terms of second and higher order of $r_S$, $r_B$, and what is added to $\En$ where the approximate solution is switched.

\emph{Provisional bounds.} Take positive numbers $q_F,\dots,q_B$, and assume that \eqref{eq:csassume} and
\begin{equation}\label{eq:csassumeb}
|w_\nu|\le q_\nu\vartheta^{1/2},\qquad|w_S|\le q_S\vartheta^{-1/2},\qquad|w_B|\le q_B\vartheta^{-1/2}
\end{equation}
hold. We call these nine inequalities the \emph{provisional bounds}, and $q_F,\dots,q_B$ the \emph{provisional numbers}.

\emph{Terms of second and higher order.} We regard $\cF_i(W)$ of \eqref{eq:csF}, $r_S$ and $r_B$ as polynomials in $\vartheta$, $\vartheta^{-1}$, the quantities of the approximate solution, the components of $W$, $e^{\pm\ell}$ and $e^{\pm2\ell}$, where $w_F$ and $w_p$ are written as $\vartheta^{-1}W_1$ and $\vartheta^{-1}W_2$. Making the following replacements and keeping only the terms of second and higher order in $W$, we obtain upper bounds for the absolute values of $\cN_i$ and of the terms of second and higher order of $r_S$, $r_B$.
\begin{itemize}[nosep]
\item Replace every coefficient by its absolute value.
\item Replace $e^{a\ell}$ by $1+|a\ell|+0.51(a\ell)^2$ (since $|\ell|\le10^{-4}$, we have $|e^{a\ell}-1-a\ell|\le0.51(a\ell)^2$).
\item Replace the quantities of the approximate solution by upper bounds of the form \eqref{eq:cshat}.
\item Replace $W_1=\vartheta w_F$ and $W_2=\vartheta w_p$ by $\vartheta q_F$ and $\vartheta q_p$, and $W_3,\dots,W_9$ by the right-hand sides of the provisional bounds.
\end{itemize}
When the resulting expressions are expanded, each component is a finite sum of products of a constant and $\vartheta^\beta$, and products of a constant and $\vartheta^\beta|v_S|$ or $\vartheta^\beta|v_B|$. Expanding and counting (by the program \texttt{nonlin.py}) shows the following.
\begin{itemize}[nosep]
\item In the terms not containing $v_S$, $v_B$ we have $\beta\ge-1$. These are added to the second term on the right-hand side of Lemma~\ref{lem:csenergy} by means of
\[
\|\vartheta^\beta\|=\frac{b^{\beta+3/2}}{\sqrt{2\beta+3}}.
\]
\item In the terms containing one $v_S$ or $v_B$ we have $\beta\ge\frac12$. These are added to $\kappa$ by means of $\|\sqrt mv_S\|,\|\sqrt mv_B\|\le\sqrt{6/\omega}\,\En$ (with $m=1$ for $t\ge-1$).
\item There are no terms containing two or more factors $v_S$ or $v_B$.
\end{itemize}

\emph{What is different in the part $t\le-1$.} We take the provisional bounds in a form proportional to $z^2$, such as $|w_F|\le q_Fz^2$. For a term of degree $a$ in $W$ that contains neither $v_S$ nor $v_B$, we use $z^{2a}\le9^{a-1}z^2$. In a term that contains one factor $v_S$ or $v_B$, we use $z^{2(a-1)}\le9^{a-1}$ for the other $a-1$ factors, and bound this factor by means of $\En$ as above. In the assumption \eqref{eq:csassume} of Lemma~\ref{lem:cspoint} we use nine times $q_F,\dots,q_h$. Since $A_F,\dots,A_B$ of Lemma~\ref{lem:cspoint} are homogeneous of degree one in $N_i$, $\|r_S\|$, $\|r_B\|$, $Z_*$, the resulting upper bounds are also proportional to $z^2$. Moreover, the $X^2$ in $\cA$ for $t\le-1$ is the value for the true solution. In the computation we use $\hat X^2$, and to account for the difference we add $1.01^2\,|\ell|\hat X^2|m'|/(\sqrt3\,m)$ to $\kappa$.

\emph{Places where the approximate solution is switched.} Where the approximate solution is switched ($t=-1$ and $t=t_k$), $W$ changes by the difference between the approximate solutions before and after the switch. We bound the size of this change from the maxima of the differences of the nine functions $F,p,g_1,\dots,B_1$ and of $D(S/\vartheta^2)$, $D(B/\vartheta)$, and add it to $\En$. Since the denominator $\hat x$ of $\gamma$ also changes, before doing so we multiply $\En$ by $1+1.02\,\delta_X\vartheta_b^2/X_-$, where $\delta_X$ is the maximum of the difference of $X_2$ of the approximate solutions ($X_-$ is a lower bound for $X$ and $\hat X$). At $t=-1$ the constants $P_i$ and $m$ also change, so we multiply $\En$ by
\[
\Bigl(\max_i\frac{P_i^{\mathrm{after}}}{P_i^{\mathrm{before}}}\cdot\frac1{m(\vartheta_b(-1))}\Bigr)^{1/2}.
\]
Here $P_i^{\mathrm{before}}$, $P_i^{\mathrm{after}}$ are the constants for $t\le-1$ and $t\ge-1$, respectively. We have $\vartheta_b(-1)<\chi_b$.

\emph{The provisional bounds continue to hold.} In this way, for provisional numbers $q_F,\dots,q_B$ an upper bound for $\En$ and the $A_F,\dots,A_B$ of Lemma~\ref{lem:cspoint} are determined. If $A_F<q_F$, $\dots$, $A_B<q_B$, and if moreover the difference is strictly smaller than the provisional bounds at the initial time, then by continuity the provisional bounds hold on the whole time interval under consideration, and consequently the upper bound for $\En$ and the pointwise upper bounds $A_F,\dots,A_B$ for the difference hold. In the part $t\le-1$ the initial time corresponds to $z\to0$. How this is handled is described in Step~2 of Section~\ref{subsec:csproof}.

\subsection{Inequalities checked by computation}\label{subsec:csnum}
In this subsection we collect the inequalities checked by computer. Lemma~\ref{lem:csnum} consists of inequalities for the concretely given approximate solution. Lemma~\ref{lem:csclosed} consists of inequalities between numbers, expressing that when the numbers obtained in that computation are inserted into Lemma~\ref{lem:csenergy} and Lemma~\ref{lem:cspoint}, the resulting upper bounds are smaller than the provisional bounds. Neither uses properties of the true solution $U$ (they do use that $v_0,v_1$ in the approximate solution for $t\le-1$ are determined by the true self-similar solution and the true growing mode). The proofs are by the computations described in Section~\ref{subsec:csmethod}.

\begin{lemma}[computer-assisted]\label{lem:csnum}
\begin{enumerate}[label=(\roman*),nosep]
\item (Approximate solution for $t\le-1$.) For $-3\le z\le0$, $0\le\chi\le\chi_b$, the ranges and upper bounds in the column ``$t\le-1$'' of Table~\ref{tab:cssize} and the upper bounds for the residual in the column ``$t\le-1$'' of Table~\ref{tab:csres} hold. The largest eigenvalue of $\cA$ (with $X$ replaced by $\hat X$) is at most $10.89184$, which is smaller than $2\lambda_1=11.24221\ldots$. At $\chi=\chi_b$ we have $\chi_b-\hat X^2/\sqrt3\ge0.1684$.
\item (Sign of $F$ for $t<-1$.) For $-2.85\le z\le0$, $0\le\chi\le0.4435$, and for $-3\le z\le-2.85$, $0\le\chi\le0.43$, we have $\hat F\ge0.0053$. For $-3\le z\le-2.85$, $0.43\le\chi\le\chi_b$ we have $\hat p-\hat g/\sqrt3\le-0.976$. For $-3\le z\le0$, $0.43\le\chi\le\chi_b$ we have $\chi-\hat X^2/\sqrt3\ge0.1684$. Moreover, $0.4443027+0.149\,\lambda_1^{-1}\log0.95<0.4435$.
\item (The hypersurface $t=-1$; values of the approximate solution for $t\ge-1$.) For $0\le\vartheta\le\vartheta_b(-1)$ we have $\hat g/\vartheta\le-5.217$. There are two numbers $\vartheta_\infty^-=0.4443006580\ldots$, $\vartheta_\infty^+=0.4443026580\ldots$ with $\hat F(-1,\vartheta_\infty^-)\ge4.8\times10^{-6}$ and $\hat F(-1,\vartheta_\infty^+)\le-4.8\times10^{-6}$, and for $\vartheta_\infty^-\le\vartheta\le\vartheta_\infty^+$ both $\hat p$ and $\hat g$ lie between $-2.33$ and $-2.32$. Moreover, $\vartheta_\infty^+<\vartheta_b(-1)<\chi_b$.
\item (Approximate solution for $t\ge-1$.) On $\cK$ the ranges and upper bounds in the column ``$t\ge-1$'' of Table~\ref{tab:cssize} and the upper bounds for the residual in the column ``$t\ge-1$'' of Table~\ref{tab:csres} hold. On each subinterval $[t_k,t_{k+1}]$ the largest eigenvalue of $\cA$ has an upper bound $\kappa_k$ such that $\max_k\kappa_k\le38.28$ and $\sum_k\kappa_k(t_{k+1}-t_k)\le18.401$. At $\vartheta=\vartheta_b$ we have
\begin{equation}\label{eq:csspeed}
1.6225\,\frac{\hat X^2}{\sqrt3}\le-\vartheta_b'\le\frac{\hat X^2}{1.0094}.
\end{equation}
The differences of the approximate solutions at the junctions of the subintervals are at most $7.2\times10^{-25}$ for the nine functions $F,p,g_1,\dots,B_1$ and at most $7.4\times10^{-20}$ for $D(S/\vartheta^2)$ and $D(B/\vartheta)$. At $t=-1$ the corresponding differences between the approximate solution for $t\le-1$ and that for $t\ge-1$ are at most $9.3\times10^{-25}$ and $7.7\times10^{-22}$, respectively.
\item (Polygonal lines enclosing the null geodesic.) There are polygonal lines $\rho_1\le\rho_2$ on $[-1,T_+)$ (each set equal to 0 after it has reached 0, and $\rho_1<\rho_2$ as long as $\rho_2>0$) such that $\rho_1(-1)=\vartheta_\infty^-$, $\rho_2(-1)=\vartheta_\infty^+$, where $\rho_1>0$ we have $-\rho_1'\ge(1+10^{-6})\hat X(t,\rho_1)^2$, and where $\rho_2>0$ we have $-\rho_2'\le(1-10^{-6})\hat X(t,\rho_2)^2$. The line $\rho_1$ reaches 0 after time $-0.401298$, and $\rho_2$ reaches 0 before time $-0.401173$. Moreover, $\rho_2\le\vartheta_b-3.9\times10^{-4}$.
\end{enumerate}
\end{lemma}

\begin{table}[t]\centering\small
\caption{Ranges of the values of the approximate solution and upper bounds for absolute values. The column ``$t\le-1$'' gives values in self-similar coordinates ($\chi$ read for $\vartheta$, with $F,h,\nu$ divided by $e^s$ and $p,g,S,B$ by $e^{2s}$) over all of $-3\le z\le0$, $0\le\chi\le\chi_b$, and the column ``$t\ge-1$'' gives values over all of $\cK$.}\label{tab:cssize}
\begin{tabular}{@{}lrr@{\qquad}lrr@{}}\toprule
Quantity & $t\le-1$ & $t\ge-1$ & Quantity & $t\le-1$ & $t\ge-1$\\\midrule
min.\ of $\hat X$ & 0.5817 & 0.6225 & $|\hat c|\vartheta$ & 1.1027 & 1.2809\\
max.\ of $\hat X$ & 1.0001 & 1.0355 & $|\hat k|$ & 68.22 & 116.50\\
min.\ of $\hat G$ & 0.1105 & 0.1473 & $|\hat h|/\vartheta^2$ & 13.68 & 234.97\\
max.\ of $\hat G$ & 1.0001 & 1.3113 & $|\hat\nu|/\vartheta^2$ & 37.90 & 28.04\\
$|\hat F|$ & 5.9672 & 4.5616 & $|\hat S|/\vartheta^2$ & 524.89 & 18237\\
$|\hat p|$ & 5.9676 & 12.627 & $|\hat B|/\vartheta$ & 68.22 & 1187.3\\
$|\hat g|/\vartheta$ & 135.68 & 101.05\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]\centering\small
\caption{Upper bounds for the residuals. On the left are $\cF_i(0)$; on the right are the constraint residuals of \eqref{eq:cszeta} and, in the last two rows, the values at $W=0$ of $r_S,r_B$ of \eqref{eq:csr}. The numbers in the column ``$t\le-1$'' are upper bounds for the values divided by $z^2$ ($-3\le z\le0$). Entries such as ``$\times\vartheta$'' indicate that the upper bound in that row is multiplied by the stated power of $\vartheta$ (a power of $\chi$ for $t\le-1$). We have $\cF_8(0)=\cF_9(0)=0$.}\label{tab:csres}
\begin{tabular}{@{}lrr@{\qquad}lrr@{}}\toprule
Residual & $t\le-1$ & $t\ge-1$ & Constraint residual & $t\le-1$ & $t\ge-1$\\\midrule
$\cF_1(0)$ ($\times\vartheta$) & $7.5\times10^{-28}$ & $6.4\times10^{-27}$ & $\zeta_F$ & $1.8\times10^{-24}$ & $1.4\times10^{-22}$\\
$\cF_2(0)$ ($\times\vartheta$) & $4.9\times10^{-25}$ & $3.7\times10^{-24}$ & $\zeta_p$ & $2.6\times10^{-23}$ & $1.3\times10^{-21}$\\
$\cF_3(0)$ ($\times\vartheta$) & $6.2\times10^{-26}$ & $4.0\times10^{-23}$ & $\zeta_g$ & $3.0\times10^{-23}$ & $5.3\times10^{-21}$\\
$\cF_4(0)$ ($\times\vartheta^2$) & $6.1\times10^{-27}$ & $9.0\times10^{-25}$ & $\zeta_x$ & $2.8\times10^{-27}$ & $8.5\times10^{-24}$\\
$\cF_5(0)$ ($\times\vartheta$) & $2.1\times10^{-26}$ & $1.3\times10^{-22}$ & $\zeta_k$ & $1.8\times10^{-23}$ & $1.6\times10^{-21}$\\
$\cF_6(0)$ ($\times\vartheta^2$) & $3.3\times10^{-26}$ & $3.3\times10^{-21}$ & $\zeta_h$ & $2.3\times10^{-26}$ & $5.2\times10^{-23}$\\
$\cF_7(0)$ ($\times\vartheta^2$) & $3.1\times10^{-26}$ & $2.3\times10^{-25}$ & $\zeta_\nu$ & $2.3\times10^{-26}$ & $1.6\times10^{-23}$\\
$\cF_{10}(0)$ & $9.0\times10^{-20}$ & $8.4\times10^{-16}$ & $r_S$ & $2.2\times10^{-24}$ & $5.6\times10^{-20}$\\
$\cF_{11}(0)$ ($\times\vartheta$) & $1.2\times10^{-19}$ & $4.1\times10^{-14}$ & $r_B$ ($\times\vartheta$) & $1.7\times10^{-24}$ & $1.3\times10^{-18}$\\\bottomrule
\end{tabular}
\end{table}

The values of the polygonal lines of Lemma~\ref{lem:csnum}(v) enclosing the null geodesic are, for example, as follows ($\rho_1$ rounded down, $\rho_2$ rounded up, and $\vartheta_b$ rounded to nearest; the times $t$ are ends of subintervals, rounded to five decimals, and the values are those at the times before rounding).
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
$t$ & $-0.80125$ & $-0.65929$ & $-0.53856$ & $-0.44785$ & $-0.41171$\\\midrule
$\rho_1$ & 0.34399 & 0.25275 & 0.14110 & 0.04695 & 0.01042\\
$\rho_2$ & 0.34408 & 0.25287 & 0.14123 & 0.04709 & 0.01055\\
$\vartheta_b$ & 0.34755 & 0.25895 & 0.15055 & 0.05862 & 0.02311\\\bottomrule
\end{tabular}
\end{center}

In the next lemma we denote the upper bound for the norm of $\cF(0)$, which is part of the second term on the right-hand side of Lemma~\ref{lem:csenergy}, by $\varrho_1z^2$ for $t\le-1$ and by $\varrho_k$ on the subinterval $[t_k,t_{k+1}]$ for $t\ge-1$ (the subscript 1 in $\varrho_1$, and in $\En_1$ below, does not refer to the subinterval with $k=1$). Of what is added by the method of Section~\ref{subsec:cssecond}, we denote the part added to $\kappa$ by $\delta\kappa$ (for $t\le-1$ including the part for the difference between $X^2$ and $\hat X^2$ in $\cA$), and the part added to the second term on the right-hand side by $\delta\varrho\,z^2$ for $t\le-1$ and by $\delta\varrho$ for $t\ge-1$.

\begin{lemma}[computer-assisted; the bounds obtained are below the provisional ones]\label{lem:csclosed}
\begin{enumerate}[label=(\roman*),nosep]
\item ($t\le-1$.) Let $\kappa$ be the upper bound for the largest eigenvalue of $\cA$ in Lemma~\ref{lem:csnum}(i). There are positive numbers $q_F,\dots,q_B$ with the following property. Suppose that the difference satisfies $|w_F|\le q_Fz^2$, $\dots$, $|w_B|\le q_Bz^2\chi^{-1/2}$, and determine $\delta\kappa$ and $\delta\varrho$ on this assumption. Then we have
\begin{equation}\label{eq:csclose}
\begin{gathered}
\varrho_1\le1.597\times10^{-23},\qquad\delta\varrho\le1.4\times10^{-27},\qquad\delta\kappa\le3\times10^{-12},\\
\En_1:=\frac{\varrho_1+\delta\varrho}{2\lambda_1-\kappa-\delta\kappa}\le4.56\times10^{-23}.
\end{gathered}
\end{equation}
Furthermore, the upper bounds $A_F,\dots,A_B$ (coefficients of $z^2$) obtained from Lemma~\ref{lem:cspoint} with $\En=\En_1z^2$ are smaller than $q_F,\dots,q_B$, respectively, and the conditions of Lemma~\ref{lem:cspoint} on $q_\ell$ and $q_\gamma$ also hold.
\item ($t\ge-1$.) For each subinterval $[t_k,t_{k+1}]$ there are provisional numbers $q_F,\dots,q_B$, larger than the upper bounds for the pointwise difference at the beginning of the subinterval (after the switching of the approximate solution at the junction), with the following property. With $\kappa_k$ as in Lemma~\ref{lem:csnum}(iv) and $\delta\kappa$, $\delta\varrho$ determined by these numbers, the upper bounds $A_F,\dots,A_B$ obtained from the upper bound for $\En$ at the beginning of the subinterval, from Lemma~\ref{lem:cspoint} and from the integrated form of Lemma~\ref{lem:csenergy}(i),
\begin{equation}\label{eq:csstep}
\En(t)\le e^{(\kappa_k+\delta\kappa)(t-t_k)}\En(t_k)+(\varrho_k+\delta\varrho)\,\frac{e^{(\kappa_k+\delta\kappa)(t-t_k)}-1}{\kappa_k+\delta\kappa},
\end{equation}
are all smaller than the provisional numbers, and the conditions of Lemma~\ref{lem:cspoint} on $q_\ell$ and $q_\gamma$ also hold. The upper bounds obtained are as in Table~\ref{tab:csdiff} and Table~\ref{tab:cstime}. We have $\delta\kappa\le3.7\times10^{-4}$, $\varrho_k\le4.3\times10^{-21}$ and $\delta\varrho\le5.6\times10^{-11}$.
\end{enumerate}
\end{lemma}

\begin{table}[t]\centering\small
\caption{Upper bounds obtained for the difference between the true solution and the approximate solution. The column ``$t\le-1$'' gives the coefficients of $z^2$.}\label{tab:csdiff}
\begin{tabular}{@{}lrrr@{}}\toprule
Difference & $t\le-1$ (coefficient of $z^2$) & $t_0\le t\le t_1$ & all of $\cK$\\\midrule
$|w_F|$ & $1.2\times10^{-15}$ & $1.4\times10^{-13}$ & $2.0\times10^{-6}$\\
$|w_p|$ & $2.7\times10^{-14}$ & $2.5\times10^{-12}$ & $6.4\times10^{-5}$\\
$|w_g|\,\vartheta^{-1/2}$ & $2.0\times10^{-15}$ & $2.7\times10^{-13}$ & $5.5\times10^{-5}$\\
$|\ell|\,\vartheta^{-1/2}$ & $2.5\times10^{-15}$ & $3\times10^{-13}$ & $8.4\times10^{-9}$\\
$|\gamma|\,\vartheta^{-1/2}$ & $4.9\times10^{-15}$ & $6\times10^{-13}$ & $3.9\times10^{-6}$\\
$|w_h|\,\vartheta^{-1/2}$ & $1.6\times10^{-17}$ & $4\times10^{-15}$ & $8.1\times10^{-8}$\\
$|w_\nu|\,\vartheta^{-1/2}$ & $1.4\times10^{-15}$ & $2\times10^{-13}$ & $1.6\times10^{-7}$\\
$|w_S|\,\vartheta^{1/2}$ & $7.5\times10^{-18}$ & $2\times10^{-15}$ & $1.3\times10^{-8}$\\
$|w_B|\,\vartheta^{1/2}$ & $1.1\times10^{-17}$ & $3\times10^{-15}$ & $2.9\times10^{-7}$\\\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]\centering\small
\caption{Numbers for the time subintervals of the part $t\ge-1$ (10 of the 180). $\kappa_k$ is the upper bound for the largest eigenvalue of $\cA$, and the upper bound for $\En$ is valid up to the end of the subinterval. The values of $\hat F$ at the center are approximate values given for reference.}\label{tab:cstime}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$k$ & $t_k$ & $\vartheta_b(t_k)$ & $\hat F$ at center & $\kappa_k$ & upper bound for $\En$\\\midrule
0 & $-1.00000$ & 0.4447 & 4.5613 & 25.92 & $5.6\times10^{-20}$\\
20 & $-0.86459$ & 0.3803 & 4.0088 & 28.25 & $2.1\times10^{-18}$\\
40 & $-0.75439$ & 0.3214 & 2.9772 & 32.14 & $5.6\times10^{-17}$\\
60 & $-0.66345$ & 0.2621 & 1.8560 & 37.19 & $1.3\times10^{-15}$\\
80 & $-0.58331$ & 0.1943 & 0.9309 & 37.08 & $2.7\times10^{-14}$\\
100 & $-0.50256$ & 0.1140 & 0.2843 & 28.37 & $3.8\times10^{-13}$\\
120 & $-0.44965$ & 0.0604 & 0.0634 & 24.27 & $1.5\times10^{-12}$\\
140 & $-0.42120$ & 0.0323 & 0.0107 & 23.31 & $2.8\times10^{-12}$\\
160 & $-0.40599$ & 0.0176 & 0.0006 & 23.19 & $3.9\times10^{-12}$\\
179 & $-0.39819$ & 0.0101 & 0.0002 & 23.32 & $4.8\times10^{-12}$\\\bottomrule
\end{tabular}
\end{table}

At $t=-1$ the upper bound for $\En$ is $9\,\En_1\le4.11\times10^{-22}$ on the side $t\le-1$, and $1.88\times10^{-20}$ after the constants and the approximate solution have been switched.

\subsection{Method of computation}\label{subsec:csmethod}
In this subsection we describe the method of computation by which the inequalities of Lemma~\ref{lem:csnum} and Lemma~\ref{lem:csclosed} were checked.

\emph{Representation of functions.} Set $\sigma:=\vartheta^2$ ($\sigma:=\chi^2$ in the part $t\le-1$) and let $0\le\sigma\le\sigma_b$. The nine functions $F,p,g_1,\dots,B_1$, and the functions computed from them in order to bound the residuals, are all represented in the form
\begin{equation}\label{eq:csrep}
f(\tau,\sigma)=\sum_{n=0}^N\tau^n\Bigl\{\sum_{k=0}^Kc_{nk}T_k\Bigl(\frac{2\sigma}{\sigma_b}-1\Bigr)+\epsilon_n(\sigma)\Bigr\}+\tau^{j_0}\epsilon(\tau,\sigma).
\end{equation}
Here $T_k$ are the Chebyshev polynomials, and $c_{nk}$ are numbers of about 32 digits, each a pair of double precision numbers \cite{JMP}. The $\epsilon_n$ are functions of $\sigma$ only and $\epsilon$ is a function of $\tau$ and $\sigma$; of both, only upper bounds for the absolute values are kept in the computation. For $t\le-1$ we take $\tau=z$ and $j_0=2$, and for $t\ge-1$ we take $\tau=(t-t_k)/(t_{k+1}-t_k)$ on each subinterval and $j_0=0$. In each of the operations of addition, multiplication, multiplication by $\sigma$ and differentiation, the truncated terms and rounding errors are added to the upper bounds for $\epsilon_n$ and $\epsilon$. Differentiation with respect to $\sigma$ is applied only to polynomials, namely to those of the approximate solution and to their $\sigma$-derivatives. The rounding errors in the coefficients of such a derivative are themselves the coefficients of a polynomial of the same degree, so that their effect on the next derivative is bounded by means of $|T_k'|\le k^2$ on $[-1,1]$. For the differences between $v_0$, $v_1$ and their polynomials, upper bounds for the derivatives are computed separately (see the table below). Differentiation with respect to $\tau$ is applied only to functions with $\epsilon=0$; the terms $\tau^n\epsilon_n(\sigma)$ can be differentiated with respect to $\tau$, because $\epsilon_n$ does not depend on $\tau$. We have $|T_k|\le1$, and $|\tau|\le\bar\tau$ with $\bar\tau=3$ for $t\le-1$ and $\bar\tau=1$ for $t\ge-1$. Hence $|f|$ is at most $\sum_n\bar\tau^n\bigl(\sum_k|c_{nk}|+\sup|\epsilon_n|\bigr)+\bar\tau^{j_0}\sup|\epsilon|$. For $1/X$ we construct an approximate reciprocal polynomial $q$, find an upper bound for $|Xq-1|$, and bound the error by means of
\[
\frac1X-q=-\frac{q\,(Xq-1)}{1+(Xq-1)}.
\]
For $t\le-1$ this error is also written in the form \eqref{eq:csrep}, as follows. It is the sum of $-q\,(Xq-1)$, for which we use the representation of $Xq-1$, and of $q\,(Xq-1)^2/(1+(Xq-1))$. The functions $X$ and $q$ are polynomials in $z$ whose coefficients depend on $\sigma$, and the upper bounds described above, being sums of absolute values, hold for all complex $z$ with $|z|\le3$. Let $\beta$ be the upper bound for $|Xq-1|$ (it is checked that $\beta<10^{-3}$). For $|z|\le3$ the function $(Xq-1)^2/(1+(Xq-1))$ is holomorphic in $z$, and its absolute value is at most $2\beta^2$. By Cauchy's estimates, the coefficients of $z^0$ and $z^1$ of this function are at most $2\beta^2$ and $\frac23\beta^2$ in absolute value, and, by the maximum principle, the remaining part is $z^2$ times a function whose absolute value is at most $\frac23\beta^2$. (The program uses upper bounds at least as large as these.)
The expressions obtained by setting $W=0$ in \eqref{eq:csr} and \eqref{eq:csDW}, and the $\zeta_*$ of \eqref{eq:cszeta}, are computed by this method after the powers of $\vartheta$ at the center have been factored out in the formulas, which yields the upper bounds for the residuals. For $t\le-1$, since $v_0$ and $v_1$ are true solutions, the coefficients of $z^0$ and $z^1$ in the residual vanish identically. Therefore in the computation we use only the terms of order $z^2$ and higher and find an upper bound for the value divided by $z^2$.

\emph{Computation enclosing $v_0$, $v_1$ and $\lambda_1$.} The functions $v_0$ and $v_1$ are represented by polynomials of degree 110 together with upper bounds for the difference $E$ from them. First, the method of Section~\ref{subsec:choice} is used with about 100 digits, and it is checked that there is a solution for which $H(0)$ and $H(\Ys)$ lie within $10^{-55}$ of the two numbers given in Section~\ref{subsec:choice}, and that this range is contained in the range of $10^{-36}$ used in Check~6 of Appendix~\ref{app:computer}. The self-similar solution $(H,V)$ chosen in Section~\ref{subsec:choice} lies in this range of $10^{-55}$. The computation below is carried out for all solutions in this range, so its results apply to $(H,V)$. We obtain $(H,V)$ and $(\omega_1,u_1)$ by joining power series around the center, the sonic point and other points (computed with about 100 digits, with upper bounds for the remainders). From the change of sign of the expression for the condition that the solution regular at the center and the solution regular at the sonic point be linearly dependent at the junction, $\lambda_1$ is enclosed as
\[
|\lambda_1-5.6211050976542951116164016717212014003036731372562|\le3\times10^{-50}
\]
(that there is only one $\lambda$ giving a growing mode near this value follows from Proposition~\ref{prop:spectrum}). We cover $0\le y\le14.6$ by 111 disks, and on each disk we assemble \eqref{eq:csv0} by computing products, reciprocals, square roots and cube roots of series, and find upper bounds for the difference $E$ from the polynomial and for its derivatives. With $\theta:=2\sigma\pa_\sigma$, the following upper bounds hold for all nine functions on $0\le\sigma\le\chi_b^2$.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
& $|E|$ & $|\theta E|$ & $|\theta^2E|$ & $|\pa_\sigma E|$\\\midrule
$v_0$ & $1.4\times10^{-29}$ & $6.2\times10^{-26}$ & $3.2\times10^{-22}$ & $1.6\times10^{-25}$\\
$v_1$ & $2.8\times10^{-28}$ & $1.5\times10^{-24}$ & $8.2\times10^{-21}$ & $3.7\times10^{-24}$\\\bottomrule
\end{tabular}
\end{center}
Each number in this table is the largest of the upper bounds for the nine functions. In the computation, the upper bounds for each function are used as the upper bounds for its $\epsilon_0$, $\epsilon_1$ of \eqref{eq:csrep} and for their derivatives. At the end $y=14.66\ldots$ of the last disk we have $\chi_0(y)\ge0.446$.

\emph{The largest eigenvalue of $\cA$.} For $t\le-1$ we divide $[-3,0]\times[0,\chi_b]$ into $80\times312$ small rectangles, and for $t\ge-1$ each subinterval into $2\times160$ small rectangles (for $t\le-1$ the division is made finer near $\chi_b$, where $m$ becomes small). On each rectangle the entries of $\cA$ are enclosed by Taylor models of degree 3 (Section~\ref{subsec:arith}) in two variables representing the offsets from the center of the rectangle. That the largest eigenvalue of the matrix $\cA_0$ formed by the constant terms of these Taylor models is at most $l$ is checked by verifying that the Cholesky factorization of $(l-10^{-7})I-\cA_0$, with rounding taken into account, runs to completion (the effect of rounding errors is smaller than $10^{-7}$). The norm of the remainder $\cA-\cA_0$ is at most the norm of the symmetric matrix $\cR$ of upper bounds for the absolute values of its entries. Taking a vector $w$ with positive components, we have $\|\cR\|\le\max_i(\cR w)_i/w_i$. The ranges of $\hat X$, $\hat G$, the upper bounds of Table~\ref{tab:cssize}, the upper bounds for the coefficients of the linear terms of $r_S,r_B$, and \eqref{eq:csspeed} are also obtained on the same rectangles.

\emph{The sign of $F$, and the polygonal lines.} The quantities in Lemma~\ref{lem:csnum}(ii) are bounded on the same $80\times312$ rectangles ($z=-2.85$ is an end point of the division in $z$). For Lemma~\ref{lem:csnum}(iii), an approximate value of the zero of $\hat F(-1,\cdot)$ is found by bisection, and $\vartheta_\infty^\pm$ are the points at distance $10^{-6}$ on its two sides. The values of $\hat F$ at these two points are computed with bounds for the rounding errors. The upper bound for $\hat g/\vartheta$ is found by dividing $[0,\vartheta_b(-1)]$ into 400 intervals, and $\hat p$ and $\hat g$ are enclosed on the whole of $[\vartheta_\infty^-,\vartheta_\infty^+]$. For Lemma~\ref{lem:csnum}(v), each subinterval $[t_k,t_{k+1}]$ is divided into 64 equal parts, and during each part $\rho_1$ and $\rho_2$ move inward with constant speeds. To determine the speed, we take the rectangle formed by this part of the time interval and by the range of $\vartheta$ through which a point passes that starts at the current position and moves inward with speed $1.2$. The speed of $\rho_1$ is $1+10^{-6}$ times an upper bound for $\hat X^2$ on this rectangle, and the speed of $\rho_2$ is $1-10^{-6}$ times a lower bound. It is checked that both speeds are smaller than $1.2$, so that the lines stay in these rectangles. Since $\vartheta_b$ is linear on each subinterval, the lower bound for $\vartheta_b-\rho_2$ is obtained from the values at the ends of the parts.

\emph{Differences of the approximate solutions at the junctions.} If $P$ is a polynomial of degree at most $K$, then
\[
\max_{[-1,1]}|P|\le\sqrt2\,\max_{0\le j\le2K}\Bigl|P\Bigl(\cos\frac{j\pi}{2K}\Bigr)\Bigr|.
\]
Indeed, let $M$ be the maximum of the absolute value of $\varphi(\theta):=P(\cos\theta)$, attained with $|\varphi(\theta_0)|=M$. By the Bernstein--Szeg\H{o} inequality $\varphi'^2+K^2\varphi^2\le K^2M^2$ we have $|\varphi(\theta)|\ge M\cos\frac\pi4$ for $|\theta-\theta_0|\le\frac\pi{4K}$, and this range contains a node $\frac{j\pi}{2K}$. Using this, we bound the maximum of the difference of two polynomials from the values at the nodes. At $t=-1$, the upper bounds for the differences between $v_0$, $v_1$ and their polynomials are added to this.

\emph{Computation showing that the resulting upper bounds are smaller than the provisional bounds.} The computation for Lemma~\ref{lem:csclosed} is carried out in double precision. Apart from the following five places, it involves only sums, products, quotients, powers, square roots and exponentials of positive numbers. Differences are formed in the value of the weight $m$ at the outer end, in $0.44945-\chi_b$ (which appears in the bound for $|m'|/m$), in the denominator $2\lambda_1-\kappa-\delta\kappa$ of \eqref{eq:csclose}, in the numerator $e^{(\kappa_k+\delta\kappa)(t_{k+1}-t_k)}-1$ in \eqref{eq:csstep}, and in the value $\vartheta_b(T_+)$. These differences are all larger than $0.004$, so that the relative rounding errors grow there by a factor of at most about $200$. Rounding is covered by multiplying the upper bounds at each stage of the computation by $1+10^{-9}$ or a larger number, and, where lower bounds are needed, the following values by numbers slightly smaller than $1$: the values of $m$ by $1-10^{-9}$, $2\lambda_1$ by $1-10^{-15}$, $\vartheta_b(T_+)$ by $1-10^{-7}$, and $\chi_b$ and the values of $\vartheta_b$ at the ends of the other subintervals by $1-10^{-8}$. (The lower bound $X_-$ in \eqref{eq:cshat} already contains the factor $1-10^{-4}$; in the computation for the places where the approximate solution is switched, the factor $1-10^{-3}$ is used instead.) The provisional numbers $q_F,\dots,q_B$ are chosen by repeatedly resetting them to 1.5 times the $A_F,\dots,A_B$ obtained. As starting values we take the same number for all nine: $10^{-15}$ for $t\le-1$, $10^{-9}$ on the first subinterval for $t\ge-1$, and on each later subinterval three times the largest bound obtained so far. For $t\ge-1$ the provisional numbers are never taken smaller than $1.01$ times the bounds of the difference at the initial time of the subinterval. The iteration stops when all nine bounds obtained are smaller than the provisional numbers. The numbers in Table~\ref{tab:csdiff} and Table~\ref{tab:cstime} are obtained with this choice.

\emph{Premises, and how the programs were run.} The premises of the computation are the four items described in Section~\ref{subsec:arith}. Premise (3) concerns powers, the exponential function, and logarithms. In \texttt{layB.py} we assumed that the relative error of the exponential function is at most $10^{-15}$, and multiplied the lower and the upper ends of the intervals by $1-10^{-14}$ and $1+10^{-14}$, respectively. In the other programs, the bounds into which these values enter contain a factor which differs from $1$ by at least $10^{-12}$ in the safe direction, or a still larger margin, and we assumed that this covers the relative errors of these functions. The C++ programs were run separately with the two kinds of compiler mentioned there, and the Python programs were run each time with the tables obtained in that run. We checked that all tests are passed in both cases and that the tables of output numbers are completely identical for the two.

The individual statements correspond to the programs as follows. The programs are in the folder \texttt{comparison\_solution}, and their outputs are in its subfolders \texttt{output\_gxx} and \texttt{output\_clang}. We refer to an output by the number with which its file name begins.
\begin{itemize}[nosep]
\item The computation enclosing $v_0$, $v_1$ and $\lambda_1$: \texttt{encA.cpp}, output 05.
\item Lemma~\ref{lem:csnum}(i), (ii): \texttt{resA.cpp} and \texttt{kapA.cpp}, outputs 06 and 07. The upper bounds for $|\hat F|,\dots,|\hat B|/\vartheta$ in the column ``$t\le-1$'' of Table~\ref{tab:cssize} are not printed in these outputs. They follow from the numbers in the second line of the file \texttt{kapA.txt}, which \texttt{kapA.cpp} writes to the same subfolders. This line contains 24 numbers, in the order of the names \texttt{HN} in \texttt{gen\_sys.py}; the nine used here are \texttt{F0}, \texttt{p0}, \texttt{g0}, \texttt{C0}, \texttt{k0}, \texttt{h0}, \texttt{n0}, \texttt{S0}, \texttt{B0}.
\item Lemma~\ref{lem:csnum}(iii)--(v): \texttt{chkB.cpp}, output 09 (the bounds over all subintervals are collected in output 10; there the bounds for the residuals are rounded up to one digit, and the two-digit bounds in the column ``$t\ge-1$'' of Table~\ref{tab:csres} follow from the numbers for the subintervals in the file \texttt{chkB.txt}, which \texttt{chkB.cpp} writes to the same subfolders).
\item Lemma~\ref{lem:csclosed}: \texttt{final.py}, output 10. This program reads the numbers obtained by the programs above. It also tests those inequalities of Lemma~\ref{lem:csnum} that compare numbers obtained by different programs, such as the comparison of the largest eigenvalue with $2\lambda_1$.
\item Lemma~\ref{lem:cspastnum} below: \texttt{layA.cpp} and \texttt{layB.py}, outputs 13 and 14.
\end{itemize}
The expressions stated to be identities were checked by symbolic computation (output 01). The programs are \texttt{symE.py} (the computations of Lemma~\ref{lem:cseq}(i)), \texttt{symC.py} (those of Lemma~\ref{lem:cseq}(ii)), \texttt{symR.py} (those of Lemma~\ref{lem:cseq}(iii), (iv) and, in the proof of Lemma~\ref{lem:csext}, the rewriting of $eB-cB$ and $\frac13eS+cS$ for the equations on $\R^5$ and the form of the monomials of $P_j,P'_j$) and \texttt{cons.py} (the expressions of \eqref{eq:cszeta} in terms of functions smooth at the center). The program \texttt{chkF.py} checks in the same way that the expressions for $\cF_i(W)$, $r_S$ and $r_B$ used in the computation, including the terms of second and higher order, agree identically with those obtained directly from \eqref{eq:csE}. The coefficients $\cM_{ij}$ of the linear terms are computed from these expressions by symbolic differentiation (\texttt{gen\_sys.py}); they were also compared, at random rational values chosen so that the approximate solution satisfies \eqref{eq:csE}, with a matrix written separately. The terms of second and higher order in Section~\ref{subsec:cssecond} are expanded by \texttt{nonlin.py}.

The classification of monomials in the proof of Lemma~\ref{lem:csext} was also checked by a program for all monomials of $P_j$ and $P'_j$ with $0\le j\le4$ (561 of them), but the proof rests on the counting of degrees described in the text. The proofs of the existence of the self-similar solution (Proposition~\ref{I:prop:profile}) and of Lemma~\ref{lem:smallamp} also use the computations of Appendix~\ref{I:app:computer}.

\emph{Checks by other methods.} Although this is not used in the proof, in order to find typographical errors in the formulas and programs, we computed the right-hand side of \eqref{eq:csDW}, the residuals, the largest eigenvalue of $\cA$ and the growth of the difference as values at selected points by methods different from the above computation, and checked that they agree with the formulas and upper bounds written above (outputs 01, 11 and 12). Furthermore, a check by separately written programs is described in Appendix~\ref{app:check}.

\subsection{Proof of Proposition~\ref{prop:confscri}}\label{subsec:csproof}
In this subsection we combine the results obtained so far and prove Proposition~\ref{prop:confscri}. In Steps~1 through 3 we continue the solution in the part $t\le-1$ up to $t=-1$, comparing it with the approximate solution, and prove (i). In Step~4 we construct the solution in the part $t\ge-1$ and prove (ii). In Steps~5 through 8 we examine the null geodesic $\vartheta_\Scri$, the sign of $F$ on it and inside it, and the derivatives of $F$ at $i^+$, and prove (iii) and (iv).
\begin{proof}
\emph{Step 1: the difference as $z\to0$.} Let $\chi_0(y)$ be the $\chi$ of the self-similar solution. From the computation enclosing $v_0$ in Section~\ref{subsec:csmethod} we have $\chi_0(15)>0.445$. We use Lemma~\ref{lem:smallamp} with $\sigma=-1$ and $Y'=15$. The $O(z^2)$ terms of \eqref{II:eq:Uexp} remain $O(z^2)$ after any number of differentiations by $z\pa_z$ and $\pa_{\by}$ (for $V$, as the vector field $V\by/|\by|$). The function $\chi^2/y^2$ is positive and is determined by $H$ and $\Gamma$; as a function of $z$ and $y^2$ it is smooth for $z\ne0$ and has an expansion of the same form as \eqref{II:eq:Uexp}. Hence, for small $|z|$, the map $(z,y)\mapsto(z,\chi)$ is, for $z\ne0$, a change of coordinates that is smooth including the center, its inverse has an expansion of the same form, and $\{0\le\chi\le\chi_b\}$ is contained in $\{y<15\}$. Therefore the expansion \eqref{eq:csUexp} with $\chi$ held fixed holds, and the $O(z^2)$ terms, for the nine functions of \eqref{eq:cssmooth}, remain $O(z^2)$ after any number of differentiations by $z\pa_z$ and with respect to $\chi^2$. Since $\hat U$ is of the same form $v_0+zv_1+O(z^2)$, for some constant $C$ and small $|z|$ we have
\begin{equation}\label{eq:cssmallz}
|\check W_1|,|\check W_2|,|\check W_3|\le Cz^2\chi,\qquad|\check W_i|\le Cz^2\ \ (4\le i\le11),\qquad\En\le Cz^2
\end{equation}
and $w_h,w_\nu,w_S$ are at most $Cz^2\chi^2$, $\ell$ is also at most $Cz^2\chi^2$, and $\gamma$ and $w_B$ are at most $Cz^2\chi$. The size of $C$ need not be known.

\emph{Step 2: $t\le-1$.} Let $U$ be determined by $\cU[z_-]$ where $|z|$ is small, and continue it in the direction of increasing time, as a solution of \eqref{eq:csE} smooth at the center, on $\{0\le\vartheta\le-\chi_bt\}$. By Lemma~\ref{lem:cseq}(i), (ii), \eqref{eq:csC} also holds. As long as $|\ell|\le10^{-4}$, the speed $\chi_b$ at which the outer end $\vartheta=-\chi_bt$ moves exceeds $X^2/\sqrt3$ by at least $0.16$, by Lemma~\ref{lem:csnum}(i).

Let the provisional numbers $q_F,\dots,q_B$, and $\kappa$, $\delta\kappa$, $\varrho_1$, $\delta\varrho$, be those of Lemma~\ref{lem:csclosed}(i). As in Section~\ref{subsec:cssecond}, the provisional bounds are taken in a form proportional to $z^2$.

First consider the region where $|z|$ is small. Since the $C$ of \eqref{eq:cssmallz} may be larger than $q_F,\dots,q_B$, the provisional bounds cannot yet be used. However, by \eqref{eq:cssmallz}, among the terms of second and higher order, those not containing $v_S$, $v_B$ are at most a constant multiple of $z^4$, and those containing one $v_S$ or $v_B$ are at most a constant multiple of $z^2(|\check v_S|+|\check v_B|)$. The difference between $X^2$ and $\hat X^2$ in $\cA$ is also at most a constant multiple of $z^2$. Hence, if $z_1>0$ is taken small, then for $|z|\le z_1$ what these add to the right-hand side of Lemma~\ref{lem:csenergy}(ii) is at most $\delta\kappa\,\En+\delta\varrho\,z^2$, and
\begin{equation}\label{eq:csodeA}
\frac{d\En}{ds}\le(\kappa+\delta\kappa)\En+(\varrho_1+\delta\varrho)z^2
\end{equation}
holds. Since $z^2=9e^{2\lambda_1s}$, integrating from $s_1$ to $s$ gives
\[
\En(s)\le e^{(\kappa+\delta\kappa)(s-s_1)}\En(s_1)+\frac{\varrho_1+\delta\varrho}{2\lambda_1-\kappa-\delta\kappa}\,z(s)^2.
\]
Since $\En(s_1)\le9Ce^{2\lambda_1s_1}$ and $\kappa+\delta\kappa<2\lambda_1$, the first term tends to 0 as $s_1\to-\infty$, and \eqref{eq:csclose} gives $\En(s)\le\En_1z(s)^2$. If $z_1$ is small, the difference is small, so for $|z|\le z_1$ the assumption of Lemma~\ref{lem:cspoint} (\eqref{eq:csassume} with $q_F,\dots,q_h$ each replaced by nine times itself) and the upper bounds for the terms of second and higher order of $r_S$, $r_B$ also hold. Therefore, by Lemma~\ref{lem:cspoint} and Lemma~\ref{lem:csclosed}(i), the pointwise values of the difference are bounded by $A_Fz^2,\dots,A_Bz^2\chi^{-1/2}$, which are smaller than the provisional bounds. That is, for $|z|\le z_1$ the provisional bounds hold with the strict inequality $<$.

Next, let $s_*$ be the largest number such that $z(s_*)\ge-3$ and such that for $s<s_*$ the solution exists and the provisional bounds hold with the strict inequality $<$. For $s<s_*$ the terms of second and higher order are bounded from the provisional bounds as in Lemma~\ref{lem:csclosed}(i), so \eqref{eq:csodeA} holds, and the same integration as above gives $\En\le\En_1z^2$. By Lemma~\ref{lem:cspoint} and Lemma~\ref{lem:csclosed}(i), the pointwise values of the difference are bounded by $A_Fz^2,\dots,A_Bz^2\chi^{-1/2}$, which are smaller than the provisional bounds. Consequently \eqref{eq:csapriori} holds for $s<s_*$ with a uniform constant (since $D\hat S$, $D\hat B$ are bounded and $\En$ bounds the square integrals of $v_S$, $v_B$, the square integrals of $DS=D\hat S+v_S$, $DB=D\hat B+v_B$ are bounded). By Lemma~\ref{lem:csext}(ii) the solution extends beyond $s=s_*$, and there too the provisional bounds hold with the strict inequality $<$. If $z(s_*)>-3$, this contradicts the choice of $s_*$. Hence $z(s_*)=-3$; that is, the solution extends up to $t=-1$ (and slightly beyond), and on the whole of $-3\le z<0$ we have $\En\le\En_1z^2$ and the upper bounds of Table~\ref{tab:csdiff}.

\emph{Step 3: the sign of $F$ for $t<-1$, and (i).} At $t=-1$ we compare $U$ with the approximate solution for $t\ge-1$. The column ``$t\le-1$'' of Table~\ref{tab:csdiff}, multiplied by $z^2=9$, and the difference between the two approximate solutions at $t=-1$ (Lemma~\ref{lem:csnum}(iv)) give $|w_F|\le1.1\times10^{-14}$, $|w_p|\le2.6\times10^{-13}$ and $|w_g|\le1.9\times10^{-14}$. By Lemma~\ref{lem:csnum}(iii), $eF=g<0$ on $0.1\le\vartheta\le\vartheta_b(-1)$. Moreover, by the first formula of \eqref{eq:cszeta} and $|\zeta_F|\le1.4\times10^{-22}$, $\hat F$ is strictly decreasing in $\vartheta$. Consequently $F(-1,\cdot)$ is positive on $0\le\vartheta\le0.1$, is strictly decreasing on $0.1\le\vartheta\le\vartheta_b(-1)$, vanishes only at a point $\vartheta_\infty$ with $\vartheta_\infty^-<\vartheta_\infty<\vartheta_\infty^+$, and is positive for $\vartheta<\vartheta_\infty$.

For $t\le-1$, denote by $\chi=\chi_{\mathrm s}(s)$ ($s\le0$) the ingoing sound characteristic ($d\vartheta/dt=-X^2/\sqrt3$) arriving at $(-1,\vartheta_\infty)$, traced into the past, and set $\mathcal J:=\{s\le0,\ 0\le\chi\le\chi_{\mathrm s}(s)\}$. We show that $F>0$ on $\mathcal J$ except at the end point $(-1,\vartheta_\infty)$. Along an ingoing sound characteristic $d\chi/ds=\chi-X^2/\sqrt3$, and by Lemma~\ref{lem:csnum}(ii) and $|\ell|\le10^{-4}$ this is larger than $0.149$ for $\chi\ge0.43$ (it is in fact larger than $0.168$, but $0.149$ is enough below). Hence, as we go into the past, $\chi_{\mathrm s}$ decreases at a rate larger than $0.149$ with respect to $s$ as long as it is at least $0.43$, and once it has become smaller than $0.43$ it does not exceed $0.43$. In particular, for $z\ge-2.85$, that is, $s\le\lambda_1^{-1}\log0.95$, we have $\chi_{\mathrm s}<0.4435$. Therefore, at the points of $\mathcal J$ with $z\ge-2.85$ and at those with $\chi\le0.43$, we have $F>0$ by Lemma~\ref{lem:csnum}(ii) and the upper bound for $|w_F|$ in Table~\ref{tab:csdiff}. At the points of $\mathcal J$ on $t=-1$ with $\vartheta<\vartheta_\infty$, we have $F>0$ as shown above. The remaining points are those with $-3<z<-2.85$ and $\chi>0.43$. We follow into the future the ingoing sound characteristic through such a point. Since $\chi$ increases, $\chi>0.43$ until it arrives at $t=-1$. Sound characteristics do not cross each other, so the point $(-1,\vartheta')$ of arrival satisfies $\vartheta'\le\vartheta_\infty$. Along this characteristic the derivative with respect to $t$ of $e^sF$, the value of $f$ before the division, is $e^{2s}(p-g/\sqrt3)$, which is negative by Lemma~\ref{lem:csnum}(ii) and Table~\ref{tab:csdiff}. Since $e^s=1$ at $t=-1$, the value of $e^sF$ at the original point is larger than $F(-1,\vartheta')\ge0$, and hence $F>0$ there.

By Lemma~\ref{lem:cseq}(iii), where $F>0$ in $\mathcal J$, $((e^sF)^{-2}\gcf,-dt)$ is a spherically symmetric solution of \eqref{eq:EE}, and where $|z|$ is small it coincides with $\cU[z_-]$. Since the outer end of $\mathcal J$ is a sound characteristic, the solution at a point of $\mathcal J$ is uniquely determined by its values where $|z|$ is small. Hence, where $F>0$ in $\mathcal J$, $((e^sF)^{-2}\gcf,-dt)$ is $\cU[z_-]$. That is, $\cU[z_-]$ extends up to the part $\vartheta<\vartheta_\infty$ of the hypersurface $t=-1$, and the $U$ there extends beyond $\vartheta_\infty$ to the whole range $\vartheta\le\vartheta_b(-1)$ as a collection of functions that is smooth at the center. This proves (i).

\emph{Step 4: (ii).} At $t=-1$ we switch the approximate solution and the constants of $\En$ to those for $t\ge-1$. Since \eqref{eq:csC} holds at $t=-1$, it holds as long as the solution exists, by Lemma~\ref{lem:cseq}(ii). On $\cK$, starting from $t=-1$, we proceed subinterval by subinterval as in Step~2. At the beginning of each subinterval the difference satisfies the provisional bounds with the strict inequality $<$. By \eqref{eq:csspeed} and $|\ell|\le10^{-4}$ we have $-\vartheta_b'\ge X^2/\sqrt3+C^{-1}$ at $\vartheta=\vartheta_b$, so as long as the provisional bounds hold, \eqref{eq:csstep} holds by Lemma~\ref{lem:csenergy}(i), and by Lemma~\ref{lem:csclosed}(ii) the difference is bounded by $A_F,\dots,A_B$, which are smaller than the provisional bounds. Therefore, by Lemma~\ref{lem:csext}(ii), the solution extends to the end of the subinterval and beyond. In this way we obtain a solution smooth at the center up to $T_+$, and the upper bounds of Table~\ref{tab:csdiff} and Table~\ref{tab:cstime} hold. Uniqueness follows from Lemma~\ref{lem:csext}(i). The lower bounds for $X$, $G$ follow from Table~\ref{tab:cssize} and Table~\ref{tab:csdiff}.

\emph{Step 5: (iii).} Since $|\ell|\le8.4\times10^{-9}$ on all of $\cK$, the ratio of $X^2$ to $\hat X^2$ lies between $1-10^{-7}$ and $1+10^{-7}$. We have $\rho_1(-1)<\vartheta_\infty<\rho_2(-1)$. Suppose that the null geodesic $\vartheta_\Scri$ reached $\rho_1$ (with $\rho_1>0$) or $\rho_2$ (with $\rho_2>0$). By Lemma~\ref{lem:csnum}(v), the speed $X^2$ of the null geodesic there is strictly smaller than the speed at which $\rho_1$ moves in the former case, and strictly larger than the speed at which $\rho_2$ moves in the latter case. Hence the null geodesic stays in $\rho_1<\vartheta_\Scri<\rho_2$ until it arrives at the center, and lies in $\cK$. The time $T_*$ at which the null geodesic arrives at the center lies between the time at which $\rho_1$ becomes 0 and the time at which $\rho_2$ becomes 0.

\emph{Step 6: on the null geodesic.} At $\vartheta_\Scri(-1)=\vartheta_\infty$ we have $F=0$, so $p^2=g^2$ by the last equation of \eqref{eq:csC}. By Lemma~\ref{lem:csnum}(iii), $p$ and $g$ are both negative, so $p=g$. By the lower-sign formulas of \eqref{eq:csray}, along the null geodesic $(F,p-g)$ satisfies the linear homogeneous system of ordinary differential equations with continuous coefficients
\[
L_-F=p-g,\qquad L_-(p-g)=-2h(p-g)+\bigl(k+h^2+\tfrac43F^2-2F\nu+\tfrac43S-2B\bigr)F.
\]
For a solution smooth at the center the coefficients are bounded on $\cK$, so $F=0$ and $p=g$ identically on the null geodesic. Furthermore, by Lemma~\ref{lem:cseq}(iv), $L_-(g/x)=2h\,g/x$ along the null geodesic, and since $h$ is bounded, $g/x$ remains between two negative constants. In particular $g<0$ for $t<T_*$.

\emph{Step 7: $F>0$ inside the null geodesic.} Let $T'<T_*$. Since $F=0$ and $eF=g<0$ on the null geodesic, there is a number $\eps>0$ such that $F>0$ for $-1\le t\le T'$, $\vartheta_\Scri(t)-\eps\le\vartheta<\vartheta_\Scri(t)$. Suppose that the set of points with $-1\le t\le T'$, $0\le\vartheta\le\vartheta_\Scri(t)-\eps$ at which $F\le0$ is not empty, and let $(t_1,\vartheta_1)$ be one of its points of earliest time. By (i) we have $t_1>-1$, and since $F>0$ inside the null geodesic for $t<t_1$, we have $F(t_1,\cdot)\ge0=F(t_1,\vartheta_1)$. Hence at $(t_1,\vartheta_1)$ we have $\pa_\vartheta F=0$, that is, $g=0$ (also when $\vartheta_1=0$, $g=0$ by smoothness at the center), and from $F=0$ and the last equation of \eqref{eq:csC} we get $p=0$. If $\vartheta_1>0$, we go into the past along the $L_+$ curve ($d\vartheta/dt=X^2$) through $(t_1,\vartheta_1)$. The pair $(F,p+g)$ satisfies the linear homogeneous system of ordinary differential equations given by the upper signs of \eqref{eq:csray} and vanishes at $(t_1,\vartheta_1)$, so $F=0$ on this curve. Toward the past $\vartheta$ decreases and $\vartheta_\Scri$ increases, so the curve lies inside the null geodesic, contradicting $F>0$ for $t<t_1$. If $\vartheta_1=0$, we go into the past along the $L_-$ curve ($d\vartheta/dt=-X^2$) arriving at $(t_1,0)$. The pair $(F,p-g)$ satisfies the linear homogeneous system of ordinary differential equations written in Step~6, given by the lower signs of \eqref{eq:csray}, and vanishes at $(t_1,0)$, so $F=0$ on this curve too. Since $t_1<T_*$, this curve lies inside the null geodesic $\vartheta_\Scri$, again contradicting $F>0$ for $t<t_1$. As $T'<T_*$ is arbitrary, $F>0$ on $\cK_0$. A sound characteristic traced into the past from a point of $\cK_0$ stays inside the null geodesic $\vartheta_\Scri$ and arrives at the part $\vartheta<\vartheta_\infty$ of the hypersurface $t=-1$. Hence, by Lemma~\ref{lem:cseq}(iii) and the same uniqueness as in Step~3, $(F^{-2}\gcf,-dt)$ is $\cU[z_-]$ on $\cK_0$.

\emph{Step 8: $i^+$.} Since $F$ is continuous, the values on the null geodesic give $F(T_*,0)=0$. By smoothness at the center $g(T_*,0)=0$, and by the last equation of \eqref{eq:csC} $p(T_*,0)=0$. Hence $DF=p$ and $eF=g$ vanish at $i^+$. At the center $X=G=1$ and $h=\nu=S=0$, and $cg=\frac GX\cdot\frac g\vartheta\to g_1$, so at $i^+$ it follows from \eqref{eq:csE} and \eqref{eq:csC} that
\[
D^2F=Dp=-g_1,\qquad e^2F=eg=g_1,\qquad D(eF)=Dg=FB=0.
\]
The value $g_1(T_*,0)$ equals the limit of $g/x$ along the null geodesic, and is negative by Step~6. This proves (iii) and (iv).
\end{proof}

By \eqref{II:eq:Ushift}, every $\cU[a]$ with $a<0$ is obtained by rescaling the spacetime of $\cU[z_-]$. Therefore Proposition~\ref{prop:confscri} holds for $\cU[a]$ for all $a<0$, with the coordinates $(t,\vartheta)$ multiplied by constants.

\subsection{Extension beyond future null infinity in the part $t\le-1$}\label{subsec:cspast}
For the part $t\ge-1$, Proposition~\ref{prop:confscri} states the extension beyond future null infinity and $i^+$. For the part $t\le-1$, in its proof we treated only the region where $\chi=\vartheta/(-t)\le\chi_b$. Future null infinity, that is, the set where $F=0$, is at $\chi=0.4443\ldots$ at $t=-1$, but it approaches $\chi=0.4500\ldots$ as $t\to-\infty$, so that it is not contained in that region when $-t$ is large. In this subsection we state that on all of $t\le-1$ the solution extends smoothly beyond future null infinity (Proposition~\ref{prop:confscripast}). The proof is given in Section~\ref{subsec:cspastproof}. We do not construct a new approximate solution, but use that of Section~\ref{subsec:csapprox} also outside $\chi_b$, with $v_0$ and $v_1$ replaced by the polynomials that approximate them (Section~\ref{subsec:csmethod}).

We use the coordinates $s=-\log(-t)$, $\chi=\vartheta/(-t)$, $z=-3e^{\lambda_1s}$ of Section~\ref{subsec:csapprox}. The region $t\le-1$ corresponds to $s\le0$, $-3\le z<0$. We use the quantities obtained by dividing $F,h,\nu$ by $e^s$ and $p,g,S,B$ by $e^{2s}$, and denote the divided quantities by the same letters. $\pa_s$ is the derivative with $\chi$ held fixed ($\pa_s=\lambda_1z\pa_z$). With $D_0:=\pa_s+\chi\pa_\chi$, by \eqref{eq:csDss} the $D$ of \eqref{eq:csE} acts as $1+D_0$ on $F,h,\nu$, as $2+D_0$ on $p,g,S,B$, and as $D_0$ on $X,G$. We have $x=\chi X$, $c=G/x$, $k=(G^2-1)/x^2$. Set $\chi_c:=0.452$.

\begin{proposition}[computer-assisted]\label{prop:confscripast}
For the solution $U$ of Step~2 of Section~\ref{subsec:csproof} on $t\le-1$, $0\le\chi\le\chi_b$, the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $U$ extends to a solution, smooth at the center and satisfying \eqref{eq:csE} and \eqref{eq:csC}, on all of $t\le-1$, $0\le\vartheta\le-\chi_ct$, that is, on all of $-3\le z<0$, $0\le\chi\le\chi_c$. The extension is unique. There $X\ge0.58$ and $G\ge0.11$, and for $0.43\le\chi\le\chi_c$ we have $p\le-2.21$ and $g\le-2.23$.
\item (Uniformity as $t\to-\infty$.) The self-similar solution $v_0$ of \eqref{eq:csUexp} also extends to a solution of \eqref{eq:csE} and \eqref{eq:csC} on all of $0\le\chi\le\chi_c$ that is smooth at the center and independent of $s$, and it satisfies the inequalities of (i). Writing the nine functions $F,p,g_1,X_2,\dots,B_1$ of \eqref{eq:cssmooth} (with $\chi$ read for $\vartheta$) as $u_i(z,\chi^2)$ for $U$ and as $v_{0,i}(\chi^2)$ for $v_0$, for all integers $a,b\ge0$ there is a constant $C_{ab}$ such that on all of $-3\le z<0$, $0\le\chi\le\chi_c$
\[
\bigl|(z\pa_z)^a\pa_{\chi^2}^b\bigl(u_i(z,\chi^2)-v_{0,i}(\chi^2)\bigr)\bigr|\le C_{ab}\,|z|\qquad(1\le i\le9).
\]
In particular, if the value of $U$ at $z=0$ is defined to be $v_0$, then on $-3\le z\le0$, $0\le\chi\le\chi_c$ all derivatives of $U$ by $z\pa_z$ and $\pa_\chi$, of any order, are continuous and bounded.
\item For every $z$ with $-3\le z\le0$, $F(z,\cdot)$ has exactly one zero $\chi_\Scri(z)$ in $0\le\chi\le\chi_c$. We have $0.444<\chi_\Scri(z)<0.4502$ and $0.45001<\chi_\Scri(0)<0.45002$. Moreover, $F>0$ for $\chi<\chi_\Scri(z)$, $F<0$ for $\chi_\Scri(z)<\chi\le\chi_c$, and $p=g\le-2.23$ at $\chi=\chi_\Scri(z)$.
\item $\chi_\Scri$ is smooth on $-3\le z<0$, and for all integers $a\ge0$, $|(z\pa_z)^a(\chi_\Scri(z)-\chi_\Scri(0))|$ is at most a constant multiple of $|z|$. The curve $\vartheta=-t\,\chi_\Scri(z(t))$ ($t\le-1$) is an ingoing radial null geodesic ($d\vartheta/dt=-X^2$), and it is the null geodesic $\vartheta=\vartheta_\Scri(t)$ of Proposition~\ref{prop:confscri}(iii) traced into the past. We denote it also by $\vartheta_\Scri(t)$.
\item For $t\le-1$, $0\le\vartheta<\vartheta_\Scri(t)$, the pair $(e^sF)^{-2}\gcf$ and $\bw=-dt$ is the metric and the one-form of $\cU[z_-]$ ($e^sF$ is the value of $f$ before the division).
\end{enumerate}
\end{proposition}

Combined with Proposition~\ref{prop:confscri}, this shows that $\gcf$, $\bw$ and $f$ of $\cU[z_-]$ extend smoothly from $\{t<T_*,\ 0\le\vartheta<\vartheta_\Scri(t)\}$ through the whole of future null infinity $\{\vartheta=\vartheta_\Scri(t),\ -\infty<t<T_*\}$ and beyond its vertex $i^+$. That the two parts are joined smoothly at time $-1$ is seen as follows. The solution of Step~2 in Section~\ref{subsec:csproof} extends slightly beyond $t=-1$, and it has the same values at $t=-1$ as the solution of Proposition~\ref{prop:confscri}(ii). Hence, by the uniqueness in Lemma~\ref{lem:csext}(i), the two solutions agree for $0\le\vartheta\le\vartheta_b(t)$ when $t$ is slightly larger than $-1$. Moreover, future null infinity is also past complete. Indeed, the Bondi time $u_{\mathrm B}$ of Remark~\ref{rem:csbondi} can be written for $t\le-1$, using the divided quantities, as $du_{\mathrm B}=(-t)\,dt/(\chi X|g|)$, and by (i) through (iii) $\chi X|g|$ is bounded on future null infinity. Hence $u_{\mathrm B}\to-\infty$ as $t\to-\infty$. By \eqref{II:eq:Ushift}, $\cU[a]$ with $a<0$ is also expressed by the same functions $U(z,\chi)$ if we set $z=ae^{\lambda_1s}$, so the same holds for it.

\begin{remark}\label{rem:cspasttau}
The relation to the quantities using the coordinate $y=R/t^2$ is as follows. From $x=fR$ we have $y=\chi X/F$, so setting $\tau:=1/y=t^2/R$, we have
\[
\tau=\frac F{\chi X},\qquad yH=\chi X,\qquad\frac Vy=hF-p,\qquad\frac M{t^2}=\Bigl(\frac F3-\nu\Bigr)(\chi X)^3,\qquad\pa_\chi\tau=\frac{g-cF}{\chi X^3}.
\]
For $0.43\le\chi\le\chi_c$ we have $g-cF\le-2.11$. Indeed, from the ranges of values and the upper bounds for the differences in Table~\ref{tab:cspast} we have $g\le-2.2309$, $c=G/(\chi X)\le3.265$ and $-F\le0.0367$, and $-2.2309+3.265\times0.0367\le-2.11$. Hence there $(z,\chi)\mapsto(z,\tau)$ is a change of coordinates that is smooth beyond future null infinity ($\tau=0$), and Proposition~\ref{prop:confscripast} expresses that, also when viewed in the coordinates $(z,\tau)$, $yH$, $V/y$ and $M/t^2$ are smooth up to slightly beyond $\tau=0$, with all derivatives by $z\pa_z$ and $\pa_\tau$ bounded.
\end{remark}

\subsection{Proof of Proposition~\ref{prop:confscripast}}\label{subsec:cspastproof}
In this subsection we prove Proposition~\ref{prop:confscripast}. First we write down the equations satisfied by the difference between the true solution and the approximate solution on a strip away from the center. Next we state the inequalities checked by computer (Lemma~\ref{lem:cspastnum}) and the method of their computation. Finally we integrate the difference along the world lines of the fluid particles and along the sound characteristics, continue the solution to the whole strip, and show (i) through (v) in turn.

\emph{The equations satisfied by the difference.} Set $\chi_a:=0.43$ and consider the strip
\[
\cB:=\{(s,\chi):\ s\le0,\ \chi_a\le\chi\le\chi_c\}.
\]
We denote by $\hat v_0$, $\hat v_1$ the polynomials of degree 110 used in Section~\ref{subsec:csmethod} to enclose $v_0$, $v_1$, and let the approximate solution on $\cB$ be
\[
\tilde U(z,\chi):=\sum_{n=0}^{72}z^n\hat v_n(\chi).
\]
This is \eqref{eq:csapproxA} with $v_0$, $v_1$ replaced by the polynomials, and used on the larger range $\chi\le\chi_c$. The components of $\tilde U$ and the quantities determined by it are marked with a tilde. For $v=F,p,g,\log X,G,h,\nu$, we write the right-hand side of the equation for $Dv$ in \eqref{eq:csE} (where $D\log X=h$) as $\Phi_v(\chi,U)$, and set $(a_F,a_p,a_g,a_{\log X},a_G,a_h,a_\nu):=(1,2,2,0,0,1,1)$. Then \eqref{eq:csE} reads
\begin{equation}\label{eq:cspastsys}
\begin{gathered}
(a_v+D_0)v=\Phi_v(\chi,U)\qquad(v=F,p,g,\log X,G,h,\nu),\\
(2+D_0)S=X^2\pa_\chi B-cB+Q_S,\qquad(2+D_0)B=\tfrac13X^2\pa_\chi S+cS+Q_B.
\end{gathered}
\end{equation}
Let the differences be $w_v:=v-\tilde v$ ($v=F,p,g,G,h,\nu,S,B$) and $w_{\log X}:=\log(X/\tilde X)$, and set
\begin{gather*}
\psi_\pm:=w_B\pm\frac1{\sqrt3}\,w_S,\qquad\Psi_S(U):=X^2\pa_\chi\tilde B-cB+Q_S,\qquad\Psi_B(U):=\tfrac13X^2\pa_\chi\tilde S+cS+Q_B,\\
r_v:=\Phi_v(\chi,\tilde U)-(a_v+D_0)\tilde v,\qquad r_S:=\Psi_S(\tilde U)-(2+D_0)\tilde S,\qquad r_B:=\Psi_B(\tilde U)-(2+D_0)\tilde B.
\end{gather*}
Here $r_v,r_S,r_B$ are the residuals on $\cB$. From $X^2\pa_\chi B=X^2\pa_\chi\tilde B+X^2\pa_\chi w_B$ and similar identities we obtain
\begin{equation}\label{eq:cspastdiff}
\begin{aligned}
(a_v+D_0)w_v&=\Phi_v(\chi,U)-\Phi_v(\chi,\tilde U)+r_v,\\
\Bigl(2+D_0\mp\frac{X^2}{\sqrt3}\pa_\chi\Bigr)\psi_\pm&=\bigl\{\Psi_B(U)-\Psi_B(\tilde U)+r_B\bigr\}\pm\frac1{\sqrt3}\bigl\{\Psi_S(U)-\Psi_S(\tilde U)+r_S\bigr\}.
\end{aligned}
\end{equation}
No derivatives of the difference appear on the right-hand sides. The derivatives on the left-hand sides are derivatives along the curves in the $(s,\chi)$ plane given by the world lines $d\chi/ds=\chi$ of the fluid particles and the sound characteristics $d\chi/ds=\chi\mp X^2/\sqrt3$. In $\cB$, $\chi$ increases along all these curves. We therefore use $\chi$ like a time variable and solve from the values on $\chi=\chi_a$ in the direction of increasing $\chi$. Since $\cB$ is away from the center $\chi=0$, the pointwise values of the difference can be bounded merely by integrating along these curves, without using square integrals.

\begin{lemma}[computer-assisted]\label{lem:cspastnum}
Set $v_*:=0.1628$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $-3\le z\le0$, $\chi_a\le\chi\le\chi_c$, the values of $\tilde U$ lie in the ranges of Table~\ref{tab:cspast}, and the absolute values of the residuals $r_v,r_S,r_B$ are at most the upper bounds in the same table. If $|\log(X/\tilde X)|\le10^{-6}$, then $\chi-X^2/\sqrt3>v_*$.
\item For $-3\le z\le0$ we have $\tilde F(z,0.444)\ge0.0014$, $\tilde F(z,0.4502)\le-0.0009$ and $\tilde F(z,\chi_c)\le-0.0098$. Moreover, $\tilde F(0,0.45001)\ge2.8\times10^{-5}$ and $\tilde F(0,0.45002)\le-2.1\times10^{-5}$.
\item Let $-3\le z\le0$, $\chi_a\le\chi\le\chi_c$, and consider the range in which the difference satisfies $|w_j|\le10^{-6}$ for all $j\in\{F,p,g,\log X,G,h,\nu,S,B\}$. There are upper bounds $\overline M_{ij}$, valid over the whole of this range, for the absolute values of the partial derivatives of $\Phi_i(\chi,\cdot)$, $\Psi_S$, $\Psi_B$ with respect to the $j$th unknown (the partial derivative with respect to $X$ being understood as that with respect to $\log X$) such that, for the positive numbers $\omega_i$ of Table~\ref{tab:cspast},
\begin{equation}\label{eq:cspastK}
\max\Bigl\{\max_{i\ne S,B}\frac1{\chi_a\omega_i}\sum_j\overline M_{ij}\,\omega_j,\ \ \frac1{v_*}\sum_j\Bigl(\overline M_{Bj}+\frac1{\sqrt3}\overline M_{Sj}\Bigr)\omega_j\Bigr\}\le K:=168.9.
\end{equation}
\item On the line $\chi=\chi_a$, upper bounds for the difference are obtained from the column ``$t\le-1$'' of Table~\ref{tab:csdiff} (using $z^2\le9$ and $G-\hat G=\chi\hat X\gamma$; the contribution of replacing $v_0$, $v_1$ by the polynomials is at most $8.6\times10^{-28}$). According to these, $|w_i|/\omega_i$ ($i\ne S,B$) and $|w_B|+|w_S|/\sqrt3$ are at most $N_a:=3.5\times10^{-10}$. With $\overline r_i$ denoting the above upper bounds for the residuals, $\overline r_i/(\chi_a\omega_i)$ ($i\ne S,B$) and $(\overline r_B+\overline r_S/\sqrt3)/v_*$ are at most $\varrho:=3.5\times10^{-8}$. Furthermore,
\begin{equation}\label{eq:cspastN}
N_c:=e^{K(\chi_c-\chi_a)}\bigl\{N_a+\varrho\,(\chi_c-\chi_a)\bigr\}\le4.7\times10^{-8}
\end{equation}
and $\omega_iN_c$ is smaller than $10^{-6}$ for all $i$.
\end{enumerate}
\end{lemma}

\begin{table}[t]\centering\small
\caption{Ranges of the values of the approximate solution $\tilde U$, upper bounds for the residuals, the weights $\omega_i$, and the upper bounds $\omega_iN_c$ obtained for the differences, on $-3\le z\le0$, $0.43\le\chi\le0.452$. $F,h,\nu$ are the quantities divided by $e^s$, and $p,g,S,B$ those divided by $e^{2s}$. In the row for $X$, the residual and the difference refer to $\log X$.}\label{tab:cspast}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Quantity & Minimum & Maximum & Residual bound & $\omega_i$ & Difference bound\\\midrule
$F$ & $-0.0366$ & $0.1124$ & $4.6\times10^{-13}$ & $3.1\times10^{-5}$ & $1.5\times10^{-12}$\\
$p$ & $-2.5759$ & $-2.2130$ & $1.5\times10^{-12}$ & $2.1\times10^{-3}$ & $9.9\times10^{-11}$\\
$g$ & $-2.5108$ & $-2.2310$ & $2.6\times10^{-13}$ & $1.6\times10^{-3}$ & $7.6\times10^{-11}$\\
$X$ & $0.6334$ & $0.7074$ & $7.0\times10^{-13}$ & $1.3\times10^{-4}$ & $6.2\times10^{-12}$\\
$G$ & $0.5183$ & $0.8891$ & $1.6\times10^{-13}$ & $4.7\times10^{-3}$ & $2.3\times10^{-10}$\\
$h$ & $1.0431$ & $1.7670$ & $1.7\times10^{-13}$ & $8.8\times10^{-3}$ & $4.2\times10^{-10}$\\
$\nu$ & $-1.8714$ & $-1.2498$ & $2.5\times10^{-13}$ & $8.0\times10^{-4}$ & $3.8\times10^{-11}$\\
$S$ & $25.10$ & $43.80$ & $3.5\times10^{-11}$ & $\sqrt3$ & $8.2\times10^{-8}$\\
$B$ & $13.58$ & $31.09$ & $2.4\times10^{-12}$ & $1$ & $4.7\times10^{-8}$\\\bottomrule
\end{tabular}
\end{table}

\emph{Method of computation.} In place of $\chi^2$ we use the affine function $\eta$ of it for which $\chi_a^2\le\chi^2\le\chi_c^2$ corresponds to $-1\le\eta\le1$, and we rewrite the nine functions of \eqref{eq:cssmooth} as linear combinations of $z^nT_k(\eta)$ in computations with about 100 digits. Since $|z|\le3$ and $|T_k(\eta)|\le1$, the absolute value of such a function is at most the sum of the absolute values of the coefficients of $z^nT_k(\eta)$, each multiplied by $3^n$. The contribution of the discarded small coefficients ($10^{-26}$ or less in relative terms) and the rounding errors are added as global upper bounds. The residuals are computed by evaluating in this representation the expressions cleared of denominators by multiplying by powers of $X$ (the powers of $\chi$ in the denominators cancel when the expressions are written in terms of the nine functions), and dividing the upper bounds for their absolute values by powers of the lower bound for $\tilde X$. For the equations for $g$ and $B$, this is done for the residual divided by $\chi$, and the resulting bound is multiplied by the maximum $\chi_c$ of $\chi$. The ranges of Table~\ref{tab:cspast} are found by dividing $[-3,0]\times[\chi_a,\chi_c]$ into $120\times88$ small rectangles and using, in the variables $z$ and $\eta$, the values at the centers of the rectangles and upper bounds for the first derivatives. The values in part (ii) of the lemma are obtained by fixing $\chi$ and dividing $-3\le z\le0$ into 600 intervals; the two values at $z=0$ are computed directly. The last inequality of part (i) of the lemma, and parts (iii) and (iv), are checked in double precision interval arithmetic with both ends rounded outward. The $\omega_i$ with $i\ne S,B$ were chosen, by computations in ordinary precision, so as to make $K$ small, and the proof does not depend on how they were chosen ($\omega_S=\sqrt3$ and $\omega_B=1$ come from the formulas expressing $w_S$ and $w_B$ in terms of $\psi_\pm$). The premises are the same as those described in Section~\ref{subsec:csmethod}. The C++ program was run separately with the two kinds of compiler, and the Python program for the last inequality of part (i) and for parts (iii) and (iv) was run each time with the numbers obtained in that run. We checked that all tests are passed in both cases and that the tables of output numbers are completely identical.

\begin{proof}[Proof of Proposition~\ref{prop:confscripast}]
\emph{Step 1: uniformity inside $\chi_b$.} On $0\le\chi\le\chi_b$ the inequality of (ii) holds for the following reason. Where $|z|$ is small, it follows from Step~1 of Section~\ref{subsec:csproof} that all derivatives of $u_i-v_{0,i}-zv_{1,i}$ by $z\pa_z$ and $\pa_{\chi^2}$, of any order, are at most a constant multiple of $z^2$, and $v_{1,i}$ is smooth. The remaining part can be written, with some $z_1>0$, as $-3\le z\le-z_1$, $0\le\chi\le\chi_b$; this is compact, and $u_i$ is smooth on it (including the boundary). In particular, on $\chi=\chi_a$, $\pa_s^jU$ is bounded for $s\le0$ for every $j$.

\emph{Step 2: the solution on the strip $\cB$.} Let $s_1<-1$ and set
\[
\mathcal T:=\Bigl\{(s,\chi):\ \chi_a\le\chi\le\chi_c,\ s_1+\frac{\chi-\chi_a}{0.16}\le s\le0\Bigr\}.
\]
If the equation for $B$ in \eqref{eq:cspastsys} is multiplied by 3, the equations for $S$ and $B$ take the form
\[
\pa_sS+\chi\pa_\chi S-X^2\pa_\chi B=\cdots,\qquad3\pa_sB+3\chi\pa_\chi B-X^2\pa_\chi S=\cdots
\]
where the terms $\cdots$ contain no derivatives. The matrix multiplying $\pa_\chi$ is symmetric, and it is positive definite where $\chi>X^2/\sqrt3$. Hence, regarding $\chi$ as time, \eqref{eq:cspastsys} is a quasilinear symmetric hyperbolic system, and the characteristics are the curves $d\chi/ds=\chi$ and $d\chi/ds=\chi\mp X^2/\sqrt3$. As long as $\chi-X^2/\sqrt3>0.16$, all characteristics move in the direction of increasing $s$ as $\chi$ increases, and at the left end $s=s_1+(\chi-\chi_a)/0.16$ and the right end $s=0$ of $\mathcal T$ they leave $\mathcal T$. Therefore the solution at a point of $\mathcal T$ is determined only by the values on $\chi=\chi_a$, $s_1\le s\le0$.

Take as values on $\chi=\chi_a$ those of the $U$ of Step~1. These are smooth. Since the matrix multiplying $\pa_\chi$ in \eqref{eq:cspastsys} is invertible there, $\pa_\chi U$ on $\chi=\chi_a$ is determined by these values, so for the solution constructed below it is the same as for the $U$ of Step~1. Hence \eqref{eq:csC}, which contains the derivative $e=X^2\pa_\chi$, holds on $\chi=\chi_a$. By the theory of quasilinear symmetric hyperbolic systems \cite{Majda}, there is exactly one smooth solution on the part of $\mathcal T$ where $\chi$ is close to $\chi_a$. As long as the solution exists, \eqref{eq:csC} is preserved along the curves $d\chi/ds=\chi$ in the direction of $D$, by \eqref{eq:csCprop} and the last sentence of the proof of Lemma~\ref{lem:cseq}(ii). Let $\chi_*$ be the largest number not exceeding $\chi_c$ such that on $\mathcal T\cap\{\chi<\chi_*\}$ there is a smooth solution with $|w_i|<10^{-6}$ ($i=F,p,g,\log X,G,h,\nu,S,B$). By Lemma~\ref{lem:cspastnum}(iv) we have $|w_i|<10^{-6}$ on $\chi=\chi_a$, so $\chi_*>\chi_a$.

\emph{Estimate of the difference.} Let $\chi_a\le\chi<\chi_*$ and let $N(\chi)$ be the maximum, over the segment in $\mathcal T$ at this $\chi$, of
\[
\max\Bigl\{\max_{i\ne S,B}\frac{|w_i|}{\omega_i},\ |\psi_+|,\ |\psi_-|\Bigr\}.
\]
Then $|w_i|\le\omega_iN$ ($i\ne S,B$), and from $w_B=\frac12(\psi_++\psi_-)$ and $w_S=\frac{\sqrt3}2(\psi_+-\psi_-)$ we have $|w_B|\le N$ and $|w_S|\le\sqrt3N$. By the mean value theorem $|\Phi_i(\chi,U)-\Phi_i(\chi,\tilde U)|\le\sum_j\overline M_{ij}\omega_jN$, and similarly for $\Psi_S$, $\Psi_B$. If a characteristic is followed from a point of $\mathcal T$ in the direction of decreasing $\chi$, it passes through $\mathcal T$ and arrives at $\chi=\chi_a$. We integrate \eqref{eq:cspastdiff} along this curve. The terms multiplied by $a_v\ge0$ and by $2$ only decrease the absolute value. We have $ds=d\chi/(d\chi/ds)$, and $d\chi/ds$ is at least $\chi_a$ on the world lines of the fluid particles and at least $v_*$ on the sound characteristics, so \eqref{eq:cspastK} gives
\[
N(\chi)\le N_a+\int_{\chi_a}^\chi\bigl(K\,N(\chi')+\varrho\bigr)d\chi'.
\]
By Gronwall's inequality $N(\chi)$ is at most the $N_c$ of \eqref{eq:cspastN}, so that $|w_i|\le\omega_iN_c<10^{-6}$.

\emph{Derivatives of all orders.} We show that on $\mathcal T\cap\{\chi<\chi_*\}$ all derivatives of $U$, of any order, are bounded, and that the bounds do not depend on $s_1$ or $\chi_*$. We write \eqref{eq:cspastsys} as $\pa_sU+\mathsf A(\chi,X)\pa_\chi U=\mathsf N(\chi,U)$. The matrix $\mathsf A^{-1}$ is bounded. Since $ex=G$ of \eqref{eq:csC} reads $\pa_\chi(\chi X)=X^{-2}G$, we have
\begin{equation}\label{eq:cspastX}
\pa_sX=D_0X-\chi\pa_\chi X=hX+X-X^{-2}G
\end{equation}
and the right-hand side contains no derivatives. Set $U_j:=\pa_s^jU$. Then $U_0=U$ is bounded. Let $j\ge1$ and suppose that $U_0,\dots,U_{j-1}$ are bounded. Differentiating \eqref{eq:cspastX} up to $j-1$ times with respect to $s$, one sees that $\pa_s^lX$ ($l\le j$) are bounded. Differentiating the system $j$ times with respect to $s$, we obtain
\begin{equation}\label{eq:cspastUj}
\pa_sU_j+\mathsf A\,\pa_\chi U_j=(\pa_U\mathsf N)\,U_j-\sum_{l=1}^j\binom jl(\pa_s^l\mathsf A)\,\pa_\chi U_{j-l}+\bigl(\text{bounded terms in}\ U_0,\dots,U_{j-1}\bigr).
\end{equation}
Since $\pa_s^l\mathsf A$ is determined by $\pa_s^{l'}X$ ($l'\le l$), it is bounded. If $l\ge1$, then solving the equation obtained by differentiating the system $j-l$ times for $\pa_\chi U_{j-l}$ shows that $\pa_\chi U_{j-l}$ is a sum of bounded quantities and products of bounded matrices and $U_{j-l+1}$. Consequently the absolute value of the right-hand side of \eqref{eq:cspastUj} is at most a constant multiple of $|U_j|$ plus a constant. In the $S$ and $B$ components $\mathsf A$ has the constant left eigenvectors $(\pm\frac1{\sqrt3},1)$, so \eqref{eq:cspastUj} can be integrated along the characteristics for the same combinations as $\psi_\pm$. On $\chi=\chi_a$, $U_j$ is bounded by Step~1, so $U_j$ is bounded by Gronwall's inequality. The derivatives involving $\pa_\chi$ are bounded successively by repeatedly differentiating $\pa_\chi U=\mathsf A^{-1}(\mathsf N-\pa_sU)$.

Therefore the solution extends smoothly up to $\chi=\chi_*$, and there too $|w_i|\le\omega_iN_c<10^{-6}$. If $\chi_*<\chi_c$, then, starting from the values on $\chi=\chi_*$, the solution extends slightly beyond, and there too $|w_i|<10^{-6}$, contradicting the choice of $\chi_*$. Hence $\chi_*=\chi_c$. Letting $s_1\to-\infty$, by uniqueness we obtain exactly one smooth solution on the whole of $\cB$. All its derivatives, of any order, are bounded on $\cB$.

\emph{End of the proof of (i).} On $\chi_a\le\chi\le\chi_b$ this solution and the original $U$ are smooth solutions with the same values on $\chi=\chi_a$, so they coincide. Hence the two combined form a solution on all of $0\le\chi\le\chi_c$ which is smooth at the center and satisfies \eqref{eq:csC}. The inequalities for $X$, $G$, $p$, $g$ follow from Table~\ref{tab:cssize}, Table~\ref{tab:csdiff} and Table~\ref{tab:cspast}.

\emph{Step 3: (ii).} If the values on $\chi=\chi_a$ are taken to be the $s$-independent value $v_0(\chi_a)$, Step~2 holds as it is, with the approximate solution $\tilde U(0,\chi)$ (the inequalities of Lemma~\ref{lem:cspastnum} hold including $z=0$). Since the resulting solution solves the same problem after a shift of $s$, it is independent of $s$ by uniqueness. This is the extension of $v_0$ up to $\chi_c$, and it satisfies the same inequalities as in (i).

On $\cB$ set $\mathcal V:=U-v_0$. Writing $X_0$ for the $X$ of $v_0$, we have
\[
\pa_s\mathcal V+\mathsf A(\chi,X)\pa_\chi\mathcal V=\mathsf N(\chi,U)-\mathsf N(\chi,v_0)-\bigl\{\mathsf A(\chi,X)-\mathsf A(\chi,X_0)\bigr\}\pa_\chi v_0
\]
and the absolute value of the right-hand side is at most a constant multiple of $|\mathcal V|$. By Step~1, $|\mathcal V|$ is at most a constant multiple of $|z|$ on $\chi=\chi_a$. Following a characteristic in the direction of decreasing $\chi$, $s$ decreases, and so does $|z|=3e^{\lambda_1s}$. Hence, by Gronwall's inequality along the characteristics, $|\mathcal V|\le C|z|$ on $\cB$. Next we show by induction on $j$ that $|U_j|\le C|z|$ for $j\ge1$. The right-hand side of \eqref{eq:cspastX} vanishes for $U=v_0$, so $|\pa_sX|\le C|z|$. Each term on the right-hand side of the equation obtained by differentiating \eqref{eq:cspastX} $l-1$ times contains one of $U_1,\dots,U_{l-1}$ as a factor, so by the induction hypothesis $|\pa_s^lX|\le C|z|$ also for $2\le l\le j$. Each term of the last quantity on the right-hand side of \eqref{eq:cspastUj} contains one of $U_1,\dots,U_{j-1}$ as a factor. Hence the absolute value of the right-hand side of \eqref{eq:cspastUj} is at most $C(|U_j|+|z|)$, and since $|U_j|\le C|z|$ on $\chi=\chi_a$ by Step~1, we have $|U_j|\le C|z|$ on $\cB$. Taking the difference of $\pa_\chi U=\mathsf A^{-1}(\mathsf N-U_1)$ and $\pa_\chi v_0=\mathsf A(\chi,X_0)^{-1}\mathsf N(\chi,v_0)$ and differentiating repeatedly, we see that the absolute values of all $\pa_s^a\pa_\chi^b\mathcal V$ are also at most constant multiples of $|z|$. Since $\chi\ge\chi_a$ on $\cB$, the same holds for the nine functions $u_i$ and $\pa_{\chi^2}$. Together with Step~1, this proves (ii).

\emph{Step 4: (iii).} Let $-3\le z\le0$ (at $z=0$, $U$ is $v_0$). On $0\le\chi\le\chi_a$ we have $F>0$ by Lemma~\ref{lem:csnum}(ii) and the upper bound for $|w_F|$ in Table~\ref{tab:csdiff}. On $\chi_a\le\chi\le\chi_c$, $\pa_\chi F=X^{-2}g<0$ by $eF=g$, so $F$ is strictly decreasing in $\chi$. From Lemma~\ref{lem:cspastnum}(ii) and the upper bounds for the differences in Table~\ref{tab:cspast} we have $F(z,0.444)>0>F(z,0.4502)$ and $F(0,0.45001)>0>F(0,0.45002)$. Hence there is exactly one zero, it lies in the stated range, and the sign of $F$ is as stated. At the zero $p^2=g^2$ by the last equation of \eqref{eq:csC}, and since $p$ and $g$ are both negative, $p=g$.

\emph{Step 5: (iv).} Since $\pa_\chi F=X^{-2}g\ne0$, $\chi_\Scri$ is smooth on $-3\le z<0$ by the implicit function theorem. At a point where $F=0$ and $p=g$, $D_0F=p-F=p$ gives $\pa_sF=p-\chi\pa_\chi F$, and $\pa_\chi F=X^{-2}p$, so that
\begin{equation}\label{eq:cspastray}
\frac{d\chi_\Scri}{ds}=-\frac{\pa_sF}{\pa_\chi F}=\chi_\Scri-X(z,\chi_\Scri)^2.
\end{equation}
Setting $\vartheta=e^{-s}\chi_\Scri$, from $ds/dt=e^s$ we obtain $d\vartheta/dt=d\chi_\Scri/ds-\chi_\Scri=-X^2$. That is, this curve is an ingoing radial null geodesic. At $t=-1$, $\chi_\Scri(-3)$ is a zero of $F(-1,\cdot)$, so it equals $\vartheta_\infty$. Such a null geodesic is unique once one point on it is fixed, so this curve is the null geodesic $\vartheta_\Scri$ traced into the past. Since $|\pa_\chi F|$ is bounded below by a positive constant and $|F(z,\chi_\Scri(0))|\le C|z|$ by (ii), we have $|\chi_\Scri(z)-\chi_\Scri(0)|\le C|z|$. The right-hand side of \eqref{eq:cspastray} vanishes at $z=0$ (because $v_0$ does not depend on $s$), so $|\pa_s\chi_\Scri|\le C|z|$ by (ii), and differentiating \eqref{eq:cspastray} repeatedly, we obtain $|\pa_s^a\chi_\Scri|\le C|z|$ for all $a\ge1$.

\emph{Step 6: (v).} Take a point $(t_0,\vartheta_0)$ with $t_0\le-1$, $0\le\vartheta_0<\vartheta_\Scri(t_0)$, and denote by $\chi=\chi_{\mathrm s}(s)$ the ingoing sound characteristic ($d\chi/ds=\chi-X^2/\sqrt3$) arriving at this point, traced into the past. This curve stays in the part $\chi<\chi_\Scri$. Indeed, suppose that $\chi_{\mathrm s}=\chi_\Scri$ at some time $s'$ and $\chi_{\mathrm s}<\chi_\Scri$ afterwards. Then we must have $d\chi_{\mathrm s}/ds\le d\chi_\Scri/ds$ at $s'$, which is impossible since $\chi-X^2/\sqrt3>\chi-X^2$. Since $d\chi_{\mathrm s}/ds>0.16$ for $\chi\ge\chi_a$, going into the past, $\chi_{\mathrm s}$ becomes smaller than $\chi_a$ at a finite $s$, and from there on into the past it does not exceed $\chi_a$. Hence $F>0$ on $\{\chi\le\chi_{\mathrm s}(s)\}$ by (iii), where $|z|$ is small this part is contained in $\chi\le\chi_b$, and there $((e^sF)^{-2}\gcf,-dt)$ coincides with $\cU[z_-]$. Since the outer end of this part is a sound characteristic, it follows from Lemma~\ref{lem:cseq}(iii) and the same uniqueness as in Step~3 of Section~\ref{subsec:csproof} that $((e^sF)^{-2}\gcf,-dt)$ is $\cU[z_-]$ also at $(t_0,\vartheta_0)$.
\end{proof}

\emph{Checks by other methods.} The formulas of the partial derivatives used for \eqref{eq:cspastK} are written out in \texttt{layB.py}; that they are the partial derivatives of $\Phi_i$, $\Psi_S$ and $\Psi_B$ was checked by symbolic computation (\texttt{chkL.py}, output 15). Although this is not used in the proof, we also computed the residuals on the strip $\cB$, the growth of the difference, and the position of future null infinity by methods different from the above computation, and checked that they agree with the formulas and upper bounds written above (output 15).

\section{Verification of formulas}\label{app:check}

We checked those formulas of the main text, and those computations of Appendices~\ref{I:app:computer} to~\ref{app:confscri}, that are listed below, with the following programs. These are checks for finding typographical errors, computational mistakes and errors in the programs, and their results are not used in the proofs. As for the classification of terms in Appendix~\ref{app:nearcone}, only the underlying equations were checked. The programs are in the folder \texttt{formula\_checks} of the programs accompanying this paper. Those in the subfolder \texttt{independent} were written independently, solely on the basis of the text of the paper, without using the programs used for the computations of the appendices (only \ref{chk:arith} tests the part of the programs of the appendices that performs arithmetic with error bounds; moreover, the programs in \texttt{comparison\_solution} read the tables of the approximate solution and of the bounds, which were made by the programs of Appendix~\ref{app:confscri}, and the tables of the weights, which are an input of those programs, and those in \texttt{decay\_rates} read a table of the self-similar solution made by an earlier version of a program of Check 6 of Appendix~\ref{app:computer}). Apart from \ref{chk:indep} and \ref{chk:arith}, they are symbolic computations, exact computations with rational numbers, or numerical computations without error bounds.

The folder \texttt{formula\_checks} also contains three computations that are part of the proofs: the identities for the equations of non-spherical perturbations (\texttt{nonspherical\_equations/\allowbreak identities}), the deviation from a straight line of the position $R_{\mathrm e}(t')$ of the inner end for the solution departing from the self-similar solution (\texttt{nonspherical\_equations/\allowbreak re\_dev.py}), and the count of the sizes of all terms in the region extending to future null infinity (\texttt{far\_region/structure\_rect.py}). These three are explained in Appendix~\ref{app:computer} and in the proof of Proposition~\ref{prop:rectform}.

\subsection{The spherically symmetric solution and spherically symmetric perturbations}
The programs of \ref{chk:einstein} to \ref{chk:asym} are in the folder \texttt{spherical\_equations}.
\begin{enumerate}[label=(\arabic*),ref=(\arabic*),nosep]
\item\label{chk:einstein} \emph{The spherically symmetric equations} (\texttt{formula\_check1.py}). We computed the Ricci tensor of the metric \eqref{I:eq:metric} by symbolic computation, substituted \eqref{I:eq:red}, \eqref{eq:mt}, and verified, by 40-digit computations for randomly chosen values and derivatives of the functions, that all independent components of \eqref{eq:EE} hold.
\item \emph{Self-similar variables, linearization, the eigenvalue equations} (\texttt{formula\_check2.py}). We verified the two differential equations of \eqref{eq:ss}, \eqref{eq:Ms}, the equations \eqref{eq:prof} of the self-similar solution, the linearized equations, \eqref{eq:modeorig}, \eqref{eq:mode}, the eigenfunction \eqref{eq:g0} for $\lambda=1$, the equations \eqref{eq:ppm} for $p_\pm$, and the formula for $\zeta$ in \eqref{eq:etap} (the formulas for $\omega$ and $u$ there follow at once from the definition of $p_\pm$) by 40-digit computations for randomly chosen values. For the inequality \eqref{eq:Dtau}, we observed that there is no counterexample among 20000 sets of random numbers.
\item\label{chk:asym} \emph{Sound coordinates, far-region variables, null geodesics, the metric near the time of the singularity} (\texttt{formula\_check3.py}). We verified in the same way the coefficients of \eqref{eq:pert} and \eqref{eq:lin}, the equations \eqref{I:eq:outer} in the far-region variables, the speeds \eqref{eq:rays} of light and the speeds of sound (stated just before \eqref{eq:spacelike}), the correspondence between the equations \eqref{eq:state} for solutions independent of $X$ and the self-similar solution, \eqref{eq:polflow}, the identities used in the proof of Lemma~\ref{I:lem:slice}, \eqref{eq:logRray}, and the metric \eqref{eq:thmetric}.
\item \emph{Rederivation of the formulas of the main text, and numerical computations of the estimates} (\texttt{independent/spherical\_formulas}). Separately from the above three programs, we derived the following anew: that \eqref{I:eq:red} and \eqref{eq:mt} imply the Einstein equations for the metric \eqref{I:eq:metric}; the equations \eqref{I:eq:outer} and the speeds of light and sound in the far-region variables; and the formulas \eqref{eq:prof}, \eqref{eq:pert}, \eqref{eq:lin}, \eqref{eq:Gs}, \eqref{eq:state}, \eqref{eq:sliceid}, \eqref{eq:ruv}, \eqref{eq:lum}, \eqref{eq:thmetric}. The formulas \eqref{eq:ss}, \eqref{eq:Ms}, \eqref{eq:modeorig}, \eqref{eq:mode}, \eqref{eq:g0}, \eqref{eq:ppm}, \eqref{eq:etap} (the formula for $\zeta$), \eqref{eq:Dtau} were treated in the same way in the folder \texttt{independent/\allowbreak spherical\_modes}. Moreover, we carried out numerical experiments corresponding to Lemma~\ref{I:lem:slice}(ii) and Proposition~\ref{prop:outer}(iii). They use the data \eqref{eq:dapp} at all radii, instead of \eqref{eq:refdata}; the initial curve is computed from these data, and \eqref{I:eq:outer} is solved numerically from this curve to $\eta=-0.01$. In place of $U_{\mathrm{app}}(X,\eta)$, they use $U_{p_{\mathrm s}(X),\nu_{\mathrm s}(X)}(\eta)$, computed by solving \eqref{eq:state} numerically from $\eta=0$. In the range \eqref{eq:margin} the two are the same, but some of the points examined lie outside this range. We observed that the largest absolute values, at the points examined, of the differences corresponding to those in the lemma and in the proposition (for the triple $(\log\sw,\sv,\sN)$, the largest over its three components), divided by $\delta$, level off as $\delta$ is decreased from $0.02$ to $0.0025$. Only the differences themselves were examined, not their derivatives. The formula \eqref{eq:lum} for the luminosity and its limit $L_*$ were also checked with numerical solutions computed in the same way, up to $\eta=0$. The formula for the luminosity was compared for $\delta=0.04$ and $0.02$ by the program \texttt{lum\_check.py}. It computes the derivative of the mass $M_{\mathrm B}=e^X\sN$ with a fourth-order centered difference of $\sN$, and uses the grid points at which this difference is defined, except those in the last 24 units of $X$. At those of them where $\nu=\kappa/V_\infty^2$, which measures the strength of gravity, is larger than $0.001$, the relative deviation was at most $1.4\times10^{-4}$. As gravity becomes still weaker, the change of the mass becomes so small that the errors of the numerical solution are no longer small in comparison, and the relative deviation grows. Its largest value where $\nu\le0.001$ was about $0.28$ for $\delta=0.04$ and about $1.05$ for $\delta=0.02$ (at points where $\nu$ is about $10^{-16}$ and $10^{-23}$, respectively), and about $0.14$ and $0.51$ when the grid spacings in both variables were halved.
\item\label{chk:indep} \emph{The computations of Appendix~\ref{I:app:computer}} (\texttt{independent/\allowbreak selfsimilar} and \texttt{independent/\allowbreak spherical\_modes}). Changing the choice of the disks of the series (and, for Proposition~\ref{I:prop:profile}, Proposition~\ref{I:prop:family} and \eqref{eq:a0a1}, also the way of bounding the remainders), and again bounding all errors from above (with two exceptions: in the count of the zeros of $E(\lambda)$, the rounding errors of the 90-digit computation of the arguments of complex numbers are not bounded; and in the verification of \eqref{eq:pathineq}, that neighboring disks overlap on the real axis is checked by an ordinary double precision computation with a margin of $10^{-4}$), we verified Proposition~\ref{I:prop:profile}, Proposition~\ref{I:prop:family}, \eqref{eq:a0a1}, \eqref{eq:sonicexp}, \eqref{eq:pathineq}, \eqref{eq:endratio}, and the number of zeros of $E(\lambda)$. The values obtained are, for example,
\begin{gather*}
H(0)=5.967017103295630245940\ldots,\qquad\Ys=0.070287902679666277170\ldots,\\
\lambda_1=5.62110509765429511\ldots,\qquad L_*=0.056203535068\ldots.
\end{gather*}
Moreover, a computation without error bounds which does not use $E(\lambda)$, but converts the linearized equations into a matrix by means of Chebyshev polynomials and computes its eigenvalues, also gave, in decreasing order of the real part, $5.621105$, $1.000000$, $-3.0912$.
\item \emph{The two solutions departing from the self-similar solution} (\texttt{independent/\allowbreak departing\_\allowbreak solutions}). The self-similar solution, the growing mode, the evolution up to $z=4.6$ and $z=-3$, and the continuation in the time $t'$ were recomputed, without error bounds and without using the programs and tables of Check~6 of Appendix~\ref{app:computer}. The quantities in items (a) to (f) of the final tests of Check~6, except the error of the approximate solution in (d) and those concerning the polygonal lines in (e) and (f), were computed at sample points with two different resolutions and compared with the ranges stated there. In the recorded outputs, all values lie in these ranges, with one exception: at the coarser resolution, the value of $H$ at the center at $z=4.6$ exceeds the upper bound $10.66415$ by $1.2\times10^{-7}$, which is less than the difference between the values at the two resolutions. For $t'\ge0$, the ends of the range of $R$ are not the same as in Check~6. In place of the polygonal lines, we followed the ingoing light rays from the same starting points; they reach the center and $R=0.025+0.05t'$, respectively, before the times stated in (e) and (f).
\end{enumerate}

\subsection{Non-spherical perturbations}
\begin{enumerate}[label=(\arabic*),ref=(\arabic*),nosep,resume]
\item \emph{The coefficients of the equations} (\texttt{nonspherical\_equations}). We added a small perturbation of degree $l$ to a metric and a fluid satisfying the equations \eqref{eq:bgrel} of the self-similar solution (their values at one point were chosen at random under the condition $\mathsf N>0$, and are not restricted to those of the self-similar solution itself), computed the first-order terms of the Einstein equations directly by Taylor expansion in $s$, $x$ and the polar angle, and determined the whole set of their solutions numerically. The perturbations have the form used in Section~\ref{sec:modes}, with $m_0=0$ in \eqref{eq:modeform}, in the coordinates chosen there: $\delta\bw=-d(\delta\chi\,Y)$ for even perturbations, and $\delta\bw=0$ for odd ones. Perturbations for which the vorticity of the fluid is not zero are not included. The actual values of the coefficients used by the programs of Checks 2 to 4 of Appendix~\ref{app:computer} were compared with these solutions at 12 randomly chosen points ($l=1,2,3,4$, complex $\lambda$; for odd perturbations, at the nine points with $l\ge2$). There is one exception: the equation for $\mathsf P_0'$ in Check~3 contains one more derivative than was computed for these solutions, and its coefficients were compared with solutions of \eqref{eq:axmode} computed as power series. In the recorded outputs, the largest discrepancy was $3.1\times10^{-10}$. Each discrepancy is divided by a number that represents the size of the quantities compared; for every comparison, the outputs state what this number is. The largest residual obtained by substituting the solutions found directly from the Einstein equations into the second-order equation \eqref{eq:axmode} for odd perturbations was $2.4\times10^{-8}$. This residual is divided by the larger of $|(\lambda-2)^2\phi|$ and $|\mathsf V_1\phi|$; for those solutions with $|\phi|\le10^{-9}$ at the point considered, it is not divided. (These values depend on which basis of the space of solutions is found numerically, and can differ in another environment.) The number of linearly independent solutions, counted in terms of the unknown functions of Section~\ref{sec:modes}, also agrees with the main text: it is 4 for even perturbations with $l\ge2$, 4 for those with $l=1$ (of which two are changes of coordinates), and 2 for odd perturbations with $l\ge2$.
\item\label{chk:decay} \emph{The decay rates} (\texttt{independent/decay\_rates}). For even perturbations we rederived the equations independently, starting from the metric; for odd perturbations we used \eqref{eq:axmode}. We converted these equations into a matrix by means of Chebyshev polynomials, and computed the eigenvalues. The degrees computed are $l=1,2,3,4,5,6,8,10$ for even perturbations and $l=2,3,4,5,6,8,10$ for odd perturbations. Apart from those which are merely changes of coordinates, all the eigenvalues found have negative real parts, in agreement with Proposition~\ref{prop:modes}. The one with the largest real part was $\lambda\approx-0.735\pm7.256i$, for even perturbations with $l=2$. For odd perturbations with $l=2$ we found $\lambda\approx-3.65\pm12.38i$. Odd perturbations with $\delta\bw\ne0$, that is, those for which the vorticity of the fluid is not zero, are not included in this numerical computation, because \eqref{eq:axmode} is the equation for $\delta\bw=0$. Apart from changes of coordinates, all odd perturbations with $l=1$ are of this kind. By the computation in the proof of Lemma~\ref{lem:vort}, the one decaying most slowly among the perturbations of this kind has $l=1$ and $\lambda=-1$. In Gundlach's numerical computations \cite{Gundlach} as well, no growing non-spherical perturbation is found when the pressure is $\frac13$ of the energy density. To compare with published values, it suffices to convert to rates measured in the proper time of the fluid at the center (one half of the $\lambda$ here). For even perturbations with $l=2$, this is $-0.3676\pm3.628i$ here. Compared with Gundlach's value $-0.3846\pm3.6158i$ (quoted in \cite[Table~I]{CelestinoBaumgarte}), the imaginary parts agree within 0.4\%, and the real parts differ by about 4.5\%. The values which Celestino and Baumgarte read off from numerical computations without linearization have real part from $-0.37$ to $-0.36$ and imaginary part from $3.64$ to $3.65$, which are close to the values here. The value $-\frac12$ for odd perturbations with $l=1$ agrees with the value of the formula of \cite[Section~III]{Gundlach}.
\end{enumerate}

\subsection{Estimates of the metric and the fluid, coordinates near infinity}
\begin{enumerate}[label=(\arabic*),ref=(\arabic*),nosep,resume]
\item \emph{Identities used in the estimates} (\texttt{global\_estimates}). We computed both sides of the following identities separately, with precision finer than 50 digits, and compared them. For randomly chosen metrics, fluids and functions, these are the form \eqref{eq:EEH} of the Einstein equations in wave coordinates of Section~\ref{sec:metric}, the divergence formula for the energy current, and the equation along the rays; the normalization of the four-velocity of the fluid, the fluid equations in the coordinates $(\log u,\log v,\omega_0)$ and the formula for the force which the fluid exerts on the metric, of Section~\ref{sec:fluid}. In flat spacetime, for randomly chosen families of null hypersurfaces and functions, they are \eqref{eq:framewave} and \eqref{eq:Psieq} of Lemma~\ref{lem:framewave}. The difference of the two sides, divided by the sum of $1$ and their absolute values, was at most $10^{-27}$ (for \eqref{eq:EEH}, whose ten components were compared for one metric at one point, $0.01$ was used instead of $1$), which is of the order of the errors of the finite differences. The metrics were chosen without requiring that they satisfy the condition \eqref{eq:wavegauge} of wave coordinates or the Einstein equations. Therefore the two sides which were compared for \eqref{eq:EEH} also contain the terms with $\pa_\alpha G^{\alpha\beta}$ and its derivatives, which vanish under this condition, and in place of $\sfF^{\alpha\beta}$ they contain $2|\det g|$ times the Einstein tensor, with raised indices, of the metric chosen. For $\Box_G\phi$, we used $\pa_\alpha(G^{\alpha\beta}\pa_\beta\phi)$ in the divergence formula and $G^{\alpha\beta}\pa_\alpha\pa_\beta\phi$ in the equation along the rays; the two are equal under the condition \eqref{eq:wavegauge}. The fluids were chosen without requiring that they satisfy the fluid equations; the right-hand sides of \eqref{eq:fout} were compared with the left-hand sides of the first two equations of \eqref{eq:fl1}, multiplied by the factors stated before \eqref{eq:fout}. For curved metrics, the formulas of Lemma~\ref{lem:framewave} were checked by computations with rational numbers, free of rounding errors (\texttt{independent/frame\_wave\_equation}). In these checks, and in those in flat spacetime, the functions $\phi$ were chosen without requiring $\Box_g\phi=0$, the condition under which \eqref{eq:Psieq} is stated. Therefore the term $-\frac r2\Box_g\phi$, which comes from \eqref{eq:framewave}, was added to the right-hand side of \eqref{eq:Psieq}.
\item \emph{Rederivation of the fluid equations} (\texttt{independent/fluid\_equations}). Starting from the conservation laws in the original metric, we verified the fluid equations \eqref{eq:fout}, \eqref{eq:Nforce} and the formulas \eqref{eq:Fform}, \eqref{eq:Fcomp} for the force which the fluid exerts on the metric. We also verified the matrix \eqref{eq:Amat} obtained by bringing \eqref{eq:fout} into symmetric form, and the energy current \eqref{eq:JK} in the inverted coordinates and its divergence. As for the proof of Lemma~\ref{lem:Lbounds}, we only observed the following at randomly chosen points, for five values of $\xi$ from $10^{-8}$ to $0.25$. The components of $\cL_Zdu$, $\cL_Zdv$ and $\cL_Ze^A$ have the sizes used in (i). For the terms with one derivative more in (ii), we computed two ratios with random numbers for the first and second derivatives of $\phi$, where the size of every derivative is measured by the sum of the absolute values of its components in the frame. The first ratio is that of the left-hand side of the displayed inequality with the right-hand side $C\{v^2\cR[\phi]+v|\bar\pa\phi|+u|\pa\phi|\}$ to this right-hand side without the constant $C$, with the terms containing a rotation $\Omega_{ij}$ replaced by upper bounds in terms of angular derivatives. The second is that of $|\nabla\!\!\!\!/\pa_b\phi|+|\nabla\!\!\!\!/\nabla\!\!\!\!/\phi|$ to $v^2(|\pa^2_{vA}\phi|+|\nabla\!\!\!\!/^2\phi|)+v|\bar\pa\phi|+|\phi|$, the sum used in the bound for $\pa_a\nabla\!\!\!\!/\sfm^{uu}$ (in this sum, as in that proof, $\nabla\!\!\!\!/^2\phi$ refers to the sphere of radius $r$), at points where $\phi=0$. Their largest values were $0.476$ and $0.500$. The other steps of that proof were not examined.
\item \emph{The equations in the region extending to future null infinity} (\texttt{independent/far\_region}). We reconstructed the equations for the curvature, the connection coefficients, the frame and the fluid from the definitions of Section~\ref{subsec:nu} alone, and verified that those for the connection coefficients, the frame and the curvature agree with \eqref{eq:transport}, \eqref{eq:bianchi} and \eqref{eq:bianchiW}. We then counted the powers of $\sfd$ and $r$, and verified that all terms on the right-hand sides of (a) and (b), all terms without derivatives in (c), and the coefficients of the derivatives in (c) have the sizes stated in Proposition~\ref{prop:rectform}. The products of the difference of $\sfS$ in (c) with the $X$-derivatives of the quantities of $\cU[z_0]$, the terms which arise from differentiating the weights, and the symmetry and positivity of the matrices in (c), were not examined by these programs; they are treated in the proof of the proposition. The equations obtained by differentiating the fluid equations covariantly were checked for five randomly chosen curved metrics by exact computations with rational numbers.
\item \emph{The shape of the light cones at infinity, and changes of coordinates} (\texttt{far\_region/\allowbreak cone\_limit.py} and \texttt{independent/\allowbreak coordinates\_at\_infinity}). We verified \eqref{eq:nflat} of Section~\ref{subsec:coneinf}, and the four formulas beginning with \eqref{eq:lim1}, on light cones of flat spacetime for randomly chosen frames. We also observed, for four distorted null hypersurfaces in flat spacetime which are not light cones (their shapes were chosen at random), that on one generator of each of them $\varrho_0$, $\varrho_2$, $\mu_0$, $\mu_{-2}$, $p_0$ and $r\,g(\bar m,\nabla_mm)$ converge as $r\to\infty$, and that their limits satisfy \eqref{eq:nflat} and the first three of the four formulas. The formulas for the changes of coordinates of Lemma~\ref{lem:xprime} and Lemma~\ref{lem:layer} were checked for randomly chosen smooth functions and small perturbations of the metric and the fluid.
\item \emph{Estimates inside the light cone, far from the center and in the far future} (\texttt{independent/\allowbreak far\_from\_center}). We observed numerically that the following quantities of Section~\ref{sec:global} stay bounded: the integral of the weight in \eqref{eq:epsV}, multiplied by $\eps_2^2V$ (this product depends on $v_0$ and $V$ only through $v_0/V$), for sample values of $v_0/V$ up to $e^{138}$; and the integrals over the part $v\le2V$ which are used after \eqref{eq:strip}, for $V=64$, $10^3$, $10^6$ and $10^{12}$. We also verified the energy identity for a function multiplied by the cutoff function (the integral of \eqref{eq:divJ}), for the flat metric and three functions without spherical symmetry.
\end{enumerate}

\subsection{The spherically symmetric comparison solution}
\begin{enumerate}[label=(\arabic*),ref=(\arabic*),nosep,resume]
\item \emph{The table of the approximate solution} (\texttt{comparison\_solution\_direct}). From the $F$ and $X$ of the table of the approximate solution of Appendix~\ref{app:confscri} alone, we formed the metric $f^{-2}(-dt^2+X^{-4}d\vartheta^2+X^2\vartheta^2d\Omega^2)$, where $f=F$ for $t\ge-1$ and $f=e^sF$ for $t\le-1$ (there the table contains the quantities divided by powers of $e^s$), computed its curvature from the curvature formulas for spherically symmetric metrics and the formulas for conformal transformations, and substituted it into all components of the Einstein equations. The system of equations \eqref{eq:csE}, \eqref{eq:csC} of the appendix was not used. At 92 points, the residual was at most $2\times10^{-22}$ times the largest of all terms in the four independent components at that point. The $f$ and $V$ in the part $t\le-1$ were compared at 30 points with the approximate solution constructed in different coordinates and by a different program in Check 6 of Appendix~\ref{app:computer}, and they agreed with a difference (for $f$, a relative difference) smaller than $10^{-24}$.
\item \emph{The error bounds} (\texttt{independent/comparison\_solution}). We compared the upper bounds of Appendix~\ref{app:confscri}, on the residual of the approximate solution, the growth rate of the difference, the position of future null infinity, and so on, with the values at about 30,000 points computed by a separately written program. At no point did a value exceed its upper bound by more than the range of rounding errors.
\end{enumerate}

\subsection{Future null infinity and the corresponding singularity}
\begin{enumerate}[label=(\arabic*),ref=(\arabic*),nosep,resume]
\item \emph{Values of the self-similar solution} (\texttt{corresponding\_singularity}). We verified, by solving the equations of the self-similar solution anew, the motion of particles and light for $0.204\le y\le0.21$ and the limit of the null geodesic $R_{(0)}(t)$, which are used in the proofs of Lemma~\ref{lem:balls} and Lemma~\ref{lem:refpoint}.
\item \emph{The frame near infinity} (\texttt{independent/null\_infinity}). By symbolic computation we rederived \eqref{eq:frameinf} and \eqref{eq:dframeinf} of Section~\ref{subsec:scriexist} from \eqref{eq:rectframe} and \eqref{eq:transport}, and the equation for $\psi_0$ used in the proof of Lemma~\ref{lem:infdecay} from \eqref{eq:bianchi} and \eqref{eq:bianchiW}.
\item \emph{Shrinking of the separation of two points} (\texttt{independent/contraction}). We observed numerically the formula for the change of the separation of two points in the proof of Lemma~\ref{lem:contract}, and the shrinking of the separation, after adding randomly generated small perturbations to the self-similar solution. The perturbed object is not a solution of the Einstein equations.
\item \emph{The constraint equations for the initial data} (\texttt{independent/initial\_data\_constraints}). We verified by symbolic computation the formulas of the constraint equations for spherically symmetric pairs, and the formula for the scalar curvature when the metric is $\psi^{-2}|dx|^2$, which are used in the proof of Lemma~\ref{lem:notnull} (from which Corollary~\ref{cor:nofar}(v) follows).
\end{enumerate}

\subsection{Computation of errors}
\begin{enumerate}[label=(\arabic*),ref=(\arabic*),nosep,resume]
\item\label{chk:arith} \emph{Arithmetic with error bounds} (\texttt{independent/arithmetic}). The following operations with error bounds, which are used in the computations of the appendices, were compared with high-precision computations on random examples (at least 2000 for each operation, counting different degrees together, and tens of thousands or more for most of them): the four arithmetic operations on numbers of about 32 digits; the four arithmetic operations, square roots, sums of series and so on of Taylor models whose coefficients are double precision numbers or numbers of about 32 digits (real and complex in both cases; only the square root for complex coefficients of about 32 digits, which the computations do not use, was not tested) or real numbers of about 100 digits; the arithmetic that keeps the first-order terms; the values of the Chebyshev polynomials and the sums of series in them; the operations on the coefficients of polynomials; the upper bounds of the remainders of power series; and, for Appendix~\ref{app:confscri}, the operations on functions on one range of the time and on polynomials with coefficients of about 100 digits. In none of these examples did the true error exceed the error bound by more than the rounding errors of the comparison itself.
\end{enumerate}

\section*{Use of generative AI}
The theorems, the proofs, the computer programs and the text of this paper were produced by Claude Opus~5.6 (Anthropic). The author set the aims of the work and decided its direction and the scope of the claims in a dialogue with the AI. The idea on which the main result is based is due to the author: not to ask whether initial data near the spherically symmetric example form any naked singularity at all, but to introduce the singularity corresponding to the naked singularity at the center of the example, and to show that this corresponding singularity is naked only for a set of initial data of measure zero. The rigorous definition of the corresponding singularity and the proofs were worked out by the AI. The author has checked and understood this idea and the main result as stated in (II) of Section~\ref{subsec:before}, but not the proofs. The paper was written in Japanese and translated into English by Claude Opus~5.6 and Claude Sonnet~5.6; separately started instances of Claude Opus~5.6 compared the translation with the Japanese text.

The proofs have been checked only by AI. On December 26 and 27, 2026, instances of Claude Opus~5.6 that were started separately from the one that wrote the paper read the proofs in the Japanese version, divided into eight parts. On December 28 and 29, other instances started in the same way read the whole of the English version, divided into twenty parts; one of these parts consisted in checking that the definitions, the assumptions and the propositions fit together throughout the paper. From December 28 on, GPT 6.3 Astra persistent (OpenAI) also read the whole of the English version twice, and after that the passages that had been changed. These checks found errors, gaps and insufficient explanations. Among the errors were defects in the way some of the programs computed error bounds, and a coefficient that was too small in the inequality of Lemma~\ref{lem:Mnl}(ii). These two, like many of the other errors, were found by GPT 6.3 Astra persistent; the instances of Claude Opus~5.6 had overlooked them. The AI that wrote the paper, in part with the help of separately started instances, confirmed each point, then corrected it (in some places in the way GPT 6.3 Astra persistent had proposed), and ran the programs again. The conclusion of the main theorem (Theorem~\ref{thm:corrmain}) did not change. In some of the lemmas and propositions, the wording, an assumption, the stated range or a detail of a formula was corrected, or a property that is used later was added to the conclusion; in one lemma (Lemma~\ref{lem:early}), a conclusion whose proof was incomplete was replaced by the estimates that are actually used; and a few phrases in the theorems of the introduction were made more precise. The definition of completeness of future null infinity (Definition~\ref{I:def:scri}), which is used in two of the other theorems there, had been weaker than Christodoulou's, as GPT 6.3 Astra persistent pointed out, and was corrected accordingly. The corrected passages were read again by instances of Claude Opus~5.6 that had not made the corrections. What this paper says about the cited works was checked in the same way; for many of them, only the parts relevant to the citations were read. The works whose full text could not be read are listed in the file \nolinkurl{docs/citations_not_read_in_full.md} (in Japanese) of the repository given below. No human expert has checked this paper.

Definition~\ref{def:null}, Lemma~\ref{lem:line} and Proposition~\ref{prop:measure} of Section~\ref{sec:measure} have been formalized in Lean~4 with Mathlib. The formalization is for subsets of a general Hausdorff topological vector space. It assumes that $\cO$ is open, that the function $\cc$ constructed in the preceding sections exists, and that $\cc$ has the properties that the lemma and the proposition use. The properties of sets of measure zero that Section~\ref{sec:measure} quotes from the literature, the summary of the proof of Theorem~\ref{II:thm:main} at the end of that section, and all other parts of this paper have not been formalized.

\section*{Computer programs}
The programs accompanying this paper and their recorded outputs, the Lean file, and the records of the checks of the proofs described above (in Japanese) are available at
\begin{center}\small\url{https://github.com/rmizuno42/cosmic_censorship/tree/hexagon-v1/papers/1_radiation_fluid}\end{center}

\end{document}